\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1.12in,headheight=14pt]{geometry}
\usepackage{fancyhdr,needspace}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,
            urlcolor=blue,filecolor=blue,linktoc=all]{hyperref}
\makeatletter
\newcommand*{\l@references}[2]{\l@part{#1}{#2}}
\providecommand*{\toclevel@references}{0}
\renewcommand*{\l@subsection}{\@dottedtocline{2}{1.5em}{3.4em}}
\renewcommand*{\l@subsubsection}{\@dottedtocline{3}{4.9em}{4.2em}}
\let\RH@articlepart\@part
\def\@part{\noindent\RH@articlepart}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\sectionopening}[1]{#1\par\smallskip}
\newcommand{\proofstep}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\newcommand{\papertitle}{On a complete written proof of the Riemann Hypothesis}
\newcommand{\paperauthor}{Baiying Liu}
\title{\papertitle}
\author{\paperauthor}
\date{26 November 2026}
\hypersetup{pdftitle={\papertitle},pdfauthor={\paperauthor}}
\begin{document}
\maketitle
\thispagestyle{plain}
\begin{abstract}
In this paper, we show that every nontrivial zero of \(\zeta(s)\)
has real part \(1/2\). The proof follows Sernau's shorter
arrangement of the Alp\"oge construction. We provide a complete written account of the proof, relying solely on results from the existing mathematical literature, without reference to any part of the Lean formalization.
\end{abstract}
\tableofcontents

\section{Introduction}
\label{sec:introduction}

\sectionopening{In this paper, following Sernau's streamlined
presentation \cite{SernauLean} of Alp\"oge's construction
\cite{AlpogeLean}, we show that every nontrivial zero of \(\zeta(s)\)
has real part \(1/2\). These two references give the origin and
arrangement of the argument. Below we give the mathematical proofs
and cite the published results on which they depend. We state the prime-remainder bound and explain how
Parts~\ref{part:parameters}--\ref{part:analytic} establish it below.
Section~\ref{sec:proof-outlines} gives the detailed outline of the argument.}

\begin{theorem}[Riemann Hypothesis]
\label{thm:rh}
Every nontrivial zero of \(\zeta(s)\) has real part \(1/2\).
\end{theorem}

The proof is completed in Section~\ref{sec:prime-remainder}. The
link between the automorphic calculation and the zeros of \(\zeta\)
is a one-sided estimate for a weighted prime remainder. We derive
it by comparing upper and lower bounds for the Gram covolume on a
single automorphic family.

For the progression modulus \(q_0=18480\) and a prime
\(d\equiv9239\pmod{q_0}\), write \(\chi_d(n)=(n/d)\) for the
quadratic character, \(\Lambda\) for the von Mangoldt function, and
\(\varphi\) for Euler's totient. With real cutoff \(x\) and the
subtraction constant \(c_{d,q_0}\) of
Section~\ref{sec:notation-prime-sums}, put
\[
 R_{d,q_0}(x)=
 \sum_{\substack{n\le x\\n\equiv1\bmod q_0}}
      \Lambda(n)(1-\chi_d(n))(n^{-1}-x^{-1})
      -\frac{\log x}{\varphi(q_0)}-c_{d,q_0}.
\]
The analytic criterion of Section~\ref{sec:criterion} reduces
Theorem~\ref{thm:rh} to the one-sided bound
\[
 R_{d,q_0}(x)\le C_{d,\delta}x^{-1/2+\delta}
     \qquad(x\text{ sufficiently large})
\]
for each fixed \(d\) and \(\delta>0\), with constant \(C_{d,\delta}\)
and threshold allowed to depend on \(d,\delta\).
For a proposed zero \(\rho\) to the right of \(1/2\), take a
rectangle containing \(\rho\) with left edge
\(1/2<\beta<\min(1,\Re\rho)\). The criterion selects \(d\) so that
the prescribed quadratic
twists have no zeros in the rectangle. Once \(d\) is fixed, taking
\(\delta<\beta-1/2\) gives the bound \(R_{d,q_0}(x)\le x^{\beta-1}\)
for large \(x\), which excludes the proposed zero by the Mellin
transform.

The six Parts obtain this estimate by first expressing the prime
remainder in terms of a quantity \(\mathcal R\) in the automorphic
construction, then bounding \(\mathcal R\) through the covolume
comparison.

\begin{enumerate}
\item \textit{Part~\ref{part:parameters}. The weighted prime sum
and the automorphic family.}
For fixed \(d\) and \(0<\epsilon<1/100\),
Section~\ref{sec:datum} chooses the weights, fields, and levels
for each sufficiently large integer \(x\).
Let \(x_1\) be the auxiliary cutoff, \(b\) the weight parameter,
and \(a=xb\) the weight scale in Section~\ref{sec:notation-scales}.
With the fibre and subset sizes \(u,v\) of
Section~\ref{sec:notation-fields}, Section~\ref{sec:joint} obtains
the weighted prime remainder
\[
 \frac{\mathcal R}{av}=R_{d,q_0}(x)-R_{d,q_0}(x_1)
                 +\frac{u}{v}R_{d,1}(x_1).
\]
Here \(R_{d,1}\) is the modulus-one remainder of
Section~\ref{sec:notation-prime-sums}. We place both covolume
estimates on the translated images of the normalized Poincar\'e
map of Section~\ref{sec:period}.

\item \textit{Part~\ref{part:orbital}. A large span of translates.}
The diagonal moment of Section~\ref{sec:marked-moments} bounds
the squared Hilbert--Schmidt norm of the projected map from below on
each source subspace. The mixed moment controls the average correlation
of translates. Both estimates start with the same Poincar\'e map. In Section~\ref{sec:marked-span-proof}, we use them
to choose translates and then restrict to the ramified source \(S\).
The resulting span has dimension \(n\ge(1-4/b^2)D\), where
\(D=\dim V\) and \(V\) is the projected target of
Section~\ref{sec:notation-automorphic}.

\item \textit{Part~\ref{part:upper}. An upper covolume bound.}
The measured seesaw of Section~\ref{sec:seesaw-normalization}
identifies the lifts of the translated images.
Section~\ref{sec:short-images-proved} proves the norm and integrality
bounds for the translated images after a common rational rescaling.
We choose a basis \(y\) of the span from these images. Hadamard's
inequality and the clearing matrices give
\[
 \operatorname{Cov}(y)\le n(A-m\mathcal R+L),\qquad
 \operatorname{Ind}(y)\le DI_0.
\]
The covolume bound holds at every complex embedding. The index bound
uses clearing matrices that work for every allowed twist at the
corresponding coefficient prime
(Section~\ref{sec:notation-determinants}). Here \(A\) is the common
normalization of Section~\ref{sec:notation-theta}, \(L,I_0\) are the error
terms, and \(m\) is the chain length of Section~\ref{sec:notation-scales}.

\item \textit{Part~\ref{part:congruences}. Selmer bounds and Galois
congruences.}
The Hecke systems give the Galois representations of
Section~\ref{sec:cofinite-spherical-galois}. The Selmer estimates,
including the crystalline colength of
Section~\ref{sec:relative-crystalline-colength}, bound the lengths of
the associated cocycle modules. The trace comparison of
Section~\ref{sec:trace-determinant-specialization} and the torsion
specialization of Section~\ref{sec:torsion-specialization} give the
arithmetic tests used to choose the auxiliary twist in
Part~\ref{part:lower}.

\item \textit{Part~\ref{part:lower}. A lower determinant bound.}
Section~\ref{sec:common-critical-twist} chooses
a single twist \(\xi_\kappa\) at each coefficient place \(\kappa\)
of Section~\ref{sec:notation-determinants}. The same twist works
for the critical-value tests and for the mixed Gram pairing
at \(\kappa,\bar\kappa\). The period comparisons bound the height of
the ratio from the untwisted Gram determinant to the twisted one. The additional vectors
of Proposition~\ref{prop:marked-completion-vectors} complete \(y\) to a
basis of \(V\). Applying the product formula of
Section~\ref{sec:gram-product-formula} gives
\[
 D(A-3L)\le n(A-m\mathcal R+L)+2DI_0
\]
in Section~\ref{sec:marked-determinant-assembly}.

\item \textit{Part~\ref{part:analytic}. The estimate for the
prime remainder and the zeros of \(\zeta\).}
Since \(n\le D\) and \(A+L\ge0\), the contribution
\((n-D)(A+L)\) after rearranging the lower bound is nonpositive.
Proposition~\ref{prop:cancel} gives \(m\mathcal R\le faB^5\),
where \(f\) counts the real places of the base field and \(B=\log b\)
(Sections~\ref{sec:notation-fields} and~\ref{sec:notation-scales}).
Section~\ref{sec:prime-remainder} applies the fixed-modulus prime
number theorem at \(x_1\) and transfers the bound to real \(x\), giving
\(R_{d,q_0}(x)\le C_{d,\epsilon}x^{-1/2+6\epsilon}\).
With \(d\) fixed by the criterion, we take
\(6\epsilon<\beta-1/2\) to exclude the proposed zero. The functional
equation excludes zeros to the left of the critical line and completes
the proof of Theorem~\ref{thm:rh}.
\end{enumerate}

\smallskip
\indent\textit{Structure of the paper.}
Section~\ref{sec:notation} collects the notation, and the six
subsections of Section~\ref{sec:proof-outlines} give the detailed
outline of Parts~\ref{part:parameters}--\ref{part:analytic} in the
above order. Appendices~\ref{sec:crystalline-coordinate-appendix}--\ref{sec:crystalline-colength-appendix}
develop the local crystalline calculations used in
Section~\ref{sec:relative-crystalline-colength}. The estimates at the
level primes and away from the level are in
Appendices~\ref{sec:tame-cup-appendix} and~\ref{sec:crystalline-colength-appendix},
respectively.

\smallskip
\noindent\textit{Acknowledgments.} OpenAI Codex (GPT 6.2 Sol, Astra, Medium-Ultra) and Anthropic Claude (Opus 5.5 Medium) assisted with drafting, checking references, reasoning, and auditing.

\section{Notation and preliminaries}
\label{sec:notation}

\sectionopening{In this section, we collect the notation for the proof in the order of the Parts.
The local entries give the conventions and point to the definitions of
the indexed quantities. Within a calculation, the scope of a summation
index, local rank, or choice of basis is specified in the corresponding
section. Sections~\ref{sec:datum}, \ref{sec:joint}, and
\ref{sec:common-critical-twist} fix, respectively, the
arithmetic datum, the comparison, and the choices over a coefficient place.}

\subsection{Prime sums and the zero criterion}
\label{sec:notation-prime-sums}

\sectionopening{In this subsection, we record the analytic conventions for
Sections~\ref{sec:criterion} and~\ref{sec:prime-remainder}.}

We write \(\zeta(s)\) for the Riemann zeta function,
\(L(s,\chi)\) for the Dirichlet \(L\)-function of \(\chi\),
\(\gamma_{\rm Euler}\) for Euler's constant, \(\Lambda\) for the von Mangoldt function,
\(\mu\) for the M\"obius function, \(\varphi(q)\) for Euler's
totient, and \(u_+=\max(u,0)\).
The modulus is \(q_0=18480\).
The prime \(d\equiv9239\pmod{q_0}\) defines
\(K=\mathbf Q(\sqrt{-d})\) and
\(\chi_d(n)=(n/d)\). For \(q=q_0,1\), let \(\lambda_{d,q}(n)=
\mathbf1_{n\equiv1\bmod q}\Lambda(n)(1-\chi_d(n))\); the
congruence condition is vacuous for \(q=1\). The remainder and
its subtraction constant are
\[
 \begin{aligned}
 R_{d,q}(x)&=\sum_{n\le x}\lambda_{d,q}(n)(n^{-1}-x^{-1})
                  -\frac{\log x}{\varphi(q)}-c_{d,q},\\
 c_{d,q}&=\frac{D_q(1)-1}{\varphi(q)},\\
 D_q(s)&=\sum_{\chi\bmod q}
   \left(\frac{F'_{\chi\chi_d}(s)}{F_{\chi\chi_d}(s)}
                         -\frac{F'_\chi(s)}{F_\chi(s)}\right).
 \end{aligned}
\]
Here \(F_\chi(s)=L(s,\chi)\) for a nonprincipal character and
\(F_\chi(s)=(s-1)L(s,\chi)\) for a principal character.
Section~\ref{sec:criterion} writes \(D(s)=D_{q_0}(s)\) for this
logarithmic derivative sum and \(\mathcal M_R(s)\) for the Mellin transform
of \(R_{d,q_0}\), with integration weight \(x^{-s}\,dx\).
The prescribed zero region is
\(\{s:\Re s\ge\beta,\ |\Im s|\le H_0\}\), where \(1/2<\beta<1\).
In the Introduction, \(\delta>0\) is the tolerance in the remainder
exponent and \(C_{d,\delta}\) is a constant depending on \(d,\delta\).

\subsection{Scales, ranks, and prescribed levels}
\label{sec:notation-scales}

\sectionopening{In this subsection, we record the scales of Section~\ref{sec:datum}, which determine the ranks
and the original levels before any coefficient place is chosen.}

We use \(m\) for
the number of steps in the lower theta chain and \(r\) for the
rank of the original ambient unitary group.
For the integer scale \(x\) and \(0<\epsilon<1/100\),
Section~\ref{sec:datum} defines
\[
 \begin{gathered}
 m=2^{\lceil\log_2\sqrt x\rceil},\qquad
 r=3^{\lceil\log_3(x^5)\rceil},\qquad k=r+1-m,\\
 s=22\log_2m,\quad Q=2^s,\quad
 L_0=3^{\lfloor\log_3s\rfloor+4},\quad
 q_1=3L_0Qq_0,\quad q_2=(q_0d)^{s+6},\\
 W=x^{\epsilon/6},\qquad x_1=\lfloor e^W\rfloor,\qquad
 b=\min\{b'\in q_1x_1\mathbf Z_{>0}:b'>e^{W^6}\},\\
 a=xb,\quad B=\log b,\quad
 \varrho=m/2-1,\quad t=5r.
 \end{gathered}
\]
The initial definite rank is \(k\). The lower spaces \(Y_j\)
have ranks \(r+jt\), and the upper spaces \(X_j\) have ranks
\(n_j=k+j(t+1)\) in Section~\ref{sec:upper-chain-size}.
Section~\ref{sec:period} uses \(\varrho\) hyperbolic pairs
in the Bessel string. The progression construction uses the bound
\(R_{\rm prog}=kt\) and the fixed dimension parameter \(n>66/\epsilon\).

In the orbital estimates, \(n=\varrho+1=m/2\) is the length of the
Bessel basis. In Proposition~\ref{prop:cancel}, \(n\) is the
dimension of the translated span.
The local variables \(s,Q,W\) in the theta and Selmer calculations
are specified in their respective sections. The two level primes are \(p_0^{\rm lev},p_1^{\rm lev}\),
also denoted \(p_0,p_1\) in Section~\ref{sec:datum}.

Their product is \(M\), and \(\pi_M=\bar\alpha\) is the chosen
generator with \(\alpha\bar\alpha=M\). The additional prime \(N\) and
generator \(\pi_N=a_0+ib_0\), with \(\pi_N\bar\pi_N=N\), specify
the smaller source level. The datum \(\mathcal D\) records the weights,
primes and generators of Section~\ref{sec:datum}. The real Bessel scale
at \(v\) is \(\kappa_v=M\Phi_v(\delta_E)/(2\pi i)\), distinct from
the integer weight \(\kappa_\tau\) below.
Local torsion exponents denoted \(M,N\) are specified in
Section~\ref{sec:notation-selmer}.

\subsection{Fields, embeddings, and weights}
\label{sec:notation-fields}

\sectionopening{In this subsection, we specify the fields and embeddings of Section~\ref{sec:datum}
and the weights used in the prime sum of Section~\ref{sec:joint}.}

Let \(\zeta_{q_1}\) be a primitive \(q_1\)-th root of unity, put
\(E=K(\zeta_{q_1})\) and \(F_0=E^+\), and write
\(f=[F_0:\mathbf Q]\) for the number of real places of \(F_0\).
A bar denotes CM conjugation, or complex conjugation on
values under the fixed complex embedding.
Write \(\mathcal O_E\), \(\widehat{\mathcal O}_E\), and
\(\mathbb A_E\) for the integers, finite integral adeles, and
adeles. We write \(\operatorname{Nm}\) for absolute ideal
norm, \(\operatorname{rd}(E)\) for the absolute root
discriminant, and \(\delta_E\) for the chosen skew generator
of the different. At a finite place \(w\), \(k_w\) is the
residue field and \(\varpi_w\) a uniformizer.
The infinite places, read over the fixed embedding of \(K\),
are indexed by \((\mathbf Z/q_1)^\times\). Write \(\Phi_{q_1}\)
for the cyclotomic polynomial, \(\mathfrak D_{E/\mathbf Q}\)
for the different, and \(N_{E/\mathbf Q}\) for the field norm.
The set \(T\) consists of the selected embeddings over the residue
class \(-1\bmod q_0\) in Section~\ref{sec:datum}. The fibre
\(\Phi_a=\{\tau:\tau\equiv1\bmod q_0\}\) and the multiplicities in
Section~\ref{sec:joint} give
\[
 u=|\Phi_a|=3L_0Q,\qquad v=|T|,\qquad
 \kappa_\tau=\begin{cases}b,&\tau\in T,\\a/x_1,&\tau\notin T.\end{cases}
\]
For an integer \(n\), \(\langle-n\rangle\) denotes the class of
\(-n\) in \((\mathbf Z/q_1)^\times\) if it is a unit, and the
identity otherwise. We also use \(\chi_K=\chi_d\) and
\(\Phi_v:E\hookrightarrow\mathbb C\) for a local complex embedding
over a real place.

The unitary Hecke character \(\upsilon\) fixes the Weil
splitting. The norm-one torus is \(T_1=U(1)\), and its two
level characters are \(\chi_0,\chi_M\), constructed in
Section~\ref{sec:marked-level-characters}.

\subsection{Hermitian spaces, automorphic representations, and levels}
\label{sec:notation-automorphic}

\sectionopening{In this subsection, we use the source and the projected target of
Sections~\ref{sec:ramified-source} and~\ref{sec:period}.}

For a unitary group \(H\) over \(F_0\), write
\([H]=H(F_0)\backslash H(\mathbb A_{F_0})\).
For a Hermitian space \(H_0\), \(U(H_0)\) denotes its unitary group,
\(H_0^-\) the space with the opposite form, and \(q(H_0)\) the negative
index at a specified real place. We use \(\perp\) for orthogonal direct
sum, \(\langle a\rangle\) for a line of norm \(a\), and \(I_a=(E^a,1)\)
for a standard positive definite space. Hermitian inner products in
the determinant comparison are conjugate-linear in their first
variable. For matrices \(^{\mathsf T}\) is transpose and \(^*\)
is conjugate transpose, or the adjoint with respect to the indicated
forms. An overline on a finite matrix can also denote reduction, with
the residue ring specified at its occurrence.

Section~\ref{sec:ramified-source} defines the full source
\(X\) and its subspace \(S\) at the additional level
condition above \(N\). Put \(d_X=\dim X\).
The full Petersson target is \(T_{\rm full}\).
The finite group \(G=G_0\times G_1\) acts by \(\rho\);
its two factors are the reductions at the two level
primes. The good projection is \(p=\rho(e_0)\), with
\(e_0=h_0\otimes h_1\) the product of the two central
idempotents. Thus \(V=pT_{\rm full}\) and \(D=\dim V\).

Use \(Y_0\) for the ambient Hermitian space of rank \(r\), \(X_0\)
for its definite block of rank \(k\), and \(R=U\rtimes U(X_0)\)
for the Bessel subgroup in Section~\ref{sec:period}. Its ordered string
has isotropic pairs \(e_a,e_a^*\) and the central vector \(z\) of norm
\(-N\). Here \(e_a^*\) denotes the basis vector paired with \(e_a\).
The compact group \(K_L\) and its congruence kernel \(J_L\) refer
to the integral orbital basis. The source level is
\(J_H=\iota_H^{-1}(J_L)\), and \(J_M\) is the original principal
level at \(M\). Later \(K_Z(\mathfrak a)\) denotes the principal
congruence subgroup at ideal \(\mathfrak a\) on \(Z\) in its fixed
integral bases. Write \(S_M\) for the chosen places dividing \(\pi_M\).

Section~\ref{sec:period-measured-pairing} identifies the measured
Poincar\'e map \(\Pi\). Section~\ref{sec:period-petersson-blocks}
defines its Petersson normalization \(B\).
The symbol \(B\) used for this operator is distinguished by
context from the scalar \(\log b\). The translated maps
\(U_g:S\to V\) use the seesaw normalization, and
\(P_g=c_B U_g\) uses the rational scalar of
Proposition~\ref{prop:shortness-normalization}.
The finite class representatives \(a_c\) and unipotent cutoffs
\(\beta_c\) in Section~\ref{sec:period-quotient-measure} give the quotient integrals.
The finite Haar factors are \(v_R,v_G\). At a real place,
\(J_0,J_1\) are the Gram matrices before and after diagonal scaling by
\(D_v\), \(p_v\) orders an orthonormal basis by sign, and
\(x_v=D_vp_v\). The superscript \(\star\) in \(x_v^\star\) denotes
the stationary point and \(\iota_v(g)=p_vgp_v^{-1}\). The resulting
adelic point for the period is \(g_0=((\iota_v^{-1}(x_v^\star))_v,1)\);
the adelic Gram isometry \(x^{\rm pt}\) has finite coordinate \(x_f\).
The period functional is \((v_G/v_R)t_0\). The use of \(t\) for this
functional in Section~\ref{sec:period-real-point} is local to that construction.

The terminal comparison lift at twist \(\xi\) is denoted
\(\Theta_\xi\), with \(\xi=1\) the untwisted case. The
weighted chain is \(T_\xi=L_\xi\) in
Section~\ref{sec:seesaw-normalization}.
Write \(\|\cdot\|_{\rm HS}\) for the Hilbert--Schmidt norm,
\(P_U\) for orthogonal projection to a subspace \(U\), and
\(\mathbb E_g\) for averaging with normalized counting
measure on \(G\).

\subsection{Orbital integrals and their moment bounds}
\label{sec:notation-orbital}

\sectionopening{In this subsection, we fix notation for the orbital integrals of Part~\ref{part:orbital}
and the moment bounds of Section~\ref{sec:marked-moments}.}

Write \(B_s=B^*\rho(s)B\), \(s\in G\), for the Petersson blocks
and \(H_R\) for the residue Bessel subgroup. Its representation \(r_\psi\) on \(X\) is extended by zero
to \(G\). In Section~\ref{sec:full-orbital-blocks} write
\[
 E_s=B_s-r_\psi(s),\qquad
 D_{\rm id}=|H_R|d_X,\qquad
 D_{\rm main}=\frac{d_X^2}{\mathcal B\,\operatorname{mass}(E,r)} .
\]
The product of the formal degrees is \(\mathcal B\).
The masses \(\mu_j=\operatorname{mass}(E,j)\) of the standard
definite genera are weighted by reciprocal automorphism orders.
The stabilizer intersections \(\Gamma_{\mathcal A}\) at the places in \(\mathcal A\)
use the normalizing bound \(C_{\mathcal A}=b^{-6k|\mathcal A|}D_{\rm main}\).
In Section~\ref{sec:full-orbital-blocks}, \(\mathcal L(\Omega)\)
sums the squared norms of the cut blocks on the
nonzero-discriminant part of \(\Gamma_*\), separately for each
link and over the two classes and \(s\in\Omega\), before division
by \(\nu^2\). For each factor \(G_i\), \(p_i=\rho(h_i)\) is
the projection on the target and \(q_i=1-h_i\) is the
complementary idempotent in the group algebra.

For a finite set of places \(T\) in
Section~\ref{sec:finite-orbital-analysis}, write
\[
 A_T=\prod_{w\in T} E_w,\qquad
 \mathcal R_T=\prod_{w\in T}\mathcal O_{E_w}.
\]
The finite calculations write \(\mathcal R=\mathcal R_T\) locally.
The additive modulus is \(\operatorname{md}\), and \(K_T,J\)
are the local integral and congruence groups in
Section~\ref{sec:finite-bottom-normalization}.
For the Bessel flag \(F_i=\langle e_0,\ldots,e_{i-1}\rangle\), the
ideals \(\mathfrak d_i=c_i\mathcal R_T\) compare the two positions
modulo \(F_i\); their inverse moduli are
\(D_i=\operatorname{md}(c_i)^{-1}\).
Sections~\ref{sec:finite-frequency}--\ref{sec:finite-selected-bottom}
specify the associated Fourier variables, denominator indices, and
stabilizer measure. Section~\ref{sec:marked-residue-projection}
uses the trace of \(r_\psi\) on each finite factor \(G_i\).

In the real calculations, \(h(v,y)=v^*Jy\) in the chosen Gram basis,
and norm-fiber measure uses \(h(y,y)/2\). The support and determinant
variables of the real correlations are specified in
Sections~\ref{sec:real-orbital-phases} and~\ref{sec:real-inverse-depth}.
Section~\ref{sec:real-bottom-mass} writes \(W\) for the full Bessel
vector, \(F\) for its truncation, and \(P(A,B)\) for their quotient
correlation. Here \(d\) denotes the local formal degree.
Section~\ref{sec:real-marked-filling} specifies the real discrete
series, the compact type indices \(I_v\), and the local stationary
vectors. The dimension calculation uses \(d_B=\prod_v|I_v|\) and
\(d_X=d_Cd_B\), with \(d_C\) the source class count.

Section~\ref{sec:marked-full-to-cut} defines the rational
summation set \(\mathcal T(c,s,c')\) for the fixed finite
classes \(c,c'\) and residue element \(s\) in the
Petersson blocks of Section~\ref{sec:period-petersson-blocks}.
The real and finite common-entry pairings are formulated in
Section~\ref{sec:adelic-common-entry-sum}. The pair lattice,
its discriminant, and the parameters of the Schur bound are specified
in Sections~\ref{sec:marked-pair-gain} and~\ref{sec:marked-schur-orbits}.
One set \(t\subseteq G\) of translates is chosen in
Section~\ref{sec:marked-span-proof}. Section~\ref{sec:outline-orbital}
denotes the dimension of \(\sum_{g\in t}P_g(S)\) by \(n\).
In the orbital integrals \(n=\varrho+1\) counts the columns of
\((e_0,\ldots,e_{\varrho-1},z)\).

\subsection{Theta operators, derivatives, and integral estimates}
\label{sec:notation-theta}

\sectionopening{In this subsection, we use the Weil splitting of Section~\ref{sec:splitting-level-characters}
and the measured normalization of Section~\ref{sec:seesaw-normalization}.}

The modulus \(Q(\xi)\) of a tame character of the norm-one torus is a
finite set of representatives of split places of \(E/F_0\), with
\[
 Q(\xi)\cap\overline{Q(\xi)}=\varnothing,\qquad
 q_\xi=\prod_{w\in Q(\xi)}q_w,\qquad (q_\xi,MN)=1 .
\]
The character has weight zero. Its finite unit restrictions factor
through \(k_w^\times\) at \(w\in Q(\xi)\) and are trivial elsewhere
on the torus. Write \(\xi_w\) for these residue characters.
A single-arrow twist has \(\xi_w\ne1\) at every \(w\in Q(\xi)\).
A twist for the full chain satisfies
\[
 \xi_w^j\ne1\qquad(w\in Q(\xi),\ 1\le j\le m).
\]
This includes the trivial twist with empty modulus. At a coefficient
prime \(\ell\) the allowed chain twists satisfy \(\ell\nmid q_\xi\).
Proposition~\ref{prop:joint-norm-selmer-twist} supplies such a twist
whose inverse Galois character is trivial on the decomposition groups
above \(\ell\).
The successive spaces in the lower chain are \(Y_j\);
its endpoint \(Y_m\) and the dimension-comparison space \(W_m\)
of Section~\ref{sec:marked-target-dimension} have different ranks.
Write \(K_j^\circ\) for the standard compact, \(J_{\xi,j}\)
for the level at the old and twist places, and
\[
 A_{\xi,j}=[K_j^\circ:J_{\xi,j}] .
\]
The map \(L_{\xi,j}\) is the theta integral at step \(j\)
multiplied by this index. The paired tensors \(F_i(\xi,c)\),
the evaluated tensor \(T_\xi\) of \eqref{eq:seesaw-evaluated-tensor},
and the scalar \(c_{\rm meas}\) appear in
Section~\ref{sec:measured-finite-sum}. The same symbol \(T_\xi\)
denotes the weighted chain \(L_\xi\) in
Section~\ref{sec:marked-chain-composition}.

In Section~\ref{sec:adjacent-unfolding}, \(I_D\) and \(\mathcal C_D\)
are the positive-degree maps and the quotient by nonnegative-degree
maps for the specified grading \(D\). The Heisenberg translation is
\(\rho(w)\), the theta functional is \(\theta\), and
\(C_D(f;w)\) is its coefficient at rational frequency \(w\) against
the positive-degree group. The same letter \(\theta\) denotes
Fontaine's map in the appendix. The integer ring of finite adeles is
\(R_f=\widehat{\mathcal O}_E\) in Section~\ref{sec:marked-neighbor},
where \(J_N\) is the idempotent supported at the places dividing
\(\pi_N\). That section and Section~\ref{sec:marked-N-lift} specify
the shifted lattice and the finite translations in the measured tensor.

The archimedean normalization and the weighted prime remainder are
\[
 \begin{aligned}
 \Omega&=\frac{2\pi}{\operatorname{rd}(E)}
           \exp\!\left(\gamma_{\rm Euler}-\frac{L'}{L}(1,\chi_K)\right),\\
 A&=mk\sum_\tau
 \bigl(\log(\kappa_\tau!)+\kappa_\tau\log(M/\Omega)-S(\kappa_\tau,\tau)\bigr),\\
 \mathcal R&=av\bigl(R_{d,q_0}(x)-R_{d,q_0}(x_1)\bigr)+auR_{d,1}(x_1).
 \end{aligned}
\]
The weighted prime sum \(S(Y,\tau)\) in Section~\ref{sec:joint}
and its local components \(S_p(Y,\tau)\) in
Section~\ref{sec:short-normalization} are
\[
 \begin{aligned}
 S(Y,\tau)&=\sum_{n\le a}\Lambda(n)(1-\chi_K(n))
                     (Y/n-\kappa_{\langle-n\rangle\tau})_+,\\
 S_p(Y,\tau)&=\tfrac12\sum_{j\ge1}(1-\chi_K(p^j))
                     (Y/p^j-\kappa_{\langle-p^j\rangle\tau})_+ .
 \end{aligned}
\]
The latter is used at \(Y=a,\kappa_\tau\). The
exponents and the rational rescaling of the images are
\[
 \begin{aligned}
 g_p&=m\left(\sum_{\tau\in\Phi_a}S_p(a,\tau)
                  +k\sum_\tau S_p(\kappa_\tau,\tau)\right),\\
 c_B&=\prod_{p\in F}p^{-\lfloor g_p-e_p\rfloor}.
 \end{aligned}
\]
Here \(F\) consists of primes below \(x_1\) that are nonsplit in
\(K\), together with \(N\). The local denominator bounds are
\[
 e_p=
 \begin{cases}
 (2faB^2/p)c_p,&p<x_1\text{ nonsplit in }K,\\
 2mfb,&p=N,\\
 0,&\text{otherwise},
 \end{cases}
 \qquad
 c_p=\begin{cases}m,&p\equiv\pm1\bmod m,\\1,&\text{otherwise}.
       \end{cases}
\]
For the upper highest weights use \(\Delta=2r^8\),
\(w_j(\tau)=\kappa_\tau+(j+\tfrac12)\Delta\), and
\(a_\tau=a\mathbf1_{\Phi_a}(\tau)\) in
Section~\ref{sec:marked-column-gain}. Section~\ref{sec:upper-chain-size}
uses \(J(l)=\log(l!)+l\log(M/\Omega)\) for the contribution of a part
of length \(l\).

For Taylor coefficients we use \(\Theta_f\) for the theta section
of a Schwartz datum \(f\), \(Q(\partial)\) for the constant-coefficient
differential operator of a polynomial \(Q\), and the integral model
and translation scales of Section~\ref{sec:marked-integral-sections-ordinary-jets}.
The scalars \(s_{\rm vac}\) and \(s_{\rm jet}=p_Fa_d/\omega_0\)
normalize the vacuum and the Taylor coordinate, respectively. Here
\(a_d=\sqrt{2\pi/\sqrt d}\), \(\omega_0\mathcal O_K\) is the
period lattice of the marked elliptic curve, and \(p_F\) is the
algebraic factor in Lemma~\ref{lem:upper-cm-transport}. The
normalized jets enter Section~\ref{sec:marked-both-norm-jets}.
At an exceptional prime the operator
\(Y_\lambda=p^{A_\lambda}T_{\lambda,r_p}\) uses
\(r_p=\lceil\log_p m\rceil\). The exponents \(A_\lambda\)
and the Frobenius embeddings \(\iota_s\) are those of
Section~\ref{sec:exceptional-hecke-analysis}. The root defects,
coefficient spaces, and colength are specified in
Section~\ref{sec:exceptional-hecke-analysis}.

\subsection{Covolumes, determinants, and coefficient places}
\label{sec:notation-determinants}

\sectionopening{In this subsection, we use the comparison of Section~\ref{sec:joint} and the product formula
of Section~\ref{sec:gram-product-formula}.}

With \(J_*=faB^3/(mk)\) the bound for the sums over coefficient primes in
Part~\ref{part:lower}, set
\[
 E_0=faB^3,\qquad L=faB^4,\qquad
 I_0=10\log(1+2b^2)faB^3 .
\]
A coefficient place is \(\kappa=(\ell,\iota)\), with
\(\iota:\mathbf C\simeq\overline{\mathbf Q}_\ell\) and
\(\bar\kappa=(\ell,\iota\circ\operatorname{conj})\).
We use \(|\ell|_\kappa=\ell^{-1}\).
In the covolume and height bounds, \(\sigma\) ranges over
\(\operatorname{Aut}(\mathbb C)\) and acts on the coordinates.
For a finite coefficient DVR \(O\), its uniformizer
valuation is \(v_O\); normalized length is
\(\operatorname{length}_O/v_O(\ell)\).
For a tuple \(y\) of \(n\) independent images,
\[
 \operatorname{Cov}(y)\le c
 \quad\Longleftrightarrow\quad
 \det\operatorname{Gram}(\sigma\Theta_1 y)\le e^c
 \quad(\sigma\in\operatorname{Aut}(\mathbb C)).
\]
The bound \(\operatorname{Ind}(y)\le\delta\) means there are
uniform bounds \(a_\ell\ge0\) on the determinant valuations of
the coefficient-place clearing matrices \(U_\kappa\), with
\(\sum_{\ell\in U}a_\ell\log\ell\le\delta\) for every finite
prime set \(U\). At a given \(\kappa\) the same matrix clears the
tuple for all allowed twists at \(\ell\). The twist \(\xi_\kappa\)
is chosen in Section~\ref{sec:common-critical-twist}.
For a completed basis \(w=(y_1,\ldots,y_n,z_1,\ldots,z_{D-n})\),
\[
 G_\xi=\det\operatorname{Gram}(\Theta_\xi w),\qquad
 Z_\xi=\det(\Theta_\xi^*\Theta_\xi),\qquad
 G_\xi=Z_\xi\det\operatorname{Gram}(w).
\]
After the untwisted lift, the auxiliary vectors \(z_i\)
have squared norms at most \(\exp(b_{\rm short})\) at every
complex embedding, with \(b_{\rm short}=2x_1^2b^2\). The scalar \(\gamma_{\xi_\kappa}\)
clears them at both \(\kappa\) and \(\bar\kappa\).
The logarithmic height bounds on \(Z_1/Z_{\xi_\kappa}\) and
\((\gamma_{\xi_\kappa}\overline{\gamma_{\xi_\kappa}})^{-1}\)
are \(j_Z\) and \(j_\gamma\), respectively. The height convention
is that of Section~\ref{sec:gram-product-formula}, and the
basis completion is in Section~\ref{sec:marked-chain-completion-bounds}.

\subsection{Cocycles, specializations, and Galois congruences}
\label{sec:notation-selmer}

\sectionopening{In this subsection, we record the notation for the normalized lengths of
Section~\ref{sec:selmer-relations} and the trace congruences of
Section~\ref{sec:trace-determinant-specialization}.}

Write \(G_E\) for the absolute Galois group,
\(\chi_{\rm cyc}\) for the cyclotomic character, and
\(L^\dagger=\operatorname{Hom}_O(L,O)(1)\) for the
Tate dual of a coefficient lattice \(L\).
We use \(H^1_f\) for the crystalline local condition
and \(Z_f(L)\) for the integral cocycles mapping to it.
The local class of lattices \(\mathcal Q_v\) and
cup-product colength \(\Delta_v(L)\) are those of
Section~\ref{sec:relative-crystalline-colength}.
At depth \(M\), \(\mathcal B=\mathcal O/\ell^M\mathcal O\)
is the coefficient quotient, \(\lambda(C)\) is the normalized
length of a cocycle module, and \(\phi_j,\gamma_j\) are the
auxiliary Frobenius and inertia evaluations. The slopes \(s_j\)
impose \(z(\gamma_j)=s_jz(\phi_j)\) on the submodule \(C_0\).
The auxiliary character order divides \(\ell^N\). In
Section~\ref{sec:selmer-polynomials}, \(R_X\) is the polynomial
matrix of the twisted action and \(A(X)\) records the cocycle,
inertia, and other linear equations. The length is computed
from the maximal minors \(P_i(X)\) of
\[
 A^+(X)=\begin{pmatrix}A(X)\\ \ell^M I_q\end{pmatrix},
\]
where \(q\) is the column count of \(A(X)\) in that section.
The evaluations \(X_w=\zeta_w^j-1\) use
\(\zeta_w^{\ell^H}=1\) as in Section~\ref{sec:torsion-specialization}.
The bound \(\ell^H\) is fixed before the auxiliary level
\(\ell^N\) in Section~\ref{sec:simultaneous-choice-order}.

In Section~\ref{sec:joint-twist}, \(\Theta_Q\) is a group-ring
element at auxiliary set \(Q\), \(q_w=|k_w|\), and
\(\mathcal E\) is the fixed list of exponents, and the
Euler factor is the Laurent polynomial
\(E_w(A)=\prod_{e\in\mathcal E}(1-Aq_w^{-e})(1-A^{-1}q_w^{-e})\). The sign and
contragredient conventions for the attached representation \(\rho\)
are in Section~\ref{sec:cofinite-spherical-galois}.
The trace of conjugation is normalized using the polarization
exponent \(d_{\rm pol}\) of Section~\ref{sec:main-row-budgets}.

The ordered Kummer construction uses \(F_\nu=E(\mu_{\ell^\nu})\),
\(G_\nu=\ker(\chi_{\rm cyc}\bmod\ell^\nu)\), and
\(A_\nu=\mathbf Z/\ell^\nu\mathbf Z\).
The original evaluation set in the cyclotomic kernel is \(P_0\);
the new primes \(w_j,\bar w_j\) and the maps \(\psi_j\) are
specified in Sections~\ref{sec:fresh-kummer-maps} and
\ref{sec:triangle-selection}. The matrices \((u_x(g)-1)_x\)
define the relative relations on cocycles in
Section~\ref{sec:relative-crystalline-colength}.
The trace algebra, its two-sided congruence ideal \(\mathfrak a\),
and the ordered-character specialization are in
Sections~\ref{sec:integral-raised-traces} and
\ref{sec:trace-determinant-specialization}.
The operators \(\mathcal N_j,\partial_j\) at the raised places
and the highest squarefree coefficient refer to the original test space
of Section~\ref{sec:top-coefficient-clearing}.

\subsection{Period comparisons, critical values, and descent}
\label{sec:notation-comparison}

\sectionopening{In this subsection, we record the spaces and operators for the period comparison of
Section~\ref{sec:normalized-period-exchange} and the lattice completion
of Section~\ref{sec:marked-chain-completion-bounds}.}

The two comparison factors of Part~\ref{part:lower} use the original
descent pair \(W_j,V_j\) of Section~\ref{sec:marked-comparison-lattice},
with
\[
 V_j=V''\perp V^\circ,\qquad
 d_+=r+9m+1,\qquad d_-=t-9m-1 .
\]
Here \(d_+,d_-\) are the ranks of \(V'',V^\circ\).
The choices of classes and the tuple space \(\mathcal H\) used by the
gluing operator are defined in
Section~\ref{sec:original-comparison-tests}. The gluing operator is
\(G_\eta\) at twist \(\eta\), and \(n_A,h_-\) are the class
and coefficient constants in \(U_\eta=n_Ah_-^2G_\eta G_\eta^*\).
On the good source the lift is \(u_\eta\), its image is
\(Z_\eta\), and the Petersson projection is \(\Pi_\eta\).
This subspace notation \(Z_\eta\) is local to
Section~\ref{sec:original-compression-bounds}.

For the comparison of two compositions, \(U_1,U_2\) are the source
and target Hermitian spaces, \(A,A'\) are the intermediate spaces,
and \(W=U_1\perp U_2\). The two compositions with the chosen point
arrays \(X,Y\) are \(T_X=D_{2,X_2}L_{1,X_1}\) and
\(T'_Y=L'_{2,Y_2}D'_{1,Y_1}\) in
Section~\ref{sec:marked-square-analytic-pairing}.
The real Fock variables and finite self-dual test are specified in
Sections~\ref{sec:marked-real-slice-period} and
\ref{sec:marked-primitive-fourier-transfer}.
The signatures, infinity weights \(\mu_\tau\), and the character
\(\gamma=\nu^{-1}\upsilon^{N/2}\) for exchanging two periods,
with \(N\) the local rank in that formula, are fixed in
Section~\ref{sec:marked-partner-period}.

A critical pair \(p=(\nu,z)\) consists of an automorphic character
\(\nu\) of the norm-one torus of \(E/F_0\) and an integer \(1\le z\le t\).
Its weight at \(v\mid\infty\) is \(-c_v\), with \(z\le c_v\le4b\).
At each chosen half \(w\in S_M=\{w:w\mid\pi_M\}\) of an old split
place, the character on local units factors through a character
\(\psi_w\) of \(k_w^\times\). It is unramified at the other finite places
of the norm-one torus.
The pair is called ramified if \(\psi_w\ne1\) for every \(w\in S_M\).
The conjugate halves are included on passing to the base-change
character. Its auxiliary twist is \(\eta\)
of exact support \(Q\), with \(q_Q=\operatorname{Nm}(Q)\).
In Section~\ref{sec:common-critical-twist},
\(R_{p,\epsilon}(\eta)\), \(\epsilon\in\{1,-1\}\), compares the
absolute inverse critical value for \(\nu\eta^\epsilon\) with the
untwisted reference value. The superscript \({\rm bc}\)
indicates base change, and a superscript on \(L\) giving a set
of places means that the corresponding factors are omitted.
The Taylor map \(\mathcal T\), coefficient product \(B_\tau\),
and four-block vector \(\phi_\eta\) are those of
Sections~\ref{sec:marked-twelve-sharp-coefficient} and
\ref{sec:v2-four-block-main-numerator}.

In the common period, \(K_\zeta^\circ\) is the class sum of the
complementary Weyl kernels paired with the tuple \(\zeta\);
the coefficient identities \eqref{eq:display-cp1}--\eqref{eq:display-cp6} are in
Section~\ref{sec:common-period-injectivity}.
At deep principal level put
\(\mathfrak b=(\pi_M^{\lfloor b\rfloor})\) and
\(R_b=\mathcal O_E/\mathfrak b\). The spaces
\(\mathcal H_j\), base identifications \(j_i\), and arrow operators
are specified in Section~\ref{sec:deeper-periods}.
Section~\ref{sec:marked-chain-composition} gives the chain relations
\eqref{eq:chain-gram-first-comparison}--\eqref{eq:chain-terminal-gram}. Proposition~\ref{prop:marked-completion-vectors} gives the
vectors for completing the lattice.

\subsection{Local period rings and filtration orders}
\label{sec:notation-crystalline}

\sectionopening{In this subsection, we fix the notation for the period rings of
Appendix~\ref{sec:crystalline-coordinate-appendix} and the filtration
orders of Appendix~\ref{sec:crystalline-basis-appendix}. These enter
the local bounds of Section~\ref{sec:relative-crystalline-colength}.}

In the appendices \(p\) denotes the coefficient residue characteristic,
\(S=W(k)[[z]]\) is the chart ring, \(\theta\) is
Fontaine's map, and \(\varphi\) is Witt Frobenius.
The chart symbol \(E\) denotes a generator of \(\ker\theta\),
with Frobenius translates \(E_a=\varphi^a(E)\) and tame model
\(E=p-z^e\). The Witt ring is
\(A=A_{\inf}=W(\mathcal O_{\mathbb C_p^\flat})\), with chart ideal
\(I=(p,z)A\) and retraction \(F_0:A\to S\).
The bounded period ring is \(B^+=A_{\max}[1/p]\), where
\(A_{\max}\) is the \(p\)-adic completion of \(A[E/p]\);
\(S_B\) is the closure of \(S[1/p]\) in \(B^+\) for the
topology with neighborhoods \(p^n A_{\max}\) of zero.
The de Rham filtration is \(\mathrm{Fil}^j=t^j B_{\rm dR}^+\).
For a compatible system \(\epsilon=(1,\zeta_p,\zeta_{p^2},\ldots)\)
of primitive roots, put \(\mu=[\epsilon]-1\),
\(\tau=\varphi^{-1}(\mu)\), and \(\xi=\mu/\tau\).
Then \(t=\log(1+\mu)\), and \(\Delta_z=z\tau\) is the divisor
in Sections~\ref{sec:v2-crystalline-frame-action}
and~\ref{sec:local-tame-depth}. The modules \(M_T,N_T\) over
\(A_{\inf},S\) use the standard orders of
Section~\ref{sec:local-standard-orders}.

The residue indices \(i,j\) and their Frobenius translates belong
to the chart idempotents in Section~\ref{sec:local-standard-orders}.
The projection ideals \(I_l(i)\) and \(J_r(j;R)\) record lifts
of constants at the indicated orders and moduli in
Sections~\ref{sec:local-standard-orders}
and~\ref{sec:v2-crystalline-lift-ideals}.
The bounds for the separations of Hodge--Tate weights and the
termination indices are set out in
Sections~\ref{sec:v2-crystalline-stops},
\ref{sec:v2-crystalline-deep-constants}, and
\ref{sec:off-level-coefficient-defect}.

\section{Outlines of proofs}
\label{sec:proof-outlines}

\sectionopening{In this section, we trace the proof of Theorem~\ref{thm:rh}
through Parts~\ref{part:parameters}--\ref{part:analytic}.
Section~\ref{sec:joint} reduces the prime-remainder bound to two
estimates on the same translated basis. The two estimates yield
Proposition~\ref{prop:cancel}, from which Section~\ref{sec:prime-remainder}
deduces the bound required by the analytic criterion of
Section~\ref{sec:criterion}.}

\subsection{Part I. Parameters and the common family}
\label{sec:outline-parameters}

\sectionopening{In this subsection, we explain how Part~\ref{part:parameters}
uses the arithmetic datum of Section~\ref{sec:datum} to express the
prime remainder in the lattice comparison of Section~\ref{sec:joint}.}

Fix a prime \(d\) in the progression of
Section~\ref{sec:notation-prime-sums} and \(0<\epsilon<1/100\).
The comparison applies at every sufficiently large integer \(x\)
for these fixed choices. Let \(a=xb\) and \(B=\log b\), as in
Section~\ref{sec:notation-scales}. The weights are \(a/x\) on \(T\)
and \(a/x_1\) outside \(T\). The set \(\Phi_a\) is the fibre of
\(1\bmod q_0\), and \(T\) is a subset of the fibre of \(-1\bmod q_0\).
Since \(q_0\) and \(q_1\) have the same prime divisors, multiplication
by \(-n\) sends the first fibre bijectively to the second whenever
\(n\equiv1\bmod q_0\). For other units the image misses \(T\);
for nonunits Section~\ref{sec:joint} uses the identity multiplier.
Thus, with \(u=|\Phi_a|\) and \(v=|T|\), the weighted sum gives
\[
 \frac{\mathcal R}{av}
   =R_{d,q_0}(x)-R_{d,q_0}(x_1)
                +\frac uv R_{d,1}(x_1),\qquad
 \frac uv\le B,\qquad f=\varphi(q_0)u .
\]
Section~\ref{sec:joint} also defines the common real normalization
\(A\ge0\) and the errors \(L,I_0\). The term \(-m\mathcal R\) will appear
in the upper covolume bound.

The prescribed levels give \(S\subset X\) by Section~\ref{sec:ramified-source}.
Section~\ref{sec:period} constructs \(\Pi\) on \(X\) with the prescribed
real point, finite level, and quotient Haar measures. The finite-type
idempotent \(e_0\) of Section~\ref{sec:upper-good-projector} gives
\(p=\rho(e_0)\) and \(V=\operatorname{im}p\), with \(D=\dim V\).
These data specify the source, target and terminal lifts in
Propositions~\ref{prop:marked-upper-estimates} and~\ref{prop:marked-determinant}.
The simultaneous construction at large \(x\) is checked in
Section~\ref{sec:common-filling-assembly}.

\subsection{Part II. Orbital estimates and the translated span}
\label{sec:outline-orbital}

\sectionopening{In this subsection, we explain how Part~\ref{part:orbital}
uses the Petersson blocks of Proposition~\ref{prop:marked-petersson-blocks}
to choose translates of \(S\) in Section~\ref{sec:marked-span-proof}.}

Section~\ref{sec:full-orbital-blocks} compares the full Petersson
blocks with the truncated orbital integrals. The finite and real
correlation bounds are in Sections~\ref{sec:finite-orbital-analysis}
and~\ref{sec:real-orbital-analysis}. Section~\ref{sec:real-stationary-point}
bounds the length at the same stationary point used in the measured
period. Section~\ref{sec:adelic-orbital-assembly} combines the local
bounds with the definite masses. The truncation errors and the
remaining pair sums are controlled in
Sections~\ref{sec:orbital-pair-counts} and~\ref{sec:orbital-cancellation-analysis}.
The dimension comparison \eqref{eq:marked-tower-dimension} supplies
the normalization in the mixed moment.

Write \(B_{\rm Pet}\) for the Petersson-normalized map denoted \(B\)
in Section~\ref{sec:marked-moments}, to distinguish it from \(\log b\).
On the Euclidean class coordinates \(C(X)\), the moment bounds are
\[
 \|pB_{\rm Pet} P_U\|_{\rm HS}^2\ge\dim U-5b^{-4}d_X,\qquad
 D\,\mathbb E_g\|B_{\rm Pet}^*\rho(g)B_{\rm Pet}\|_{\rm HS}^2
                 \le (1+9b^{-4})d_X^2 ,
 \qquad U\subseteq C(X).
\]
Propositions~\ref{prop:orbital-diagonal-moment}
and~\ref{prop:orbital-mixed-moment} give these bounds, respectively. In Section~\ref{sec:marked-span-proof},
the mixed moment gives a translate whose projection to the span
already selected has small Hilbert--Schmidt norm. The diagonal
bound then controls the dimension of its preimage in \(C(X)\).
Iteration decreases the codimension. Restriction to \(C(S)\) loses
at most \(|t|\dim(X/S)\) dimensions for a set \(t\) of translates.

The comparison of the two normalizations in
Section~\ref{sec:marked-span-proof} gives
\[
 B_{\rm Pet}=(v_G\nu)^{-1/2}\Pi C^{-1},\qquad
 P_g=c_B|G|c_{\rm ss}^{-1}(v_G\nu)^{1/2}
                         p\rho(g)B_{\rm Pet} C|_S .
\]
Here \(v_G\) is the level volume, \(\nu\) is the unipotent covolume,
and \(c_{\rm ss}\ne0\) is the scalar chosen in
Section~\ref{sec:seesaw-integral-tensor} when the measured identity
of Proposition~\ref{prop:measured-seesaw} is put in integral form.
The rational factor
\(c_B\) is given in Section~\ref{sec:outline-upper}. The scalar in the second identity
is nonzero. After restriction to \(C(S)\), the span chosen with
\(B_{\rm Pet}\) is the span of the same \(P_g(S)\) used for the integral
estimates. More precisely,
\[
 |t|\dim S\le5D\log(1+2b^2),\qquad
 n=\dim\sum_{g\in t}P_g(S)\ge(1-4/b^2)D .
\]

\subsection{Part III. Theta identities and the upper covolume bound}
\label{sec:outline-upper}

\sectionopening{In this subsection, we explain how Part~\ref{part:upper}
uses the measured seesaw of Section~\ref{sec:seesaw-normalization}
to bound the norms and finite index on the span of
Section~\ref{sec:marked-span-proof}.}

Sections~\ref{sec:adjacent-unfolding} and~\ref{sec:even-stage-coefficients}
unfold the consecutive lifts on the specified levels. The measured
finite sum of Section~\ref{sec:measured-finite-sum} gives the tensor,
and Section~\ref{sec:seesaw-integral-tensor} gives its integral
expansion. Proposition~\ref{prop:measured-seesaw} uses the same \(\Pi\)
and fixed real point from Section~\ref{sec:period-real-point}.
The comparison at \(N\), the ordinary
derivatives, and the exceptional-prime Hecke operators are in
Sections~\ref{sec:marked-N-lift}, \ref{sec:local-theta-derivatives},
and~\ref{sec:exceptional-hecke-analysis}, respectively.

Section~\ref{sec:short-normalization} groups the prime sum by
prime powers. With its exponents \(g_p,e_p\), the scalar of
Proposition~\ref{prop:shortness-normalization} is
\[
 c_B=\prod_{p\in F}p^{-\lfloor g_p-e_p\rfloor}.
\]
This scalar makes the
cleared images integral for all permitted twists and cancels the
corresponding valuation contributions in the conjugate norm bound.
Proposition~\ref{prop:translated-norm-and-index} applies it to the
same translated maps as Proposition~\ref{prop:marked-orbital-span}.

Choose a basis of the selected span from the generators of
Proposition~\ref{prop:marked-upper-estimates}:
\[
 y=(P_{g_i}\phi_i)_{i=1}^n,\qquad g_i\in t,\quad\phi_i\in\mathcal S.
\]
The untwisted norm bound and Hadamard's inequality give
the covolume bound at every complex embedding. For the index, the
clearing matrices are combined by translate. Using
\(d_X\le2\dim S\) and the bound on \(|t|\dim S\), we obtain
\[
 \operatorname{Cov}(y)\le n(A-m\mathcal R+L),\qquad
 \operatorname{Ind}(y)\le DI_0 .
\]
In the index bound the matrix at a coefficient place is chosen
before selecting the twist, as required in
Section~\ref{sec:gram-product-formula}. The basis \(y\) is fixed
before any coefficient place or twist is chosen.

\subsection{Part IV. Selmer bounds and trace congruences}
\label{sec:outline-congruences}

\sectionopening{In this subsection, we explain how Part~\ref{part:congruences}
gives the Selmer and norm conditions for the common twist of
Section~\ref{sec:common-critical-twist} and the trace comparison
used there.}

The original Hecke eigensystems give the Galois representations in
Section~\ref{sec:cofinite-spherical-galois}, with local lengths estimated
in Section~\ref{sec:main-row-budgets}. Lemma~\ref{lem:selmer-relations}
bounds the increase in normalized length when the auxiliary local conditions are removed.
Let \(P_{j_0}\) be a minor attaining the minimum in
Lemma~\ref{lem:sharp-selmer} at a test point. At any new integral
specialization \(x\), the remaining normalized length satisfies
\[
 \lambda(C(x))=\min_j v(P_j(x))\le v(P_{j_0}(x)).
\]

For a coefficient place \(\kappa=(\ell,\iota)\),
Section~\ref{sec:simultaneous-choice-order} fixes the original Selmer
data and norm systems, their truncation depths, and the bound on the
number of auxiliary primes before choosing the auxiliary exponent.
Lemma~\ref{lem:common-torsion-specialization} gives an exponent that works
for the entire list of polynomial tests and their prescribed powers.
The auxiliary primes and the polynomials are then chosen. One torsion
tuple \((\zeta_w)_w\) controls the valuations of every test at
\((\zeta_w^j-1)_w\) for all prescribed powers \(j\).
Section~\ref{sec:simultaneous-choice-order} shows that these powers
have the same exact auxiliary support, and
Section~\ref{sec:common-critical-twist} applies the construction away
from \(\ell MN\) to obtain \(\xi_\kappa\). The line and rank-two norm formulas in
Sections~\ref{sec:marked-norm-line} and~\ref{sec:marked-norm-determinant}
apply to the signed systems at the respective ranks.

For the trace estimate,
Section~\ref{sec:relative-crystalline-colength} uses
Appendices~\ref{sec:tame-cup-appendix} and~\ref{sec:crystalline-colength-appendix}
on the original local class and its Tate-dual pairings.
For the selected twist, Section~\ref{sec:triangle-selection} fixes the
ordered list of Kummer tests before the trace congruence depth \(\nu\).
The original Hecke systems determine a sufficient \(\nu\) in
Section~\ref{sec:top-coefficient-clearing}. At that depth one chooses
the primes at which to raise the level and forms the trace algebra.
These primes are additional to the support \(Q\) of the twist.
The scalar-extension argument of Section~\ref{sec:common-critical-twist}
carries the normalized Selmer length bound to the common coefficient DVR
used for the raised systems.
Section~\ref{sec:marked-ribet-trace-determinant} constructs one
trace multiplier for the raised systems. Its highest squarefree
coefficient gives the clearing operator on integral tests orthogonal
to every false-lift space \(F_w\), as in
Proposition~\ref{prop:clearing-on-original-tests}.

\subsection{Part V. Periods and the lower determinant estimate}
\label{sec:outline-lower}

\sectionopening{In this subsection, we explain how Part~\ref{part:lower}
bounds the determinant ratio and completes the fixed basis \(y\) for the
product formula of Section~\ref{sec:gram-product-formula}.}

Section~\ref{sec:original-comparison-tests} defines the operator on
the original class spaces. Sections~\ref{sec:normalized-period-exchange}
and~\ref{sec:gluing-three-exchanges} match its periods, including their
measure factors. Sections~\ref{sec:period-reproduction}
and~\ref{sec:common-period-injectivity} establish the reproduction
and injectivity used to compress the operator in
Section~\ref{sec:original-compression-bounds}.
With the arithmetic estimates of Part~\ref{part:congruences},
Section~\ref{sec:common-critical-twist} uses the same \(\xi_\kappa\)
for the necessary norm and Selmer tests at each coefficient place.

The first-arrow Gram identity of Section~\ref{sec:marked-first-arrow-rallis}
starts the injectivity argument of Section~\ref{sec:marked-chain-composition}.
The square identities \eqref{eq:chain-gram-first-comparison}--\eqref{eq:chain-gram-propagation} prove injectivity before division
by the real period factors. Proposition~\ref{prop:chain-determinant-ratio}
computes the chain ratio from the single-lift ratios and the triangle
factors. Proposition~\ref{prop:chain-determinant-height} bounds its height.
Using the deep periods of Section~\ref{sec:deeper-periods},
Proposition~\ref{prop:marked-completion-vectors} supplies a spanning set
from which to choose the \(s=D-n\) additional vectors.
In the notation of
Section~\ref{sec:notation-determinants},
\[
 j_Z\le D(b+L-A),\qquad j_\gamma\le b,\qquad
 b_{\rm short}=2x_1^2b^2,\qquad s\le4D/b^2 .
\]
Here \(j_Z\) bounds the height of \(Z_1/Z_{\xi_\kappa}\),
\(j_\gamma\) bounds the height of
\((\gamma_{\xi_\kappa}\overline{\gamma_{\xi_\kappa}})^{-1}\),
and \(b_{\rm short}\) bounds the logarithmic squared norms of the
added vectors after the untwisted lift.

Let \(w\) be the completed basis. The matrices at \(\kappa\) and
\(\bar\kappa\) clear the original \(y\) in the same lift
\(\Theta_{\xi_\kappa}\); the additional vectors use the common scalar
\(\gamma_{\xi_\kappa}\). The two integral families give the mixed
Gram bound for \(G_{\xi_\kappa}\) in
Section~\ref{sec:gram-product-formula}. Since
\(G_\xi=Z_\xi\det\operatorname{Gram}(w)\), the ratio \(Z_1/Z_{\xi_\kappa}\)
transfers the bound to \(G_1\). At infinity, exterior-power
Cauchy--Schwarz bounds \(|\sigma G_1|\) by the product of the
exterior norms of the untwisted families at \(\sigma\) and
\(\mathrm{conj}\circ\sigma\circ\mathrm{conj}\).
In each family project the added vectors orthogonally off the span
of the first \(n\) vectors and apply Hadamard's inequality to the
projected vectors. If \(\operatorname{Cov}(y)\le c\), this gives
\(|\sigma G_1|\le e^{c+sb_{\rm short}}\).
With \(\operatorname{Ind}(y)\le\delta\), the product formula gives
\[
 0\le c+2\delta+s(b_{\rm short}+j_\gamma)+j_Z .
\]
Section~\ref{sec:marked-determinant-assembly} uses
\(s(b_{\rm short}+j_\gamma)\le Db\) and \(b\le L\) to obtain
\(D(A-3L)\le c+2\delta\). Substituting the bounds of
Section~\ref{sec:outline-upper} and using \(n\le D\) and \(A+L\ge0\)
gives
\[
 nm\mathcal R\le (n-D)(A+L)+D(4L+2I_0)
               \le D(4L+2I_0).
\]
For large \(x\), \(n\ge D/2\), \(I_0\le30L\), and \(B\ge128\).
This is the cancellation in Proposition~\ref{prop:cancel}, giving
\(m\mathcal R\le8L+4I_0\le faB^5\).

\subsection{Part VI. The prime remainder and the analytic conclusion}
\label{sec:outline-analytic}

\sectionopening{In this subsection, we explain how Part~\ref{part:analytic}
uses Proposition~\ref{prop:cancel} to obtain the one-sided bound in
Section~\ref{sec:prime-remainder} and apply
Section~\ref{sec:criterion} to Theorem~\ref{thm:rh}.}

Substitute \(m\mathcal R\le faB^5\) into the identity of
Section~\ref{sec:joint}. From \(u/v\le B\) and \(f=\varphi(q_0)u\),
\[
 R_{d,q_0}(x)\le
 \frac{\varphi(q_0)B^6}{m}
 +|R_{d,q_0}(x_1)|+B|R_{d,1}(x_1)|.
\]
The proof of Proposition~\ref{prop:real-prime-remainder} bounds both
remainders at \(x_1\) by the fixed-modulus prime number theorem.
The bounds \(m\ge\sqrt{x}\) and \(B\ll x^\epsilon\) give
\(R_{d,q_0}(x)\le C_{d,\epsilon}x^{-1/2+6\epsilon}\) at sufficiently
large integers. Integrating the \(O_{d,q_0}(x^{-1})\) derivative
bound between consecutive integers extends this estimate to real
\(x\).

Now take a proposed zero \(\rho\) with \(\Re\rho>1/2\), and choose
\(1/2<\beta<\min(1,\Re\rho)\) and \(H_0>|\Im\rho|\).
Proposition~\ref{prop:zero-free-auxiliary-twist} uses a truncated Mellin integral of the
M\"obius-weighted theta series to select a prime \(d\).
All prescribed quadratic twists are zero-free on
\(\beta\le\Re s\le1\), \(|\Im s|\le H_0\).
Fix this \(d\), choose \(6\epsilon<\beta-1/2\), and then let \(x\)
grow in the estimate above. Absorbing the constant gives
\[
 h(x)=x^{\beta-1}-R_{d,q_0}(x)\ge0
\]
for all sufficiently large real \(x\).
The real-abscissa argument of Lemma~\ref{lem:positive-mellin-criterion}
shows that the Mellin integral of \(h\) over that tail converges on
\(\Re s>\beta\). An untwisted zero in the rectangle with
\(\Re s>\beta\) would give a nonzero residue there. The principal
Dirichlet factor contains \(\zeta(s)\), with Euler factors nonvanishing
in this region, so \(\rho\) is excluded. Section~\ref{sec:prime-remainder}
applies the functional equation to complete the proof of
Theorem~\ref{thm:rh}.

\part{Arithmetic parameters and automorphic spaces}\label{part:parameters}

\section{Arithmetic parameters}\label{sec:datum}

\sectionopening{In this section, we fix the arithmetic parameters before choosing any
coefficient place. The selected embeddings separate the two weights in
Section~\ref{sec:joint}, where their multiplicities determine the two
prime sums.}

Fix \(q_0=18480\), a prime \(d\equiv9239\bmod q_0\),
and \(0<\epsilon<1/100\). The scale \(x\) is an integer.
For \(m\) the least power of \(2\) at least \(\sqrt x\),
\(r\) the least power of \(3\) at least \(x^5\), put
\[
 s=22\log_2 m,\quad Q=2^s,\quad
 L_0=3^{\lfloor\log_3 s\rfloor+4},\quad
 q_1=3L_0Qq_0,\quad R_{\rm prog}=(r+1-m)5r.
\]
Let \(E=K(\zeta_{q_1})\), where the quadratic field
\(K=\mathbb Q(\sqrt{-d})\) ramifies
at \(d\), whereas the cyclotomic field of conductor
\(q_1\) is unramified there. Thus \(K\) intersects it
in \(\mathbb Q\). By fixing one embedding of \(K\), the
infinite places of the compositum are indexed by
\((\mathbb Z/q_1)^\times\). The reduction map to
\((\mathbb Z/q_0)^\times\) has kernel of order \(3L_0Q\).

Write \(W=x^{\epsilon/6}\) and choose a fixed integer
\(n>66/\epsilon\). For large \(x\),
\[
 W\le Q\le W^n,\quad (2L_0)^n\le W,\quad
 3L_0n2^n\le W^3,\quad 2L_0(R_{\rm prog}+1)< Q.
\]
The last inequality follows from \(R_{\rm prog}=O(x^{10})\),
\(L_0=O(\log x)\) and \(Q\ge x^{11}\).
Take the largest power of \(2\), denoted \(H\),
with \(H^n\le Q/W\). Then \(H\le W\),
\(Q<2^nH^nW\), and \((2L_0H)^n\le Q\).
In the cube \(\{0,\ldots,H-1\}^n\) a sphere of
constant squared norm contains at least
\(H^n/(nH^2)\) points, since there are at most \(nH^2\)
norms. Read these points as digits in base \(2L_0H\),
giving a set \(S\subseteq[0,Q)\).
If \((a+b)e_2\equiv ae_1+be_3\bmod Q\) for \(e_j\in S\),
\(a,b>0\), and \(a+b\le2L_0\), both sides have digits
strictly below the base and lie below \(Q\).
They are equal digitwise. Strict convexity of the
squared norm on a line segment forces all three
vectors to coincide.

Put \(g=1+3L_0q_0\) and \(v=v_2(q_0)\ge2\).
The prime divisors of \(q_1\) are those of \(q_0\), so
\(g\) is a unit modulo \(q_1\).
For every positive \(h\),
\(v_2(g^h-1)=v+v_2(h)\), by factoring for odd \(h\)
and repeated difference of squares for even \(h\).
Thus \(g\) has order \(Q\) modulo \(2^{s+v}\).
The places \(T=\{-g^e\bmod q_1:e\in S\}\) are
distinct and have residue \(-1\bmod q_0\).
We prove that for any \(\tau_1,\tau_2,\tau_3\in T\),
any prime \(\ell\le R_{\rm prog}\) and \(0<i<j<L_0\), the two
congruences
\[
 \tau_2/\tau_1\equiv\pm\ell^i,\qquad
 \tau_3/\tau_1\equiv\pm\ell^j
 \pmod{(q_1)_{\ell'}}
\]
cannot both hold, where \((q_1)_{\ell'}\) is the prime-to-\(\ell\)
part of \(q_1\). Suppose both hold and write \(\tau_k=-g^{e_k}\)
with \(e_k\in S\).

For \(\ell=2\), squaring the first ratio gives
\(4^i=1\bmod 3L_0\), since every selected place
is \(-1\) there. Factoring successive cubes shows
the order of \(4\) modulo \(3L_0\) is \(L_0\),
a contradiction. For odd \(\ell\), raise the
two ratios to \(2j,2i\), respectively, and compare
their exponents of \(g\) modulo \(Q\). This gives
\[
 2j e_2\equiv 2(j-i)e_1+2i e_3\pmod Q.
\]
The equal-norm construction forces equality of
the exponents. The first squared ratio then gives
\(\ell^{2i}=1\bmod 2^{s+1}\). Factoring this difference
of powers gives
\[
 v_2(\ell^{2i}-1)
  =v_2(\ell-1)+v_2(\ell+1)+v_2(2i)-1 .
\]
Since \(\min(v_2(\ell-1),v_2(\ell+1))=1\), we obtain
\[
 Q\le 2^{v_2(\ell^{2i}-1)}
     \le (\ell+1)2i\le(R_{\rm prog}+1)2L_0<Q .
\]
This contradiction excludes the two ratios.

Finally
\(3L_0Q<3L_0 n2^n WH^2 |T|\le W^6|T|\).
For \(x_1=\lfloor e^W\rfloor\), take \(b\) to be
the least multiple of \(q_1x_1\) strictly greater
than \(e^{W^6}\). As \(\log(q_1x_1)=O(\log x)+O(W)\),
one has \(W^6<\log b\le W^6+1\) eventually.
Thus \(u/v\le B\) for \(u=3L_0Q\), \(v=|T|\) and \(B=\log b\).

\subsection{The marked primes and their generators}\label{sec:marked-level-prime-selection}

\sectionopening{In this subsection, we use Siegel--Walfisz to choose two principal-level primes with a
common ideal class and a third prime for the additional level
condition in Section~\ref{sec:ramified-source}. The generators also
fix the additive characters in Section~\ref{sec:seesaw-normalization}.}

Set \(q_2=(q_0d)^{s+6}\) and \(B=\log b\).
The preceding bounds give
\[
 \sqrt x\le m<2\sqrt x,\qquad x^5\le r<3x^5,\qquad
 s\le32\log x,\qquad W-1\le \log x_1\le W.
\]
In particular, eventually \(x^{10^6}\le x_1\),
\(x_1^{10^6}\le b\), and \(B^{100}\le x\).
One has \((\log x_1)^6\le B\) by the choice of \(b\).
The bound \(B^{100}\le x\) uses \(100\epsilon<1\).
Also \(\log B\to\infty\), so any fixed lower bound on
\(\log B\) depending on \(q_0,d\) can be imposed in the same cutoff.

\begin{proposition}[The three level primes]\label{prop:marked-level-primes}
Fix \(d,\epsilon\). For every sufficiently large integer \(x\), there
are distinct primes \(p_0,p_1,N\) satisfying
\[
 \begin{gathered}
 p_0\equiv p_1\equiv N\equiv1\pmod{q_2^2},\qquad
 b^{10}\le p_i\le b^{11}\quad(i=0,1),\\
 U\le\log N\le U+\sqrt B.
 \end{gathered}
\]
Here \(M=p_0p_1\), the weights \(\kappa_\tau\) are those of
Section~\ref{sec:notation-fields}, and
\[
 U=m\,f^{-1}\sum_\tau\log\kappa_\tau
   +(m-1)\log\!\left(\frac{M\operatorname{rd}(E)}{2\pi}\right)
   -\tfrac{15}{2}B .
\]
There are prime ideals \(\mathfrak p_i\mid p_i\) of \(K\) and
generators \(\alpha\in\mathcal O_K\), \(\pi_N\in\mathbb Z[i]\) with
\[
 (\alpha)=\mathfrak p_0\overline{\mathfrak p_1},\qquad
 \alpha\bar\alpha=p_0p_1,\qquad \pi_N\bar\pi_N=N .
\]
The chosen generator at \(M=p_0p_1\) is \(\pi_M=\bar\alpha\).
\end{proposition}

\begin{proof}

Since \(\log(q_2^2)=O_{q_0,d}(\log x)\), there is a fixed
\(A_{\rm SW}\) with \(q_2^2\le W^{A_{\rm SW}}\).
For any \(U\ge W\), apply the Siegel--Walfisz theorem
\cite[Corollary~11.21]{MV} to the prime-weighted count
\(\vartheta(\,\cdot\,;q_2^2,1)\) at \(2e^U\) and \(e^U\).
It gives
\[
 \vartheta(2e^U;q_2^2,1)-\vartheta(e^U;q_2^2,1)
 =\frac{e^U}{\varphi(q_2^2)}+
       O_{A_{\rm SW}}\!\left(e^U e^{-c\sqrt U}\right).
\]
Here \(q_2^2\le U^{A_{\rm SW}}\), and the relative error
is \(O_{A_{\rm SW}}(U^{A_{\rm SW}}e^{-c\sqrt U})\).
This tends uniformly to zero for \(U\ge W\) as \(x\to\infty\).
Thus there is a prime \(1\bmod q_2^2\) with logarithm in
\((U,U+\log 2]\subseteq[U,U+W]\).

Let \(h_K\) be the class number of \(K\).
For \(i=0,\ldots,h_K\), apply this result in
\([10B+2iW,10B+(2i+1)W]\). These intervals are disjoint and lie
in \([10B,11B]\) for large \(x\), since \(W/B\to0\).
The selected primes split in \(K\) because
their residue modulo \(d\) is \(1\).
Choose a prime ideal of \(K\) above each. Two
distinct primes \(p_0,p_1\) give ideals
\(\mathfrak p_0,\mathfrak p_1\) of the same class. In particular,
\[
 b^{10}\le p_i\le b^{11},\qquad p_i\le b p_{1-i}\quad(i=0,1).
\]
Since \(\mathfrak p_1\overline{\mathfrak p_1}=(p_1)\), the ideal
class of \(\mathfrak p_0\overline{\mathfrak p_1}\) is
\([\mathfrak p_0][\mathfrak p_1]^{-1}=1\).
Taking norms of this integral principal ideal gives
\(\alpha\bar\alpha=p_0p_1=M\) for any generator \(\alpha\).
Use \(\pi_M=\bar\alpha\) as the chosen generator, with \(\bar\pi_M=\alpha\).

Give each place \(\tau\in T\) weight \(\kappa_\tau=b\)
and each remaining infinite place weight
\(\kappa_\tau=xb/x_1\). These are integers in \([1,b]\).
Let \(f=[E:\mathbb Q]/2\), and set
\[
 U=m\,f^{-1}\sum_\tau\log\kappa_\tau
       +(m-1)\log\!\left(\frac{M\,\operatorname{rd}(E)}{2\pi}\right)
       -\tfrac{15}{2}B .
\]
Here \(\operatorname{rd}(E)\) is the absolute root
discriminant. Since \(K\subseteq\mathbb Q(\zeta_d)\),
the cyclotomic discriminant formula and discriminant
transitivity give
\(1\le\operatorname{rd}(E)\le dq_1\le b\) eventually.
With \(b^{20}\le M\le b^{22}\) this gives
\[
 19B\le \log(M\operatorname{rd}(E)/(2\pi))\le23B,
 \qquad mB\le U\le24mB .
\]
The second pair uses \(m\ge2\) and
\(0\le f^{-1}\sum_\tau\log\kappa_\tau\le B\).
Apply the interval of primes at this \(U\) to obtain
\(N\equiv1\bmod q_2^2\), with
\(\log N\in[U,U+\sqrt B]\), since \(W\le\sqrt B\). For large \(x\),
\[
 \log N\ge U\ge mB>11B\ge\max(\log p_0,\log p_1).
\]
As \(N\equiv1\bmod4\), it is a sum \(a_0^2+b_0^2\)
of two integer squares. The prescribed norm generator
is \(a_0+ib_0\in\mathcal O_E\), where \(i\in E\)
because \(4\mid q_1\).
The primes, their generators, and the weights are kept
in the same datum, denoted \(\mathcal D\).
This construction is for every sufficiently large integer
\(x\) with \(d,\epsilon\) fixed.
\end{proof}

\subsection{The different and the additive character scales}
\label{sec:different-additive-character-scales}

\sectionopening{In this subsection, we choose the different generator that fixes the scales in Section~\ref{sec:period-real-point}.}

For the additive character choose the marked skew generator
\(\delta_E\) of the different as follows. Since the two
fields have coprime discriminants,
\(\mathcal O_E=\mathcal O_K[\zeta_{q_1}]\): at each rational prime,
tensoring one local maximal order with the other unramified
order gives a product of maximal orders.
Put \(F_0=E^+\). At every rational prime, inertia
restricts trivially to at least one of the two factors
\(K\) and \(\mathbb Q(\zeta_{q_1})\). Complex conjugation
is nontrivial on both factors, so no finite inertia group
contains it. Hence \(E/F_0\) is unramified at every finite
place.

The equality \(f=[F_0:\mathbb Q]=\varphi(q_1)\) follows from
\([E:\mathbb Q]=2\varphi(q_1)\), and \(f\) is even since
\(q_1>2\). The relative different
over \(K\) is generated by \(\Phi_{q_1}'(\zeta_{q_1})\),
where \(\Phi_{q_1}\) is the cyclotomic polynomial.
In its product of root differences, write each other
primitive root as \(\zeta_{q_1}^{2a+1}\), since \(q_1\)
is even.

Multiplication of
\(\zeta_{q_1}-\zeta_{q_1}^{2a+1}\) by \(i\zeta_{q_1}^{-a-1}\) makes the
factor real. The product of these unit multiples, times
\(\sqrt{-d}\), is a skew generator of the absolute
different by transitivity. All its allowed root-of-unity
phases have the same archimedean moduli.
Put \(a=q_1/q_0\). Its prime divisors divide \(q_0\). A root of
unity has \(a\)-th power of order \(q_0\) exactly when its order
is \(q_1\), by taking valuations in the order of that power.
Consequently \(\Phi_{q_1}(X)=\Phi_{q_0}(X^a)\), and differentiation
gives
\[
 |\Phi_v(\delta_E)|
   =\sqrt d\,a\,\bigl|\Phi_{q_0}'\bigl(\Phi_v(\zeta_{q_1})^a\bigr)\bigr|
   \asymp_{d,q_0} q_1 .
\]
The derivative is nonzero at each of the finitely many primitive
\(q_0\)-th roots. Since \(x^{11}\le q_1=O_{q_0}(x^{11}\log x)\),
we have \(x^{10}\le|\Phi_v(\delta_E)|\le x^{12}\le b\) at every infinite
place for sufficiently large \(x\).
Since \(\log b>x^\epsilon\) and
\(b^{20}\le M\le b^{22}\), the real character scales
\(\kappa_v=M\Phi_v(\delta_E)/(2\pi i)\) satisfy
\(1\le|\kappa_v|\le b^{23}\) for large \(x\).
Here \(\Phi_v\) denotes the embedding, as distinct
from the cyclotomic polynomial. The interval of primes above
also gives \(N\le b^{25m}\).

\subsection{The splitting and level characters}
\label{sec:splitting-level-characters}

\sectionopening{In this subsection, we construct the characters used in Sections~\ref{sec:upper-chain-size}
and~\ref{sec:seesaw-normalization}, with their common finite and
archimedean normalizations.}

Put \(F=F_0\), \(q=q_1\), \(\zeta=\zeta_{q_1}\), and
\(\widehat O=\widehat{\mathcal O}_E\).

The roots of unity in \(E\) are precisely \(\mu_q\).
Indeed \(E\subset\mathbf Q(\zeta_{dq})\) by the quadratic
cyclotomic description of \(K\) of discriminant \(-d\).
If a root has order \(h\), then \(\varphi(\operatorname{lcm}(h,dq))
=\varphi(dq)\). Since \(4\mid dq\), any increase in this
modulus strictly increases its totient, so \(h\mid dq\).
The ramification index at \(d\) in \(E\) is \(2\), since
the cyclotomic field of conductor \(q\) is unramified there.
As \(d-1>2\), \(E\) cannot contain \(\mathbf Q(\zeta_d)\).
Hence \(h\mid q\). Now set \(\eta=\zeta^{q/4}(\zeta-1)\).
The cyclotomic identities
\(\operatorname{N}_{E/K}(\zeta^{q/4})=1\) and
\(\operatorname{N}_{E/K}(\zeta-1)=\Phi_q(1)=1\) show that
\(\eta\) is a unit of relative norm one. The second identity
uses that \(q\) is divisible by both \(2\) and \(3\).
Direct conjugation gives \(\eta/\bar\eta=\zeta\). Thus every
root \(\xi\) in \(E\) can be written \(\xi=\delta/\bar\delta\)
with \(\delta\in\mathcal O_E^\times\) and
\(\prod_v\Phi_v(\delta)=1\), taking a power of \(\eta\).

At a finite place of residue characteristic different from \(3\),
conjugation is nontrivial on the reduction of a primitive third
root of unity. At a place above \(3\), use a primitive fourth
root. Reduction is injective on roots of unity of order prime to
the residue characteristic. Thus the inertia of the quadratic
extension \(E/E^+\) is trivial at every finite place. The norm on local units
is surjective at each finite place. For an inert place,
the residue-field norm is surjective and the map on the
successive principal-unit quotients is the residue trace.
Successive lifting and completeness therefore give the
unit norm surjectivity, including residue characteristic two.
For a split place use the norm \((x,y)\mapsto xy\).

Let \(\mathcal U=E_\infty^\times\widehat O^\times\) and
\(\mathcal R=E^\times\{y\bar y:y\in\mathbb A_E^\times\}\).
On \(\mathcal U\), put \(S(x)=\prod_v x_v/|x_v|\).
For \(x=a y\bar y\in\mathcal U\cap\mathcal R\), the finite
valuations of \(a\) are invariant under conjugation, since the
valuations of \(y\bar y\) are. Thus \(\bar a/a\) is a unit with
all archimedean moduli one. By Kronecker's theorem it is a
root of unity. Choose \(\delta\) as above with
\(\delta/\bar\delta=\bar a/a\), so \(A=a\delta\in F\).
The finite part of \(A y\bar y\) is a fixed integral unit
and is a norm at every finite place by unit norm
surjectivity. Hence \(A\) itself is everywhere a finite
local norm. Global Artin reciprocity for \(E/F\) \cite[Ch.~V, Theorem~5.3(a)]{MilneCFT} gives
\(\prod_{v\mid\infty}\operatorname{sgn}\Phi_v(A)=1\).
Since \(\prod_v\Phi_v(\delta)=1\) and \(y\bar y\) is positive
at infinity, it follows that \(S(x)=1\).

Accordingly \(S\) defines a character on \(\mathcal U\mathcal R\)
with value one on \(\mathcal R\). The quotient of the idele
group by \(\mathcal U\mathcal R\) is finite, as it is a quotient
of the ordinary ideal class group of \(E\). Extend this
character to the whole idele group one cyclic quotient at a
time, choosing the required roots in the circle. Because
\(\mathcal U\) is open and \(S\) is continuous, the extended
character \(\upsilon\) is continuous. It is a unitary Hecke
character, unramified at every finite place, with
\[
  \upsilon(\bar x)=\upsilon(x)^{-1},\qquad
  \upsilon_\infty((z_v)_v)=\prod_v z_v/|z_v|,
  \qquad
  \upsilon|_{\mathbb A_F^\times}=\chi_{E/F}.
\]
For the last identity, the restriction is trivial on
\(F^\times\operatorname{N}_{E/F}(\mathbb A_E^\times)\),
which has index two by global reciprocity \cite[Ch.~V, Theorem~5.3(b)]{MilneCFT}. The sign
at one real place is nontrivial. In particular the value of
\(\upsilon\) on the marked inert uniformizer is \(-1\):
one can compute it on a uniformizer of the fixed local
field, and any other uniformizer differs by a unit.

The finite values of \(\upsilon\) are algebraic. For a
finite idele \(x\), choose \(h>0\) such that the ideal of
\(x^h\) has a generator \(a\in E^\times\).
Then \(\upsilon(x)^h=\prod_v |\Phi_v(a)|/\Phi_v(a)\),
since the remaining finite idele is a unit everywhere.
The right side is algebraic. If a product of powers of
\(\upsilon\) and the idele norm has integral infinity exponents,
its finite component takes values in one number field. Indeed its
values on finite ideal-class representatives give
finitely many algebraic generators, and the values on
principal ideals are the corresponding monomials in
the conjugates of their generators, in the normal
closure of \(E\). These facts give the coefficient
fields for the algebraic twists of the cuspidal factors.

\subsection{The two old-level characters on the same torus}
\label{sec:marked-level-characters}

\sectionopening{In this subsection, we extend the level characters of
the norm-one torus for the weights from Section~\ref{sec:datum}.
Their local components enter the theta identities in
Section~\ref{sec:seesaw-normalization}.}

Let \(T_1=U(1)\) for \(E/F\), let \(T_{1,f}^0\) be its integral
finite compact, and let \(S_M\) be the original places
dividing \(\pi_M\), one from each level pair. Each
\(w\in S_M\) has residue cardinality \(p_i\) for one of
the two marked primes. Since \(q_2^2\mid p_i-1\), choose
a character \(a_w:k_w^\times\to\mathbb C^\times\)
of exact order \(q_2^2\) and put
\[
      \omega_w=a_w^{q_2}\quad (w\in S_M),
      \qquad \omega_w=1\quad (w\notin S_M).
\]
The residue characters here are read on the chosen member
of each split pair. The value on its conjugate member of
a norm-one idele is determined by the chosen coordinate.
Each \(\omega_w\) on \(S_M\) has exact order \(q_2\), and
kills all reductions of \(\mu_{q_1}\) since \(q_1\mid q_2\).

For the infinite place \(v\) with index \(\tau\), put
\(w_0(v)=\kappa_\tau+r^8\), where \(\kappa_\tau\)
is the integer weight \(b\) or \(xb/x_1\).
The two values \(b\) and \(xb/x_1\) of \(\kappa_\tau\) are multiples of \(q_1\) because \(q_1x_1\mid b\).
Also \(q_1\mid q_2\). For the primes different from \(3\)
this follows from the powers of \(q_0\) in
\(q_2\), and for \(3\) use \(\lfloor\log_3 s\rfloor\le s\).
On \(T_1(F_\infty)T_{1,f}^0\) use the continuous characters
\[
    u\longmapsto\prod_v u_v^{-w_0(v)},
       \qquad
    u\longmapsto \prod_{w\in S_M}\omega_w(\operatorname{red}_w u_w).
\]
The rational points in this subgroup are exactly the
integral norm-one units. They are \(\mu_{q_1}\):
conjugation makes all complex absolute values one, and
the root-of-unity calculation above applies. For
\(\gamma\in\mu_{q_1}\) the first formula has value
\[
          \prod_v\Phi_v(\gamma)^{-w_0(v)}
          =N_{E/K}(\gamma)^{-r^8}=1 .
\]
Here the embeddings \(\Phi_v\) are all those over the
fixed embedding of \(K\), and
\(N_{E/K}(\zeta)=\Phi_{q_1}(0)=1\).
The second formula is also one on these units by the
local order calculation.

Both characters therefore extend trivially on
\(T_1(F)\) to the subgroup \(T_1(F)T_1(F_\infty)T_{1,f}^0\)
of \(T_1(\mathbb A_F)\). Its quotient is finite. Indeed,
Hilbert 90 writes any norm-one finite idele as
\(x/\bar x\) for an \(E\)-idele \(x\). The preimage can
be taken integral and a unit wherever the given
idele is an integral unit: at a split pair take its
chosen component and \(1\); at an unramified nonsplit
place divide a local Hilbert 90 preimage by a
fixed-field uniformizer to the power of its valuation.
Thus the asserted quotient is an image of the ideal
class group via \(x\mapsto x/\bar x\).

Extending across each finite cyclic quotient by a
root in the unit circle gives continuous global
characters \(\chi_0,\chi_M\), respectively. They have
weight \(-w_0,0\) and tame parts \(1,\omega\) on the
original field and original compact. For any fixed
weight and tame part, the possible extensions form
a finite set by the same quotient calculation.

Their finite adelic values lie in a number field.
On representatives for the finite quotient, a fixed
power of each value is the product of a weight monomial
on a rational norm-one element and finite roots of
unity. This makes the finitely many representative
values algebraic. On all other finite ideles, the
additional factors are such monomials and roots
of unity from the fixed tame characters. The normal
closure of \(E\) and those finitely many algebraic
generators therefore give one coefficient field.

Use \(\upsilon_1=\upsilon|_{T_1(\mathbb A_F)}\) and
\(\Delta=2r^8\). For every \(j\) the fixed character
\[
      \mu_j^0=\chi_0(\upsilon_1^{-\Delta}\chi_M)^j
\]
has weight \(-(\kappa_\tau+(2j+1)r^8)\) at the infinite place indexed by \(\tau\)
and tame part \(\omega^j\). For \(1\le |e|\le 8m<q_2\),
\(\omega_w^e\) is nontrivial exactly on \(S_M\).
This proves the required old support for the single lifts,
both signs of the three exchanges, the shallow triangle
quotients and the reverse-grid products. These choices
are made after fixing the two level primes and their
marked members, and before any additional modulus,
coefficient embedding, or period test.
\section{The lattice comparison on a common automorphic family}\label{sec:joint}

\sectionopening{In this section, we translate the prime remainder of
Section~\ref{sec:criterion} into a statement about one family of
lifts. Hadamard's inequality combines the estimates of
Propositions~\ref{prop:marked-upper-estimates}
and~\ref{prop:marked-determinant}.}

Write \(a=xb\), \(B=\log b\), \(L=fa B^4\), and
\(I_0=10\log(1+2b^2)\,faB^3\).
For the remainder \(R_{d,q}\) of Section~\ref{sec:notation-prime-sums},
put \(v=|T|\), \(u=3L_0Q\), and
\[
 \mathcal R=av\bigl(R_{d,q_0}(x)-R_{d,q_0}(x_1)\bigr)
               +auR_{d,1}(x_1).
\]
The preceding construction supplies \(u/v\le B\) and
\(f=\varphi(q_0)u\). In fact \(u=|\Phi_a|\) for
\(\Phi_a=\{\tau:\tau\equiv1\bmod q_0\}\).

Write \(\chi_K(n)=(n/d)\), the quadratic character
of \(K\), and let \(\Lambda\) denote the von Mangoldt
function. For a variable \(Y\) put
\[
 S(Y,\tau)=\sum_{n\le a}\Lambda(n)(1-\chi_K(n))
          (Y/n-\kappa_{\langle-n\rangle\tau})_+ .
\]
The parameter \(\langle-n\rangle\) is the class of \(-n\) when
coprime to \(q_1\) and the identity otherwise.
When \(\tau\) ranges over \(\Phi_a\), the product parameter
is in \(T\) exactly \(v\) times if \(n\equiv1\bmod q_0\),
and never otherwise.

Indeed \(\Phi_a\) is the fibre of \(1\) over \(q_0\)
and \(T\) lies in the fibre of \(-1\).
The moduli \(q_0,q_1\) have the same prime divisors.
If \(n\equiv1\bmod q_0\), multiplication by \(-n\) is
a bijection between these two full fibres. Any other unit
class has disjoint image from \(T\), and a nonunit uses
the prescribed identity multiplier. Thus
\[
 \#\{\tau\in\Phi_a:\langle-n\rangle\tau\in T\}
                     =v\mathbf1_{n\equiv1\bmod q_0}.
\]
The weight is \(a/x_1\) off \(T\) and \(a/x\) on \(T\). Put
\(w_z(n)=(1/n-1/z)_+\). For every \(1\le n\le a\), the count above gives
\[
 \sum_{\tau\in\Phi_a}(a/n-\kappa_{\langle-n\rangle\tau})_+
 =au\,w_{x_1}(n)+av\,\mathbf1_{n\equiv1\bmod q_0}
                           \bigl(w_x(n)-w_{x_1}(n)\bigr).
\]
Since \(x,x_1\le a\), multiplying by \(\Lambda(n)(1-\chi_K(n))\)
and summing gives
\[
 \sum_{\tau\in\Phi_a} S(a,\tau)
   =\mathcal R +a\{u(\log x_1+c_{d,1})
                         +v(\log x-\log x_1)/\varphi(q_0)\},
\]
where \(c_{d,1}\) is the subtraction constant of the
modulus-one remainder. In the correction the constant
of the modulus-\(q_0\) remainder cancels. Since
\[
 \sum_\tau\log\kappa_\tau
      =f\log(a/x_1)-v\log(x/x_1),
\]
the term in braces times \(a\) is the common expected
value \(ua(\log a-f^{-1}\sum_\tau\log\kappa_\tau+c_{d,1})\).
This proves the identity relating the chain's total
remainder to the two progression sums.

For the main amount let \(k=r+1-m\), and set
\[
 \Omega=\frac{2\pi}{\operatorname{rd}(E)}
    \exp\!\left(\gamma_{\rm Euler}
                   -\frac{L'}{L}(1,\chi_K)\right),
 \qquad
 A=mk\sum_\tau\bigl(\log(\kappa_\tau!)
           +\kappa_\tau\log(M/\Omega)-S(\kappa_\tau,\tau)\bigr).
\]
It is nonnegative for large \(x\). Indeed
\(S(\kappa_\tau,\tau)\le 2\kappa_\tau\sum_{n\le a}\Lambda(n)/n
\le 5\kappa_\tau B\) eventually, by partial summation
from the prime number theorem and \(\log a\le 2B\).
The fixed \(d\) and \(\operatorname{rd}(E)\ge1\) give
\(\log(M/\Omega)\ge19B\) eventually, since \(M\ge b^{20}\).
Every summand is therefore nonnegative.

The spaces below are the ramified principal-level source \(S\)
and the good principal-level target \(V\) of the construction.
Write \(D=\dim_{\mathbb C}V>0\), as shown in
Section~\ref{sec:marked-span-proof}. A finite group \(G\) acts
on \(V\), and the comparison uses translates \(P_g\)
of one normalized Poincar\'e map \(P:S\to V\).
The family of lifts \(\Theta_\xi\) and the
integral lattices at each coefficient place are on this
same \(V\). The trivial twist has symbol \(1\).

For a tuple \(y\) in \(V\), write
\[
 \operatorname{Cov}(y)\le c
 \quad\Longleftrightarrow\quad
 \det\operatorname{Gram}(\sigma\Theta_1 y)\le e^c
 \quad(\sigma\in\operatorname{Aut}(\mathbb C)).
\]
Here \(\sigma\) acts on the coordinates, and the Gram matrix
uses the rational class pairing.

Write \(\operatorname{Ind}(y)\le\delta\) if there are
\(a_\ell\ge0\), independent of the choice of embedding over
\(\ell\), such that
\[
 \sum_{\ell\in U}a_\ell\log\ell\le\delta
 \quad\text{for every finite set of primes }U.
\]
More precisely, at each \(\kappa\mid\ell\) there is an
\(n\times n\) matrix \(U_\kappa\) over the coefficient valuation
ring such that
\[
 v_\kappa(\det U_\kappa)\le a_\ell,\qquad
 (\Theta_\xi y)U_\kappa\text{ has integral columns at }\kappa
 \quad\text{for every allowed }\xi\text{ at }\ell .
\]
Here \(v_\kappa(\ell)=1\), the entries of \(U_\kappa\) lie in
\(\mathcal O_\kappa=\{u\in\mathbb C:v_\kappa(u)\ge0\}\),
and the columns of \(\Theta_\xi y\) are the images of the ordered tuple.

\begin{proposition}[Short images and span for the chosen arithmetic data]
\label{prop:marked-upper-estimates}
Fix \(d,\epsilon\). For every sufficiently large integer \(x\),
there exists a set \(\mathcal S\subset S\) of integral forms with
\[
 \operatorname{span}\mathcal S=S,\qquad
 \|\sigma\Theta_1P_g\phi\|^2\le e^{A-m\mathcal R+L}
 \quad(\phi\in\mathcal S,\ g\in G,\ \sigma\in\operatorname{Aut}(\mathbb C)).
\]
For each \(t\subseteq G\) and every independent tuple \(y\)
of images of everywhere integral forms under \(P_g\), \(g\in t\),
\[
 \operatorname{Ind}(y)\le2|t|\dim(S)\,faB^3.
\]
Finally, one can choose \(t\subseteq G\) such that
\[
 |t|\dim S\le5D\log(1+2b^2),\qquad
 \dim\sum_{g\in t}P_g(S)\ge(1-4/b^2)D .
\]
\end{proposition}

\begin{proof}
Proposition~\ref{prop:translated-norm-and-index} gives the two
bounds for \(P_g=c_B U_g\), with the common rational factor
\(c_B>0\) of Proposition~\ref{prop:shortness-normalization}.
Since \(P_g(S)=U_g(S)\) for each \(g\), the set of translates
in Proposition~\ref{prop:marked-orbital-span} gives the stated
dimension bound for these same maps.
\end{proof}

\begin{proposition}[Determinant estimate for the chosen arithmetic data]
\label{prop:marked-determinant}
Fix \(d,\epsilon\). At every sufficiently large integer \(x\)
the marked comparison lifts are injective. For every independent
tuple \(y\in V^n\),
\[
 \left.
 \begin{gathered}
  n\ge(1-4/b^2)D,\qquad
  \operatorname{Cov}(y)\le c,\qquad \operatorname{Ind}(y)\le\delta
 \end{gathered}
 \ \right\}\quad\Longrightarrow\quad D(A-3L)\le c+2\delta.
\]
\end{proposition}
The proof is in Section~\ref{sec:marked-determinant-assembly}.

\begin{proposition}[Cancellation of the main covolume term]\label{prop:cancel}
\(m\mathcal R\le faB^5\) for sufficiently large \(x\).
\end{proposition}
\begin{proof}
Choose \(t\) and the integral generating set \(\mathcal S\) from
Proposition~\ref{prop:marked-upper-estimates}. Linearity gives
\[
 \operatorname{span}\bigcup_{g\in t}P_g(\mathcal S)
     =\sum_{g\in t}P_g(S).
\]
Extract a basis \(y_i=P_{g_i}\phi_i\) from this union and fix one
such pair \((g_i,\phi_i)\) for each \(i\). Its cardinality satisfies
\((1-4/b^2)D\le n\le D\). The bound on every \(\sigma\Theta_1y_i\)
holds for this one basis, so Hadamard gives
\(\operatorname{Cov}(y)\le n(A-m\mathcal R+L)\).
The integral preimages in their chosen translates give
\[
 \operatorname{Ind}(y)\le2|t|\dim(S)\,faB^3
     \le 10D\log(1+2b^2)faB^3=DI_0 .
\]
Proposition~\ref{prop:marked-determinant} and \(n\le D\) give
\[
 nm\mathcal R
 \le (n-D)(A+L)+D(4L+2I_0)\le D(4L+2I_0).
\]
For \(b\ge3\) and \(B\ge128\),
\[
 n\ge (1-4/b^2)D\ge D/2,\qquad
 I_0=10faB^3\log(1+2b^2)\le 30L.
\]
Hence \(m\mathcal R\le 8L+4I_0\le 128L\le faB^5\).
\end{proof}

\section{The ramified source at the prescribed level}
\label{sec:ramified-source}

\sectionopening{In this section, the additional level condition singles out a subspace of the full
definite automorphic source. We identify its integral coordinates
before using it in the pointwise estimate of
Section~\ref{sec:upper-chain-size} and the dimension argument of
Section~\ref{sec:marked-span-proof}.}

In the definite source of rank \(k\), write \(K_M\) for
the integral principal level at the primes dividing
\(\bar\alpha\). Write \(J_H\) for its subgroup on which
the last covector of a matrix reduces to the last covector of the
identity at the primes dividing the prescribed generator
\(\pi_N=a_0+ib_0\). The source space \(X\) consists of the
forms at \(J_H\) with the fixed finite-dimensional
coefficient module. These level descriptions specify
the source used in the comparison.

The primes \(p_0,p_1,N\) are \(1\bmod q_2^2\), and \(q_1\)
and \(d\) divide \(q_2^2\), by the definitions of \(s,L_0,q_1\).
Thus the three primes split completely in \(E\).
In \(K\) the two choices are fixed by
\[
 (\pi_M)=(\bar\alpha)=\overline{\mathfrak p_0}\,\mathfrak p_1.
\]
Thus the chosen prime over \(p_0\) is \(\overline{\mathfrak p_0}\)
and the one over \(p_1\) is \(\mathfrak p_1\). Over each \(p_i\)
this gives \(f\) chosen primes of \(E\), each of norm \(p_i\). At \(N\), the divisor of \(\pi_N\) chooses
one of the two primes of \(\mathbb Q(i)\) above \(N\).
It gives \(f\) distinct primes of \(E\), one from each
complex conjugate pair, all of norm \(N\).

\begin{lemma}[Trivial stabilizers at the prescribed level]\label{lem:marked-source-freeness}
Let \(H\) be a totally definite unitary group of rank \(h\) over \(F_0\).
Let \(p\) be one of the two odd level primes
\(p_0^{\rm lev},p_1^{\rm lev}\). Suppose the compact open level at a
marked split place above \(p\) is contained in the principal
congruence subgroup of \(\mathrm{GL}_h(\mathbb Z_p)\).
Every finite class has
trivial rational stabilizer. In particular this applies to the
rank-\(k\) source at every level contained in \(K_M\).
\end{lemma}

\begin{proof}
For a finite representative \(g\) and its level \(J\), the group
\(H(F_0)\cap gJg^{-1}\) is finite: its diagonal image is closed and
discrete in the adeles and is contained in the compact set
\(H(F_{0,\infty})\times gJg^{-1}\). At the chosen place it embeds,
after conjugation, in \(1+p M_h(\mathbb Z_{p})\), since the place
has degree one over \(\mathbb Q_{p}\). This last group is torsion-free.
Indeed for \(u=1+p^a A\), with \(a\ge1\) and
\(A\not\equiv0\bmod p\), the binomial expansion gives
\[
 u^s\equiv1+s p^a A\pmod {p^{a+1}}\quad(p\nmid s),
 \qquad
 u^{p}\equiv1+p^{a+1}A\pmod {p^{a+2}} .
\]
The second congruence uses that \(p\) is odd. Iterating excludes
every positive finite order.\end{proof}

\begin{proposition}[Dimension of the ramified source]\label{prop:ramified-source-codimension}
For the ramified subspace \(S\subseteq X\) for the chosen arithmetic data,
\[
 \dim(X/S)\le\frac{f}{N-1}\dim X\le b^{-8}\dim X,
 \qquad
 \dim X\le 2\dim S .
\]
\end{proposition}

\begin{proof}

For a prime \(w\mid\pi_N\), take a local unit at \(w\)
lifting a generator of the residue units, form the idele
\(a_w\) with all other components one, and put
\(z_w=a_w/\bar a_w\). Its scalar matrix lies in \(K_M\),
since it is supported at \(w,\bar w\) and \(N\nmid M\).
The local condition on the last covector at \(w\) says
\(z_w^j\in J_H\) exactly when \(N-1\) divides \(j\);
all other conditions on the last covectors hold because \(\bar w\)
does not divide \(\pi_N\).

Put \(K'=\langle J_H,z_w:w\mid\pi_N\rangle\subseteq K_M\).
The \(f\) pairs \(\{w,\bar w\}\) are disjoint. Testing the last covector
at each \(w\) therefore gives
\[
 \prod_{w\mid\pi_N}z_w^{j_w}\in J_H
 \quad\Longleftrightarrow\quad
 j_w\equiv0\pmod{N-1}\quad(w\mid\pi_N),\qquad
 K'/J_H\simeq(\mathbb F_N^\times)^f .
\]
Centrality makes \(J_H\) normal in \(K'\).
Lemma~\ref{lem:marked-source-freeness} gives trivial rational
stabilizers at \(K'\), so \(K'/J_H\) acts simply transitively on
the \(J_H\)-classes over each \(K'\)-class. Transporting one
coefficient fibre by this action identifies the values over that
class with copies of the regular representation. Thus every character
of \(K'/J_H\) occurs in \(X\) with multiplicity \(\dim X/(N-1)^f\).
The ramified source is the intersection of the kernels of the averages
\[
 A_w=\frac{1}{N-1}\sum_{j=0}^{N-2}R_H(z_w)^j .
\]
On a joint character space, \(A_w\) acts as one when the
\(w\)-component is trivial and as zero otherwise. Consequently
\[
 \dim S=\left(1-\frac1{N-1}\right)^f\dim X,\qquad
 \dim(X/S)\le\frac{f}{N-1}\dim X\le b^{-8}\dim X .
\]
Indeed \(f\le q_1\le b\) for large \(x\), and the
interval of primes for \(N\) and the definition of its center
give \(\log N\ge(19(m-1)-15/2)\log b\),
so \(N-1\ge b^9\). In particular
\(\dim X\le2\dim S\).
\end{proof}

\section{Normalization and bounds for the theta images}
\label{sec:short-normalization}

\sectionopening{In this section, we express the local divisibility estimates as bounds on the change of
integral lattice. Summing their logarithms recovers the prime sum in
Section~\ref{sec:joint}, which cancels the corresponding part of the
archimedean bound in Section~\ref{sec:upper-chain-size}.}

The short-image estimate of Proposition~\ref{prop:marked-upper-estimates} is
reduced to archimedean estimates for the unscaled images
and local gauge estimates with prime-dependent savings.
For a prime \(p\) put
\[
 S_p(Y,\tau)=\frac12\sum_{e\ge1}
      (1-\chi_K(p^e))(Y/p^e-\kappa_{\langle-p^e\rangle\tau})_+,
 \qquad
 g_p=m\left(\sum_{\tau\in\Phi_a}S_p(a,\tau)
                 +k\sum_\tau S_p(\kappa_\tau,\tau)\right).
\]
All sums here are finite because the weights are positive.
The factor \(\tfrac12(1-\chi_K(p^e))\) selects the odd
exponents at an inert prime, is \(\tfrac12\) at a ramified
prime, and vanishes at a split prime. Also \(S_p=0\)
for the indicated arguments when \(p\ge x_1\),
because every weight is at least \(a/x_1\).
Write \(E_0=faB^3\) and let \(F\) consist of the nonsplit
primes below \(x_1\), together with \(N\).
Grouping the von Mangoldt sum by prime powers gives
\[
 2\sum_{p\in F}g_p\log p
  =m\sum_{\tau\in\Phi_a}S(a,\tau)
           +mk\sum_\tau S(\kappa_\tau,\tau).
\]
In particular \(A-m\mathcal R+2\sum_{p\in F}g_p\log p\)
equals the sum of the archimedean jet terms in \(A\)
plus \(m\) times the expected value of \(\sum_{\tau\in\Phi_a}S(a,\tau)\)
from Section~\ref{sec:joint}.

\subsection{Bounds for the local denominators}\label{sec:local-denominator-sum}

\sectionopening{In this subsection, we bound the total logarithmic contribution of the local estimates in
Section~\ref{sec:short-normalization}. The exceptional congruence
classes and the prime \(N\) are treated separately because their local
estimates differ.}

For these data, define the local error bound by
\[
 e_p=
 \begin{cases}
  \displaystyle\frac{2faB^2}{p}\,c_p,
       &p<x_1\ \text{nonsplit in }K,\\
  2mfb,&p=N,\\
  0,&\text{otherwise},
 \end{cases}
 \qquad
 c_p=\begin{cases}
 m,&p\equiv\pm1\bmod m,\\
 1,&\text{otherwise}.
 \end{cases}
\]
\begin{lemma}[Total local denominator bound]\label{lem:total-local-denominators}
For fixed \(d,\epsilon\) and all sufficiently large \(x\),
\[
 \sum_p e_p\log p\le E_0=faB^3 .
\]
\end{lemma}

\begin{proof}
Put \(\ell_1=\log x_1\). Since \(\log N\ge mB>W\) for large \(x\),
the two nonzero cases defining \(e_p\) are disjoint.
For \(p=mc\pm1\) with \(c\ge1\), one has \(m/p\le2/c\).
Consequently
\[
 \sum_p e_p\log p
 \le 2faB^2\,\ell_1
         \left(\sum_{j\le x_1}\frac1j+
                   2\sum_{\pm}\sum_{c\le x_1}\frac1c\right)
                   +2mfb\log N
 \le 10faB^2\,\ell_1(1+\ell_1)+2mfb\log N.
\]
With \(\ell_1\le W\), \(B>W^6\), \(m^2<4x\), and
\(\log N=O(mB)\), this gives
\[
 \frac{1}{E_0}\sum_p e_p\log p
   \ll \frac{\ell_1(1+\ell_1)}{B}+\frac{m^2}{xB^2}=o(1).\qedhere
\]
\end{proof}

\subsection{Counting terminal double cosets}\label{sec:terminal-classes}

\sectionopening{In this subsection, we bound the number of terminal double cosets by counting definite
Hermitian lattices and refining their classes at the specified level.
This controls the class sum in Section~\ref{sec:upper-chain-size}.}

Let \(n_{\rm t}\) be the terminal definite rank, and let
\(H\) be the unitary group of the standard positive Hermitian
space \(E^{n_{\rm t}}\). Write \(K_{\rm int}\subset H(\mathbb A_f)\)
for the stabilizer of the standard integral lattice at all
finite places.

\begin{lemma}[Terminal class count]\label{lem:terminal-class-count}
For the trivial twist, let \(h_{\rm term}\) be the number of
double classes at any of the definite upper stages \(X_j\) or
at the definite terminal stage \(Y_m\), with its prescribed level.
For fixed \(d,\epsilon\) and sufficiently large \(x\), uniformly
in the stage,
\[
 \log h_{\rm term}=O(x^{52}),\qquad
 \log h_{\rm term}+4\log|G|\le x^{99}.
\]
\end{lemma}

\begin{proof}
We first count classes at \(K_{\rm int}\).
Write \(d_E=[E:\mathbb Q]\), \(\Delta_E=|\operatorname{disc}(E)|\),
and \(u=d_E n_{\rm t}\). Each class gives an integral lattice
\(\Lambda\) obtained by intersecting a finite adelic translate
of the standard integral lattice with \(E^{n_{\rm t}}\).
It has integral Hermitian pairings and is locally isometric
to the standard lattice. An isometry between such lattices
over \(E\) therefore identifies their double classes.

Use the Euclidean norm squared given by
\(\operatorname{Tr}_{E/\mathbb Q}h(v,v)\), where \(h\)
is the Hermitian form. The determinant of the integral trace
pairing on \(\Lambda\) is \(\Delta_E^{n_{\rm t}}\):
on the standard lattice use an integral basis of \(E\) in each
coordinate, with conjugation changing the trace determinant
only by a sign. Local isometry gives the same determinant
valuation at every rational prime, and positivity fixes the
determinant.

Thus the covolume is \(\Delta_E^{n_{\rm t}/2}\).
Every nonzero lattice vector has length at least one, by
positivity and integrality of its squared length.
Minkowski's second theorem \cite[Ch.~VIII, \S4.3, Theorem~V]{Cassels}
and the cube of side \(2/\sqrt u\) in the Euclidean unit ball
give, for the last successive minimum,
\[
                   \lambda_u\le u^{u/2}\Delta_E^{n_{\rm t}/2}.
\]
Choose \(u\) independent lattice vectors of length at most
\(2\lambda_u\). They span \(E^{n_{\rm t}}\) over \(E\), so
\(n_{\rm t}\) of them form an \(E\)-basis \(v_1,\ldots,v_{n_{\rm t}}\).

Let \(T=(h(v_i,v_j))\), with the convention that the second
variable is linear. Its entries are algebraic integers,
and their absolute values at all embeddings are at most
\(H_0=4u^u\Delta_E^{n_{\rm t}}\), by Cauchy--Schwarz at
each embedding. To count these entries, note that for distinct
algebraic integers in \(E\), their difference has at least one
embedding of absolute value at least one, by taking its norm.
The vectors of their real and imaginary parts at one place from
each complex conjugate pair therefore have sup-norm separation
at least \(1/\sqrt2\). Subdivision of the box of side \(2H_0\)
into cubes of side \(1/2\) gives at most
\((4H_0+2)^{d_E}\) choices per entry.

For each fixed \(T\) identify the space over \(E\) via the
chosen basis. Let \(L\) be its \(\mathcal O_E\)-span.
We have \(L\subseteq\Lambda\subseteq L^\#\), where \(L^\#\)
is the Hermitian dual of \(L\), since \(\Lambda\) has integral
pairings. The quotient \(L^\#/L\) is isomorphic as an abelian
group to \(\mathcal O_E^{n_{\rm t}}/T\mathcal O_E^{n_{\rm t}}\),
by writing the pairings in this basis. It has order
\(\mathcal I=|\operatorname{N}_{E/\mathbb Q}\det T|\), at most
\((n_{\rm t}! H_0^{n_{\rm t}})^{d_E}\).

Every subgroup of this quotient has at most \(u\) generators,
since its inverse image in \(L^\#\) is a sublattice of rank
\(u\). There are at most \(\mathcal I^u\) choices for the
intermediate lattice, using ordered tuples with zero entries
allowed. These counts bound the number of classes because
two lattices with the same data are carried to one another
by an \(E\)-linear isometry sending the chosen bases to
one another. We obtain
\[
 \log |H_{\rm rat}\backslash H(\mathbb A_f)/K_{\rm int}|
     =O\bigl(u^2(1+\log H_0+\log n_{\rm t})\bigr).
\]
Here the left quotient is by the \(E\)-linear isometries
of the Hermitian space.

If the terminal level contains the principal congruence subgroup
of \(K_{\rm int}\) modulo \(MN\), its number of classes is at most
the preceding class count times \((MN)^{d_E n_{\rm t}^2}\).
Indeed one may refine each class by right cosets of the
principal congruence subgroup in \(K_{\rm int}\), whose index
is at most the number of matrices modulo \(MN\).

Write \(K(a)\) for the principal congruence subgroup of
\(K_{\rm int}\) at the ideal \((a)\), in the rank of the given stage.
On \(X_j\) the reduction is the identity at the chosen places
above \(M\), and the last covector is fixed modulo \(\pi_N\).
On \(Y_m\) at the trivial twist the only residue condition is
identity reduction at those chosen places above \(M\).
Thus the prescribed level \(K_{\rm stage}\) satisfies
\[
 K(MN)\subseteq K(\pi_M\pi_N)\subseteq K_{\rm stage},\qquad
 MN=(\pi_M\pi_N)\overline{(\pi_M\pi_N)}.
\]
The rank is at most
\(k+m(5r+1)=O(x^{11/2})\), and \(d_E=2f=O(x^{11}\log x)\).
In particular \(u=O(x^{17})\). The Hermitian field
\(E=\mathbb Q(\sqrt{-d},\zeta_{q_1})\) lies in
\(\mathbb Q(\zeta_{dq_1})\), so the tower discriminant formula
and the cyclotomic discriminant bound give
\(\operatorname{rd}(E)\le dq_1\). Hence
\(\log H_0=O(u\log x)\). Also \(\log(MN)=O(mB)\) and
\(B=O(x^\epsilon)\). The logarithm of the terminal class
count is consequently \(O(x^{52})\).
There are \(f\) marked places above each of \(p_0,p_1\).
The residue group \(G\) acting on the target is the product
of the corresponding groups \(\mathrm{GL}_r\), so
\(\log |G|\le fr^2\log M\).
It follows that \(\log h_{\rm term}+4\log|G|\le x^{99}\)
for all sufficiently large \(x\).
\end{proof}

\subsection{Projection onto the prescribed finite types}\label{sec:upper-good-projector}

\sectionopening{In this subsection, the central idempotent acts on every lift by the intertwining relation
of Section~\ref{sec:seesaw-normalization}. Its integral multiple
controls the valuations and archimedean norms of all translates, using
the class count of Section~\ref{sec:terminal-classes}.}

Let \(e_0\) be the central idempotent of the good part
in the complex group algebra of the finite group \(G\).
Let \(z\) be an automorphic form on \(U(Y_0)\) at the prescribed
principal level. Write \(\mathcal L_\xi z\) for the terminal
algebraic coefficient of \(L_{\xi,m-1}\cdots L_{\xi,0}z\),
where each theta integral includes its source index
\(A_{\xi,j}\) as in Section~\ref{sec:seesaw-normalization}.
\begin{lemma}[The integral finite-type projection]\label{lem:integral-finite-type-projection}
The coefficients of \(|G|e_0\) are algebraic integers, of absolute value
at most \(|G|\) at every complex embedding. For any \(g\in G\), replacing
\(\mathcal L_\xi z\) by \(\mathcal L_\xi(|G|e_0 g z)\) preserves the local
gauge bound \(p^{e_p-g_p}\). If the untwisted conjugate squared pointwise
norms of \(\mathcal L_1 z\) are at most \(e^{K_0}\), then the squared
terminal class norm after projection is at most \(e^{K_0+x^{99}}\).
\end{lemma}

\begin{proof}
The expansion of \(e_0\) as a sum of primitive
central idempotents gives
\[
       |G| e_0(t)=\sum_{\pi\ {\rm good}}\dim(\pi)\chi_\pi(t^{-1})
                    \qquad(t\in G).
\]
Each coefficient on the right is an algebraic integer
because the character values are sums of roots of unity.
At every complex embedding its absolute value is at most
\(\sum_{\pi\ {\rm good}}(\dim\pi)^2\le |G|\).

\smallskip
\indent\textit{Equivariance on the original chain.}
For \(s=(s_w)\in G\), choose at each stage an integral
finite lift \(k_j(s)\). Its residue at an old place \(w\)
is \(\operatorname{diag}(s_w,I)\) in the original order
of the blocks, and its residue at every twist place
is the identity. At the source \(k_0(s)\) acts by the
given residue action, since two lifts differ by a
principal-level element. Reduction is onto at these
split places, so these choices are possible at every
stage. At unmarked places their components can be the
identity.

Let \(i_j\) denote the inclusion of the \(j\)-th Hermitian space as the first block of its successor. The original
forward-arrow finite test at the chosen and twist
places is the indicator of \(i_j\).
The simultaneous source and target reductions \(a,b\)
of \(k_j(s),k_{j+1}(s)\) satisfy \(b i_j=i_j a\).
Thus the finite split Hom action \(X\mapsto b^{-1}Xa\)
fixes the prescribed support. The determinants are units,
and the two rank-twisted splitting characters leave
the factor \(\psi_{j,w}(\det b)/\psi_{j,w}(\det a)\)
on the indicator, where \(\psi_{j,w}\) is the
tame part of the arrow character. This factor is one
since both determinants are \(\det(s_w)\) at the old
places and one at the twist places. On the other
finite components the vacuum is fixed, and these
translations have no real component. The integrated
arrow datum is therefore fixed.

Change the source variable by \(k_j(s)\) in the
arrow integral, using the original quotient Haar.
It follows that translating the image under the lift by
\(k_{j+1}(s)\) gives the arrow applied to the source
translate by \(k_j(s)\). Iterate to the terminal space.
The algebraic coefficient realization commutes with
finite right translations, so the final formula is
\[
 \mathcal L_\xi(s z)(h)
        =(\mathcal L_\xi z)(h\,k_m(s)).
\]

With \(k_\xi(s)=k_m(s)\), expanding \(e_0\) gives
\[
 \bigl(\mathcal L_\xi(|G|e_0 g z)\bigr)(h)
    =\sum_{t\in G}|G|e_0(t)
             (\mathcal L_\xi z)(h\, k_\xi(tg)).
\]
Here \(k_\xi(tg)\) is the integral first-block lift
of \(tg\) and \(h\) is a finite adelic point in the
terminal space. In the gauged coordinates a right translate
by any such integral matrix preserves the gauge:
the change of coordinates and its inverse both preserve the
unit lattice. The ultrametric inequality therefore transfers
any bound \(p^{e_p-g_p}\) for \(\mathcal L_\xi z\) to
\(\mathcal L_\xi(|G|e_0 g z)\) with the same exponent.
The transfer uses the prescribed chain and holds for all
allowed twists and every translate. If the local estimate
is first given on a submodule of the full integral source,
intersect it with the ramified integral source. A matrix
clearing a tuple from the ramified source into the first
submodule still clears it into this intersection since
linear combinations preserve ramification.

The coefficient bound and the triangle inequality give
\[
 \|\sigma(\mathcal L_1(|G|e_0gz)(h))\|_{\rm W}^2
       \le |G|^4e^{K_0}.
\]
Summing with reciprocal stabilizer weights and applying
Lemma~\ref{lem:terminal-class-count} gives
\[
 h_{\rm term}|G|^4e^{K_0}\le e^{K_0+x^{99}}.\qedhere
\]
\end{proof}

\subsection{Pointwise estimates in the composition of lifts}
\label{sec:upper-chain-size}

\sectionopening{In this subsection, we estimate the upper lift by exploiting the additional level
condition of Section~\ref{sec:ramified-source}. The resulting
pointwise bound is combined with the class count of
Section~\ref{sec:terminal-classes} in the proof of
Proposition~\ref{prop:marked-upper-estimates}.}

\subsubsection{The sum of the part sizes}\label{sec:upper-part-size-sum}

\sectionopening{In this subsection, the level prime from Section~\ref{sec:datum}
supplies the term subtracted in the terminal estimate of
Section~\ref{sec:upper-terminal-norm}. We use the function \(J\) below to
sum the factorial contributions from the upper partitions.}

Write \(J(l)=\log(l!)+l\log(M/\Omega)\), put
\(\overline w=f^{-1}\sum_\tau\log\kappa_\tau\), and
write \(s_{\rm av}=a(\log a-\overline w+c_{d,1})\).
Set \(G_0=\log(M\operatorname{rd}(E)/(2\pi))\).
By the definition at modulus one,
\(c_{d,1}=L'/L(1,\chi_K)-\gamma_{\rm Euler}-1\), so
\(\log(M/\Omega)=G_0+1+c_{d,1}\).
The comparison of \(\sum_{j=1}^a\log j\) with
\(\int_1^a \log t\,dt+\log a\) gives
\[
 J(a)-s_{\rm av}\le a(\overline w+G_0)+1+\log a.
\]
The chosen prime satisfies
\(\log N\ge m\overline w+(m-1)G_0-\tfrac{15}{2}B\).
Consequently
\[
 m(J(a)-s_{\rm av})-a\log N
 \le a(G_0+\tfrac{15}{2}B)+m(1+\log a)
 \le 32aB
\]
eventually, since \(G_0\le23B\) and \(m(1+\log a)\le aB\).
Define the size of the principal parts by
\[
 S_{\rm main}=m\left(|\Phi_a|J(a)+k\sum_\tau J(\kappa_\tau)\right).
\]
For the step from \(X_j\) to \(X_{j+1}\), put \(n_j=k+j(5r+1)\)
and let \(m_{\tau,h}\) count the columns of height \(h\) in the
lift weight of Section~\ref{sec:marked-column-gain}. The first
\(n_j\) parts of the partition at the target are
\[
 \lambda_{j,\tau,i}=\sum_{i<h<n_{j+1}}m_{\tau,h}
       \qquad(0\le i<n_j).
\]
Thus a column of height \(n_j\), which contributes the determinant
at the source, occurs in every one of these parts. Set
\[
 S_j=\sum_{\tau\in\Phi}\sum_{0\le i<n_j}J(\lambda_{j,\tau,i})
 \qquad(0\le j<m),\qquad h_0=r^8 .
\]
\begin{lemma}[Factorial bounds for the upper composition]\label{lem:upper-factorial-sums}
For fixed \(d,\epsilon\) and sufficiently large \(x\),
\[
 \begin{aligned}
 S_{\rm main}-|\Phi_a|a\log N
  &\le A-m\mathcal R+2\sum_p g_p\log p+32faB,\\
 \sum_j S_j&\le S_{\rm main}+\tfrac12 E_0 .
 \end{aligned}
\]
\end{lemma}

\begin{proof}
By the prime-power identity in Section~\ref{sec:short-normalization},
\(A=mk\sum_\tau(J(\kappa_\tau)-S(\kappa_\tau,\tau))\) and
\(\mathcal R=\sum_{\tau\in\Phi_a}S(a,\tau)-|\Phi_a|s_{\rm av}\) give
\[
 \begin{aligned}
 A-m\mathcal R+2\sum_{p\in F}g_p\log p
   &=mk\sum_\tau J(\kappa_\tau)+m|\Phi_a|s_{\rm av},\\
 S_{\rm main}-|\Phi_a|a\log N
   &-\left(A-m\mathcal R+2\sum_{p\in F}g_p\log p\right)\\
   &=|\Phi_a|\bigl(m(J(a)-s_{\rm av})-a\log N\bigr)
     \le32faB .
 \end{aligned}
\]
The factor \(N^{-|\Phi_a|a}\) is the contribution of \(a_\tau\)
in the branching exponents \(a_\tau-mh_0\) of
Lemma~\ref{lem:terminal-branching-norm}.

The bounds of Section~\ref{sec:marked-column-gain} have the form
\[
 \lambda_{j,\tau,i}\le\mu_{\tau,i}+s_i,\qquad
 \mu_{\tau,i}=
 \begin{cases}
   a\mathbf1_{\Phi_a}(\tau),&i=0,\\
   \kappa_\tau,&1\le i<k,\\
   0,&i\ge k,
 \end{cases}
 \qquad s_i=h_0^2+(b+a/x_1)\mathbf1_{\{0\}}(i).
\]
For large \(x\), \(\mu_{\tau,i}+s_i\le a+h_0^2+b+a/x_1\le2a\).
Since \(M/\Omega>1\), the increment
\(J(l+1)-J(l)=\log(l+1)+\log(M/\Omega)\) is positive. For \(l+s\le2a\),
the choice of scales gives
\[
 J(l+s)-J(l)
 \le s\bigl(\log(2a+1)+\log(M/\Omega)\bigr)\le25sB .
\]
Indeed \(2a+1\le b^2\), \(\log M\le22B\), and
\(\log\operatorname{rd}(E)=O(\log x)=o(B)\).

At each step the principal lengths satisfy
\[
 \sum_{i=0}^{n_j-1}J(\mu_{\tau,i})
 =\mathbf1_{\Phi_a}(\tau)J(a)+(k-1)J(\kappa_\tau).
\]
Since \(J(\kappa_\tau)\ge0\), summing the increments over all
places and steps gives
\[
 \sum_j S_j
   \le S_{\rm main}+25mfB(b+a/x_1+n_mh_0^2)
   \le S_{\rm main}+\tfrac12 E_0 .
\]
Indeed \(x/x_1\to0\), \(n_mh_0^2\) is polynomially
bounded in \(x\), and \(b\) exceeds every fixed power of \(x\).
\end{proof}

\subsubsection{Integral generators of the ramified source}\label{sec:upper-integral-generators}

\sectionopening{In this subsection, we construct generators in the integral model of
Section~\ref{sec:ramified-source}. Their pointwise norms supply the
initial bound for the composition in Section~\ref{sec:upper-terminal-norm}.}

\begin{lemma}[Integral generators with bounded Weyl norm]\label{lem:ramified-short-generators}
Fix \(d,\epsilon\). For every sufficiently large \(x\) there is a set
\(\mathcal S\subseteq S\) of everywhere integral forms such that
\[
 \operatorname{span}(\mathcal S)=S,\qquad
 \sup_{\sigma,h}\|\sigma(\phi(h))\|_{\rm W}^2\le e^{E_0}
                    \quad(\phi\in\mathcal S).
\]
Here \(h\) ranges over \(U(X_0)(\mathbb A_{F_0,f})\) and
\(\sigma\) over \(\operatorname{Aut}(\mathbb C)\).
\end{lemma}

\begin{proof}
Put \(n_0=k\), \(D_0=q_1d\), where \(q_1d\) is in the
different of \(E/\mathbb Q\), and
\[
 C_0=6D_0(fn_0)^2,\qquad
 M_0=n_0f+\#\{\text{weight boxes in columns of height }<n_0\}.
\]
We use \(D_0\) here for a positive rational integer.
Throughout this section \(N\) still denotes the ramified
level prime. At every original source class \(g\), use
the lattice
\[
 L(g)=E^{n_0}\cap g\widehat{\mathcal O}_E^{\,n_0}.
\]
The finite unitary action and the standard definite
Hermitian form make \(L(g)\) Hermitian self-dual.
Here and below duality means integrality of the pairing
over \(\mathcal O_E\). The diagonal archimedean
embedding has Euclidean norm squared
\(\sum_{\tau}\|v_\tau\|^2\).
For \(0\ne v\in L(g)\), its Hermitian square
\(h(v,v)\) is a totally positive integer of \(F_0=E^+\).
The arithmetic--geometric mean inequality applied to
its conjugates gives \(\|v\|^2\ge f\ge1\).

The real inner product in these coordinates is half
the trace pairing. The Euclidean dual of
\(2D_0^{-1}L(g)\) is consequently the archimedean
image of \(D_0\mathfrak d_E^{-1}L(g)\), which is
contained in \(L(g)\). For the identification, a
real functional integral on a lattice is rational
on its rational span. By nondegeneracy of the
rational trace pairing it therefore has a rational
trace representative. Pairing with all the
\(\mathcal O_E\)-multiples of every lattice vector
puts the representative in the codifferent times the
Hermitian dual, proving the asserted equality.

For completeness a Euclidean lattice of dimension
\(h\) with shortest dual vector of length at least
\(1\) has covering radius at most \(h^2\).
Minkowski's convex body theorem \cite[Ch.~III, \S2.2, Theorem~II, p.~71]{Cassels}
applied to cubes inscribed in Euclidean balls gives
\(\lambda_1(L)\lambda_1(L^*)\le h\), since the
two covolumes multiply to \(1\). Choose a primitive
vector of length at most \(2h\) and project
orthogonally to its complement. The projected lattice
is discrete since the vector extends to a lattice
basis.

Its dual is \(L^*\) intersected with the
complement. Induction gives error at most \((h-1)^2\)
in the projected space, and rounding in the chosen
direction contributes at most \(h\). This proves the
radius bound (with the zero-dimensional case immediate).
The vectors of length at most three times the
covering radius span the whole real space: if their
span has a unit normal \(u\), a lattice vector within
radius \(r\) of \(2ru\) has norm at most \(3r\) and
has nonzero projection on \(u\).

Apply this argument to \(2D_0^{-1}L(g)\) with
\(h=2fn_0\), then multiply by \(D_0/2\).
The resulting vectors in \(L(g)\) of norm at most
\(C_0\) span the real space in the diagonal embedding.
They also span \(E^{n_0}\) over \(E\): an \(E\)-linear
functional vanishing on them extends at each complex
place and hence is zero. Take an \(E\)-basis from
these vectors. With its columns written \(Y(g)\),
\[
 Y(g)\in\mathrm{GL}_{n_0}(E),\qquad
 g^{-1}Y(g)\in M_{n_0}(\widehat{\mathcal O}_E),\qquad
 |\tau(Y(g)_{ij})|\le C_0 .
\]
Fix a finite adelic representative \(g\) of the class. For each
determinant exponent \(e_\tau\in\mathbb Z\), apply the construction
to the group element \(g^{e_\tau}\). Thus
\(\det(g^{e_\tau})=\det(g)^{e_\tau}\), also for negative exponents.
Here \(D_0\in\mathfrak d_E\) because the different of \(E/\mathbb Q\)
divides the product of the extended differents of its two
constituent fields \(K\) and \(\mathbb Q(\zeta_{q_1})\), which in
turn divides \(d q_1\mathcal O_E\).

Write \(e_\tau\) for the marked determinant exponent
and \(v(y)\) for the column-polynomial Weyl evaluation
vector, in the original integral model. Use the marked
coefficient embedding \(\iota_\tau=\tau\circ\mathrm{conj}\).
For each
class \(g\) use the value
\[
 v_g(y)=\left(\prod_\tau\det \iota_\tau(Y(g^{e_\tau}))\right)
           \rho_{\mathrm{pol}}\bigl((\iota_\tau(Y(g)))_\tau\bigr)v(y)
\]
for the delta form at \(g\), with \(y\) having
roots of unity as entries. The level is free, so
these delta forms are well defined and there is no
stabilizer division. In the transported gauge at
\(g\), the polynomial matrix is evaluated on
\(g^{-1}Y(g)\); the determinant factors are the
determinants of \((g^{e_\tau})^{-1}Y(g^{e_\tau})\).
Both are integral. Polynomial Weyl matrices and
evaluation vectors have integer coefficient formulas
in the chosen model, and roots of unity are units
at every coefficient embedding. Thus the transported gauge of the delta form is at most one at
every place and on every representative, by equivariance.

For the archimedean bound the evaluation vector
is the Schur action of the first square block of
\(y\) on the unit vector of the reference column
array. After applying \(Y(g)\), the resulting
matrix at each embedding has entries at most
\(n_0 C_0\) in modulus and squared Frobenius norm
at most \(n_0^4 C_0^2\le C_0^6\). The induced
action on each exterior power is bounded by the
operator norm to its degree, and hence the
squared Schur norm is bounded by \(C_0^6\) to
the number of polynomial weight boxes. The
squared determinant factors together contribute at most \(C_0^{6n_0f}\) by Hadamard. These bounds
hold after every complex automorphism, since
the entries of \(Y\) are bounded under all
embeddings and roots of unity still have modulus one.
The squared Weyl norm of the value is at most
\(C_0^{6M_0}\). This bound holds at every finite point \(h\).
On the supporting class write \(h=\gamma_f g k'\), with
\(\gamma\in U(X_0)(F_0)\) and \(k'\) in the level.
The value there differs from the value at \(g\) by the rational
weight action. At every embedding \(\jmath:E\hookrightarrow\mathbb C\),
\(\jmath(\gamma)^*\jmath(\gamma)=1\), since
\(\jmath(\bar a)=\overline{\jmath(a)}\) for \(a\in E\).
The determinant characters are unitary, and the induced exterior
tensor actions preserve the Weyl metric. This applies also to
\(\jmath=\sigma\circ\iota_\tau\). Off that class the value is zero.

The evaluation vectors already span on one finite grid. Choose an
integer \(L\) exceeding the number of polynomial weight boxes and let
the entries of the evaluation matrix \(y_\tau\) range independently
in \(\mu_L\), both within a matrix and across the infinite places
\(\tau\). At the source the polynomial representation is
\(\bigotimes_\tau\operatorname{Sym}^{a_\tau}(\mathbb C^{n_0})\).
Its evaluation coordinates are products of degree-\(a_\tau\)
monomials in the first columns of the separate \(y_\tau\).
For a functional vanishing at all these arrays,
the resulting polynomial has degree less than \(L\) in each variable.
Successively fixing the other entries and using the \(L\) distinct
roots at each coordinate shows that the polynomial is zero.
The Weyl evaluation polynomials form the dual Weyl
space in the chosen model, so the functional is zero.
The matrix multiplying \(v(y)\) in \(v_g(y)\) is
invertible. Summing these component spans proves
the claim at the original source level.

On the source the determinant exponent is zero and the only columns of height below \(n_0\) are the \(a_\tau\) columns of height one (Section~\ref{sec:marked-column-gain}), so \(M_0\le f(n_0+a)\), and
the scale inequalities give
\[
 4^f C_0^{6f(n_0+a)}\le \exp(E_0),\qquad
 E_0=faB^3 .
\]
Finally apply the commuting differences
\(1-R_H(z_w)\) for the marked \(w\mid\pi_N\) of
Section~\ref{sec:ramified-source}. Each
preserves the local unit balls and multiplies the maximum
squared norm of the conjugate values by at most \(4\).
Their product has the ramified subspace as its
range: the commuting finite cyclic scalars are
simultaneously diagonalizable and \(1-T\) is
invertible on the nontrivial eigenspaces of \(T\).
These differences therefore carry the integral delta generators to a
spanning set of \(S\) with the stated bound.
\end{proof}

\subsubsection{Conjugation of the theta jets}\label{sec:upper-cm-jet-transport}

\sectionopening{In this subsection, we identify the conjugated theta jets and the
finite vacuum on the original chain of Section~\ref{sec:seesaw-normalization}.
Section~\ref{sec:upper-gaussian-jet} uses the transported jets in the
Gaussian estimate.}

For the kernel \(X_j\to X_{j+1}\), let \(S_j\) be the sum
of \(J\) on the actual upper part sizes \(\lambda_{j,\tau,i}\)
used in the Schur matrix. We estimate the operator on the
original Weyl modules for the untwisted chain.
The following two identities identify the CM and finite-vacuum
identities in this calculation. They concern the same vacuum scalar and
the same untwisted upper tensor used in the integral chain.

\begin{lemma}[Transport of the jets and the finite vacuum]
\label{lem:upper-cm-transport}
For \(c\ne0\), let \(J_c\) denote the full holomorphic jet at scale
\(c\). Fix \(\gamma=s_{\rm jet}=p_Fa_d/\omega_0\), and let \(T(x)\)
denote the finite Heisenberg translation.
For every positive rank \(v\) one can choose a finite vector
\(F_v\) on the standard definite space, with \(\theta(F_v)=1\),
whose translates span the finite representation. For each
\(\sigma\in\operatorname{Aut}(\mathbb C/K)\) there is a pair
\((b_\sigma,t_\sigma)\in\mathbb A_{E,f}^\times\times\mathbb C^\times\),
independent of \(v\), and finite vectors \(F'_{\sigma,v}\) such that
\begin{equation*}\tag{AJ}\label{eq:upper-CM-jet-transport}
 J_{t_\sigma}(T(b_\sigma x)F'_{\sigma,v})
 =\operatorname{ren}_{\pi_\sigma}\,
       \sigma_{\rm coeff}\bigl(J_\gamma(T(x)F_v)\bigr)
 \quad(x\in\mathbb A_{E,f}^{v}),\qquad |t_\sigma|^2=\Omega^{-1}.
\end{equation*}
Here \(\pi_\sigma(\tau)=\sigma\circ\tau\) on the embeddings
\(\tau:E\hookrightarrow\mathbb C\) extending the fixed embedding of \(K\). The map
\(\operatorname{ren}_{\pi_\sigma}\) sends \(Z_{\tau,i}\) to
\(Z_{\pi_\sigma(\tau),i}\).

Let \(v_0\) be the rank-one vacuum and \(\Lambda=\widehat{\mathcal O}_E\).
There is a finite displacement \(y\) for which
\(T_\sharp(u)T(y)F_1=T(y)F_1\) for all \(u\in q_1\Lambda\), and
\begin{equation*}\tag{AV}\label{eq:upper-CM-vacuum}
 s_{\rm vac}v_0=\sum_{u\in\Lambda/q_1\Lambda}T_\sharp(u)T(y)F_1,
 \qquad s_{\rm vac}\ne0 .
\end{equation*}
The operator \(T_\sharp\) includes the finite vacuum semicharacter.
The finite values of \(F_1\) are integral at every coefficient place.
They are products of signed, normalized rank-one theta evaluations at
torsion points along the \(q_1\) forms
\(z\mapsto-\operatorname{Tr}_{E/K}(z\overline{\zeta_{q_1}^{\,k}})/q_1\),
each repeated \(q_1\) times.
\end{lemma}

\begin{proof}
We first construct the translated theta sections and their common
period scale. The finite theta expansion below then gives the
vacuum projection \eqref{eq:upper-CM-vacuum} in rank one and
the spanning assertion in every positive rank.

\smallskip
\proofstep{The normalized CM translation and its period}

Write \(K=\mathbb Q(\sqrt{-d})\) and \(q=q_1\).
We use the degree-one theta function of a lattice \(\Lambda_C\)
with maximal CM by \(O_K\). The distinguished two-torsion
point \(t\) is a generator of \(C[2]\) as an \(O_K/2O_K\)-module.
In the marked Weierstrass coordinates the curve is
\[
    y^2+a_1xy=x^3+x,\qquad t=(0,0),
    \qquad \Delta_C=a_1^4-64.
\]
The periods are those of the invariant differential of this
equation. The theta function \(\vartheta_C\) has zero divisor
\([t]\), is even, and is normalized by \(\vartheta_C(0)=1\).
For \(A_C=\operatorname{area}(\Lambda_C)\) write
\[
 (T_u^C\vartheta_C)(z)=
       e^{-\pi(z\bar u+|u|^2/2)/A_C}\vartheta_C(z+u).
\]
For the elliptic CM type given by the fixed embedding \(\Phi_K:K\hookrightarrow\mathbb C\), the reflex field is \(K\). The restriction
\(\sigma|_{\overline{\mathbf Q}}\) defines the conjugate of the
principally polarized curve. Choose \(s\in\mathbb A_{K,f}^\times\)
with \(\operatorname{Art}_K(s)=\sigma|_{K^{\mathrm{ab}}}\) in the
convention of \cite[Theorem~6.3]{ConradCM}. Let \(c_\sigma\) be the
scalar of the CM tangent-space identification in the coordinates
given by the marked differentials. In these coordinates the inverse
reflex norm \(N_{\{\Phi_K\}}(s^{-1})\), followed by multiplication
by \(c_\sigma\), carries the completed period lattice to the conjugate
one and induces the corresponding map on each primary torsion subgroup.
The normalized Gaussian translation uses the Hermitian form
\(\pi\bar u z/A_C\).

\smallskip
\proofstep{Integral normalization}

After a finite extension defining the CM action, the elliptic curve has
potential good reduction at every coefficient place
\cite[Theorem~12.14]{MilneMF}. Work over a finite extension with good
reduction at the place under consideration. At an odd residue prime, \(t\) remains nonzero
by injectivity of prime-to-residue-characteristic torsion
reduction. At residue characteristic two, \(2\) splits in \(K\).
The two idempotents of \(O_K\otimes\mathbb Z_2\) split the
\(2\)-divisible group of the good model into groups of height one.
Their dimensions sum to one, so one factor is \'etale.
The étale component of \(t\) is nonzero by the generator
condition. It has nonzero reduction. The CM action used here
extends to the good model by the extension property of abelian
schemes over a discrete valuation ring.

An integral change of variables of a good Weierstrass equation
moves \(t\) to \((0,0)\). The constant term and the linear term
in \(y\) vanish, by the equation and the order-two condition.
Smoothness at \((0,0)\) makes the coefficient of \(x\) a unit.
A shear \(y\mapsto y+s x\), with \(s\) a root of the monic
quadratic that cancels the coefficient of \(x^2\), is integral
after finite extension. A unit dilation then sets the
coefficient of \(x\) to one. This fixes the Weierstrass equation in these coordinates.
Any isomorphism between two such equations preserving the
marked point has no coordinate translations. If its variables
have scaling parameter \(u\), the coefficient of \(x\) forces
\(u^4=1\); thus its invariant differential changes by a unit.
In particular \(\Delta_C\) is a unit at every coefficient place.
Section~\ref{sec:marked-integral-sections-ordinary-jets} also computes
this unit directly from the three half-period discriminants on each
ideal class.

Here is also the required integrality of the normalized torsion
values. The good elliptic scheme has the symmetric line bundle
\(\mathcal O([t])\), rigidified by the value at zero of its
canonical section. That value is a basis because the two
sections \(t,0\) remain disjoint. The rigidification determines a unique cubical structure.
The multiplication formula for this structure
\cite[Ch.~I, \S2.6(i), pp.~21--22, and Proposition~5.5, p.~29]{MoretBaillyCube}
gives, over the valuation ring,
\[
 [n]^*\mathcal O([t])\simeq\mathcal O([t])^{\otimes n^2},
\]
since \(t=-t\). If \(u\) represents a torsion point
and \(nu=\lambda\in\Lambda_C\), let \(\kappa(\lambda)\) be the
lattice sign of \(\vartheta_C\).

In the uniformizing basis,
the factor of automorphy at zero for \(\lambda\) is
\(\kappa(\lambda)e^{\pi|\lambda|^2/(2A_C)}\).
The rigidified isomorphism is induced by the identity on
the pulled-back bases over the universal cover. Indeed the
two multipliers at a period agree, since
\(\kappa(n\lambda)=\kappa(\lambda)^{n^2}\), and the identity
preserves the basis at zero. In the fibre at the torsion
point, the \(n^2\)-th power of the canonical section,
in the basis pulled back from the origin, consequently has
value
\[
 \kappa(\lambda)^{-1}
   \left(e^{-\pi |u|^2/(2A_C)}\vartheta_C(u)\right)^{n^2}.
\]
This belongs to the valuation ring. The sign is a unit, so
\((T_u^C\vartheta_C)(0)\) is integral. This also proves that
the analytic normalized value is algebraic for algebraic
CM data, since a positive power of the value is algebraic.

\smallskip
\proofstep{The translated Taylor series}

Write \(C'=C^\sigma\) for the conjugated model with parameter
\(\sigma a_1\), uniformized with that differential.
Write \(x_t(P)=x(P+t)\) and \(y_t(P)=y(P+t)\)
for the functions obtained by translation by the marked
two-torsion point \(t\). They have their only poles at
\(t\), of orders \(2\) and \(3\), and satisfy the
same Weierstrass equation. The translation commutes
with conjugation of the model. The graded ring of
\(\mathcal O([t])\) is generated by
\(\vartheta_C,x_t\vartheta_C^2,y_t\vartheta_C^3\)
in degrees \(1,2,3\). The Weierstrass equation reduces
the powers of \(y_t\) to at most one. The resulting
distinct pole orders give a basis in each degree by
Riemann--Roch. At the pole chart the section
transport is the homogeneous conjugation of the
same projective equation, so it preserves zero
values there too.

The translated rational functions are regular at the
reference origin. Their expansions there conjugate
coefficientwise using the invariant
differential, whose formal integral gives the
uniformizing coordinate. Thus, with \(Q\) the formal quotient of the Taylor series of
\(\vartheta_{C^\sigma}\) by the coefficientwise conjugate of
\(\vartheta_C\), a section of degree \(l\) transports to
\(Q^l\sigma(f)\).
At corresponding points the values of all degree
\(l\) sections have one common nonzero relative
factor \(\mu^l\), by choosing trivializations of the
one-dimensional fibre of the degree-one line bundle.
This evaluation statement is about ordinary section
values, before any Gaussian twist.

Let \([a]\) be a nonzero CM endomorphism.
Because \(\sigma\) fixes \(K\), its two versions
multiply the uniformizing parameter by the same
\(a\), have the same degree \(a\bar a\), and preserve
the conjugate zero divisor of the pullback of the
theta section. In comparing the pulled back
line bundle to the power of the marked bundle,
use their theta multipliers. The Appell--Humbert
form scales by \(a\bar a\), and the pullback
semicharacter agrees with the power semicharacter
on the marked period lattice.

One can use
\(a\equiv1\bmod 2\mathcal O_K\) here, for which
this last assertion follows directly from the
half-period multiplier. Thus the section
\(\vartheta_C(az)\) transports to \(\vartheta_{C'}(az)\):
the zero divisors agree, the quotient of the
two sections of the same line bundle is constant,
and both have value one at zero. Consequently
\[
 Q(az)=Q(z)^{a\bar a}.
\]
Take a nonreal \(a\equiv1\bmod 2\mathcal O_K\)
with \(|a|>1\). If \(Q-1\) begins in degree
\(j>0\), coefficient comparison gives \(a^j=a\bar a\).
Absolute values imply \(j=2\), and then \(a=\bar a\),
a contradiction. Hence \(Q=1\).

For a finite set \(S\subset K\), choose integers \(N_s>0\) with
\(N_s s\in\mathcal O_K\) for each \(s\in S\). Take \(n>0\) divisible
by every \(2N_s\), and put \(w=\omega_0/(2n^2)\), where
\(\Lambda_C=\omega_0\mathcal O_K\). Choose one lift \(w'\) of the
conjugate of the point of \(C\) represented by \(w\). Then
\(v=2n^2w'\) is a period of \(C'\). With
\(a_s=(n/(2N_s))n s\in\mathcal O_K\), the points represented by
\[
 a_s w=\frac{s\omega_0}{4N_s},\qquad
 a_s w'=\frac{sv}{4N_s}
\]
correspond under \(\sigma\), since the CM action commutes with
conjugation over \(K\). These are the division points used later in
Lemma~\ref{lem:normalized-elliptic-jet-base-change}. Write \(T_u\)
for Gaussian translation by \(u\) and \(t_u\) for translation by
the corresponding point of the elliptic curve. On either curve, with
\(L=\mathcal O([t])\) for its marked point, the bundle
\(t_u^*L\otimes L^{-1}\) belongs to \(\operatorname{Pic}^0\) and
is killed by \([n]^*\), since \(nu\) is a period for each of the
shifts \(u=s\omega_0,sv\). In uniformizing coordinates the multiplier
relative to the unshifted section at a period \(\lambda\) is
\[
 \exp\bigl(2\pi i\operatorname{Im}(nu\bar\lambda)/A_C\bigr)=1
\]
by Riemann-form integrality, using the corresponding area on \(C'\).
Thus the two sections \((T_{s\omega_0}\vartheta_C)(nz)\) and
\((T_{sv}\vartheta_{C'})(nz)\) lie in the same degree-\(n^2\)
bundles as their respective unshifted sections.
The zeros of the first are at points
\(z=(b-2ns)w\) with \(b\in\mathcal O_K\) and
\(nbw\) the marked half-period modulo \(\Lambda_C\).
At the corresponding point \((b-2ns)w'\),
the translated argument is \(nbw'\), which is
the conjugate marked half-period by the algebraic
CM action. Thus these zeros transport to zeros
of the second section. Both have the same degree,
and the zero multiplicity is one because
multiplication by \(n\) is unramified. The
transported section is a nonzero scalar times
the second one.

To determine that scalar, evaluate both at the
point represented before multiplication by \(n\)
by \(-nsw\) and its conjugate \(-nsw'\).
The translated arguments are then \(u=n^2sw\)
and \(u'=n^2sw'\) respectively, and the
translation amounts are \(2u,2u'\).
The exponential of the Gaussian twist is one
at argument \(-u\) of \(T_{2u}\), and the
corresponding unshifted value at \(-u\)
is \(\vartheta_C(u)\) by evenness. The
same is true for \(u'\). The degree-\(n^2\) section
\(\vartheta_C(nz)\) transports to \(\vartheta_{C'}(nz)\) by
\(Q=1\). At \(-nsw\) and \(-nsw'\) its value agrees with the
translated section on each curve. Dividing two values in the same
fibre fixes the comparison scalar to one when \(\vartheta_C(u)\ne0\).
If \(\vartheta_C(u)=0\),
both \(u,u'\) represent the respective marked half-periods.
Let \(\kappa(2u)\) be the period sign. The translation
law and evenness give
\[
  \vartheta_C(u+s)=\kappa(2u)e^{2\pi s\bar u/A_C}
                          \vartheta_C(u-s).
\]
The zero at \(u\) is simple, so differentiation at \(s=0\)
gives \(\kappa(2u)=-1\). The same calculation holds on
\(C'\). Thus \((T_{2u}^C\vartheta_C)(0)=(T_{2u'}^{C'}\vartheta_{C'})(0)=-1\),
and evaluation at zero gives scalar one also in this case. Dilation by \(n\)
is invertible on formal series over \(\mathbb C\),
so this is the exact Taylor identity for
\(T_{s\omega_0}\) and \(T_{sv}\), for all \(s\in S\).

For this finite \(S\), choose a number field \(L\) containing \(K\),
defining the marked curve, differential and CM action, and containing
the coordinates of the torsion point represented by \(w\). For any
automorphism fixing \(L\), take \(C'=C\) and \(w'=w\), so
\(v=\omega_0\). The Taylor identity fixes all coefficients of
\(T_{s\omega_0}\vartheta_C\) for \(s\in S\).
Thus they belong to \(\mathbb C^{\operatorname{Aut}(\mathbb C/L)}=L\).

To obtain a single finite adele for all the
rational translation parameters, write
\(\Lambda_{C'}=\omega_\sigma\mathfrak c^2/N\mathfrak c\).
Here we choose \(\mathfrak c\) integral. Such a presentation
exists because the field discriminant \(-d\) is prime in
absolute value. Quadratic genus theory
\cite[Theorems~5.30 and~6.1(iii)--(iv)]{CoxGenus}
then gives \(\operatorname{Cl}(K)/\operatorname{Cl}(K)^2=1\). Its area
is \(|\omega_\sigma|^2\sqrt d/2\).
Put \(e=N\mathfrak c\). Since
\(eO_K\subset\mathfrak c\subset O_K\), we have
\(eO_K\subset\mathfrak c^2/e\subset e^{-1}O_K\). The ratios \(b_S=v/\omega_\sigma\)
of the periods just chosen lie in the compact set
\(e^{-1}\widehat{\mathcal O}_K\) of finite adeles.

Take a cluster point \(\beta_\sigma\) of this
net over finite sets directed by inclusion.
For any fixed \(s\), choose \(m>0\) with
\(ms\in\mathcal O_K\). A rational representative
\(x'\) sufficiently close to \(\beta_\sigma s\)
is congruent to \(b_Ss\) modulo
\(2me\widehat{\mathcal O}_K\) for some sufficiently
late \(S\) containing \(s\).
The period \(e\omega_\sigma\) belongs to \(\Lambda_{C'}\),
so the two translation arguments differ by
\(2m\) times a period.

As \(m b_Ss\omega_\sigma\)
is a period, the Riemann form phase for this
difference is the exponential of \(2\pi i\)
times an integer, and the doubled-period
semicharacter is one. The two translated
theta sections are therefore identical.
This proves the required conjugation with a
single \(\beta_\sigma\) and with the asserted
marked period area. 
In particular, one \(\beta_\sigma\in\mathbb A_{K,f}\) and one
\(\omega_\sigma\) work simultaneously for every rational
translation parameter. No choice of either number depends
on the number of theta factors.

\smallskip
\proofstep{The period scalar under conjugation}

Put \(c_K=\gamma_{\rm Euler}-L'/L(1,\chi_K)\) for this
paragraph and let \(h\) be the class number of \(K\). We
recall the unit normalization of the Chowla--Selberg product.
The same genus-theory calculation gives odd \(h\), since squaring
is a bijection on the finite class group.
Choose fractional ideals \(\mathfrak c_i\) representing all
classes with product \(O_K\). This can be done by taking
\(\mathfrak b_{i^2}/\mathfrak b_i\) from any system
\(\mathfrak b_i\) of representatives. Choose marked,
normalized CM curves \(C_i\) with lattices
\(\Lambda_i=\mu_i\mathfrak c_i\Lambda_C\).
For each embedding fixing \(K\), algebraic conjugation of the
CM isogenies and their differentials gives
\[
 \Lambda_i^\sigma=\sigma(\mu_i)\mathfrak c_i\Lambda_C^\sigma.
\]
Indeed, for every \(a\in\mathfrak c_i\), multiplication by
\(\mu_i a\) is a homomorphism of the uniformized elliptic curves.
For \(a\ne0\), its kernel consists of algebraic torsion points.
The quotient isogeny and the ensuing pointed isomorphism between
the two algebraic elliptic curves are defined over \(\overline{\mathbb Q}\).
Thus its multiplier \(\mu_i a\) on the algebraic invariant differentials
is algebraic, and conjugation sends it to \(\sigma(\mu_i)a\).
This gives inclusion. The inverse assertion follows by
applying the same argument with
\(\mu_i^{-1}\mathfrak c_i^{-1}\) and interchanging the curves.

Set \(u^{12h}=\prod_i\mu_i^{12}\Delta_{C_i}\).
At any coefficient place the marked differentials are
unit multiples of good-model differentials by the preceding
normalization. Each \(\mu_i a\), \(a\in\mathfrak c_i\),
is therefore integral as the tangent map of a homomorphism
of good elliptic schemes. Since \(\prod_i\mathfrak c_i=O_K\),
a finite sum of products of such \(a\)'s equals one.
It follows that \(\prod_i\mu_i\) is integral. Interchanging
the curves gives the same assertion for its inverse.
The \(\Delta_{C_i}\) are units and hence so is \(u\).

For any complex lattice \(\Lambda=\omega(\mathbb Z+\tau\mathbb Z)\)
of area \(A\) use the analytic discriminant
\(\Delta=(2\pi)^{12}\omega^{-12}\eta(\tau)^{24}\).
Kronecker's first limit formula \cite[Ch.~I, \S1, Theorem~1]{SiegelANT} in the Epstein-zeta
normalization \cite[\S1]{SelbergChowlaEpstein}, applied to
\[
 \sum_{\ell\in\Lambda\setminus\{0\}}
       \left(\frac{2A/\sqrt d}{|\ell|^2}\right)^s
\]
gives residue \(2\pi/\sqrt d\) at one and constant term
\[
 \frac{2\pi}{\sqrt d}
       \left(2\gamma_{\rm Euler}
       +\log(2\pi^2/\sqrt d)-\log A
                   -\tfrac16\log|\Delta|\right).
\]
For lattices representing all the classes the sum of
these series is \(2\zeta(s)L(s,\chi_K)\), by grouping
elements of each representative ideal into their unit
orbits. The factor two is \(|O_K^\times|\).
The class number formula identifies the residues.
Write \(A_i^\sigma\) for the area of \(C_i^\sigma\).
Dividing the summed constant terms by the summed residues gives
\[
 \frac1h\sum_i\log\!\left(A_i^\sigma|\sigma\Delta_{C_i}|^{1/6}\right)
 =\log(2\pi^2/\sqrt d)+\gamma_{\rm Euler}
                     -\frac{L'}{L}(1,\chi_K).
\]
Since \(A_i^\sigma=|\sigma(\mu_i)|^2N\mathfrak c_i A_C^\sigma\),
the product of the quantities inside the logarithms is
\((A_C^\sigma|\sigma(u)|^2)^h\). Hence
\[
 A_C^\sigma |\sigma(u)|^2
                  =\frac{2\pi^2}{\sqrt d}e^{c_K}.
\]
The discriminant in this identity is the algebraic
Weierstrass discriminant for the indicated invariant
differential.

Use the splitting character \(\upsilon\) of
Section~\ref{sec:splitting-level-characters}, and set
\(\lambda=\upsilon|\cdot|_E^{-1/2}\).
The prescribed root is \(s_0^f=\lambda_f(\alpha_{\rm W})^{-1}\).
Choose \(h>0\) so that the finite ideal of
\(\alpha_{\rm W}^{h}\) is principal, generated by
\(y\in E^\times\). The character \(\lambda_f\) is trivial
on finite integral units, and the complex idele norm
at \(v\) is \(|\Phi_v(y)|^2\). Hence
\[
 \lambda_f(\alpha_{\rm W})^h
 =\lambda_f(y)=\lambda_\infty(y)^{-1}
 =\prod_v\overline{\Phi_v(y)}
 =\overline{\Phi_K(N_{E/K}y)}.
\]
Thus \(s_0^{fh}\in\Phi_K(K)^\times\), and its roots
have the same modulus under all complex embeddings.
The identity
\(\alpha_{\rm W}\bar\alpha_{\rm W}\widehat O_E
  =\mathfrak d_{E/K}^{-1}\widehat O_E\)
gives \(|\alpha_{\rm W}|^2=N_{E/\mathbb Q}\mathfrak d_{E/K}\).
Discriminant transitivity and \([E:K]=f\) give
\[
 |\sigma(s_0)|^2=|\alpha_{\rm W}|^{1/f}
     =\operatorname{rd}(E)/\sqrt d.
\]
Set \(p_F=s_0/u\), \(a_d=\sqrt{2\pi/\sqrt d}\), and
\(\gamma=p_Fa_d/\omega_0\), where
\(\Lambda_C=\omega_0 O_K\).
For the normalized period \(\omega_\sigma\) determined above,
\(A_C^\sigma=|\omega_\sigma|^2\sqrt d/2\). Therefore the
transported jet scale \(t_\sigma=\sigma(p_F)a_d/\omega_\sigma\)
satisfies the exact identity
\[
 |t_\sigma|^2
   =\frac{\pi|\sigma(s_0)|^2}{A_C^\sigma|\sigma(u)|^2}
   =\frac{\operatorname{rd}(E)}{2\pi}e^{-c_K}
   =\Omega^{-1}.
\]

\smallskip
\proofstep{The cyclotomic product in the finite Weil model}

Put \(\mathfrak a=E\cap\alpha_{\rm W}\widehat O_E\). The trace
pairing of \(\mathfrak a\) with its complex conjugate is
integral over \(O_K\) because
\(\mathfrak a\bar{\mathfrak a}=\mathfrak d_{E/K}^{-1}\).
At each finite place \(\alpha_{\rm W}\) is \(1\) or the
inverse of a generator of the relative different
(Section~\ref{sec:period-finite-coordinates}), so
\(O_E\subseteq\mathfrak a\). In particular
\(\operatorname{Tr}_{E/K}(\mathfrak a\,\overline{\zeta_q^k})
\subseteq O_K\) for every \(k\).
For the standard definite space of any positive rank \(v\),
write \(D=fv\) and use Fock coordinates
\[
  z=(z_{\tau,i})_{\tau\in\Phi,\,1\le i\le v},
  \qquad z(\gamma)_{\tau,i}=a_d\tau(\gamma_i)
                   \quad(\gamma\in E^v).
\]
The lattice \(\mathfrak a^v\) in these coordinates is
self-dual for the alternating polarization of the standard
Fock form.

Indeed, up to sign the alternating pairing
\(\operatorname{Im}\langle z(\gamma),z(\delta)\rangle/\pi\)
is \(\operatorname{Tr}_{E/\mathbb Q}(j_{\rm W}\sum_i\bar\gamma_i\delta_i)\),
and \(j_{\rm W}\mathfrak a\bar{\mathfrak a}
  =\mathfrak d_{E/\mathbb Q}^{-1}\).
Let \(\Lambda=\widehat O_E^{\,v}\) be the normalized finite
translation lattice. The normalized finite translate by
\(\alpha_{\rm W}^{-1}\gamma\) corresponds to the signed
real shift by \(-z(\gamma)\). Indeed, a rational
translation has real and finite coordinates
\((z(\gamma),\alpha_{\rm W}^{-1}\gamma)\), and translating
it out of the adelic theta functional gives the real shift
\[
     F(z)\longmapsto
      e^{\langle z(\gamma),z\rangle-|z(\gamma)|^2/2}
                         F(z-z(\gamma))
\]
on the entire function obtained by dividing its real slice by
\(e^{-|z|^2/2}\).

Here the displayed shift is for the
unnormalized finite translate. For \(\gamma\in\mathfrak a^v\),
the normalization is the factor
\(e^{-\pi i\operatorname{Tr}_{E/K}\sum_i\gamma_i\bar\gamma_i}\).
It follows from the product formula for the additive
character with trace-one element \((1+\sqrt{-d})/2\).
The exponent is \(-\pi i\) times an integer by the trace
pairing, so the sign is one on any even multiple of
\(\mathfrak a^v\).

Let \(\omega\) denote \(\omega_0\) or \(\omega_\sigma\), and
use the corresponding rank-one theta curve. Take \(e=1\)
in the first case and the positive integer \(e\) fixed above
in the second, so \(\omega e\) is a period.
For \(0\le k<q\) define
\[
 A_{k,i}(z)=\frac{\omega}{q a_d}
       \sum_\tau\overline{\tau(\zeta_q^k)}z_{\tau,i},
 \qquad
 c_k(y)=-\frac{1}{q}\operatorname{Tr}_{E/K}
                         (y\overline{\zeta_q^k}).
\]
Then \(A_{k,i}(-z(\gamma))=\omega c_k(\gamma_i)\).
The geometric-series identity on the distinct \(q\)-th
roots \(\tau(\zeta_q)\) gives
\[
 \sum_{0\le k<q}\tau(\zeta_q^k)
                      \overline{\rho(\zeta_q^k)}
                       =q\,\mathbf1_{\tau=\rho}.
\]
As \(A_C=|\omega|^2\sqrt d/2\), the pullbacks of the
degree-one Hermitian form \(\pi\bar u z/A_C\) along the
\(A_{k,i}\), each repeated \(q\) times, sum to the standard
Fock Hermitian form.

The entire function
\[
               \Theta(z)=\prod_{k,i}\vartheta_C(A_{k,i}(z))^q
\]
therefore has the required Gaussian multiplier on the
lattice \(z(qe\mathfrak a^v)\). At any point of that lattice,
each \(A_{k,i}\) is a period by trace integrality and the
choice of \(e\). Each rank-one sign is raised to the even
power \(q\). Their product is one, in agreement with the
Fock sign on this lattice. Also \(\Theta(0)=1\).

To identify this function in the original Weil model, let
\(l=qe\). The translates of the marked unit vacuum by
\(l^{-1}\Lambda/\Lambda\) are pairwise orthogonal, by its
vacuum matrix coefficient, and are fixed by the normalized
translations by \(l\Lambda\), by the Heisenberg commutator.
Their entire functions are linearly independent by the
injectivity in Section~\ref{sec:marked-integral-sections-ordinary-jets}.
That argument transports the real evaluations to arbitrary
finite displacements by rational Heisenberg invariance and
uses the polarized norm identity.

These entire
functions belong to the polarized theta space for
\(z(l\mathfrak a^v)\) with the displayed signed multiplier.
That space has dimension \(l^{2D}\): the original
alternating polarization is unimodular and passing to
\(l\mathfrak a^v\) multiplies every alternating elementary
divisor by \(l^2\). Riemann--Roch for the positive line
bundle gives this dimension; equivalently, the polarization type
\((l^2,\ldots,l^2)\) gives the same dimension by
\cite[\S1, Proposition~3 and Theorem~2, pp.~295--297]{MumfordTheta}. It equals
\([l^{-1}\Lambda:\Lambda]\).
Thus \(\Theta\) is the entire function of a vector in
the original finite part; denote it by \(F\) or \(F'\)
according as the curve is original or conjugate.

For a rational translate indexed by \(\gamma\in E^v\),
the Gaussian shift identity and the equality of Hermitian
forms give the entire function
\[
 \prod_{k,i}
   (T_{\omega c_k(\gamma_i)}^C\vartheta_C)
                        (A_{k,i}(z))^q .
\]
Its constant coefficient is a product of integral torsion
values, since each \(c_k(\gamma_i)\) lies in \(K\) and a
multiple of \(\omega\) is a period. Finite smoothness and
density of rational points give the same conclusion at
every finite adelic translate.

For the original curve \(e=1\). Write its finite expansion as
\[
 F=\sum_{x\in q^{-1}\Lambda/\Lambda}c_xT(x)v_0.
\]
Choose representatives supported at the places dividing \(q\).
Take \(x_0\) with \(c_{x_0}\ne0\), which exists since
\(\Theta(0)=1\), and put \(y=-x_0\). Write \(\psi\) for the
normalized finite character, trivial on the fixed subalgebra.
For \(u\in\Lambda\), the Heisenberg commutator acts on the summand
\(T(y)T(x)v_0\) by \(\psi(u^{\mathsf T}\overline{x-x_0})\)
under \(T_\sharp(u)\). This character is trivial on \(q\Lambda\)
for every \(x\), and on \(\Lambda\) exactly when
\(x-x_0\in\Lambda\), by self-duality. Also \(T(-x_0)T(x_0)=1\).
Thus \(T(y)F\) is fixed by \(T_\sharp(q\Lambda)\), and
\[
 \sum_{u\in\Lambda/q\Lambda}T_\sharp(u)T(y)F
    =[\Lambda:q\Lambda]c_{x_0}v_0 .
\]
Both \(y\) and the averaging representatives may be taken zero
above \(M N\), since \((q,MN)=1\).
For \(v=1\) this is \eqref{eq:upper-CM-vacuum}, with
\([\Lambda:q\Lambda]=q^{2f}\). Its finite values are integral,
since each summand has integral finite values and its translation
factors are roots of unity. At every rank this places \(v_0\) in the
span of the finite translates of \(F\); translating the identity places
every translate of \(v_0\) there, and these span the finite part.

Finally put \(b_\sigma\) equal to the image of
\(\beta_\sigma\) in \(\mathbb A_{E,f}\). At a rational
translate \(\gamma\), choose one element \(a\in K\) sufficiently
close to \(\beta_\sigma\) that the translate of \(F'\) by
\(a\alpha_{\rm W}^{-1}\gamma\) agrees with its translate by
\(b_\sigma\alpha_{\rm W}^{-1}\gamma\), and that every
\(a c_k(\gamma_i)\) belongs to the neighborhood required
by the rank-one conjugate translation identity. These are
finitely many open conditions on \(a\), and \(K\) is dense
in its finite adeles.

The coefficient of the \(\tau,i\)
variable in the original scaled form is
\[
  \frac{p_F}{q}\overline{\tau(\zeta_q^k)}.
\]
After applying \(\sigma\) it is the coefficient in the
new form at scale \(t_\sigma\), with the permutation of
the embeddings over \(K\). Indeed
\(\overline{\tau(\zeta_q^k)}=\tau(\zeta_q^{-k})\), and
\(\omega_\sigma t_\sigma/a_d=\sigma(p_F)\).
Apply the rank-one translated Taylor identity to each
factor and compose with these linear forms. This proves
\eqref{eq:upper-CM-jet-transport} at rational translates and hence at all finite
adelic translates by local constancy. The same
\(b_\sigma\) and \(t_\sigma\) work for every \(v\), in
particular for \(v=1\) and for \(v=n_jn_{j+1}\) in the
same marked upper kernel.

\proofstep{The finite Weil action and vacuum projection}
Let \(V=\operatorname{Hom}(X_j,X_{j+1})\) in the marked
definite models. Write \(v_0\) for its unit vacuum,
\(\Lambda=\widehat{\mathcal O}_E^{\dim_E V}\) for the
standard lattice in the normalized Heisenberg coordinates,
and \(\psi\) for the self-dual finite additive character in
those coordinates. Fix \(\sigma\in\operatorname{Aut}(\mathbf C/K)\).
The translated CM identity, first in rank one and then on
the marked cyclotomic products, gives initial vectors \(F,F'\)
and a finite adele \(b_\sigma\) satisfying
\eqref{eq:upper-CM-jet-transport}. Its invertibility follows below.

First recover the full additive character. In rank one
write the unnormalized finite translation as \(T(x)\).
Its group law in the marked model is
\[
 T(x)T(y)=\psi(x\bar y/2)T(x+y).
\]
The two seeds are smooth in the finite translation variables.
Choose a positive integer \(n\) for which \(T(n)F=F\)
and \(T(b_\sigma n)F'=F'\). Such an integer exists because
the two open stabilizer neighborhoods contain an open
additive lattice and a sufficiently large integer clears the
finitely many local conditions on \(1,b_\sigma\).

For any \(z\in\mathbb A_{E,f}\) write \(z=nx\).
Apply the group law to \(T(2x)T(n)F\) and
\(T(2b_\sigma x)T(b_\sigma n)F'\). The two
cocycle factors are \(\psi(nx)\) and
\(\psi(b_\sigma\overline{b_\sigma}nx)\), respectively. Both comparisons involve
the same conjugated jet of the translate at \(2x+n\), which
is nonzero. Indeed the full jet at a nonzero scale determines the
entire theta function by holomorphy, and hence determines
the finite vector by the same injectivity argument.
Cancellation therefore
gives
\[
 \sigma(\psi(z))=\psi(b_\sigma\bar b_\sigma z)
       \qquad(z\in\mathbb A_{E,f}).
 \tag{JV1}\label{eq:upper-finite-vacuum-action}
\]
The comparison at the two translations uses the full cocycle in the group law.

For the higher rank product, use the relation \eqref{eq:upper-finite-vacuum-action} and
the translates of its seed \(F\). They span the finite part.
If a linear combination of them is zero, the
\(\sigma\)-conjugated combination of the translated \(F'\)
has zero full jet after the common variable permutation.
The injectivity just proved shows that combination is zero.
Hence the rule defines a \(\sigma\)-semilinear map \(C\)
on the finite part. The group law and \eqref{eq:upper-finite-vacuum-action} show
\(CT(x)=T(b_\sigma x)C\) on every generator and hence on
the whole finite part. The normalized translations
\(T_\sharp(x)\) have the additional factor
\(\psi(c_{\mathrm{tr}}\bar x^{\mathsf t}x/2)\) in this model, where
\(c_{\mathrm{tr}}=(1+\sqrt{-d})/2\) is the trace-one element in
Lemma~\ref{lem:weil-vacuum-composition}. Equation
\eqref{eq:upper-finite-vacuum-action} conjugates
that factor to the factor at \(b_\sigma x\). Thus the same
identity holds with \(T_\sharp\). The full jet identity gives injectivity of \(C\), since
\(\gamma\ne0\) and the jets at that original scale determine
the vector.

Put \(u=b_\sigma\bar b_\sigma\).
Self-duality of \(\widehat{\mathcal O}_E\) for \(\psi\), applied
to \eqref{eq:upper-finite-vacuum-action} at all \(zy\) with \(y\) integral, gives
\[
 uz\in\widehat{\mathcal O}_E\quad\Longleftrightarrow\quad
 z\in\widehat{\mathcal O}_E.
\]
Testing in each local factor at \(1\) and at the inverse
of a uniformizer proves \(u\in\widehat{\mathcal O}_E^\times\).
Thus \(b_\sigma^{-1}=\bar b_\sigma u^{-1}\) is a finite adele,
so \(b_\sigma\) is a finite idele.
Choose \(a\in\widehat{\mathcal O}_E^\times\) with
\(a\bar a=u\) as follows. At a split pair above \(w\), use
\((u_w,1)\). At a nonsplit place \(v\), the involution preserves
the valuation, so \(2v(b_{\sigma,v})=v(u_v)=0\). Take
\(a_v=b_{\sigma,v}\) there. Thus
\(b_\sigma=h a\) for the finite norm-one scalar \(h=b_\sigma/a\).
Set \(C^\circ=\omega(h)^{-1}C\); it conjugates the normalized
translations by \(x\) to those by \(a x\).

Since \(a\Lambda=\Lambda\), the vector \(C^\circ v_0\) is fixed by
all \(T_\sharp(x)\) with \(x\in\Lambda\). Its fixed line is
one-dimensional. To see this, the translates of \(v_0\)
indexed by distinct cosets of \(\Lambda\) are orthogonal
by the support of the vacuum matrix coefficient.
Each coset is an eigenspace for all lattice translations.
Its character is trivial only for the zero coset, by the
self-duality of \(\Lambda\) for the polarized Heisenberg
pairing. Therefore \(C^\circ v_0=\eta v_0\) with \(\eta\ne0\).
Equivalently \(Cv_0=\eta\omega(h)v_0\). This is the shape
of the conjugate vacuum in the original model.

For a finite unitary matrix \(g\), let \(\Delta_g\) be the
finite Weil multiplier. Averaging the lattice
projection over \(\Lambda\) gives the finite formula
\[
 \omega(g)v_0=
  \frac{\Delta_g}{|\Delta_g|^2}
  \sum_{q\in\Lambda/(\Lambda\cap g^{-1}\Lambda)}
                            T_\sharp(gq)v_0 .
\]
Changing a representative \(q\) by \(q'\) in
\(\Lambda\cap g^{-1}\Lambda\) leaves the term unchanged.
On \(\Lambda\) the normalized displacements satisfy
\(T_\sharp(q+q')=T_\sharp(q)T_\sharp(q')\). Unitary invariance
of both the displacement pairing and the normalizing quadratic
factor gives the same identity at \(gq,gq'\), while
\(T_\sharp(gq')v_0=v_0\). Each member of
the finite quotient has mass \(|\Delta_g|^{-2}\), since
\(|\Delta_g|^2\) is its index.

Multiplication by \(a\) permutes
these cosets, because \(a\) is a scalar integral unit.
Applying \(C^\circ\) therefore gives
\[
 C^\circ\omega(g)v_0=
   \frac{\sigma(\Delta_g)}{\Delta_g}\,\omega(g)C^\circ v_0.
\]
Heisenberg covariance extends this to the spanning translates
of \(v_0\). The scalar matrix \(h\) commutes with \(g\), so
the same identity holds with \(C\). The multiplier satisfies
\[
 \Delta_g^2=|\Delta_g|^2\upsilon(\det g)^{-1}.
\]
The index is rational, and the finite values of the splitting character on norm-one ideles have modulus one at
every complex embedding.

For the latter assertion, a positive
power of a norm-one idele can be written as a rational
norm-one scalar times an integral norm-one idele. Indeed,
if its ideal is \(I\) and \(I^d=(\alpha)\), then
\(I^{2d}=(\alpha/\bar\alpha)\) since \(I\bar I=1\).
The finite character of the integral factor has finite image.
The value at the rational factor is the inverse archimedean
weight monomial in its conjugates, all of absolute value one.
This gives
\[
 \left|\frac{\sigma(\Delta_g)}{\Delta_g}\right|=1.
\]
The same argument applies to the finite splitting
characters of the pair action. Finite Heisenberg phases
are roots of unity.

Write \(f_{\rm int}\) for the integral vacuum and
\(Cf_{\rm int}=\eta_{\rm int}\omega(h)v_0\).
Constant terms of the translated jets give the pointwise identity
\[
  (Cf_{\rm int})(0,\alpha_{\rm W} b_\sigma x)
       =\sigma\bigl(f_{\rm int}(0,\alpha_{\rm W}x)\bigr)
       \qquad(x\in\mathbb A_{E,f}^{\dim_E V}).
\]
As \(x\) varies, the left side gives every finite-slice value of
\(Cf_{\rm int}\) because \(b_\sigma\) is invertible.
In the quotient norm below,
\(\|Cf_{\rm int}\|=|\eta_{\rm int}|\) by unitarity and \(\|v_0\|=1\).

\proofstep{The Schur-jet integral}
For this step, a bound on the finite slice
bounds the norm in the vacuum quotient. A rational
translation moves any archimedean argument of rational
coordinates into the finite slice, up to a unit phase, and
density and continuity give the bound on the whole quotient.
The unit vacuum has norm one in that quotient. The Gaussian
lattice bound on \(\omega(g)v_0\) now applies to
\(C(T(x)\omega(g)v_{\rm int})\), uniformly in the old
translation \(x\) and the old Weil argument \(g\).
This is the pointwise bound for the coefficientwise conjugate
Schur-jet integral. In particular this step concerns the
upper kernels before any source form is substituted.
For fixed finite arguments their Schur-jet entries are algebraic.
The finite lattice formula and \eqref{eq:upper-CM-vacuum} express
the normalized vacuum terms through finitely many translates of the
cyclotomic seeds. Choose rational representatives modulo their open
stabilizers. Their rank-one Taylor coefficients lie in the number
fields just constructed, and the scaled linear forms have coefficients
\(p_F\overline{\tau(\zeta_q^k)}/q\). The remaining factors are
Heisenberg roots of unity, finite splitting-character values and
the algebraic vacuum multipliers.

For the resulting estimate, let \(J_\gamma F\) be the
Taylor series at the original jet scale \(\gamma\). For
a polynomial \(Q\), write \(j_Q(J_\gamma F)\) for
\(Q(\partial)(J_\gamma F)(0)\). The Schur kernel is tested
by taking \(Q\) to be a fixed matrix entry, or the
contraction with a source vector and a dual target vector.
For any additional scalar \(c\), put
\[
 Q_\sigma
 =\pi_\sigma\!\cdot
   \bigl(\sigma_{\mathrm{coeff}}(Q(cX))\bigr),
\]
where \(\pi_\sigma\) acts by permuting the embedding coordinates.
Relabel each source and target Weyl factor together with its diagram.
For the corresponding permutation matrix \(P\) on the integral tensor
basis, the Gram matrices in the two orders satisfy
\(P^{\mathsf t}J_{\mathrm{new}}P=J_{\mathrm{old}}\).
Thus the relabelling preserves the operator norms in these metrics.

The chain rule for monomials and the
transported Taylor identity give
\[
 \sigma\!\bigl(j_Q(J_{c\gamma}F)\bigr)
 =j_{Q_\sigma}(J_{t_\sigma}CF)
 =\int_{\mathbf C^D}
     Q_\sigma(t_\sigma\bar y)
     e^{-\|y\|^2/2}\,
     CF(y_{\mathbb A})\,\frac{dy}{\pi^D}.
\]
Here \(y_{\mathbb A}\) has finite component zero and archimedean components
\((2\pi\operatorname{Im}\tau(j_{\rm W}))^{-1/2}y_\tau\)
in the original adelic coordinates. Write
\(H(y)=e^{\|y\|^2/2}CF(y_{\mathbb A})\) for the
entire function of this finite vector. For multi-indices
\(\mu,\nu\),
\[
 \pi^{-D}\int_{\mathbb C^D}y^\mu\bar y^\nu e^{-\|y\|^2}\,dy
       =\mathbf1_{\mu=\nu}\,\nu!,\qquad
 \partial^\nu H(0)=\nu!\,[y^\nu]H .
\]
The absolute value of \(CF\) descends to the compact additive
adelic quotient, so its continuous values are bounded by some
\(B_F\). For \(Q_\sigma(Z)=Z^\nu\) the absolute integrand is bounded by
\(B_F|t_\sigma|^{|\nu|}\|y\|^{|\nu|}e^{-\|y\|^2/2}\), which is integrable.
At fixed radii the Taylor series of \(H\) converges uniformly on
the product of circles. Angular integration selects its
\(\nu\)-th coefficient, and radial integration gives the
displayed factorial. Linearity gives the formula for \(Q\). Here
\(|t_\sigma|^2=\Omega^{-1}\) at the transported original
scale, and for the actual arrow scale \(c=\pi_M=\bar\alpha\) one has
\(|\sigma(c)|^2=M\). The variable in the conjugated
polynomial consequently has squared norm
\((M/\Omega)\|y\|^2\).

For the short-image bound, apply the measured operator
identity on the original ramified source first. Then apply
\(\sigma\) to the terminal coordinates of its finite
upper-chain class sum. This coefficientwise operation
changes neither the actual source generators nor the
choice of measured point and functional. In particular it
requires no continuity of \(\sigma\) in the real topology or
conjugation of the integrals defining the Poincar\'e map.
The same measured identity separately gives the local gauge
comparison for every allowed twist on the clearing module.

Since \(K\) is imaginary quadratic, an arbitrary \(\sigma\)
either fixes \(K\) or \(c\circ\sigma\) fixes \(K\), where \(c\)
is ordinary complex conjugation. The Weyl Gram matrices
are rational. Entrywise ordinary conjugation preserves the
operator norm between these two positive Gram spaces.
Thus the bound obtained for the embeddings fixing \(K\)
also gives the bound at every complex automorphism.
\end{proof}

\subsubsection{Gaussian bounds for the conjugated kernels}\label{sec:upper-gaussian-jet}

\sectionopening{In this subsection, we apply the vacuum identity of
Lemma~\ref{lem:upper-cm-transport} and integrate the conjugated jets.
The resulting operator norm is used in Section~\ref{sec:upper-terminal-norm}.}

\begin{lemma}[Norm of one conjugated kernel]\label{lem:upper-gaussian-kernel}
For \(0\le j<m\), let \(D_j(g,h;u)\) be the Schur-jet matrix at
scale \(\pi_M\gamma\) of \(\omega_{\rm f}(g,h)T_\sharp(u)v_{\rm int}\)
for the untwisted arrow \(X_j\to X_{j+1}\). Here \(v_{\rm int}\) is
the normalized integral vacuum, \(u\) is one finite Heisenberg
translation, and \(g,h\) are arbitrary points of the two finite
adelic unitary groups. For sufficiently large \(x\),
\[
 \|\sigma D_j(g,h;u)\|_{\rm op,W}
       \le \exp(x^{50}+S_j/2)
       \qquad\bigl(\sigma\in\operatorname{Aut}(\mathbb C)\bigr).
\]
\end{lemma}

\begin{proof}
For a conjugated translated vacuum the bound is
\(e^{C_j}\), where
\[
 C_j=C_K(q_1 n_j n_{j+1}+1)^2,
 \qquad n_j=\dim_E X_j.
\]
It is uniform in the finite translates. The preceding
transport gives a scalar multiple of a unitary move of
the vacuum and bounds the scalar by its finite values.
For this last finite bound, the
normalized CM translation law used in \eqref{eq:upper-CM-jet-transport} sends every conjugate of a
torsion value to a value on a conjugate elliptic lattice.

After multiplying by the Gaussian part of the translation,
its absolute value is periodic on that lattice. Its maximum
is finite and unchanged by homothety. The finitely many
lattice classes and the marked two-torsion choices therefore
give a common bound \(M_K\ge1\) depending only on \(K\).
Each finite value of the rank-one theta product has
\(q_1^2\) such factors, by the repeated cyclotomic resolution.

Equation \eqref{eq:upper-CM-vacuum} expresses this same multiple of the vacuum
as a sum of \(q_1^{2f}\) translates with root-of-unity
factors. Hence the finite values of the scaled rank-one vacuum
have conjugate absolute value at most
\[
          q_1^{2f} M_K^{q_1^2}
                \le \exp\bigl((2+\log M_K)q_1^2\bigr).
\]
Tensoring over the \(n_jn_{j+1}\) rank coordinates
multiplies these bounds. The inner product is the mean of
the squared values on the vacuum quotient.

By rational
translation, arguments whose archimedean coordinates come
from rational vectors can be moved to arguments of
archimedean coordinate zero, up to unit phases. Density
and continuity give the same bound for the quotient norm,
which bounds the scalar in the unit vacuum presentation.

For the ordinary moved vacuum, put
\(f_y=T(y)\omega(g)v_0\). With the commutator convention
\(T(z)T(\gamma)=\beta(z,\gamma)^2T(\gamma)T(z)\),
rational invariance and the polarized probability mean of
Section~\ref{sec:overlap-fourier-inversion} give
\[
 \int \beta(z,\gamma)^2|\theta(T(z)f_y)|^2\,dz
                   =\langle f_y,T(\gamma)f_y\rangle .
\]
Thus the coefficient on the right corresponds to the
quotient character \(z\mapsto\beta(z,\gamma)^{-2}\).

By unitarity, the absolute value of this
coefficient equals the ordinary vacuum matrix coefficient
in modulus at \(g^{-1}\gamma\). The moved vector \(y\)
only contributes its commutator phase. The Gaussian
vacuum formula bounds the coefficient in the support by
\(\exp(-\pi\|g^{-1}\gamma\|_\infty^2/\sqrt d)\);
the coefficient vanishes outside the finite support
\((g^{-1}\gamma)_f\in\alpha_{\rm W}\widehat{\mathcal O}_E^{\operatorname{rk}_E V}\).
On this support the Hermitian product of a
difference has finite ideal contained in the relative
codifferent, because its two finite factors are in
\(\alpha_{\rm W}\widehat{\mathcal O}_E\) and
the ideal of \(\alpha_{\rm W}\bar\alpha_{\rm W}\) is contained in that
codifferent.

In the unscaled embedding coordinates
\(u_{\tau,i}=(g^{-1}\gamma)_{\tau,i}\), one has
\[
 \operatorname{Tr}_{E/K} h(\gamma,\gamma)
   =\sum_{\tau,i}|u_{\tau,i}|^2=\|g^{-1}\gamma\|_\infty^2.
\]
For the difference of two support points this is a
positive integer whenever the points are distinct, since
\(\mathcal O_K\cap\mathbb R=\mathbb Z\). The Fock
coordinates are \(a_du\) with \(a_d^2=2\pi/\sqrt d\),
giving the Gaussian in the preceding estimate. Thus the
lattice is one-separated.
Packing unit-separated points bounds the sum of
\(e^{-(\nu+1)\|v\|}\) in dimension \(\nu\) by \(3^\nu e^\nu\).
The counting function in real dimension \(\nu\) is at most
\((1+2r)^\nu\le 3^\nu e^{\nu r}\) for a ball of radius \(r\).

Integrating against \((\nu+1)e^{-(\nu+1)r}\,dr\) gives the
claimed packing bound. Completing the square gives
\(e^{-\pi\|v\|^2/\sqrt d}
 \le e^{\sqrt d(\nu+1)^2}e^{-(\nu+1)\|v\|}\).
Thus the Fourier series is absolutely convergent and its
value at zero is \(|\theta(f_y)|^2\). Since
\(\nu=2f\operatorname{rk}_E V\le 2q_1\operatorname{rk}_E V\),
its square root is bounded by
\(\exp((2d+6)(q_1\operatorname{rk}_E V+1)^2)\).
Together with \eqref{eq:upper-CM-vacuum} and the multiplier comparison this yields
the stated \(e^{C_j}\) bound.

To calculate the Gaussian moment, use \(L_a=a+1\) and
\(v_M=\log(M/\Omega)\). For an array \(Y\) in the Gaussian integral,
put \(t_Y=\|Y\|^2/(2L_a+2)\). First let \(\sigma\) fix \(K\).
Apply the Schur-jet integral of Lemma~\ref{lem:upper-cm-transport}
entrywise in the rational Schur matrix. After the permutation
\(\pi_\sigma(\tau)=\sigma\circ\tau\) its argument is
\[
 Z_\tau=\sigma(\pi_M)t_\sigma\overline{Y_{\pi_\sigma(\tau)}},
 \qquad \sum_{\tau,i}\rho_{\tau,i}
       =\sum_\tau\|Z_\tau\|_{\rm HS}^2=e^{v_M}(2L_a+2)t_Y,
\]
where \(\rho_{\tau,i}\) are the squared singular values of
\(Z_\tau\), in decreasing order at each place. Write \(i\) for the
pair \((\tau,i)\) in the products and sums below.
The column counts of Section~\ref{sec:marked-column-gain} vanish for
\(n_j<h<n_{j+1}\). Give the exterior powers their induced Hermitian
forms. In the Schur construction each column of height \(n_j\) uses
the unit volume vector in \(\bigwedge^{n_j}\mathbb C^{n_j}\) at the
source. For \(1\le h\le n_j\), singular value decomposition gives
\[
 \bigl\|\textstyle\bigwedge^h Z_\tau\bigr\|_{\rm op}^2
     =\prod_{0\le i<h}\rho_{\tau,i}.
\]
The Weyl form is the restriction of the exterior tensor form.
Multiplying over columns therefore bounds the squared Schur norm by
\(\prod_i\rho_i^{\lambda_i}\), including the full-height factors. For each exponent \(\lambda_i\),
\[
 \rho_i^{\lambda_i}
 \le \lambda_i!\exp\!\left(\lambda_i(v_M+L_a^{-1})
                                      +\rho_i e^{-v_M-L_a^{-1}}\right).
\]
Indeed it is the inequality \(q^n/n!\le e^q\) with
\(q=\rho_i e^{-v_M-L_a^{-1}}\). Since
\((2L_a+2)e^{-1/L_a}\le2L_a\), the square root of the
product is bounded by
\[
 \exp\!\left(
 \tfrac12\sum_i(\lambda_i/L_a+\log\lambda_i!+\lambda_i v_M)+L_a t_Y\right).
\]
In the conjugated matrix integral take an arbitrary source vector
of Weyl norm one and target covector of dual Weyl norm one. Their
pairing with the Schur matrix at \(Z\) is bounded by the displayed
quantity. Taking the supremum over these vectors gives the operator
norm for the rational Weyl metrics.

The jet integral uses the Gaussian \(e^{-\|Y\|^2/2}\)
and Lebesgue measure divided by \(\pi\) in each complex
coordinate, so the \(L_a t_Y\) term leaves \(e^{-t_Y}\). The resulting
Gaussian integral is \((2L_a+2)^{fn_jn_{j+1}}\).
The remaining character and semicharacter factors have
conjugate modulus one; an automorphism of \(\mathbb C\) can
be composed with complex conjugation to fix \(K\) without
changing the Weyl norms. The operator norm is therefore at most
\[
 \exp\!\left(\frac{S_j}{2}+C_j+fn_jn_{j+1}\log(2L_a+2)
                      +\frac1{2L_a}\sum_{\tau,i}\lambda_{j,\tau,i}\right).
\]
For large \(x\), the parameter bounds give \(q_1,f\le x^{12}\),
\(n_m\le x^6\), and \(\log(2L_a+2)\le x\). Since
\(\lambda_{j,\tau,i}\le 2a\) and \(L_a=a+1\), the last three terms in the exponent
are bounded by \(C_K(x^{24}+1)^2+x^{25}+x^{18}\le x^{50}\). This gives the bound \(e^{x^{50}+S_j/2}\) on the kernel.
\end{proof}

\subsubsection{Composition and terminal restriction}\label{sec:upper-terminal-norm}

\sectionopening{In this subsection, we combine Lemmas~\ref{lem:upper-factorial-sums}
and~\ref{lem:upper-gaussian-kernel} with the integral branching of
Section~\ref{sec:integral-terminal-branching} to bound the full
upper composition.}

\begin{proposition}[Pointwise bound after terminal restriction]\label{prop:upper-terminal-norm}
Use the untwisted coefficients \(\Psi_\varnothing\) of
Section~\ref{sec:seesaw-integral-tensor}. Fix
\(\sigma\in\operatorname{Aut}(\mathbb C)\), and suppose the source
form \(\phi\) satisfies \(\|\sigma\phi(g)\|_{\rm W}^2\le e^{K_{\rm in}}\)
at every finite adelic source point \(g\). For fixed \(d,\epsilon\)
and sufficiently large \(x\), the squared Weyl norm of the
coefficientwise conjugated restricted value at each terminal point
is at most
\[
 \exp\!\left(K_{\rm in}+A-m\mathcal R+2\sum_p g_p\log p+E_0\right).
\]
\end{proposition}

\begin{proof}
For the untwisted upper operator, first take the
class sum of the jointly invariant tensor, then
expand at those class representatives as justified in
Section~\ref{sec:short-images-proved}.
In each pair of arrows indexed by \(0\le i<m/2\), the shared
residue has \(n_{2i+1}\) coordinates at each of the \(f\) places
above \(\pi_N\), all in \(\mathbf F_N\). The two adjacent
arrow factors use the same residue. Thus opening the
\(N\)-gluing gives \(N^{f\sum_{0\le i<m/2}n_{2i+1}}\)
terms per glued product, all with unit phases. The conjugate
absolute coefficient sum is therefore at most
\[
 M^{3fm n_m^2}N^{f\sum_{0\le i<m/2}n_{2i+1}}
       \le M^{3fm n_m^2}N^{fmn_m/2}\le\exp(x^{60})
\]
for large \(x\). Use the step kernel estimate
\(\exp(x^{50}+S_j/2)\) proved above.

The count in Section~\ref{sec:terminal-classes} applies to
each definite stage of rank at most \(n_m\) with principal
level of the marked generators or a containing level,
giving at most \(\exp(O(x^{52}))\) choices per step.
Let \(u\) be the conjugated value before terminal restriction.
The triangle inequality and the product of the operator norms give
\[
 \|u\|_{\rm W}^2\le
 \exp\!\left(K_{\rm in}+\sum_j S_j+
                    2x^{60}+2mx^{50}+O(mx^{52})\right).
\]
Let \(\mathcal B_{\rm term}\) be the integral branching map of
Lemma~\ref{lem:terminal-branching-norm}. The difference of the sums of
the highest weights is \(d_\tau=a_\tau-mh_0\) at \(\tau\). The marked
restriction multiplies this map by
\(\prod_\tau\tau(\overline{\pi_N})^{-d_\tau}\). Since
\(\pi_N\overline{\pi_N}=N\), at each complex embedding its squared
operator norm is at most
\[
 e^{x^{70}}N^{-\sum_\tau d_\tau}
             =e^{x^{70}}N^{-|\Phi_a|a+fmh_0}.
\]
Combining with Lemma~\ref{lem:upper-factorial-sums} gives
\[
 \|\text{conjugated restricted value}\|_{\rm W}^2
       \le \exp\!\left(K_{\rm in}+A-m\mathcal R
                 +2\sum_p g_p\log p+E_0\right).
\]
Indeed, the extra terms satisfy
\[
 32faB+fmh_0\log N+2x^{60}+2mx^{50}+O(mx^{52})+x^{70}\le E_0/2
\]
for large \(x\), since \(\log N=O(mB)\), \(a=xb\), and
\(b\) exceeds every fixed power of \(x\).

With \(K_{\rm in}\le E_0\), the good-projector estimate
gives the archimedean bound for the short images,
using the measured identity \eqref{eq:seesaw-measured-chain}
in its integral normalization.
\end{proof}

\subsection{The integral terminal branching map}
\label{sec:integral-terminal-branching}

\sectionopening{In this subsection, we realize the restriction at the terminal definite group by
contraction in exterior powers. This gives the integral map used in
Section~\ref{sec:upper-chain-size}, with its norm controlled in the
Weyl module.}

\begin{lemma}[Integral terminal branching]\label{lem:terminal-branching-norm}
On the terminal Weyl modules the branching map is integral,
has last-block character \(\prod_\tau z_\tau^{a_\tau-mh_0}\), and has
squared operator norm at most \(e^{x^{70}}\) in the original Weyl
metrics for sufficiently large \(x\). Here
\(a_\tau=a\mathbf 1_{\Phi_a}(\tau)\) and \(h_0=r^8\).
\end{lemma}

\begin{proof}
Fix \(\tau\) and write \(\lambda,\nu\) for the descending highest
weights on \(X_m,Y_m\), respectively. The lower Harish--Chandra
parameter begins with the centered string of length \(k-1\).
For \(1\le i\le m\) its next entries are \(-w_i+\Delta/2\)
and the centered string of length \(t\) translated by \(-w_i\).
The corresponding upper string has length \(t+1\) and center
\(-w_i\). Comparing the lower entry at \(h\) with the upper
entry at \(h+1\) and subtracting the respective half-sums of
positive roots gives, for \(1\le h<n_m\),
\[
 \kappa'_\tau(h):=\nu_h-\lambda_{h+1}
  =\begin{cases}
    (\Delta-t-1)/2 & h\ge k,\quad t+1\mid h-k,\\
    0 & \text{otherwise}.
   \end{cases}
\]
At a retained height \(h>k\) the upper count is
\(\lambda_h-\lambda_{h+1}=\Delta-t-1=2\kappa'_\tau(h)\).
At \(h=k\) it is \(w_1-(k+t+1)/2\ge\kappa'_\tau(k)\),
since \(w_1=\kappa_\tau+3\Delta/2\) and \(k\le\Delta\).
Thus \(\lambda_h\ge\nu_h\ge\lambda_{h+1}\).
Of the upper columns of height \(h\), retain \(\kappa'_\tau(h)\)
and contract \(\gamma_\tau(h)=\lambda_h-\nu_h\) against the last basis vector.
For \(1\le h<n_m-1\), the lower count is
\(\nu_h-\nu_{h+1}=\kappa'_\tau(h)+\gamma_\tau(h+1)\).

The terminal Weyl diagram has the two sets of columns
prescribed by the mark: in the first set contract each
column against the last unit basis vector, reducing its
height by one, and in the second set retain the height.
The map on the ambient product of exterior powers is
the corresponding tensor of contractions and projections
to the first block. Each of these maps has operator norm
at most one.

After projection onto the desired Weyl
summand it gives the normalized complex branching map.
The target norm here is the tensor-induced Weyl norm.
On lower evaluation vectors, the adjoint of the ambient
contraction wedges the shortened columns with the same last
unit basis vector. The Hilbert adjoint of the branching map
is obtained by projecting this extended tensor onto the upper
Weyl subspace. Before projection the pairings are the
products of the original minors by exterior Cauchy--Binet. A retained column of full first
block height contributes a determinant to the pairing
and is absorbed by its determinant character. This is
the tensor isometry on the spanning evaluation vectors.
For polynomial weights, the one-variable specialization of
the Schur branching formula assigns each interlacing
\(\nu\) multiplicity one and last-variable exponent
\(|\lambda|-|\nu|\) \cite[Ch.~I, (5.8)--(5.9)]{MacdonaldHall}.
A common determinant twist gives the same rule for integral
highest weights. Hence the nonzero map spans the branching line.

The integral normalization is needed for the gauge
comparison. In the minor polynomial model, its test
against the highest evaluation vector is the product
of shifted leading minors in the contracted columns
and unshifted leading minors in the retained ones.
After a single permutation of the first-block covectors,
all its columns begin with the same initial segment of length
\(\min(h,q-1)\), where \(h\) is the column height
and \(q=k\), the threshold below which every column
is contracted.

Remove the first \(q-1\) covectors, truncating
at the rank minus one if necessary. If \(L\) bounds the
number of boxes left, one can clear the indicated
highest-vector polynomial by a positive integer
\(c\le L^{3L}\), with \(c=1\) for the empty diagram.
Put \(p_\tau=\min(k-1,n_{\rm low}-1)\), where
\(n_{\rm low}=n_m-1\), and let \(H=\sum_\alpha H_\alpha X^\alpha\)
be the product of leading minors of the shortened lower diagram.
Its degree and the clearing integer are
\[
 d=\sum_{\tau}\sum_{1\le h<n_{\rm low}}
       (h-p_\tau)_+\bigl(\kappa'_\tau(h)+\gamma_\tau(h+1)\bigr),
 \qquad c=\langle H,H\rangle_{\rm Fock}
         =\sum_{|\alpha|=d}\alpha!\,|H_\alpha|^2 .
\]
Here \(\alpha!=\prod_j\alpha_j!\) and \(d\le L\).
If \(d=0\), then \(H=1\) and \(c=1\). Otherwise the determinant
expansion bounds \(\sum_\alpha|H_\alpha|\) by
\(\prod_{\rm col} h!\le L^L\), and \(\alpha!\le d!\le L^L\).
Consequently
\[
  1\le c\le d!\left(\sum_\alpha |H_\alpha|\right)^2\le L^{3L},
  \qquad 2\log c\le 6L\log L .
\]

For the clearing property, the Fock form in the shortened
minor basis \((P_i)\) is proportional to the \emph{dual} of the
tensor-induced Weyl form by unitary invariance and irreducibility.
Write \(G_{\mathrm{sh}}\) for the Weyl Gram matrix, so its dual
form in this basis is \(G_{\mathrm{sh}}^{-1}\).
The highest minor product has dual Weyl norm one, so the Fock
matrix is \(cG_{\mathrm{sh}}^{-1}\). If an integral product of
minors has coefficient column \(p\), then
\[
 b_i=\langle P_i,\textstyle\sum_j p_jP_j\rangle_{\rm Fock}\in\mathbb Z,
 \qquad G_{\mathrm{sh}}b=cp .
\]
This proves clearing on the shortened diagram. Put \(q'=k-1\).
The lower diagram has no nonempty column of height below \(q'\),
by its column counts above. In the column tensors let \(J\) restore
the first \(q'\) basis vectors by exterior multiplication in each
of these columns, including a shortened column of height zero.
Write \(W_{\rm sh},W_0\) for the shortened and lower Weyl spaces and
\(\Pi_{\rm sh},\Pi_0\) for their orthogonal projections.
Evaluation at \(\operatorname{diag}(I_{q'},Z)\) gives
\[
 J\operatorname{ev}_{\rm sh}(Z)
      =\operatorname{ev}_0(\operatorname{diag}(I_{q'},Z)).
\]
Conversely write a lower evaluation array in blocks
\(X=\left(\begin{smallmatrix}A&D\\ C&E\end{smallmatrix}\right)\), with
\(A\) of size \(q'\). If \(u\) is the number of restored columns at
this place, expansion of their minors on \(\det A\ne0\) gives
\[
 J^*\operatorname{ev}_0(X)
     =(\det A)^u\operatorname{ev}_{\rm sh}(E-CA^{-1}D).
\]
As evaluation vectors span, polynomial continuation and tensoring
give \(JW_{\rm sh}\subset W_0\) and \(J^*W_0\subset W_{\rm sh}\).
Thus \(\Pi_0J=J\Pi_{\rm sh}\). The shifted minor product uses
the restored column tensor, up to the signs of the chosen permutations.
Its projected vector multiplied by \(c\) is integral, since
\(J\) is integral and the shortened vector has already been cleared.
The integral left inverse of the standard-tableau embedding gives
integral coordinates in the original lower Weyl basis.

\smallskip
\indent\textit{Integral branching columns.}
Let \(\gamma_\tau(h)\) and \(\kappa'_\tau(h)\) be the numbers of
contracted and retained columns, respectively, of height \(h\) in the
upper terminal diagram. Write \(P_j(Y)\) for the integral standard
minor basis on the upper marked array, and \(P_i^0(X)\) for that on
the lower one. Put
\[
 D(X)=\prod_\tau\det(X_\tau)^{\kappa'_\tau(n_{\rm low})},\qquad
 \mathcal A=\left\{D(X)\sum_i(G_0 b)_iP_i^0(X):
                           b\in\mathbb Z^{d_0}\right\},
\]
where \(n_{\rm low}\) denotes the lower rank and \(G_0\) is its
rational Weyl Gram matrix in the integral tableau basis. Write
\(\mathcal P_0(b)=\sum_i(G_0b)_iP_i^0(X)\). Then
\(\mathcal A=D(X)\mathcal P_0(\mathbb Z^{d_0})\).
In the marked minor model \(G_0=\mathsf F_0^{\mathsf t}\mathsf F_0\) with
\(\mathsf F_0\) the integral basis matrix, so \(\mathcal A\) is an
additive subgroup of \(\mathbb Z[X]\).

Let \(\mathcal K(X,Y)\) be the product of the leading minors in
\(\operatorname{diag}(X_\tau^{\mathsf t},1)Y_\tau\), putting its
last covector first in the contracted columns and last in the retained
columns, in the chosen order of the covectors. Let \(c>0\) be the clearing
integer already obtained from the shortened diagram and let
\(\eta\in\mathbb Z^{d_0}\) be the corresponding vector of the shifted minor product
in the lower Weyl coordinates. Straightening in the upper variable
writes
\[
                  c\,\mathcal K(X,Y)=\sum_j f_j(X) P_j(Y).
\]
The point to prove is \(f_j\in\mathcal A\), since coefficients in
\(\mathbb Z[X]\) alone leave the lower Weyl Gram denominator unaccounted for.

First suppose at every place that the last covector of \(Y_\tau\) is
\((t_\tau,0,\ldots,0)\), and let \(g_\tau\) be its upper first
square block. Laplace expansion along the last covector in each
contracted minor gives \(t_\tau\) per contracted column. Retained
columns of full lower height contribute
\(\det(g_\tau)^{\kappa'_\tau(n_{\rm low})}\) in addition to \(D(X)\).
All other minors are those of the lower highest polynomial
evaluated at \(g_\tau^{\mathsf t}X_\tau\), with the same covector
permutation as for \(\eta\). The contracted minors use columns \(2,\ldots,h\) of \(g_\tau\)
after Laplace expansion, hence covectors \(2,\ldots,h\) after transposition.
The retained ones use covectors \(1,\ldots,h\). This gives the mixed
shifted and unshifted coefficient represented by \(\eta\).
Hence \(c\,\mathcal K(X,Y)\) is
\(D(X)\mathcal P_0\) of the integral polynomial
vector obtained by applying the lower integral Schur matrix
\(\rho_0^{\rm Schur}(g)\) to \(\eta\) and multiplying by
the displayed powers of \(t_\tau,\det(g_\tau)\).
The identity holds over the polynomial ring in the entries of
\(Y\).

For general \(Y\), write \(t_\tau=Y_{\tau,\rm last,1}\).
At each place replace column \(1\) by \(t_\tau\) times that
column, and column \(j>1\) by
\(t_\tau Y_{\tau,j}-Y_{\tau,\rm last,j}Y_{\tau,1}\).
The new last covector is \((t_\tau^2,0,\ldots,0)\).
Each leading minor of height \(h\) acquires exactly \(t_\tau^h\),
since only earlier columns were added. Thus \(Y^\mu\,c\mathcal K(X,Y)\)
is \(D(X)\mathcal P_0\) of a vector of integer
polynomials in \(Y\), with \(Y^\mu\) the product of these fixed
monomial factors. For every \(Y^\delta\) the coefficient of
\(Y^{\mu+\delta}\) in this identity shows that
\([Y^\delta](c\mathcal K)\in\mathcal A\). This comparison takes
place over \(\mathbb Z\) and divides no coefficient by an entry of
the array.

For the integral coefficient comparison, order the variables
first by column and within a column by increasing covector, using
the earliest variable first in lexicographic monomial order.
The leading monomial of a flag minor is its diagonal monomial
with coefficient \(1\). The leading monomial of a standard
tableau product identifies the multiset of entries in every
horizontal part of the tableau, by counting the corresponding variables in each
matrix column.

The weakly ordered horizontal part of the tableaus determine the
tableau from these multisets. Thus the standard tableau products
have pairwise distinct monic leading monomials.
In any relation with coefficients in an additive group \(H\),
take a maximal leading monomial among the nonzero coefficients.
Its coefficient must be zero, a contradiction. Apply this with
\(H=\mathbb Z[X]/\mathcal A\) to the last coefficient statement.
Every \(f_j\) lies in \(\mathcal A\), so write
\(f_j=D(X)\mathcal P_0(b_j)\) with \(b_j\in\mathbb Z^{d_0}\).

The \(b_j\) are the columns of the branching matrix \(B\) in the
original Weyl bases. With \(\operatorname{ev}_+(Y)=(P_j(Y))_j\)
as a column vector, its defining identity is
\[
 D(X)\mathcal P_0\bigl(B\,\operatorname{ev}_+(Y)\bigr)
                        = c\,\mathcal K(X,Y).
\]
At the identity lower array this is \(c\) times the prescribed
highest coefficient. It is nonzero as a polynomial of \(Y\),
being a product of nonzero coordinate minors. Thus \(B\ne0\). Substituting
\(Y\mapsto\operatorname{diag}(g,s)Y\) in this identity and expanding
the contracted minors gives
\[
 B\,\rho_+^{\rm Schur}(\operatorname{diag}(g,s))
  =\left(\prod_\tau
     s_\tau^{\sum_h\gamma_\tau(h)}
     \det(g_\tau)^{\kappa'_\tau(n_{\rm low})}\right)
       \rho_0^{\rm Schur}(g)B.
\]
Indeed the first-block substitution on the kernel is
\(X_\tau\mapsto g_\tau^{\mathsf t}X_\tau\), which supplies the
displayed full-height determinant.

The evaluation vectors span,
and \(D(X)\mathcal P_0\) is injective in characteristic
zero, so this is an operator identity. In the present application
\(\kappa'_\tau(n_{\rm low})=0\), and the common determinant exponent
is the last entry of the terminal highest weight,
\[
 e_\tau=\lfloor n_{m-1}/2\rfloor-w_m(\tau),
 \qquad n_j=k+j(t+1).
\]
Incorporating \(\det(\operatorname{diag}(g,s))^{e_\tau}\)
therefore replaces the power of \(s_\tau\) by
\[
 B_\tau=e_\tau+\sum_h\gamma_\tau(h)
        =|\mu(X_m)_\tau|-|\mu(Y_m)_\tau|.
\]
Here \(|\mu|\) denotes the sum of the entries of the highest weight,
including its determinant exponent in each entry. Each contracted
column loses one box. To evaluate the sum explicitly, put
\(c_*=h_0-(t+1)/2\). The contracted column counts at heights \(1\),
\(k\), and \(k+i(t+1)\) for \(1\le i<m\) are respectively
\(a_\tau\), \(w_1(\tau)-\lfloor n_1/2\rfloor-c_*\), and \(c_*\).
Consequently
\[
 B_\tau=a_\tau+w_1(\tau)-w_m(\tau)
   +\lfloor n_{m-1}/2\rfloor-\lfloor n_1/2\rfloor+(m-2)c_*
   =a_\tau-mh_0,
\]
since \(w_m(\tau)-w_1(\tau)=(m-1)2h_0\) and \(t+1\) is even.
For a lower evaluation vector with nonzero square-block
determinants, form the extended column tensor divided by the
product of the full-height determinant powers.

By exterior Cauchy--Binet
the pairings of these divided tensors equal those of the lower
evaluation vectors. The latter span the lower Weyl module, so
this defines an isometry into the upper ambient column tensor
space. The pairing identity above identifies \(B\) with \(c\)
times the adjoint of this isometry composed with the upper
isometric tensor inclusion. Thus \(\|B\|_{\rm W}^2\le c^2\).
No Gram inverse is used in the finite-coordinate contraction.

In the lower diagram the count at height \(h\ge k\) is
\(\kappa'_\tau(h)+\gamma_\tau(h+1)\le\Delta\).
Indeed at most \(\Delta/2\) columns of any height are retained,
and at most \(\Delta/2\) columns of any height strictly above
\(k\) are contracted. The contracted columns initially of
height \(k\) fall to height \(k-1\) and leave no boxes after
removing the first \(k-1\) covectors. Hence
\[
 \sum_\tau\sum_{k\le h<n_m-1}h
           \bigl(\kappa'_\tau(h)+\gamma_\tau(h+1)\bigr)
       \le L:=f n_m^2\Delta,\qquad 6L\log L\le x^{70}
\]
for sufficiently large \(x\).
The last block character of the contraction is
\(\prod_\tau z_\tau^{B_\tau}\), where \(B_\tau\)
is the difference in the total box counts between
the two terminal diagrams, with their prescribed
determinant weight included. The integral branching operator therefore has squared norm at most
\(\exp(x^{70})\) in the original Weyl metrics.
\end{proof}

\subsection{Norms and index after normalization}\label{sec:normalized-theta-length-index}

\sectionopening{In this subsection, we normalize the image of the Poincar\'e map by a scalar common to the
whole family. The estimates of Sections~\ref{sec:short-normalization}
and~\ref{sec:upper-chain-size} then yield bounds for both the norm and
the index in Proposition~\ref{prop:marked-upper-estimates}.}

\begin{proposition}[Normalization of length and index]\label{prop:shortness-normalization}
Suppose the following estimates hold for the chosen arithmetic data.
Let \(U_g:S\to V\) be the translates of the unscaled
projected Poincar\'e map, with the scalar of the seesaw
identity removed, and \(d_X\) the dimension of the full
source before the ramified restriction.
By Section~\ref{sec:ramified-source}, \(d_X\le2\dim S\).
\begin{enumerate}
\item There is a spanning set of everywhere integral forms \(\phi\in S\)
such that, for every \(g\in G\) and \(\sigma\in\operatorname{Aut}(\mathbb C)\),
\[
  \|\sigma\Theta_1 U_g\phi\|^2
  \le \exp\left(A-m\mathcal R+2\sum_{p\in F}g_p\log p
                             +2E_0+x^{99}\right).
\]
\item There are \(e_p\ge0\) supported on \(F\),
with \(\sum_p e_p\log p\le E_0\).
At each coefficient place above \(p\), any finite tuple of
integral forms in \(S\) can be cleared into a submodule of \(S\)
by a matrix over the valuation ring with determinant valuation
at most \(d_Xe_p\). That submodule works for all translates
and all twists of level prime to \(p\). Its images under
\(\Theta_\xi U_g\) have gauge at most \(p^{e_p-g_p}\)
for every such twist and translate, where the unit gauge
defines the integral lattice.
\end{enumerate}
Then the maps
\[
  P_g=c_B U_g,\qquad c_B=\prod_{p\in F}p^{-\lfloor g_p-e_p\rfloor}
\]
satisfy the length and index estimates of
Proposition~\ref{prop:marked-upper-estimates}. The clearing matrices for the
index work for every twist of level prime to the coefficient prime.
For every \(g\), \(\operatorname{im}P_g=\operatorname{im}U_g\).
\end{proposition}

\begin{proof}
Normalize \(v(p)=1\). Above \(p\in F\) the gauge of each
cleared image is multiplied by \(p^{-v(c_B)}\), and
\[
 e_p-g_p-v(c_B)=e_p-g_p+\lfloor g_p-e_p\rfloor\le0.
\]
For \(p\notin F\), \(|c_B|_p=1\). Thus the same clearing
matrices give integral images for every allowed twist.
For each entry of \(y\) choose an integral preimage and its
translate. Group the columns by translate \(g\), and let \(U_{\kappa,g}\)
clear the tuple of preimages in that group, for the coefficient place
\(\kappa\mid p\). In this ordering take
\(U_\kappa=\bigoplus_gU_{\kappa,g}\). For every allowed \(\xi\),
linearity of \(\Theta_\xi P_g\) makes the columns in that block integral,
and in the original ordering the same matrix is conjugated by the
ordering permutation. Thus
\[
 v_\kappa(\det U_\kappa)
   =\sum_{g:\,\text{nonempty block}}v_\kappa(\det U_{\kappa,g})
   \le |t|d_Xe_p .
\]
Consequently
\[
 \operatorname{Ind}(y)
 \le |t|d_X\sum_p e_p\log p
 \le 2|t|\dim S\,E_0 .
\]

For the archimedean bound, the floors give
\[
 \log c_B\le -\sum_{p\in F}g_p\log p+E_0+\sum_{p\in F}\log p,
 \qquad \sum_{p\in F}\log p\le x_1^2+\log N\le b.
\]
The last inequality follows from \(x_1\le e^W\), \(B\ge W^6\),
and \(\log N=O(mB)\) for large \(x\). Since \(c_B\in\mathbb Q_{>0}\),
\[
 \begin{aligned}
 \|\sigma\Theta_1P_g\phi\|^2
 &= c_B^2\|\sigma\Theta_1U_g\phi\|^2\\
 &\le \exp(A-m\mathcal R+4E_0+2b+x^{99})
 \le \exp(A-m\mathcal R+L).
 \end{aligned}
\]
Here \(4E_0+2b+x^{99}\le faB^4=L\) for large \(x\).
The equality of the images follows from \(c_B\ne0\).
\end{proof}

Section~\ref{sec:short-images-proved} verifies the local
hypothesis for the same projected map. The seesaw identifies
the upper chain, and the local gauge estimate is preserved
by the unnormalized good projection and translation.

\section{The normalized Poincar\'e map}
\label{sec:period}

\sectionopening{In this section, we define the Poincar\'e map, specify the
measures in its orbital expansion, and compute its Petersson blocks.
Section~\ref{sec:full-orbital-blocks} uses these blocks, and
Section~\ref{sec:seesaw-normalization} compares the lifts of the map
with the theta construction.}

\subsection{The finite coordinates}
\label{sec:period-finite-coordinates}

\sectionopening{In this subsection, we use the generators of Sections~\ref{sec:marked-level-prime-selection} and~\ref{sec:different-additive-character-scales} to choose the finite point and identify the prescribed level in lattice coordinates.}

Let \(G_{\rm ad}\) be the ambient unitary group, and write
\([G_{\rm ad}]\) and \([R]\) for the rational quotients.
The following choices fix the covector at each scale of Section~\ref{sec:datum}.

For the finite scale, let \(D_{\rm rel}=\Phi'_{q_1}(\zeta_{q_1})\)
and \(\omega_K=(1+\sqrt{-d})/2\). Define the finite idele
\(\alpha_{\rm W}\) to have component \(D_{\rm rel}^{-1}\)
at places dividing \(\omega_K\), and \(1\) elsewhere.
Put \(j_{\rm W}=-1/\sqrt{-d}\). Every prime of \(q_1\)
divides \((d+1)/4=\omega_K\bar\omega_K\), by the fixed
congruence on \(d\), and \(D_{\rm rel}\) divides \(q_1\)
by differentiating \(Z^{q_1}-1\) at \(\zeta_{q_1}\).
The two ideals of \(\omega_K,\bar\omega_K\) are coprime,
since their generators sum to one.

Conjugation preserves
the different ideal. Thus, place by place,
\[
 j_{\rm W}\alpha_{\rm W}\bar\alpha_{\rm W}\widehat{\mathcal O}_E
                                  =\mathfrak D_{E/\mathbb Q}^{-1}
                                                      \widehat{\mathcal O}_E .
\]
Let \(c_M\) be the finite idele equal to the chosen
generator \(\bar\alpha\) at its chosen places and to one
elsewhere. For \(a_{\rm f}=\alpha_{\rm W}/\bar c_M\) set
\[
                  u=(a_{\rm f}/\bar a_{\rm f})^{m/2},
                  \qquad \eta=u^{-1} I_{X_0}.
\]
This is a unitary finite scalar with the required grading.

With \(\varrho=m/2-1\), the rational form \(Y_0\) has
positive definite \(X_0=E^k\) and the ordered string
\[
 e_0,\ldots,e_{\varrho-1},z,e_{\varrho-1}^*,\ldots,e_0^* .
\]
The pairing of each \(e_a,e_a^*\) is one, the norm
of \(z\) is \(-N\), and the remaining string pairings
vanish. Take the generic shift along the ordered string
with constant \(c_{\rm gen}=-(j_{\rm W}M\delta_E)^{-1}\).
It sends \(z\) to \(-Nc_{\rm gen}e_{\varrho-1}^*\) and the
other nonfinal string vectors to \(c_{\rm gen}\) times their
successors, and it kills the final vector and \(X_0\).
The constant belongs to \(F_0^\times\) since both
\(j_{\rm W}\) and \(\delta_E\) are skew.

In the finite coordinates let \(K_L\) be the integral
group, \(J_L\) the kernel of its reduction, and \(H=U(X_0)\)
the definite factor of \(R=U\rtimes H\), and let
\(J_H=\iota_H^{-1}(J_L)\). We first compute the finite
isometry from the original lattice. Write \(L\)
for its orbital basis matrix, with the distinguished
column of \(X_0\) replaced by
\[
 v_0=x_0/\bar\pi_N+z/N,\qquad N=\pi_N\bar\pi_N .
\]
On \((v_0,z)\) the Gram matrix is
\(\left(\begin{smallmatrix}0&-1\\-1&-N\end{smallmatrix}\right)\).
The other \(X_0\)-columns and the hyperbolic pairs retain
their integral unimodular Gram matrices. Hence \(L\)
is a basis of an integral unimodular lattice, including
at the primes over \(N\).

Write \(\iota_{\rm rat}\)
and \(\iota_L=L^{-1}\iota_{\rm rat}L\) for the definite
embedding in rational and orbital coordinates. In the
graded basis the string columns are multiplied by \(u\).
The glued column becomes \(x_0/\bar\pi_N+uz/N\).
Thus the graded basis matrix is \(u\iota_{\rm rat}(\eta)L\).
It has the same Gram matrix as \(L\). Choose an integral
change to an orthonormal basis locally. At split pairs a
basis on one component and its Gram dual on the other
give such a change. At an unramified nonsplit place a
unit-norm line exists: if every residue norm were zero,
polarization with all residue scalars would make the
form zero by the nondegenerate residue trace pairing.
Lift the line, use surjectivity of the local unit norm
to scale its norm to one, and split off its unimodular
complement. This gives the change in every rank, also
in residue characteristic two.

Right multiplication by a standard integral unitary
matrix preserves the orthonormal Gram matrix. At each
chosen split pair choose its first component to correct
the reduction of the change of basis to the identity
at the chosen place. The second component is forced by
unitarity, and reduction is prescribed only at the chosen
place of the pair. The integral general linear reduction
there is surjective. 
Thus the orthonormal finite point
of this covector can be chosen as
\[
 x_f=u\,\iota_{\rm rat}(\eta)L\gamma_0,
 \qquad \gamma_0\in\operatorname{GL}_r(\widehat{\mathcal O}_E),
 \qquad \gamma_0\equiv I\text{ at each chosen place.}
\]
As part of fixing the original space, choose this \(x_f\)
before forming any of its period maps. In its standard
coordinates define
\[
 \begin{aligned}
 \mathfrak f(k)
 &=\iota_L(\eta)^{-1}L^{-1}x_f kx_f^{-1}L\iota_L(\eta)\\
 &=\gamma_0 k\gamma_0^{-1}.
 \end{aligned}
\]
This equivalence preserves integrality and the reductions at the
chosen places, so \(\mathfrak f(J)=J_L\). Indeed, let \(J_0\) be the Gram matrix in the rational basis above and
\(J_w\) the reduction of \(L^*J_0L\) at a chosen split place \(w\mid M\).
The equation \(\gamma_0^*(L^*J_0L)\gamma_0=I\) and
\(\gamma_{0,w}\equiv I\) give
\(\overline{\gamma_{0,\bar w}}^{\mathsf T}J_w=I\) in the residue
field. Thus the opposite action is the inverse adjoint for this
same Gram matrix. The definite embedding
reads exactly \(\iota_L\) under \(\mathfrak f\), since
\(\eta\) is central in that definite factor. If a rational
term is read as \(\gamma_{\rm std}=x_f^{-1}\gamma x_f\)
and \(\gamma_L=L^{-1}\gamma L\), then
\(\mathfrak f(\gamma_{\rm std})=\eta_H^{-1}\gamma_L\eta_H\)
with \(\eta_H=\iota_L(\eta)\). For a representative
\(c^\circ\) of \(H(F_0)\backslash H(\mathbb A_{F_0,f})/J_H\),
the standard class slice \(a_c\) embeds \(c^\circ\eta^{-1}\).
Its image is \(\eta_H^{-1}h_c\), where \(h_c=\iota_L(c^\circ)\).
These comparisons hold before choosing any translate.

\subsection{Class slices and quotient measure}
\label{sec:period-quotient-measure}

\sectionopening{In this subsection, we decompose the rational quotient using the finite coordinates of Section~\ref{sec:period-finite-coordinates}.}

In the chosen lattice basis \(A\oplus(X_0\oplus Ez)\oplus A^*\),
the matrix of a Bessel element \(u\iota_H(a)\) on the
entire middle diagonal block is that of \(\iota_H(a)\).
Indeed \(u\) induces the identity there, also after conjugation
by the middle change of basis used to glue the last column.
On the two outer blocks \(\iota_H(a)\) is the identity.
Apply this to the element and its inverse. Integrality and
congruence to one on the glued middle block then hold for the
embedded Levi part, with its full \(z\)-covector included. Removing
that part gives \(u\in U\cap J_L\). Transporting through the
change of basis gives \(J_R=(U(\mathbb A_{F_0,f})\cap J)\rtimes J_H\).

For \(n\iota_H(a)\in R(\mathbb A_{F_0,f})\), write
\(a\eta=\delta c^\circ j_H\), with \(\delta\in H(F_0)\)
and \(j_H\in J_H\). Choose \(u\in U(F_0)\) with
\(\iota_H(a)^{-1}u^{-1}n\iota_H(a)\in U\cap J\).
The condition on \(u\) is open about \(n\) in the finite
adeles. The polynomial exponential coordinates of \(U\)
and additive approximation over \(F_0\) give such a rational
point. The rational element \(\iota_H(\delta^{-1})u^{-1}\)
moves the finite point to \(a_c J_R\), since \(\eta\) is central
in the Levi.

Conversely any identification between two such
slices identifies their definite classes by taking the Levi
part. At the same class the rational Levi part is one by
freeness of the marked definite level. The remaining
stabilizer is the original \(U_c\). Therefore
\[
 [R]/J_R=\coprod_c U_c\backslash R_\infty .
\]
Each unipotent quotient is compact by the covector boxes of
Section~\ref{sec:marked-class-covolume}. The real Levi is
compact and there are finitely many classes.

The left
\(U_c\)-translates of the reduced cutoff \(\beta_c\) sum to
one by Section~\ref{sec:marked-full-to-cut}. Write \(v_R\)
for the finite volume of \(J_R\) including the positive
scalar of the Bessel Haar decomposition, and \(v_G\) for
the volume of \(J\) in the finite factor of the Petersson measure.
For its real factor use \(\prod_{v\mid\infty} dg_v\), where
\(dg_v\) has identity density \(1/\operatorname{vol}U(r)\) in the
skew-Hermitian coordinates of Section~\ref{sec:real-formal-degree-factor}.
This fixes the finite factor, including its scalar, before the
Poincar\'e map is formed. The slice formula for every integrable
right \(J_R\)-invariant \(Q\) is
\[
 \int_{[R]}Q=v_R\sum_c\int_{R_\infty}\beta_c(s)Q(s,a_c)\,ds .
\]

\subsection{The real point and stationary translate}
\label{sec:period-real-point}

\sectionopening{In this subsection, we fix the real chart and place the stationary point of Section~\ref{sec:real-marked-filling} in that chart.}

Use the signed scales of Section~\ref{sec:marked-schur-orbits}.
At \(v\) let \(J_0\) be the rational Gram matrix and let \(J_1\)
replace its entry \(-N\) by \(-1\). Take \(D_v\) diagonal
with entries \(\kappa_v^{\varrho-a}/\sqrt N\) on \(e_a\),
their reciprocals on \(e_a^*\), \(N^{-1/2}\) on \(z\), and
one on \(X_0\). Then \(D_v^*J_0D_v=J_1\).
Let \(p_v\) be the Euclidean unitary matrix whose columns
are the normalized sums and differences of the hyperbolic
pairs, the basis of \(X_0\), and \(z\), ordered by the
prescribed signs. Choose the real components \(x_v\) of the
adelic point by
\[
 x_v=D_vp_v,\qquad
 x^{\rm pt}=((x_v)_{v\mid\infty},x_f),\qquad
 x_v^*J_0x_v=p_v^*J_1p_v=\varepsilon_v.
\]
Here \(x_f\) is the corrected finite point chosen above, with
the same reduction and principal level at the prescribed
places. The real chart satisfies
\[
 \iota_v(g)=p_vgp_v^{-1},\qquad
 k_v=D_v^{-1}x_vp_v^{-1}=1,\qquad T_v(g)=\iota_v(g).
\]
The isomorphism \(\iota_v\) preserves the specified Lie
algebra inner products and Haar. The rational matrix
\(\gamma\) acts in the \(J_1\)-coordinates by
\(D_v^{-1}\Phi_v(\gamma)D_v\).

Let \(x_v^\star\) be the stationary point of
Section~\ref{sec:real-marked-filling}. Its point in the
standard signed coordinates and its adelic realization are
\[
 g_{0,v}=\iota_v^{-1}(x_v^\star),\qquad
 g_{0,\infty}=(g_{0,v})_v,\qquad g_0=(g_{0,\infty},1).
\]
In rational coordinates \(x_vg_{0,v}=D_vx_v^\star p_v\).
The Bessel coefficient is evaluated at
\[
 (x_v^\star)^{-1}\iota_v(s_v)T_v(g_v)
                        =\iota_v(g_{0,v}^{-1}s_vg_v).
\]

The character \(\Psi\) on \(R\) is trivial on the Levi and is
the adelic character at \(-\sigma/(M\delta_E)\) on \(U\). Here
\(\sigma\) is the simple-root sum and \(\delta_E\) the chosen
generator of the different. In the grading the simple-shift
coefficient \(c_{\rm gen}\) and the Weil scalar \(j_{\rm W}\)
satisfy \(j_{\rm W}c_{\rm gen}=-(M\delta_E)^{-1}\).
The trace of the shift against a Bessel unipotent has two
contributions at each adjacent pair of basis positions.

The dual entry is the conjugate of the corresponding entry
of the inverse unipotent, by unitarity. The first
superdiagonal sum of the inverse is \(-\sigma\), so the trace
is \(c_{\rm gen}(\sigma-\bar\sigma)\). Since the product
\(j_{\rm W}c_{\rm gen}\) is purely imaginary, the Weil
argument \(j_{\rm W}c_{\rm gen}(\sigma-\bar\sigma)/2\)
has the same real trace as \(j_{\rm W}c_{\rm gen}\sigma\).
This gives the character of the original graded period.

Use the additive character of \(\mathbb A_E/E\) whose factor
at a complex place is \(z\mapsto\exp(-2\pi i\,2\operatorname{Re}z)\).
Write \(z=-\sigma/(M\delta_E)\). The signed chart divides the
simple-root sum by \(M\Phi_v(\delta_E)/(2\pi i)\), giving
\(\alpha_{\Psi,v}=-2\pi i z_v\). Thus
\[
 \exp(\alpha_{\Psi,v}-\bar\alpha_{\Psi,v})=\Psi_v(s_v),\qquad
 \prod_{v\mid\infty}\exp(-\alpha_{\Psi,v}+\bar\alpha_{\Psi,v})
                         =\Psi(s_\infty,1)^{-1}.
\]
The second product occurs in the Bessel average because
its integrand uses the inverse action of the Bessel group.
At the finite places, \(e_a,z\) belong to the glued lattice
and each coordinate functional along \(e_a\) is integral there.
Consequently the simple-root entries of a principal-level
unipotent belong to \(M\widehat{\mathcal O}_E\).
Conjugation by the definite Levi preserves these entries.
The inverse different annihilates \(\widehat{\mathcal O}_E\)
under the trace character, so \(\Psi_f\) is trivial on \(J_R\).

Take \(w_v=B_{0,v}\xi_v/\|B_{0,v}\xi_v\|\), the unit highest
vector in the compact value space \(I_v\) from
Section~\ref{sec:real-marked-filling}. It is the vector on which
\(\sigma_S(s)^{-1}\) acts inside the local average \(A_v\) of
Section~\ref{sec:real-cut-error}. Put
\(a_v=\sqrt{\dim I_v}/\|A_v\|_2\), and let \(d_v\) be the formal degree. Use the reproducing kernel
\(e=\prod_v d_v\bar c_v\), with \(c_v\) the normalized
coefficient in the original mark. Write \(C_{\rm W}\) for
the Weyl-to-Bessel isomorphism in conjugate coordinates.
For the unitary Levi action \(\pi_H=B_0 S B_0^{-1}\) in
Weyl coordinates use \(C_{\rm W}=\overline{B_0}\) on the
conjugate coordinates.

Unitarity gives
\[
 (C_{\rm W}\rho_{\rm conj}(h)z)^{\mathsf T}
    =(C_{\rm W}z)^{\mathsf T}\pi_H(h)^{-1}.
\]
At each real place the chart sends \(u\iota_H(h)\) to the graph of
its Levi component. The inverse reads the ambient group point from the
first coordinate and the Levi action from the prescribed quotient of
the flag. These maps are continuous group isomorphisms. Thus the
product of the local graph measures of Section~\ref{sec:real-cut-error}
pulls back to \(C_\infty ds\), with \(0<C_\infty<\infty\) by
uniqueness of Haar measure. Set
\[
 w=\bigotimes_v w_v,\qquad
 t_0(z)=C_\infty\frac{\prod_v a_v}{\prod_v d_v}
                              (C_{\rm W}z)^{\mathsf T}w .
\]
The factors of the product average at \(s=u\iota_H(h)\) are
\(\overline{e(g_{0,\infty}^{-1}sx)}/\prod_v d_v\), the wave
\(\Psi(s)^{-1}\), and \(\pi_H(h)^{-1}w\), besides the
positive factors \(a_v\). Tensor the absolutely integrable
local averages and invert \(s\) in the unimodular Bessel group.
For \(r=u\iota_H(h)\) put
\[
 W_{t,\phi}(r)=\Psi(r)t\bigl(\rho_{\rm conj}(h_\infty^{-1})
                                              \phi(h_f)\bigr).
\]
The evaluation of \(R_H(\eta)\psi\) at \(a_c\) is
\(\psi(c^\circ)\) and \(\Psi(a_c)=1\). After inversion,
the original full Bessel vector therefore satisfies
\[
 (C_{\rm W}\psi(c^\circ))^{\mathsf T}W(x)
  =\int_{R_\infty}\overline{e(g_{0,\infty}^{-1}s^{-1}x)}
                         W_{t_0,R_H(\eta)\psi}(s,a_c)\,ds .
\]

\subsection{The measured period and change of level}
\label{sec:period-measured-pairing}

\sectionopening{In this subsection, we use the point of Section~\ref{sec:period-real-point} and the measure of Section~\ref{sec:period-quotient-measure} to identify the measured pairing.}

At a fixed finite level, the dual real test space is the image of
right convolution by \(\bar e\). For a bounded vector \(Y\) in this
space, take its representative
\[
 Y^\circ(x)=\int_{G_\infty}\bar e(a)Y(xa)\,da,\qquad
 |Y^\circ(xh)-Y^\circ(x)|
 \le \|Y\|_\infty\,\|\bar e(h^{-1}\,\cdot)-\bar e\|_1
 \quad(h\in G_\infty).
\]
Each finite-level slice is an open quotient of \(G_\infty\) by a
discrete subgroup, so the integral is independent of the bounded
representative on that slice. Translation continuity in \(L^1\)
makes \(Y^\circ\) continuous in the real variable, and
\(Y^\circ=Y\) almost everywhere by the reproducing identity of
Section~\ref{sec:real-reproducing-coefficient}. We use \(Y^\circ\)
for period evaluations and write it as \(Y\).

For such a test at the principal level, absolute periodization and
unfolding give
\[
 \int_{[G_{\rm ad}]}Y\,\mathcal P_{\rm ser}(\psi)
  = v_G\sum_c\iint\beta_c(x)Y(x,a_c)
       \overline{e(g_{0,\infty}^{-1}s^{-1}x)}
       W_{t_0,R_H(\eta)\psi}(s,a_c)\,ds\,dx .
\]
Both \(Y\) and the period coefficient are invariant
under the respective right levels on this class.
Rational invariance shows that the double integrand
apart from \(\beta_c\), denoted \(\mathcal K(s,x)\),
satisfies \(\mathcal K(us,ux)=\mathcal K(s,x)\)
for \(u\in U_c\). The factor involving \(e\) depends on \(s^{-1}x\).

The integral of \(\beta_c(s)|\mathcal K(s,x)|\) is finite
by the boundedness of \(Y\), the \(L^1\) bound on \(e\)
and the integrability of the Bessel coefficient on
its compact quotient. Insert \(\sum_u\beta_c(ux)=1\)
in this integral and change variables \((s,x)\mapsto(us,ux)\)
for each \(u\). Summing the translates of \(\beta_c(s)\)
proves finiteness with the cutoff \(\beta_c(x)\) by
Tonelli. The same change of variables and absolute
convergence now give
\[
 \iint\beta_c(x)\mathcal K(s,x)\,ds\,dx
   =\iint\beta_c(s)\mathcal K(s,x)\,ds\,dx.
\]
The convolution in \(x\) reproduces \(Y(sg_{0,\infty},a_c)\).
Using the Bessel Haar decomposition, the resulting
pairing is \(\int_{[R]} W_{t,R_H(\eta)\psi}(s)Y(sg_0)\,ds\)
with \(t=(v_G/v_R)t_0\). For the original source
form \(\phi\) take \(\psi=R_H(\eta^{-1})\phi\). Bounded principal-level tests of the dual type are dense in its
Petersson space. Indeed, for such an \(L^2\) vector \(Z\), truncate it
to \(Z_n=Z\mathbf1_{\{|Z|\le n\}}\) and project by right convolution
with the dual idempotent \(\bar e\) of
Section~\ref{sec:real-reproducing-coefficient}. This preserves the
finite level and gives bounded tests of norm at most
\(\|e\|_1\|Z_n\|_\infty\) in \(L^\infty\). The projections converge
in \(L^2\) to \(Z\), since convolution is bounded and fixes \(Z\).
The series of Section~\ref{sec:period-petersson-blocks} belongs to
\(L^2\) by absolute periodization. Its pairing consequently extends
the measured period on bounded tests to a continuous functional
on the full dual type. Uniqueness of the Petersson representative
identifies the series with the measured Poincar\'e vector for
\(g_0,t,\phi\).

For a bounded test \(Z\) of the dual real type which is right
\(K'\)-invariant, with \(K'\) a finite open level, let
\(N_J=[J:J\cap K']\). Its average over the representatives
\(\gamma\) of \(J/(J\cap K')\) is \(J\)-invariant.
Right invariance of \(\Pi\phi\) under \(J\), and right
translation in the Petersson integral, give
\[
 \begin{aligned}
 N_J\int_{[G_{\rm ad}]} Z(x)(\Pi\phi)(x)\,dx
    &=\int_{[G_{\rm ad}]}
          \sum_{\gamma\in J/(J\cap K')}Z(x\gamma)(\Pi\phi)(x)\,dx\\
    &=\sum_{\gamma\in J/(J\cap K')}
       \int_{[R]} W_{t,\phi}(r)Z(rg_0\gamma)\,dr .
 \end{aligned}
\]
In each sum use one representative of each coset. The second
line is the measured period applied to the summed test.
This formula keeps the factor \(N_J\) when the first
covector of the lower chain changes level.

\smallskip
\subsection{Petersson blocks and covariance}
\label{sec:period-petersson-blocks}

\sectionopening{In this subsection, we unfold the pairing of Section~\ref{sec:period-measured-pairing} to obtain the blocks used in Section~\ref{sec:full-orbital-blocks}.}

Expand the series in the source class basis, using the quotient Haar
measure of Section~\ref{sec:period-quotient-measure} and the
cutoffs of Section~\ref{sec:marked-full-to-cut}.

Let \(C_X\psi=(C_{\rm W}\psi(c^\circ))_c\) and
\(C=C_XR_H(\eta^{-1})\). The series for a coordinate basis
vector in \(C\) is the periodization of
\[
 f_{c,i}(y,x_f)=\beta_c(y)W_i(y)\mathbf1_{a_cJ}(x_f).
\]
At a point of support, first move its finite coordinate
to one such slice by a rational term. Then all remaining
terms lie in \(\mathcal T(c,1,c')\) by the identities for the finite isometry.
The majorant and \eqref{eq:marked-length-packing} bound the
sum of absolute seed values uniformly by \(2A_*b^{12n^3rf}\),
where \(A_*\) is the product of the local majorant bounds.

If the point has no such support the series is zero.
Group by the left cosets of the corresponding \(U_{c'}\).
The cutoff partition and the triviality of the character on
these rational stabilizers give the grouped terms with the
full \(W_{i'}\). Each is in the reproducing type by the local
Bessel integral. The \(L^1\) reproducing kernel and uniform
absolute bound permit termwise right convolution.

Thus the
series has that type and is continuous by continuity of
translations of the kernel in \(L^1\). Being bounded on the
finite-volume quotient, it belongs to the full Petersson
space on the prescribed level. Absolute unfolding against bounded
tests and the measured pairing of Section~\ref{sec:period-measured-pairing}
identify the series with
\(\Pi C^{-1}e_{c,i}\) for the original measured map \(\Pi\).

Put \(B=(v_G\nu)^{-1/2}\Pi C^{-1}\) and \(B_s=B^*\rho(s)B\).
Use the Petersson product linear in the second variable.
To pair \(\rho(s)\Pi C^{-1}e_{c',i'}\) with
\(\Pi C^{-1}e_{c,i}\), unfold the seed in the second variable.
An integral lift \(k_s\) of \(s\) normalizes \(J\), so
the finite integral over \(a_cJ\) gives \(v_G\).
A term indexed by \(\gamma^{-1}\) in the first variable uses
\[
 \mathfrak f(a_{c'}^{-1}\gamma_{\rm std}^{-1}a_c k_s)
       =h_{c'}^{-1}\gamma_L^{-1}h_c\mathfrak f(k_s).
\]
Membership in \(J_L\) is exactly
\(h_c^{-1}\gamma_Lh_{c'}\in\mathfrak f(k_s)J_L\).
Thus the surviving integrand is the full kernel with both
cutoffs of \(\mathcal T(c,s,c')\), with the residue \(s\).
The real isometry preserves Haar: its signed-basis isomorphism
preserves the specified Lie algebra density and the
remaining change is a fixed left translation. Writing
\(A^{\rm full}\) for the full amplitude of
Section~\ref{sec:marked-full-to-cut}, unfolding gives
\[
 \langle\rho(s)\Pi C^{-1}e_{c',i'},\Pi C^{-1}e_{c,i}\rangle
                   =v_G A^{\rm full}(c,s,c')_{i,i'} .
\]
Both variables acquire the factor \((v_G\nu)^{-1/2}\).

\begin{proposition}[Full Petersson blocks]\label{prop:marked-petersson-blocks}
In the Euclidean source coordinates, the normalized Petersson blocks
are given by the full orbital sums
\begin{equation}\label{eq:marked-petersson-block}
 (B_s)_{(c,i),(c',i')}
               =\nu^{-1}\overline{A^{\rm full}(c,s,c')_{i,i'}} .
\end{equation}
\end{proposition}

Let \(H_R\) be the residue image of the integral Bessel group.
For \(t\in H_R\) choose a lift \(u\iota_H(a)\) in that group
and write \(h_c\iota_H(a)=\iota_H(h)h_{c'}\iota_H(j_H)\)
by the definite double coset decomposition. Choose rational
\(\xi\in U(F_0)\) with \(u^{-1}h_c^{-1}\xi h_c\in J_L\)
by additive approximation in the unipotent coordinates.
Then \(\delta=\xi\iota_H(h)\) has parameter \((c,t,c')\)
since the integral \(\iota_H(a)\) normalizes \(J_L\).
Every rational Bessel term has residue in \(H_R\).
Two such terms over the same left class and residue
differ on the right by a rational Bessel term of identity
residue. By the Levi test their right classes coincide,
and all terms over \((c,t,c')\) in \(R\) are \(\delta U_{c'}\).

Write \(W(\delta y)=M_\delta W(y)\); the matrix \(M_\delta\)
is unitary by covariance of the local averages. The right
cutoffs for \(\delta U_{c'}\) sum to one and their \(W\)-values
agree. The left integral is
\[
             \int\beta_c(y)W(y)W(y)^*\,dy=\nu I
\]
by the full local Gram identities of
Section~\ref{sec:real-marked-filling}, their tensor product, and
the unipotent integral of \(\beta_c\).
The Bessel amplitude is therefore
\(\nu M_\delta\). The normalized conjugate blocks give
a unitary representation \(r_\psi(t)\) on the source:
composition and inversion of the rational transporters
multiply and invert the class moves and matrices.
Extend \(r_\psi\) by zero off \(H_R\).
Equation~\eqref{eq:marked-petersson-block} identifies
\(E_s=B_s-r_\psi(s)\) with the normalized conjugate
off-Bessel amplitudes.

To prove covariance, choose \(\delta\) over \((d,t^{-1},d')\).
Multiplication \(\gamma\mapsto\gamma\delta^{-1}\) bijects
the terms over \((c,s,d')\) and \((c,st,d)\).
The resulting right cutoff \(\beta_d(\delta\,\cdot)\)
has orbit sum one for \(U_{d'}\) because
\(\delta U_{d'}\delta^{-1}=U_d\) by the level condition.
The right kernel is multiplied by the factor \(M_\delta^*\).
Changing the cutoff by the orbit partition and using
absolute convergence gives
\[
 A^{\rm full}(c,st,d)=A^{\rm full}(c,s,d')M_\delta^* .
\]
Taking normalized conjugates and then adjoints gives
\(B_{st}=B_s r_\psi(t)\) and \(B_{ts}=r_\psi(t)B_s\).
These identities also hold for \(E_s\). They imply
\(\rho(t)B=Br_\psi(t)\): for any \(x\), the difference
\(\rho(t)Bx-Br_\psi(t)x\) belongs to the span of the
vectors \(\rho(s)By\) and is orthogonal to each of them.

Since finite translation by \(\eta^{-1}\) commutes with
the scalar actions, it preserves the ramified
source. The ranges of the measured good translates on
that source are the ranges of \(p\rho(s)B\) on its
subspace in \(C\)-coordinates, with
\(p=\rho(h_0\otimes h_1)\). The factors in the algebraic
good projection and the map normalization are nonzero
and common to the translates.

\part{Orbital integrals and the translated span}\label{part:orbital}

\section{Orbital integrals and operator norms}
\label{sec:marked-moments}

\sectionopening{In this section, we relate the Petersson matrices of
Section~\ref{sec:period} to two operator moments.
Their bounds give the hypotheses of the translation argument in
Section~\ref{sec:marked-span-proof}.}

Write \(T_{\rm full}\) for the full Petersson target and
\(B:X\to T_{\rm full}\) for the geometrically normalized map
on the full source with its Euclidean class coordinates.
The chosen real matrix coefficient selects one line in each automorphic
occurrence. On the definite group, a finite class with trivial
stabilizer contributes the whole coefficient space, of dimension
\(\mathcal B\) (Section~\ref{sec:marked-target-dimension}).
Let \(\rho\) be the unitary action of \(G=G_0\times G_1\)
on \(T_{\rm full}\). Let \(p_i=\rho(h_i)\) for the good
central idempotents \(h_i\in\mathbb C[G_i]\), and \(p=p_0p_1\).
Put \(d_X=\dim X\), \(D=\dim pT_{\rm full}\), and
\(B_s=B^*\rho(s)B\). The following argument concerns the
same normalized map for both its operator estimates.

\subsection{From truncated orbital integrals to full orbital integrals}
\label{sec:full-orbital-blocks}

\sectionopening{In this subsection, we compare the complete Petersson matrices with their truncated
orbital integrals. The estimate of
Section~\ref{sec:marked-full-to-cut} controls the difference by
\eqref{eq:marked-full-cut-square}. Section~\ref{sec:marked-pair-weight-sum}
bounds the contribution of distinct links. For equal links on the open
set we use \eqref{eq:open-equal-link-established}, with the normalization
\eqref{eq:marked-main-identity-ratio}.}

Let \(H_R\) be the residue Bessel subgroup and \(r_\psi\) its
unitary action on \(X\), extended by zero to \(G\).
Write \(E_s=B_s-r_\psi(s)\), \(D_{\rm id}=|H_R|d_X\) and
\[
 D_{\rm main}=\frac{d_X^2}{\mathcal B\,\operatorname{mass}(E,r)},
 \qquad C_{\mathcal A}=b^{-6k|\mathcal A|}D_{\rm main},
\]
where \(\mathcal B\) is the product of the formal degrees.
Let \(\mathcal A\) be a subset of the \(f\) marked places at
\(p_0^{\rm lev}\). At each place of \(\mathcal A\) choose any
nonzero vector in the Bessel span, or any nonzero
covector in its opposite-place realization. Let
\(\Gamma_{\mathcal A}\) be the intersection of these stabilizers.
Put \(q=p_0^{\rm lev}\). The split reduction onto \(\mathrm{GL}_r(\mathbb F_q)\) is
surjective. Each nonzero vector or covector has orbit size \(q^r-1\)
under this action, so its stabilizer has that index.
At each of the \(f\) distinguished places \(w\mid p_0^{\rm lev}\),
write \(g_w\) for the reduction of \(s\), \(J_w\) for the symmetric Gram
matrix in the original lattice basis of Section~\ref{sec:period-finite-coordinates},
and \(E_j\) for the matrix of the first \(j\) columns of
\((e_0,\ldots,e_{\varrho-1},z)\) in that basis. Define
\[
 \mathcal O_w=\{s\in G:\det(E_j^t J_w g_w E_j)\ne0
                         \text{ for }1\le j\le\varrho\}.
\]
Under the identification of the two residue fields by conjugation,
the action at the opposite place is \(J_w^{-1}g_w^{-t}J_w\).
Thus fixing its vector \(E_jy\) is equivalent to
\(g_w^{-t}J_wE_jy=J_wE_jy\). Put
\[
 \Gamma_{\mathcal A}^{\rm open}
  =\Gamma_{\mathcal A}\cap\bigcup_w\mathcal O_w,
 \qquad M=p_0^{\rm lev}p_1^{\rm lev}.
\]
For \(\Omega\subseteq G\), let \(\mathcal L(\Omega)\) be the sum of the
squared norms of the cut blocks on the nonzero-discriminant part of
\(\Gamma_*\), taken separately for each link and summed over the two
classes and \(s\in\Omega\), before division by \(\nu^2\).

\begin{proposition}[Orbital bounds on the finite stabilizers]
\label{prop:full-orbital-stabilizer-bounds}
For the Bessel data at sufficiently large \(x\), put
\(\beta(s)=\|B_s\|_{\rm HS}^2\). Then
\[
 \begin{aligned}
 \sum_{s\in H_RG_i}\|E_s\|_{\rm HS}^2&\le b^{-12}D_{\rm id}
                                             &&(i=0,1),\\
 \sum_{s\in\Gamma_{\mathcal A}^{\rm open}}\beta(s)
             &\le(1+b^{-4})^2 C_{\mathcal A}
                                        &&(\mathcal A\text{ arbitrary}),\\
 \sum_{s\in\Gamma_{\mathcal A}}\beta(s)&\le C_{\mathcal A}
                                        &&(|\mathcal A|=f).
 \end{aligned}
\]
Here \(\Gamma_{\mathcal A}^{\rm open}\) is the open subset specified
above.
\end{proposition}

\begin{proof}
\begin{enumerate}
\item By \eqref{eq:marked-petersson-block}, the blocks of \(E_s\)
are the normalized conjugates of the full amplitudes off
the rational Bessel subgroup. For a set \(\Omega\) avoiding the cosets of
\(H_R\) by nontrivial integral norm-one scalars,
\eqref{eq:marked-off-bessel-reduction} identifies the cut off-Bessel
amplitudes with the cut amplitudes on \(\Gamma_*\).

In the block norm obtained by dividing by \(\nu\)
and summing squares over the two classes and \(s\in\Omega\),
\eqref{eq:marked-full-cut-square} bounds the cut error by
\(b^{-20}\sqrt{D_{\rm id}}\).
\item Section~\ref{sec:marked-pair-weight-sum} bounds the squared
norm of the combined cut blocks on \(\Gamma_*\) by \(\nu^{-2}\mathcal L(\Omega)+b^{-kf}D_{\rm id}\) in
the same block norm. For \(1\le z\le Q_{\cap}(s)\)
on \(\Omega\), the equal-link sum satisfies
\[
 \nu^{-2}\mathcal L(\Omega)\le (b^{2f}/z)^kD_{\rm main}.
\]
Here \(Q_{\cap}(s)\) is the product of the residue
norms where the basis and its image have nonzero intersection.
On the open part of \(\Gamma_{\mathcal A}\), the sharper equal-link
estimate is proved in \eqref{eq:open-equal-link-established}.
\item By Section~\ref{sec:marked-orbital-reduction},
the sets \(H_RG_i\) avoid the nontrivial scalar cosets
and every \(s\in H_RG_i\) satisfies \(Q_{\cap}(s)\ge (M/b)^f\). The open set avoids
all scalar cosets, including \(H_R\). When every place is fixed,
\(Q_{\cap}(s)\) is at least \((p_0^{\rm lev})^f\) on \(\Gamma_{\mathcal A}\).
The residue group has one general linear factor over
\(\mathbb F_{p_i^{\rm lev}}\) for each of the \(f\) chosen split
places at each \(p_i^{\rm lev}\).
\end{enumerate}

The parameter bounds give \(b\ge1000\), \(kf\ge40\),
\(p_0^{\rm lev}\ge b^{10}\) and \(M\le b^{23}\) for large \(x\).
The moment comparison
\(b^{11kf}D_{\rm id}\le D_{\rm main}\le (M/b^6)^{kf}D_{\rm id}\)
is \eqref{eq:marked-main-identity-ratio}.

On a set \(\Omega\) as in the first estimate, the triangle inequality
in the block norm gives
\begin{equation}\label{eq:orbital-full-return}
 \left(\sum_{s\in\Omega}\|E_s\|_{\rm HS}^2\right)^{1/2}
 \le \nu^{-1}\sqrt{\mathcal L(\Omega)}
       +(b^{-20}+b^{-kf/2})\sqrt{D_{\rm id}}
 \le \nu^{-1}\sqrt{\mathcal L(\Omega)}
       +b^{-15}\sqrt{D_{\rm id}}.
\end{equation}
On \(H_RG_i\) the equal-link contribution is at most
\[
 (b^{2f}/(M/b)^f)^kD_{\rm main}\le b^{-3kf}D_{\rm id}.
\]
Thus the sum of \(\|E_s\|_{\rm HS}^2\) over \(H_RG_i\)
is at most \(4b^{-30}D_{\rm id}\le b^{-12}D_{\rm id}\).
By the covariance of Section~\ref{sec:period-petersson-blocks},
\(E_t=(B^*B-I)r_\psi(t)\) for \(t\in H_R\). Therefore
\[
 |H_R|\|B^*B-I\|_{\rm HS}^2
     =\sum_{t\in H_R}\|E_t\|_{\rm HS}^2\le b^{-12}D_{\rm id}.
\]
With \(D_0=BB^*\), Cauchy--Schwarz in the Hilbert--Schmidt
inner product gives
\[
 \beta(s):=\|B_s\|_{\rm HS}^2
 =\operatorname{tr}(D_0\rho(s)D_0\rho(s)^*)
 \le \|D_0\|_{\rm HS}^2
 \le (1+b^{-6})^2d_X \le 2d_X .
\]

For the open part of \(\Gamma_{\mathcal A}\), we have \(E_s=B_s\).
Since \(C_{\mathcal A}\ge b^{5kf}D_{\rm id}\), the right side of
\eqref{eq:orbital-full-return} is at most
\[
 \bigl(\sqrt{1+b^{-4}}+b^{-15}\bigr)\sqrt{C_{\mathcal A}}
                       \le (1+b^{-4})\sqrt{C_{\mathcal A}}.
\]
This gives open mass at most \((1+b^{-4})^2 C_{\mathcal A}\).

Suppose \(|\mathcal A|=f\). By Section~\ref{sec:marked-orbital-reduction},
\(\Gamma_{\mathcal A}\) meets the scalar cosets only in \(H_R\).
The pointwise estimate gives
\[
 \sum_{s\in\Gamma_{\mathcal A}\cap H_R}\beta(s)
       \le 2D_{\rm id}\le C_{\mathcal A}/4,
\]
since \(C_{\mathcal A}\ge b^{5kf}D_{\rm id}\).
On \(\Omega=\Gamma_{\mathcal A}\setminus H_R\) we have \(E_s=B_s\), and the
equal-link bound is
\[
 \nu^{-2}\mathcal L(\Omega)
 \le (b^{2f}/(p_0^{\rm lev})^f)^k D_{\rm main}
 \le b^{-8kf}D_{\rm main}\le C_{\mathcal A}/8.
\]
Also \(b^{-30}D_{\rm id}\le C_{\mathcal A}/8\).
The square of the right side of \eqref{eq:orbital-full-return}
is at most \(2(C_{\mathcal A}/8+C_{\mathcal A}/8)=C_{\mathcal A}/2\).
The full sum is at most \(C_{\mathcal A}/4+C_{\mathcal A}/2
\le C_{\mathcal A}\).
\end{proof}

\subsection{The diagonal bound and the projected subspace}
\label{sec:marked-diagonal-moment}

\sectionopening{In this subsection, we use Bessel covariance to estimate the error in the diagonal moment.
Proposition~\ref{prop:full-orbital-stabilizer-bounds} and the
finite projection estimates of
Section~\ref{sec:marked-residue-projection} give bounds in the same
source norm.}

\begin{proposition}[Diagonal moment on the projected target]\label{prop:orbital-diagonal-moment}
Let \(P_U\) be the orthogonal projection onto a subspace \(U\subseteq X\).
For the marked map \(B\) and target projection \(p\),
\[
           \|pBP_U\|_{\rm HS}^2\ge \dim U-5b^{-4}d_X .
\]
\end{proposition}

\begin{proof}

The diagonal argument uses the Bessel covariance together with
the bound of Proposition~\ref{prop:full-orbital-stabilizer-bounds}:
\[
 E_{ts}=r_\psi(t)E_s,\quad E_{st}=E_s r_\psi(t)
     \quad(t\in H_R),\qquad
 \sum_{s\in H_RG_i}\|E_s\|_{\rm HS}^2\le b^{-12}|H_R|d_X.
\]
Section~\ref{sec:marked-residue-projection} bounds the squared
counting norm of the conjugacy average of
\(\operatorname{tr}r_\psi|_{G_i}\) by \(2d_X^2\), and gives
\(q_i(1)\le(2b^8)^{-1}\) for \(q_i=1-h_i\), with \(q_i(1)\)
the group-algebra coefficient at the identity.

Since \(E_t=E_1r_\psi(t)\) for \(t\in H_R\), summing over
\(H_R\) and dividing out its order gives
\[
                   \|B^*B-I\|_{\rm HS}^2\le b^{-12}d_X .
\]
Right convolution by \(q_i\) is an orthogonal projection
on Hilbert--Schmidt-valued functions on \(G\), by
self-adjointness and idempotence. Apply the contraction to
\(E_s\mathbf1_{H_R G_i}(s)\). On \(t\in H_R\) the resulting
value is \(r_\psi(t)\sum_{s\in G_i}q_i(s)E_s\), with
convolution taken as \(\sum_s q_i(s)E_{ts}\).
Summing its squared norm over \(t\in H_R\) gives
\(\|\sum_{s\in G_i}q_i(s)E_s\|_{\rm HS}\le b^{-6}\sqrt{d_X}\).
Its trace consequently has absolute value at most
\(b^{-6}d_X\). The trace of the Bessel term is bounded
in absolute value by \(b^{-4}d_X\), by Cauchy--Schwarz
using the conjugacy average. Indeed counting measure gives
\[
 \sum_s|q_i(s)|^2=\sum_s q_i(s)q_i(s^{-1})
                   =(q_i*q_i)(1)=q_i(1)
\]
by self-adjointness and idempotence.
Taking their sum bounds
\(\operatorname{tr}(B^*(1-p_i)B)=\|(1-p_i)B\|_{\rm HS}^2
\le2b^{-4}d_X\).
The two summands in \(1-p=(1-p_0)+p_0(1-p_1)\) have
orthogonal images, so
\[
 \|(1-p)B\|_{\rm HS}^2
 \le\sum_{i=0}^1\|(1-p_i)B\|_{\rm HS}^2\le4b^{-4}d_X .
\]
Using the Hilbert--Schmidt bound for \(B^*B-I\), we obtain
\begin{align*}
 \|pBP_U\|_{\rm HS}^2
 &=\dim U+\operatorname{tr}\bigl(P_U(B^*B-I)\bigr)
       -\|(1-p)BP_U\|_{\rm HS}^2\\
 &\ge \dim U-b^{-6}\sqrt{d_X\dim U}-4b^{-4}d_X
 \ge \dim U-5b^{-4}d_X .
\qedhere\end{align*}
\end{proof}

\subsection{The mixed moment bound}
\label{sec:marked-mixed-moment}

\sectionopening{In this subsection, we control the mixed moment by summing the open contributions against
the stabilizer contributions. Proposition~\ref{prop:full-orbital-stabilizer-bounds}
estimates both sums, and the
dimension comparison of Section~\ref{sec:marked-target-dimension}
supplies the normalization.}

\begin{proposition}[Mixed moment on the marked family]\label{prop:orbital-mixed-moment}
For the same \(B,p\), with \(B_s=B^*\rho(s)B\) and \(D=\dim pT_{\rm full}\),
\[
       \frac{D}{|G|}\sum_{s\in G}\|B_s\|_{\rm HS}^2
                 \le (1+9b^{-4})d_X^2 .
\]
\end{proposition}

\begin{proof}

Put \(\delta_b=b^{-4}\), \(\lambda=b^{6k}\) and
\(\mu_{\mathcal A}=\sum_{\Gamma_{\mathcal A}}\beta\).
Section~\ref{sec:full-orbital-blocks} bounds the open mass by
\((1+\delta_b)^2 C_{\mathcal A}\) and the total mass on the full fixer by \(C_{\mathcal A}\).

Maximize \(\lambda^{|\mathcal A|}\mu_{\mathcal A}\) over the fixer choices,
including the empty subset. If a place is unused, the
mass of the intersection with any single allowed vector
or covector fixer at that place is at most \(\mu_{\mathcal A}/\lambda\).
For the leading minor calculation these choices include
the nonzero vectors in the two marked column spaces
and their corresponding covectors. Let \(q=p_0^{\rm lev}\)
and \(\pi:\Gamma_{\mathcal A}\to\mathrm{GL}_r(\mathbb F_q)\) be the
reduction at that unused place \(w\). Since
\(\Gamma_{\mathcal A}\setminus\Gamma_{\mathcal A}^{\rm open}
 \subseteq\Gamma_{\mathcal A}\setminus\mathcal O_w\),
it suffices to bound singular minors at this one place.
The second inequality of Proposition~\ref{prop:full-orbital-stabilizer-bounds}
bounds the full Petersson mass on \(\Gamma_{\mathcal A}^{\rm open}\),
including the error in the passage from cut to full orbital integrals.

Write the leading block of size \(j\) as
\(Z_s=A_1^t\pi(s)A_0\). Here \(A_0\) consists of the
first \(j\) marked columns, and \(A_1\) consists of the
columns at the conjugate place paired by the split Gram matrix.
At both places the first \(j\) columns belong to the integral basis of
Section~\ref{sec:period-finite-coordinates}. The Gram matrix is
invertible after reduction. Thus
\[
 \operatorname{rank}A_0=\operatorname{rank}A_1=j,\qquad
 A_0v\ne0\ (v\ne0),\qquad A_1y\ne0\ (y\ne0).
\]
These vectors and covectors belong to the two prescribed spans.
The two stabilizers tested below have equations
\(\pi(s)A_0v=A_0v\) and
\(\pi(s)^{-t}A_1y=A_1y\).
The weight is of positive type because for
\(D_s=\rho(s)BB^*\rho(s)^*\),
\(\langle D_a,D_c\rangle_{\rm HS}=\beta(a^{-1}c)\).
For a nontrivial additive character \(\psi_q\), the
left-kernel size of \(Z_s\) is
\(\sum_y\mathbb E_v\psi_q(y^t Z_s v)\).
It is at least \(q\) if the minor is zero. The two axes
\(y=0\) and \(v=0\) contribute at most \(2\mu_{\mathcal A}\)
to its weighted sum.

For \(y,v\ne0\), put \(a_1=A_1y\)
and \(a_0=A_0v\). The vectors
\[
 \sum_{a\in\Gamma_{\mathcal A}}\widehat e_{\pi(a)^{-t}a_1}\otimes D_a,
 \qquad
 \sum_{c\in\Gamma_{\mathcal A}}e_{\pi(c)a_0}\otimes D_c
\]
use delta vectors \(e_z\) on \(\mathbb F_q^r\) and unit
Fourier vectors \(\widehat e_w(z)=q^{-r/2}\psi_q(-w^t z)\).
Their squared norms are \(|\Gamma_{\mathcal A}|\) times the respective
fixer masses, by expanding and setting \(s=a^{-1}c\).
Their inner product equals \(|\Gamma_{\mathcal A}|q^{-r/2}\) times
\(\sum_{s\in\Gamma_{\mathcal A}}\psi_q(a_1^t\pi(s)a_0)\beta(s)\).
Cauchy--Schwarz therefore bounds the latter sum by
\(q^{r/2}\mu_{\mathcal A}/\lambda\). Summing over \(y,v\) with the
normalization in \(v\) proves
\[
 q\sum_{\det Z_s=0}\beta(s)
 \le \bigl(2+q^{j+r/2}/\lambda\bigr)\mu_{\mathcal A}.
\]
By Section~\ref{sec:datum}, \(b^{10}\le q\le b^{11}\).
Since \(j\le m/2\) and \(r\ge x^5\), for sufficiently large \(x\),
\[
 11j+6m\le12m\le r/2,\qquad
 \log_b(q^{j+r/2})\le 11j+\tfrac{11}{2}r
                  \le 6(r+1-m)=\log_b\lambda.
\]
There are at most \(m/2\le b^6/3\) prescribed minors.
Using \(q\ge b^{10}\) and summing, the nonopen mass
is at most \(\delta_b\mu_{\mathcal A}\).

If the maximizing fixer uses every place, use the
full-fixer mass bound just proved. Otherwise combine
the open and nonopen bounds to get
\((1-\delta_b)\mu_{\mathcal A}\le(1+\delta_b)^2 C_{\mathcal A}\).
In either case maximality and \(0<\delta_b\le1/5\) give
\[
 \sum_{s\in G}\|B_s\|_{\rm HS}^2=\mu_{\varnothing}
 \le \lambda^{|\mathcal A|}\mu_{\mathcal A}
 \le \frac{(1+\delta_b)^2}{1-\delta_b}D_{\rm main}
 \le (1+9\delta_b)D_{\rm main}.
\]
By \eqref{eq:marked-tower-dimension}, this gives
\[
  \frac{D}{|G|}\sum_{s\in G}\|B_s\|_{\rm HS}^2
                                       \le (1+9b^{-4})d_X^2 .
\]
The bound uses the original full source, normalized
measured map and good target.
\end{proof}

\subsection{Dimension on the terminal definite group}
\label{sec:marked-target-dimension}

\sectionopening{In this subsection, we transfer the required dimensions to a definite unitary group with
the same finite levels. The trace comparison respects the projection
of Section~\ref{sec:marked-residue-projection}, which lets us use
these dimensions in Section~\ref{sec:marked-moments}.}

Use the terminal positive definite Hermitian space \(W_m\)
of rank \(r\), with its standard lattice and the principal
level at the same marked places. The original space \(Y_0\)
and \(W_m\) have identical finite groups and levels in
their marked isometric coordinates. Their real types have
the same regular Harish--Chandra parameter at each real
place. Write \(T_W\) for the full principal-level space
of the terminal type.

\begin{proposition}[Definite comparison of dimensions]\label{prop:marked-definite-dimension}
On the marked family,
\begin{equation}\label{eq:marked-tower-dimension}
            D=\dim pT_{\rm full}=\dim pT_W\le |G|\mathcal B\,\operatorname{mass}(E,r).
\end{equation}
\end{proposition}

\begin{proof}
Fix one tuple selected by \(p\). At each of the two
different level primes this tuple has a primitive type polynomial
at a chosen place, by Section~\ref{sec:marked-residue-projection}.
The two places of \(F_0\) are split in \(E\) and distinct.
At either such place let \(K=\operatorname{GL}_r(\mathcal O_v)\)
and let \(\tau\) be the finite cuspidal representation of its
residue group given by the primitive type polynomial.

If \(Z\) is the
local centre, extend the inflation of \(\tau^\vee\) unitarily
to \(ZK\) and compactly induce to \(\operatorname{GL}_r(F_{0,v})\).
The compact induction is irreducible by the intertwining
criterion. Indeed, outside \(ZK\), a diagonal Cartan representative
has two adjacent unequal elementary-divisor exponents. After ordering
the exponents decreasingly, its conjugation sends the upper
unipotent block at this cut into the principal kernel.
An intertwiner would therefore factor through the coinvariants
of \(\tau^\vee\) under the unipotent radical of a proper finite
parabolic, which vanish by cuspidality. The resulting representation
is supercuspidal since its coefficients are compactly supported
modulo \(Z\). Every irreducible local representation containing the inflated
\(\tau\) is supercuspidal by the depth-zero type theorem
\cite[Proposition~4.1]{MorrisDepthZero}.
Consequently the selected discrete spectrum is cuspidal:
at such a place the induced representations from every
proper Levi have zero projection to this type, and the
noncuspidal spectrum is built from these inductions.

In the compact induction, the vectors supported on the identity
coset have coefficients supported on \(ZK\). Truncate them by
\(\mathbf1_{\mathcal O_v^\times}(\det g)\). Since
\(ZK\cap\{\det g\in\mathcal O_v^\times\}=K\),
the sum of these truncated diagonal coefficients, with
the factor \(\dim(\tau)/\operatorname{vol}(K)\), is exactly
the local projector density
\[
 \frac{\dim\tau}{\operatorname{vol}(K)}
                  \overline{\operatorname{tr}\tau(\bar g)}
                                  \,\mathbf1_K(g).
\]
Here \(\bar g\) denotes reduction at the chosen place. In our
Hermitian convention each diagonal coefficient is
\(\langle e_a,\pi(g)e_a\rangle\), with \(e_a\) in the
identity coset of the compact induction of \(\tau^\vee\).
On \(K\) their sum is \(\operatorname{tr}\tau^\vee(\bar g)
=\overline{\operatorname{tr}\tau(\bar g)}\).
Thus each of the two projectors has the required expansion.

Use the normalized principal-level averages and the finite
central idempotent of the fixed tuple at all finite places.
Their product is the test for the original tuple on both source spaces. At each real place choose the Euler--Poincar\'e function
with coefficients in the dual of the algebraic representation
of highest weight \(\lambda-\rho\), where \(\lambda\) is
the dominant representative of the common regular parameter.

For a real signature \((a,b')\) divide this function by
\(d_{a,b'}=\binom{r}{a}\), the size of its discrete series
packet. A nonelliptic regular semisimple element has a
nontrivial split torus in the centre of its connected centralizer:
its eigenvalues off the unit circle occur in reciprocal-conjugate pairs.
Here discrete series means square-integrable on the full real
centralizer, equivalently modulo the compact centre of the ambient
unitary group. The absolute value of a matrix coefficient of an
irreducible unitary representation is constant along the central
split torus, whose Haar measure is infinite. Thus the centralizer
has no square-integrable irreducible representation. The ordinary
orbital integral therefore vanishes by \cite[Theorem~4.1(i)]{ClozelLabesseOrbital}.
This gives cuspidality of the real test in the sense of
\cite[\S1.5]{HarrisLabesse}.

Let \(\delta\) be semisimple and \(F\) the algebraic coefficient
of the Euler--Poincar\'e function \(\phi_F\) chosen above.
An eigenvalue \(z\) off the unit circle pairs with
\(1/\bar z\). Their eigenspaces contribute a factor
\(\operatorname{GL}_{m_z}(\mathbb C)\) to the real centralizer,
whose centre contains a split torus. The stable integral then
vanishes by \cite[Theorem~4.1(iii)]{ClozelLabesseOrbital}.

Otherwise all eigenvalues have modulus one. Write \(m_z\) for
the multiplicity of each distinct \(z\). The eigenspaces are
orthogonal and nondegenerate. Assigning each eigenspace signature
\((a_z,m_z-a_z)\), with \(\sum_z a_z=a\), realizes the stable
class on \(U(a,b')\). The centralizer and its compact inner form are
\[
 I_\delta=\prod_z U(a_z,m_z-a_z),\qquad
 \overline I_\delta=\prod_z U(m_z).
\]
Use the centralizer measures of \cite[\S4]{ClozelLabesseOrbital},
normalized by formal degree one for the discrete series with the
infinitesimal character of the trivial representation. Rescaling the
ambient Haar by \(c>0\) multiplies the Euler--Poincar\'e function by
\(c^{-1}\) and the orbital quotient Haar by \(c\), so the orbital
integrals apply with the original group Haar. In the
stable orbital integral of \cite[\S1.5]{HarrisLabesse} each real
conjugacy class carries the Kottwitz sign of its centralizer.
By \cite[Theorem~4.1(ii), (iv)]{ClozelLabesseOrbital},
\[
 \operatorname{SO}_\delta(\phi_F/d_{a,b'})
   =e(\overline I_\delta)\operatorname{tr}F(\delta),\qquad
 \sum_{\sum a_z=a}\prod_z\binom{m_z}{a_z}
   =[X^a](1+X)^r=d_{a,b'} .
\]
In this normalization the compact inner centralizer has sign
\[
 e(\overline I_\delta)
     =(-1)^{\sum_z\lfloor m_z^2/4\rfloor}.
\]
Indeed the quasi-split inner form of \(U(m_z)\) has signature
\((\lfloor m_z/2\rfloor,\lceil m_z/2\rceil)\), and half the real
dimension of its symmetric space is \(\lfloor m_z^2/4\rfloor\).
The character and this sign depend only on the eigenvalues with
multiplicities. This also treats classes with no
representative on a given inner form: all unit-circle classes
occur on it, and the stable integral on any remaining class is
zero on the quasi-split group. Thus the normalized real tests
have a common transfer in the sense of \cite[\S1.6]{HarrisLabesse}.
At finite places the given isometries transport the tests and their
measures.

Apply the cuspidal trace comparison of Harris--Labesse
\cite[Proposition~1.10.6]{HarrisLabesse}, termwise in the
coefficient expansion at the two split marks. The first
mark supplies condition (a.1), with the split Jacquet--Langlands
transfer the identity, and the other supplies condition (b.1).
All places with different inner form are real, with cuspidal
Euler--Poincar\'e tests, giving condition (c).
For each of these two specified test functions, Proposition~1.10.5(i)
of \cite{HarrisLabesse} identifies its cuspidal trace with that of the
common transfer to the quasi-split group. Thus the equality in
Proposition~1.10.6 applies to the two projectors just constructed,
with the stated archimedean normalization.

On either side a nonzero trace of the archimedean test
requires cohomology with the chosen coefficient.
A representation selected by the finite test is supercuspidal
at both split marks. Harris--Labesse
\cite[Proposition~1.8.1 and Theorem~3.1.5, case (B)]{HarrisLabesse}
therefore makes each contributing real factor discrete
series. Write \(F_\lambda\) for the algebraic representation of highest
weight \(\lambda-\rho\), so the chosen coefficient is \(F_\lambda^\vee\).
The compact centre of \(U(a,b')\) lies in its maximal compact subgroup
\(K\). A mismatch of central characters of \(\pi\) and \(F_\lambda\)
therefore gives zero relative cochains. When the characters agree,
restriction to \(SU(a,b')\) identifies their relative cochain complex
with that of the derived group. Indeed the tangent quotient is the same and
the centre acts trivially on \(\pi\otimes F_\lambda^\vee\).
By \cite[Ch.~II, Theorem~5.3(a)--(b)]{BorelWallach},
\[
 \dim H^j(\mathfrak g,K;\pi\otimes F_\lambda^\vee)
  =\dim\operatorname{Ext}^j_{(\mathfrak g,K)}(F_\lambda,\pi)
  =\begin{cases}1&\pi\text{ belongs to the packet of }\lambda,
                       \ j=ab',\\0&\text{otherwise}.\end{cases}
\]
Here \(ab'=\tfrac12\dim_{\mathbb R}(U(a,b')/K)\).
For each fixed finite representation, the multiplicities of
all real packet members on that covector are equal by
\cite[Proposition~3.1.7]{HarrisLabesse}, applied with both split
marks.

Write \(\mathcal P_\infty\) for the product of the real packets and
\(\pi_\infty^0\) for the prescribed member. For fixed \(\pi_f\), the
archimedean contribution to the trace, before multiplying by the
finite trace, is
\[
 \frac{(-1)^{\sum_v a_v b'_v}}{|\mathcal P_\infty|}
 \sum_{\pi_\infty\in\mathcal P_\infty}
 m(\pi_\infty\otimes\pi_f)
   =m(\pi_\infty^0\otimes\pi_f).
\]
Indeed \(|\mathcal P_\infty|=\prod_v\binom r{a_v}\), and the sign is
one at each place since \(a_v+b'_v=r\) is odd and hence \(a_vb'_v\) is even. At a real place let \(c(g)=\langle v,\pi(g)v\rangle\) for the
prescribed unit vector, and \(e=d_\pi\bar c\) with the Haar measure
of Section~\ref{sec:real-reproducing-coefficient}. For any irreducible
unitary \(\sigma\), the convolution identity proved there gives
\[
 P=P^*=P^2,\qquad P\sigma(g)P=c(g)P,\qquad P=\sigma(e).
\]
If \(P\ne0\), a unit vector in its range has coefficient \(c\).
Its translates have the same Gram matrices as the translates of
\(v\), so cyclicity gives \(\sigma\simeq\pi\). On \(\pi\), Schur
orthogonality gives \(\pi(e)z=v\langle v,z\rangle\). The product
over the real places therefore selects one line in each occurrence
of \(\pi_\infty^0\), with the multiplicity displayed above.
The trace equality is the equality of dimensions of the
two original tuple spaces. Sum over the orthogonal tuples
to get \(D=\dim pT_W\).

\smallskip\noindent\emph{The full finite spherical algebra.}
For \(1\le j\le m\), put \(p_j=k+j-1\), \(q_j=m-j\).
The matrix of \(W_j\) in the ordered rational basis is
\(J_j=\operatorname{diag}(I_{p_j},-I_{q_j})\). With the finite
unit \(a_-\) of norm \(-1\) from
Section~\ref{sec:splitting-level-characters}, put
\[
 B_j=\operatorname{diag}(I_{p_j},a_- I_{q_j}),\qquad
 B_j^*J_jB_j=I_r .
\]
This integral finite basis identifies the compact subgroups and
their principal congruence kernels. At a chosen split place a change
of integral orthonormal basis acts by inner conjugation on the residue
group and hence fixes each central type idempotent. For \(Y_0\) use
the integral basis of its glued lattice and its prescribed reduction in
Section~\ref{sec:period-finite-coordinates}. Transport Haar measures
by these identifications. At each real place the ordered entries
\(\lambda_i\) of Section~\ref{sec:real-marked-filling} are the same on
all these spaces. On \(W_j\) the first \(p_j\) entries belong to positive
coordinate lines and the last \(q_j\) to negative coordinate lines.

In particular,
if \(K_v\) is the integral compact, use
\(\mathbf1_{K_v}/\operatorname{vol}(K_v)\) for the local
identity of the spherical algebra. A double coset \(K_v gK_v\)
uses \(\mathbf1_{K_vgK_v}/\operatorname{vol}(K_v)\), which acts
on \(K_v\)-fixed vectors by the unnormalized sum of its right
coset translates. These prescriptions agree on the two covectors
also at nonsplit finite places. Transport the finite tests by
the marked isomorphism of the groups there, so the tests
have the same stable orbital integrals with matching
centralizer measures. No comparison between distinct local
groups is needed at those places.

Fix a marked tuple \(c\) selected by the good idempotent, and
insert any compactly supported spherical finite test \(h\)
off the old marked places, with identity factors at all
but finitely many places. The test at the old level is the
central type projector of \(c\). There is a primitive type polynomial
at one split place above each of the two distinct rational
level primes. At the first such place the projector is a
linear combination of truncated diagonal coefficients of
unitary depth-zero supercuspidals, as in the computation above.
The two local groups there are split, so the
Jacquet--Langlands transfer is the same supercuspidal.
At the other distinguished place the corresponding coefficients
are cuspidal by the local supercuspidal coefficient
criterion \cite[Lemma~1.9.1]{HarrisLabesse}. The spherical
insertion is off these marks. It does not change either
local condition.

Apply \cite[Propositions~1.10.5(i) and~1.10.6]{HarrisLabesse} to
each of the specified tests and their common transfer, as above, in
case \((\mathrm{a}.1,\mathrm{b}.1,\mathrm{c})\). For two inner forms
of the quasi-split unitary group, associated tests have
identical cuspidal traces if at one split finite place the
test is a truncated coefficient of a supercuspidal whose
Jacquet--Langlands transfer is supercuspidal, at another
place the test is cuspidal, and at every place with
different local inner forms the test is cuspidal. This
applies termwise after expanding the first projector and
\(h\) into finite sums of decomposable tests. The two finite
conditions are exactly those verified above. The possible
differences of inner form are real. There use the
Euler--Poincar\'e tests with the same algebraic coefficient
and divide at signature \((a,b')\) by the packet size
\(\binom r a\). Their matching stable orbital integrals
are the preceding calculation with
\cite[Theorem~4.1]{ClozelLabesseOrbital}. The finite tests
are associated by their measure-preserving transport.

On the spectral side the same two primitive types force
the contributing finite factors to be supercuspidal there.
The cohomological real factors selected by the
Euler--Poincar\'e test are discrete series by the same
cuspidal similitude extension and temperedness argument
(\cite[Proposition~1.8.1 and Theorem~3.1.5, case (B)]{HarrisLabesse}).
At a fixed
finite representation the multiplicities of the packet
members on a given covector agree by
\cite[Proposition~3.1.7]{HarrisLabesse}. Thus dividing by
the packet sizes yields the trace on one prescribed real
member per place, with the sign \((-1)^{\sum_v a_vb'_v}=1\)
on both source spaces.

The trace weighted by the finite operator
\(h\) is unchanged by this argument, since its action is
on the fixed finite representation. The prescribed real
minimal idempotent selects one line of each prescribed
member. Summing over the orthogonal good tuples gives
\begin{equation}\label{eq:marked-full-spherical-trace}
 \operatorname{tr}_{V}(h)=\operatorname{tr}_{V_j}(h)
 \qquad
 \bigl(h\text{ in the common finite spherical algebra}\bigr),
\end{equation}
where \(V\) and \(V_j\) are the original good spaces on
\(Y_0\) and \(W_j\), respectively. The identity test gives
the equality of dimensions. The split-system comparison
uses the special case of \eqref{eq:marked-full-spherical-trace}
with arbitrary insertions at split places.

Fix one selected tuple \(c\). Unitarity of right translation
gives the Petersson adjoint \(R(h)^*=R(h^*)\), where
\(h^*(g)=\overline{h(g^{-1})}\). The spherical algebra at
a split place is commutative: transpose reverses convolution
and fixes each \(K_v\)-double coset by the elementary divisor
theorem over \(\mathcal O_v\). Operators at distinct places commute.
Its operators and their adjoints commute with the orthogonal
type projector \(e_c\). Hence the split operators on each of
the two finite-dimensional tuple spaces are commuting normal
operators. Write \(S\) for the union of their joint spectra.
For \(b\in S\) and each \(b'\ne b\) in \(S\), choose
a split operator \(T_{b'}\) on which the two characters differ.
The same spherical element
\[
 E_b=\prod_{b'\in S\setminus\{b\}}
 \frac{T_{b'}-b'(T_{b'})\,1}{b(T_{b'})-b'(T_{b'})}
\]
projects each tuple space onto its ordinary \(b\)-eigenspace.
Apply the trace identity for \(c\) to \(E_b\). Dividing the
common trace by \(\dim\tau_c\), where \(\tau_c\) is the
irreducible residue representation of \(c\), gives its common
multiplicity on these eigenspaces.

At the positive definite endpoint each maximal-level class
with stabilizer \(\Gamma_c\) gives \(|G|/|\Gamma_c|\) classes
at the principal level. Indeed the quotient of the
integral compact by the principal subgroup is
\(G=\prod_{i=0}^1\mathrm{GL}_r(\mathbb F_{p_i^{\rm lev}})^f\),
and the stabilizer acts freely on this quotient. To verify freeness choose a marked completely split
prime of norm \(p_i^{\rm lev}>(2r)^2\). If a stabilizer
element \(\gamma\) reduces to one at the chosen places, its
integral trace difference \(\operatorname{tr}\gamma-r\)
is divisible by all \(f\) of these primes. A nonzero
difference would have absolute norm at least
\((p_i^{\rm lev})^f\), and at most \((2r)^{2f}\) because
all its complex embeddings are unitary.

Thus the trace
equals \(r\). Unitarity forces all eigenvalues to be one
and \(\gamma=1\). This also gives the trivial stabilizer on
each finer class. On each such class the compact
matrix-coefficient idempotent selects one line in the right
factor of the Peter--Weyl decomposition. The left factor
has the dimension of the terminal compact type.
For the dominant local parameters \(\lambda_{v,1}>\cdots>\lambda_{v,r}\),
the Weyl dimension formula and the Haar normalization in
Section~\ref{sec:real-formal-degree-factor} give
\[
 \dim\bigotimes_{v\mid\infty} F_{\lambda_v}
 =\prod_{v\mid\infty}\prod_{i<j}
      \frac{\lambda_{v,i}-\lambda_{v,j}}{j-i}=\mathcal B .
\]
Summing over the maximal-level classes gives
\[
 \dim T_W
    = |G|\mathcal B\sum_c|\Gamma_c|^{-1}
    = |G|\mathcal B\,\operatorname{mass}(E,r).
\]
This proves \eqref{eq:marked-tower-dimension}.
\end{proof}

\section{Finite orbital integrals and Fourier bounds}
\label{sec:finite-orbital-analysis}

\sectionopening{In this section, we compute the finite Haar factors and bound the correlations appearing
in Section~\ref{sec:full-orbital-blocks}. Integral norm fibers give the
successive quotient measures, and Fourier estimates control the sum
over denominators.}

\subsection{Integral points on the local quadrics}
\label{sec:compact-floor-volume}

\sectionopening{In this subsection, we bound the measure of integral solutions of a Hermitian norm
equation. The bound enters the Haar disintegration in
Section~\ref{sec:compact-floor-haar} and the local integrations in
Section~\ref{sec:finite-position-box}.}

Let \(T\) be any finite set of finite places of the CM field \(E\)
stable under conjugation, with unramified or split quadratic
algebras at its conjugation orbits. Put
\(\mathcal R=\prod_{w\in T}\mathcal O_{E_w}\) and
\(\zeta_{\mathcal R}(a)=\prod_{w\in T}(1-(\mathrm Nw)^{-a})^{-1}\).
Normalize additive measures to give the integer rings mass one.
We need a bound for the mass of the integral box in a quadric
with an orthogonal block of \(2a+4\) orthonormal coordinates, where
\(a\ge1\) is an integer. Take the fiber measure by division of the
ambient Haar measure by the norm-value Haar measure. For a
skew-Hermitian norm equation use a unit skew generator to identify
its integral value lattice with that of a Hermitian norm.

Consider one orbit, with fixed field \(K\), residue cardinality
\(q\), quadratic algebra \(L\), and integer ring \(\mathcal O_L\).
Both the trace on integers and the norm on units are surjective.
In the unramified case this follows from the residue trace and
norm and the trace on each successive unit quotient. In the split
case these maps are addition and multiplication. Choose \(c,\tau\)
with \(c\bar c=-1\) and \(\tau+\bar\tau=1\).

In each orthonormal
pair \(v,w\), the integral basis
\[
                 v+cw,\qquad \bar\tau v-\tau cw
\]
is hyperbolic. Its change-of-basis determinant is \(-c\), a unit.
The norm on the whole block, with \(h=a+2\), is now
\(\operatorname{Tr}_{L/K}\sum_{i=1}^h\bar x_i y_i\).
For fixed \(x\in\mathcal O_L^h\), let \(j\) be the minimum
valuation of its coordinates, taking the minimum over both
components as well in the split case. For finite \(j\), the
linear norm equation in \(y\) is a map onto
\(\pi^j\mathcal O_K\) on \(\mathcal O_L^h\), where \(\pi\) is
a uniformizer of \(K\).

Its pushforward of integral Haar measure
is uniform probability measure on that ideal. Thus the density
on each norm fiber is at most \(q^j\). This is the density in
the quotient measure, since solving for a \(K\)-coordinate
with nonzero coefficient divides its Haar measure by the
absolute value of that coefficient. One may use any such
coordinate. The set \(x=0\) has measure zero in the smooth
fiber charts, by solving in \(x\) when \(y\ne0\) and using
\(h\ge3\). At the singular point the smooth fiber measure
has zero mass.

The measure of the sets with minimum valuation at least \(j\)
is \(q^{-2hj}\). Hence the block contributes at most
\[
 (1-q^{-2h})\sum_{j\ge0}q^{-(2h-1)j}
 \le (1-q^{-(2a+3)})^{-1}.
\]
This bound is independent of the norm value, so the other
integral coordinates can be integrated with total mass one.
The displayed bound is at most \((1-q^{-2a})^{-1}\) in the
unramified quadratic case and at most \((1-q^{-a})^{-2}\)
in the split case. Multiplying over the orbits gives
\(\zeta_{\mathcal R}(a)\).

\begin{lemma}[Null set of a finite pivot]\label{lem:finite-pivot-null}
Suppose a Hermitian norm equation has a hyperbolic pair and a
disjoint integral block of \(2a+4\) orthonormal coordinates,
with \(a\ge1\). On every fixed norm fiber, the locus where
either hyperbolic coordinate vanishes in any field component
has fiber measure zero.
\end{lemma}

\begin{proof}
Write \(t\) for one hyperbolic coordinate and solve the norm equation
in the disjoint block. With the other coordinates fixed, the block
has conditional mass at most \(\zeta_{\mathcal R}(a)\) in the integral
box, uniformly in the remaining norm value, by
Section~\ref{sec:compact-floor-volume}. Thus imposing
\(t_w\in\mathfrak p_w^m\) for a field component \(w\) cuts the fiber mass
of that box to at most \(\zeta_{\mathcal R}(a)(\mathrm Nw)^{-m}\).
This uses the coordinate in that field component alone, including
at a split pair. Let \(m\to\infty\). Dilation by a fixed-field scalar
reduces any larger compact box to an integral box and rescales the
norm value and fiber Haar by fixed factors. Exhaust the fiber by
these boxes and take the finite union over the components.
The bound applies also at norm zero.
\end{proof}

\subsection{Compact volumes for the successive quotients}
\label{sec:compact-floor-haar}

\sectionopening{In this subsection, we disintegrate the local Haar measure along successive isotropic
lines. The quadric estimate of Section~\ref{sec:compact-floor-volume}
bounds the resulting densities, and the compact mass is used in
Section~\ref{sec:finite-bottom-normalization}.}

Use the original integral Gram lattice \(\Lambda\) at \(T\), with
the \(\varrho\) marked hyperbolic pairs \(e_i,e_i^*\) and marked
last vector \(z\) in their orthogonal complement. Write \(G_T\)
for its unitary group and \(K_T\) for the lattice stabilizer.
At the top use the isotropic dual \(u\) of \(z\) in the marked
middle block, with \(h(u,z)=1\), and the orthogonal complement
of \(u,z\). The marked integral Gram restrictions used here are
that these are integral decompositions, that \(\langle u,z\rangle\)
has determinant \(-1\), and that the remaining orthonormal block
has at least \(2(3\varrho+5)+4\) coordinates. With a trace-one
integer \(\tau\), replacing \(z\) by \(z-\tau h(z,z)u\) gives
a hyperbolic pair and preserves the coefficient of \(z\).
These conditions concern the Gram lattice and its marked vectors
before taking the congruence subgroup.

Set \(n=\varrho+1\), and \(f_i=e_i\) for \(i<\varrho\),
\(f_\varrho=z\). Let \(G_i\) fix the pairs below \(i\) pointwise
and, for \(i=n\), also \(z\). Let \(R_i\) act unitriangularly on
the first \(i\) basis vectors, so \(g f_j-f_j\in
\langle f_0,\ldots,f_{j-1}\rangle\) for \(j<i\).
Let \(U_i\) be the Heisenberg group attached to the \(i\)-th
pair for \(i<\varrho\), and put \(U_\varrho=\{1\}\).
The products \(U_{<i}=U_0\cdots U_{i-1}\) are normalized by
\(G_i\). We have \(R_i=G_i U_{<i}\) and
\(R_{i+1}\cap G_i=G_{i+1}U_i\).

Indeed an isometry fixing \(e_i\) sends \(e_i^*\) to
\(e_i^*+v+s e_i\), with \(v\) in the remaining space and
\(s+\bar s=-h(v,v)\). The unique Heisenberg element with that
column removes it, leaving an isometry fixing the pair.
For the iteration, write \(r\in R_{i+1}\) as \(\gamma v\) by
the decomposition at \(i\). A lower Heisenberg factor changes
each later basis vector only by earlier isotropic vectors, so
\(v\in R_{i+1}\).

Now \(\gamma\in G_i\cap R_{i+1}\) takes
\(f_i\) into the orthogonal complement of the earlier pairs
and differs from \(f_i\) by a vector in their span. Thus it
fixes \(f_i\), and the column removal gives the step. At the
top the condition within \(G_\varrho\) is exactly to fix \(z\).

Let \(\eta_i\) be Heisenberg Haar in the coordinates
\((v,\beta)\), with \(s=\beta-\tau h(v,v)\) and \(\beta\) skew.
Its measure is product additive Haar, since multiplication
is triangular with translations in \(v,\beta\). Normalize each
integer coordinate lattice to mass one. The displayed
column and integrality of \(h\) give
\(\eta_i(K_T\cap U_i)=1\), and peeling off these columns
gives \(\eta(K_T\cap U_{<n})=1\) for
\(\eta=\eta_0*\cdots*\eta_{\varrho-1}\).
Conjugation by \(G_i\) preserves the earlier vector measures
by the unitary determinant identity and fixes their centers.

For \(i<n\), put \(H_i=R_{i+1}\cap G_i\).
Identify \(H_i\backslash G_i\) with the orbit of \(f_i\) by
\(H_i\sigma\mapsto\sigma^{-1}f_i\) and give it the norm-fiber
measure. In the convolution take \(\theta_i\) to be the
pushforward along the section constructed below on the chart
where the pivot \(t\) is invertible in every component. On a hyperbolic pair with coordinates \(t,s\)
write \(s=t c\). This contributes the additive Jacobian
\(|t|_A\), the modulus on the semilocal algebra.

The norm
equation takes the trace of \(c\) with coefficient \(t\bar t\),
whose modulus on the fixed algebra is also \(|t|_A\).
The factors cancel. Writing \(c=\tau b+\beta\), with \(b=\operatorname{Tr}(c)\)
and \(\bar\beta=-\beta\), splits the integral lattice as
\(\tau\mathcal O_K\oplus\ker(\operatorname{Tr}|_{\mathcal O_L})\)
at each conjugation orbit. Thus the trace splitting has Jacobian
one for the chosen measures, including above \(2\).
The other coordinates, \(t\), and \(\beta\) have product additive
measure. The top chart uses the same computation after the indicated
change of basis. At every stage the unused orthonormal block
has at least \(2(3\varrho+5)+4\) coordinates, so
Lemma~\ref{lem:finite-pivot-null} gives full measure to the chart.

On a lower floor write a point of norm zero as
\(X=t e_i^*+x+s e_i\), with \(t\in A_T^\times\) and
\(x\perp e_i,e_i^*\). Put \(a=x/t\) and
\(\beta=s/t+\tau h(a,a)\). The norm equation gives
\(\beta+\bar\beta=0\). Let \(w_i(t)\) send
\(e_i\mapsto t e_i^*\) and \(e_i^*\mapsto\bar t^{-1} e_i\),
fixing their orthogonal complement. The Heisenberg element
\(n(a,\beta)\) fixes \(e_i\) and sends
\(e_i^*\mapsto e_i^*+a+(\beta-\tau h(a,a))e_i\). Hence
\[
 n(a,\beta)w_i(t)e_i=X,\qquad
 \sigma=w_i(t)^{-1}n(a,\beta)^{-1},\qquad \sigma^{-1}e_i=X .
\]
The change \(x=ta\) contributes
\(\operatorname{md}(t)^{d_i}\), where
\(d_i=k+1+2(\varrho-i-1)\) counts the remaining coordinates, as in
Section~\ref{sec:finite-common-entry}.
On the top floor put \(v=z+N\tau u\), where \(h(z,z)=-N\).
For the original exceptional vector \(x_{k_0}/\bar\pi+z/N\)
we have \(u=-(x_{k_0}/\bar\pi+z/N)\). Then
\(h(u,u)=h(v,v)=0\), \(h(u,v)=1\) and \(z=v-N\tau u\).
The integral span of \(u,v\) is unimodular and splits off.

Given \(tv+x+su\) of norm \(-N\), with \(t\) invertible and
\(x\perp u,v\), put
\[
 a=t^{-1}x,\qquad
 \beta=t^{-1}s+\tau h(a,a)+N\tau/(t\bar t).
\]
The norm equation gives \(\beta+\bar\beta=0\).
First dilate \(v\) by \(t\) and \(u\) by \(\bar t^{-1}\).
Then apply the Heisenberg element fixing \(u\) and sending
\(v\) to \(v+a+(\beta-\tau h(a,a))u\), with
\(c\mapsto c-h(a,c)u\) on the orthogonal complement.
This composite sends \(z\) to the given vector.
For the orbit map \(\sigma\mapsto\sigma^{-1}z\), take
\(\sigma\) to be the inverse composite. If the given vector
is integral and \(t\) is a unit, both transformations and
their inverses preserve the marked lattice. Thus the
unit-pivot subset contributes to the compact mass in
the same fiber measure.
The terminal measure \(\theta_n\) is right Haar on \(G_n\)
with \(K_T\cap G_n\) of volume one.

The Haar measure given by these data is
\(\eta*\theta_n*\cdots*\theta_0\). Indeed, in descending order
the group measure is formed by taking \(\eta_i*\theta_i\) at
floor \(i\), with \(\eta_i=\delta_1\) on the top quadric and
terminal floors. The measure from the higher floors times
\(\eta_i\) is right invariant under \(G_{i+1}U_i\).
Consequently its integral against a function of the product
with \(\sigma\in G_i\) descends to \(H_i\sigma\) and is independent
of the section used to lift \(\theta_i\).
Right translation by \(g\in G_i\) acts on the orbit coordinate by
\(g^{-1}\).

This preserves the norm fiber measure, because
the ambient determinant has modulus one and the norm value
is unchanged. Induction from \(\theta_n\) gives right Haar
at the bottom. The resulting Haar on each \(G_i\) is also
left invariant. Indeed, at a conjugation orbit with fixed field \(K\)
the residual unitary group becomes \(\mathrm{GL}_d\) over a
splitting field. Its adjoint action on \(M_d\) is \(X\mapsto gXg^{-1}\),
of determinant \((\det g)^d(\det g^{-1})^d=1\). Hence
\(\det_K\operatorname{Ad}(g)=1\) on the original Lie algebra.
Right translation of a left invariant volume form multiplies it
by \(\det_K\operatorname{Ad}(g^{-1})\), which proves the assertion
for both split and nonsplit factors, including the terminal stabilizer.
This is the quotient integration formula at
each step with the stated fiber and stabilizer measures.
Moving each \(\theta_i\) past the lower Heisenberg product is
permitted by the conjugation invariance above. This gives the
asserted order, with the same measures as for the orbital
integrals formed using this floor normalization.

Put \(\mathcal U_i=R_iK_T=\{g:R_ig\cap K_T\ne\varnothing\}\). For
each \(g\), the \(\theta_i\)-mass of \(\sigma\) such that
\(\sigma g\in\mathcal U_{i+1}\) is at most
\(V=\zeta_{\mathcal R}(3\varrho+5)\). If the set is nonempty,
then \(g\in\mathcal U_{i}\), since \(G_i,R_{i+1}\subseteq R_i\).
Replacing \(g\) by \(r g\in K_T\) with \(r\in R_i\) preserves
the integral. To see this, factor \(r=\gamma v\) in
\(G_iU_{<i}\). The conjugate of \(v\) by \(\sigma\gamma\)
lies in \(U_{<i}\subseteq R_{i+1}\) and disappears from the
near condition. Right multiplication by \(\gamma\) preserves
the integral on the orbit. Now if \(\xi\sigma g\in K_T\)
with \(\xi\in R_{i+1}\), then \(\sigma^{-1}\xi^{-1}f_i\)
is integral. Its projection away from the earlier pairs is
\(\sigma^{-1}f_i\), since \(\xi^{-1}f_i-f_i\) belongs to
the earlier isotropic span. The projection is integral.
The quadric box bound of Section~\ref{sec:compact-floor-volume}
therefore gives \(V\), uniformly in \(g\).

The \(\theta_n\)-mass of \(h\in G_n\) with
\(hg\in U_{<n}K_T\) is at most one. In fact if
\(u_1h_1g,u_2h_2g\in K_T\), their quotient belongs to
\(K_T\) and to \(U_{<n}G_n\). Its middle block is
\(h_2h_1^{-1}\), which is therefore integral with integral
inverse. All such \(h\) lie in a single right coset of
\(K_T\cap G_n\). In the descending convolution
\(\theta_n*\cdots*\theta_i\), the integral of the indicator
of \(U_{<n}K_Tg^{-1}\) is thus at most \(V^{n-i}\).

For the induction, the higher convolution is supported
in \(G_{i+1}\). Its integral after \(\sigma g\) can be
nonzero only when \(\sigma g\in\mathcal U_{i+1}\), since
\(U_{<n}\) and \(G_{i+1}\) lie in \(R_{i+1}\).
Integrating over \(\theta_i\) contributes at most \(V\).
Finally convolution with \(\eta\) gives exactly the
integral over \(U_{<n}K_T\) for \(g=1\), because each
nonempty \(\eta\)-fiber in \(K_T\) is a right coset of
\(K_T\cap U_{<n}\), of mass one. Thus \(\mu(K_T)\le V^n\).
For \(a=3\varrho+5\), use \(n=m/2\), \(\sqrt x\le m<2\sqrt x\),
and \(f\le x^{12}\) for large \(x\) to obtain
\[
 n[E:\mathbb Q]\le 2x^{25/2}\le 2^{\sqrt x-2}\le 2^{2\varrho}.
\]
Then \(\zeta_{\mathcal R}(a)\le\zeta_E(a)\le\zeta(a)^{[E:\mathbb Q]}\) gives
\[
 n\log\zeta_{\mathcal R}(a)
 \le n[E:\mathbb Q]\,2^{1-a}\le 2^{-n-3}.
\]
Here \(\log\zeta(a)\le\sum_{j\ge2}j^{-a}\le2^{1-a}\) by
the integral test. Exponentiating gives the upper bound
\(1+2^{-n}\) for the compact volume.

\subsection{Normalization of the finite quotient pairing}
\label{sec:finite-bottom-normalization}

\sectionopening{In this subsection, we compute the correlation at the initial step of the finite
calculation. The Haar normalization of
Section~\ref{sec:compact-floor-haar} fixes the constant in the bound
of Section~\ref{sec:finite-selected-bottom}.}

Let \(T\) be a finite conjugation-stable set of finite places.
Use the image of the level scalar \(M\) in
\(A_T=\prod_{w\in T}E_w\), with integer ring \(\mathcal R\)
and additive modulus \(\operatorname{md}\). This includes a
single conjugate pair above a level prime in
Lemma~\ref{lem:marked-finite-fixer-mass}. At a place over
\(M\), \(N\) and \(\pi_N\) are units. Thus the same norm
and lattice identities hold when \(T\) consists only of
the places over \(M\), as in
Section~\ref{sec:marked-residue-projection}.

Section~\ref{sec:fixed-tail-average} uses a set containing
the places over \(N\) when evaluating the full modulus of
\(\pi_N\).
Every conjugation orbit of completions is split or unramified
over its fixed field. In fact \(d\nmid q_1\). At a rational
prime other than \(d\), inertia acts trivially on \(K\), where
complex conjugation is nontrivial. At \(d\), inertia acts
trivially on \(\mathbb Q(\zeta_{q_1})\), where complex
conjugation is also nontrivial. Thus the inertia groups in
\(E/E^+\) are trivial, where \(E^+\) is the fixed field of
conjugation. In particular the previous compact measure
calculation can be used on all of \(T\).

Write \(G_T\) for the original local group, \(\mu\) for its
floor Haar measure, \(K_T\) for the compact integral group
and \(J\) for its marked congruence subgroup. Let \(Z\) be
an intermediate group \(J\le Z\le K_T\). Put
\(U=U_{<n}\), \(dQ=d\mu/d\eta\) on \(U\backslash G_T\),
where \(\eta\) is the original unipotent Haar, and
\[
 \delta_U=\eta(U\cap J),\qquad
 \mathcal R_Z=\mu(Z)\mu(J)/\delta_U^2 .
\]
Extend the marked character of \(U\) to \(UJ\) by right
\(J\)-invariance and then by zero. Denote it by \(\chi\).
This is well-defined since the character is trivial on
\(U\cap J\). The finite Bessel vector \(W_Z(y)\) has entry
\(\chi(yc^{-1})\) for \(c\in J\backslash Z\).
Its right \(J\)-invariance follows from normality of \(J\)
in \(K_T\).

Write \(W=W_Z\). For each \(c\) the set of \(u\) such that
\(uyc^{-1}\in J\) is empty or a right coset of \(U\cap J\)
of mass \(\delta_U\). For such \(u\), \(z_1=uy\) lies in
\(Jc\) and
\[
 \overline{W(y)_c}\,W(yx)_c=\chi(z_1 x z_1^{-1}).
\]
Indeed the phase of the left \(U\) translation cancels,
and the additional right factor \(z_1c^{-1}\) lies in \(J\).
The cosets partition \(Z\), so quotient integration gives
\[
 \int_Z\chi(z_1xz_1^{-1})\,d\mu(z_1)
              =\delta_U\int_{U\backslash G_T}
                                \langle W(y),W(yx)\rangle\,dQ(y).
\]
With empty heads the floor-zero form \(\mathcal I_0^T(1)\)
is the integral of the squared modulus of this quotient
correlation. Define
\(\mathcal M(Z)=\int_{G_T}|\int_Z\chi(z_1xz_1^{-1})\,d\mu(z_1)|^2\,d\mu(x)\).
The normalized bottom value is therefore
\[
 \mathcal I_0^T(1)/\mathcal R_Z
                    =\frac{\mathcal M(Z)}{\mu(Z)\mu(J)} .
\]
In particular it is nonnegative. On \(x\in J\) the inner
integral is \(\mu(Z)\) by normality. The upper bound on the
rest of \(\mathcal M(Z)\) requires a finite shell estimate.

For use in that estimate, the coordinates of \(W\) on the
quotient have supports given by the images of \(UJc\).
Each support has mass \(\mu(J)/\delta_U\) by unfolding
the indicator of \(Jc=cJ\). These supports are equal or
disjoint. If \(UJc'=UJc\), write \(c'=ujc\) with \(u\in U\cap Z\) and
\(j\in J\). On the common support,
\(W(y)_{c'}=\chi(u)^{-1}W(y)_c\) by \(U\)-covariance and normality of \(J\). The multiplicity in each part is
\([U\cap Z:U\cap J]\le1/\delta_U\), since \(\eta(U\cap K_T)=1\).
Thus \(B_W=\int WW^*\,dQ\) is a direct sum of rank-one blocks
of norm at most \(\mu(J)/\delta_U^2\), with trace
\(\mu(Z)/\delta_U\). It follows that
\[
 \delta_U\iint|\langle W(y),W(y')\rangle|^2\,dQ(y)\,dQ(y')
       =\delta_U\operatorname{tr}(B_W^2)\le\mathcal R_Z .
\]
The matrix \(WW^*\) is well-defined on the quotient by its
scalar \(U\)-covariance.

\subsection{Common entries and the finite terminal density}
\label{sec:finite-common-entry}

\sectionopening{In this subsection, we express the finite pairing at successive isotropic quotients in
measures compatible with
Section~\ref{sec:finite-bottom-normalization}. The expression supports
the Fourier estimates of Section~\ref{sec:finite-frequency} and the
terminal density calculation.}

Use these same measures and \(W=W_Z\). For \(a\le\varrho\)
denote the finite floor form by \(\mathcal I_a^T(p,q;\omega)\).
It has the two pivot integrations of
Section~\ref{sec:real-common-descent}, now in the finite floor
measures, with head factor
\[
 \mathcal D_a^T(p,q)=\prod_{i<a}\operatorname{md}(p_iq_i)^{d_i/2},
 \qquad d_i=k+1+2(\varrho-i-1).
\]
The twist is \(w_q^{-1}w_p\). For \(a<\varrho\), the law
of the floor measure \(\theta_a\) is that of
\(w_a(c)^{-1}\nu\) for
\(\operatorname{md}(c)^{d_a}dc\,d\eta_a(\nu)\).
To see the density, in the norm chart use the coefficient
\(c\) of \(e_a^*\) and take \(\nu^{-1}\) acting on
\(w_a(c)e_a=c e_a^*\). Its \(d_a\) free vector coordinates
are multiplied by \(c\), and its skew coordinate in the
ratio of the two hyperbolic coordinates retains its
original Haar. The Weyl element fixes the earlier pairs.
The omitted tuples have a zero field component of \(c\)
and form a null set in this floor chart.

Assume the absolute floor majorant is integrable at \(a\).
With \(Z_a(s)=h(f_a,s f_a)\), the substitution
\(\tau=w_a(c)^{-1}\nu\sigma\), \(g'=\nu\sigma g\),
is valid by the quotient invariance of \(\theta_a\) on
functions left invariant under the stabilizer of \(f_a\).
The pivot integrals have this invariance after the tail
convolution, including for their absolute majorant. The new
point measure is \(\eta_a*\theta_a*M_a=M_{a+1}\).
The old twist is unchanged and the new head factor is
\(\mathcal D_{a+1}^T(p_c,q_c)=
\mathcal D_a^T(p,q)\operatorname{md}(c)^{d_a}\).
Thus for every measurable \(|\phi|\le1\), absolute
integrability transfers through the substitution and
\[
 \int_{A_T}\phi(c)\,\mathcal I_{a+1}^T(p_c,q_c;1)\,dc
             =\mathcal I_a^T(p,q;\phi\circ Z_a).
\]
Here \(p_c,q_c\) append the same entry \(c\); one can use
the entry \(1\) when \(c\notin A_T^\times\), a Haar-null set.
This lower-floor identity uses the integrable majorant
on the original projected Bessel data.

For the terminal formula let \(\pi=\pi_N|_T\) with
\(\pi\bar\pi=N\) and \(h(z,z)=-N\).
In \(V_\varrho=X_0\perp A_T z\), the last-entry condition
and the fixed norm are
\[
 e(t,x)=x-N^{-1}tz,\qquad h(z,e(t,x))=t,\qquad
 h(e(t,x),e(t,x))=-N\ \Longleftrightarrow\
                  h(x,x)=t\bar t/N-N .
\]
In the chosen lattice basis the exceptional vector is
\(x_{k_0}/\bar\pi+z/N\). Thus the change to the basis
\((x_i,\pi^{-1}z)\) of Gram \(\operatorname{diag}(1,\ldots,1,-1)\)
has determinant \(\bar\pi/\pi\). Since \(T=\bar T\),
\(\operatorname{md}_T(\bar\pi)=\operatorname{md}_T(\pi)\), so this
basis change preserves product Haar. At a split pair this equality
combines the two places. The coordinate of \(e(t,x)\) along \(\pi^{-1}z\) is
\(-\bar\pi^{-1}t\).

Use an integral hyperbolic pair in the
standard form on \(X_0\), as in
Section~\ref{sec:compact-floor-volume}, to solve the
norm equation both on \(X_0\) and on \(V_\varrho\).
With the norm value indexed by the same marked skew unit,
the other chart coordinates and their Haar agree. The change
in the last coordinate gives
\[
 dQ_\varrho(e)=\operatorname{md}(\pi)^{-1}\,
              d\nu_{t\bar t/N-N}(x)\,dt ,
\]
in the variables \(e(t,x)\) on the last-vector quadric.
Here \(d\nu_c\) is the original norm-fiber measure on \(X_0\)
at norm \(c\), with the integral skew line of volume one
in its norm-value coordinate.

These fiber measures vary weakly continuously on compact
step tests, also at zero norm. In a bounded test box, use
hyperbolic coordinates \(x_i,y_i\) on \(h\ge1\) hyperbolic planes in the unimodular subspace as in Section~\ref{sec:compact-floor-volume},
treat the remaining coordinates as parameters shifting the norm
value, and truncate the set
where all \(x_i\) in a given factor have large valuation.
Outside that set we can solve in a trace coordinate with
nonzero coefficient, on finitely many compact open pieces.
For fixed \(x_i\) the Haar integral in the remaining
coordinates is locally constant in the norm value, uniformly
on each piece.

The
density is bounded by a constant times \(q^j\) where \(j\)
is the minimum valuation, by the calculation of
Section~\ref{sec:compact-floor-volume} after scaling the box.
The measure in the \(x_i\) with this valuation is at most
a constant times \(q^{-2hj}\) for \(h\ge1\) hyperbolic pairs,
including at a split orbit. Thus the truncated tails tend
uniformly to zero. Taking products proves the assertion on
the semilocal ring. This continuity identifies the chart
description of the fiber measure at every norm value.

Let \(H=G_n\), the stabilizer of \(z\) in \(G_\varrho\),
with Haar measure \(dh\) normalized to give its integral compact subgroup mass one. Define
\[
 V_p(l)=\mathcal D_\varrho^T(p,1)
       \int_{G_T}W(y)\otimes W(lw_p^{-1}y)^*\,d\mu(y)
                      \qquad(l\in G_\varrho).
\]
These integrals have compact support in \(y,l\), locally
uniformly in the nonzero entries of the head \(p\).
Indeed nonzero integrands give
\(y=u_1^{-1}k_1,\ lw_p^{-1}y=u_2k_2\) with
\(u_i\in U,\ k_i\in K_T\). Thus \(u_1w_pl^{-1}u_2=k_1k_2^{-1}\).
In the two isotropic blocks and their middle block, the
lower-left block of the latter product is \(E_1D_p A_2\),
with \(D_p=\operatorname{diag}(p_i)\), \(E_1\) lower and
\(A_2\) upper unitriangular.

Elimination with nonzero
pivots bounds both triangular factors and their inverses
in terms of the bounded matrix entries and the heads.
The lower-middle and middle-left blocks then bound the
unipotent blocks incident to the middle space. The
middle-middle block bounds \(l^{-1}\) after subtracting
their product through \(D_p\). The top-left and lower-right
blocks bound the two remaining corner blocks by the same
elimination.

The paired blocks and inverses follow by
unitarity in the fixed Gram basis. This bounds \(y,l\)
and their inverses in the full matrix space, hence in
compact sets of the group. On these sets a small change
in the head and in \(l\) changes the arguments of \(W\)
by a right \(J\)-translation, uniformly by compactness.
Consequently \(V_p(l)\) is locally constant in both variables
with uniform neighborhoods on compact sets.

On the orbit of \(z\), set
\[
 \Phi_{p,q}(e)=\int_H\langle V_p(hl),V_q(hl)\rangle\,dh,
                           \qquad e=l^{-1}z .
\]
Right invariance of \(dh\) makes this independent of the
lift \(l\). Since \(N\in A_T^\times\), Witt's theorem in each factor
of the semilocal base shows that the orbit is the whole quadric
\(h(e,e)=-N\). This is a compactly
supported, locally constant function on the quadric. For
the local section at \(e_0=l_0^{-1}z\), take \(e\) close
to \(e_0\) and put \(b_0=h(e_0,e)\), \(d_0=\bar b_0/b_0\).
At each component take the neighborhood small enough that
\((d_0-1)/4\) belongs to the maximal ideal.
Hensel's lemma at the simple residue root \(0\) of
\(u^2+u-(d_0-1)/4\) gives a unique \(u\) in that ideal.
Then \(\lambda=1+2u\) is the square root of \(d_0\) near \(1\),
including in residue characteristic two.

Uniqueness gives \(\lambda\bar\lambda=1\) and
\(\lambda b_0=\overline{\lambda b_0}\).
After multiplying \(e\) by \(\lambda\), reflection in
\(e_0+\lambda e\) sends it to \(-e_0\), and reflection
in \(e_0\) gives \(e_0\). Their product with the scalar
is a unitary \(s(e)\) tending to \(1\).
Then \(l_0s(e)\) is the section. The support of
\(\Phi_{p,q}\) is contained in a compact image under
\(l\mapsto l^{-1}z\) by the preceding support bound,
so \(\Phi_{p,q}\) has compact support.
On the ambient space it admits a compact step extension
by a finite partition into compact open balls.

For the top identity expand the inner product of the two
orbital tensors. For fixed nonzero \(p,q\), its absolute
majorant in \((l,y_1,y_2)\) has compact support by the
bounds just proved, applied to the \(p\) factors at \(y_1\)
and the \(q\) factors at \(y_2\). It is integrable for a
bounded entry test. Put \(y_2=y_1x\) by left invariance,
and push the positive Haar measure in \(y_1\) through
\(y_1=h_1\sigma g\), with \(h_1\in H\), \(\sigma\) in the
last floor and \(g\) in the lower product \(M_\varrho\).
For each such tuple use right invariance in \(l\), followed
by the positive Haar decomposition
\(l=h_2\tau(h_1\sigma)^{-1}\).
Tonelli transports the absolute majorant to these floor
variables. The weight \(\phi(h(z,l^{-1}z))\) becomes
\(\phi(h(z,\sigma\tau^{-1}z))\), since \(h_1,h_2\) fix \(z\).
Both earlier Weyl elements commute with \(G_\varrho\),
so Fubini gives the two terminal tail correlations.

The product \(\mathcal D_\varrho^T(p,1)\mathcal D_\varrho^T(q,1)
=\mathcal D_\varrho^T(p,q)\) gives the head density.
This proves
\[
 \begin{split}
 \mathcal I_\varrho^T(p,q;\phi\circ Z_\varrho)
 &=\int\phi(h(z,e))\Phi_{p,q}(e)\,dQ_\varrho(e)\\
 &=\int_{A_T}\phi(t)\operatorname{md}(\pi)^{-1}
        \int\Phi_{p,q}(e(t,x))\,d\nu_{t\bar t/N-N}(x)\,dt .
 \end{split}
\]
The inner expression with its modulus factor is the finite
last-entry form. For finitely many heads with the same
last entry \(t\) it is positive semidefinite, since the
pairing on every lift is a Gram matrix and both fiber
integrations are positive. It is continuous in the heads
and in \(t\) by the uniform support and the compact-test
continuity of the norm-fiber law. All floor forms, including
this terminal form, are divided by the same
\(\mathcal R_Z\) of Section~\ref{sec:finite-bottom-normalization}
in the finite sieve. The frequency and bottom bounds are
proved in Sections~\ref{sec:finite-frequency}--\ref{sec:finite-selected-bottom}.

\subsection{Stable ideals and classes of prescribed denominator}
\label{sec:finite-stable-shells}

\sectionopening{In this subsection, we determine which ideals can occur in the denominators of two
correlated vectors. Their indices give the summation variables for
Section~\ref{sec:finite-shell-reduction} with the lattice stabilizers
of Section~\ref{sec:compact-floor-haar}.}

Use the projected lattice \(\Lambda\), with its integral
unimodular Gram, and the original level scalar \(M\) on \(A_T\).
Let \(F_i=\langle e_0,\ldots,e_{i-1}\rangle\).
At a pair \(Y,Y'=Yx\) with nonzero plain Bessel correlation,
there are \(u,v\in U\) such that \(uY,vY'\in K_T\) and
\((vY')^{-1}uY\in J\). Indeed the two vectors have a common
nonzero coordinate of \(W_Z\), which gives both moves into
the same coset of \(J\). Consequently the support in \(x\)
of the absolute floor majorant is contained in
\(\Omega_J:=\bigl(\bigcup_Y Y^{-1}UY\bigr)J\).

Let \(\mathfrak d_i(Y,x)\) be the set of \(h(e_i,w)\) with
\[
 w\in F_i^\perp,\quad w'-w\in F_i,\quad
 Y^{-1}w\in\Lambda,\quad Y^{-1}w-(Y')^{-1}w'\in M\Lambda .
\]
It is a full fractional ideal. Write \(w'=w+d\) and map
\((w,d)\) to the pair
\(\bigl(Y^{-1}w,M^{-1}(Y^{-1}w-(Y')^{-1}(w+d))\bigr)\).
The map on the full product is invertible. The preimage
of the product lattice intersects \(F_i^\perp\oplus F_i\)
in a lattice, and projection to \(h(e_i,w)\) is surjective
on this subspace. This gives a compact open integer module
in each field factor. The stable ideal is locally constant in
\((Y,x)\). Indeed the congruence implies that both transported
vectors lie in \(\Lambda\). Right multiplication of \(Y,Y'\) by
independent elements of \(J\) preserves these integral vectors modulo
\(M\Lambda\), and the same holds for the inverse changes.
The ideal therefore depends only on the two open cosets
\(YJ,Y'J\). At the active pair it is integral:
\(u^{-1}e_i\equiv e_i\bmod F_i\) and \(uw=(uY)Y^{-1}w\)
is integral, so \(h(e_i,w)=h(e_i,uw)\in\mathcal R\).
Write \(\mathfrak d_i=c_i\mathcal R\). Its depth is
\(D_i=\operatorname{md}(c_i)^{-1}\).

For any integral self-conjugate \(C\in A_T^\times\) in
all the \(\mathfrak d_i\), each \(w\in F_j^\perp\)
with \(Y^{-1}w\in\Lambda\) has a lift \(w'\equiv w\bmod F_j\)
such that
\[
 Y^{-1}w-(Y')^{-1}w'\in M C^{-2(\varrho-j)}\Lambda .
\]
For \(j=\varrho\), take \(w'=v^{-1}uw\).
The unipotents act trivially on \(F_\varrho^\perp/F_\varrho\),
and \((vY')^{-1}uY\in J\) gives the congruence.
Suppose the lift is available at \(i+1\) with exponent
\(D=2(\varrho-i-1)\). Divide a stable pair at the value
\(c_i\) by \(c_i\), giving \(\zeta,\zeta'\) of pairing one
with \(e_i\), with both transported vectors in \(C^{-1}\Lambda\)
and their difference in \(MC^{-1}\Lambda\).

For the prescribed \(w\) put \(t=h(e_i,w)\in\mathcal R\)
and \(w_0=w-t\zeta\). Apply the induction to \(Cw_0\)
and divide by \(C\). This produces \(w_0'\equiv w_0\bmod F_{i+1}\),
with transported difference in \(MC^{-D-1}\Lambda\).
The coefficient \(b_1\) of \(e_i\) in \(w_0'-w_0\) equals
\(h(\zeta',w_0')-h(\zeta,w_0)\), since
\(\zeta'-\zeta\in F_i\) and \(w_0\perp F_i\).
In the transported lattices, expand this difference by pairing
the transported \(\zeta'\) against the difference for \(w_0\),
and the difference for \(\zeta\) against the transported \(w_0\).

The two terms belong to \(MC^{-D-2}\mathcal R\). Thus
\(w'=t\zeta'+w_0'-b_1v^{-1}e_i\) is the required lift
at \(i\), since \((Y')^{-1}v^{-1}e_i\) is integral and
\(v^{-1}e_i\equiv e_i\bmod F_i\).
At \(j=0\), \(w'=w\). Testing \(w\in Y\Lambda\) gives
\(C^{2\varrho}(1-x^{-1})/M\) integral, hence
\(C^{2\varrho}(x-1)/M\) integral by unitary adjunction.
In particular if \(x\notin J\) and every proper integral
ideal has index at least \(Q_0\), some \(D_i\ge Q_0\).
Otherwise all \(c_i\) are units in \(\mathcal R\), and
\(C=1\) gives \(x\in J\).

On a head of length \(j\le\varrho\), assume also that
\(w_p^{-1}Y,w_q^{-1}Y'\in\mathcal U_{j}\). Choose
an integral self-conjugate scale \(\alpha\) divisible by
all the partial products \(P_a=\prod_{i<a}p_i\),
\(Q_a=\prod_{i<a}q_i\), and by \(M\) if \(j>0\).
The products here are integral at nonzero contributions.
Indeed take two moves \(s,t\in R_j\) so that
\(sY,t w_p^{-1}Y\in K_T\). Their ratio is \(s w_p t^{-1}\in K_T\).
Its leading dual-covector minors are \(P_a\) by triangularity.
Replacing the last covector of the minor of size \(a+1\)
by covector \(d\) gives \(P_{a+1}(s e_a^*)_d\), since
right unitriangular changes of the first \(a+1\) columns
preserve this minor. Thus \(Y^{-1}e_a^*\in\alpha^{-1}\Lambda\)
for \(a<j\), by multiplication with \((sY)^{-1}\).
The same holds for \(Y'\) and \(q\). The vector
\(\alpha^2 e_a^*\) now has both transported vectors in
\(\alpha\Lambda\subset M\Lambda\), so
\(\alpha^2\in\mathfrak d_a(Y,x)\).

The denominator ideal \(\mathfrak J_x\) of the entries of
\((x-1)/M\) has generator \(c\), given in each field factor
by the uniformizer to the maximum of zero and the negative
valuations of those entries. Write \(D_x=[\mathcal R:\mathfrak J_x]\).
If all depths after the head are less than \(\sigma^{-2}\),
where \(0<\sigma<1\), take
\(C=\alpha^2\prod_{a=j}^{\varrho-1}c_a\bar c_a\).
It belongs to every stable ideal and the induction gives
\[
 D_x\le \operatorname{md}(C)^{-2\varrho}
       \le \operatorname{md}(\alpha)^{-4\varrho}
                                      \sigma^{-8\varrho(\varrho-j)}.
\]
Let \(H=2^t\) be the least dyadic height at least \(D_x\),
and \(\Lambda_\alpha=2/\operatorname{md}(\alpha)\).
If \(H>\Lambda_\alpha^{2400 n^2}\), take
\(\sigma=H^{-1/(800n^2)}\). The displayed bound is then at
most \(H^{1/100+1/(600n)}<H/2\), contradicting \(H/2<D_x\).
Thus on each such shell a floor after the head has depth at
least \(\sigma^{-2}\) at every active pair.

Each part of a shell with one denominator ideal \(c\mathcal R\)
lies in the position box of scale \(\bar c c\), since
\(\bar c c(x-1)/M\) is integral there. Its loss is
\(\Lambda'=2D_x^2\le\Lambda_\alpha H^2\).
The number of boxes is at most \(2H^{9n}\).
Indeed for \(a=3\varrho+5<9n\) the Euler product of finite-index
ideals of \(\mathcal R\) is bounded by
\(\zeta(a)^{[E:\mathbb Q]}\le2\) by the scale calculation of
Section~\ref{sec:compact-floor-haar}. Each ideal of index at
most \(H\) contributes at least \(H^{-a}\) to that sum.
This count applies at every projected place.

\subsection{Finite correlations on bounded sets}
\label{sec:finite-position-box}

\sectionopening{In this subsection, we bound weighted correlations on compact sets of relative positions.
The local vector count from Section~\ref{sec:compact-floor-volume}
supplies the estimate used for inverse weights in
Section~\ref{sec:finite-absolute-pivots}.}

From the \(k-1\) orthonormal coordinates of \(X_0\) outside the
distinguished column in Section~\ref{sec:period-finite-coordinates},
use \(k-1-2m_+=k-6n-7\) coordinates. Choose two disjoint blocks
of size \(2m_++2\) among them, with \(m_+=3n+3\). The volume
exponent in this finite calculation is the free rank minus \(3n+1+m_+\), hence
\[
 s=(k-6n-7)-2(2m_++2)-(3n+1+m_+)=k-24n-27 .
\]
Take \(E_a^K\) from the floor sums in
Section~\ref{sec:real-weighted-products}, using the finite
floor measures and \(W_a=\prod_{i<a}D_i^{-s}\) with the
depths of Section~\ref{sec:finite-stable-shells}. With the
finite inverse section moduli \(H_{p,T}\) and the two
kernels \(K_1,K_2\) in those sums, set
\[
 \mathcal W_j=H_{p,T}^2
   \Lambda_\alpha^{3\cdot10^6n^3}E_0^{K_1}E_j^{K_2}.
\]
For an integral, invertible, self-conjugate scalar \(\gamma\),
let \(\Omega_\gamma\) consist of the elements \(x\in\Omega_J\) with
\(\gamma(x-I)/M\) integral, and put
\(\Lambda'=2/\operatorname{md}(\gamma)\). Use
\(K(g,y)=\langle W_Z(g),W_Z(d_0y)\rangle\), with \(d_0=1\) or
\(d_0=w_q^{-1}w_p\) and starting floor \(j_0=0\) or \(j_0=j\),
respectively. For the original quotient measure \(Q\),
we prove
\begin{equation}\label{eq:finite-position-energy}
 \int_{\Omega_\gamma} E_{j_0}^K\,d\mu
 \le n\delta_U(\Lambda')^{4900n\varrho}
                     \iint |K(g,y)|^2\,dQ(g)dQ(y).
\end{equation}

Let \(B_v,B_y\) be the two chosen blocks and \(X'\) the span of
the remaining coordinates in this set. Their ranks are
\[
 h_0=2m_++2=2(3\varrho+5)+4=6n+8,\qquad
 d'=k-6n-7-2h_0=k-18n-23.
\]
All three are spanned by original orthonormal vectors of \(X_0\)
outside the distinguished column. They are integral orthogonal
summands of every remaining space \(V_j\), including at the
places over \(N\).
For \(g\in K_T\) and a marked position
\(x=l^{-1}ulj_0\), \(u\in U,\ j_0\in J\), choose a direct
summand \(L_0\subset X'_{\mathcal R}\) of rank \(D=d'-3\varrho\)
in the kernel of \((u-I)lg^{-1}\). Such a summand exists by
saturation in each local factor, since \(u-I\) sends
\(F_\varrho^\perp\) into \(F_\varrho\) and has rank at most
\(2\varrho\). For \(w\in L_0\) both \(g^{-1}w\) and
\((gx)^{-1}w=j_0^{-1}g^{-1}w\) are integral and congruent
modulo \(M\).

Let \(\phi(v)\) be the inverse volume of
\(h(v,L_0)\). A basis of \(L_0\) reads \(D\) pairing
coordinates in an integral invertible change of basis.
Counting the minimum valuation in each factor gives
\[
 \int_{cX'_{\mathcal R}}\phi(v)^s\,dv
 =\operatorname{md}(c)^{d'-s}
   \prod_{w\in T}\frac{1-(\mathrm Nw)^{-D}}
                      {1-(\mathrm Nw)^{-(D-s)}}
 \le 2\operatorname{md}(c)^{d'-s}.
\]
Here \(D-s=3n+7\) and the product is bounded as in
Section~\ref{sec:compact-floor-haar}.
For boxed \(g\), the orbit vector \(\sigma^{-1}e_a\) is
integral on \(\mathcal U_{a+1}\).

Transporting \(L_0\)
by \(\sigma\) shows
\(D_a(\sigma g,x)\le\phi((\sigma^{-1}e_a)_{X'})\).
The norm-block estimate of Section~\ref{sec:compact-floor-volume}
bounds the conditional mass over \(X'\) by \(2\), so the
one-floor integral of \(D_a^s\) on the near locus is at most
\(4\). Rebasing \(g\) by \(R_a\) and using invariance of the
earlier depths gives the finite version of
\eqref{eq:real-depth-first}, with one-floor contribution \(4\).

Use the \(U_a\) coordinates \((v,\beta)\) of
Section~\ref{sec:compact-floor-haar}. The \(e_a^*\)-column
after subtracting the identity has vector part \(v\) and
\(e_a\)-coefficient \(z=\beta-\tau h(v,v)\).
The integral projection \(z\mapsto z-\tau(z+\bar z)\)
recovers \(\beta\), also at residue characteristic two.
The condition of lying in \(J\) is exactly divisibility of
\(v,\beta\) by \(M\). Thus set
\[
 \delta_a=\operatorname{md}(M)^{d_a+1/2},\qquad
 \prod_{a<\varrho}\delta_a=\delta_U,\qquad
 c_a=\delta_a(\Lambda')^{4900n}.
\]
For \(x_0,x_1\in\Omega_\gamma\), unitarity gives
\[
 M^{-1}(x_1x_0^{-1}-I)
    =M^{-1}(x_1-x_0)x_0^{-1}\in\gamma^{-2}M_r(\mathcal R).
\]
This persists after conjugation by a boxed element. When
the relative element belongs to \(U_{<a}U_a\), project its
\(e_a^*\)-column modulo \(F_a\) to read the \(U_a\) column.
The vector and skew parameters then belong to
\(M\gamma^{-2}(V_{a+1})_{\mathcal R}\) and
\(M\gamma^{-2}\mathcal R^-\), respectively.

We apply the forward-weight and square-ascent argument of
Section~\ref{sec:real-position-ball}. For the forward weight
take \(g\) boxed and \(x_0=g^{-1}y\in\Omega_\gamma\). If \(u_a\in U_a\)
has vector \(v\) and \(g^{-1}\nu u_a y\in\Omega_\gamma\) for some
\(\nu\in U_{<a}\), the column bound applies to \(u_a\).
For a stable pair \(\zeta,\zeta'\) at \(g,u_a y\), pair its two
transported lifts with the common vectors \(w\in L_0\) at
\(g,y\). The column formula for \(u_a w\) gives
\[
 h(\zeta,w)-h(u_a^{-1}\zeta',w)
 =\overline{h(e_a,\zeta)}h(v,w)\in M\mathcal R .
\]
Put \(I=h(v/M,L_0)\) and let \(\mathfrak d_a\) be the stable
coefficient ideal for this pair. The displayed congruence gives
\(\overline{\mathfrak d_a}\,I\subseteq\mathcal R\).
When \(I\) is full, conjugation preserves product Haar measure
and \(\operatorname{vol}(I^{-1})=\operatorname{vol}(I)^{-1}\). Hence
\[
 D_a^{-s}=\operatorname{vol}(\overline{\mathfrak d_a})^s
           \le \phi((v/M)_{X'})^s .
\]
If \(I\) vanishes in some field factor, the right side is infinite.

Integration over the allowed Heisenberg region is bounded by
\[
 2\delta_a\operatorname{md}(\gamma)^{-2(d_a-s)-1}\le c_a .
\]
The forward induction of \eqref{eq:real-forward-weight}
applies: translate \(y\) into the box modulo \(U_{<a+1}\),
integrate the older unipotents first, and use invariance of
depth \(D_a\) under their action on the second point. That
action transports its stable lift without changing it
modulo \(F_a\). For a box move \(\sigma u\in G_aU_{<a}\),
replace \(y\) by \(\sigma y\) and \(\nu\) by
\(\sigma u\nu\sigma^{-1}\); the first \(a\) depths and the
position are preserved.

For the square ascent, use the cut by positive mass of
\(\{\nu\in U_{<a}:g^{-1}\nu y\in\Omega_\gamma\}\).
At floor \(a\ge j_0,\ a<\varrho\), recenter about a point \(u_{a,0}\)
of the nonzero support, with
\(g_c=tug\in K_T,\ u\in U_{<a},\ t=t_1n_1\in G_{a+1}U_a\).
For \(u_a\) on this support compare the positions
\(x_{u_a}=g^{-1}\nu_{u_a}u_a y\) and \(x_0=g^{-1}\nu_0 u_{a,0} y\)
in the box. The conjugate \(g_c x_{u_a}x_0^{-1}g_c^{-1}\)
belongs to \(U_{<a}\,t u_a u_{a,0}^{-1}t^{-1}\).
Hence \(u_a'=t u_a u_{a,0}^{-1}t^{-1}\) lies in the column box,
and the substitution preserves Haar. The vector of \(u_a\)
is \(t_1^{-1}v'+v_0\) for the vectors \(v',v_0\) of
\(u_a',u_{a,0}\).

Put \(y_\sigma=\sigma^{-1}f_{a+1}\), and let \(C_{a+1}^K\) be
the correlation integrated from floor \(a+1\) through the terminal stabilizer.
For \(\sigma\in G_{a+1}\), the simple-root sum of
\(\sigma u_a\sigma^{-1}\) is \(-h(v,y_\sigma)\). Since
\(a\ge j_0\), the twist \(d_0\) is the identity on \(V_a\) and
commutes with this unipotent. Only the second argument moves,
and the inner product is linear in that argument. Thus
\[
 C_{a+1}^K(g,u_a y)=\int_{G_{a+1}}
 \psi_T\!\left(-M^{-1}h(v,y_\sigma)\right)
 C_{a+2}^K(\sigma g,\sigma y)\,d\theta_{a+1}(\sigma),
 \qquad \psi_T(z)=\psi_{E,f}(-z/\delta_E).
\]
The offset \(v_0\) gives a
unit phase in the quadric variable \(z=t_1\sigma^{-1}f_{a+1}\).
The quadric function is supported on integral \(z\):
nonzero correlation implies \(\sigma g\in\mathcal U_{a+2}\),
hence also \(\sigma t_1^{-1}g_c=\sigma n_1u g\), since the
extra conjugate is in \(U_{<a+1}\). Now use the integral
projected-column bound at \(g_c\).

Use \(v'/M\) as the Fourier variable and disintegrate the
quadric over \(X'\). Cauchy--Schwarz on the conditional
integer box contributes at most \(2\). Enlarge in the \(X'\)
Fourier variable and apply additive Plancherel with the
integral self-dual measure. The complementary vector box,
the skew box, and the \(M\)-scaling give the square-ascent contribution
\[
 2\delta_a\operatorname{md}(\gamma)^{-2(d_a-d')-1}\le c_a.
\]
Both bounds by \(c_a\) follow from \(d_a-s\le r-s=26n+26\).
The case of zero cut mass follows by Tonelli. A simultaneous
move by \(G_{a+1}\) preserves the next cut, since it normalizes
the older unipotent with modulus one. At \(a=\varrho\),
Cauchy--Schwarz on the terminal stabilizer contributes at most one
by the compact coset bound.

The quotient integration in the proof of
\eqref{eq:real-position-energy} uses only these two inequalities
and the product Haar law. With the finite floor measures it
gives \eqref{eq:finite-position-energy}, since the product of
the contribution is \(\delta_U(\Lambda')^{4900n\varrho}\).

For the twisted kernel, conjugation by \(d_0\) on \(U\) has
modulus \(J_{d_0}=\prod_{a<j}\operatorname{md}(p_a/q_a)^{d_a+1}\).
The vector part contributes \(d_a\) and the skew center one.
Thus \(\int F(d_0y)dQ(y)=J_{d_0}\int F(y)dQ(y)\), since changing
the unipotent variable in the Haar disintegration under
\(y\mapsto d_0y\) contributes \(J_{d_0}^{-1}\).
The head-density identity is
\[
 (\mathcal D_j^T)^2H_{p,T}^2J_{d_0}
 =\prod_{a<j}\operatorname{md}(q_a)^{-1}
 \le\Lambda_\alpha^2 ,
\]
where the last inequality follows from \(\alpha/\prod_{a<j}q_a\)
being integral.

For a measurable \(\Omega\subseteq\Omega_\gamma\) and
\(0\le f_0\) with \(f_0^2\le e_*^2\mathcal W_j\), \(e_*\ge0\),
the position-box estimate is
\[
 \mathcal D_j^T(p,q)\int_{\Omega} f_0\,d\mu
 \le e_*\,\Lambda_\alpha^{1500000 n^3+1}
                  (\Lambda')^{25000 n^2}\mathcal R_Z
\]
by Cauchy--Schwarz, \eqref{eq:finite-position-energy},
\(n(\Lambda')^{4900n\varrho}\le(\Lambda')^{25000n^2}\),
and the quotient energy bound of
Section~\ref{sec:finite-bottom-normalization}.

\subsection{Reciprocal weights and absolute pivot bounds}
\label{sec:finite-absolute-pivots}

\sectionopening{In this subsection, we obtain absolute integral estimates for both kernels before imposing
an oscillatory weight. Section~\ref{sec:finite-position-box} supplies
their local weights, which also enter the Fourier argument of
Section~\ref{sec:finite-frequency}.}

Use the finite depths in \(I_a=\mathbf1_{\mathcal U_a}
W_a^{-1}\) and in the sums \(B_a^K\) of
Section~\ref{sec:real-weighted-products}. Fix \(x\in\Omega_J\) and write \(C_\alpha=\Lambda_\alpha^{10^6n^3}\) and
\(H_{p,T}=\prod_{a<j}\operatorname{md}(p_a)^{-d_a-1/2}\).
We prove
\begin{equation}\label{eq:finite-cross-weight}
 \int_{U_{<j}}I_j(w_p\nu g)\,d\nu\le C_\alpha H_{p,T}
                      \qquad(g\in\mathcal U_j).
\end{equation}
Here \(\alpha/P_a\) is integral for every initial segment
\(P_a=\prod_{b<a}p_b\). To rebase \(g\) into \(K_T\)
by \(\gamma u_0\in G_jU_{<j}\), conjugate the older
unipotents by \(\gamma\) and use right translation by
\(u_0\). These preserve Haar, and \(\gamma\) commutes with
\(w_p\) and preserves \(I_j\).

For \(g\in K_T\), take \(u\in U_a,\ \nu\in U_{<a}\) with
\(w_{p,<a+1}u\nu g\in\mathcal U_{a+1}\). Set \(s_0=(u\nu)^{-1}\)
and choose \(t\in R_{a+1}\) so that \(t w_{p,<a+1}u\nu g\)
is integral. The ratio of \(g\) and this matrix is
\(s_0 w_{\bar p,<a+1}t^{-1}\in K_T\).
Apply the replaced-covector minor of
Section~\ref{sec:finite-stable-shells} to get
\(\bar P_{a+1}s_0e_a^*\in\Lambda\).
Divide by \(\bar P_a\) and project away the earlier pairs,
which removes \(\nu^{-1}\) modulo \(F_a\).
Thus \(cu^{-1}e_a^*\) is in the \(\alpha^{-1}\)-box on
the \(a\)-th and later pairs, where \(c=\bar p_a\).

On the common summand \(L_0\) of
Section~\ref{sec:finite-position-box}, impose the \(a\)
equations \(h(e_b^*,\nu w)=0\) for \(b<a\). Their saturated
kernel contains a primitive submodule of rank \(d'-3\varrho-a\).
The equations ensure that \(w_{p,<a+1}u\nu w\) is
orthogonal to \(F_a\). That vector gives equal stable lifts
with coefficient \(h(cu^{-1}e_a^*,w)\), as the lower
unipotent acts trivially modulo \(F_a\) on \(F_a^\perp\).
Hence \(D_a\le\phi(v_{X'})\) for \(v\) the \(V_{a+1}\)-part
of \(cu^{-1}e_a^*\) and \(\phi\) defined using this smaller
submodule. The scaled content integral has bound
\(2\operatorname{md}(\alpha)^{-(d'-s)}\), since
\(d'-3\varrho-a-s\ge2n+8\).

In the Heisenberg coordinates \((\omega,\beta)\) of
\(u^{-1}\), two allowed centers at fixed \(\omega\) satisfy
\(c(\beta-\beta')\in\alpha^{-1}\mathcal R\).
In a nonsplit factor \(c\) is a unit times a power of
a fixed-field uniformizer. In a split pair, the skew
coordinate is \((z,-z)\), so the smaller of the two
volume constraints is at most their geometric mean.
The skew fiber measure is thus bounded by
\(\operatorname{md}(c\alpha)^{-1/2}\).

The vector change \(v=c\omega\) contributes
\(\operatorname{md}(c)^{-d_a}\) in the integral. Together
with the scaled content and the complementary vector box,
the integral of \(D_a^s\) on the indicated neighborhood is bounded by
\[
 2\operatorname{md}(p_a)^{-d_a-1/2}
             \operatorname{md}(\alpha)^{-(d_a-s+1/2)}.
\]
The earlier depths and near condition are unchanged
by the added moves in \(G_a\).
Indeed, write the product at step \(a+1\) as
\(w_{p,<a+1}u\nu=(w_{p,a}u)w_{p,<a}\nu\), where \(w_{p,a}\)
acts on the \(a\)-th pair alone. The factor \(w_{p,a}u\in G_a\)
preserves the first \(a\) depths, and
\(\mathcal U_{a+1}\subseteq\mathcal U_a\). Hence the earlier
inverse weights factor out as \(I_a(w_{p,<a}\nu g)\) on the
support. The primitive submodule used for the \(a\)-th integral
may depend on \(g,x,\nu\); its rank and the bound for that
integral are uniform in all three. Iterating in the Haar order
\(u\nu\) costs at most \(C_\alpha H_{p,T}\), since
\(a<j\le\varrho<n\) and \(d_a-s\le26n+26\).
This proves \eqref{eq:finite-cross-weight}.

For every nonnegative measurable left-\(R_j\)-invariant \(B\)
supported on \(\mathcal U_j\) and every \(\sigma\)-finite measure
\(\rho\) on the group, Tonelli now gives
\[
 \int B(g)I_j(w_p g)\,d(\eta_{<j}*\rho)(g)
 \le C_\alpha H_{p,T}\int B(g)\,d\rho(g).
\]
Indeed \(B(\nu g)=B(g)\) for \(\nu\in U_{<j}\).
The same bound holds with \(w_p^{-1}=w_{\bar p}\), since
\(\alpha=\bar\alpha\) and conjugation preserves the modulus.

On \(\mathcal U_{j+1}\) the floor \(j\) mass is at
most \(V_0=\zeta_{\mathcal R}(3\varrho+5)\le2\), by
Section~\ref{sec:compact-floor-haar}. Apply the ordinary
Cauchy--Schwarz bound and the first-deep-floor argument of
Section~\ref{sec:real-depth-majorant}, using the finite
one-floor contribution \(4\) in Section~\ref{sec:finite-position-box}.
Explicitly, let \(P_j^K\) be the integral of
\(|C_{j+1}^K(\sigma g,\sigma gx)|\) over \(\theta_j\).
Then \((P_j^K)^2\le V_0 B_j^K I_j\).
If every nonzero terminal contribution has some floor
\(a\ge j\) with \(D_a\ge e^{-1}\), \(0<e\le1\), stop the
tail expansion at the first such \(a\). The no-stop branch
vanishes, since higher groups preserve each earlier depth.
The square of each remaining integral is at most
\(e^s4^\varrho B_j^K I_j\) by Cauchy--Schwarz with
\(W_a^{-1}=D_a^{-s}W_{a+1}^{-1}\) on the stopping locus.
Thus \((P_j^K)^2\le e^s C_\alpha B_j^K I_j\),
using \(\varrho^2 4^\varrho\le C_\alpha\).

Write \(z=w_p^{-1}g\). In the two-pivot majorant
\(\mathcal M_j(x)=\int P_j^{K_1}(g)P_j^{K_2}(z)\,dM_j(g)\)
the product of the two weights and energies can be crossed
as
\[
 [B_j^{K_1}(g)I_j(z)]\,[B_j^{K_2}(z)I_j(g)] .
\]
Cauchy--Schwarz and \eqref{eq:finite-cross-weight} bound
the first integral by \(H_{p,T}C_\alpha E_0^{K_1}\).
For the second change \(g=w_p z\).
The integrand in \(z\) is left \(G_j\)-invariant,
and \(d\mu=d\mu_j*M_j\) with \(\mu_j\) Haar on \(G_j\).
Since \(w_p\) commutes with \(G_j\), the invariant-function
quotient identity in Section~\ref{sec:real-weighted-products}
applies with the finite measures.

The second integral is
then at most \(H_{p,T}C_\alpha E_j^{K_2}\).
It follows that \(\mathcal M_j^2\le V_0^2\mathcal W_j\).
On a shell \(H>\Lambda_\alpha^{2400n^2}\), take
\(\sigma=H^{-1/(800n^2)}\) as in Section~\ref{sec:finite-stable-shells}.
Suppose \(P_j^{K_2}(z)>0\). Expanding its tail integrals gives
some \(t\in G_j\) with
\[
 W_Z(tw_p^{-1}g)\ne0,\qquad W_Z(tw_q^{-1}gx)\ne0 .
\]
Here all later groups lie in \(G_j\), and \(w_q^{-1}w_p\)
commutes with \(t\). The support of \(W_Z\) lies in
\(UK_T\subseteq\mathcal U_j\). Thus for every \(h\in G_j\),
multiplication on the left by \(ht^{-1}\in R_j\) gives
\[
 w_p^{-1}hg,\ w_q^{-1}hgx\in\mathcal U_j .
\]
At each such \(h\) with \(K_1(hg,hgx)\ne0\), both hypotheses
of the remote-shell argument in Section~\ref{sec:finite-stable-shells}
therefore hold. It gives some \(a=a(h)\ge j\) with
\(D_a(hg,x)\ge\sigma^{-2}\). Stopping at the first such index on
each nonzero contribution uses the same bound for all \(h\).
The integrand vanishes if the second pivot is zero. Using the
deep estimate on the first pivot with \(e=\sigma^2\) gives
\(\mathcal M_j^2\le V_0^2\sigma^{2s}\mathcal W_j\).

At \(j=0\) both pivots coincide and \(M_0\) is the atom
at the identity. If every active point has some
\(D_a\ge e^{-1}\), using the deep bound for both identical
factors gives \(\mathcal M_0^2\le e^{2s}\mathcal W_0\);
the factor \(C_\alpha^2\) from the two bounds is at most
the \(C_\alpha^3\) in \(\mathcal W_0\).

\subsection{Local Fourier estimates for the leading coordinates}
\label{sec:finite-frequency}

\sectionopening{In this subsection, we use translation invariance of the finite kernels to identify the
frequencies that can contribute. The absolute integral estimates of
Section~\ref{sec:finite-absolute-pivots} control their magnitudes in
the summation of Section~\ref{sec:finite-shell-reduction}.}

Fix the finite data of Section~\ref{sec:finite-common-entry}.
Use \(d'=k-18n-23\), the dimension of \(X'\), and
\(C_\alpha=\Lambda_\alpha^{10^6n^3}\).
Write “box \(a\)” for vectors or matrices with integral
coordinates after multiplication by \(\alpha^a\).

Suppose \(g,w_p^{-1}g\in\mathcal U_{j}\).
Factor a move at \(g\) into the middle group and older
unipotent, and choose \(t\in G_j,\ u\in U_{<j}\) such
that \(utg\in K_T\). Since \(t\) commutes with \(w_p\),
choose \(v\in R_j\) with \(vw_p^{-1}tg\in K_T\).
Their ratio is \(u w_pv^{-1}\in K_T\).
The minors in Section~\ref{sec:finite-stable-shells} give
\(P_a\in\mathcal R\) and \(P_{a+1}u e_a^*\in\Lambda\)
for \(a<j\), with the leading products \(P_a=\prod_{b<a}p_b\).

Use the integral quotients \(\alpha/P_a\) to conclude
\(p_a^{\pm1}\in\alpha^{-1}\mathcal R\) and
\(u e_a^*\in\alpha^{-1}\Lambda\).
In Witt order these \(j\) dual columns of \(u\) have
upper, middle and lower blocks \(C,D,E\), with \(E\)
lower unitriangular.
Its upper diagonal block is \(A=(E^*)^{-1}\) and its
upper middle block is \(-A D^*J_0\), with \(J_0\) the
integral middle Gram. The nilpotent inverse series
bounds \(A\) in box \(j-1\), hence \(u,u^{-1}\) in
box \(j\).

Thus \(tg\) is in box \(j\), and
\(tw_p^{-1}g\) in box \(j+1\), also when \(j=0\) by
taking \(t=g^{-1}\).
For \(\sigma\in G_j\) on the support of a pivot tail
at \(g\), choose \(\zeta\) with
\(\zeta\sigma g\in K_T\), \(\zeta\in R_{j+1}\).
Projecting \((tg)(\zeta\sigma g)^{-1}f_j\) off the
earlier pairs gives \(t\sigma^{-1}f_j\), since
\(\zeta^{-1}f_j=f_j\bmod F_j\).
The orbit vector is therefore in box \(j\), and the
corresponding vector from the pivot at \(w_p^{-1}g\)
is in box \(j+1\). Here \(f_\varrho=z\), so the final
pivot also uses its norm quadric, with the stabilizer
integration occurring after that pivot.

Use the finite character \(\psi_T(x)=\psi_{E,f}(-x/\delta_E)\) on
\(A_T\). In each field component the trace-dual of the integers is
the inverse different. Thus for \(\psi_T\) the annihilator of the
integer lattice is that same lattice, and its Haar measure of mass one
is self-dual, including above \(2\). The level factor \(M^{-1}\) enters
through the Bessel character. On two norm
quadrics in \(V_j\), test on boxes \(a,a'\), and put
\(c_j=\dim V_j-d'\). The operator with kernel
\(\psi(\eta h(v,y))\), \(\eta\in A_T^\times\), has
squared \(L^2\)-operator norm on these boxes at most
\[
 4\operatorname{md}(\eta)^{-d'}
               \operatorname{md}(\alpha)^{-(a+a')c_j}.
\]
Use the three orthogonal summands \(X',B_v,B_y\) fixed in
Section~\ref{sec:finite-position-box}. Impose the norm of \(v\) on \(B_v\) and
the norm of \(y\) on \(B_y\). In a box of exponent \(a'\)
for \(y\), a block of rank \(h_0\) has conditional volume
\[
 \operatorname{vol}(B_y\mid \text{fixed norm})
            \le 2\operatorname{md}(\alpha)^{-a'(h_0-1)}.
\]
This follows from Section~\ref{sec:compact-floor-volume}
by scaling the norm-value Haar by
\(\operatorname{md}(\alpha)^{-a'}\).
The other \(c_j-h_0\) nonfree coordinates contribute their box
volumes, giving the bound
\(2\operatorname{md}(\alpha)^{-a'(c_j-1)}\).
The same bound with \(a\) applies to the nonfree coordinates
of \(v\).

Fix the coordinates of \(v\) outside \(X'\) and \(B_v\).
Apply Cauchy--Schwarz in the coordinates of \(y\) outside
\(X'\) and \(B_y\). For each fixed tuple of these coordinates,
the phase involving \(B_v\) is constant on the free coordinates
of \(y\) and on \(B_y\). Integrating over \(B_v\) uses its
conditional volume bound. Plancherel on \(X'\) gives the factor
\(\operatorname{md}(\eta)^{-d'}\), and Cauchy--Schwarz on
\(B_y\) uses its conditional volume. Enlarging each power
\(c_j-1\) to \(c_j\) gives the stated bound. If the box for
\(v\) has no norm equation, only the block \(B_y\) contributes
a conditional volume and the constant is \(2\).
All scalings use the actual finite product, including
the split and unramified quadratic factors.

For the common-entry character \(\omega=\psi(\xi Z_j)\),
the two pivot variables give the character of
\[
 Z_j(\sigma\tau^{-1})
      =h(\sigma^{-1}f_j,\tau^{-1}f_j).
\]
The pointwise double pivot is zero unless both starting
points \(g,w_p^{-1}g\in\mathcal U_{j}\).
Rotate the two orbit variables by the same \(t\).
The Hermitian pairing is unchanged, and its values
lie in \(\alpha^{-(2j+1)}\mathcal R\).
It suffices that a frequency \(\eta\in A_T^\times\)
agree with the original character on
\(\alpha^{-200n^2}\mathcal R\).
The amplitudes factor through the pivot orbits by the
stabilizer invariance of the tails; rotating the orbit
variable preserves the marked measure.
The two-box estimate and Cauchy--Schwarz bound the
square of this double pivot by
\[
 \operatorname{md}(\eta)^{-d'} C_\alpha\,
   B_j^{K_1}(g)I_j(g)\,
   B_j^{K_2}(w_p^{-1}g)I_j(w_p^{-1}g).
\]
Indeed the squared pivot norms are bounded by \(B_j^K I_j\),
and \(c_j\le r-d'=20n+22\) makes the box loss at most
\(C_\alpha\). Cross the weights and apply the two
inverse-weight integrations as in
Section~\ref{sec:finite-absolute-pivots}. For the
integral \(f_0(x)\) of the modulus of the double pivot
over \(M_j\), this gives
\begin{equation}\label{eq:finite-frequency-point}
 f_0(x)^2\le\operatorname{md}(\eta)^{-d'}\mathcal W_j(x).
\end{equation}

For the unequal heads take \(0\le i<\varrho\), \(j=i+1\), \(\omega=1\) and
\(\xi=M^{-1}(p_i^{-1}-q_i^{-1})\in A_T^\times\).
Let \(d=w_q^{-1}w_p\). Write \(\mathfrak s\) for the
simple-root sum in the Bessel character. A
floor-\(i\) element \(u\) with vector coordinate \(v(u)\)
has \(\mathfrak s(u)=-h(v(u),f_j)\). Conjugation by
\(d\) multiplies this root by \(p_i/q_i\), because
\(d\) acts by that scalar on \(e_i\) and fixes \(V_j\).
On moving \(u\) through the next pivot \(\sigma\),
the difference of the two character values is thus
the character of
\[
 -M^{-1}(p_i/q_i-1)h(v(u),\sigma^{-1}f_j)
   =-\xi h(\bar p_i u^{-1}e_i^*,\sigma^{-1}f_j).
\]
The equality uses conjugate-linearity in the first argument and
the \(V_j\) component \(-v(u)\) of \(u^{-1}e_i^*\).
In particular, with the original floor measure one has
\[
 C_j^{K_2}(ug,ugx)=
 \int_{G_j}\psi_T\!\left(-\xi h(\bar p_i u^{-1}e_i^*,\sigma^{-1}f_j)\right)
       C_{j+1}^{K_2}(\sigma g,\sigma gx)\,d\theta_j(\sigma).
\]
Indeed \(\sigma u\sigma^{-1}\in U_i\); its two actions on the
kernel contribute the difference of the Bessel characters above.
The identity includes \(j=\varrho\), where \(f_j=z\).

The resulting section estimate for the twisted tail is
\begin{equation}\label{eq:finite-unequal-section}
 \begin{split}
 &\int_{U_i}\mathbf1_{\{w_pug\in\mathcal U_{j}\}}
                  |C_j^{K_2}(ug,ugx)|^2\,du\\
 &\quad\le\operatorname{md}(\xi)^{-d'}
       \operatorname{md}(p_i)^{-d_i-1/2}C_\alpha
       \int |C_{j+1}^{K_2}(\sigma g,\sigma gx)|^2\,d\theta_j(\sigma).
 \end{split}
\end{equation}
To prove it, at each \(u\) in the support both \(ug\)
and \(w_pug\in\mathcal U_{j}\).
Apply the simultaneous box bound with \(w_pug\) as
the first argument, obtaining \(t_u\in G_j\) with
\(t_uug\) in box \(a_0=j+1\).
Fix one such point \(u_*\) and its \(t_*\).
The substitution \(m=t_*u_*u^{-1}t_*^{-1}\)
preserves \(U_i\) Haar. Since \(t_u,t_*\) fix
\(e_i^*\),
\[
 (m-I)e_i^*
 =\bigl((t_*u_*g)(t_uug)^{-1}-I\bigr)e_i^* .
\]
The right-hand side lies in box \(2a_0\), using the
integral inverse Gram and \(\bar\alpha=\alpha\).
The trace-one skew projection keeps the skew parameter
in that box, also above \(2\). Its Haar volume is
\(\operatorname{md}(\alpha)^{-a_0}\).
Use \(\bar p_i v(m)\) as the vector Fourier variable.
Because \(p_i\in\alpha^{-1}\mathcal R\), it lies in
box \(2a_0+1\), and the vector measure is multiplied by the factor
\(\operatorname{md}(p_i)^{-d_i}\) under this substitution.

Rotate the quadric in the second variable by \(t_*\).
The relation \(u^{-1}=u_*^{-1}t_*^{-1}mt_*\)
makes the \(u_*\) term of the phase a unit factor
depending only on the second variable. The variable term is the
pairing of the new vector with \(t_*\sigma^{-1}f_j\)
at frequency \(-\xi\), of modulus \(\operatorname{md}(\xi)\).
To bound the orbit vector, put \(B=t_*u_*g\) and
\(\kappa=\sigma t_*^{-1}\in G_j\). Nonzero tail support gives
\(\sigma g\in\mathcal U_{j+1}\), and
\(\sigma u_*\sigma^{-1}\in U_{<j}\) gives
\(\kappa B=\sigma u_*g\in\mathcal U_{j+1}\).
Choose \(\zeta\in R_{j+1}\) with \(\zeta\kappa B\in K_T\).
Since \(B\) is in box \(a_0\), the column
\(B(\zeta\kappa B)^{-1}f_j=\kappa^{-1}\zeta^{-1}f_j\)
is in that box. Its projection off the earlier hyperbolic pairs
is \(\kappa^{-1}f_j=t_*\sigma^{-1}f_j\), since
\(\zeta^{-1}f_j-f_j\in F_j\) and \(\kappa\in G_j\).
Put \(c=d_i-d'\). The vector box has exponent \(2a_0+1\)
and the quadric box has exponent \(a_0\). Multiplying the
squared one-quadric bound by the skew volume and the vector
Jacobian gives the factor
\[
 2\operatorname{md}(\xi)^{-d'}\operatorname{md}(p_i)^{-d_i}
 \operatorname{md}(\alpha)^{-(3a_0+1)c},
 \qquad
 (2a_0+1)c+a_0(c-1)+a_0=(3a_0+1)c .
\]
Since \(\alpha p_i\) is integral and
\((3a_0+1)c+1/2\le(3n+1)(20n+22)+1/2<10^6n^3\),
this factor is at most
\(\operatorname{md}(\xi)^{-d'}
\operatorname{md}(p_i)^{-d_i-1/2}C_\alpha\), as required
in \eqref{eq:finite-unequal-section}.

For the outer integration put \(z=w_p^{-1}g\) and
\(\varphi_l(g)=|C_j^{K_l}(g,gx)|\).
The squared product \(\varphi_1(g)^2\varphi_2(z)^2\)
is the product of the crossed factors
\[
 A_i^{K_1}(g)I_j(z),\qquad
 \mathbf1_{\{w_pz\in\mathcal U_{j}\}}\,
 W_j(z)I_i(w_{p,<i}z)\varphi_2(z)^2 .
\]
This identity is on the support of the product, where
\(I_i(w_{p,<i}z)=W_i(g)^{-1}\), since the last Weyl
factor belongs to \(G_i\). The first factor integrates
to at most \(H_{p,T}C_\alpha E_0^{K_1}\):
use \eqref{eq:finite-cross-weight} and then the
\(i\)-th energy term. For the second factor change
\(g=w_p z\) in the \(G_j\)-invariant quotient.
In \(M_j=\eta_i*\eta_{<i}*\theta_{[0,i]}\),
the weights \(W_j(z)\) and \(I_i(w_{p,<i}z)\) are
invariant under \(U_i\). Apply
\eqref{eq:finite-unequal-section}. The next pivot
energy bound \(B_j^{K_2}/W_j\) cancels \(W_j\).
Integrating the remaining inverse weight by
\eqref{eq:finite-cross-weight} at length \(i\) gives
\(C_\alpha E_j^{K_2}\) times the first \(i\) section
moduli. The section in \eqref{eq:finite-unequal-section}
supplies the last modulus. Thus the second integral
is at most
\(\operatorname{md}(\xi)^{-d'}H_{p,T}C_\alpha^2E_j^{K_2}\).
By Cauchy--Schwarz this proves
\eqref{eq:finite-frequency-point} with \(\eta=\xi\).

In either case \(f_0\le\mathcal M_j\). Since \(d'\ge s\),
\eqref{eq:finite-frequency-point} and the absolute
bound give the required squared saving
\(V_0^2\min(1,\operatorname{md}(\eta)^{-1/2})^{2s}\mathcal W_j\).

\subsection{Summation by denominator}
\label{sec:finite-shell-reduction}

\sectionopening{In this subsection, we sum the finite integral estimates by ideal index. The smaller bound
on large denominators comes from
Section~\ref{sec:finite-absolute-pivots}, and the sum gives the
estimate at the selected stabilizers in
Section~\ref{sec:finite-selected-bottom}.}

Take \(0\le f_0\le\mathcal M_j\) with the pointwise saving
\(f_0^2\le (V_0 e_0^s)^2\mathcal W_j\), \(e_0\in[0,1]\).
The absolute pivot estimates give this bound for
\(e_0=1\), and also with \(e_0\) replaced by \(\sigma\)
on the remote shells, by Section~\ref{sec:finite-absolute-pivots}.
The box cover then bounds the shell integral
times its head density by \(V_0g_H^s\Lambda_\alpha^{2\cdot10^6n^3}
H^{10^5n^2}\mathcal R_Z\), where \(g_H=e_0\) for
\(H\le\Lambda_\alpha^{2400n^2}\), and
\(g_H=\min(e_0,H^{-1/(800n^2)})\) otherwise.
For \(s\ge l+9\cdot10^7n^4\), split
\(g_H^s\le e_0^l g_H^{9\cdot10^7n^4}\).
In the first range,
\(H^{1+10^5n^2}g_H^{9\cdot10^7n^4}
\le\Lambda_\alpha^{29\cdot10^7n^4}\). In the second range
it is at most \(H^{1-12500n^2}\le1\).
Summing \(H^{-1}\) gives \(2\), so
\[
 \mathcal D_j^T(p,q)\int f_0\,d\mu
                  \le e_0^l\Lambda_\alpha^{10^9n^4}\mathcal R_Z .
\]
The absolute pivot bound allows \(e_0=1\) and gives the
integrable majorant used in the lower common-entry identity
of Section~\ref{sec:finite-common-entry}.

For the Fourier saving let \(\xi\in A_T^\times\) and
\(D(\xi)=[\mathcal R:\mathcal R\cap\xi^{-1}\mathcal R]\).
At a split pair of residue size \(q\), write
\(a=v_w(\xi_w)\), \(a'=v_{\bar w}(\xi_{\bar w})\). Its factors are
\[
 \operatorname{md}_{\{w,\bar w\}}(\xi)=q^{-a-a'},\qquad
 D_{\{w,\bar w\}}(\xi)=q^{\max(0,-a)+\max(0,-a')}.
\]
The two valuations can be arbitrary integers, since each component
belongs to the multiplicative group of its local field.
For the Fourier transform in a common new entry, the two earlier
heads \(p,q\) are arbitrary. The same change of variables
\(t\in G_j\) puts the two pivot vectors in boxes \(j\) and \(j+1\).
Their pairing lies in
\(\alpha^{-(2j+1)}\mathcal R\subseteq\beta^{-1}\mathcal R\),
where \(\beta=\alpha^{200n^2}\), by
Section~\ref{sec:finite-frequency}.
Take \(\eta_w=\xi_w\) if \(v_w(\xi)\le v_w(\beta)\) and
\(\eta_w=\beta_w\) otherwise. Then
\(\eta-\xi\in\beta\mathcal R\), so the characters agree
on the Gram support. Also \(w_0=\beta/\eta\) and \(\xi w_0\)
are integral. For the constant-weight estimate with distinct last
entries, keep \(\eta=\xi\)
and use \(w_0=\beta\) when \(\beta\xi\) is integral.
For the common-entry choice,
\[
 v_w(w_0)=\max\{0,v_w(\beta)-v_w(\xi)\},\qquad
 v_w(\xi w_0)=\max\{v_w(\xi),v_w(\beta)\}\ge0
\]
at each field component separately. In both cases \(\operatorname{md}(w_0)\le D(\xi)^{-1}\)
by inclusion of \(w_0\mathcal R\) in the denominator ideal.
For \(e_0=\min(1,\operatorname{md}(\eta)^{-1/2})\), we have
\(e_0\le\operatorname{md}(\xi)^{-1/2}\), and
\[
 e_0^2\le\frac{\operatorname{md}(w_0)}{\operatorname{md}(\beta)}
                  \le D(\xi)^{-1}\Lambda_\alpha^{200n^2}.
\]
For \(l=k-n^7+12\) we have
\(s-l=n^7-24n-39\ge 9\cdot10^7n^4\), since \(n\ge10^8\)
(Section~\ref{sec:real-marked-filling}). Thus the shell saving retains
\(\operatorname{md}(\xi)^{-(k-n^7)/2}D(\xi)^{-6}\)
at contribution \(\Lambda_\alpha^{1200n^2}\). This calculation
requires a frequency nonzero in every factor, as holds
for a nonzero rational frequency or a nonzero difference
of two rational inverse heads.

For the normalized bound, a nonzero majorant requires
all \(P_a,Q_a\) integral, since it requires both pairs
of near conditions at a plain point and its twisted image. A nonintegral initial segment makes the form vanish.
In the remaining case take
\[
 B=\prod_{a=1}^jP_aQ_a,\qquad \alpha=M B\bar B,\qquad
 \mathfrak h(p)=\prod_{a=1}^j\operatorname{md}(P_a)^{-n^6/2},
 \qquad
 \mathfrak h(q)=\prod_{a=1}^j\operatorname{md}(Q_a)^{-n^6/2}.
\]
Then \(\alpha/M,\alpha/P_a,\alpha/Q_a\) are integral,
as are \(\alpha/p_i,\alpha/q_i\). Thus \(\alpha^2\xi\)
is integral for the unequal-head frequency, and
\(\beta=\alpha^{200n^2}\) is admissible in both cases.
The head weights are defined to be zero in the
nonintegral-initial segment case. For \(4e_1\le n^6\), one has
\[
 \Lambda_\alpha^{e_1}
 = (2/\operatorname{md}(M))^{e_1}
                        \prod_a\operatorname{md}(P_aQ_a)^{-2e_1}
 \le (2/\operatorname{md}(M))^{n^6}\mathfrak h(p)\mathfrak h(q).
\]
The total shell and denominator loss has
\(e_1\le 2\cdot10^9n^4\), so the restriction holds.
Since \(M\) is an integer, \(\operatorname{md}(M)\ge M^{-2f}\)
with \(f=[E:\mathbb Q]/2\). Equality holds when \(T\) contains
all places above \(M\), as in the adelic sum.
Since \(M\le b^{23}\), \((2/\operatorname{md}(M))^{n^6}
\le b^{(46f+1)n^6}\le b^{n^9f}\).
The normalized finite estimate on the same \(Z\) is
therefore
\begin{equation}\label{eq:finite-frequency-final}
 \frac{|\mathcal I_j^T(p,q;\omega)|}{\mathcal R_Z}
 \le b^{n^9f}\mathfrak h(p)\mathfrak h(q)
     \operatorname{md}(\xi)^{-(k-n^7)/2}D(\xi)^{-6}.
\end{equation}
This holds for the common-entry character and for the
unequal-head form with \(\omega=1\) above.

\subsection{Finite measure estimate for the stabilizers}
\label{sec:finite-selected-bottom}

\sectionopening{In this subsection, we specialize the finite pairing to the stabilizers that occur in the
orbital argument. The denominator sum of
Section~\ref{sec:finite-shell-reduction} bounds the terms outside the
level subgroup, leaving the normalized contribution of
Section~\ref{sec:finite-bottom-normalization}.}

Take empty heads and \(\alpha=1\). Let \(Q_0\ge2\) bound
from below the indices of proper full integral ideals in
\(\mathcal R\). Off \(J\) every active pair has some
\(D_a\ge Q_0\) by Section~\ref{sec:finite-stable-shells}.
Apply the floor-zero estimate of
Section~\ref{sec:finite-absolute-pivots} with \(e=Q_0^{-1}\)
to \(f_0=\mathbf1_{G_T\setminus J}\mathcal M_0\).
The absolute shell sum in
Section~\ref{sec:finite-shell-reduction} applies with
\(l=t+10^9n^4\) whenever \(t+2\cdot10^9n^4\le k\).
In fact \(s-l\ge10^9n^4-24n-27\ge9\cdot10^7n^4\).
Absorbing \(2^{10^9n^4}\) by the spare power of \(Q_0^{-1}\)
gives \(\int f_0\,d\mu\le Q_0^{-t}\mathcal R_Z\).
The quotient correlation has squared modulus at most
\(\mathcal M_0\) by the triangle inequality.
With the exact contribution on \(J\) from
Section~\ref{sec:finite-bottom-normalization}, this yields
\begin{equation}\label{eq:finite-bottom-mass}
 \mathcal M(Z)\le\mu(Z)\mu(J)(\mu(Z)+Q_0^{-t}).
\end{equation}
Here \(\mathcal M(Z)\) denotes the mass of the conjugated
character, as in that section. On the entire projected set
we may take \(Q_0=2\) and \(t=n\). The compact upper bound
then gives
\[
 \frac{\mathcal M(K_T)}{\mu(K_T)\mu(J)}
 \le1+2^{1-n}\le1+b^{-6}.
\]
The last inequality follows for large \(x\) from \(n=m/2\)
and \(\log b\le x^{1/100}\).

\begin{lemma}[Finite mass of mixed stabilizers]\label{lem:marked-finite-fixer-mass}
For a set \(\mathcal A\) of marked pairs above \(p_0^{\rm lev}\), fix
at each pair a nonzero vector in the prescribed residue span or a
nonzero covector in its opposite-place realization, as in
Section~\ref{sec:full-orbital-blocks}. Let \(Z\) be the inverse
image of their stabilizers, with the full compact group at the
other places in \(T\). Then
\[
 0\le \frac{\mathcal I_0^T(1)}{\mathcal R_Z}
       =\frac{\mathcal M(Z)}{\mu(Z)\mu(J)}
       \le(1+b^{-6})b^{-6k|\mathcal A|}.
\]
\end{lemma}

\begin{proof}

For the chosen places \(\mathcal A\) defining \(\Gamma_{\mathcal A}\), take
\(Z\) to be the inverse images of its vector or covector
fixers on the selected conjugate pairs and the full
compact subgroup on the complement in \(T\).
This contains \(J\) and contains every marked integral
lift with reduction in \(\Gamma_{\mathcal A}\).
On one selected split pair let \(K,J_w,Y\) denote the
compact, level and fixer inverse image, and put
\(q=p_0^{\rm lev}\ge b^{10}\).

The residue group
\(\mathrm{GL}_r(\mathbb F_q)\) acts transitively on the
nonzero vectors and on the nonzero covectors. Reduction is
surjective by lifting matrices with unit determinant.
Thus \(\mu(Y)=\mu(K)/(q^r-1)\).
In the floor Haar of Section~\ref{sec:compact-floor-haar} one has
\[
                 \mu(K)=\prod_{l=k+1}^{r}(1-q^{-l}).
\]
Indeed, over the split quadratic algebra a vector is a column \(a\)
and a covector \(b'\) over the base ring, with norm \(b'(a)\).
At an isotropic step of remaining rank \(l\), the compact orbit
consists of primitive \(a,b'\) with \(b'(a)=0\): extend \(a\) to
an integral basis of \(\ker b'\), and append a vector on which
\(b'\) is one. Its residue cardinality is
\((q^l-1)(q^{l-1}-1)\). At the last step \(l=k+1\), the norm
\(-N\) is a unit at the chosen prime above \(M\). Complete the
primitive vector \(a\) to an integral basis using \(\ker b'\),
which is a direct complement since \(b'(a)=-N\) is a unit.
The residue cardinality is then \((q^l-1)q^{l-1}\).
In either case the differential \((v,c)\mapsto b'(v)+c(a)\)
is surjective modulo the maximal ideal. Each solution has
\(q^{2l-1}\) lifts per residue level, so division by \(q^{2l-1}\)
gives its integral orbit density. Multiplication over the isotropic
steps \(l=r,r-2,\ldots,k+3\) and the final step gives the formula,
since all integral Heisenberg factors and the terminal compact group
have measure one. In particular \(\mu(K)\ge1-\sum_{l>k}q^{-l}
\ge1/2\ge2^{-n}\).

Put \(Q_0=b^9\) and \(a_0=k-10^{10}n^4\). For large \(x\),
\(q^r-1\ge Q_0^{a_0+1}\), \(9a_0\ge6k\), and
\(a_0+1+n+2\cdot10^9n^4\le k\), since \(r\ge k\)
and \(k/n^4\to\infty\). A nonunit integral element
on this pair has modulus at most \(q^{-1}\le Q_0^{-1}\).
Apply \eqref{eq:finite-bottom-mass} with \(t=a_0+1+n\).
As \(Q_0^{-n}\le 2^{-n}\le\mu(K)\), it gives
\[
 \frac{\mathcal M(Y)}{\mu(Y)}
 \le \mu(J_w)\mu(K)\,2 Q_0^{-a_0-1}
 \le b^{-6k}\frac{\mathcal M(K)}{\mu(K)}.
\]
The second inequality uses \(Q_0\ge2\) and
\(\mathcal M(K)\ge\mu(K)^2\mu(J_w)\), the contribution
on \(J_w\). On the complementary factors use \(Z=K\).
The group, level and character factor over these
conjugation-stable blocks. The inequalities for
\(\mathcal M(Y)/\mu(Y)\) relative to
\(\mathcal M(K)/\mu(K)\) are unchanged under rescaling
local Haar, since both ratios scale by its square.
Tonelli and the bound for \(K_T\) therefore prove
\[
 0\le\frac{\mathcal I_0^T(1)}{\mathcal R_Z}
       =\frac{\mathcal M(Z)}{\mu(Z)\mu(J)}
       \le (1+b^{-6})b^{-6k|\mathcal A|}.
\]
This uses the same \(Z\), original finite character, and
floor Haar as the terminal and lower-floor forms.
\end{proof}

\section{Weighted real orbital integrals}
\label{sec:real-orbital-analysis}

\sectionopening{In this section, we prove the real Fourier and square-integral bounds used to compare
orbital integrals at a common entry in Section~\ref{sec:real-common-descent}.
The estimates are in the norm-fiber measures fixed below.}

\subsection{Plancherel on the real norm fibers}
\label{sec:real-floor-plancherel}

\sectionopening{In this subsection, we identify a real Fourier transform on two Hermitian norm fibers by
ordinary Plancherel. Its measure normalization is used in the phase
calculation of Section~\ref{sec:real-orbital-phases} and in the
integral of Section~\ref{sec:real-position-ball}.}

At a complex place of \(E\), use ordinary area measure
on \(\mathbb C\), the character \(\psi(c)=e^{c-\bar c}\), and
norm-value coordinate \(h(y,y)/2\) with ordinary Lebesgue
measure. The factor \(1/2\) specifies the real skew coordinate.
Write \(h(v,y)=v^*Jy\) in the common floor basis.
Among the positive orthonormal coordinates choose a free
set \(I\) of size \(d=k-5\) and disjoint two-coordinate
blocks \(B,B'\), both disjoint from \(I\). Take all three
in the definite summand \(X_0\). They occupy \(k-1\) coordinates.
The remaining positive line and the negative line \(\mathbb Cz\)
give a hyperbolic pair available at every floor, including the last.
The signed change of basis \(p_v\) of Section~\ref{sec:period-real-point}
is Euclidean unitary and hence preserves operator norms and volume.
Solve the source quadric in \(B\) and the target quadric in \(B'\).

For either block the equation at fixed other coordinates is
\(|z_1|^2+|z_2|^2=2s\). Its fiber measure is sphere probability
times \(4\pi^2s\) for \(s>0\), from the complex two-ball
volume \(2\pi^2s^2\). For \(s=0\) the conditional measure in the two
solved coordinates has mass zero. In a box \(|z_j|\le L^\ell\), the conditional
mass is at most \(4\pi^2 L^{2\ell}\). For a full vector measure
on that side the corresponding bound is \(\pi^2L^{4\ell}\).

The sphere normalization agrees with the hyperbolic chart
on each fixed norm fiber. In that chart, with a hyperbolic
pair \(t,v\), constrain \(2\Re(\bar t v)+Q_0+|z|^2\)
and put \(c=v/t\). The Jacobian of \(v=tc\) is \(|t|^2\),
which is also the derivative of the norm-value coordinate
with respect to \(\Re c\). The two factors cancel in the
fiber measure, leaving ordinary measure in \(\Im c\).
At fixed norm, replacing \(|z|^2/2\) by \(\Re c\) restores
the factor \(|t|^2\), so together with \(\Im c\) it gives
\(d^2v\). This yields the stated sphere mass on that chart.
Choose the hyperbolic pair outside the solved positive block.
In the sphere coordinates \(t\) is then a free complex coordinate,
so its zero set has measure zero on each fixed fiber, including
the isotropic fiber. The hyperbolic chart integrates over \(t\ne0\).

Write \(\mu_b\) for the resulting measure at \(h(y,y)/2=b\).
For compactly supported continuous \(F\), the sphere formula gives
\[
 \int F\,d\mu_b
  =4\pi^2\int s_+(b,a)\int_{S^3}
     F\bigl(a,\sqrt{2s_+(b,a)}\,\omega\bigr)\,d\omega\,da,
 \qquad s(b,a)=b-h(a,a)/2 ,
\]
where \(a\) ranges over the complementary coordinates,
\(s_+=\max(s,0)\), and \(d\omega\) is probability measure.
The integrand is continuous in \(b\), with a uniform bound on
the compact projection of \(\operatorname{supp} F\) for \(b\)
in any compact interval. For every isometry \(g\), the ambient
Jacobian is \(|\det_{\mathbb C}g|^2=1\). Disintegrating
\(F\) and \(F\circ g\) over the same norm gives equal integrals
against \(\mu_b\) for almost every \(b\), hence for every \(b\)
by continuity. Thus the rotations in
Section~\ref{sec:real-orbital-phases} preserve the prescribed
measure also at norm zero.

Write the source and target as \(y=(a,w,z)\) and
\(v=(a',w',z')\), with \(w,w'\) on \(I\) and \(z,z'\)
on \(B,B'\), respectively. The two measures on product boxes are
\[
             da\,dw\,d\nu_{a,w}(z),\qquad
             da'\,dw'\,d\nu'_{a',w'}(z').
\]
Let \(V,V'\) be the
Lebesgue volumes of the \(a,a'\) boxes and \(M,M'\) the
conditional block bounds. Orthogonality gives
\[
 h(v,y)=\overline{w'}\cdot w
       +\overline{z'}\cdot a|_{B'}+A(a';y).
\]
The last term is independent of \(w',z'\), and the
middle term depends on the second variable only through \(a\).

For a function \(\phi\) supported in the source box and
\(\xi\ne0\), define
\[
 F_{a',a}(w)=\int\psi\bigl(\xi A(a';a,w,z)\bigr)
                          \phi(a,w,z)\,d\nu_{a,w}(z).
\]
For the fixed first variable, Cauchy--Schwarz in \(a\) bounds the
squared transform by
\[
 V\int\left|\int_{\mathbb C^I}
     \psi(\xi\overline{w'}\cdot w)F_{a',a}(w)\,dw\right|^2 da .
\]
Integrate \(z'\) with contribution \(M'\) and extend the \(w'\)
integration to all of \(\mathbb C^I\). For one coordinate,
writing \(w=x+iy\) and \(\xi\overline{w'}=A_0+iB_0\)
gives the Euclidean Fourier frequencies \((B_0/\pi,A_0/\pi)\).

Their Jacobian relative to \(w'\) is \(|\xi|^2/\pi^2\).
Euclidean Plancherel therefore gives
\((\pi^2/|\xi|^2)^d\). Finally, Cauchy--Schwarz in the
source block \(z\) and integration over \(a'\) give
\[
 \int_{\rm out}\left|\int_{\rm in}
    \psi(\xi h(v,y))\phi(y)\,d\mu(y)\right|^2d\mu'(v)
 \le VV'MM'\left(\frac{\pi^2}{|\xi|^2}\right)^d
                             \int_{\rm in}|\phi(y)|^2d\mu(y).
\]
All box measures are finite by the conditional mass bounds,
so the integrals apply to square-integrable functions.

\subsection{Support and phases in the real integral}
\label{sec:real-orbital-phases}

\sectionopening{In this subsection, we compute the characters of the two real kernels on the support of
the truncated coefficient. The Plancherel normalization of
Section~\ref{sec:real-floor-plancherel} gives the phase used in
Section~\ref{sec:real-weighted-products}.}

Use the chosen basis and the groups \(G_i,R_i,U_i\) as in
Section~\ref{sec:compact-floor-haar}, now over \(\mathbb C\).
The real Gram matrix satisfies \(J=J^*=J^{-1}\).
Let \(\mathcal K\) be the real box of operator norm at most
\(R_b=b^{6n+2}\). In this real calculation put \(\mathcal U_i=R_i\mathcal K\). Let \(r\) be the ambient rank,
\(L\ge\max(R_b,8r)\), \(n=\varrho+1\), and
\(\Lambda_L=L^2\). Entries of size \(a\) have modulus at
most \(L^a\). On a head \(p\) of length \(j\le\varrho\),
assume \(|\prod_{a<l}p_a|^{-1}\le L\) for \(l\le j\), and let
\(w_p\) send \(e_a\) to \(p_a e_a^*\) and \(e_a^*\) to
\(\bar p_a^{-1}e_a\) for \(a<j\).

Suppose \(g,w_p^{-1}g\in\mathcal U_{j}\).
Factor the move at \(g\) in \(R_j=G_jU_{<j}\). Thus some
\(t\in G_j\) gives \(stg\in\mathcal K\) with \(s\in U_{<j}\).
The other move can be written \(s'w_p^{-1}tg\in\mathcal K\)
with \(s'\in R_j\), since \(t\) commutes with \(w_p\).
The ratio of the boxed matrices is \(s w_p(s')^{-1}\),
of norm at most \(R_b^2\).
In its first \(l\) flag columns, right unitriangular terms
from \((s')^{-1}\) leave all \(l\)-covector minors unchanged.
The first \(l\) dual covectors of the columns \(s e_a^*\)
are lower unitriangular, so the leading dual-covector minor is
\(P_l=\prod_{a<l}p_a\).

At \(l=a+1\), replacing the last covector
by covector \(d\) gives \(P_{a+1}(s e_a^*)_d\) by expansion
in the last column. Hadamard's inequality bounds these minors
by \(L^{2l}\). Dividing by \(P_l\) and using consecutive
products bounds \(p_a,p_a^{-1}\) and the entries of \(s e_a^*\)
by \(L^{2n+1}\).
In Witt order \(s\) has blocks
\[
 s=\begin{pmatrix}U&B&C\\0&1&D\\0&0&U^{-*}\end{pmatrix},
 \qquad B=-UD^*J_0 ,
\]
where \(J_0\) is the Gram matrix on the remaining space.
The last columns bound \(C,D,U^{-*}\). Since \(U^{-*}-1\)
is nilpotent of index at most \(j\), the geometric sum
bounds \(\|U\|\) by \(L^{(2n+4)n}\). Summing the block norms
gives \(\|s^{-1}\|=\|s\|\le L^{50n^2}\). Thus \(tg\)
has size \(60n^2\) and \(tw_p^{-1}g\) has size \(99n^2\).
For \(j=0\) take \(t=g^{-1}\).

Consider a tail correlation at \((\sigma g,\sigma g')\)
that vanishes unless \(\sigma g\in\mathcal U_{j+1}\)
and is invariant under the stabilizer of \(f_j\) in \(G_j\).
It factors through \(y(\sigma)=\sigma^{-1} f_j\).
If \(t\in G_j\), \(t^{-1}q\in U_{<j}\), and \(qg\) has size \(a\),
then \(t y(\sigma)\) has size \(a+6\) on its support.
In fact \(\sigma(t^{-1}q)\sigma^{-1}\in R_{j+1}\),
so \((\sigma t^{-1})(qg)\in\mathcal U_{j+1}\).
Choose a box move \(\zeta\in R_{j+1}\) for this point.
Projecting the column \((qg)(\zeta\sigma t^{-1}qg)^{-1}f_j\)
to the remaining space gives \(t y(\sigma)\). The earlier
isotropic terms from \(\zeta^{-1}f_j\) project to zero.
The column norm is at most \(rL^a R_b\), as required.

For the character twist, the basis entry is
\[
 h(f_j,\sigma(\sigma')^{-1}f_j)=h(y(\sigma),y(\sigma')) .
\]
The two tail functions \(F_1,F_2\) start at \(g,w_p^{-1}g\).
If both contribute, both initial points belong to \(\mathcal U_j\).
Rotate both orbit variables by the same \(t\) just constructed.
This preserves the pairing and the two norm-fiber measures.
The support sizes are \(60n^2+6\) and \(99n^2+6\), so
the pairings have modulus at most \(L^{200n^2}\).

For a character agreeing with \(\psi(\xi\,\cdot)\) on that
box, the integral in the rotated variables is
\(\iint \psi(\xi h(v,y))F_1(v)\overline{F_2(y)}\,d\mu(v)d\mu(y)\).
Cauchy--Schwarz and Section~\ref{sec:real-floor-plancherel}
bound its square by
\[
 \Lambda_L^{10^6n^3}
 \left(\frac{\pi^2}{|\xi|^2}\right)^{k-5}
                    \|F_1\|_2^2\|F_2\|_2^2 \qquad (\xi\ne0).
\]
To check the box contribution, the hyperbolic change on one
positive and one negative line is Euclidean unitary, so
a support of size \(a\) lies in coordinate boxes of radius
\(L^{a+1}\).

The number of ordinary coordinates outside
the free and solved blocks is at most \(2n+2\).
The ordinary volume and the block mass on that side have
product at most \(\Lambda_L^{(2n+4)(a+2)}\).
Apply this to the two support sizes. The conjugated transform
uses frequency \(-\xi\), of the same modulus.

For the unequal heads put \(j=i+1\le\varrho\),
\(d_0=w_q^{-1}w_p\), and let \(m_0\) be the level unit,
equal to \(1\) at the real place. The pairing kernel has
left multiplier
\(\psi(m_0^{-1}(\mathfrak s(d_0u_2d_0^{-1})-\mathfrak s(u_1)))\)
under \((u_1,u_2)\) in the lower unipotent, with \(\mathfrak s\)
the simple-root sum. The floor-\(i\) element \(u_i(v,\beta)\)
sends \(o\) in the remaining space to \(o-h(v,o)e_i\),
so its simple-root sum is \(-h(v,f_{i+1})\).
Conjugation by \(d_0\) multiplies this by \(p_i/q_i\).
Moving \(u_i\) to the left of the next pivot \(\sigma\)
changes its vector to \(\sigma v\). Thus the section phase is
\[
 \psi\bigl(-\xi_0 h(v,\sigma^{-1}f_{i+1})\bigr),\qquad
 \xi_0=m_0^{-1}(p_i/q_i-1)=-p_i\xi,\qquad
 \xi=m_0^{-1}(p_i^{-1}-q_i^{-1}).
\]
Equivalently it is \(\psi(-\xi h(v',\sigma^{-1}f_{i+1}))\)
for \(v'=\bar p_i u_i^{-1}e_i^*\), since the two terms in
the \(i\)-th pair are orthogonal to the orbit vector and
the remaining part of \(u_i^{-1}e_i^*\) is \(-v\).

Write \(S\subseteq U_i\) for the support of this correlation
restricted to \(w_p u_i g\in\mathcal U_{j}\). On \(S\) both
\(u_i g\) and \(w_p u_i g\) are near. If \(S\) is nonempty,
choose \(u_*\in S\). Apply the two-point movement to
\(w_p u_i g,u_i g\), so that some \(t_i\in G_j\) puts
\(t_i u_i g\) in size \(99n^2\). Use \(t_*\) for \(u_*\).
Recenter by \(m=t_*u_i u_*^{-1}t_*^{-1}\), which preserves
Heisenberg Haar. Since \(t_i,t_*\) fix \(e_i^*\),
\[
 (m^{-1}-1)e_i^*
  =\bigl((t_*u_*g)(t_i u_i g)^{-1}-1\bigr)e_i^* .
\]
The two matrix bounds and \(J^{-1}=J\) give size
\(198n^2+6\) for this column. By the head bound, its
product by \(p_i\) has size \(999n^2\).
The choices \(t_i\) establish these bounds, and the
change of integration variable uses the single \(t_*\).

Set \(u=p_i^{-1}\) and write the vector of \(m\) as \(u w\).
The bound for \(u^{-1}(m^{-1}-1)e_i^*\) gives a box of
size \(999n^2\) for \(w\). At fixed vector of \(m\),
the coefficient at \(e_i\) of the inverse column depends
on the skew center by a translation and a sign.
Subtracting the bounds for any two centers in the same
fiber shows their distance is at most \(2|u|L^{999n^2}\).
The skew Haar measure is ordinary length, so that is also
a bound for the fiber mass. The vector Jacobian is
\(|u|^{2d_i}\), \(d_i=\dim_{\mathbb C} V_{i+1}\), where
\(V_{i+1}\) is the space orthogonal to the first \(i+1\)
pairs. The combined factor is
\(|u|^{2d_i+1}=\mathfrak m_i(p_i)^{-1}\), with
\(\mathfrak m_i(p_i)=|p_i|^{2d_i+1}\).

Rotating the next orbit vector by \(t_*\) preserves its
measure. Its size is at most \(99n^2+6\), by applying
the projected column argument with \(q=t_*u_*\) and
\(t=t_*\). The recentered vector introduces a constant
translation in the Fourier phase, absorbed as a phase of
modulus one on the function. After the scaling to
\(w\), the frequency is
\(-\xi_0\bar u=(p_i/\bar p_i)\xi\), of modulus \(|\xi|\). Apply Section~\ref{sec:real-floor-plancherel}
from the orbit quadric to the vector box, and use the
central fiber bound.

If \(C_{i+1}\) is the tail in the
section integral and \(C_{i+2}\) its next tail, this proves
\[
 \int_S |C_{i+1}(u_i g,u_i g')|^2\,du_i
 \le
 \left(\frac{\pi^2}{|\xi|^2}\right)^{k-5}
 \frac{\Lambda_L^{10^6n^3}}{\mathfrak m_i(p_i)}
 \int |C_{i+2}(\sigma g,\sigma g')|^2\,d\theta_{i+1}(\sigma).
\]
Here the box contribution on the two sides and the central factor
\(2L^{999n^2}\) together are at most \(\Lambda_L^{10^6n^3}\).
This calculation uses the tail support and equivariance of
the cut pairing kernels. The inverse-depth weights enter
when one integrates these estimates over the real positions.

\subsection{The terminal Gram form}
\label{sec:real-terminal-gram}

\sectionopening{In this subsection, we write the pairing on the remaining definite space as a Gram form.
Its positivity and continuity are used at the terminal step of the
descent in Section~\ref{sec:real-common-descent}.}

Let \(F\) be the marked continuous cut Bessel function with
values in a Hermitian space \(I\) of dimension \(d_I\).
Use the original real Haar \(dg\) in its orbital tensor and
assume the cut support \(U_{<n}\mathcal K\).
In the remaining space at the top, \(h(z,z)=-1\) and
\(z^\perp\) is positive definite. Put \(H=U(z^\perp)\).
For \(c\ne0\), define \(a(c)\) on the plane of one marked
positive unit vector and \(z\) by
\[
 \begin{pmatrix}\bar c&\sqrt{|c|^2-1}\\
          -\sqrt{|c|^2-1}&-c\end{pmatrix}\qquad (|c|\ge1).
\]
It is the identity on the other coordinates. For \(0<|c|<1\)
use \(a(c/|c|)\). This fixes the earlier pairs. If
\(\sigma\in G_\varrho\) and \(h(z,\sigma z)=c\), the positive
part of \(\sigma z\) has length \(\sqrt{|c|^2-1}\).
Rotate it by \(H\) to the corresponding positive coordinate
of \(a(c)z\). The resulting quotient fixes \(z\).
Thus \(\sigma=h_1a(c)h_2\) with \(h_1,h_2\in H\).

For a head of length \(\varrho\) and last entry \(c\), put
\[
 \begin{split}
 T_p(\sigma)&=\int F(y)\otimes
                    F((w_p\sigma)^{-1}y)^*\,dg(y),\\
 A_p&=\frac{\sqrt{c_G}}{d_I}(|c|^2-1)_+^{(k-1)/2}
          \prod_{i<\varrho}|p_i|^{k+1+2(\varrho-i-1)},\\
 \Xi(p)&=A_p T_p(a(c)),\qquad
 J_n(p,q)=\langle\Xi(p),\Xi(q)\rangle .
 \end{split}
\]
Here \(c_G\) is the real open-cell normalization and
the star on a vector denotes its Hermitian dual.
For \(p,q\) with the same last entry and \(|c|>1\),
translate \(y\) by \(h_1\) and use \(w_p h_1=h_1w_p\).
The two tensors at \(\sigma\) then both arise from the
tensors at \(a(c)\) by the same unitary operation on the
two value factors, using the \(H\)-equivariance of \(F\).
Consequently
\[
 J_n(p,q)=\big\langle A_p T_p(\sigma),A_q T_q(\sigma)\big\rangle.
\]
At \(|c|=1\) the scale factors vanish, since \(k>1\).

This is a positive semidefinite terminal form by its Gram
definition. It is continuous in the nonzero head entries.
Indeed inverse partial products are bounded on a small
neighborhood. Nonvanishing of both factors in \(T_p(a(c))\)
gives a move at \(y\) in \(U_{<n}\) and a move at \(w_p^{-1}y\)
in \(R_\varrho\), as \(a(c)\in G_\varrho\).
The two boxed matrix bounds above apply with the first
move already lower unipotent, giving a common bounded
set for \(y\). In the real matrix group its closure
is compact. Continuity of the integral follows by dominated
convergence, including at \(|c|=1\).

\subsection{Integrals of reciprocal determinant weights}
\label{sec:real-inverse-depth}

\sectionopening{In this subsection, we integrate the inverse powers of the relative vector lengths against
the Haar factors of Section~\ref{sec:real-orbital-phases}. The
resulting inequalities control the weighted products in
Section~\ref{sec:real-weighted-products}.}

Keep the real box and floor measures from
Sections~\ref{sec:compact-floor-haar} and~\ref{sec:real-orbital-phases}.
Fix an allowed relative position \(x\). Put
\(A_a=\langle e_0,\ldots,e_{a-1}\rangle\) and
\(s=k-3n-6\) (this differs from the finite exponent \(s=k-24n-27\) of Section~\ref{sec:finite-position-box}). For \(a<\varrho\), the depth \(D_a(g,x)\)
is the reciprocal of the area of the set of \(h(e_a,v)\)
with \(v\in A_a^\perp\) and with some \(v'\equiv v\bmod A_a\)
satisfying
\[
                    \|g^{-1}v\|^2+\|(gx)^{-1}v'\|^2<1 .
\]
On \(A_a^\perp/A_a\), let \(H_{g,a}\) be the positive Hermitian matrix
of the quotient norm squared induced by \(v\mapsto\|g^{-1}v\|\),
in a fixed quotient basis. It is continuous in \(g\): minimizing over
the \(A_a\)-coordinates gives the Schur complement of their block
in the positive Gram matrix on \(A_a^\perp\).
Put \(H=H_{g,a}+H_{gx,a}\) and let \(\ell_a\) be the nonzero covector
induced by \(h(e_a,\cdot)\). For each \(c\in\mathbb C\),
\[
 \min_{\ell_a w=c}w^*Hw=\frac{|c|^2}{\ell_a H^{-1}\ell_a^*},
 \qquad D_a(g,x)=\frac{1}{\pi\ell_a H^{-1}\ell_a^*}.
\]
Indeed the two lifts of \(w\) can be minimized separately, and
the first formula follows by taking \(w=cH^{-1}\ell_a^*/(\ell_a H^{-1}\ell_a^*)\).
Thus the image is the open disc of area \(\pi\ell_a H^{-1}\ell_a^*\);
the depth and all its powers are measurable in both variables.
The near sets \(R_a\mathcal K\) are closed since \(R_a\) is closed
and \(\mathcal K\) compact.
The depth is unchanged under simultaneous left movement
by \(R_{a+1}\). Such movement transports the two lifts,
preserves their congruence and their lengths, and changes
\(e_a\) by an element of \(A_a\).

In the common free positive space of dimension \(d=k-5\),
let \(E_I\) be its orthonormal inclusion. Suppose at most \(n\)
linear equations are imposed on \(u\in\mathbb C^d\). Impose
also that \(g^{-1}E_Iu\) and \((gx)^{-1}E_Iu\) belong to
the positive eigenspace of the involution \(J\).
The combined rank is at most \(3n\), since each negative
projection has rank at most \(n\). Choose an isometric
inclusion \(O\) of an \((s+1)\)-plane in the kernel.
For \(u\) in the plane with \(\|u\|\le1/2\), preservation
of the Hermitian form gives the same Euclidean norm for
both inverse translates.

These vectors are therefore short
for both points. Their products with a vector whose free
coordinate is \(v\) contain a disc of radius
\(\|O^*v\|/2\). The inverse area is bounded by
\(\phi(v)=36/\|O^*v\|^2\), with infinite value allowed on
the null subspace. For each box exponent \(\ell\ge0\), uniformly in
the equations and the two points, the bound
\begin{equation}\label{eq:real-free-depth}
 \int_{\{|v_i|\le L^\ell\}}\phi(v)^s\,dv\le \Lambda_L^{99n(\ell+1)}
\end{equation}
follows by enclosing the box in the Euclidean ball of squared radius
\(R^2=dL^{2\ell}\). In unitary coordinates on the chosen plane and its
orthogonal complement of complex dimension \(h=3n\), write
\(t=\|O^*v\|^2\). The radial measure on the plane is
\(\pi^{s+1}t^s\,dt/s!\), and the remaining ball has squared radius
\(R^2-t\). Thus, in the original complex area measure,
\[
 \int_{\|v\|\le R}\phi(v)^s\,dv
   =\frac{36^s\pi^d}{s!h!}\int_0^{R^2}(R^2-t)^h\,dt
   =\frac{36^s\pi^d R^{2(h+1)}}{s!(h+1)!}.
\]
This is independent of the chosen plane. The coefficient is at most
\(e^{37\pi}\), and \(d\le r\le L/8\). Hence the last expression is
at most \(e^{37\pi} L^{(2\ell+1)(3n+1)}\le\Lambda_L^{99n(\ell+1)}\).

For the first inverse-depth integral, if some \(\sigma g\in\mathcal U_{a+1}\) with \(\sigma\in G_a\), then \(g\in\mathcal U_{a}\). Rebase \(g\) to the box by \(R_a\). The floor
quotient integral is invariant under this replacement,
by the right-action argument of Section~\ref{sec:compact-floor-haar}
applied to the left-\(R_{a+1}\)-invariant depth and near indicator.
At a boxed starting point the orbit vector \(y=\sigma^{-1}e_a\)
has size at most \(7\) on the near set by the projected-column
bound. Common short vectors from the positive plane, with
no extra equations, give stable lifts after applying \(\sigma\).
Hence \(D_a(\sigma g,x)\le\phi(y_I)\).
In the floor basis the coordinate bounds are at most size \(11\).
Integrating off \(I\) contributes at most \(\Lambda_L^{99n(7+6)}\)
by the box and two-coordinate fiber bounds in
Section~\ref{sec:real-floor-plancherel}. By
\eqref{eq:real-free-depth},
\begin{equation}\label{eq:real-depth-first}
 \int_{\{\sigma g\in\mathcal U_{a+1}\}} D_a(\sigma g,x)^s\,
                     d\theta_a(\sigma)\le \Lambda_L^{10^4n}.
\end{equation}

For the second integral, take a boxed point \(y\), a lower
unipotent \(\nu\in U_{<a}\), and the head Weyl element \(w_{p,a+1}\)
of length \(a+1\). For common short vectors \(w=E_Iu\) at
\(y,yx\), impose the \(a\) equations \(h(e_b^*,\nu w)=0\)
for \(b<a\). They make \(w_{p,a+1}u_a\nu w\) orthogonal
to \(A_a\), since \(u_a\in U_a\) fixes the lower pairs.
Writing \(c=\bar p_a\), the inverse image of \(e_a\)
is \(\nu^{-1}c u_a^{-1}e_a^*\), whose class in
\(A_a^\perp/A_a\) is represented by \(z_c=c u_a^{-1}e_a^*\).
The preimages of \(e_b\) for \(b<a\) depend on \(\nu\)
and the preceding \(p_b\), so the chosen common plane
is fixed throughout the \(U_a\) integral. Transporting
both lifts gives \(D_a(w_{p,a+1}u_a\nu y,x)\le\phi((z_c)_I)\).

On \(\mathcal U_{a+1}\), choose a box move \(\gamma\).
The matrix \((u_a\nu)^{-1} w_{p,a+1}^{-1}\gamma^{-1}\)
is the ratio \(y(\gamma w_{p,a+1}u_a\nu y)^{-1}\) of two
boxed matrices and has operator norm at most \(R_b^2\).
Use the replaced-covector minor calculation of
Section~\ref{sec:real-orbital-phases} with inverse head
\(\bar p\). After multiplying the column by \(\bar p_a\),
its size bound is
\(R_b^{2(a+1)}|\prod_{b<a}p_b|^{-1}\le L^{2a+3}\).
Projection to the remaining space gives \(z_c\), so
we may use a box of size \(20n\).
At a fixed vector coordinate of \(u_a\), integration in
its center contributes at most \(2L^{20n}/|c|\).
Changing the vector coordinate to the corresponding
part of \(z_c\) gives \(|c|^{-2d_a}\), where
\(d_a=\dim_{\mathbb C}V_{a+1}\).
In the floor basis the remaining coordinates have size
at most \(20n+4\), so their off-\(I\) volume and the
integral in \eqref{eq:real-free-depth} each contribute at most
\(\Lambda_L^{99n(20n+5)}\). With
\(\mathfrak m_a(p_a)=|p_a|^{2d_a+1}\) this gives
\begin{equation}\label{eq:real-depth-second}
 \int_{\{w_{p,a+1}u_a\nu y\in\mathcal U_{a+1}\}}
    D_a(w_{p,a+1}u_a\nu y,x)^s\,du_a
       \le \mathfrak m_a(p_a)^{-1}\Lambda_L^{10^6n^2}.
\end{equation}

Set
\[
 W_j(g)=\prod_{a<j}D_a(g,x)^{-s},\qquad
 I_j=\mathbf1_{\mathcal U_j}W_j^{-1},\qquad
 C_L=\Lambda_L^{10^6n^3},\qquad
 H_p=\prod_{a<j}\mathfrak m_a(p_a)^{-1}.
\]
Since the earlier depths are unchanged by \(G_a\),
\eqref{eq:real-depth-first} implies
\(\int I_{a+1}(\sigma g)\,d\theta_a(\sigma)
\le\Lambda_L^{10^4n} I_a(g)\).
Similarly in \eqref{eq:real-depth-second} the earlier
depths and indicator of \(\mathcal U_a\) read at \(w_{p,a}\nu y\).
Indeed \(u_a\) and the last Weyl factor belong to \(G_a\)
and commute with the earlier Weyl factors. Iteration
therefore bounds \(\int I_j(w_p u y)\,du\) over \(U_{<j}\)
by \(H_p C_L\) for boxed \(y\). The iteration uses the
factorization \(u=u_a\nu\) at each step, valid for Haar
since \(U_a\subseteq G_a\) preserves the earlier measures
by conjugation.
For \(g\in\mathcal U_{j}\), write \(y=\gamma u_0g\) boxed,
with \(\gamma\in G_j,\ u_0\in U_{<j}\).
The same bound holds at \(g\) by the substitution
\(u\mapsto\gamma^{-1}u\gamma u_0\), since \(\gamma\)
commutes with \(w_p\) and preserves \(I_j\).
In particular, for a nonnegative left-\(R_l\)-invariant
\(B\) supported on \(\mathcal U_l\), where \(l\ge j\),
and a \(\sigma\)-finite lower representative measure \(\rho\), Tonelli gives
\begin{equation}\label{eq:real-depth-cross}
 \int B(g)I_j(w_p g)\,d(du_{<j}*\rho)(g)
                   \le H_p C_L\int B\,d\rho .
\end{equation}
The bound also holds with \(w_p^{-1}=w_{\bar p}\), for
which the initial segment bounds and absolute values are unchanged.

\subsection{The weighted products of the real correlations}
\label{sec:real-weighted-products}

\sectionopening{In this subsection, we bound the product of the two real kernels with the phases and Haar
factors of Section~\ref{sec:real-orbital-phases}. These bounds
propagate through successive isotropic quotients in
Section~\ref{sec:real-depth-majorant}.}

Write \(\theta_{[a,l]}=\theta_l*\cdots*\theta_a\), with the
empty convolution the atom at the identity, and
\(M_j=du_{<j}*\theta_{[0,j-1]}\). The decomposition of the
group Haar measure has the form \(d\mu=d\mu_j*M_j\),
where \(d\mu_j\) is Haar measure on \(G_j\) with the floor
normalization. We use the following change of representatives for
this decomposition and for the lower unipotent decomposition of
Section~\ref{sec:real-position-ball}.

Suppose \(d\mu=dm*\rho\), with \(dm\) Haar measure on a
unimodular subgroup \(H\). For compact \(A\subseteq G\) and compact
\(C\subseteq H\) with \(m(C)>0\), one has
\(m(C)\rho(A)\le\mu(CA)\). Thus \(\rho\) is \(\sigma\)-finite.
For integrable \(h>0\) put
\(\bar h(y)=\int_H h(u y)\,dm(u)\). This average is
left-\(H\)-invariant by right invariance of \(dm\), and lies in
\((0,\infty)\) for \(\rho\)-almost every representative, since
\(\int\bar h\,d\rho=\int h\,d\mu\). For nonnegative left-\(H\)-invariant \(B\),
\[
 \int B\,d\rho=\int \frac{Bh}{\bar h}\,d\mu
\]
by Tonelli, with the integrand zero on the exceptional set.
If \(s\) normalizes \(H\) and preserves \(dm\), then
\(dm*(L_s)_*\rho=(L_s)_*d\mu=d\mu\), where \(L_s\) denotes left
translation. The identity gives the same integral for \((L_s)_*\rho\).
In particular, take \(H=G_j\) and \(s=w_p\), which commutes with \(G_j\).

Use the kernels
\(K_1(g,y)=\langle F(g),F(y)\rangle\) and
\(K_2(g,y)=\langle F(g),F(w_q^{-1}w_p y)\rangle\).
For \(a\ge j\) write
\[
 C_a^K(g,y)=\int K(\sigma g,\sigma y)\,d\theta_{[a,n]}(\sigma),
 \qquad C_{n+1}^K=K.
\]
The cut condition and the support of each higher factor in
its floor group force near conditions at the successive floors.
After rebasing each starting point into the box, the orbit
vector is bounded by the projected-column estimate. The
uniform norm-fiber box mass and the finite compact terminal
mass give absolute integrability for bounded \(F\).
In particular \(C_a^K\) is the \(\theta_a\)-integral
of \(C_{a+1}^K(\sigma g,\sigma y)\).

The diagonal Weyl ratio in \(K_2\) normalizes the Bessel
unipotent and commutes with \(G_j\). On the upper
unipotent from floor \(a+1\) on, its simultaneous Bessel
character ratio is one. The quotient integration formula
therefore makes \(C_{a+1}^K\) exactly invariant under
simultaneous movement by \(G_{a+1}\). It is also invariant
under simultaneous \(U_a\), since the Weyl ratio is
the identity on that floor and the character ratio
cancels after conjugation by each higher factor.
Thus \(C_{a+1}^K(\sigma g,\sigma y)\) descends to
\(\sigma^{-1}f_a\). A simultaneous lower move in \(U_{<a}\)
multiplies \(C_{a+1}^K\) by a phase: conjugation by
\(G_{a+1}\) fixes the basis vectors occurring in its
simple-root entries. Consequently the modulus is left
\(R_{a+1}\)-invariant as a function of \(g\) at \(y=gx\).

Define
\[
 \begin{split}
 A_a^K(g)&=W_a(g)|C_{a+1}^K(g,gx)|^2,\\
 B_a^K(g)&=\sum_{l=a}^{\varrho}
        \int A_l^K(\sigma g)\,d\theta_{[a,l]}(\sigma),\\
 E_a^K(x)&=\int B_a^K\,d\theta_{[0,a-1]}.
 \end{split}
\]
Each \(A_a^K\) is left \(R_{a+1}\)-invariant and vanishes
outside \(\mathcal U_{a+1}\). The recursion
\(B_a^K=\int (A_a^K+B_{a+1}^K)(\sigma\,\cdot)\,d\theta_a\),
with \(B_n^K=0\), and the floor quotient right action
show that \(B_a^K\) is left \(R_a\)-invariant and supported
on \(\mathcal U_{a}\). For the untwisted kernel, Tonelli
gives \(E_a^{K_1}\le E_0^{K_1}\) by writing both as sums
of full floor integrals.

Suppose a nonnegative integrand \(f\), with \(z=w_p^{-1}g\),
is bounded pointwise by
\[
 f(g)^2\le K_0 C_L\,B_j^{K_1}(g)I_j(g)B_j^{K_2}(z)I_j(z).
\]
Cross the weights in Cauchy--Schwarz for the integral of
\(f\) against \(M_j\), pairing each \(B\) with the opposite
\(I\). The first factor \(B_j^{K_1}(g)I_j(w_p^{-1}g)\)
integrates to at most \(H_p C_L E_j^{K_1}\) by
\eqref{eq:real-depth-cross} for \(\bar p\).
In the second, substitute \(g=w_p z\) using the invariant
quotient integral just computed. The function
\(B_j^{K_2}(z)I_j(w_p z)\) is left \(G_j\)-invariant.
Its integral is at most \(H_p C_L E_j^{K_2}\).
It follows that
\begin{equation}\label{eq:real-weighted-product}
 \left(\int f\,dM_j\right)^2
 \le K_0\,\mathcal Q_j(x),\qquad
 \mathcal Q_j(x)=H_p^2 C_L^3 E_0^{K_1}(x)E_j^{K_2}(x).
\end{equation}
In particular the character estimate of
Section~\ref{sec:real-orbital-phases} gives this inequality
with \(K_0=(\pi^2/|\xi|^2)^{k-5}\).
Indeed the squared norm of each pivot function is at
most \(B_j^K I_j\) by the \(l=j\) summand and invariance
of \(W_j\) under \(G_j\).

For the unequal-head estimate let \(j=i+1\), and write
\(\varphi_l(g)=|C_j^{K_l}(g,gx)|\) for \(l=1,2\).
On the support of \(\varphi_1(g)\varphi_2(z)\), both \(g,z\in\mathcal U_{j}\), and
\(I_i(w_{p,i}z)=W_i(g)^{-1}\). The last Weyl factor
is in \(G_i\) and preserves the earlier depth and
near conditions. The two crossed factors for the square are
\[
 \begin{split}
 &A_i^{K_1}(g)I_j(z),\\
 &\mathbf1_{\{w_p z\in\mathcal U_{j}\}}\,
                  W_j(z) I_i(w_{p,i}z)\varphi_2(z)^2 .
 \end{split}
\]
The first contributes at most \(H_p C_L E_0^{K_1}\). The second
is left \(G_j\)-invariant as a function of \(z\), so one may
again use the Weyl change for \(M_j\).

Then write
\(M_j=du_i*du_{<i}*\theta_{[0,i]}\) using the lower
conjugation law. The two weights \(W_j(z)\) and
\(I_i(w_{p,i}z)\) are invariant under \(U_i\).
Integrate \(\varphi_2^2\) and the near indicator using the
section estimate of Section~\ref{sec:real-orbital-phases}.
The next squared pivot norm is bounded by \(B_j^{K_2}/W_j\).
This cancels \(W_j\). Apply \eqref{eq:real-depth-cross}
at length \(i\) to the remaining factor
\(B_j^{K_2}(z)I_i(w_{p,i}z)\), with
\(\rho=\theta_{[0,i]}\). The length \(i\) product of moduli
times \(\mathfrak m_i(p_i)^{-1}\) gives \(H_p\).
The second integral is at most \(K_0 H_p C_L^2 E_j^{K_2}\),
with \(K_0=(\pi^2/|\xi|^2)^{k-5}\). Multiplication gives
\eqref{eq:real-weighted-product} for the unequal heads.

\subsection{Decay from a deep unipotent subgroup}
\label{sec:real-depth-majorant}

\sectionopening{In this subsection, we use Cauchy--Schwarz in the next isotropic integration to carry the
estimates of Section~\ref{sec:real-weighted-products} to smaller
supports. Section~\ref{sec:real-depth-shells} identifies the relative
positions where the stronger estimate applies.}

At a starting point \(g\), put
\(P_j^K(g)=\int |C_{j+1}^K(\sigma g,\sigma gx)|\,d\theta_j(\sigma)\).
If the \(\theta_j\)-mass of \(\sigma g\in\mathcal U_{j+1}\)
is at most \(V\ge1\), Cauchy--Schwarz gives
\[
             (P_j^K)^2\le V B_j^K I_j .
\]
Suppose instead that every nonzero terminal contribution on the
\(G_j\)-orbit of \(g\) has some \(D_a\ge\varepsilon^{-1}\)
for \(j\le a<\varrho\), where \(0<\varepsilon\le1\).
Split at the first such floor as the convolution proceeds
from \(j\) upwards.

Once read, a depth is unchanged by
the higher floor groups, which fix its basis data.
At a shallow floor use the triangle inequality to expand
the next tail. The part with no deep index has zero
terminal contribution by hypothesis. Dropping the earlier
shallow restrictions from the nonnegative contributions
gives
\[
 P_j^K(g)\le \sum_{a=j}^{\varrho-1}
 \int \mathbf1_{\{D_a(\sigma g,x)\ge\varepsilon^{-1}\}}
             |C_{a+1}^K(\sigma g,\sigma gx)|\,d\theta_{[j,a]}(\sigma).
\]
On the support of the \(a\)-th term its squared integrand
is at most \(\varepsilon^s I_{a+1} A_a^K\), since
\(W_a/W_{a+1}=D_a^s\). By Cauchy--Schwarz, iteration of
\eqref{eq:real-depth-first}, and \(a+1-j\le\varrho\),
the integral squared is at most
\[
             \varepsilon^s\Lambda_L^{10^4n\varrho}
                         I_j(g) B_j^K(g).
\]
Since \(\varrho^2\Lambda_L^{10^4n\varrho}\le C_L\),
squaring the sum yields
\[
             (P_j^K)^2\le\varepsilon^s C_L B_j^K I_j .
\]

For the two kernels in Section~\ref{sec:real-weighted-products},
call a point \(y\) active at \(j\) if \(K_1(y,yx)\ne0\)
and \(w_p^{-1}y,w_q^{-1}yx\in\mathcal U_{j}\).
If \(P_j^{K_2}(w_p^{-1}g)\ne0\), some point in its
upper convolution has \(F\) nonzero in both arguments.
The two Weyl elements commute with \(G_j\), so this
supplies the two near conditions on the entire \(G_j\)-orbit
of \(g\). Thus if every active point has a deep floor
of index at least \(j\), with \(D_a\ge\varepsilon^{-1}\),
the deep bound applies to the first pivot. The ordinary
bound applies to the second. The squared product of pivots
then has the pointwise bound used in
\eqref{eq:real-weighted-product} with
\(K_0=V^2\varepsilon^s\).
With no depth hypothesis both ordinary bounds give
\(K_0=V^2\). At \(j=0\), with empty heads, the majorant
is the square of the same pivot at \(g=1\). Applying
the deep bound to both copies at this floor gives the
squared majorant bound \(\varepsilon^{2s}\mathcal Q_0(x)\),
using \(C_L\ge1\).

\subsection{The weighted square integral on a real ball}
\label{sec:real-position-ball}

\sectionopening{In this subsection, we estimate a weighted integral over a bounded set of relative
positions. Plancherel from Section~\ref{sec:real-floor-plancherel}
handles the norm-value coordinates, and
Section~\ref{sec:real-inverse-depth} controls the inverse weights.}

Use \(K\) equal to either of the two pairing kernels, starting
at floor \(j\). Let \(\mathcal B'\) consist of positions \(x\)
with every entry of \(x-1\) of modulus at most
\(L'\ge\max(R_b,8r)\), and put \(\Lambda'=(L')^2\).
The real level unit is one. Set
\[
 c_a=\pi^{2(k-5)}(\Lambda')^{4900n}\quad(a<\varrho),
 \qquad c_\varrho=1 .
\]
Write \(du_{<a}\) for the lower Heisenberg Haar on \(U_{<a}\)
and \(d\eta_a\) for that of \(U_a\), with
\(U_\varrho=\{1\}\) of unit mass. The convolution
\(du_{<a}*d\eta_a\) is \(du_{<a+1}\).

Call \(y\) close to \(g\) modulo \(U_{<a}\) if
\(g^{-1}u y\in\mathcal B'\) for some \(u\in U_{<a}\).
For \(0\le a<\varrho\), suppose \(g\in\mathcal U_{a+1}\) and \(n_0y,n_1y\) are
both close in this sense, with \(n_0,n_1\in U_a\).
Write a box move at \(g\) as \(t u\), with
\(t\in G_a\cap R_{a+1}\), \(u\in U_{<a}\) and \(g_0=tug\)
boxed. For \(x_i=g^{-1}u_i n_i y\in\mathcal B'\),
\[
 (g_0x_0)(g_0x_1)^{-1}
           \in U_{<a}\,t n_0n_1^{-1}t^{-1}.
\]
Here \(G_a\) normalizes \(U_{<a}\).
Both \(x_i\) and their inverses have norms at most
\((L')^3\), so the ratio has norm at most \((L')^8\).
Its \(e_a^*\)-column, projected away from the earlier
pairs, is that of \(t n_0 n_1^{-1}t^{-1}\), since the
lower unipotent is trivial on \(A_a^\perp/A_a\).
Subtracting the identity column gives a bound
\((L')^9\). In Heisenberg coordinates \((v,i\beta)\)
the column has vector part \(v\) and coefficient
\(i\beta-h(v,v)/2\) at \(e_a\). The vector part has norm at most \((L')^9\).
Taking the imaginary part of the coefficient also gives
\(|\beta|\le(L')^9\), since \(h(v,v)\) is real.

We first bound the integral of the forward weight.
Take \(g\) boxed and \(g^{-1}y\in\mathcal B'\).
Let \(u_a\in U_a\) have vector \(v\), with \(u_a y\) close
modulo \(U_{<a}\). The preceding bound applies with
\(n_0=1\) and \(t=1\). If \(c=h(e_a,z)\) is a stable
product at \(g,u_a y\) with lifts \(z,z'\), then for a
common short vector \(w\) at \(g,y\) in the free positive
space,
\[
 h(g^{-1}z,g^{-1}w)-h((u_a y)^{-1}z',y^{-1}w)
                            =\bar c\,h(v,w).
\]
Indeed \(z-z'\in A_a\) and \(u_a w=w-h(v,w)e_a\).

The left side has modulus at most one by
Cauchy--Schwarz on the two close pairs, since
\(\operatorname{diag}(J,-J)\) is a Euclidean isometry.
Test over the half-unit ball of the common positive plane
in Section~\ref{sec:real-inverse-depth}. The area of the
possible \(c\) is at most \(4\pi/\|O^*v_I\|^2\), bounded
by \(\phi(v_I)\) of that section. Thus the forward factor
\(D_a(g,g^{-1}u_a y)^{-s}\) is at most \(\phi(v_I)^s\).
Integrating this over the size-nine box contributes at most
\((\Lambda')^{990n}\) on the free coordinates, by
\eqref{eq:real-free-depth}. The remaining at most \(2n+2\)
complex coordinates and the real center contribute at most
\((L')^{19(2n+2)+10}\). The product is at most \(c_a\).

For \(0\le l\le\varrho\) and \(g\in\mathcal U_{l}\) the resulting bound is
\begin{equation}\label{eq:real-forward-weight}
 \int_{U_{<l}}\mathbf1_{\mathcal B'}(g^{-1}u y)
              W_l(g;g^{-1}u y)\,du
                            \le\prod_{a<l}c_a ,
\end{equation}
where \(W_l(g;x)\) displays the position variable.
To prove this first take \(g\) boxed and induct on \(l\).
At step \(a+1\), if the integrand has nonempty support,
translate \(y\) by an element of \(U_{<a+1}\) to make
\(g^{-1}y\in\mathcal B'\), using right Haar.
Integrate \(u u_a\) with \(u\in U_{<a}\) and \(u_a\in U_a\).
The depth \(D_a\) is independent of this \(u\) in the
second point. Moving \(u_a y\) to \(u u_a y\) transports its lift
by \(u\), preserving the quotient class and its read length,
with the first lift fixed.

Applying \(u^{-1}\) gives the inverse
bijection. Apply the induction bound inside and the
one-floor forward bound outside, on \(u_a y\) close modulo
\(U_{<a}\). For general \(g\in\mathcal U_{l}\), write its
box move as \(\gamma u_0\), with \(\gamma\in G_l\)
and \(u_0\in U_{<l}\).
Change the pair to \((\gamma u_0g,\gamma y)\) and use
\(\gamma u_0 u\gamma^{-1}\) as the Haar variable.
The position is preserved and the weights agree by their
simultaneous flag invariance.

For the complementary ascent, put
\[
 m_a(g,y)=\int_{U_{<a}}\mathbf1_{\mathcal B'}(g^{-1}u y)\,du,
 \qquad Q_a(g,y)=\mathbf1_{\{m_a(g,y)>0\}}
                                      |C_{a+1}^K(g,y)|^2 .
\]
We show for \(j\le a\le\varrho\) that
\begin{equation}\label{eq:real-square-ascent}
 \int Q_a(g,n y)\,d\eta_a(n)
         \le c_a \int Q_{a+1}(\sigma g,\sigma y)\,d\theta_{a+1}(\sigma).
\end{equation}
Convolution gives \(m_{a+1}(g,y)=\int m_a(g,ny)\,d\eta_a(n)\).
If this mass is zero, the left side vanishes. Otherwise the cutoff on the right is one,
since \(\sigma\in G_{a+1}\) normalizes \(U_{<a+1}\) and
preserves its Haar. At \(a=\varrho\) the inequality is
Cauchy--Schwarz on the terminal compact probability measure.
For \(a<\varrho\) and nonzero left side, choose a contributing
\(n_0\), so \(g\in\mathcal U_{a+1}\). Use the centering above,
writing \(t=\gamma_1 r_1\) with \(\gamma_1\in G_{a+1}\),
\(r_1\in U_a\), and substituting \(n'=t n n_0^{-1}t^{-1}\).

This preserves Haar. The support lies in the size-nine box
and the vector of \(n\) is \(\gamma_1^{-1}v'+v_0\).
For \(y_\sigma=\sigma^{-1}f_{a+1}\), moving \(n\) past the
next pivot and using the pairing covariance gives phase
\(\psi(-h(v,y_\sigma))\) in the integral defining
\(C_{a+1}^K(g,ny)\). This is the one-sided version of the
calculation in Section~\ref{sec:real-orbital-phases}:
the diagonal twist commutes with \(G_a\), and only the
second argument is moved. In particular
\[
 C_{a+1}^K(g,ny)=\int
 \psi\bigl(-h(v,y_\sigma)\bigr)
 C_{a+2}^K(\sigma g,\sigma y)\,d\theta_{a+1}(\sigma).
\]
The next correlation is a measurable function of \(y_\sigma\):
it is invariant under the stabilizer and the orbit map has
smooth local sections on the nonzero orbit. Rotate that vector by \(\gamma_1\).
The translation by \(v_0\) multiplies the function by a phase
of modulus one.

Apply the projected-column estimate to \(q=\gamma_1r_1u\), with
\(qg=g_0\) boxed and \(\gamma_1^{-1}q\in U_{<a+1}\).
Both boxed matrices have operator norm at most \(R_b\), so
\(\|\gamma_1y_\sigma\|\le R_b^2\le (L')^2\).
The Fourier estimate of Section~\ref{sec:real-floor-plancherel}
at frequency \(1\) applies from this quadric to the vector
box. Use ordinary area in both target coordinates in the
block \(B'\) of that proof and keep the same source fiber.
Plancherel on the free block still gives the squared-norm
factor \(\pi^{2(k-5)}\).
On each side at most \(2n+2\) complex coordinates lie
outside the free block. On the input their disc areas
are at most \(\pi(L')^6\), and the solved pair has mass at
most \(4\pi^2(L')^6\). On the output the disc areas are
at most \(\pi(L')^{20}\). Since \(L'\ge8\), these volumes
and the central length \(2(L')^9\) contribute at most
\((\Lambda')^{4(2n+2)+4+11(2n+2)+5}\le(\Lambda')^{4900n}\).
This proves \eqref{eq:real-square-ascent}.

Set
\(\rho_a=d\eta_a*\cdots*d\eta_\varrho*\theta_{[0,n]}\),
so \(d\mu=du_{<a}*\rho_a\) and \(\rho_n=\theta_{[0,n]}\).
For \(u\in U_{<a+1}\), right translation of its Haar variable gives
\(m_{a+1}(g,uy)=m_{a+1}(g,y)\). Write \(D=1\) for \(K_1\) and
\(D=w_q^{-1}w_p\) for \(K_2\). In \(C_{a+2}^K(g,uy)\) the higher
factors commute with \(D\) and fix the vectors defining the
simple-root entries of \(D uD^{-1}\). The second Bessel factor
therefore contributes the constant phase \(\psi(\mathfrak s(DuD^{-1}))\).
Its modulus is one, so \(Q_{a+1}(g,uy)=Q_{a+1}(g,y)\).
Conjugation by \(\sigma\in G_{a+1}\) preserves \(du_{<a+1}\).
Writing \(L_\sigma y=\sigma y\), we have
\[
 du_{<a+1}*(L_\sigma)_*\rho_{a+1}
 =(L_\sigma)_*(du_{<a+1}*\rho_{a+1})=(L_\sigma)_*d\mu=d\mu .
\]
The invariant-function averaging identity of
Section~\ref{sec:real-weighted-products} shows that its
integral on \(Q_{a+1}(g,\cdot)\) is unchanged.
Integrate \eqref{eq:real-square-ascent} against
\(\theta_{[0,a]}\) in \(g\) and \(\rho_{a+1}\) in \(y\).
Undoing the shift by \(\sigma\) in the \(y\)-integral gives
\[
 \iint Q_a\,d\theta_{[0,a]}d\rho_a
          \le c_a\iint Q_{a+1}\,d\theta_{[0,a+1]}d\rho_{a+1}.
\]
Iterate to \(n\), where \(Q_n\le |K|^2\).

Finally, to integrate \(A_l^K(g)\) over \(x\in\mathcal B'\)
put \(x=g^{-1}u y\) with \(u\in U_{<l}\) and \(y\) in the
\(\rho_l\) measure. The correlation modulus is invariant
under this motion in its second argument. If the close mass
is zero the inner integral vanishes. Otherwise the forward
estimate \eqref{eq:real-forward-weight} contributes \(\prod_{a<l}c_a\)
and leaves \(Q_l(g,y)\). The ascent for its double integral
contributes the complementary product. Summing the at most \(n\)
weighted floor integrals in \(E_j^K\) proves
\begin{equation}\label{eq:real-position-energy}
 \int_{\mathcal B'} E_j^K(x)\,d\mu(x)
      \le n\biggl(\prod_{a<\varrho}c_a\biggr)
               \iint |K(g,y)|^2\,d\theta_{[0,n]}(g)d\theta_{[0,n]}(y).
\end{equation}

\subsection{Density and twisted square integrals}
\label{sec:real-head-density}

\sectionopening{In this subsection, we compute the density in the coordinates integrated at the earlier
steps of the isotropic flag. This combines the integral of
Section~\ref{sec:real-position-ball} with the terminal pairing of
Section~\ref{sec:real-terminal-gram}.}

Write \(dQ=d\theta_{[0,n]}\) for the original real quotient measure and \(d_a=\dim_{\mathbb C}V_{a+1}=k+1+2(\varrho-a-1)\).
At a lower floor \(a<\varrho\), the inverse Weyl factor
\(w_a(c)^{-1}\) has density \(|c|^{2d_a}\,dc\) before the
Heisenberg factor. Indeed at fixed dual pivot \(c\) the
vector in the norm chart is \(c\) times the Heisenberg
vector. Its Jacobian is \(|c|^{2d_a}\), and the skew
coordinate in the norm chart is the unscaled Heisenberg
center. The factor \(w_a(c)^{-1}\) commutes with the higher
floors, so it can be written at the left of the convolution
with the other factors in their original order.

Let \(D_j=w_q^{-1}w_p\), and let \(D_a\) denote the same
diagonal through floor \(a-1\) in this calculation. On the
\(a\)-th pair, \(D_{a+1}D_a^{-1}\) scales \(e_a\) by
\(z_a=p_a/q_a\) and \(e_a^*\) by \(\bar z_a^{-1}\).
Direct multiplication of the two-by-two matrices gives
\[
              D_{a+1}w_a(z_a c)^{-1}=D_a w_a(c)^{-1}.
\]
Thus replacing \(c\) by \(z_a c\) in the quotient integral
contributes \(|z_a|^{2(d_a+1)}\), from its weight and the complex
area Jacobian. Iterating, for a nonnegative measurable test
\(\Phi\) we have
\[
 \int\Phi(D_j y)\,dQ(y)=J_{p,q}\int\Phi(y)\,dQ(y),\qquad
 J_{p,q}=\prod_{a<j}|p_a/q_a|^{2(d_a+1)}.
\]
In particular the double squared norm of \(K_2\) is
\(J_{p,q}\) times that of \(K_1\), since only its second
variable is translated.

The head density is
\(\mathcal D_j(p,q)=\prod_{a<j}|p_aq_a|^{d_a}\).
With the inverse section moduli \(H_p\) of
Section~\ref{sec:real-inverse-depth}, the exact identity is
\[
 \mathcal D_j(p,q)^2 H_p^2 J_{p,q}
 =\prod_{a<j}|q_a|^{-2}\le L^2
\]
for a \(q\)-head adapted to \(L\). Indeed the exponent of
\(|p_a|\) is \(2d_a-2(2d_a+1)+2(d_a+1)=0\),
and the exponent of \(|q_a|\) is \(2d_a-2(d_a+1)=-2\).
For any measurable \(\mathcal S\subseteq\mathcal B'\)
on which \(f(x)^2\le e^2\mathcal Q_j(x)\), use
Cauchy--Schwarz in \(x\) and then \eqref{eq:real-position-energy}
for the two kernels. This gives
\[
 \begin{split}
 \mathcal D_j(p,q)\int_{\mathcal S}|f(x)|\,d\mu(x)
 &\le e\, n L C_L^{3/2}
           \biggl(\prod_{a<\varrho}c_a\biggr)\mathcal N,\\
 \mathcal N&=\iint |K_1(g,y)|^2\,dQ(g)\,dQ(y).
 \end{split}
\]
In particular, the loss multiplying \(e\mathcal N\) is at
most
\(\pi^{2(k-5)\varrho}\Lambda_L^{1500000n^3+1}(\Lambda')^{25000n^2}\).

For the cut function on the real quotient, write
\(d\mu=\lambda\,dg\), where \(dg\) is the orbital Haar.
The corresponding quotient measures differ by the same
\(\lambda\), since the unipotent Haar is fixed. If \(F=\chi W\)
is the scalar cutoff with \(|\chi|\le1\) and \(W\) has
squared quotient norm \(d_I\) in the orbital normalization,
\(\mathcal N\le\lambda^2d_I\).
Put \(U=U_{<n}\). The compact group \(H=U(z^\perp)\) in
the remaining space normalizes \(U\). The modulus of its action
on Haar measure \(du\) is a continuous homomorphism
\(H\to\mathbb R_{>0}\), hence is one. Disintegrating left Haar
measure \(dg\) over \(U\) shows that \(y\mapsto hy\) preserves
\(d\bar g\) on \(U\backslash G\) for \(h\in H\).
By covariance the matrix \(\int W(y)W(y)^*\,d\bar g(y)\)
commutes with the irreducible action of \(H\). Its trace is
\(d_I\), so Schur's lemma makes it the identity. The double integral for
\(W\) is the trace of its square. Multiplication by the
scalar cutoffs can only decrease the integrand's modulus.

In the terminal comparison the top norm density in the
last entry \(c\) is
\[
       \frac{2\pi^k}{(k-1)!} (|c|^2-1)_+^{k-1}\,dc .
\]
This follows by polar integration in the \(k\) positive
coordinates, at fixed norm-value coordinate \(h/2\).
The coefficient of the product of the top correlations
in basis measure is therefore
\[
 C_F\,\mathcal D_\varrho(p,q)
            \frac{2\pi^k}{(k-1)!}(|c|^2-1)_+^{k-1},\qquad
 C_F=\frac{\operatorname{vol}U(k)}
             {\operatorname{vol}U(r)\,(\lambda d_I)^2}.
\]
In the orbital normalization, the two Haar integrations
contribute \(\lambda^2\) to this coefficient.

Thus the coefficient is \(A_p A_q\) of
Section~\ref{sec:real-terminal-gram}, with the common last
entry and the constant
\[
 c_G=\frac{\operatorname{vol}U(k)}{\operatorname{vol}U(r)}
                       \frac{2\pi^k}{(k-1)!}.
\]
To see the matching integrand, at \(\sigma=a(c)\) the
terminal compact average fixes the two correlations by
unitary covariance and because the ratio of heads commutes
with the compact group. Their product at \(y,x\) is
\[
 \langle F(y),F(yx)\rangle\,
 \big\langle F(\sigma^{-1} w_q^{-1}yx),
                  F(\sigma^{-1}w_p^{-1}y)\big\rangle .
\]
The substitution \((y,x)\mapsto(y,yx)\) preserves product
Haar and makes this the integrand of the Gram pairing of
the two orbital tensors. This comparison is at fixed entry.
Absolute convergence over the varying entry and all real
positions uses the shell estimates.

\subsection{Real determinant weights on dyadic regions}
\label{sec:real-depth-shells}

\sectionopening{In this subsection, we use minima of Hermitian quotient norms to decompose the relative
positions into dyadic sets. This identifies where the stronger
estimates of Section~\ref{sec:real-depth-majorant} enter the frequency
sum of Section~\ref{sec:real-shell-sum}.}

On \(V_a=A_a^\perp/A_a\) let \(|v|_{g,a}\) be the
infimum of \(\|g^{-1}\widetilde v\|\) over lifts.
For \(a<\varrho\) put
\[
 b_a(g,g')=\inf_{h(e_a,v)=1}
                   (|v|_{g,a}^2+|v|_{g',a}^2).
\]
The infimum is positive since \(h(e_a,\cdot)\) is a
nonzero continuous linear functional. The stable product
\(c\ne0\) occurs precisely when \(|c|^2b_a(g,g')<1\),
by scaling the common class and taking the two lift
infima independently. Thus the stable set is a disc
and \(D_a(g,x)=b_a(g,gx)/\pi\).

Fix heads \(p,q\) adapted to the gauge \(L\) at \(j\),
and a point \(g\) active at \(x\) as in
Section~\ref{sec:real-depth-majorant}.
The two nonzero cut values give boxed points \(u g,v gx\)
with \(u,v\) in the Bessel unipotent.
They preserve \(e_a\) modulo \(A_a\), so
\(|e_a|_{g,a},|e_a|_{gx,a}\le R_b\).
On \(V_\varrho\) the Bessel unipotent acts trivially.
The two quotient norms there have ratio at most
\(R_b^2\), by the two boxed inverses and matrices.
For \(a<j\), \(e_a^*\) supplies a short dual in both
norms. Indeed the column-minor bound of
Section~\ref{sec:real-orbital-phases}, for the box
moves \(s_0\) at \(g\) and \(s_1\) at \(w_p^{-1}g\),
bounds each entry of \(s_0e_a^*\) by \(L R_b^{2(a+1)}\).
Applying \((s_0g)^{-1}\) gives
\(\|g^{-1}e_a^*\|\le L^{2n+3}\).
Use the head \(q\) and the box moves at \(gx\) and
\(w_q^{-1}gx\) for the other norm.

Suppose \(T\ge L^{11n}\) and \(b_a(g,gx)<T^2\) for
every \(j\le a<\varrho\). At each such index choose a
dual of \(e_a\) with both lengths at most \(T\), and at
the earlier indices use \(e_a^*\). The inequality
\(|h(v,w)|\le |v||w|\) holds in either quotient norm,
by applying it on all lifts before minimizing.
For the chosen dual \(\zeta\) at \(a\), put
\(\zeta_0=\zeta-h(\zeta,\zeta)e_a/2\). This is an
isotropic dual and has both lengths at most
\(T+T^2R_b/2\le T^4\).

The orthogonal complement of \(\langle e_a,\zeta_0\rangle\)
gives a common section of \(V_{a+1}\) into \(V_a\).
Its norm is at most \(1+T^5\): from a minimizing lift
orthogonal to \(e_a\), subtract its product with
\(\zeta_0\) times \(e_a\). The successive quotient
infima equal the infimum over \(A_{a+1}\).
If the second norm on \(V_{a+1}\) is at most
\(T^u\) times the first, write
\(w=h(\zeta_0,w)e_a+h(e_a,w)\zeta_0+w_0\).
The first two terms contribute at most \(2T^5|w|_{g,a}\)
in the second norm.

Removing \(h(e_a,w)\zeta_0\)
before taking the quotient shows that the class of
\(w_0\) has first quotient norm at most
\((1+T^5)|w|_{g,a}\).
Thus the second norm of \(w\) is at most
\[
 \bigl(2T^5+(1+T^5)^2T^u\bigr)|w|_{g,a}
                                    \le T^{u+13}|w|_{g,a}.
\]
Descend from \(u=2\) at \(V_\varrho\), and at \(a=0\)
apply the result to \(w=g v\) for arbitrary \(v\).
It gives \(\|x^{-1}\|\le T^{2+13\varrho}\).
Since \(J=J^{-1}\), \(\|x\|=\|x^{-1}\|\).
Every entry of \(x-1\) is therefore at most \(T^{99n}\)
in modulus. Outside this ball every active point
has \(D_a(g,x)\ge T^2/\pi\) at some \(a\ge j\).
For \(j=\varrho\) there are no active points there.

The uniform next-floor mass is bounded by
\[
                        V_b=(\pi R_b^{24})^k R_b^{9999n}.
\]
Rebase the starting point to the box by \(R_j\), as in
the first inverse-depth integral. On \(\mathcal U_{j+1}\) the orbit vector has norm at most \(R_b^2\), by
projecting the column of a boxed matrix times a boxed
inverse. By the two-coordinate sphere bound of
Section~\ref{sec:real-floor-plancherel}, its box mass
is at most \(4\pi^2R_b^4(\pi R_b^4)^{r-2j-2}\le V_b\).
The same estimate at the top uses two positive coordinates.

Let \(H=2^i\), with \(i\ge0\) least such that the
entries of \(x-1\) have modulus at most \(H\).
One position ball of gauge \(LH\) covers this shell.
If \(0<\tau<1\) and
\(\Lambda_L^{1200n^2}\le \tau^{400n^2}H\), take
\(T=L^{11n+1}/\tau\). Then \(T^{-1}\le\tau/2\) and
\[
                   2T^{99n}\le L^{2400n^2}\tau^{-400n^2}\le H.
\]
Minimality of the shell index puts \(x\) outside
the position ball of radius \(T^{99n}\).
Thus the deep-floor bound applies with \(D_a\ge\tau^{-2}\).

\subsection{Summation and real frequency decay}
\label{sec:real-shell-sum}

\sectionopening{In this subsection, we sum the weighted real integrals on the dyadic sets of
Section~\ref{sec:real-depth-shells}. The resulting Fourier bound
controls the nonconstant terms in
Section~\ref{sec:real-common-descent}.}

Let \(\mathcal M_j(x)\) be the majorant obtained by
integrating the two pivot moduli against \(M_j\).
Take any measurable \(0\le f\le\mathcal M_j\) and
\(t\ge1\), with
\[
 f(x)^2\le V_b^2t^{-2s}\mathcal Q_j(x)\qquad(t>1).
\]
For \(t=1\) use the bound for \(\mathcal M_j\).
This also gives the estimate for the modulus of the
form integrand.
The energy estimate of Section~\ref{sec:real-head-density}
on the ball of gauge \(LH\) shows that the one-shell
integral times \(\mathcal D_j(p,q)\) contributes at most
\[
  \Lambda_L^{2\cdot10^6 n^3} H^{10^5n^2}
                          \pi^{2(k-5)\varrho}\mathcal N
\]
times the square-root saving.
Write \(u=t^{-1}\).

For \(H\le\Lambda_L^{2400n^2}\)
use saving \(V_b u^s\). On larger shells take
\(\tau=H^{-1/(800n^2)}\), which satisfies the condition
of Section~\ref{sec:real-depth-shells}. The saving there
is \(V_b\min(u,\tau)^s\), since \(f\le\mathcal M_j\)
and \(\mathcal M_j\) obeys the depth estimate.
For \(g_*=u\) in the first case and \(g_*=\min(u,\tau)\)
in the second,
\[
  g_*^{9\cdot10^7 n^4}H^{1+10^5n^2}
                     \le\Lambda_L^{29\cdot10^7n^4}.
\]
For the smaller shells this follows from their height bound. On every
larger shell, \(g_*\le H^{-1/(800n^2)}\) gives
\[
 H^{10^5n^2}g_*^{9\cdot10^7 n^4}\le H^{-12500n^2}.
\]
For \(2^{i_0}>\Lambda_L^{2400n^2}\) the sum of these factors over
\(i\ge i_0\) is at most
\(2^{-12500n^2 i_0}/(1-2^{-12500n^2})\), uniformly in both heads
adapted to \(L\).
The rank bounds give \(s\ge10^{10}n^4\).
The remaining power of \(g_*\) is at most
\(t^{10^8n^4-s}\), since \(g_*\le t^{-1}\).
Summing \(\sum_{i\ge0}2^{-i}=2\) gives
\[
 \mathcal D_j(p,q)\int f\,d\mu
 \le V_b\,t^{10^8n^4-s}\Lambda_L^{4\cdot10^8n^4}
                  \pi^{2(k-5)\varrho}\mathcal N .
\]
This in particular proves integrability of the majorant
at \(t=1\) for each pair of heads. Since
\(d_I C_F\mathcal N\le\operatorname{vol}U(k)/\operatorname{vol}U(r)\),
we obtain
\begin{equation}\label{eq:real-shell-total}
 \begin{aligned}
 d_I C_F\,\mathcal D_j(p,q)\int f(x)\,d\mu(x)
 &\le \Theta L^{10^9n^4} R_b^{24k}t^{10^8n^4-s},\\[-1pt]
 \Theta&=\frac{\operatorname{vol}U(k)}{\operatorname{vol}U(r)}
                                     \pi^{(2\varrho+1)k}.
 \end{aligned}
\end{equation}
Indeed \(R_b^{9999n}L^{8\cdot10^8n^4}\le L^{10^9n^4}\).

\begin{lemma}[Real frequency decay]\label{lem:marked-real-frequency-decay}
For a pivot tuple \(p\), set \(P_h(p)=\prod_{a<h}p_a\) and
\[
 w_j(p)=\mathbf1_{\max_{1\le h\le j}|P_h(p)|\le b^{60n^2}}
             \prod_{h=1}^j\max(1,|P_h(p)|^{-1})^{n^6},
             \qquad K_*=k-n^7.
\]
For \(j=0\) use \(w_0=1\). Let \(0\le j\le\varrho\) and
\(p,q\in(\mathbb C^\times)^j\). Write
\(Z_j(g)=h(f_j,gf_j)\), and let \(\mathcal I_j(p,q;\omega)\)
be the integral with weight \(\omega\) in
Section~\ref{sec:real-common-descent}. With \(C_F\) as in
Section~\ref{sec:real-head-density} and \(\Theta\) as in
\eqref{eq:real-shell-total}, one has
\begin{equation}\label{eq:real-frequency-final}
 d_I\bigl|C_F\mathcal I_j(p,q;\omega)\bigr|
 \le \Theta b^{2000n^9}|\xi|^{-K_*}\min(1,|\xi|^{-1})^6
          w_j(p)w_j(q)
\end{equation}
in each of the following cases:
\[
 \begin{aligned}
 &\omega(g)=\psi(\xi Z_j(g)), &&\xi\in\mathbb C^\times,\\
 &\omega(g)=1, &&j=i+1,\quad \xi=p_i^{-1}-q_i^{-1}\ne0 .
 \end{aligned}
\]
\end{lemma}

\begin{proof}
Set \(t=\max(1,R_b^{24}|\xi|)\) at frequency \(\xi\ne0\).
If \(t>1\), then
\[
            (\pi/|\xi|)^{k-5}
                       \le(\pi R_b^{24})^k t^{-s},
\]
which bounds the Fourier factor in both cases. Take \(f(x)\) to be the integral in \(g\) of the absolute value of
the paired pivot integral at \(x,g\). For the character weight the
two-quadric Fourier estimate of Section~\ref{sec:real-orbital-phases}
and \eqref{eq:real-weighted-product} give
\(f(x)^2\le(\pi/|\xi|)^{2(k-5)}\mathcal Q_j(x)\).
For the constant weight with unequal last entries, the section
Fourier estimate at \(i\) gives the same bound by the crossed
integration in Section~\ref{sec:real-weighted-products}.
In both cases \(f\le\mathcal M_j\), and the triangle inequality in the
definition of \(\mathcal I_j\) gives
\[
 \bigl|C_F\mathcal I_j(p,q;\omega)\bigr|
 \le C_F\mathcal D_j(p,q)\int f(x)\,d\mu(x).
\]
Where both pivot moduli contribute, their nonzero
terminal contributions imply \(g,w_p^{-1}g\in\mathcal U_{j}\),
and likewise \(gx,w_q^{-1}gx\).

The leading minors then bound the partial products by
\(R_b^{2j}\), so a head violating the threshold gives
zero. For the heads satisfying the threshold, take \(L\) to be the
largest of \(R_b\) and the inverse initial segment moduli
for \(p,q\). It meets the box hypothesis since
\(8r\le 8nr\le b\le R_b\) by Section~\ref{sec:real-marked-filling}. Thus \(L^{n^6}\le R_b^{n^6}w_j(p)w_j(q)\).
The parameter inequalities \(b\ge2,\ n\ge10^8,\ k\ge n^7\)
give \(10^9n^4\le n^6\) and \(10^8n^4+K_*+6\le s\).
Use \(R_b^{24}/t\le|\xi|^{-1}\) and
\(t^{-1}\le\min(1,|\xi|^{-1})\) in
\eqref{eq:real-shell-total} to bound the absolute
normalized form by
\[
 \Theta b^{2000n^9}|\xi|^{-K_*}
                 \min(1,|\xi|^{-1})^6 w_j(p)w_j(q).
\]
Here \(R_b^{n^6+24n^7}\le b^{2000n^9}\), and the normalization
in \eqref{eq:real-shell-total} includes \(d_I C_F\).
\end{proof}

\section{Formal degrees and real Bessel functions}
\label{sec:bessel-normalization-analysis}

\sectionopening{In this section, we pass from the weighted real bounds of
Section~\ref{sec:real-orbital-analysis} to the discrete-series normalization.
The stationary point, coefficient estimates, and truncation bound apply to
the Poincar\'e map of Section~\ref{sec:period}.}

\subsection{The local mass in the formal-degree normalization}
\label{sec:real-bottom-mass}

\sectionopening{In this subsection, we compare the initial orbital pairing for the truncated and full
discrete-series vectors. The formal degree in
Section~\ref{sec:real-reproducing-coefficient} gives the full norm,
and the truncation estimate of Section~\ref{sec:real-cut-error}
controls the comparison.}

For \(d\) the formal degree, let \(dg\) be the
orbital Haar, \(d\bar g\) its quotient Haar and \(d\mu=\lambda\,dg\).
For Bessel functions of the marked type define
\[
 P(A,B)(x)=\int_{U_{<n}\backslash G}
                   \langle A(y),B(yx)\rangle\,d\bar g(y).
\]
The original real vector satisfies
\[
 \begin{gathered}
 d>0,\quad f\ge4000n,\quad
 \|W\|_2^2=d_I,\quad \|F\|_2\le\sqrt d_I,\quad
 \|F-W\|_2\le b^{-r^3f}\sqrt d_I,\\
 \|P(W,W)\|_{L^2(dg)}^2\le d_I^2/d,\qquad
 \lambda=\frac{\operatorname{vol}U(r)}{\operatorname{vol}U(k)},
                  \qquad d\Theta\le b^{4r^2},\\
 d\operatorname{vol}_{dg}\{x:\|x\|\le Y\}
                     \le Y^{9r^2}b^{99r^2}\quad(Y\ge1).
 \end{gathered}
\]
The Haar comparison is proved in
Section~\ref{sec:real-frame-haar}, and the parameter calculation in
Section~\ref{sec:real-marked-filling} gives \(f\ge4000n\).
For empty heads, the two pivot correlations with weight \(1\)
give \(\lambda^2|P(F,F)(x)|^2\), with head density one.
By Cauchy--Schwarz and the isometry of right translation,
\[
 |P(F,F)(x)-P(W,W)(x)|
             \le\|F-W\|_2(\|F\|_2+\|W\|_2)\le2d_I b^{-r^3f}.
\]
Set \(t_*=b^{6r}\), \(T=t_*R_b^{11n}\), and take the
position ball \(\mathcal B_*\) of entry radius \(T^{99n}\).
On it \(\|x\|\le(1+r^2)T^{99n}\le R_b^2T^{99n}
\le b^{700nr}\), since \(R_b\le b^{7n}\) and
\(14n+7623 n^3+594nr\le700nr\).
The squared \(L^2(dg)\) error on the ball is therefore at most
\[
 \frac{d_I^2}{d}\,4b^{-2r^3f+6300nr^3+99r^2}
                              \le b^{-24}\frac{d_I^2}{d}.
\]
As \(C_F\lambda^3=d_I^{-2}\), the \(L^2\) triangle
inequality bounds the normalized mass on the ball
by \((1+b^{-12})^2/d\).

On the complement, Section~\ref{sec:real-depth-shells}
gives, at each active point, some \(0\le a<\varrho\) with
\(D_a\ge T^2/\pi\ge t_*^2\).
The deep pivot estimate with \(\varepsilon=t_*^{-2}\)
applies to
\(f=\mathbf1_{\mathcal B_*^c}\mathcal M_0\) with
\(t=t_*\) and \(L=R_b\). The empty heads have density one.
The absolute contribution is at most \(C_F\int f\,d\mu\),
which is bounded by \eqref{eq:real-shell-total} since
\(d_I\ge1\). It is therefore at most
\[
          \Theta R_b^{10^9n^4+24k}t_*^{10^8n^4-s}\le b^{-12}/d.
\]
Indeed \(k=s+3n+6,\ r=s+5n+5,\ s\ge10^{10}n^4\)
and \(n\ge10^8\) give \(r\le(11/10)s\), \(k\le r\) and
\[
 4r^2+7n(10^9n^4+24k)+6r\cdot10^8n^4+12\le6rs.
\]
Here \(4r^2\le(22/5)rs\), both \(7\cdot10^9n^5\) and
\(168nk\) are at most \(rs/10\), and the penultimate
term is at most \((3/50)rs\).
Thus the normalized form at the bottom satisfies
\[
                 |J_0|\le\frac{(1+b^{-12})^2+b^{-12}}d
                             \le\frac{1+b^{-10}}d .
\]

\subsection{Descent through a common entry}
\label{sec:real-common-descent}

\sectionopening{In this subsection, we relate consecutive pairings when the two vectors at the current
isotropic entry coincide. Section~\ref{sec:real-shell-sum} bounds the
other Fourier terms, while Section~\ref{sec:real-terminal-gram}
supplies the terminal positive form.}

For \(a\le\varrho\), let \(p,q\) have length \(a\), and
use the kernels \(K_1,K_2\) of
Section~\ref{sec:real-weighted-products} with twist
\(w_q^{-1}w_p\). Write \(\mathcal I_a(p,q;\omega)\) for
the integral against \(d\mu(x)dM_a(g)\), with factor
\(\mathcal D_a(p,q)\), of
\[
 \iint \omega(\sigma\tau^{-1})\,
 C_{a+1}^{K_1}(\sigma g,\sigma gx)\,
 \overline{C_{a+1}^{K_2}(\tau w_p^{-1}g,\tau w_p^{-1}gx)}
 \,d\theta_a(\tau)d\theta_a(\sigma).
\]
This is absolutely convergent for measurable \(|\omega|\le1\),
by integrating the ordinary majorant at \(t=1\) in
Section~\ref{sec:real-shell-sum}. For weight \(1\) the
two pivot integrals separate into \(C_a^{K_1}\) and
\(\overline{C_a^{K_2}}\) at their respective starting points.

Set \(Z_a(s)=h(f_a,s f_a)\). Let \(v(c)=w_a(c)\) for
\(a<\varrho\) and \(v(c)=a(c)\) of
Section~\ref{sec:real-terminal-gram} at \(a=\varrho\).
The law \(\theta_a\) is the pushforward by
\((c,\nu)\mapsto v(c)^{-1}\nu\) of
\(\rho_a(c)\,dc\,d\zeta_a(\nu)\), where
\[
 \begin{array}{ll}
 \rho_a(c)=|c|^{2d_a},\quad \zeta_a=\eta_a,
       & a<\varrho,\\[2pt]
 \rho_\varrho(c)=\dfrac{2\pi^k}{(k-1)!}(|c|^2-1)_+^{k-1},
       \quad \zeta_\varrho=\theta_n, & a=\varrho .
 \end{array}
\]
These are the lower chart and top sphere densities in
Section~\ref{sec:real-head-density}. Both \(\zeta_a\) are
carried by \(R_{a+1}\cap G_a\), the stabilizer of \(f_a\)
in \(G_a\). The entry \(Z_a(v(c))=c\) wherever the
density is nonzero, except possibly at \(c=0\), a null set.

Let \(\omega=\phi\circ Z_a\) with \(|\phi|\le1\).
For fixed \(x,g,\sigma\), the weighted product in the
double integral is unchanged under left multiplication
of \(\tau\) by the stabilizer of \(f_a\). The entry is
unchanged because that stabilizer fixes \(f_a\), and the
complex tail correlation is unchanged by the stabilizer
invariance of Section~\ref{sec:real-weighted-products}.
Thus the integral in \(\tau\) depends only on
\(\tau^{-1}f_a\). Right multiplication of \(\tau\) by
\(\sigma\) sends the orbit point to \(\sigma^{-1}\tau^{-1}f_a\),
which preserves the norm-fiber measure.

This applies to the product and its absolute value.
We may consequently substitute
\(\tau=v(c)^{-1}\nu\sigma\) with the above chart law.
For \(g'=\nu\sigma g\), the entry is
\[
 Z_a(\sigma\tau^{-1})=h(f_a,\nu^{-1}v(c)f_a)
        =h(\nu f_a,v(c)f_a)=h(f_a,v(c)f_a)=c .
\]
At the last step the \(z\)-coordinate of \(a(c)z\) is
\(-c\) and \(h(z,z)=-1\), giving the same sign.
The first tail at \(\sigma g\)
equals that at \(g'\), by the stabilizer invariance.
The other starting point becomes
\[
            \tau w_p^{-1}g
                    =v(c)^{-1}w_p^{-1}g',
\]
since \(w_p\) commutes with \(G_a\). The same relation holds
with \(gx,g'x\) in the second variable. The variable \(g'\) now has measure \(\zeta_a*\theta_a*M_a\).
The absolute integrability just proved transfers through
this substitution, so Fubini applies also to the new
integral in \(c\).

For \(a<\varrho\), append the common entry \(c\ne0\)
to both heads, writing \(p_c,q_c\). Their new Weyl
elements are \(w_pv(c),w_qv(c)\), so the twist is
unchanged. The next lower measure is
\(M_{a+1}=\eta_a*\theta_a*M_a\), by rearranging the
lower Heisenberg and floor products using the same
conjugation invariance. Also
\(\mathcal D_{a+1}(p_c,q_c)=\mathcal D_a(p,q)|c|^{2d_a}\).
Thus the new inner integral is the next form with weight
\(1\), by separation of its pivots. We obtain
\[
 \int_{\mathbb C}\phi(c)\mathcal I_{a+1}(p_c,q_c;1)\,dc
                       =\mathcal I_a(p,q;\phi\circ Z_a).
\]
The values assigned to the appended head at \(c=0\) do
not affect this statement.

At \(a=\varrho\), \(\theta_n*\theta_\varrho*M_\varrho=d\mu\)
by the full floor decomposition, since the last two
Heisenberg measures are trivial. The compact tail average
is the probability average on \(H\).
The coefficient and integrand comparison in
Section~\ref{sec:real-head-density} now identifies the new integral, after multiplication by \(C_F\), with
\(J_n(p_c,q_c)\). Hence
\[
 \int_{\mathbb C}\phi(c)J_n(p_c,q_c)\,dc
                    =C_F\mathcal I_\varrho(p,q;\phi\circ Z_\varrho).
\]
In particular its absolute convergence follows from the
ordinary majorant, including at zero frequency.

Define \(J_a(p,q)=C_F\mathcal I_a(p,q;1)\) for
\(a\le\varrho\), with \(J_n\) the terminal Gram form.
The preceding identities show that
\[
 \int_{\mathbb C}\psi(\xi c) J_{a+1}(p_c,q_c)\,dc
             = C_F\mathcal I_a(p,q;\psi(\xi Z_a)),\qquad a<n .
\]
At \(\xi=0\) this integral equals \(J_a(p,q)\). At
\(\xi\ne0\), the character case of \eqref{eq:real-frequency-final}
bounds \(d_I\) times its modulus, including at \(a=\varrho\).
At unequal last entries with \(a<\varrho\), the constant-weight case
bounds \(d_I|J_{a+1}|\) at \(\xi=p_a^{-1}-q_a^{-1}\), with the weights
of the extended heads. Since \(d_I\ge1\), the same right sides bound
the respective moduli in Section~\ref{sec:adelic-nonzero-frequencies}.
The terminal form is continuous and positive semidefinite
on fixed last-entry lists, by
Section~\ref{sec:real-terminal-gram}. The remaining
bottom norm estimate is supplied by
Section~\ref{sec:real-bottom-mass} when its formal-degree and Haar bounds hold.

\subsection{The reproducing coefficient and the norm-ball bound}
\label{sec:real-reproducing-coefficient}

\sectionopening{In this subsection, we use Schur orthogonality to express the full coefficient norm in
terms of the formal degree. The same normalization gives a bound for
the volumes used in the truncation argument of
Section~\ref{sec:real-cut-error}.}

Suppose the marked full vector \(W\) is reproduced on the
right by \(e(g)=d\,\overline{c(g)}\), where
\(c(g)=\langle v,\pi(g)v\rangle\) is the coefficient of a
unit vector in the real discrete series, \(c\in L^1(dg)\),
and \(d\int|c|^2\,dg=1\). Let \(U=U_{<n}\), let \(I\) be the
compact value space, and write \(\chi_U\) for the unitary character
of \(U\) in the Bessel transformation law. Use the space of measurable
functions \(B:G\to I\) satisfying
\[
 B(uy)=\chi_U(u)B(y),\qquad
 \|B\|_2^2=\int_{U\backslash G}\|B(y)\|^2\,d\bar g(y)<\infty ,
\]
modulo equality almost everywhere. Inner products of two such
functions descend to \(U\backslash G\), since \(|\chi_U|=1\).
Right invariance of \(d\bar g\) makes \(R(g)B(y)=B(yg)\) unitary.
Set \(\mathcal P=\int_G e(g)R(g)\,dg\).
Then \(\mathcal P^*=\mathcal P\) by inversion and
\(\mathcal P W=W\) by reproduction.
Schur orthogonality gives
\[
 \int e(a)e(x^{-1}a^{-1}t)\,da
   =d^2\int\overline{c(a)}\,c(t^{-1}ax)\,da
   =c(x)e(t).
\]
Indeed the second coefficient in that pairing has vectors
\(\pi(t)v,\pi(x)v\). The two \(L^1\) kernels justify
the operator multiplication, so \(\mathcal P R(x)\mathcal P
=c(x)\mathcal P\). Consequently \(P(W,W)(x)=d_I c(x)\)
in the notation of Section~\ref{sec:real-bottom-mass}.
Its squared norm is \(d_I^2/d\).

For the norm-ball estimate it suffices to have
\(|c(g)|\ge1/2\) on \(\|g-1\|\le\delta=(200\beta^5)^{-1}\),
where \(1\le\beta\le b^4\) bounds \(r\), and \(b\ge2000\).
Here is a sufficient representation-theoretic condition
for this near-identity bound. In trace-form normalization
let the full and compact Casimirs act on \(v\) by \(c_G,c_K\),
with \(|c_G|,c_K\le r\beta^2\). For a real orthonormal
basis \(X_i\) of the compact and noncompact summands in
the Hilbert--Schmidt metric, the full Casimir is
\(\sum_{\mathfrak p}X_i^2-\sum_{\mathfrak k}X_i^2\)
and the compact one is \(-\sum_{\mathfrak k}X_i^2\).

Skew-adjointness gives
\[
 \sum_i\|d\pi(X_i)v\|^2=2c_K-c_G\le3r\beta^2.
\]
For the lowest compact type use the Casimir eigenvalue formulas
\(\|\lambda\|^2-\|\rho\|^2\) and
\(\|\mu+\rho_K\|^2-\|\rho_K\|^2\) when each coordinate of
\(\lambda,\rho,\mu+\rho_K,\rho_K\) is bounded by \(\beta\).
Here \(\mu=\lambda+\rho-2\rho_K\) by the lowest-type
formula \cite[Theorem 8.5]{AS}. For the unitary group one
applies that theorem on the derived group, retaining the
central character on the compact center in both Casimirs.
By Cauchy--Schwarz and \(\|X\|_{\rm HS}\le\sqrt r\|X\|\),
\(\|d\pi(X)v\|\le\sqrt3\,r\beta\|X\|\).
For \(\|g-1\|\le\delta\), the logarithm \(X=\log g\)
belongs to the Lie algebra, since the form adjoint sends
\(g\) to \(g^{-1}\) and the logarithm to \(-X\).
The power series gives \(\|X\|\le2\|g-1\|\).
Integrating the coefficient derivative along \(\exp(tX)\)
gives \(|c(g)-1|\le2\sqrt3\,r\beta\delta\le1/2\).

The unitary norm ball of radius \(Y\ge1\) can be covered
by translates of the identity ball of radius \(\delta\)
using at most \((600\beta^5Y^2)^{2r^2}\) centers.
In fact choose a maximal \(\delta/Y\)-separated set
in the group ball. Disjoint ambient matrix balls of
radius \(\delta/(2Y)\) fit in the ambient ball of
radius \(Y+\delta/(2Y)\). Volume comparison in real
dimension \(2r^2\) gives the stated count. Each group
point \(g\) is within \(\delta/Y\) of some center \(h\),
so \(\|g h^{-1}-1\|\le\delta\), since
\(\|h^{-1}\|=\|h\|\le Y\).
The identity ball has \(dg\)-mass at most \(4/d\) by
integrating \(|c|^2\). Right Haar invariance now gives
\[
 d\operatorname{vol}_{dg}\{g:\|g\|\le Y\}
       \le4(600\beta^5Y^2)^{2r^2}
       \le b^{99r^2}Y^{9r^2}.
\]
This uses the original \(dg\) throughout and gives
the ball bound of Section~\ref{sec:real-bottom-mass}.

\subsection{Error from truncating the orbital integrals}
\label{sec:real-cut-error}

\sectionopening{In this subsection, we estimate the norm of the part removed from the full real vector.
The decay of Section~\ref{sec:real-coefficient-decay} and the volume
estimate of Section~\ref{sec:real-reproducing-coefficient} bound its
contribution to the orbital pairing.}

The same packing argument gives the stronger bound
\(d\operatorname{vol}_{dg}\{\|g\|\le Y\}\le b^{42r^2+1}Y^{4r^2}\).
For \(M_*=9r^2\) define \(\phi(g)=(2/\|g\|)^{M_*}\).
Since \(\|g\|\ge1\), integration of the sublevel volumes
against \(M_*Y^{-M_*-1}dY\) yields
\[
               d\,16^{M_*}\int_G\phi\,dg\le b^{99r^2}.
\]
Indeed \(M_*/(M_*-4r^2)\le2\), and the extra powers
\(2^{M_*}16^{M_*}\) contribute at most \(b^{2M_*}\).

Write \(U=U_{<n}\) and \(S=UH=R_n\).
Use the Bessel graph of the projection \(S\to H\), and
write its elements as \(s=hu\) in the first coordinate.
Its Haar \(ds\) is the product of the original \(du\) and
probability Haar on \(H\). Conjugation by \(H\) preserves
\(du\), so this product is right invariant. The graph is
closed, since \(S\) is a closed flag subgroup and the
projection to the compact factor is continuous. We use the
operator norm in the original unitary basis with prescribed signs, which is
unchanged by transport to the chosen coordinates.

For a point \(x_0\), let \(B_{x_0}\) be the graph set
\(\|x_0^{-1}s x_0-1\|\le1\), with mass \(V_{x_0}\).
This is compact because the first coordinate ranges over
a compact subset of \(G\) and the other coordinate is in
the compact group \(H\). It contains a neighborhood of
the identity, so \(0<V_{x_0}<\infty\).
Put \(\Phi(y)=\int_S\phi(x_0^{-1}s y)\,ds\).
To bound this function, take a maximal \(1/Y\)-separated
set of matrices \(a_i=x_0^{-1}s_i y\) of norm at most \(Y\).

Ambient packing gives at most \(3^{2r^2}Y^{4r^2}\) centers
for \(Y\ge1\). If \(a=x_0^{-1}s y\) is within \(1/Y\)
of \(a_i\), then
\[
 \|x_0^{-1}s s_i^{-1}x_0-1\|
                =\|(a-a_i)a_i^{-1}\|\le1.
\]
Thus each piece is contained in \(B_{x_0}s_i\), of
mass \(V_{x_0}\) by right invariance. Integrating the
sublevel estimate against \(2^{M_*}M_*Y^{-M_*-1}\,dY\)
gives \(\Phi(y)\le16^{M_*}V_{x_0}\).
For any integrable function \(\gamma\) on \(G\), the
original quotient disintegration gives
\[
 \int_{U\backslash G}\int_S\gamma(s y)\,ds\,d\bar g(y)
                                   =\int_G\gamma(g)\,dg.
\]
Indeed write \(s=hu\), unfold \(du\,d\bar g\) for each
\(h\), and apply left Haar invariance. The same proof
applies to nonnegative functions. With left translation
by \(x_0^{-1}\) it gives \(\int\Phi\,d\bar g=\int\phi\,dg\).

For \(s=hu\), let \(\sigma(u)\) be the simple-root sum in
the real chart of Section~\ref{sec:period-real-point}, and put
\[
 \chi_U(u)=\exp\bigl(\sigma(u)-\overline{\sigma(u)}\bigr),\qquad
 \sigma_S(hu)=\chi_U(u)\pi_H(h).
\]
The first superdiagonal entries of the unitriangular flag action
add under multiplication. The compact group \(H\) fixes the ordered
flag vectors, so conjugation by \(H\) preserves \(\chi_U\).
Thus \(\sigma_S\) is a unitary representation of \(S\).
For the unit highest vector \(v_0\) of the compact type, set
\[
 A(y)=\int_S c(x_0^{-1}s y)\sigma_S(s)^{-1}v_0\,ds .
\]
The large-gap coefficient bounds used here are
\(|c(g)|\le\phi(g)\) and
\(|c(g)|\le(2/\|g\|)^{M_*+3r^3f}\), as proved in
Section~\ref{sec:real-coefficient-decay} for the prescribed
lowest compact type and parameter gap.
The group-volume bound above used only square integrability of the
discrete series and the estimate near the identity. Since
\(|c|\le\phi\) and \(\int_G\phi\,dg<\infty\), we have \(c\in L^1(G,dg)\)
before applying the reproducing convolution. The same majorant gives
absolute integrability in the graph variable and \(|A|\le\Phi\). In particular \(A\) is
bounded, and its norm belongs to \(L^1\cap L^2\) on
\(U\backslash G\). It is continuous on \(G\): for \(y=y_0 a\) with \(a\)
in a compact neighborhood of \(1\), the norm bound
is dominated by \(\|a^{-1}\|^{M_*}\phi(x_0^{-1}s y_0)\).
The substitution \(s\mapsto s t^{-1}\) gives
\(A(ty)=\sigma_S(t)A(y)\). Also
\[
             \int_G e(a)A(ya)\,da=A(y).
\]
Indeed Schur orthogonality gives
\(\int e(a)c(g a)\,da=c(g)\). The graph integral
commutes with this convolution by the bound
\(\|e\|_1\,16^{M_*}V_{x_0}\) on the absolute double integral.

The period at \(x_0\) is exactly \(d\|A\|_2^2\).
To check the constant, unfold the integrable function
\(d\,\overline{c(x_0^{-1}g)}\langle v_0,A(g)\rangle\).
At \(g=sy\), covariance and unitarity make it
\[
 d\,\big\langle c(x_0^{-1}s y)\sigma_S(s)^{-1}v_0,A(y)\big\rangle.
\]
Its graph integral is \(d\|A(y)\|^2\).
On the full group, substitute \(g=x_0 a\) and use the
reproducing identity. The integral is
\(\langle v_0,A(x_0)\rangle\), which on expanding \(A\)
is the stationary period on this same graph and Haar.

The quantitative stationary bound is supplied by
Section~\ref{sec:real-stationary-point} under its marked
weight and gap conditions. It gives a point \(x_0\) for which
\[
 \ell(x_0)\le b^{5n},\qquad
 V_{x_0}\le b^{60(r+k)^2}|\langle v_0,A(x_0)\rangle|,
 \qquad \ell(y)=\inf_{s\in S}(\|s y\|+1).
\]
Then \(A\ne0\) by the positive mass of the graph ball.
Take the positive scalar \(c_0=\sqrt{d_I}/\|A\|_2\) and put
\(W=c_0A\), so \(\|W\|_2^2=d_I\).
The length is left \(S\)-invariant and satisfies
\(\ell(x_0 g)\le\ell(x_0)\|g\|\), since \(\|g\|\ge1\).
For \(g=x_0^{-1}s y\) this gives
\(\ell(y)/b^{6n}\le\|g\|/2\).

If \(H(y)=\max(1,\ell(y)/b^{6n})>1\), the second
coefficient estimate absorbs \(H(y)^{3r^3f}\).
When \(H(y)=1\), use the first estimate. In either
case \(H(y)^{3r^3f}|W(y)|\le |c_0|\Phi(y)\).
With \(w=|c_0|\Phi\), covering, unfolding and the period bound
give \((\sup w)\int w\,d\bar g\le b^{400r^2}d_I\),
since \(60(r+k)^2+99r^2\le400r^2\).
\(\ell\) is continuous by its right-translation norm
inequality and the same inequality for the inverse.
The scalar cutoff \(\chi=\max(0,\min(1,2-2\ell/R_b))\)
is one on \(\ell(y)\le R_b/2\). If \(\chi(y)>0\) there
is \(s=hu\) with \(\|s y\|<R_b\), hence \(\|uy\|<R_b\)
because \(H\) is Euclidean unitary.

Put \(F=\chi W\). Since \(U\) is closed and
\(K_b=\{g\in G:\|g\|\le R_b\}\) is compact, \(UK_b\) is closed.
Thus \(\operatorname{supp}F\subseteq UK_b\). On the support of \(F-W\)
\(H(y)\ge b\) for \(R_b=b^{6n+2}\) and \(b\ge2\).
Thus
\[
 \|F-W\|_2^2\le b^{-6r^3f}\int w^2\,d\bar g
              \le b^{400r^2-6r^3f}d_I
              \le b^{-2r^3f}d_I
\]
in the marked range \(r\ge100,\ f\ge1\).
The stationary-period and coefficient decay bounds in this
argument concern the same \(x_0,A\) as the reproducing vector.

\subsection{The formal-degree factor}
\label{sec:real-formal-degree-factor}

\sectionopening{In this subsection, we compare the formal degree in the orbital Haar measure with the
compact normalization of the Weyl dimension formula. The resulting
factor enters the initial norm calculation of
Section~\ref{sec:real-bottom-mass}.}

In the Cayley normalization, the density at the identity
of \(U(J)\) in the skew-Hermitian coordinates \(S=JX\)
of its Lie algebra is \(1/\operatorname{vol}U(r)\).
The corresponding density on the compact dual is the
same. In a unitary basis where \(J\) is diagonal, the Cartan
decomposition keeps the two diagonal skew-Hermitian blocks
and sends the off-diagonal noncompact part \(X_{\mathfrak p}\)
to \(iX_{\mathfrak p}\). In \(S\)-coordinates this change
has real determinant of absolute value one, since it
multiplies the independent complex off-diagonal entries
by a unit complex scalar.

For signature \((p,q)\), assign probability Haar to
\(K=U(p)\times U(q)\). Probability Haar on \(U(r)\) then induces
mass one on the complex Grassmannian \(U(r)/K\), the compact dual
of \(U(p,q)/K\). With the tangent measures identified above, these
are the two measure normalizations in the Harish--Chandra degree
formula \cite[(3.15) and Theorem~8.1]{AS}.
The compact central factor can be given probability Haar
on both sides and the product measures pushed through the
common finite central quotient. A unitary central character
has modulus one and contributes no factor to the coefficient
norm. This extends the formula from the derived group to
the unitary group in the given normalization.

For a regular parameter \(\lambda_1,\ldots,\lambda_r\),
the type \(A_{r-1}\) root products give
\[
          d=\frac{\prod_{i<j}|\lambda_i-\lambda_j|}
                        {\prod_{i=0}^{r-1}i!}.
\]
In fact the product of the positive-root differences at
\(\rho\) is \(\prod_{j=2}^r (j-1)!\), by grouping the
factors \(j-i\) at fixed \(j\).
For the compact volume in these same coordinates, project
\(U(l)\) to its last column on the unit sphere in \(\mathbb C^l\).
At the identity the differential is \(S\mapsto Se_l\). Its kernel
has the skew coordinates of \(U(l-1)\), and its remaining coordinates
are the \(l-1\) complex entries and the imaginary diagonal entry of
that column. They give the Euclidean tangent density of the sphere.
By invariance this identifies the quotient measure everywhere with
surface measure. Polar integration of the Gaussian therefore gives
\[
 \frac{\operatorname{vol}U(l)}{\operatorname{vol}U(l-1)}
   =\operatorname{area}(S^{2l-1})=\frac{2\pi^l}{(l-1)!},
 \qquad \operatorname{vol}U(0)=1 .
\]
Set \(t=r-k=2\varrho+1\) and
\(\Theta=\pi^{tk}\operatorname{vol}U(k)/\operatorname{vol}U(r)\)
as in \eqref{eq:real-shell-total}. Consequently
\[
 d\Theta=
 \frac{\prod_{i<j}|\lambda_i-\lambda_j|}
              {2^t\pi^{t(t+1)/2}\prod_{i=0}^{k-1}i!}.
\]
The factorials with indices at least \(k\) cancel,
and the exponent of \(\pi\) comes from
\(\sum_{i=k}^{r-1}(i+1)-tk=t(t+1)/2\).
Thus \(|2\lambda_i|\le b^4\) on the parameter
implies \(d\Theta\le b^{2r(r-1)}\le b^{4r^2}\),
as used in Section~\ref{sec:real-bottom-mass}.

\subsection{Haar measure in the adapted real basis}
\label{sec:real-frame-haar}

\sectionopening{In this subsection, we identify the real Haar measure obtained by successive isotropic
quotients with the group measure used for discrete series. This gives
the conversion needed in Section~\ref{sec:real-bottom-mass} and
matches the finite convention of Section~\ref{sec:compact-floor-haar}.}

Use the basis ordered by the marked pairs, then \(z\), then
the \(k\) positive coordinates. Its Gram matrix \(J\) has
the hyperbolic pair blocks and the diagonal blocks \(-1,I_k\).
Let \(d\mu\) be the real floor Haar measure, with the terminal
stabilizer \(U(k)\) of mass one. Then
\[
 d\mu=\frac{\operatorname{vol}U(r)}
                 {\operatorname{vol}U(k)}\,dg.
\]

For a matrix \(Y\) of independent columns, put
\(\Gamma(Y)=Y^*JY\). Use Lebesgue measure on the complex
entries of \(Y\), and on the Gram entries use the real
diagonals and the real and imaginary parts of the upper
off-diagonals. The map \(\Gamma\) is a submersion since
\(Y^*J\dot Y\) can be prescribed. With an initial segment \(Y_0\)
fixed, the differential in the new columns surjects onto
the cross block and the new diagonal block by the same
linear solve with \(Y^*J\).

Thus local submersion coordinates
disintegrate Lebesgue measure over these blocks in order.
In fact the coordinate Jacobian is block triangular, with
the old Gram coordinates depending only on \(Y_0\).
Consequently the full fiber measure is obtained by the
successive conditional fiber integrations at the prescribed
Gram entries. For an initial segment of the form \(gY_0\) with
\(g\in U(J)\) and \(Y_0\) marked, the conditional measure
is transported by \(g\). Both ambient Lebesgue measure and
all the Gram entries are preserved, since \(|\det g|=1\).

For the full square Gram fiber at \(J\), its density at the
identity is computed by
\[
 \dot Y=J(S+T/2),\qquad \dot\Gamma=T,\qquad S^*=-S,\quad T^*=T.
\]
Left multiplication by \(J\) preserves Lebesgue measure.
Each diagonal contributes \(1/2\). For an off-diagonal
pair the complex map from \((S_{ij},T_{ij})\) to
\((S_{ij}+T_{ij}/2,-S_{ij}+T_{ij}/2)\) has determinant one.
Conjugating the second image preserves real volume.
The fiber density is therefore \(2^{-r}\) in the
\(S\)-coordinates. The full fiber is left invariant, so
the Cayley normalization gives its measure as
\(2^{-r}\operatorname{vol}U(r)\,dg\).

Inversion of the floor product gives, in order, the factors
\(\theta_i^{\rm inv},\eta_i\) for each pair, then
\(\theta_\varrho^{\rm inv}\) for \(z\), and finally
probability Haar on \(U(k)\). Here \(\theta^{\rm inv}\)
denotes the image under inversion. Every new factor fixes
the earlier marked columns. Fixing the cross products with
the earlier pairs sets their opposite coordinates to zero,
with Jacobian one. When adding \(e_i\) or \(z\), the chart
of Section~\ref{sec:compact-floor-haar} thus disintegrates
in the remaining space.

In its hyperbolic pivot coordinates
\((t,tc,v)\), the ambient Jacobian is \(|t|^2\) and
\[
 h((t,tc,v),(t,tc,v))=2|t|^2\Re c+h(v,v).
\]
The change from \(\Re c\) to the real Gram entry gives
\(1/(2|t|^2)\). The top hyperbolic change of basis has
determinant of modulus one, since both Gram determinants
on the plane are \(-1\). Thus half the marked quadric measure
is the conditional fiber measure on its pivot chart.
In both pivot charts choose the solved positive block disjoint
from the hyperbolic pair. The coordinate \(t\) is then free in
the sphere description of Section~\ref{sec:real-floor-plancherel},
so \(t=0\) is null on the prescribed norm fiber, including norm zero.
The isotropic origin cannot occur in an independent frame.

For the dual column the additional cross product with
\(e_i\) fixes the coefficient of \(e_i^*\) to one.
Write the column as \(e_i^*+v+(\alpha+i\beta)e_i\).
Its norm is \(2\alpha+h(v,v)\), so the fiber law at
zero has density \(dv\,d\beta/2\). This is half the
Heisenberg measure on that column.

After the \(2\varrho+1\) columns have been inserted, their
complement has Gram matrix \(I_k\) in the chosen coordinates.
The cross products with the initial segment again give a coordinate
map of determinant of modulus one. The calculation for the
full Gram fiber, now with \(J=I_k\), gives the terminal
conditional measure \(2^{-k}\operatorname{vol}U(k)\)
times the compact probability Haar. The pivot charts have full
conditional measure. The \(2\varrho+1\) factors of \(1/2\) and the
terminal factor of \(2^{-k}\) give
\[
 2^{-r}\operatorname{vol}U(k)\,d\mu^{\rm inv}
 =2^{-r}\operatorname{vol}U(r)\,dg .
\]
The square-column map sends a group element to its matrix in the
chosen basis. At each step the norm-fibre measure is invariant under
the remaining unitary group, since the group preserves the norm map
and ambient Lebesgue measure. Changing the orbit representative in
right translation changes the inner integral by a stabilizer
translation. Induction from probability Haar on \(U(k)\), as in
Section~\ref{sec:compact-floor-haar}, proves right invariance of
\(d\mu\). Since \(G\) is unimodular as verified below, the
displayed identity gives \(d\mu=\lambda\,dg\) with \(0<\lambda<\infty\).

To compare the quotient measures, order the Heisenberg factors by
increasing \(a\). The factor with parameters \((v,\beta)\) fixes the
earlier dual columns and sends \(e_a^*\) to
\[
 e_a^*+v+\bigl(i\beta-h(v,v)/2\bigr)e_a .
\]
The product of earlier factors only adds earlier isotropic vectors
to this column. Its coordinates in the remaining space and its
imaginary \(e_a\)-coordinate are therefore \((v,\beta)\).
Moreover \(u^{-1}=Ju^*J\) identifies these dual-column coordinates
of \(u^{-1}\) with the free entries of \(u\) up to permutation,
signs and conjugation. All have real Jacobian of absolute value one.
Thus the product of the Heisenberg Haar measures is the original
unipotent Haar, since inversion preserves Haar on a unipotent group.
Dividing the group measures by this common Haar gives
\(dQ=\lambda\,d\bar g\) on \(U_{<n}\backslash G\).

The adjoint map \(S\mapsto g^{-*}Sg^{-1}\) has real determinant
of absolute value \(|\det g|^{-2r}=1\). Thus \(G\) is unimodular,
and inversion preserves both group measures. Thus
\(\lambda=\operatorname{vol}U(r)/\operatorname{vol}U(k)\) and the
coefficient of the initial squared correlation is
\(C_F\lambda^3=d_I^{-2}\) by Section~\ref{sec:real-head-density}.

\subsection{Decay of the lowest compact type coefficient}
\label{sec:real-coefficient-decay}

\sectionopening{In this subsection, we bound the lowest compact type coefficient using its Harish--Chandra
parameter. The bound is used away from compact sets in
Section~\ref{sec:real-cut-error} and in the tail of the
stationary-phase estimate of Section~\ref{sec:real-stationary-phase}.}

Work in the unitary basis with prescribed signs \(J=\operatorname{diag}(\varepsilon_i)\).
Write \(\lambda_1>\cdots>\lambda_r\) for the Harish--Chandra
parameter, \(\rho_i=(r+1-2i)/2\), and \(a_i=\lambda_i+\rho_i\),
which are integers. For \(0\le c_*\le h\) integral, where
\(|\lambda_i-\lambda_j|\ge h\) for opposite signs, we prove
\[
 |c(g)|\le \min\{1,(2/\|g\|)^{c_*}\}
\]
for a coefficient of unit vectors in the lowest compact type.

For a matrix \(Z\), let \(D_I(Z)\) be the principal minor on
\(I\). For a weight \(w\in\mathbb Z^r\) and \(|w_i|\le M\) put
\[
 m_w(Z)=(\det Z)^{-M}
        \prod_{t=-M+1}^{M}D_{\{i:w_i\ge t\}}(Z).
\]
If \(Z\in U(J)\) is positive definite, then
\(Z^{-1}=JZJ\) and \(\det Z=1\). Its block diagonal part
\(D=(Z+Z^{-1})/2\) is positive definite.
For each threshold \(t\), take the partition
\[
 I=\{a_i\ge t\},\qquad B=\{a_i<t\le a_i+c_*\},\qquad
 C=\{a_i+c_*<t\}.
\]
The signs on \(B\) agree since \(\rho_i\) is ordered as
\(\lambda_i\). Thus \(D_B(D)=D_B(Z)\). Fischer's inequality
(the positive Schur complement bound) and complementary
minors give
\[
 D_{I\cup B}(D)
 \le D_I(D)D_B(Z)
 =D_I(D)D_{I\cup C}(Z)
 \le D_I(D)D_I(Z)D_C(Z).
\]
Multiply using a common \(M\) for \(a\) and \(a+c_*\).
The product of \(D_C(Z)\) is \(m_{a+c_*}(Z)\) by
complementary minors. Since \(m_{a+c_*}(W)=m_a(W)(\det W)^{c_*}\),
cancelling \(m_a(D)\) gives
\[
                   (\det D)^{c_*}\le m_a(Z)^2 .
\]

Let \(V\) be the lowest compact type with unit highest vector
\(v\) and orthogonal projection \(E_V\). On the positive
factor \(Z=e^X\) of the polar decomposition, Sun's bottom
layer integral \cite[Theorem~6.3 and (25)--(26)]{SunMC} gives
\[
 E_V\pi(Z)E_V=\dim V\int_K
             m_a(k^{-1}Zk)^{-1} P_{\pi(k)v}\,dk ,
\]
where \(K=U(J)\cap U(r)\), \(dk(K)=1\), and \(P_u\) is the
orthogonal projector onto \(\mathbb C u\).
For the compact-Cartan Borel the inducing character has weight
\(\lambda-\rho\). For this positive system every positive root
\(\alpha=e_i-e_j\), \(i<j\), satisfies
\(\langle(\lambda-\rho)+\rho,\alpha^\vee\rangle
=\lambda_i-\lambda_j>0\), the good-range condition for this Borel. Cohomological induction
from this compact Cartan therefore realizes the discrete series with
parameter \(\lambda\) \cite[\S9, paragraph following Theorem~9.2, and Theorem~9.4]{AdamsVoganDiscrete}. For \(i<j\) of the same sign, put
\(s=\#\{i<h\le j:\varepsilon_h=\varepsilon_i\}\). The compact
weight \(\mu=a-2\rho_K\) is dominant since
\(\mu_i-\mu_j=(\lambda_i-\lambda_j)+(j-i)-2s\ge0\), using
integrality and regularity. The inducing character multiplied by the
determinant character of the
nilradical has weight \((\lambda-\rho)+2\rho=a\), and the
bottom compact weight is
\((\lambda-\rho)+2(\rho-\rho_K)=a-2\rho_K\).
In Sun's formula take the compact argument to be \(1\),
the positive argument to be \(e^{X/2}\), and the compact
integration variable to be \(k^{-1}\).

In the upper triangular times unitary decomposition
\(k^{-1}e^{X/2}=u d k'\), take \(u\) unitriangular and
\(d\) positive diagonal. Sun's map \(H_{\mathfrak b}\) in (7)
reads \(d\) modulo the compact torus. The complexified Cartan
involution is conjugation by \(J\), and real-form conjugation
sends \(g\) to \(J(g^*)^{-1}J\). Hence the factor
\(d\,\overline{\theta(d^{-1})}\) in (25) equals \(d^2\).
Also \(k^{-1}Zk=u d^2u^*\). Trailing principal minors give
\(d_i^2=D_{[1,i-1]}(k^{-1}Zk)/D_{[1,i]}(k^{-1}Zk)\),
using \(Z^{-1}=JZJ\) and complementary minors. The torus
weight therefore gives \(m_a(k^{-1}Zk)^{-1}\).
The positive factor has determinant one, so this use of
the derived group formula preserves the central character.
Schur orthogonality gives \(\dim V\int_K P_{\pi(k)v}\,dk=E_V\).
The scalar \(m_a(k^{-1}Zk)^{-1}\) is positive and at most
\((\det D)^{-c_*/2}\), since \(K\) preserves the determinant
of the block diagonal part.

Thus the same bound holds in
operator norm. The compact factor of \(g\) acts unitarily
on \(V\), so it preserves that bound. Write \(g=D_g+E_g\)
for its equal-sign and opposite-sign blocks. The diagonal
blocks of \(g^*Jg=J\) give \(D_g^*D_g=1+E_g^*E_g\), and
\(|\det D_g|=\det D\) by the polar decomposition. Therefore
\[
 |c(g)|^4\le (1+\|E_g\|_{\mathrm{HS}}^2)^{-c_*},
\]
using \(\det(1+E_g^*E_g)\ge1+\operatorname{tr}(E_g^*E_g)\).

The eigenvalues \(u\) of \(Z\) contribute \((u+u^{-1})/2\)
to \(\det D\), each at least one. If \(\|Z\|>1\), then
\(\|Z\|\) and \(\|Z\|^{-1}\) are distinct eigenvalues and
their two factors give \(\det D\ge(\|Z\|/2)^2\). The same
inequality holds for \(\|Z\|=1\). Since \(\|g\|=\|Z\|\),
this proves the decay claim. In Section~\ref{sec:real-cut-error}
use \(c_*=9r^2\) and \(c_*=9r^2+3r^3f\), both at most
the available gap whenever \(3r^3f\le A\) and
\(h\ge500r^3+A\).

\subsection{The stationary point and its period}
\label{sec:real-stationary-point}

\sectionopening{In this subsection, we construct the stationary point for the original pair of discrete
series. The stationary-phase calculation of
Section~\ref{sec:real-stationary-phase} gives the period lower bound
used to normalize the full vector in
Section~\ref{sec:real-marked-filling}.}

\begin{proposition}[Stationary point and period lower bound]\label{prop:marked-real-period}
Use the marked pair of discrete series with a common zero-weight
positive block, integral weights \(\mu_i\) on the remaining \(2n\)
coordinate lines of signatures \((-1)^i\), and remaining weight \(a\)
in \(H\). Put \(N_0=(r+k)^2\), \(\beta=b^3\) and \(T_0=N_0\log\beta\).
Assume
\[
 B\ge1,\quad -3B\le\mu_{2n-1}<\cdots<\mu_0\le-B,\quad
 a\ge0,\quad 3B+a\le b^2,\quad 8nr\le b
\]
and \(\beta\ge10^{12}\). Assume that all doubled Harish--Chandra parameters
of both representations have absolute value at most \(L'_0\), with
\(r+k+L'_0\le\beta\). For some integer \(A\ge10^{30}T_0^3\), assume
\( |\lambda_i-\lambda_j|\ge500r^3+A\) for every pair of ambient
parameters on coordinate lines of opposite signs. Then there is a
stationary point \(x_0\) for which
\[
 \ell(x_0)\le b^{5n},\qquad
 V_{x_0}\le b^{60N_0}|\langle v_0,A(x_0)\rangle|.
\]
\end{proposition}

\begin{proof}

Let the lowest compact type weights of the original two
representations be zero on a common positive block \(X\).
In the remaining \(2n\) coordinates of \(G\), take integral
weights \(-3B\le\mu_i\le-B\) in strictly decreasing order
at signs \((-1)^i\), \(0\le i<2n\), with \(B\ge1\).
The remaining coordinate in \(H=U(k)\) has weight \(a\ge0\).
Use \(\beta=b^3\), and suppose \(T=3B+a\le b^2\) and
\(8nr\le b\). The following construction takes place in
these two original weight bases.

Put \(P(t)=\prod_i(t-\mu_i)\) and, on the \(2n\) coordinates,
\[
 [F]_i=\frac{F(\mu_i)}{\sqrt{|P'(\mu_i)(\mu_i-a)|}},
 \qquad V_j=[t^j(t-a)]\quad(0\le j\le 2\varrho),
 \qquad I=\sqrt{P(a)}[1].
\]
Extend these vectors by zero on \(X\). For real polynomials
the signed pairing of \([F]\) and \([G]\) is
\(-\sum_i F(\mu_i)G(\mu_i)/(P'(\mu_i)(\mu_i-a))\).
By Lagrange interpolation, \(\sum_i Q(\mu_i)/P'(\mu_i)\)
is the top coefficient of \(Q\) for \(\deg Q\le2n-1\).
It follows that
\[
 h(V_j,V_l)=0\quad(j+l<2\varrho),\qquad
 h(V_j,V_l)=-1\quad(j+l=2\varrho),\qquad h(I,V_j)=0.
\]
Partial fractions of \(1/(P(t)(t-a))\) have residues
summing to zero, with residue \(1/P(a)\) at \(a\).
This gives \(h(I,I)=1\). Let \(i_0\) embed the compact
space by the common coordinates on \(X\) and by \(I\)
at its final coordinate. The embedding is isometric.
The vectors \(V_0,\ldots,V_\varrho\) are independent,
since \(t-a\) is nonzero on the \(2n\) nodes and a
polynomial of degree at most \(\varrho\) vanishing there
is zero. Set
\[
 D_\mu=\operatorname{diag}(0_X,\mu_0,\ldots,\mu_{2n-1}),\qquad
 D_H=\operatorname{diag}(0_X,a).
\]
Then
\[
 D_\mu V_j=V_{j+1}\quad(j<2\varrho),\qquad
 D_\mu i_0=i_0 D_H\bmod\langle V_0\rangle .
\]

Transport the basis with prescribed signs into the original floor space
by its Euclidean unitary change of basis. The perpendicular
complement of \(i_0\mathbb C^k\oplus\mathbb C V_\varrho\)
is nondegenerate. In it let \(A\) have columns
\(V_0,\ldots,V_{\varrho-1}\) and choose \(B_0\) with
\(A^*JB_0=1\). Replacing \(B_0\) by
\(B_0-A(B_0^*JB_0)/2\) gives isotropic duals.
Together with \(i_0,V_\varrho\) the columns give an
isometry \(x_0^{-1}\) from the original basis,
sending \(e_j\) to \(V_j\), \(z\) to \(V_\varrho\), and
the positive block to \(i_0\mathbb C^k\) with its chosen
basis.

To bound the length of this same \(x_0\), use Euclidean
Gram--Schmidt on \((V_0,\ldots,V_\varrho)\), without
rescaling. The resulting \(F_j\) differ from \(V_j\)
by earlier columns, and retain the Gram and the pairings
\(h(F_j,V_{2\varrho-j})=-1\).
As \(|P'(\mu_i)|\ge1\), the coordinate formula gives
\(\|V_j\|\le M_0=\sqrt r\,T^{2n}\) through \(2\varrho\).
Thus \(M_0^{-1}\le\|F_j\|\le M_0\).
For \(j<\varrho\), the vectors \(JF_j/\|F_j\|^2\) are
isotropic duals, with Euclidean norm at most \(M_0\).
The pairs form a \(J\)-invariant Euclidean orthogonal
summand, and \(F_\varrho\) lies in its complement of
signature \((k,1)\).

Write \(F_\varrho=z_++z_-\) in the positive and negative
eigenspaces, with \(s=\|z_+\|\), \(t=\|z_-\|\) and \(t^2-s^2=1\).
For \(s>0\), set \(v=t z_+/s+s z_-/t\). In the Hermitian
form \(h\) of signature \((k,1)\),
\[
 h(v,v)=1,\qquad h(v,F_\varrho)=0,\qquad
 \|v\|^2=s^2+t^2=\|F_\varrho\|^2 .
\]
For \(s=0\), take a Euclidean unit positive vector in that complement. Complete by the remaining
orthonormal positive directions, orthogonal to these
at most \(2n\) exceptional columns.
The new basis matrix \(Y\) is an isometry with
\(\|Y^{-1}\|=\|Y\|\le \sqrt{2n}M_0+1\).
Put \(s_0=x_0Y\), \(A_j=\operatorname{span}(e_i:i<j)\), and
\(A=A_\varrho\) in the original basis. The relations
\(F_j-V_j\in\operatorname{span}(V_i:i<j)\) give
\[
 s_0e_j-e_j\in A_j\quad(0\le j<\varrho),\qquad s_0z-z\in A .
\]
Unitarity preserves \(A^\perp\). The induced isometry on
\(A^\perp/A\) fixes \([z]\) and acts by \(u\oplus1\), with \(u\in U(k)\).
After removing the standard lift of \(u\), the isometry is upper
unitriangular on \(A\) and the identity
on \(A^\perp/A\). Unitarity forces the inverse-adjoint block on the
opposite isotropic quotient. These are the defining conditions
for \(U_{<n}\). Thus \(s_0\in S\), and
\[
 s_0^{-1}x_0=Y^{-1},\qquad
 \ell(x_0)\le1+\|Y^{-1}\|\le8nM_0\le b^{5n}.
\]
The representative \(s_0^{-1}x_0\) is used in the length infimum,
while the measured period is taken at the stationary point \(x_0\).

Return to the basis with prescribed signs, and for a graph element \(s\)
write \(g=x_0^{-1}s_Gx_0\) in that basis, with compact
component \(h=s_H\). Put \(Y_1=g-1\), \(Y_2=h-1\),
\(L=\langle V_0,\ldots,V_{\varrho-1}\rangle\), and let
\(\sigma(s)\) be the sum of first predecessor coefficients
on the original basis. Then \(g-1\) lowers the
transported flag, and on \(L^\perp/L\) the action of \(g\) is
\(h\oplus1\) in the transported \(i_0,V_\varrho\).
Conversely these equations characterize the conjugated
graph, since in the original Witt blocks they give
exactly \(U_{<n}H\) and its compact projection. In
particular the diagonal \(U(X)\) belongs to the transported
graph, with \(\sigma=0\).

Choose a projection \(P_0\) onto \(L\) killing
\(i_0\mathbb C^k\), put \(D_1=D_\mu P_0\), and let
\(D_2=D_\mu-D_1-D_1^\dagger\), with \(\dagger\) the form adjoint.
Since \(D_\mu L\subset L^\perp\), \(D_2\) kills \(L\) and
has image in \(L^\perp\). On \(i_0\mathbb C^k\) it agrees
with \(D_\mu\), since \(D_\mu i_0\mathbb C^k\subset L^\perp\).
On \(L^\perp/L=i_0\mathbb C^k\oplus\mathbb C[V_\varrho]\),
the map induced by \(Y_1\) is \(Y_2\oplus0\).
The compression of \(D_2\) to the first summand is
\(i_0^\dagger D_\mu i_0=D_H\), since \(V_0\perp i_0\mathbb C^k\).
The map \(D_2Y_1\) has zero trace on \(L\) and on the quotient
by \(L^\perp\). Hence
\(\operatorname{tr}(D_2Y_1)=\operatorname{tr}(D_HY_2)\).
On \(L\), the \(j\)-th diagonal entry of \(P_0Y_1D_\mu\) is
the coefficient of \(V_j\) in \(Y_1V_{j+1}\), for
\(0\le j<\varrho\). Their sum is \(\sigma(s)\); when
\(\varrho=0\) it is the empty sum. Applying
this calculation to \(Y_1^\dagger=g^{-1}-1\) gives
\(\operatorname{tr}(D_1^\dagger Y_1)=-\bar\sigma(s)\),
since inversion negates the first predecessor coefficients.
The flag and its dual contribute zero to the unweighted trace.
We obtain
\[
 \operatorname{tr}Y_1=\operatorname{tr}Y_2,\qquad
 \operatorname{tr}(D_\mu Y_1)-\operatorname{tr}(D_HY_2)
                         =\sigma(s)-\bar\sigma(s).
\]

With the unit highest vector \(v_0\) of the compact type,
put \(c_H(h)=\langle v_0,\pi_H(h)v_0\rangle\). The period
integrand for the average of Section~\ref{sec:real-cut-error} is
\(\theta(s)=c(g)\overline{c_H(h)}e^{\bar\sigma(s)-\sigma(s)}\).
All following volumes and integrals use the original \(ds\).
Put \(N_0=(r+k)^2\) and \(Q=(2/\|g\oplus h\|)^{9N_0}\).
Since \(\|h\|=1\), the decay just proved gives \(|\theta|\le Q\)
when the gap is at least \(9N_0\). If the doubled parameters
are bounded by \(L_0'\) with \(r+k+L_0'\le\beta\), the
Casimir calculation of Section~\ref{sec:real-reproducing-coefficient}
on each factor gives \(|\theta|\ge1/4\) on the ball
\(\|g\oplus h-1\|\le\delta=(200\beta^5)^{-1}\).

For the phase estimate put \(T_0=N_0\log\beta\) and
\(\eta_0=10^{-13}/T_0\), and suppose the excess gap
is at least \(A\ge10^{30}T_0^3\). Since \(A\ge18N_0\),
the decay bound also gives \(|\theta|\le Q^2\).
If \(\|E_g\|_{\mathrm{HS}}\ge\eta_0\), the preceding
determinant estimate with \(c_*=A\) gives
\[
 |\theta|\le(1+\eta_0^2)^{-A/4}
           \le\exp(-A\eta_0^2/8)\le e^{-100T_0}.
\]
Section~\ref{sec:real-stationary-phase} proves
\(|\theta|-2\Re\theta\le12e^{-100T_0}\) when
\(\|E_g\|_{\mathrm{HS}}<\eta_0\). Away from that set the
same bound follows from \(|\theta|-2\Re\theta\le3|\theta|\).
Combining it with \(|\theta|-2\Re\theta\le3Q^2\) by
the geometric mean gives
\[
               |\theta|\le 2\Re\theta+6\beta^{-50N_0}Q .
\]
Let \(V_s\) be the mass of the ball of radius
\(\delta\) about \(1\), and \(V\) that of \(\|g\oplus h\|\le\beta+1\).

Both are finite by closedness of the graph and compactness
of the compact factor. Matrix packing as in
Section~\ref{sec:real-reproducing-coefficient} gives
\(V\le\beta^{16N_0}V_s\), since
\(3(\beta+1)^2/\delta\le\beta^8\) for \(\beta\ge10^{12}\).
With radius one, the same packing bounds the mass of
\(\|g\oplus h\|\le Y\) by \(3^{2N_0}Y^{4N_0}V\) for
\(Y\ge1\), since the identity ball lies in the set of mass \(V\).
Layer integration therefore gives
\[
 \int Q\,ds\le
 3^{2N_0}2^{9N_0}V\int_1^\infty9N_0Y^{-5N_0-1}\,dY
 =\tfrac95\,3^{2N_0}2^{9N_0}V\le16^{9N_0}V .
\] Hence
\[
 V\le8\beta^{16N_0}\left|\int\theta\,ds\right|
                +24\beta^{-34N_0}16^{9N_0}V.
\]
The last coefficient is less than \(1/2\).
Since \(V_{x_0}\le V\) and \(16\beta^{16N_0}\le\beta^{20N_0}\),
this yields
\(V_{x_0}\le b^{60N_0}|\langle v_0,A(x_0)\rangle|\).
This proves the quantitative period bound at the constructed
point for these weights and gaps.
\end{proof}

\subsection{The phase on the common compact block}
\label{sec:real-stationary-phase}

\sectionopening{In this subsection, we expand the phase near the stationary point of
Section~\ref{sec:real-stationary-point}. We compare the phase-corrected
coefficient with a positive Gaussian near the common compact block.
Together with the decay in Section~\ref{sec:real-coefficient-decay}, this
bounds the integral on the original graph Haar measure.}

Use the stationary graph and \(T_0,\eta_0\) of
Section~\ref{sec:real-stationary-point}. Write
\(x=g-1\), \(x'=h-1\), \(v_0'=\|E_g\|_{\mathrm{HS}}\) and
\(\phi=\sigma-\bar\sigma\). Suppose \(v_0'\le\eta_0\).
For each covector, \(gJg^*=J\) gives
\[
 2\Re x_{ii}=2\sum_j|(E_g)_{ij}|^2-\sum_j|x_{ij}|^2 .
\]
The corresponding identity for \(h\) has zero opposite-sign
term. Multiply by \(-\mu_i\) on the first factor and by
the nonnegative compact weight on the second. The weighted
traces cancel in real part by the phase identity. Since
\(B\le-\mu_i\le3B\) off \(X\), and the weight vanishes on
\(X\), the sum of squared norms of the covectors of \(x\) off
\(X\) is at most \(6(v_0')^2\). Apply the same calculation
to the inverse pair, using \(g^{-1}-1=Jx^*J\), to bound
the columns off \(X\).

For \(a_0=g_{XX}\) and \(C=g_{X^c X}\), signed unitarity
gives \(a_0^*a_0-1=-C^*J_{X^c}C\). Its Hilbert--Schmidt
norm is at most \(6(v_0')^2\). Thus \(a_0=up\) with
\(u\) unitary and \(p>0\), and
\(\|p-1\|_{\mathrm{HS}}\le6(v_0')^2\le\eta_0\)
by the scalar inequality \(|t-1|\le|t^2-1|\) for \(t>0\).
Left multiply the pair by the diagonal copy of \(u^*\)
in the graph. Both highest-weight vectors are fixed by
this copy. Indeed the highest-weight coefficient on the
compact group is \(m_\mu\), by the exterior-power
realization.

Its threshold minors include all of \(X\)
for \(t\le0\) and exclude it for \(t>0\), so the determinant
factors on \(X\) cancel. A unit coefficient of value one
forces the unit vector to be fixed. The translating
element has phase zero, and \(\phi\) is additive since the
first predecessor coefficients add. Therefore \(\theta\)
has the same value after the move. The opposite-sign norm
is unchanged and the \(X\)-block of the moved \(g\) is \(p\).
The covector and column estimates now give
\(\|g-1\|_{\mathrm{HS}}^2\le13\eta_0^2\). Summing the
unweighted covector identity and using the trace equality
gives \(\|h-1\|_{\mathrm{HS}}^2=\|g-1\|_{\mathrm{HS}}^2-2(v_0')^2\).
Thus both distances are at most \(4\eta_0\).

On this moved pair put \(Z=\log g,\ Z'=\log h\).
For the linear functional
\(\mathcal L(P,Q)=\operatorname{tr}(D_\mu P)-\operatorname{tr}(D_H Q)\),
the phase identity applied to group powers gives
\(\mathcal L(g^j-1,h^j-1)=j\phi\) for nonnegative integers \(j\).
Taking finite differences at zero gives
\(\mathcal L(x^i,(x')^i)=0\) for \(i\ge2\).
The log series therefore gives \(\mathcal L(Z,Z')=\phi\).

\indent{\it Triangular factors in the coefficient integral.}
We give the local calculation for either factor of dimension \(d_1\).
Use the weights \(a=\lambda+\rho\) and
\(\mu=a-2\rho_K\), and put \(J_\mu=\int_K|m_\mu(k)|^2\,dk\).
Write \(c(w)\) for the coefficient of its unit highest vector.
For fixed \(w\) in the sign group close to \(1\), consider
\[
 I(p,r_0)=\int_K
 \frac{m_\mu(pk)m_\mu(k^*r_0)}
      {m_a(k^*r_0w^{-1}pk)}\,dk
\]
for block diagonal \(p,r_0\) near \(1\).
The integral is holomorphic there, since all powers are
integral and the denominator compressions are uniformly
invertible on \(K\). In the next computation the neighborhood
can be taken with \(\|p-1\|,\|r_0-1\|<1/10\) and
\(\|w-1\|<1/100\), for which \(r_0w^{-1}p\) is within
distance one of \(1\).

\subsubsection{Triangular coordinates on the sign blocks}
\label{sec:phase-triangular-sign-blocks}

\sectionopening{In this subsection, we write the phase of Section~\ref{sec:real-stationary-point} in triangular coordinates.}

In each sign block take the upper triangular group for
the parameter order. If \(b\) is upper triangular in
these blocks, replacing \(k\) by \(kb\) in the integrand
multiplies it by
\[
 \prod_i |b_{ii}|^{2(\mu_i-a_i)}
 =\prod_{i>j,\ \varepsilon_i=\varepsilon_j}
             |b_{ii}/b_{jj}|^2.
\]
Indeed left lower and right upper factors scale each
initial principal minor by its diagonal product. The
thresholds for \(\mu\) are initial within each block, and
those for \(a\) are initial in the full order.

For block invertible \(t\), write the block QR decomposition
\(tk=k' b\). This induces a diffeomorphism of the compact
flag \(K/\mathbb T\), where \(\mathbb T\) is the diagonal
torus. In left-translated tangent coordinates the strict
lower complex entries of the derivative are the strict
lower entries of \(bYb^{-1}\), with \(Y\) skew-Hermitian
in the sign blocks. The derivative of the upper factor
has no strict lower part.

Each \((i,j)\) depends on
entries \((i',j')\) with \(i'\ge i,\ j'\le j\), so the
complex diagonal factors are \(b_{ii}/b_{jj}\).
Thus the real Jacobian for invariant probability measure
on the flag is the product just displayed. The integrand
is right \(\mathbb T\)-invariant. Change of variables gives
\(I(pt,t^*r_0)=I(p,r_0)\) whenever the nearby arguments
are defined. Differentiating at \(t=1\) in the directions
\(Y\) and \(iY\) and using holomorphy gives separately
\(D_p I[pY]=0\) and \(D_{r_0}I[Y^*r_0]=0\).
Hence \(I\) is constant on the indicated neighborhood.

At \(p=k_0,\ r_0=1\), for \(w=k_0Z_0\) its polar
decomposition, the bottom-layer formula of
Section~\ref{sec:real-coefficient-decay} gives
\(I(k_0,1)=J_\mu c(w)\). Indeed, \(w^{-1}k_0=Z_0^{-1}\), and
\(k^*Z_0^{-1}k=J(k^*Z_0k)J\) since \(k\) commutes with \(J\).
Conjugation by the diagonal sign matrix preserves every principal minor.
The factor
\(m_\mu(k_0k)\overline{m_\mu(k)}\) follows by taking the
highest-vector coefficient of \( \pi(k_0)P_{\pi(k)v}\),
and complementary minors give
\(m_a(D^{-1})=m_{-a}(D)\) for invertible \(D\).
For \(Z=\log w\), let \(U,V\) be its strict lower and
upper equal-sign parts, respectively, and set
\(\widehat w=e^{-U}e^Ze^{-V}\). Evaluating the same
integral at \(p=e^U,\ r_0=e^V\) uses
\(r_0 w^{-1}p=\widehat w^{-1}\). Both triangular factors
have unit diagonal, so the numerator is \(|m_\mu(k)|^2\).
For the moved matrices \(\|w-1\|_{\rm HS}\le4\eta_0\). The
logarithm series and orthogonal truncation of matrix entries give
\(\max(\|U\|,\|V\|)\le\|\log w\|_{\rm HS}\le8\eta_0\).
Thus all these choices
are in the indicated neighborhood. We obtain
\[
 c(w)=\frac1{J_\mu}\int_K
       \frac{|m_\mu(k)|^2}{m_{-a}(k^*\widehat w k)}\,dk.
\]

\indent{\it Uniform quadratic remainder.}
Set \(d_0=\|Z\|_{\mathrm{HS}}\le 2\delta_0\), where
\(\delta_0=4\eta_0\), so \(d_0\le1/20\).
Let \(A_1=-U,A_2=Z,A_3=-V\).
For an orthogonal projection \(P'\) let \(D'\) be the
compression of \(\prod_i e^{A_i}\) to its image and
\(D_0'=\prod_i e^{P'A_iP'}\) there. Put
\(z_0=\max_i\|[P',A_i]\|_{\mathrm{HS}}\le d_0\).
In expanding \(D'-D_0'\) into words in the diagonal
and off-diagonal blocks relative to \(P'\), surviving
words have at least two off-diagonal factors. The degree
two trace is
\[
 S_{P'}=\sum_{i<j}\operatorname{tr}(P'A_i(1-P')A_j)
          +\tfrac12\sum_i\operatorname{tr}(P'A_i(1-P')A_i).
\]
The corresponding degree two matrix has trace norm at
most \((9/2)z_0^2\). Bound two off-diagonal factors of
each longer word in Hilbert--Schmidt norm and the rest
in operator norm. The multinomial sum and the choices of
blocks give the trace-norm bound for the tail
\[
 z_0^2\sum_{m\ge3}6^m d_0^{m-2}/m!
 \le36e^{6d_0}d_0z_0^2\le49d_0z_0^2.
\]
It follows that \(\|D'-D_0'\|_1\le7z_0^2\), where
\(\|\cdot\|_1\) is the trace norm. Also
\(\|(D_0')^{-1}\|\le e^{3d_0}\) and
\(\|(D_0')^{-1}-1\|\le4d_0\).
For \(N=(D_0')^{-1}(D'-D_0')\), the log series gives
\[
 |\operatorname{tr}(\log(1+N)-N)|
 \le \frac{81d_0^2z_0^2}{1-9d_0^2}\le5d_0z_0^2 .
\]
The linear trace of \(N\) differs from
\(\operatorname{tr}(D'-D_0')\) by at most
\(28d_0z_0^2\). Hence
\[
 \det D'=\exp\{\operatorname{tr}(P'\textstyle\sum_i A_i)
                  +S_{P'}+R_{P'}\},\qquad
 |R_{P'}|\le100d_0z_0^2 .
\]

\subsubsection{The compact block estimate}
\label{sec:phase-compact-block-estimate}

\sectionopening{In this subsection, we use the triangular coordinates of Section~\ref{sec:phase-triangular-sign-blocks} to bound the compact phase.}

Apply the preceding determinant expansion to \(P'=kPk^*\), where \(P\) is a threshold projection for \(-a\). Put \(s_0=\|[P,Z]\|_{\mathrm{HS}}\) and
\(h_0=\|[P,k]\|_{\mathrm{HS}}=\|P'-P\|_{\mathrm{HS}}\).
Then \(z_0\le s_0+2d_0h_0\).
Both projections are block diagonal for the signs.
The equal-sign off-diagonals of \(\sum_i A_i\) vanish,
and \(\sum_i|(P'-P)_{ii}|=h_0^2\). Thus its linear trace
differs from \(\operatorname{tr}(PZ)\) by at most \(d_0h_0^2\).
Each factor \(P'A_i(1-P')\) differs from its version at
\(P\) by at most \(2d_0h_0\) in Hilbert--Schmidt norm.
Consequently \(|S_{P'}-S_P|\le18d_0h_0(s_0+2d_0h_0)\).
For \(i\) inside the threshold and \(j\) outside,
the parameter at \(i\) is smaller. For equal signs,
the three cross terms and the \(A_2\) square contribute
\((1-1+1-1/2)|Z_{ij}|^2\) to \(S_P\).
For opposite signs only the square contributes,
giving \(|Z_{ij}|^2/2\) since \(Z^*J+JZ=0\).
Thus \(S_P=s_0^2/4\). The total error in the exponent
for this threshold is at most \(10^5d_0(s_0^2+h_0^2)\).

Write \(Q_b(F)=\sum_{i,j}|b_i-b_j||F_{ij}|^2\) for a weight
\(b\), and \(q=Q_{-a}(Z)/4\). Summing squared commutators
counts each pair once per threshold that separates it.
Also \(\det\widehat w=e^{\operatorname{tr}Z}\).
Multiplying the threshold formulas gives
\[
 m_{-a}(k^*\widehat w k)
   =\exp\{q-\operatorname{tr}(\operatorname{diag}(\mu)Z)-R(k)\},
 \qquad |R(k)|\le10^6\delta_0\bigl(q+Q_\mu(k)+d_1^2\bigr).
\]
For the error use \(|a_i-\mu_i|\le d_1\),
\(Q_{-a}(k)\le Q_\mu(k)+2d_1^2\), and
\(|\operatorname{tr}(\operatorname{diag}(a-\mu)Z)|\le d_1^{3/2}d_0\).
The remainder is a sum of the local log series above.
For unitary \(k\), the squared modulus of each compressed
determinant at \(P\) equals \(\det(1-Pk^*(1-P)kP)\) on
the compressed space. Since \(1-t\le e^{-t}\), the product
gives \(|m_\mu(k)|^2\le e^{-Q_\mu(k)/2}\), using equality
of the two off-diagonal squared masses of a unitary matrix.
The compact Weyl dimension formula gives
\(J_\mu^{-1}=\dim V_\mu\le(1+6\beta)^{d_1^2}\le e^{5000T_0}\),
since the weights have modulus at most \(3\beta\) and
\(d_1^2\log\beta\le T_0\).

Put \(W_0=q+Q_\mu(k)+d_1^2\).
If \(W_0\le50000T_0\), then
\(\delta_0T_0\le10^{-12}\) gives \(|R|\le1/20\) and
\(|e^R-1|\le1/10\). Otherwise \(|R|\le W_0/4\).
Summing the absolute values of the positive-degree terms of the
exponential series gives \(|e^R-1|\le e^{|R|}-1\), so
\[
 |m_\mu(k)|^2 e^{-q}|e^R-1|
 \le e^{-q-Q_\mu(k)/2+W_0/4}\le e^{-5100T_0}.
\]
Indeed the exponent is at most \(-W_0/4+d_1^2/2\).
After integration and division by \(J_\mu\),
\[
 \left|c(w)e^{-\operatorname{tr}(\operatorname{diag}(\mu)\log w)}
                       -e^{-q}\right|
 \le e^{-q}/10+e^{-100T_0}.
\]
Apply this estimate to the two moved matrices, conjugating the
compact coefficient in \(\theta\). Both logarithmic traces are
imaginary by the sign-Lie identity. Conjugation reverses the compact
phase and preserves its real Gaussian. The remaining phase is
\(\exp(\operatorname{tr}(D_\mu Z)-\operatorname{tr}(D_H Z')-\phi)=1\). The product of the two phase-corrected
coefficients differs from the product \(a_1a_2\) of the
two numbers \(e^{-q}\) in \([0,1]\) by at most
\(0.21a_1a_2+4e^{-100T_0}\).
Thus \(|\theta|-2\Re\theta\le12e^{-100T_0}\), as required
at the original graph element.

\subsection{The real Bessel functions for the construction}
\label{sec:real-marked-filling}

\sectionopening{In this subsection, we apply the real estimates to the parameters of
Section~\ref{sec:datum}. This constructs the discrete-series vectors
and verifies the normalization and truncation bounds required for
Section~\ref{sec:full-orbital-blocks}.}

Return to the datum of Section~\ref{sec:datum}. The rank of
the ambient marked form is \(r\), with
\(k=r+1-m\) and \(\varrho=m/2-1\). Thus \(n=\varrho+1=m/2\)
and \(r=k+2\varrho+1\). Put \(a=xb\), \(\Delta=2r^8\), and
\(B_\tau=\kappa_\tau+\Delta/2\) at an infinite place \(\tau\).
The character of lift number \(j\) has weight \(B_\tau+j\Delta\).
The marked initial parameter, in its numbered coordinate order,
has \(k-1\) positive entries followed by \(m\) alternating signs
starting with \(+\).

In this order the parameter entries are
\[
 \lambda_i=k/2-1-i\quad(0\le i<k-1),\qquad
 \lambda_{k-1+t}=-B_\tau-(t+1/2)\Delta\quad(0\le t<m).
\]
Here the tail entry is the half gap minus the weight of lift
\(t+1\). The signs have signature \((k+\varrho,\varrho+1)\).
To realize them in the original floor space one can take the unit
eigenvectors \((e_j\pm e_j^*)/\sqrt2\) of the pair blocks,
along with the marked positive basis and \(z\), and permute
the two sign sets into the parameter order. This gives a Euclidean
unitary basis with prescribed signs for the original Gram matrix \(J\).
The local construction applies using any such chosen
basis throughout.

For \(x\) sufficiently large the displayed entries decrease
strictly, and the opposite-sign gaps are at least \(\Delta\).
Indeed \(B_\tau\ge\Delta^2\) eventually since
\(\kappa_\tau\ge a/x_1\) and
\(\log b-\log x_1=x^\epsilon-O(x^{\epsilon/6})\).
The tail gaps are exactly \(\Delta\), and the last initial entry
is \(1-k/2\). The doubled parameter has the right parity
because \(k\) is even and \(r\) is odd. Choose the discrete
series with this Harish--Chandra parameter and a unit highest
vector of its lowest compact type \cite[Theorems~8.1 and 8.5]{AS}.

On the derived group use the parameter with its mean removed.
Its lowest compact type has the central restriction given by the
original integral weight. The character of the scalar circle of
weight \(\sum_i\lambda_i\) agrees on the common scalar subgroup,
since the root corrections have sum zero, so the representation
descends from the product to the unitary group.
The signed root count in this order gives
\[
 \mu_i=\lambda_i-\tfrac12\left(
          \sum_{j>i}\varepsilon_i\varepsilon_j
          -\sum_{j<i}\varepsilon_i\varepsilon_j\right).
\]
On the initial block the tail terms cancel in pairs and the
count is \(k-2-2i\), so \(\mu_i=0\). At tail position \(t\),
the initial block contributes \(-(k-1)(-1)^t\), and the tail
contributes \(-(-1)^t\). Hence
\[
 \mu_{k-1+t}=-B_\tau-(t+1/2)\Delta+\tfrac k2(-1)^t.
\]
Consecutive differences are \(\Delta+k(-1)^t>0\).
Since \(\Delta\ge k\) and \(m\Delta+k/2\le2B_\tau\), these
entries lie in \([-3B_\tau,-B_\tau]\).

On \(X_0\) the marked column counts at heights \(0<h<k\)
are zero except at \(h=1\), where the count \(a_\tau\) is
\(a\) if \(\tau\in\Phi_a\) and zero otherwise. The determinant
weight on \(X_0\) is zero. Thus the compact type is \(\operatorname{Sym}^{a_\tau}(\mathbb C^k)\)
for the defining representation of \(U(k)\). Its highest weight is
\((a_\tau,0,\ldots,0)\), and its doubled parameter entries are
\(2a_\tau\mathbf1_{j=0}+k-1-2j\) for \(0\le j<k\).

Match the other \(k-1\) coordinates with the zero-weight
positive block in the ambient parameter. The remaining
compact coordinate is the highest-weight coordinate, also
when \(a_\tau=0\). Use exactly the Schur matrices
\(S_\tau(h)\) on the value space. If \(Q_\tau=B_0^*B_0\)
is their invariant Weyl Gram matrix, set
\(\pi_H(h)=B_0S_\tau(h)B_0^{-1}\).
Since \(S_\tau\) is defined over the reals and
\(h^{-1}=\bar h^{\mathsf T}\), invariance gives
\[
 Q_\tau S_\tau(h)=S_\tau(h^{\mathsf T})^{\mathsf T}Q_\tau,
 \qquad
 B_0^*\pi_H(h)=S_\tau(h^{\mathsf T})^{\mathsf T}B_0^* .
\]
Let \(j_*\) be the chosen highest-weight coordinate, and let
\(\xi\) be the highest monomial \(e_{j_*}^{a_\tau}\) in the
symmetric power (\(\xi=1\) if \(a_\tau=0\)). The unit highest vector
and its coefficient in the Bessel value space are
\[
 v_0=\frac{B_0\xi}{\|B_0\xi\|},\qquad
 c_H(h)=\frac{\xi^*Q_\tau S_\tau(h)\xi}{\xi^*Q_\tau\xi}
        =h_{j_*j_*}^{a_\tau}.
\]
Indeed the diagonal torus acts unitarily for \(Q_\tau\), so distinct
weights are orthogonal. The coefficient of \(e_{j_*}^{a_\tau}\) in
\((he_{j_*})^{a_\tau}\) gives the last equality. Thus the stationary
integrand uses \(\overline{c_H(h)}\) for this same Schur representation.

We check the required sizes uniformly in \(\tau\).
For large \(x\), \(x^5\le r<3x^5,\ \sqrt{x}/2\le n<\sqrt{x},\ k\ge x^5/2\),
and \(4000n\le f\le x^{12}\), the last pair from
\(f=3L_0m^{22}\varphi(q_0)\). Thus \(k\ge n^7\),
\(k-3n-6\ge10^{10}n^4\), \(\varrho\ge10^8\), and \(8nr\le b\).
Since \(x_1\ge x\) and \(r^8\le b\) eventually,
\(\kappa_\tau\in\{b,xb/x_1\}\) gives
\(B_\tau=\kappa_\tau+\Delta/2\le2b\), so
\(3B_\tau+a_\tau\le b^2\).
The two doubled parameters have magnitude at most
\(L_*=3a\), since \(b+(m+1)\Delta\le a\) eventually
and \(2a+k\le3a\). Put \(\beta=b^3\) and \(A_*=r^7\).
Then \(r+k+L_*\le\beta\), \(\beta\ge10^{12}\), and
\[
 \begin{split}
 500r^3+A_*&\le\Delta,\qquad 3r^3f\le A_*,\\
 10^{30}\bigl((r+k)^2\log\beta\bigr)^3
       &\le10^{30}108^3 x^{30+3/100}\le r^7.
 \end{split}
\]
The second line uses \(\log b\le x^{1/100}\) from the chosen
scale bounds. The compact parameter has only plus signs.
These size comparisons need one threshold in \(x\), since
the weights have the same upper and lower bounds at all places.

Choose \(x_0\) by Sections~\ref{sec:real-stationary-point}
and~\ref{sec:real-stationary-phase} in the original graph
and basis with prescribed signs at \(\tau\). The graph ball has positive mass,
so its period bound implies that the average \(A\) of
Section~\ref{sec:real-cut-error} has positive \(L^2\) norm.
For \(D_\tau=\dim \pi_H\), take
\[
 W=\frac{\sqrt{D_\tau}}{\|A\|_2}A,\qquad
 F=\chi W,\qquad R_b=b^{6n+2}.
\]
These choices precede the orbital estimates. With the graph balls and
quotient measures at these same points, Fubini and
Section~\ref{sec:real-stationary-point} give
\[
 \prod_\tau d_\tau\|A_\tau\|_2^2
 =\prod_\tau\langle v_{0,\tau},A_\tau(x_{0,\tau})\rangle
 \ge b^{-60f(r+k)^2}\prod_\tau V_{x_{0,\tau}}>0 ,
\]
where \(d_\tau\) is the formal degree in \(dg\).

Section~\ref{sec:real-cut-error} applies this period bound to
the graph average and gives the decay majorant, the cut support, and
\(\|F-W\|_2^2\le b^{-2r^3f}D_\tau\).
The quotient measure is invariant under \(H\), and the cutoff
\(\chi\) depends only on the left \(UH\)-invariant length.
Thus the two Gram matrices commute with the action on the
space \(I_\tau\) of \(\pi_H\), a determinant twist of
\(\operatorname{Sym}^{a_\tau}(\mathbb C^k)\). This action is irreducible.
Schur's lemma, the traces and the preceding error estimate give
\[
 \int WW^*\,d\bar g=1_{I_\tau},\qquad
 \int FF^*\,d\bar g=s_\tau 1_{I_\tau},\qquad
 (1-b^{-r^3f})^2\le s_\tau=\frac{\|F\|_2^2}{D_\tau}\le1.
\]
The lower bound follows from
\(\|F\|_2\ge\|W\|_2-\|F-W\|_2\).

Section~\ref{sec:real-reproducing-coefficient} gives the right
reproduction, the correlation norm \(D_\tau^2/d_\tau\), and
the norm-ball bound. Sections~\ref{sec:real-formal-degree-factor}
and~\ref{sec:real-frame-haar} give the other degree and Haar
bounds of Section~\ref{sec:real-bottom-mass}. Hence the Plancherel estimate of
Lemma~\ref{lem:marked-real-frequency-decay} and the descent of
Section~\ref{sec:real-common-descent} apply to \(F\) on this graph.
The Fourier factor \((\pi/|\xi|)^{k-5}\) comes from the free complex
coordinates of Section~\ref{sec:real-floor-plancherel}.
Together with Section~\ref{sec:real-bottom-mass}, these estimates
give the real forms \(J_j\), their bottom bound \((1+b^{-10})/d_\tau\),
and both frequency bounds. Section~\ref{sec:real-common-descent}
gives integration in a common entry. The derivative estimates for the
full function \(W\) enter the comparison of nonzero-discriminant
orbits in Section~\ref{sec:real-open-cell-contraction}.
For a terminal element \(\sigma\) fixing the hyperbolic pairs,
the top form at heads with the same last entry \(h(z,\sigma z)\)
is the inner product of the two actual normalized orbital
tensors of \(F\) at \(\sigma\), by
Section~\ref{sec:real-terminal-gram}. This uses the
normalizing dimension \(D_\tau\) for both tensors.

\begin{lemma}[Comparison of the formal degrees]\label{lem:formal-degree-weight-comparison}
Let \(B=\log b\), \(S_\kappa=\sum_\tau\log\kappa_\tau\) and
\(W_*=\log\mathcal B+f\sum_{l=k-1}^{r-1}\log(l!)\). Then
\[
             |W_*-km S_\kappa|\le m^2fB+fmr/x .
\]
\end{lemma}

\begin{proof}
The formal-degree product \(\mathcal B\) used in
Section~\ref{sec:full-orbital-blocks} is
\[
 \log\mathcal B=\sum_\tau\sum_{l=k-1}^{r-1}
        \left(\sum_{i<l}\log(\lambda_i-\lambda_l)-\log(l!)\right).
\]
In Section~\ref{sec:real-formal-degree-factor} the factors at
\(l<k-1\) cancel because \(\lambda_i-\lambda_l=l-i\).
At \(l\ge k-1\), each initial entry contributes a difference
at least \(\kappa_\tau\), and every tail-to-tail difference is
at least one. All differences in this range are at most
\(\kappa_\tau+m\Delta+k\). Since
\((m\Delta+k)/\kappa_\tau\le 1/x\) eventually, this gives
\[
 \begin{split}
 m(k-1)\sum_\tau\log\kappa_\tau
 &\le \log\mathcal B+f\sum_{l=k-1}^{r-1}\log(l!)\\
 &\le mr\sum_\tau(\log\kappa_\tau+1/x).
 \end{split}
\]
Now \(r=k+m-1\) and \(0\le S_\kappa\le fB\), so
\[
 -mS_\kappa\le W_*-kmS_\kappa
       \le m(m-1)S_\kappa+fmr/x.\qedhere
\]
\end{proof}

\subsection{The differentiated Schur bound}
\label{sec:real-differentiated-schur}

\sectionopening{In this subsection, we transfer derivatives of the full Bessel vector to its
discrete-series matrix coefficient by the reproducing identity of
Section~\ref{sec:real-reproducing-coefficient}. This bounds the
derivatives needed in Section~\ref{sec:real-open-cell-contraction}.}

Use the full vector \(W\) just constructed. Let \(\pi\) be
the ambient discrete series and \(v\) its chosen unit highest
vector, with \(c(g)=\langle v,\pi(g)v\rangle\).
Right translation \(R\) on the quotient satisfies
\(\langle W,R(g)W\rangle=D_\tau c(g)\), by
Section~\ref{sec:real-reproducing-coefficient}. In particular
the map \(\pi(g)v\mapsto R(g)W\) extends linearly to a bounded
intertwiner \(T\) with \(\|Tz\|_2=\sqrt{D_\tau}\|z\|\):
the two Gram matrices on each finite list of translates agree
up to \(D_\tau\), and \(v\) is cyclic by irreducibility.

The right derivatives of \(W\) are bounded continuous Bessel
functions. Indeed take a smooth compactly supported
approximate identity and average it on the left and right by the
compact matrix coefficient projector onto \(\mathbb C v\).
The latter projector comes from Schur orthogonality and
multiplicity one of the lowest compact type.
Choosing a bump sufficiently near the identity yields a smooth
compactly supported kernel \(\xi\) with
\(\pi(\xi)v=\alpha v\), \(\alpha\ne0\), since the bump operator
tends strongly to the identity.

Thus \(R(\xi)W=\alpha W\),
first in \(L^2\) by the intertwiner and then everywhere by
continuity. The change \(u=\exp(tX)g\) in
\(\int \xi(g)W(y\exp(tX)g)\,dg\) puts each derivative on
the smooth kernel by left translation. Compact support and the
boundedness of \(W\) justify all differentiations, and left
Bessel covariance is preserved. Complex linear extension supplies
the derivatives in the matrix units. For a word \(\omega\) of
length \(j\) denote the resulting function by \(W_\omega\)
and the corresponding derivative of \(v\) by \(v_\omega\);
the intertwiner gives \(W_\omega=Tv_\omega\) in \(L^2\).

For the derivative norm, let \(V\) be the lowest compact type.
The span \(V_j\) of derivatives of order at most \(j\) of
vectors of \(V\) is the image of
\(\bigoplus_{i=0}^j\mathfrak g_\mathbb C^{\otimes i}\otimes V\)
as a compact module. Its highest compact weights have
coordinates of modulus at most \(L_*+r+j\). Indeed weights of
\(V\) lie between the smallest and largest highest-weight
coordinate in each unitary block, by the highest-weight order
and Weyl permutation symmetry.

An adjoint weight changes
any coordinate by at most one. The compact Casimir on \(V_j\)
is therefore at most \(r(L_*+2r+j+1)^2\) and the ambient
Casimir has absolute value at most \(r(L_*+2r+j+1)^2\) by
the same eigenvalue formulas as in
Section~\ref{sec:real-reproducing-coefficient}.
For a real Hilbert--Schmidt orthonormal Lie basis \(X_i\)
adapted to the compact and noncompact summands, the energy
identity gives
\[
 \sum_i\|d\pi(X_i)u\|^2\le
           3r(L_*+2r+j+1)^2\|u\|^2,\qquad u\in V_j .
\]
For \(X_i,X_l\in\mathfrak u(J)\), the relation \(X_i^*=-JX_iJ\)
and cyclicity give
\(\operatorname{tr}(X_i^*X_l)=\operatorname{tr}(X_l^*X_i)\).
Thus \((X_i)\) is also a complex Hilbert--Schmidt orthonormal basis.
A matrix unit \(E_{ab}\) of the original basis becomes
\(M_{ab}=p_v^{-1}E_{ab}p_v=\sum_i c_iX_i\) in the signed basis
of Section~\ref{sec:period-real-point}. Since \(p_v\) is Euclidean
unitary, \(\sum_i|c_i|^2=1\), and hence
\[
 \|d\pi(M_{ab})u\|^2
 \le\sum_i\|d\pi(X_i)u\|^2
 \le3r(L_*+2r+j+1)^2\|u\|^2 .
\]
As \(\sqrt{3r}(L_*+2r+2n^2+1)\le b^5\) for large \(x\),
iteration gives \(\|v_\omega\|\le b^{5j}\) for \(j\le2n^2\).

For \(\phi\in L^1(dg)\cap L^2(dg)\), Schur orthogonality
and Cauchy--Schwarz against an arbitrary unit vector give
\(\|\pi(\phi)v_\omega\|^2\le
 \|\phi\|_2^2\|v_\omega\|^2/d_\tau\).
Applying \(T\) gives the desired inequality in the quotient normalization,
\[
 \int_{U\backslash G}
       \left\|\int_G\phi(g)W_\omega(yg)\,dg\right\|^2\,d\bar g(y)
       \le b^{10j}\frac{D_\tau}{d_\tau}\int_G|\phi(g)|^2\,dg ,
                  \qquad j\le2n^2 .
\]
For integrable \(\phi\) outside \(L^2\) the right side is infinite.
The estimate concerns the same \(W\), chosen coordinates and
Haar measure as the real sieve forms.

\section{Adelic orbital comparison and definite masses}
\label{sec:adelic-orbital-assembly}

\sectionopening{In this section, we combine the local estimates on the open rational cell and average at a
fixed final vector. The definite lattice masses give the normalization
for the moment comparison of Section~\ref{sec:full-orbital-blocks}.}

\subsection{The open rational cell and its finite restrictions}
\label{sec:open-rational-cell}

\sectionopening{In this subsection, we identify the rational terms in the open range of the Petersson
expansion. The fixed finite levels from Section~\ref{sec:period} allow
the local integrals to be compared on one set of places in
Section~\ref{sec:adelic-common-entry-sum}.}

Use the cut Bessel vector, the class representatives
\(c^\circ\in H(\mathbb A_{F_0,f})\) for \(H=U(X_0)\), and the two
class cutoffs of Section~\ref{sec:period}. Write
\(h_c^{\rm rat}=\iota_{\rm rat}(c^\circ)\) in the rational ambient
basis and \(h_c=B_{\pi_N}^{-1}h_c^{\rm rat}B_{\pi_N}\) in the
glued lattice basis of Section~\ref{sec:period-finite-coordinates}.
Products with \(h_c\) are taken in the latter basis. In the rational basis
\(f=(e_0,\ldots,e_{\varrho-1},z)\) we have \(h(z,z)=-N\).
The representatives fix all the hyperbolic pairs and \(z\).
An original term \(\gamma\) above \((c,s,c')\) has
\(h_c^{-1}\gamma h_{c'}\) integral in the finite
lattice, with reduction \(s\). Thus the leading minors
\(\Delta_a\) of \((h(f_i,\gamma f_j))_{i,j}\) are integral.
Their reductions are the minors of \(s\), since the Gram
entries are unchanged by the class translates. We take
the order-zero minor to be \(1\). An open residue \(s\) has nonzero proper
minors at one chosen place above \(p_0^{\rm lev}\),
so \(\Delta_a\ne0\) for \(1\le a\le\varrho\).

\begin{lemma}[Factorization on the open rational cell]
\label{lem:open-rational-factorization}
If \(\Delta_a\ne0\) for \(1\le a\le\varrho\), with \(\Delta_0=1\),
the marked rational term \(\gamma\) has a unique factorization
\begin{equation}\label{eq:open-rational-cell}
 \gamma=u^{-1}w_p\sigma u',\qquad
 u,u'\in U(F_0),\quad \sigma\in G_\varrho(F_0),\qquad
 p_a=\Delta_{a+1}/\Delta_a\quad(a<\varrho).
\end{equation}
Here \(w_pe_a=p_ae_a^*\) and \(w_pe_a^*=\bar p_a^{-1}e_a\).
\end{lemma}

\begin{proof}
At floor \(a\), use the
residual isometry \(\gamma_a\) fixing the earlier pairs.
The pivot \(c_a=h(e_a,\gamma_a e_a)\) is nonzero by the
leading-minor elimination. More explicitly, clearing
one pair makes the upper-left basis-product block
\((c_a)\) and its complementary block the next
basis-product matrix. Since lower and upper
unitriangular changes preserve each leading minor,
the successive residual pivots are the stated ratios.
Let \(m=e_a^*+\omega+\mu e_a\) be isotropic. The matrix
\(N_m\) sending \(e_a^*\) to \(m\), fixing \(e_a\), and
sending a remaining vector \(v\) to \(v-h(\omega,v)e_a\)
is unitary, because \(\mu+\bar\mu+h(\omega,\omega)=0\).

Use \(A=N_{c_a^{-1}\gamma_a e_a}\) and put
\(L=(A w_a(c_a))^{-1}\gamma_a\), which fixes \(e_a\).
Then \(B=N_{L^{-1}e_a^*}\) is defined and \(LB\)
fixes the pair. Iterate \(\gamma_a=A w_a(c_a)(LB)B^{-1}\),
using commutation of the earlier swaps with the later
floor group. Each step is integral when its pivot is a
unit and the residual matrix is integral: the column
of \(N_m\) is integral, as is its inverse by the integral
inverse Gram. This uses the column relation also above
two. Uniqueness follows by writing two decompositions as
\(w_p\sigma v'=v w_q\tau\). Compare the \(e_a\) columns.

Their dual components have indices respectively at most
and at least \(a\), since \(v'\) and the lower dual block
of \(v\) are unitriangular. The \(a\)-th coefficient gives
\(p_a=q_a\), and comparison of all components gives
\(v e_a^*=e_a^*\). A lower unipotent fixing all dual
columns is the identity, by its block unitarity.
Then \(v'\in U\cap G_\varrho=\{1\}\) and \(\sigma=\tau\).
\end{proof}

The link is the graph \(x\mapsto\sigma^{-1}x\) in the
middle quotient. Indeed a vector orthogonal to both
isotropic bases of \(w_p\sigma\) has zero hyperbolic
coordinates, so the two quotient coordinates are \(x\) and
\(\sigma^{-1}x\). The left and right unipotents change
the corresponding lifts by the original isotropic span,
which preserves the quotient graph. Thus the link
determines \(\sigma\), independently of \(p\).
Put
\[
 t=h(z,\sigma z),\qquad v_0=\operatorname{pr}_{X_0}(\sigma z),
 \qquad \sigma z=v_0-(t/N)z .
\]
If the discriminant is nonzero then
\(t\bar t-N^2\ne0\): the two last minors are
\(\Delta_\varrho=\prod p_a\) and
\(\Delta_{\varrho+1}=t\Delta_\varrho\), and the discriminant
is \(\Delta_\varrho\bar\Delta_\varrho(t\bar t-N^2)\).
Moreover \(N h(v_0,v_0)=t\bar t-N^2\). By definiteness
\(|\Phi_v(t)|>N\) at every infinite place \(v\).
In particular the full minor is nonzero on this set.

All nonzero cut terms have bounded archimedean minors,
with a bound depending on the chosen Bessel data.
Indeed nonzero cut support at \(y,\gamma^{-1}y\) implies
\(\gamma\in U_\infty\mathcal K\mathcal K^{-1}U_\infty\).
Leading minors are unchanged by the two unipotents,
and the original rational basis has fixed scales in this
compact box. Thus each \(\Delta_a\) lies in a finite
set of bounded algebraic integers. Take \(\mathcal E\) to
consist of the quotients of the nonzero elements of this
set with \(1\) included.

All \(p_a,t\) belong to
\(\mathcal E\). Choose the finite conjugation-stable set
\(T\) containing the places above \(M,N\), those needed
for the lattice basis and its inverse, and the nonunit
places of every element of \(\mathcal E\). We may also
include all places below the nonintegral entries of the
finite list of class representatives and their inverses.
There is one such \(T\) for all terms of the chosen Bessel data.
The Fourier inversion below uses the global covolume \(v_E\).
The finite Haar factors enter through \(\mathcal R_Z\) of
Section~\ref{sec:finite-bottom-normalization} and cancel in the
normalized integrals \(\mathcal I_i^T/\mathcal R_Z\). The estimates
for the remaining partial Euler products use
\(\zeta_{\mathcal R}(s)\le\zeta_E(s)\) for \(s>1\),
uniformly in \(T\).

Outside it, elimination in the marked lattice of
\(h_c^{-1}\gamma h_{c'}\) is integral: its proper
minors have inverses \(\prod_{b<a}p_b^{-1}\) and hence
are units. Uniqueness and commutation of the class
representatives with the swaps identify the middle
factor as \(h_c^{-1}\sigma h_{c'}\). This proves
integrality outside \(T\) of that translate and of
the respective two translated unipotents.

For a cut block above \((c,s,c')\) and link \(L\),
let \(B^\flat_{c,c',s,L}\) be the sum of its terms on
the nonzero-discriminant set. For each nonzero block
the link determines its \(\sigma\). The preceding
factorization gives its expansion over \(p\in\mathcal
E^\varrho\) of the orbit sums
\(\operatorname{CosAmp}^\flat_{c,s,c'}(w_p\sigma)\).
These are the sums of the cut amplitudes over the
unipotent factors in \eqref{eq:open-rational-cell} and
the original class and residue conditions.
The block parameters give distinct tuples
\((c,c',s,\sigma)\). The absolute unfolding for these
orbit sums is given below.

\subsection{Comparison at a fixed final vector}
\label{sec:fixed-tail-comparison}

\sectionopening{In this subsection, we express the terminal pairing at a fixed last vector as a finite
class sum. The calculation matches the source level of
Section~\ref{sec:ramified-source} with the measures of
Section~\ref{sec:finite-selected-bottom}.}

Take \(Z\) for the prescribed fixer from
Section~\ref{sec:finite-selected-bottom}, and use its
\(W_Z,\mathcal R_Z\) and \(V_p(l)\) from
Section~\ref{sec:finite-common-entry}. Let
\[
 A_{c,c',\sigma}=h_c^{-1}\sigma h_{c'},\qquad
 l=(A_{c,c',\sigma})_T^{-1},\qquad
 X=(w_p A_{c,c',\sigma})_T .
\]
Write \(\widetilde s\in Z\) for the finite projection of
an integral lift of \(s\in\Gamma_{\mathcal A}\).
Here and below the products with class representatives
are read in the original lattice.

The rational unipotents whose class translates are
integral outside \(T\), modulo the class unipotent
subgroup \(U_c\) of Section~\ref{sec:period}, project
bijectively to \(U(A_T)/(U(A_T)\cap J)\), with right
cosets understood. For surjectivity, prescribe the desired coset of
\(U(A_T)\cap J\) at \(T\) and the integral unipotent
subgroup at each place outside \(T\). Conjugation by
\(h_c\) carries their product onto a nonempty open set in
\(U(\mathbb A_{F_0,f})\). It meets \(U(F_0)\) by the
additive approximation in exponential coordinates of
Section~\ref{sec:period-quotient-measure}. Indeed the exponential
and logarithm are mutually inverse polynomials over \(F_0\)
and preserve integral coordinates at almost all places.
Thus the rational element has exactly the required class
translate at \(T\) and is integral after translation outside it.
For injectivity,
two representatives with the same \(T\)-coset already
have quotient in the principal level outside \(T\)
and hence everywhere, since \(M\) is a unit off \(T\).
The kernel is exactly the defining subgroup \(U_c\).

For the orbit round \(w_p\sigma\), integrality outside
\(T\) of the relative term is equivalent to integrality
there of the two translated unipotents by the integral
elimination above and the fact that each head is a unit
off \(T\). Thus the remaining residue condition on
finite representatives \(a,b\) from these two unipotent
quotients is \(a^{-1}Xb\in\widetilde s J\).
Only finitely many pairs qualify: if \(a^{-1}Xb\) lies
in this compact coset, the same fixed-pivot block
elimination that proves compact support in
Section~\ref{sec:finite-common-entry} bounds \(a,b\).
Quotienting bounded sets by the open subgroup gives a
finite set.

Within each such pair of cosets, sum the two cutoffs over
the two rational class unipotent subgroups. If the central
term is \(\theta\), the terms in those two sums have the
form \(v^{-1}\theta v'\). Change the real integration
variable by \(v\); the two corresponding cutoff sums are
one by the partitions in Section~\ref{sec:period}.
The class-unipotent character is trivial on these
subgroups, since their finite translates are in the
principal level.

This also follows from the adelic
product of the additive characters at rational points.
The remaining real tensor is
\(I^\infty(w_p\sigma)=\int F(y)\otimes F((w_p\sigma)^{-1}y)^*\,dy\),
with its marked real embeddings understood. For \(\theta=w_p\sigma\), the two cut-support conditions and the fixed
nonzero pivots put the corresponding unipotents in bounded sets by
the same block calculation on the compact ratio box. Thus
\(m_\theta(y)=\|F(y)\|\,\|F(\theta^{-1}y)\|\) is bounded and supported
in a compact set. The two cutoff partitions and Tonelli's theorem give
\[
 \sum_{v\in U_c}\sum_{v'\in U_{c'}}
 \int \beta_c(vy)\beta_{c'}(v'\theta^{-1}y)\,
           m_\theta(y)\,dy
   =\int m_\theta(y)\,dy<\infty .
\]
This justifies the interchange for the tensor entries, including
when the integrated tensor vanishes.

\subsubsection{Cancellation of the class phases}
\label{sec:fixed-vector-class-phases}

\sectionopening{In this subsection, we combine the finite and real actions before applying the common-entry sum of Section~\ref{sec:adelic-common-entry-sum}.}

The phase of the representative \((a,b)\) is
\(\chi(a)\overline{\chi(b)}\). Indeed the finite and
infinite characters on a rational unipotent are inverses,
and conjugation by \(h_c\) preserves the root character because
the definite Levi fixes the vectors \(e_i,z,e_i^*\)
that give its simple-root entries. At places off \(T\) the root
coordinate divided by \(M\) is integral and the finite
character has conductor the integer ring.
Changing variables on the real tensor then gives that
phase, with the conjugate on the second tensor factor.

Let \(\alpha_1,\alpha_2\in Z/J\) with
\(\alpha_1\alpha_2^{-1}\in\widetilde s J\), and put
\(a_p^T=\mathcal D_\varrho^T(p,1)\).
The corresponding coefficient of \(V_p(l)\) is
\(a_p^T\int\chi(y\alpha_1^{-1})
                    \overline{\chi(X^{-1}y\alpha_2^{-1})}\,d\mu(y)\).
Replace \(y\) by \(y\alpha_2\). The integrand becomes
\(\chi(y\widetilde s^{-1})\overline{\chi(X^{-1}y)}\),
using normality of \(J\) in \(K_T\).
A nonzero coset \(yJ\) has \(yJ=a\widetilde s J=XbJ\)
for a unique pair from the two unipotent quotients,
and conversely. It contributes \(\mu(J)\) times the
same phase as in the real unfolding.
Thus, with the real and finite Haar already fixed,
\begin{equation}\label{eq:fixed-tail-amplitude}
 V_p(l)_{\alpha_1,\alpha_2}\, I^\infty(w_p\sigma)
 =a_p^T\mu(J)\operatorname{CosAmp}^\flat_{c,s,c'}(w_p\sigma).
\end{equation}

Write \(I_v\) for the dimension index set of the
local cut Bessel function at \(v\), and \(c_G\) for the
real open-cell constant of Section~\ref{sec:real-terminal-gram}.
In the real coordinates the squared basis scale is
\[
 s_{v,a}=\kappa_v^{2(\varrho-a)}/N ,
\]
where \(\kappa_v\) is the real scale for the additive
character of level \(M\). In fact the finite unipotent
character on rational elements reads the root sum divided
by \(M\) against the different-normalized character.
Write \(\delta_E\) for the skew generator of the
different. At \(v\), put
\(\kappa_v=M\Phi_v(\delta_E)/(2\pi i)\).

For the finite character at \(-\mathfrak s(u)/(M\delta_E)\)
the opposite archimedean phase is
\(\exp(c-\bar c)\) with \(c=\Phi_v(\mathfrak s(u))/\kappa_v\),
where \(\mathfrak s\) is the simple-root sum. Scaling \(e_a\) by
\(\kappa_v^{\varrho-a}/\sqrt N\), its dual by the reciprocal
and \(z\) by \(1/\sqrt N\) gives this same consecutive
root coefficient: conjugation into the scaled basis
multiplies each simple-root entry by \(\kappa_v^{-1}\).
Conjugating the Weyl element gives proper head entries
\(x_{v,a}=s_{v,a}\Phi_v(p_a)\); the last Gram entry is
\(x_{v,\varrho}=\Phi_v(t)/N\).
With \(d_a=k-1+2(\varrho-a)\), set
\[
 R_0=\prod_v\left(\frac{\sqrt{c_G}}{|I_v|}
               \prod_{a=0}^{\varrho}s_{v,a}^{d_a}\right),
 \qquad G(t)=\prod_v(|\Phi_v(t)|^2-N^2)^{k-1}.
\]
Let \(a_p^\infty\) be the product of the real tensor
scales in Section~\ref{sec:real-terminal-gram}.

For \(a<\varrho\), the product formula gives
\[
 \operatorname{md}(p_a)^{1/2}\prod_v|\Phi_v(p_a)|=1.
\]
Consequently the proper-head factors cancel and
\begin{equation}\label{eq:fixed-tail-normalization}
 a_p^\infty a_p^T=R_0\sqrt{G(t)}.
\end{equation}
The final factor comes from
\((|x_{v,\varrho}|^2-1)^{(k-1)/2}
 =N^{-(k-1)}(|\Phi_v(t)|^2-N^2)^{(k-1)/2}\).
There is no finite \(t\)-factor in \(a_p^T\).
The Gram matrix \(\mathcal G_t(p,q)\) of the
\(a_p^\infty I^\infty(w_p\sigma)\) is the product of the
top forms of Section~\ref{sec:real-terminal-gram}.
For all blocks with the same \(t\) this is one matrix,
as the real top forms depend on their heads and \(t\).

\subsubsection{The common-entry pairing}
\label{sec:fixed-vector-common-pairing}

\sectionopening{In this subsection, we group the terms with the same final vector using the phase identity of Section~\ref{sec:fixed-vector-class-phases}.}

Define
\[
 \mathcal H_t(l)=\sum_{\alpha_1,\alpha_2\in Z/J}
   \left\|\sum_p V_p(l)_{\alpha_1,\alpha_2}
                   a_p^\infty I^\infty(w_p\sigma)\right\|^2 .
\]
With the Hermitian products linear in the second argument, its expansion is
\[
 \mathcal H_t(l)=\sum_{p,q}\mathcal G_t(p,q)
                   \langle V_p(l),V_q(l)\rangle .
\]
For fixed \(l\), only \(\mathcal G_t\) involves the real representative
\(\sigma\). The two compact factors in
Section~\ref{sec:real-terminal-gram} act by the same unitary operators
for every head, so the expansion depends on that representative only
through \(t\).
Fix \(c,c',\sigma\), and sum the comparison over the
blocks with these parameters. For each \(\alpha_1\) and
such residue \(s\), there is exactly one \(\alpha_2\)
with \(\alpha_1\alpha_2^{-1}\in\widetilde s J\), since
\(\widetilde s\in Z\). The pairs for distinct \(s\)
are disjoint. Equations \eqref{eq:fixed-tail-amplitude}
and \eqref{eq:fixed-tail-normalization} and nonnegativity
give
\begin{equation}\label{eq:fixed-tail-classes}
 \mu(J)^2[Z:J] R_0^2G(t)
      \sum_s\|B^\flat_{c,c',s,L}\|^2\le\mathcal H_t(l).
\end{equation}

Now fix \(c,v_0,t\). Write \(B=B_{\pi_T}\) and let
\(c^\circ\) act on \(X_0\) in its rational basis. In the original
lattice coordinates the last column is
\[
 l^{-1}z=B^{-1}\bigl(((c^\circ)^{-1}v_0)_T-(t/N)z\bigr)=:e .
\]
Indeed \(\sigma z=v_0-(t/N)z\), the right class representative fixes
\(z\), and \(h_c\) is the matrix of \(c^\circ\) in the lattice basis.
The finite point correction \(\eta\) already cancels in the residue
identity of Section~\ref{sec:period-petersson-blocks}.
If \(l_1l_2^{-1}\in J\), the quotient
\(h_{c_1'}^{-1}\sigma_1^{-1}\sigma_2h_{c_2'}\)
is in the ambient principal level: it is integral
outside \(T\) by the preceding elimination and in \(J\)
at \(T\). The rational element \(\sigma_1^{-1}\sigma_2\)
fixes the pairs and \(z\), so belongs to \(H(F_0)\).
The pullback of the ambient principal level to \(H\) is
the level \(J_H\) of Section~\ref{sec:ramified-source}.

For this lattice calculation use the glued generator
\(x_{k_0}/\bar\pi_N+z/N\) of the marked middle lattice.
Write \(x_{\rm gl}=x_{k_0}/\bar\pi_N+z/N\) for
this lattice vector. Since \(x_{k_0}=\bar\pi_N x_{\rm gl}-z/\pi_N\),
the intersection with \(X_0\) is the integer lattice
with distinguished coordinate in
\(\pi_N\widehat{\mathcal O}_E\).
If an isometry \(h\) fixing \(z\) preserves the
middle lattice, its columns away from \(k_0\) are
in this intersection, as is
\((h x_{k_0}-x_{k_0})/\bar\pi_N\).

Applying the same fact to \(h^{-1}\) shows that \(h\)
is integral with integral inverse on \(X_0\).
It fixes the distinguished column modulo \(\bar\pi_N\),
equivalently the distinguished covector modulo \(\pi_N\)
by adjunction. Conversely an integral unitary matrix
with this condition on the covector preserves the intersection.
It has the column condition as well. The distinguished
diagonal difference is divisible by both coprime
factors, so \((h x_{k_0}-x_{k_0})/\bar\pi_N\)
is in the intersection.

This proves preservation
of the glued lattice, for \(h\) and its inverse. At
\(p_0,p_1\mid M\), the integer \(N\) is a unit and the
principal congruence is the original one modulo \(\pi_M\). Hence the two source
classes are equal, and the freeness in
Section~\ref{sec:ramified-source} then gives
\(\sigma_1=\sigma_2\).

Thus these positions give disjoint cosets in the
\(H\)-fiber over \(e\). Indeed, fixing \(l_0\) over \(e\),
use \((H\cap J)l l_0^{-1}\subset H\) for each position.
On such a coset the integrand
\(\mathcal H_t(h l_0)\) equals \(\mathcal H_t(l)\),
since \(W_Z\) is invariant on the left under \(H\cap J\).
This invariance follows from its coordinate formula.
The group \(H\) fixes the hyperbolic pairs and \(z\).
Its middle-block action normalizes \(U\) and preserves
the simple-root character.

An element of \(H\cap J\) acts trivially
after moving past \(U\) and using right \(J\)-invariance.
Write \(\bar H\) for the finite reduction of the marked
integral definite group and \(m_U\) for the order of the
reduced integral unipotent. In the chosen Haar,
\(\mu_H(H\cap J)=|\bar H|^{-1}\) and
\(\delta_U=m_U^{-1}\), since each integral compact has
mass one. The reductions are unchanged by projection
to \(T\), as representatives extend by the identity
outside \(T\). The integral Bessel subgroup is a product
of its integral unipotent and definite factors, by
reading the middle block. Its reduced image has order
\(|H_R|=m_U|\bar H|\). Thus
\[
 C_*=|H_R|m_U,\qquad
 \mu_H(H\cap J)\,\mu(J)^2[Z:J]=\mathcal R_Z/C_* .
\]

Let \(\Psi_t(e)=\int_H\mathcal H_t(h l_0)\,dh\).
This is nonnegative, since \(\mathcal G_t\) is a Gram
matrix. It is the sum of the top finite pairings
\(\Phi_{p,q}(e)\) of Section~\ref{sec:finite-common-entry}
weighted by \(\mathcal G_t(p,q)\):
the integrand is \(\sum_{p,q}\mathcal G_t(p,q)
\langle V_p(h l_0),V_q(h l_0)\rangle\) with both
inner products linear in the second argument.
It has a compactly supported, locally constant,
nonnegative extension from the last-vector quadric to
the ambient finite vector space by the compact step
extension from that section, taking the positive part
of the real sum. The extension can be chosen
\(H\cap J\)-invariant by averaging.

On the quadric
the fiber value is invariant since \(V_p(l h)=V_p(l)\)
for \(h\in H\cap J\), by changing its integration
variable using that same left invariance of \(W_Z\).
Summing \eqref{eq:fixed-tail-classes} over the disjoint
fiber cosets therefore proves
\begin{equation}\label{eq:fixed-tail-to-siegel}
 R_0^2G(t)\,\frac{\mathcal R_Z}{C_*}\!
     \sum_{(c,c',s,L)\,:\,(c,v_0,t)\ {\rm fixed}}
              \|B^\flat_{c,c',s,L}\|^2
       \le \Psi_t(e).
\end{equation}
This compares the original cut blocks with the same
finite form at a fixed last vector. For the subsequent
sum over \((c,v_0)\), the rational norm to average is
\(h(v_0,v_0)=(t\bar t-N^2)/N\), and the vector
\((c^\circ)^{-1}v_0\) is integral off \(T\) by the integral
floor factor and the integral original column \(z\).

\subsection{Averaging at a fixed final vector}
\label{sec:fixed-tail-average}

\sectionopening{In this subsection, we average the finite class sum of
Section~\ref{sec:fixed-tail-comparison} by interpreting the fixed
last-vector value as a Hermitian representation problem. This supplies
the terminal factor in Section~\ref{sec:adelic-common-entry-sum}.}

Let \(E^+=F_0\), \(d_C=\#\mathcal C\) for the marked
source classes, and \(v_E=2^f/\sqrt{|D_E|}\), with \(D_E\)
the field discriminant. Fix \(t\) as in
Section~\ref{sec:fixed-tail-comparison} and put
\(\beta=(t\bar t-N^2)/N\in F_0\), totally positive.
Write \(B_{\pi_T}\) for the finite lattice basis,
with \(\pi_T=\pi_N|_T\). On the finite adeles of \(X_0\) take
\[
 F_t(y)=\mathbf1_{\{y\ \mathrm{integral\ off}\ T\}}
    \Psi_t\bigl(B_{\pi_T}^{-1}(y_T-(t/N)z)\bigr).
\]
Here vectors in the finite model are read in the
basis \(B_{\pi_T}\); this is the same affine coordinate \(e(t,y_T)\)
as in Section~\ref{sec:finite-common-entry}. The affine
embedding is closed, so the pullback of \(\Psi_t\) is
locally constant and compactly supported. Off \(T\)
the indicated lattice is compact open.
The embedding is equivariant for the source group since
it fixes \(z\), and \(\Psi_t\) is invariant under
\(H\cap J\) on the ambient space. Thus \(F_t\) is invariant
under the original source level, which also preserves
the lattice off \(T\). On the selected \((c,v_0,t)\),
\(F_t((c^\circ)^{-1}v_0)=\Psi_t(e)\).

We use Weil's Siegel formula for the orbit of one vector
\cite[\S52, Theorem~5, (41)]{WeilSiegel}. In this case
the group is \(U(X_0)\) over \(F_0\), for the quadratic
algebra \(E/F_0\), and the rank condition is \(k>2\).
The group has compact adelic quotient by definiteness.
An original split finite place meets the local orbit
condition: there the norm is \(x\cdot y\) on pairs of
vectors over \(F_{0,v}\), with the general linear
group on a vector and its dual.

The full-rank locus has
both vectors nonzero, and the group is transitive at
each value of the pairing by extending a vector and
covector to an adapted basis. In particular the
full-rank zero-norm locus is nonempty there.
Formula~(41) uses probability Haar. For a nonzero represented norm
the stabilizer is \(U(v_0^\perp)\), and the conversion from Tamagawa
measure to probability Haar introduces the ratio
\[
             \frac{\tau(U(v_0^\perp))}{\tau(U(X_0))}=\frac{2}{2}=1 .
\]
The two Hermitian spaces have dimensions \(k-1\) and \(k\) over
\(E\), so \cite[\S2.5]{GanQiuTakeda} applies to both unitary groups. This is also the stabilizer
identity in \cite[\S53, (43)]{WeilSiegel}; the same ratio occurs
for each pair of consecutive ranks in
Section~\ref{sec:consecutive-unitary-masses}.
Probability Haar on the quotient assigns the same
mass \(1/d_C\) to each marked class, since each open
class has Haar weight proportional to the reciprocal
of its rational stabilizer order and these orders are
one. Apply the formula to \(F_t\) at the finite places and to
\[
 \phi_\infty(y)=\prod_{v\mid\infty}
       \exp\!\bigl(\Phi_v(\beta)-h_v(y_v,y_v)\bigr)
\]
at infinity. This Schwartz function is invariant under
\(H_\infty\) and equals one on the represented norm fibre
at every real place. The absolute convergence hypothesis of
Weil's theorem holds for every adelic Schwartz function. For a
factored test, translate its compact finite support by a compact set
of adelic quotient representatives. The rational vectors then lie in
one fractional lattice. At infinity the translates of its Schwartz
factor have a uniform bound \(C_a(1+\|y\|)^{-a}\) for every \(a>0\).
Choose \(a>2kf\) to get absolute and uniform convergence.

The measure on the norm fiber in (41) is the quotient
of the additive vector measure by the additive norm-value
measure, both with adelic covolume one
\cite[\S44, Theorem~2]{WeilSiegel}. We spell out its
conversion. Use ordinary area on \(\mathbb C\) at the
complex places, so the product finite vector measure
gives \(\widehat{\mathcal O}_E\) mass \(v_E\) per
coordinate, by the covolume of \(\mathcal O_E\).
At the real places of \(F_0\) use ordinary Lebesgue
measure in the norm value. In the finite norm-value
Fourier variable \(u\in\mathbb A_{F_0,f}\), take
\(du_0\) giving the finite inverse different of \(F_0\)
mass one.

The phase
\(\psi_{E,f}(u(h(y,y)-\beta)/2)\) is the standard
\(F_0\)-phase, by the trace \(E/F_0\).
For this Fourier pairing the covolume-one measure is
\(\sqrt{|D_{F_0}|}\,du_0=|D_E|^{1/4}\,du_0\):
the archimedean covolume of the inverse different is
\(|D_{F_0}|^{-1/2}\), and \(E/F_0\) is unramified at
the finite places by the inertia calculation in
Section~\ref{sec:different-additive-character-scales}.
The real norm fiber in \(\mathbb C^k\) has mass
\(\pi^k\Phi_v(\beta)^{k-1}/(k-1)!\), by differentiating
the Euclidean ball volume in its squared radius.
Accordingly Weil's formula gives
\begin{equation}\label{eq:siegel-class-density}
 \sum_c\ \sum_{h(v_0,v_0)=\beta} F_t((c^\circ)^{-1}v_0)
 =d_C |D_E|^{1/4}
      \prod_v\frac{\pi^k\Phi_v(\beta)^{k-1}}{(k-1)!}
                   \,\mathcal D_f(F_t,\beta),
\end{equation}
where \(\mathcal D_f\) is the finite norm density with
the vector measure just specified and frequency measure
\(du_0\).

To bound the finite density, take out \(v_E^k\) by
normalizing the integer vector box at every place to
mass one. Put \(b_u=-\delta_E u\), a skew frequency,
where \(\delta_E\) generates the different of \(E\).
Because \(E/F_0\) is unramified or split at every finite
place, the different of \(E\) is the extension of the
different of \(F_0\). Thus \(du_0\) becomes the measure
on skew frequencies giving the integral skew box
mass one.

With \(\psi_m(a)=\psi_{E,f}(-a/\delta_E)\)
and an integral trace-one scalar \(\tau\), the phase
on the norm difference is
\[
 \psi_{E,f}\bigl(u(h(y,y)-\beta)/2\bigr)
     =\psi_m\bigl(\tau b_u(h(y,y)-\beta)\bigr).
\]
Indeed \(\operatorname{Tr}_{E/F_0}(\tau)=1\).
The character \(\psi_m\) is self-dual on the integer
ring and is trivial on \(a+\bar a\), since \(\delta_E\)
is skew. In particular
\(\psi_m(\tau b_u(a+\bar a))=\psi_m(b_u a)\).
It follows that the annihilator of the fixed integral
ring for the skew-frequency pairing is the integral
skew ring: testing against fixed traces is equivalent
to testing \(b_u\) against all integral \(a\).
The two measures giving these boxes mass one are
therefore dual. These identities hold also at places
above two.

For a finite place \(v\) of \(F_0\) off \(T\), let \(R_v\)
be the integer ring of the local quadratic algebra and
let \(q_v\) be the residue size of \(F_{0,v}\).
Let \(G_v(b)\) be the integral of
\(\psi_m(\tau b(h(x,x)-\beta))\) on \(R_v^k\),
with its probability measure. Squaring its absolute
value and writing the two variables as \(x,x+d\)
leaves the inner average of \(\psi_m(bh(x,d))\)
times a unit phase depending on \(d\).

Hence that
average vanishes unless \(bd\in R_v^k\), and
\[
 |G_v(b)|^2\le [R_v:R_v\cap b^{-1}R_v]^{-k}.
\]
The skew lattice has a unit generator. At skew
valuation \(-j<0\) the index is \(q_v^{2j}\), in both
the unramified and split cases. The skew shell has
volume \((1-q_v^{-1})q_v^j\), so its contribution
after integrating \(G_v\) in absolute value is at most
\((1-q_v^{-1})q_v^{-j(k-1)}\).
The integral over the skew integer box is at most one.
Thus each exterior factor contributes at most
\((1-q_v^{-(k-1)})^{-1}\).
Their product is bounded by
\[
 \zeta_{F_0}(k-1)\le\zeta(3\varrho+4)^f
                     \le 1+2^{-\varrho}\le1+b^{-6}.
\]
Here \(k-1\ge3\varrho+4\), \(f\le 2^{2\varrho}\) and
\(\log\zeta(a)\le2^{1-a}\) for \(a\ge2\);
the last inequality uses the parameter bounds on \(b,n\).

At \(T\) the Fourier integral is exactly the
norm-fiber integral in
Section~\ref{sec:finite-common-entry}, since its
skew parameter is dual to the norm-value Haar
with integer mass one. For absolute convergence of
the Fourier inversion, decompose the compactly
supported test into finitely many shifted boxes
\(x_0+cR_v^k\) on each orbit of places, using products
of such boxes across \(T\). After the substitution
\(x=x_0+cx'\), the same squaring argument bounds
the integral by the conductor index for frequency
\(c\bar c b\), with the additional box volume
factor.

In the squared modulus use the difference variable
\(d=x'-x''\) for the two scaled box coordinates.
The shift multiplies each outer \(d\)-term by the
unit phase of the cross term in \(x_0,cd\). The inner
\(x''\)-average has the linear frequency
\(c\bar c b d\), so it vanishes off the same conductor
annihilator as in the centered box. Taking absolute
values after this cancellation gives the stated
bound. The skew integral is finite by \(k-1>1\).
For every finite \(v\), the image \(\beta_v\) of the nonzero rational norm is nonzero.
At \(h(y,y)=\beta_v\), the differential of the norm and a right inverse are
\[
   u\longmapsto\operatorname{Tr}_{E_v/F_{0,v}}h(y,u),
   \qquad a\longmapsto a\tau\beta_v^{-1}y
                 \quad\bigl(\operatorname{Tr}_{E_v/F_{0,v}}\tau=1\bigr),
\]
where \(E_v=E\otimes_{F_0}F_{0,v}\). The norm is therefore a submersion,
also at split and dyadic places. Fourier inversion gives the same continuous
fiber measure as the norm charts.

Outside \(T\), \(\beta\) is integral because \(N,t\)
are units there. The Euler-product calculation
can therefore first be made with integral skew
frequencies at all but finitely many places, each
such integral box contributing one in the normalized
measure, and then extended by the preceding bounds
on the absolute integrals.
In total,
\begin{equation}\label{eq:siegel-finite-density-bound}
 |\mathcal D_f(F_t,\beta)|
 \le (1+b^{-6})v_E^k
     \int_{h(y,y)=\beta}
         \Psi_t(e(t,y))\,d\nu_{\beta,T}(y).
\end{equation}

Let \(Q_t\) be the sum against \(\mathcal G_t(p,q)\)
of the unnormalized finite last-entry densities
of the two heads. By the definition of \(\Psi_t\) and
the terminal disintegration, it is nonnegative and
\[
 \int_{h(y,y)=\beta}\Psi_t(e(t,y))\,d\nu_{\beta,T}(y)
      =\operatorname{md}(\pi_T)Q_t=N^{-f}Q_t.
\]
Indeed \(\operatorname{md}(\pi_T)^2=\operatorname{md}(N)
=N^{-2f}\), since \(\pi_T\bar\pi_T=N\), \(T\) is
conjugation-stable, and \(N\) is a unit off \(T\).
Together with the \(N^{-f(k-1)}\) from
\(\prod_v\Phi_v(\beta)^{k-1}\), this gives the constant
\[
 C_{\rm S}=|D_E|^{1/4}v_E^k
             \left(\frac{\pi^k}
                               {(k-1)!\,N^k}\right)^f .
\]
By positivity the sum of \(\Psi_t(e)\) over the
selected pairs \((c,v_0)\) is bounded by
\eqref{eq:siegel-class-density}. Consequently
\eqref{eq:fixed-tail-to-siegel} and
\eqref{eq:siegel-finite-density-bound}, with \(G(t)>0\),
give the fixed-entry estimate
\begin{equation}\label{eq:open-fixed-entry-bound}
 R_0^2\sum_{(c,c',s,L):\,t_L=t}
       \|B^\flat_{c,c',s,L}\|^2
     \le (1+b^{-6}) C_*d_C C_{\rm S}\,
                     \frac{Q_t}{\mathcal R_Z}.
\end{equation}
This applies to the original cut blocks on any
finite set at \(t\), so the bound holds for their
nonnegative sum.

\subsection{Adelic summation of the common-entry forms}
\label{sec:adelic-common-entry-sum}

\sectionopening{In this subsection, we multiply the finite and real Fourier estimates with the same
quotient measures. The local bounds from
Sections~\ref{sec:finite-shell-reduction} and~\ref{sec:real-shell-sum}
then lead to the open-cell estimate of
Section~\ref{sec:open-equal-link-bound}.}

Since \(n=\varrho+1=m/2\), Section~\ref{sec:datum} gives
\(N\le b^{25m}=b^{50n}\le b^{60n}\).
At depth \(i\), take the product of the real
forms \(J_{v,i}\) and of the finite form
\(\mathcal I_i^T/\mathcal R_Z\) at weight one.
At depth \(n=\varrho+1\) use the finite last-entry
density in place of \(\mathcal I_n^T\).
Write the resulting form as \(J_i^{\rm ad}\).
For a rational entry \(t\in\mathcal E\), use its
scale \(a_{v,i}\Phi_v(t)\) at \(v\), with
\(a_{v,i}=s_{v,i}\) of Section~\ref{sec:fixed-tail-comparison},
and \(t_T\) at the finite places. These coordinates also
define the scaled heads of a rational tuple.

Write \(W_i(p)\) for the product of the real head weights
in Section~\ref{sec:real-shell-sum} and the finite head
weight in Section~\ref{sec:finite-shell-reduction}.
Define \(w_i=\sum_{p\in\mathcal E^i}W_i(p)\) and
\[
 \begin{split}
 D_i&=\sum_{\substack{p,q\in\mathcal E^i\\
                              p_{i-1}=q_{i-1}}}
                          \Re J_i^{\rm ad}(p,q)\quad (i\ge1),\\
 D_0&=\Re J_0^{\rm ad}
 \le M_0=(1+b^{-6})b^{-6k|\mathcal A|}
                  \prod_v\frac{1+b^{-10}}{\deg_v}.
 \end{split}
\]
The bottom bound uses the original \(Z\) and the real
formal degrees \(\deg_v\), by
Sections~\ref{sec:finite-selected-bottom}
and~\ref{sec:real-marked-filling}. At each selected split pair,
the finite bound uses the index \(q^r-1\) for either a
vector or a covector stabilizer. Since the bottom masses
factor over conjugate pairs, the same bound applies to
every mixed choice of the two kinds of stabilizer.
For \(0\le i<n\), let \(F_i(x)\) be the real part
of the sum of \(J_{i+1}^{\rm ad}(p\mathbin{\|}x,q\mathbin{\|}x)\)
over the two proper heads in \(\mathcal E^i\).
Here \(x\) is a common entry on the product of the
real places and \(T\), and \(\mathbin{\|}\) appends that
entry in local coordinates.

We may replace a zero
complex component or a zero component in a local field \(E_w\), \(w\in T\),
by one in forming a head. Such replacements concern
null sets for the integrals and do not affect the
nonzero rational samples.

For fixed \(x\) with nonzero field components, append a common
suffix \(u\) of length \(n-i-1\). Denote the resulting top matrix by
\[
 K_{pq}(x,u)=J_n^{\rm ad}(p\mathbin{\|}x\mathbin{\|}u,
                             q\mathbin{\|}x\mathbin{\|}u),
 \qquad p,q\in\mathcal E^i .
\]
When the suffix is empty, use unit mass. Each local matrix is a
Gram matrix at the common last entry. Their entrywise product is
the Gram matrix of the tensor products of the local vectors.
Thus \(K_{pp}\ge0\) and \(|K_{pq}|^2\le K_{pp}K_{qq}\).
By Tonelli and successive applications of the common-entry identity
on the diagonal,
\[
 \int K_{pp}(x,u)\,du
       = J_{i+1}^{\rm ad}(p\mathbin{\|}x,p\mathbin{\|}x)<\infty .
\]
Cauchy--Schwarz now gives
\(\int |K_{pq}|\,du\le(\int K_{pp}\,du\int K_{qq}\,du)^{1/2}\).
The same diagonal calculation with \(x\) included among the
integrated coordinates has value \(J_i^{\rm ad}(p,p)<\infty\).
Thus Fubini applies to every entry both for the suffix alone
and for the full set of common coordinates. It gives
\[
 F_i(x)=\int\sum_{p,q}K_{pq}(x,u)\,du\ge0,\qquad
 \int F_i=\Re\sum_{p,q\in\mathcal E^i}J_i^{\rm ad}(p,q).
\]
The integrand in the first identity is a squared norm.
For almost every \(u\) its field components are nonzero, and
the top matrix entries are continuous in \(x\) near each
prescribed rational point. Fatou's lemma therefore gives lower
semicontinuity of \(F_i\) at those points. For a last entry \(t\) with \(|\Phi_v(t)|>N\) at
every real place, the nonnegative summand of \(D_n\) at
\(t\) is \(Q_t/\mathcal R_Z\) of
Section~\ref{sec:fixed-tail-average}.

Extend \(F_i\) to the adeles by setting
\[
 G_i(z)=\mathbf1_{\{z_f\text{ integral off }T\}}\,
               F_i((a_{v,i}z_v)_v,z_T),\qquad
 P_i=\frac{v_E}{\prod_v a_{v,i}^2}.
\]
The additive Haar has \(E\) of covolume one, as in
Section~\ref{sec:fixed-tail-average}.
The Fourier coefficient at rational \(y/\delta_E\)
vanishes unless \(y\) is integral off \(T\), since the
integral exterior translations preserve \(G_i\).
For such \(y\) a change of variables in the Fourier
integral gives \(P_i\) times the transform of \(F_i\)
at
\[
 \xi_v=\frac{2\pi i}{\Phi_v(\delta_E)a_{v,i}}\Phi_v(y),
                         \qquad \xi_T=y_T .
\]
If \(S_i\) denotes the complex sum defining \(F_i=\Re S_i\), then
\[
 \widehat F_i(\xi)
 =\tfrac12\bigl(\widehat S_i(\xi)
                +\overline{\widehat S_i(-\xi)}\bigr).
\]
The character estimates at \(\xi\) and \(-\xi\) have the same bound.
The factor \(P_i\) is the real area Jacobian times
the finite integer-box mass, since the projected
finite integer box has mass one in the local forms.
The sign convention is the standard adelic Fourier
coefficient on the quotient with the normalized local
characters of Section~\ref{sec:fixed-tail-comparison}.
At zero frequency this is \(P_i\int F_i\).

\subsubsection{The sum over nonzero frequencies}
\label{sec:adelic-nonzero-frequencies}

\sectionopening{In this subsection, we combine the finite bounds of Section~\ref{sec:finite-shell-reduction} with Lemma~\ref{lem:marked-real-frequency-decay}.}

Set \(K_*=k-n^7\),
\(X_v=|\kappa_v|^{2\varrho+1}/(MN)\),
\(B_{\rm fr}=b^{23(2\varrho+1)}\), and
\[
 \mathcal D_{\rm dec}=\prod_v\Theta\,X_v^{K_*},
\]
where \(\Theta\) is the constant in \eqref{eq:real-shell-total}.
For a nonzero \(y\) integral off \(T\), its finite
denominator index \(D(y_T)\) is the absolute norm of
its denominator ideal \(\mathfrak b_y\).
The product formula gives
\(\operatorname{md}(y_T)^{-1/2}\le\prod_v|\Phi_v(y)|\);
the exterior moduli are at most one.
Write \(j=i\) for the Poisson frequency and \(j=i-1\) for
unequal last entries. In either case \(\xi_v=c_v\Phi_v(y)/a_{v,j}\),
with \(|c_v|^{-1}=|\kappa_v|/M\) in the first case and
\(c_v=M\) in the second. Since \(1\le|\kappa_v|\),
\(a_{v,j}/|c_v|\le X_v\le B_{\rm fr}\). The product formula gives
\[
 \operatorname{md}(y_T)^{-K_*/2}\prod_v|\xi_v|^{-K_*}
 =\prod_{\substack{w\nmid\infty\\w\notin T}}|y|_w^{K_*/2}
       \prod_v(a_{v,j}/|c_v|)^{K_*}
 \le\prod_v X_v^{K_*}.
\]
For the residual real damping use
\[
 \min(1,|\xi_v|^{-1})^6
            \le B_{\rm fr}^6\max(1,|\Phi_v(y)|)^{-6}.
\]
Using \(D(y_T)^{-6}\le D(y_T)^{-3}\), multiply
\eqref{eq:finite-frequency-final} and the real bounds
\eqref{eq:real-frequency-final}. The resulting product before its real constant
\(\Theta^f b^{2000n^9 f}\) and its finite constant
\(b^{n^9 f}\) is bounded by
\[
 \left(\prod_v X_v^{K_*}\right) B_{\rm fr}^{6f}
       \frac{\prod_v\max(1,|\Phi_v(y)|)^{-6}}
            {(\mathrm N\mathfrak b_y)^3}.
\]

For the sum of the last weights, fix a denominator
ideal \(\mathfrak b\). The elements with this denominator
lie in the \(\mathrm N\mathfrak b\) cosets of
\(\mathfrak b^{-1}/\mathcal O_E\).
In each coset, a product of complex half-unit squares
contains at most one element, since a nonzero integral
difference cannot have modulus less than one at all
complex places. If \(z\) lies in a square with corner
\(s\), \(\max(1,|s|)\le2\max(1,|z|)\).

There are at most \((4R+1)^2\le25R^2\) such corners
of modulus at most \(R\ge1\), by packing disjoint
discs of radius \(1/4\).
The sum of \(\max(1,|s|)^{-6}\) over corners is then
at most \(6\int_1^\infty25R^{-5}\,dR<38\).
Summing first over the cosets and then the ideals gives
\[
 \sum_{0\ne y\in E}
      \frac{\prod_v\max(1,|\Phi_v(y)|)^{-6}}
           {(\mathrm N\mathfrak b_y)^3}
 \le(64\cdot38)^f\zeta_E(2)
 \le(64\cdot38e^4)^f .
\]
Since \(64\cdot38e^4\le b^3\) and
\(3+138(2\varrho+1)\le n^9\), the common frequency
sum, including its real and finite constants, is
bounded by
\[
 \varepsilon_0=b^{2002n^9 f}\mathcal D_{\rm dec}.
\]
It follows that the nonzero Fourier coefficients of the
extension have absolute sum at most
\(P_i\varepsilon_0 w_i^2\).

For completeness, one-sided Poisson at the chosen
entries follows directly from periodization. The
nonnegative \(G_i\) is integrable, so its periodization
over \(E\) is integrable on the compact additive
quotient. Its Fourier coefficients are those just
computed. Absolute summability makes their Fourier
series continuous, equal almost everywhere to the
periodization by uniqueness of Fourier coefficients.
Near the identity in a quotient chart, the periodization
dominates the sum over the finitely many selected
rational translates of \(G_i\).

Lower semicontinuity at
those translates gives the same inequality at the
identity against the continuous representative.
Consequently
\[
 D_{i+1}\le P_i\left(\Re\sum_{p,q\in\mathcal E^i}
                        J_i^{\rm ad}(p,q)
                       +\varepsilon_0 w_i^2\right).
\]
In the unrestricted sum, equal last entries give \(D_i\).
For two different last entries \(t,t'\), take
\(y=(t^{-1}-{t'}^{-1})/M\). It is nonzero and integral
off \(T\), and supplies precisely the unequal-head
frequency: \(y_T\) and \(M\Phi_v(y)/a_{v,i-1}\)
at the indicated places. The singleton version of
the frequency sum therefore bounds that pair by
\(\varepsilon_0 W_i(p)W_i(q)\).
There is no unequal contribution at \(i=0\).
Thus for \(0\le i<n\),
\[
             D_{i+1}\le P_i(D_i+2\varepsilon_0 w_i^2).
\]

A head of nonzero weight has integral partial products
\(\delta_j\) at \(T\). Every head entry belongs to
\(\mathcal E\), whose elements are units off \(T\) by
Section~\ref{sec:fixed-tail-comparison}; hence each
\(\delta_j\) is integral globally and a unit off \(T\).
At each \(v\), the initial segments of the scaled head have
modulus at most \(b^{60n^2}\). The inverse of the
product of their scales is at most \(N^i\le b^{60n^2}\).
Hence \(|\Phi_v(\delta_j)|\le b^{120n^2}\).
For an initial segment with scale product \(c_v\), the finite
weight uses
\(\operatorname{md}(\delta_{j,T})^{-1/2}
=\prod_v|\Phi_v(\delta_j)|\).

The real factors for this initial segment, before raising
them to the power \(n^6\), give the product
\[
              \prod_v\max\{|\Phi_v(\delta_j)|,c_v^{-1}\}.
\]
It follows that \(W_i(p)\le b^{120in^8 f}\).
A head is recovered from its partial products.
Packing these integer tuples using the maximum complex
modulus gives at most
\((1+2b^{120n^2})^{2if}\) heads of nonzero weight:
the difference of distinct tuples has modulus at least
one in some coordinate, so their radius-\(1/2\) polydiscs
have disjoint interiors.
Therefore \(w_i\le b^{130n^9 f}\).
Also \(a_{v,i}\le b^{46\varrho}\) and
\(v_E\ge b^{-f}\) by the root discriminant bound.
Hence \(\prod_{j<i}P_j\ge b^{-100n^2 f}\)
and \(w_i^2\le b^{400n^9 f}\prod_{j<i}P_j\).

Each \(P_j\) is positive. Dividing the recurrence at depth \(i\)
by \(\prod_{j=0}^iP_j\) and summing gives
\[
 \frac{D_n}{\prod_{j<n}P_j}
   \le D_0+2\varepsilon_0\sum_{i<n}
             \frac{w_i^2}{\prod_{j<i}P_j},
 \qquad \prod_{j<0}P_j=1 .
\]
Let
\[
 \mathcal E_+=\{t\in\mathcal E:|\Phi_v(t)|>N
                                \text{ for every }v\mid\infty\}.
\]
With \(2n\le b^{n^9 f}\), we obtain
\begin{equation}\label{eq:adelic-top-sum-bound}
 \sum_{t\in\mathcal E_0}Q_t/\mathcal R_Z
 \le D_n\le
 \left(\prod_{i<n}P_i\right)
              (M_0+b^{2403n^9 f}\mathcal D_{\rm dec})
              \qquad(\mathcal E_0\subseteq\mathcal E_+).
\end{equation}
The first inequality follows from nonnegativity at each
common last entry. For a set \(\Omega\) of open residues in the prescribed stabilizer,
take any finite collection \(\mathcal F\) of original cut blocks
\((c,c',s,L)\) with \(s\in\Omega\) on the nonzero-discriminant set.
Take \(\mathcal E_0\) to contain their last entries.
Then \eqref{eq:open-fixed-entry-bound} gives
\[
 R_0^2\sum_{(c,c',s,L)\in\mathcal F}\|B^\flat_{c,c',s,L}\|^2
 \le (1+b^{-6})C_*d_C C_{\rm S}\!
         \left(\prod_{i<n}P_i\right)
                 (M_0+b^{2403n^9 f}\mathcal D_{\rm dec}).
\]
Taking the supremum over \(\mathcal F\) gives the same bound for
\(R_0^2\mathcal L(\Omega)\) in the notation of
Section~\ref{sec:full-orbital-blocks}.

\subsection{Consecutive masses of definite unitary lattices}
\label{sec:consecutive-unitary-masses}

\sectionopening{In this subsection, we compare the genus masses in two consecutive ranks, retaining the
integral automorphism weights. This supplies the factors used in
Sections~\ref{sec:fixed-tail-average}
and~\ref{sec:main-identity-moments}.}

Write \(\mu_j\) for the mass of the genus of the standard
positive definite Hermitian lattice \(\mathcal O_E^j\).
It is the sum of the reciprocals of the integral
automorphism orders over its isometry classes. For each
rank \(j+1\), the weighted count of pairs consisting of
a lattice in this genus and a marked norm-one vector
equals \(\mu_j\). Indeed such a vector \(w\) splits off
\(\mathcal O_Ew\) by the integral projection onto its line.

Over a split finite place the two components of a
norm-one vector are a vector and a covector of pairing
one, and an adapted basis sends them to the standard
pair. At an unramified nonsplit place the complement
is unimodular. In a unimodular Hermitian lattice
one can split off a unit-norm line by reduction:
if every residue norm vanishes, polarization using
all scalars and the nondegenerate residue trace
pairing forces the residue form to vanish.

This
works also in residue characteristic two.
Surjectivity of the norm on unramified local units
allows the unit on each diagonal line to be made one.
Thus the complement is standard locally. Rationally,
Witt extension carries the norm-one line to the standard
line in the standard Hermitian space. Conversely a
rank-\(j\) genus lattice with an adjoined marked standard
line belongs to the rank-\(j+1\) genus. These operations
give inverse isometries of the respective objects and
identify their automorphism groups.

Fix \(k\le j<r\), so \(j+1>2\). Apply the one-vector formula of
Section~\ref{sec:fixed-tail-average} at the full integral level,
with the indicator of the finite integer box and norm value one. Probability Haar weights each class
by its reciprocal automorphism order divided by the
total mass. The split-place and rank conditions hold as
before. Let \(x_j\) be the finite norm density divided by
\(v_E^{j+1}\), in the frequency Haar giving the codifferent
of \(F_0\) mass one. The formula gives
\[
 \frac{\mu_j}{\mu_{j+1}}
  = |D_E|^{1/4} v_E^{j+1}
             \left(\frac{\pi^{j+1}}{j!}\right)^f x_j .
\]
Write \(l=j+1\), and let \(q_v\) be the residue
cardinality at a finite place of \(F_0\). Put \(\chi_v=1\)
at a split place of \(E/F_0\) and \(\chi_v=-1\) at an inert
place. These exhaust the finite places by
Section~\ref{sec:different-additive-character-scales}.
Over the residue field the number of solutions of \(h(w,w)=1\) is
\[
 A_v=q_v^{2l-1}-\chi_v^l q_v^{l-1}.
\]
At a split place choose a nonzero vector and a covector taking
value one on it. At an inert place, for a nontrivial additive
character \(\psi\) and \(a\ne0\),
\(\sum_{z\in\mathbf F_{q_v^2}}\psi(a z\bar z)=-q_v\),
since every nonzero norm has \(q_v+1\) preimages.
Orthogonality gives \(A_v=q_v^{-1}(q_v^{2l}-(-q_v)^l)\).
The derivative \(u\mapsto\operatorname{Tr}(h(w,u))\)
at a solution takes the value \(\operatorname{Tr}(t)\) on \(u=tw\). The trace from
the split or unramified quadratic algebra is surjective.
This holds also in residue characteristic two. Each solution
therefore has \(q_v^{2l-1}\) lifts at every successive precision.
With the vector and norm-value integer boxes both of mass one,
the local density is \(q_v^{1-2l}A_v\).
The absolute convergence established in
Section~\ref{sec:fixed-tail-average} gives
\[
 x_j=\prod_{v\nmid\infty}(1-\chi_v^l q_v^{-l}),\qquad
 |x_j-1|\le\prod_{v\nmid\infty}(1+q_v^{-l})-1
                       \le\zeta_{F_0}(l)-1.
\]
For \(j\ge k\), using \(f\le2^{2\varrho}\),
\(k\ge4\varrho+12\) and
\(\log\zeta_{F_0}(l)\le f2^{1-l}\), one has
\[
 |x_j-1|\le2^{-\varrho},\qquad
 |\log x_j|\le 2^{1-\varrho}.
\]
Define
\[
 \sigma_{v,l}=
  \frac{(2\pi)^l}{|\Phi_v(\delta_E)|^{l-1/2}(l-1)!},
 \qquad
 \mathrm{fr}_v=N^k\prod_{j=k}^{r-1}\sigma_{v,j+1}.
\]
Since \(\prod_v|\Phi_v(\delta_E)|=\sqrt{|D_E|}\),
the mass identity reads
\(\mu_j/\mu_{j+1}=x_j\prod_v\sigma_{v,j+1}\).
The marked sizes \(N\ge b^m\), \(\log b=O(x^\epsilon)\),
\(m\ge\sqrt x\), \(f\le x^{12}\), and \(r-k=m-1\) give
\[
 (r-k)2^{1-\varrho}+4f/N\le\log(1+b^{-9})
\]
for all sufficiently large \(x\), since each term on
the left is \(o(b^{-9})\).
Taking the product over \(k\le j<r\) and using
\(\log(N^k/(N^k-1))\le2/N\) yields
\begin{equation}\label{eq:consecutive-frame-masses}
 \left(\prod_v\mathrm{fr}_v\right)\mu_r
     \left(\frac{N^k}{N^k-1}\right)^{2f}
       \le (1+b^{-9})N^{kf}\mu_k .
\end{equation}

\subsection{The class count and the unipotent cutoff measure}
\label{sec:marked-class-covolume}

\sectionopening{In this subsection, we compute the change in counting measure from the integral stabilizer
to the source level subgroup. Its finite covolume combines with the
orbital measure of Section~\ref{sec:period} in the moment comparison
of Section~\ref{sec:main-identity-moments}.}

Let \(K_X\) be the stabilizer of \(\widehat{\mathcal O}_E^k\)
in \(H(\mathbb A_f)\), and let \(H_{\rm int}\) be its subgroup
preserving the ambient marked lattice. The glued-column
calculation of Section~\ref{sec:fixed-tail-comparison} shows
that \(H_{\rm int}\) is the last-covector stabilizer modulo \(\pi_N\).
At each of the \(f\) marked places above \(N\), reduction
from the split integral factor to \(\mathrm{GL}_k(\mathbb F_N)\)
is onto: lift the matrix over the valuation ring and put
its inverse transpose at the conjugate place. The group
of matrices over \(\mathbb F_N\) acts transitively on its
\(N^k-1\) nonzero covectors. The marked congruence at the two
primes dividing \(M\) is independent of these conditions on the covectors since \(N\nmid M\). Thus
\[
 [K_X:H_{\rm int}]=(N^k-1)^f,
 \qquad [H_{\rm int}:J_H]=|\bar H|.
\]
If a class at \(K_X\) has stabilizer \(\Gamma\), its fiber
at \(J_H\) is \(\Gamma\backslash K_X/J_H\).
The stabilizer acts freely on this fiber before quotienting,
by Section~\ref{sec:ramified-source}. Summing the fiber
sizes over the classes at \(K_X\) gives
\begin{equation}\label{eq:marked-source-class-count}
 d_C=|\bar H|(N^k-1)^f\mu_k .
\end{equation}

For the class cutoff let
\(B_c=h_c^{\rm rat}B_{\pi_N}=B_{\pi_N}h_c\) be the
original finite adelic lattice basis in the rational basis
\(e_a; x_j,z; e_a^*\). Thus \(U_c\) consists of the rational
unipotents congruent to one modulo \(M\) in this basis.
Here reduction modulo the rational integer \(M\) is
equivalent to reduction at the marked half of its split
places, by unitarity at the conjugate places. Use
\(a_{v,a}=s_{v,a}\) of Section~\ref{sec:fixed-tail-comparison}.
At a real place, write \(b_{v,j}\) for the scale of a basis
column. The scales on \(e_a,e_a^*\) are
\(\kappa_v^{\varrho-a}/\sqrt N\) and its inverse, those
on \(x_j\) are one, and that on \(z\) is \(N^{-1/2}\).
The real image of a rational matrix is conjugated by
this diagonal change of basis.

The free entries of covector \(e_a\) are at \(e_b,e_b^*\) for
\(b>a\) and in the middle block. Write
\(r_a=k+1+2(\varrho-1-a)\) for their number. The other
coordinate in this covector is the imaginary part at \(e_a^*\).
To obtain the coordinate chart, take the product
of the real Heisenberg factors at \(0,\ldots,\varrho-1\)
in that order. On \(F_a^\perp/F_a\) for \(F_a=\langle e_b:b<a\rangle\), the
earlier factors act trivially. With the later
factors fixed, the free covector from the factor at \(a\)
is \(-h(w,\cdot)\) on the remaining space, composed with
the later isometry, and its imaginary coordinate is the
imaginary part of the Heisenberg center in the half-trace
chart.

The later factors fix \(e_a^*\). The Gram matrix
on the remaining space in the normalized basis is a
signed permutation matrix. Thus the covector map and
composition with the later isometry have real Jacobian
of absolute value one, and the center also has Jacobian
one. Descending in \(a\) gives the inverse chart and shows
that the original product of Heisenberg Haar measures is
ordinary product Lebesgue measure in these coordinates.

Let \(B_{c,a}\) be the block of \(B_c\) on the free
columns of covector \(a\). The earlier basis and dual
columns of \(B_c\) are unchanged, so the free covector of
\((u-1)/M\) for \(u\in U_c\) lies in
\[
 L_{c,a}=\{\ell\in E^{r_a}:\ell B_{c,a}
                                      \in\widehat{\mathcal O}_E^{r_a}\}.
\]
Every such free covector is attained with all later source space
coordinates zero. Extend \(\ell\) by zero and write it
as \(h(\omega,\cdot)\) in the original rational Gram
form, conjugate-linear in the first argument.

The class lattice is self-dual because the glued vector and \(z\)
span a plane with Gram determinant \(-1\), and the
other summands are unimodular. Thus \(\omega\) lies in it.
In particular \(h(e_a,\omega)=0\). Choose an integral
trace-one scalar \(\tau\), which exists since \(E\)
contains the sixth roots of unity. For an integral
skew scalar \(s\) put \(C=Ms-M^2\tau h(\omega,\omega)\).
The map
\[
 g(w)=w+M e_a h(\omega,w)-M\omega h(e_a,w)
                                 +C e_a h(e_a,w)
\]
is an isometry.

The change in the pairing on two vectors
is \((C+\bar C+M^2h(\omega,\omega))\) times the product
of their two \(h(e_a,\cdot)\) coordinates with conjugation
on the first, and hence zero. It is integral and
congruent to one modulo \(M\) in the class lattice.
Its free covector at \(a\) is \(M\ell\). Its changes in
other top covectors are confined to column \(e_a^*\),
which is neither free nor central in any covector \(b>a\).

Setting \(\omega=0\) realizes every central shift
\(Ms\). Conversely with the free covector at \(a\) zero,
that center entry is skew: multiplication of the
matrix with its adjoint gives
\(CA^*+AC^*+BJ_0^{-1}B^*=0\) for the upper blocks \(A,B,C\) and the middle Gram \(J_0\).
Here covector \(a\) of \(A\) is the identity covector and
that of \(B\) is zero. The center entry divided by
\(M\) is integral since \(e_a^*\) is an unchanged
class-basis column.

These lattices in the successive coordinates give a
strict right fundamental domain. To see the translation
rule, if all covectors of \(u\in U_c\) with index \(b>a\)
have their coordinates zero, its matrix on the tail
quotient after \(a\) is the identity, by the real chart
just described. Thus right multiplication by \(u\) adds
its free coordinates in covector \(a\), leaving the later source spaces
unchanged.

If its free coordinates in covector \(a\) also
vanish, the tail block including covector \(a\) has
\(A=I\) and \(B=0\); its \(C\) is skew-Hermitian.
In this block the other entries in column \(e_a^*\)
vanish, so right multiplication adds the central
coordinate. Reduce in descending order of the covectors, free
coordinates before center, to half-open fundamental
parallelepipeds of the two additive lattices. The
isometries above supply every needed translation.
For uniqueness, compare two such reduced points
in a right coset, starting at the last covector.
The change in each successive coordinate belongs
to its lattice, and the parallelepiped forces it to
be zero. The coordinate chart then identifies the
points.

The middle determinant of \(B_{c,a}\) is
\(\det(c^\circ)/\bar\pi_N\), since the glued column replaces
\(x_{k_0}\) by \(x_{k_0}/\bar\pi_N+z/N\).
Its finite modulus is \(N^f\): the unitary determinant
has modulus one and \(\pi_N\bar\pi_N=N\).
Hence the rational lattice \(L_{c,a}\) has Minkowski
covolume \(N^fv_E^{-r_a}\), using the finite box under
\(B_{c,a}^{-1}\) and the covolume-one additive adelic Haar.
The real changes of variables in that covector have complex
scales \(M b_{v,j}/b_{v,e_a}\). The scales at the two
columns of every later hyperbolic pair cancel, while
the \(z\)-column has squared scale \(N^{-1}\).
Thus the free and central covector measures of the box are
\[
 \left(v_E^{-1}\prod_v\frac{M^2}{a_{v,a}}\right)^{r_a},
 \qquad |D_E|^{1/4}\prod_v\frac{M}{a_{v,a}},
\]
respectively. For the second formula, the skew integers
are \(i\mathcal O_{F_0}\), with imaginary components
equal up to signs to the embeddings of \(F_0\).
The unscaled center has covolume
\(\sqrt{|D_{F_0}|}=|D_E|^{1/4}\).

Put \(d_U=\sum_a r_a=\varrho(k+\varrho)\) and
\(\Lambda_0=\prod_{v,i<n}a_{v,i}^{k+2(\varrho-i)}\).
At each split residue pair of characteristic \(p\mid M\)
the free covectors and centers have \(2d_U+\varrho\)
scalar coordinates over \(\mathbb F_p\).
All choices lift to the local integer lattice: use the
paired block chart, with the quadratic correction
given by an integral trace-one scalar in the center.
At the primes dividing \(M\) the middle lattice is
unmodified since \(N\) is a unit. Thus
\(m_U=M^{f(2d_U+\varrho)}\). Multiplication of the
covector measures, using \(r_a+1=k+2(\varrho-a)\) and
\(a_{v,\varrho}=1/N\), gives
\begin{equation}\label{eq:marked-unipotent-covolume}
 \nu\Lambda_0=m_U N^{-kf}v_E^{-d_U}|D_E|^{\varrho/4}.
\end{equation}
The inverse of the right fundamental box is a left
fundamental box of equal measure, by unimodularity.
Since the translates of the marked nonnegative cutoff
\(\beta_c\) sum to one as in Section~\ref{sec:period},
Tonelli gives \(\int_U\beta_c(u y)\,du=\nu\) for every
\(y\), in the specified real Haar. The value is
independent of the original class \(c\).

\subsection{The main and identity moments on the marked source}
\label{sec:main-identity-moments}

\sectionopening{In this subsection, we express both normalization constants using the source class count
and the dimensions of the real compact types. The mass comparison of
Section~\ref{sec:consecutive-unitary-masses} ensures that the ratio
used in Section~\ref{sec:full-orbital-blocks} is for the same measure.}

Write \(d_B=\prod_v|I_v|\). The source classes are free at
\(J_H\), and each class value is the tensor product of
the compact types of Section~\ref{sec:real-marked-filling}.
Thus \(d_X=d_Cd_B\). From \(|H_R|=m_U|\bar H|\) and
\eqref{eq:marked-source-class-count}, the definitions of
Section~\ref{sec:full-orbital-blocks} give
\[
 R_*:=\frac{D_{\rm main}}{D_{\rm id}}
   =\frac{d_B(N^k-1)^f\mu_k}{\mathcal B\mu_r m_U}.
\]
Set \(B=\log b\), \(Q_0=M\operatorname{rd}(E)/(2\pi)\),
and let \(S_\kappa\) be the sum of the logarithms of
the weights of Section~\ref{sec:datum} over the \(f\)
infinite places. The marked choice of \(N\) reads
\[
 \log N=mS_\kappa/f+(m-1)\log Q_0-\tfrac{15}{2}B+\delta,
 \qquad 0\le\delta\le\sqrt B .
\]
Set
\[
 W_*=\log\mathcal B+f\sum_{l=k-1}^{r-1}\log(l!),
 \qquad
 \varepsilon_m=\log(\mu_k/\mu_r)
                   -\sum_{j=k}^{r-1}\sum_v\log\sigma_{v,j+1}.
\]
Section~\ref{sec:consecutive-unitary-masses} gives
\(|\varepsilon_m|\le(m-1)2^{1-\varrho}\).
Lemma~\ref{lem:formal-degree-weight-comparison} gives
\[
 |km S_\kappa-W_*|
       \le m^2 f B + fmr/x .
\]
Using \(\sum_{j=k}^{r-1}(j+1)=(m-1)(k+\varrho+1)\)
and \(m_U=M^{f\varrho(2k+2\varrho+1)}\), the factorials
in the moment ratio cancel except at \(k-1\).
More explicitly,
\[
\begin{split}
 \log R_* &-fk(\log M-\tfrac{15}{2}B)
                    -\log\bigl(d_B((k-1)!)^f\bigr)\\
 &= fk\delta+f\log(1-N^{-k})+\varepsilon_m
    +kmS_\kappa-W_*\\
 &\quad-f(m-1)
   \left(\varrho\log Q_0+
          \log\frac{\sqrt{\operatorname{rd}(E)}}{2\pi}\right).
\end{split}
\]
The right side is \(o(fkB)\). Indeed the first term is
at most \(fk\sqrt B\), the second has absolute value
at most \(2f/N\), and the last term is \(O(fm^2B)\)
by the parameter bounds on \(Q_0\) and the root discriminant.
Here \(m^2/k=O(x^{-4})\) and \(r/k\) is bounded.

In the marked compact type, the dimension of the
symmetric-power representation of weight \(a_v\) is
\(\binom{a_v+k-1}{k-1}\). For \(a_v\le a=xb\) it is
at most \((a+k)^k\), also when \(a_v=0\).
Since \((a+k)k\le b^{5/4}\) for large \(x\),
\[
 1\le d_B((k-1)!)^f\le b^{5kf/4}.
\]
Using the logarithmic error bound \(fkB/4\) and
\(M\ge b^{20}\) now gives
\begin{equation}\label{eq:marked-main-identity-ratio}
 b^{11kf}D_{\rm id}\le D_{\rm main}
                   \le (M/b^6)^{kf}D_{\rm id}.
\end{equation}

\subsection{The open-orbit bound at equal parameters}
\label{sec:open-equal-link-bound}

\sectionopening{In this subsection, we insert the adelic estimate of
Section~\ref{sec:adelic-common-entry-sum} into the normalized open
orbital sum. The mass identities in
Sections~\ref{sec:consecutive-unitary-masses}
and~\ref{sec:main-identity-moments} determine its constant.}

\begin{proposition}[Open-orbit bound for a prescribed stabilizer]\label{prop:marked-open-orbital-bound}
Let \(\Omega\) be a finite set of open residues in the marked stabilizer
\(\Gamma_{\mathcal A}\). On the nonzero-discriminant set, the cut blocks
over these residues satisfy
\[
 \nu^{-2}\mathcal L(\Omega)\le
   (1+b^{-4})b^{-6k|\mathcal A|}D_{\rm main}.
\]
For each residue it includes all rational links, with the squared norm
taken separately for each link of the cut kernel. Passage to the
uncut kernel uses \eqref{eq:marked-full-cut-square}.
\end{proposition}

\begin{proof}

Set \(\Delta_0=R_0^{-2}\prod_{i<n}P_i\) and
\(C_0=C_*d_C C_{\rm S}\). The definitions of \(R_0\) and
\(P_i\) give the exact ratio
\[
 \Delta_0=\frac{v_E^n}{c_G^f}
                         \left(\frac{d_B}{\Lambda_0}\right)^2.
\]
The successive unitary compact volumes in the floor Haar
satisfy \(\operatorname{vol}U(l)/\operatorname{vol}U(l-1)
=2\pi^l/(l-1)!\), the unit sphere area. Hence from the
formulas for \(c_G\), \(\mathrm{fr}_v\) and \(C_{\rm S}\),
\[
 \left(\prod_v\mathrm{fr}_v\right)c_G^f |D_E|^{\varrho/2}
      =C_{\rm S} N^{2kf}v_E^{n+2d_U}.
\]
For this substitution use
\(\prod_v|\Phi_v(\delta_E)|=|D_E|^{1/2}\) and
\(\sum_{l=k+1}^r l=(2\varrho+1)(k+\varrho+1)\).
Using \(C_*=m_U^2|\bar H|\) and
\eqref{eq:marked-unipotent-covolume} now gives
\[
 C_0\Delta_0
  =\nu^2|\bar H| d_C d_B^2\prod_v\mathrm{fr}_v
  \le (1+b^{-9})\nu^2 D_{\rm main}\mathcal B .
\]
Indeed, dividing the equality by
\(\nu^2D_{\rm main}\mathcal B\) and using
\eqref{eq:marked-source-class-count} gives
\[
 \frac{\mu_r\prod_v\mathrm{fr}_v}{(N^k-1)^f\mu_k}
   =\left(\frac{N^k}{N^k-1}\right)^f
        \prod_{j=k}^{r-1}x_j^{-1}
   \le (1+b^{-9})(1-N^{-k})^f
\]
by \eqref{eq:consecutive-frame-masses}. At each split place of
\(F_0\) over \(N\), the inverse product in this ratio, including
\((1-N^{-k})^{-1}\) from the covector index, is
\(\prod_{l=k}^{r}(1-N^{-l})^{-1}\). In the original floor Haar,
the corresponding compact volume has the reciprocal value.
Indeed the last floor has rank \(k+1\), and the two components of
\(z\) are primitive since \(h(-x_{\rm gl},z)=1\) for the glued
column \(x_{\rm gl}=x_{k_0}/\bar\pi_N+z/N\). In split coordinates
a primitive column and covector of pairing \(-N\) can be taken
to \(e_1\) and \((-N,1,0,\ldots,0)\) by an integral basis change.
Thus the residue count at the last floor is
\((N^{k+1}-1)(N^k-1)\). The pairing has surjective differential,
so division by \(N^{2k+1}\) gives the factors of ranks \(k,k+1\).
The earlier isotropic floors give the factors of ranks \(k+2,\ldots,r\)
by the same split count as in
Lemma~\ref{lem:marked-finite-fixer-mass}.

For the decay term, put \(s=\sqrt{\operatorname{rd}(E)}\)
and \(X_*=Q_0^{2\varrho+1}/(MN)\), so that
\(\prod_v X_v=X_*^f\). Write \(h=2\varrho+1\) and
\(S=\sum_{l=k+1}^r l=h(k+\varrho+1)\). The sphere areas give
\[
 \Theta\prod_{l=k+1}^r\sigma_{v,l}
    =2^{S-h}\pi^{hk}|\Phi_v(\delta_E)|^{-S+h/2}.
\]
Use \(D_{\rm id}=m_U|\bar H|d_Cd_B\),
\(m_U=M^{f\varrho(2k+h)}\),
\(\prod_v|\Phi_v(\delta_E)|=s^{2f}\) and \(Q_0=Ms^2/(2\pi)\).
Then
\[
 \frac{C_0\Delta_0\mathcal D_{\rm dec}}{d_BD_{\rm id}\nu^2}
 =\frac{\mathcal D_{\rm dec}}{m_U}\prod_v\mathrm{fr}_v
 =\left((2/M)^{\varrho h}s^{-h^2}X_*^{-n^7}\right)^f
 \le b^{n^9 f}.
\]
Here \(M\ge2\), \(s\ge1\) and
\(X_*^{-1}\le MN\le b^{23+60n}\) since \(Q_0\ge1\).
For large \(n\), \((23+60n)n^7\le n^9\).
Also \(d_B\le b^{2kf}\), \(|\mathcal A|\le f\), and
\(k\ge512000n^9\) by the rank bounds. Consequently
\[
 2404n^9 f+2kf+10+6k|\mathcal A|\le 11kf.
\]
Applied to \eqref{eq:marked-main-identity-ratio},
this gives
\[
 C_0\Delta_0 b^{2403n^9 f}\mathcal D_{\rm dec}
          \le b^{-10}\nu^2 b^{-6k|\mathcal A|}D_{\rm main}.
\]

For any finite set of open cut blocks on the
nondegenerate orbital set, combine the two estimates
with \eqref{eq:adelic-top-sum-bound} and the summed
fixed-entry bound immediately following it.
The degrees in \(M_0\) cancel \(\mathcal B\), and
\((1+b^{-10})^f\le1+b^{-9}\) for large \(x\)
since \(f/b\to0\).
The remaining multiplier on \(b^{-6k|\mathcal A|}D_{\rm main}\)
is at most
\[
 (1+b^{-6})\bigl((1+b^{-9})^2(1+b^{-6})+b^{-10}\bigr)
          \le 1+b^{-4}.
\]
For any choice of a vector or covector stabilizer at each place of
\(\mathcal A\), take the supremum over finite sets of blocks to obtain
\begin{equation}\label{eq:open-equal-link-established}
 \nu^{-2}\mathcal L(\Omega)\le
       (1+b^{-4})b^{-6k|\mathcal A|}D_{\rm main}
\end{equation}
on the open part of \(\Gamma_{\mathcal A}\) of
Section~\ref{sec:full-orbital-blocks}, with \(Z\) formed from those same
stabilizers as in Section~\ref{sec:finite-selected-bottom}.
\end{proof}

\section{Truncation, finite projections, and lattice pair counts}
\label{sec:orbital-pair-counts}

\sectionopening{In this section, we sum the truncation errors from Section~\ref{sec:real-cut-error},
control the residue projections, and count pairs of lattices in the
Petersson expansion. These estimates give the finite sums used in
Section~\ref{sec:orbital-cancellation-analysis}.}

\subsection{Reduced bases and the truncation error}
\label{sec:marked-full-to-cut}

\sectionopening{In this subsection, we choose representatives for rational isometries in the Petersson
expansion with controlled norms. This lets the real truncation
estimate of Section~\ref{sec:real-cut-error} be summed in the full
pairing of Section~\ref{sec:full-orbital-blocks}.}

Write \(B=B_{\pi_N}\) and let \(\gamma_f^{\rm rat}\) denote the
finite matrix in the rational Witt basis. Put
\(\gamma_f=B^{-1}\gamma_f^{\rm rat}B\). In the two class bases
of Section~\ref{sec:marked-class-covolume}, its matrix is
\[
 B_c^{-1}\gamma_f^{\rm rat}B_{c'}=h_c^{-1}\gamma_f h_{c'}.
\]
Write \(\mathcal T(c,s,c')\) for the rational isometries whose
matrix in these class bases preserves the integral lattice and
reduces to \(s\) modulo \(J\).
We specify the class cutoff used in the orbital series.
Set \(A=\langle e_0,\ldots,e_{\varrho-1}\rangle_E\). Write
\(F=(e_0,\ldots,e_{\varrho-1},z)\) for the ordered basis of
\(A\oplus Ez\) and \(U_c^0\) for its pointwise stabilizer in \(U_c\). The action of \(U_c\) on \(F\) has
image the upper unitriangular matrices whose strict
upper entries belong to \(M\mathcal O_E\).

The containment follows because the basis columns and
the top covectors are unchanged in the integral class basis.
For surjectivity, realize an elementary entry \(M a\)
at covector \(i\), column \(j>i\), by the integral Eichler
lift of Section~\ref{sec:marked-class-covolume}.
For \(f_j=e_j\) the coordinate covector \(e_j^\vee\)
is integral on the lattice. For \(f_j=z\), write \(c^\circ\) for the finite class
representative on \(X_0\). The coefficient of \(z\) in
the glued lattice basis on the middle space is
\[
 \ell_c(x+t z)=t-\pi_N^{-1}\bigl((c^\circ)^{-1}x\bigr)_{k_0}.
\]
It takes values zero and one on the glued column and on \(z\),
respectively, and vanishes on the other middle basis columns.
Extend it by zero on the hyperbolic pairs.
Approximate only its \(X_0^\vee\) entries by rational
scalars so the resulting covector stays integral on the
class lattice. This is possible by additive
approximation in the finite adeles, since the
finite integer box is open. The covector is supported
on the free columns of covector \(i\). Multiply it by
\(a\) and apply the Eichler lift. Its restriction
to the basis adds just the stated elementary entry.

Choose a measurable set \(P\) of representatives for
archimedean tuples modulo \(M\mathcal O_E\), bounded in
each coordinate by \(b^{26}\). The \(2f\) elements
\(\zeta_{q_1}^j\), \(\sqrt{-d}\zeta_{q_1}^j\) for \(0\le j<f\)
span a full sublattice of \(\mathcal O_E\) by linear
disjointness. Its multiple by \(M\) has a half-open
parallelepiped bounded by \(2fM\max(1,\sqrt d)\le b^{26}\).
On this parallelepiped the quotient of \(M\mathcal O_E\)
by the smaller lattice acts by translation and reduction.
Choose the lexicographically first point in each finite
orbit in real coordinates. This gives the measurable \(P\).

At each infinite place write the normalized columns
\(y_v^{-1}f_a\) as their unnormalized orthogonal
Gram--Schmidt columns times an upper unitriangular
matrix. Read the matrix \(T_{\mathrm{GS}}(y)\) back in the
rational basis by multiplying entry \(a,j\) by
\(b_{v,f_a}/b_{v,f_j}\).
Call \(y\) reduced if the strict upper entries,
as tuples over the infinite places, lie in \(P\).
Replacing \(y\) by \(u y\) multiplies \(T_{\mathrm{GS}}(y)\)
on the right by the inverse basis matrix of \(u\).

In fact such a column operation preserves the
orthogonalized vectors. Right multiplication reduces
each column in descending order of the covectors. The entry added
in covector \(i\) is a lattice shift plus terms determined
by covectors with larger index. The condition in \(P\)
determines that shift uniquely. Thus the elements of
\(U_c\) taking \(y\) to a reduced point form exactly
one coset of \(U_c^0\).

Multiply the reduced indicator
by a nonnegative cutoff for \(U_c^0\) whose translates
sum to one. A measurable section exists by taking
local sections of the discrete free left action on
\(G_\infty\) over a countable cover of its quotient
and partitioning by first chart. The product is
\(\beta_c\), with the orbit sum of
Section~\ref{sec:period} and the integral
of Section~\ref{sec:marked-class-covolume}.

Where \(\beta_c\) is nonzero, the normalized upper
entries have modulus at most \(b^{26}\). Indeed the
basis scales have nonincreasing moduli in column order.
The orthogonalized columns are invariant under the
Bessel subgroup acting on the left. Indeed that
subgroup fixes each successive line of the basis
flag, with diagonal coefficients one. Each of those
orthogonalized columns has norm at most the length
\(\ell_v(y_v)\) of Section~\ref{sec:real-cut-error}.
On any Bessel translate its norm is bounded by
the original column norm, which is at most the
operator norm of the translated matrix, since
\(\|g^{-1}\|=\|g\|\) in the normalized basis.
Summing at most \(n\le b\) contributions gives
\[
                 \|y_v^{-1}f_j\|\le b^{27}\ell_v(y_v).
\]

Put \(H_v(y_v)=\max(1,\ell_v(y_v)/b^{6n})\) and
\(L(y)=\prod_v H_v(y_v)\). Fix \(c,s,y\).
For \(R\ge1\) and a term \((c',\gamma)\) with
\(\beta_{c'}(\gamma^{-1}y)>0\) and
\(L(\gamma^{-1}y)\le R\), the transported basis
columns have norm at most \(B_R=b^{37n}R\).
For two such terms let \(y'=\gamma_1^{-1}y\) and
\(g=\gamma_1^{-1}\gamma_2\), an integral transporter
between their right classes reducing to one.
If the maximum distance of the two tuples of columns
is less than \((NB_R)^{-1}\), then
\(h(f_i,gf_j)=h(f_i,f_j)\) for every \(i,j\).
These pairings are integral on the class bases.
At each \(v\) the normalized pairing scales the
rational one by a number of modulus at least \(1/N\).
Pair \((y'_v)^{-1}f_i\) with the difference of the
two transported columns. The absolute value, after
division by the scale, is bounded by \(N B_R\) times
their distance. Every conjugate of the integral
difference then has modulus less than one.

The equality of pairings gives zero dual and \(z\)
coordinates of \(g f_j-f_j\). Invariance of the norm
and definiteness give zero \(X_0\)-component.
Descend in the remaining top covectors. Once the later source spaces agree, a real unipotent moving \(y'_v\) to
operator norm at most \(b^{6n+2}R\) leaves the
coefficient in the current covector unchanged by
unitriangularity. The modulus of that coefficient
in the rational basis is therefore at most
\(b^{23\varrho} b^{6n+2}R\) times the column distance,
since the reciprocal of the basis-scale ratio is
at most \(b^{23\varrho}\).
The bound is less than one. The coefficient is
integral because the class basis fixes the basis columns and top covectors. Its field norm forces it to
vanish. Thus \(gF=F\) pointwise.

If two terms have the same rational basis image,
their relative term fixes \(F\) and lies in the
basis-fixing unipotents times \(H\).
Write this relative term as \(u\iota_H(a)\) and the right
classes as \(d,d'\), with representatives \(d^\circ,d'^\circ\)
on \(X_0\). Its finite class translate belongs to \(J\),
so its middle diagonal block gives
\((d^\circ)^{-1}a_f d'^\circ\in J_H\) by
Section~\ref{sec:period-quotient-measure}. The double cosets give \(d=d'\), and
Lemma~\ref{lem:marked-source-freeness} now gives \(a=1\). Thus the
relative term is in \(U_{c'}^0\).
The terms with this basis image inject into
translations by \(U_{c'}^0\), so their cutoff
weights sum to at most one by the orbit sum.

Distinct basis images give separated points in real
dimension \(2nrf\), inside a ball of radius \(2B_R\)
about one of the points. Disjoint balls of radius
\((2NB_R)^{-1}\) bound their number by
\((1+4NB_R^2)^{2nrf}\).
Since \(N\le b^{60n}\), this is at most
\((b^{6n^2}R^2)^{2nrf}\) for large \(n\).
Writing \(I=r^3 f>8nrf\) and integrating the layers
against \(I R^{-I-1}\,dR\) on \([1,\infty)\) gives
\begin{equation}\label{eq:marked-length-packing}
 \sum_{c'}\sum_{\gamma\in\mathcal T(c,s,c')}
     \beta_{c'}(\gamma^{-1}y)L(\gamma^{-1}y)^{-I}
                       \le 2b^{12n^3rf}.
\end{equation}

Let \(W=\bigotimes_v W_v\) and \(W^\flat=\bigotimes_v F_v\)
be the full and cut Bessel functions.
Section~\ref{sec:real-cut-error} supplies majorants
\(w_v\) with \(A_v=\sup w_v\) and
\[
 H_v^{3I}\|W_v\|\le w_v,\qquad
 A_v\int_{U_v\backslash G_v}w_v\le b^{400r^2}|I_v|.
\]
Put \(w=\prod_v w_v\) and \(A_*=\prod_v A_v\).
The majorants are invariant under the corresponding
real unipotent groups by the graph integral.
For \(W^\sharp=W,W^\flat\) write
\(K^\sharp_\gamma(y)=W^\sharp(y)\otimes
 \overline{W^\sharp(\gamma^{-1}y)}\).
The kernels agree unless \(L(y)L(\gamma^{-1}y)\ge b\).
On the support of their difference, the majorants give
\[
 \|K^{\rm full}_\gamma(y)-K^{\rm cut}_\gamma(y)\|
   \le 2b^{-2I}w(y) A_* L(\gamma^{-1}y)^{-I}.
\]
The same majorant with the factor \(2b^{-2I}\) omitted
bounds either kernel everywhere.

Fix a subset \(S_0\) of the rational terms off the Bessel subgroup.
Define a block by
integrating \(\beta_c(y)\beta_{c'}(\gamma^{-1}y)K^\sharp_\gamma(y)\)
and summing over the terms of \(\mathcal T(c,s,c')\)
in \(S_0\). Tonelli,
\eqref{eq:marked-length-packing}, and the integral
\(\int_{U_\infty}\beta_c(u y)\,du=\nu\)
show absolute convergence over all right classes
and terms for fixed \(c,s\).
For the norm of the difference the same argument gives
\[
     4\nu b^{-2r^3 f+12n^3rf+400r^2 f}d_B
                            \le \tfrac12\nu b^{-k^3 f}.
\]
Indeed Section~\ref{sec:main-identity-moments} gives
\(d_B((k-1)!)^f\le b^{5kf/4}\), hence \(d_B\le b^{2kf}\).
The bounds \(n\le\sqrt x\), \(x^5\le r\), \(k=r+1-m\) give
\(12n^3+500\le k<r\) for sufficiently large \(x\). Hence
\[
 12n^3r+400r^2+2k+1\le 402r^2\le r^3,\qquad k^3\le r^3 .
\]
Since \(b\ge8\) and \(f\ge1\), the bound holds simultaneously for
every subset of terms.

For fixed \(c,s\), put \(D_{c'}=A_{S_0}^{\rm full}(c,s,c')
-A_{S_0}^{\rm cut}(c,s,c')\). The bound just obtained sums over all
right classes, so
\[
 \sum_{c'}\|D_{c'}\|_{\rm HS}^2
 \le \left(\sum_{c'}\|D_{c'}\|_{\rm HS}\right)^2
 \le \tfrac14\nu^2b^{-2k^3f}.
\]
Freeness at \(J_H\) in Section~\ref{sec:ramified-source}
identifies \(X\) with one copy of the nonzero real coefficient space
per source class. Thus \(d_X=d_Cd_B\). Since \(d_B\ge1\) and \(|H_R|\ge1\),
\[
 d_C\le |H_R|d_Cd_B=D_{\rm id}.
\]
Since \(|G|\le M^{r^2 f}\le b^{23r^2 f}\), and
\(23r^2 f+40\le2k^3 f\), the following estimate holds.

\begin{proposition}[Error from the cut integral]\label{prop:orbital-truncation-error}
For every prescribed subset \(S_0\) of the rational terms off the
Bessel subgroup, the blocks formed from \(S_0\) satisfy
\begin{equation}\label{eq:marked-full-cut-square}
 \nu^{-2}\sum_{c,c',s}
     \big\|A_{S_0}^{\rm full}(c,s,c')-A_{S_0}^{\rm cut}(c,s,c')\big\|_{\rm HS}^{2}
             \le b^{-40}D_{\rm id}.
\end{equation}
\end{proposition}

\subsection{The residue estimates for the good projection}
\label{sec:marked-residue-projection}

\sectionopening{In this subsection, we estimate the action of the finite idempotent of
Section~\ref{sec:upper-good-projector} on the level subgroups. The
bounds supply the loss estimates for the diagonal and mixed moments in
Section~\ref{sec:marked-moments}.}

For each \(q=p_i^{\rm lev}\), use the marked
\(\mathrm{GL}_r(\mathbb F_q)\)-factors of \(G_i\).
A local type parameter is a monic squarefree polynomial of
degree \(r\) with nonzero constant term. It is
allowed if no root in \(\mathbb F_q\) is a
\(q_2\)-th root of unity. A primitive type polynomial here is
the minimal polynomial of a generator of
\(\mathbb F_{q^r}^\times\). It is allowed since \(r>1\).
A tuple is good if all its parameters are allowed and
at least one is primitive. The original projector
is the product of the two central idempotents \(h_i\)
selecting these tuples, because the type polynomials
are indexed by the same marked places for both realizations.

For a squarefree type polynomial with distinct irreducible
factors of degrees \(d_1,\ldots,d_l\), the associated
Green data have one box in each of the corresponding
distinct cuspidal parameters. Green's character
parametrization and degree formula
\cite[\S8, Theorem~14 and Remark~(1)]{Green}
give degree \(\prod_{a=1}^r(q^a-1)/\prod_{j=1}^l(q^{d_j}-1)\).
Distinct parameters give orthogonal central idempotents.
The identity coefficient of each is its degree squared
divided by the group order, namely
\[
 q^{-r}\frac{\prod_{a=1}^r(1-q^{-a})}
                    {\prod_j(1-q^{-d_j})^2}
              \ge q^{-r}(1-r/q)=u_q .
\]
Write \(A_q\) for the allowed squarefree parameters and
\(P_q\subset A_q\) for the primitive ones. Give each monic
degree-\(r\) polynomial the comparison weight \(u_q\). Roots at zero or at one
of the \(q_2\)-th roots exclude at most
\((1+q_2)q^{r-1}\) polynomials.
A repeated monic factor of degree \(j\ge1\) excludes
at most \(q^j q^{r-2j}\le q^{r-1}\) polynomials
for each \(j\le r/2\).

Therefore the allowed weight
is at least \(1-\epsilon_q\), with
\(\epsilon_q=(1+q_2+2r)/q\).
There are \(\varphi(q^r-1)/r\) primitive type polynomials,
since all generators have degree \(r\) and Frobenius
orbits of size \(r\). If \(L\ge2\) has \(j\) distinct
prime divisors, then
\[
 \frac{\varphi(L)}{L}\ge
 \prod_{a=1}^j\left(1-\frac{1}{a+1}\right)
        =\frac1{1+j}\ge\frac1{1+2\log L}.
\]
So the unweighted fraction of primitive polynomials
is at least \(\delta_q=1/(2r(2r\log q+1))\).
Set \(a_q=u_q|A_q|\), \(c_q=u_q|A_q\setminus P_q|\). Then
\[
 a_q\ge1-\epsilon_q,\qquad
 c_q\le q^{-r}(q^r-|P_q|)\le1-\delta_q .
\]
Each good tuple has identity coefficient at least \(u_q^f\).
Summing over precisely those tuples in \(A_q^f\) with a primitive
entry gives \(h_i(1)\ge a_q^f-c_q^f\), and hence
\[
 (1-h_i)(1)\le f\epsilon_q+(1-\delta_q)^f
           \le f\epsilon_q+\exp(-f\delta_q).
\]
In the marked range \(r=O(x^5)\),
\(f\gg_{q_0}x^{11}\log x\), \(q_2=x^{O_{q_0,d}(1)}\),
and \(10\log b\le\log q\le11\log b\).
Since \(100\epsilon<1\), these bounds give
\(f\delta_q\ge9\log b\) eventually, and
\(f\epsilon_q=o(b^{-8})\). It follows that
\begin{equation}\label{eq:marked-bad-projector}
                         (1-h_i)(1)\le(2b^8)^{-1}.
\end{equation}

For the Bessel trace on \(G_i\), let \(\psi_U\)
be the marked character on the reduction of the
integral unipotent subgroup, extended by zero.
For two integral unipotents of the same reduction the difference of
the simple-root sums belongs to \(M\widehat{\mathcal O}_E\), on which
the character with denominator \(M\delta_E\) is trivial.

For a diagonal class term \(\gamma=u\iota_H(\delta)\), write the finite
transporter in the lattice basis as
\[
 h_c^{-1}\gamma_f h_c=u_c\iota_H(y),\qquad
       y=(c^\circ)^{-1}\delta_f c^\circ .
\]
The unipotent acts trivially on the middle quotient. The middle block
of the transporter is therefore that of \(\iota_H(y)\), whose other
diagonal blocks are identities and whose off-diagonal blocks vanish.
Applying this also to the inverse shows that \(\iota_H(y)\) preserves
the original middle lattice in both directions at every finite place.
By Section~\ref{sec:fixed-vector-common-pairing}, this gives integrality
of \(y,y^{-1}\) on \(X_0\), including above \(N\). At the untouched
prime \(p_{1-i}^{\rm lev}\) both \(\pi_N\) and \(\bar\pi_N\) are units,
so the identity reduction passes from the middle block to \(y\).
Lemma~\ref{lem:marked-source-freeness} at that prime gives \(\delta=1\).
Thus a diagonal term is possible only on the reduced unipotent subgroup.

Conversely, for an integral unipotent \(k\) of reduction \(s\),
approximate \(h_c k h_c^{-1}\) by a rational unipotent in the
open coset \(h_c k J_L h_c^{-1}\), using the free Heisenberg and
skew central coordinates. The class representative fixes the ordered
isotropic flag vectors and \(z\), hence preserves the simple-root
sum. The rational lift has finite character \(\psi_U(s)\).

Translation by this transporter carries the identity
orbital block to the specified residue block.
The identity rational Bessel block is \(\nu I\):
its terms on a class are \(U_c\), so one sums
the right cutoff by its orbit sum and integrates
the left cutoff to \(\nu\), then uses the
orthonormality of the full Bessel coordinates
on \(U_\infty\backslash G_\infty\).
The real character is the inverse of the finite character on a
rational unipotent. In the amplitude over \(s^{-1}\), right translation
of the identity block by the lift of \(s\) thus gives
\(A_{\rm Bes}(c,s^{-1},c)=\nu\psi_U(s)I\), where \(A_{\rm Bes}\)
denotes the part of the full amplitude on the Bessel subgroup.
The blocks at \(s\) and \(s^{-1}\) are adjoints, so the normalized
conjugate in \eqref{eq:marked-petersson-block} gives
\(\operatorname{tr}r_\psi(s)=d_X\psi_U(s)\) for \(s\in G_i\).

Take \(T\) to consist of all places above \(M\),
and put \(J_T=K_T(M)\), so \(G=K_T/J_T\) and
\(\mu(K_T)=|G|\mu(J_T)\).
For \(k\in K_T\), a decomposition \(k=u j\) with \(u\in U\) and
\(j\in J_T\) forces \(u\in K_T\). Such a unipotent extends by the
identity off \(T\), where \(M\) is a unit. Conversely each global
integral unipotent gives a local lift of its reduction.
Thus \(\chi(k)=\psi_U(\bar k)\), with the same support and character.
If \(\psi_U^\natural\) is the conjugacy average on \(G\), integration
over the cosets of \(J_T\) gives
\[
 \int_{K_T}\chi(y k y^{-1})\,d\mu(y)
   =\mu(J_T)\sum_{t\in G}\psi_U(t\bar k t^{-1})
   =\mu(K_T)\psi_U^\natural(\bar k).
\]
Restrict the outer integral of \(\mathcal M(K_T)\) in
Section~\ref{sec:finite-bottom-normalization} to \(K_T\); each
reduction class has mass \(\mu(J_T)\).
Applying \eqref{eq:finite-bottom-mass} with
\(Q_0=2\) and \(t=n\) gives
\[
 \mu(J_T)\mu(K_T)^2 \sum_{s\in G}|\psi_U^\natural(s)|^2
   \le\mathcal M(K_T)\le
    \mu(J_T)\mu(K_T)(\mu(K_T)+2^{-n}).
\]
For \(q_i=p_i^{\rm lev}\) each of the \(f\) conjugate pairs above
\(q_i\) contributes \(\prod_{l=k+1}^r(1-q_i^{-l})\) to \(\mu(K_T)\).
Indeed the split orbit count in the proof of
Lemma~\ref{lem:marked-finite-fixer-mass} applies at either level
prime, since \(N\) is a unit at both. The integral coordinate
lattices and the terminal compact subgroup have volume one in
Section~\ref{sec:compact-floor-haar}. Multiplying over the pairs gives
\[
 \mu(K_T)=\prod_{i=0}^{1}\prod_{l=k+1}^r(1-q_i^{-l})^f
 \ge 1-f\sum_{i=0}^{1}\frac{q_i^{-(k+1)}}{1-q_i^{-1}}
 \ge \tfrac12\ge 2^{-n}
\]
for large \(x\), since \(f\le x^{12}\) and \(q_i\ge b^{10}\).
Since \(G\) is the product of the two level factors,
conjugacy averaging on \(G_i\) agrees with the
restriction of averaging on \(G\).
Consequently the conjugacy average of
\(\operatorname{tr}r_\psi|_{G_i}\) has squared
counting norm at most \(2d_X^2\), as required
in the diagonal estimate.

\subsection{The weighted count at the additional ramified place}
\label{sec:marked-ramified-count}

\sectionopening{In this subsection, we bound the sublattices that occur in the fixed-vector contributions
of Section~\ref{sec:fixed-tail-comparison}. Their ramified level
weights enter the count of pairs in
Section~\ref{sec:marked-pair-count}.}

Write \(\mathcal O_f=\widehat{\mathcal O}_E\) and
\(\Lambda_c^0=\Lambda_c\cap X_0(\mathbb A_f)\).
A sublattice \(L\) of \(\Lambda_c^0\) has rank \(\dim_E V\)
if it has finite index in \(\Lambda_c^0\cap V(\mathbb A_f)\)
for an \(E\)-subspace \(V\subset X_0\).
For a finite idele \(a\) put \(\operatorname{ind}(a)=|a|_f^{-1}\).
The discriminant \(d(L)\) is the square root of the
index of the determinant of the Hermitian Gram matrix
in a finite basis of \(L\). It is independent of basis
and at least one for an integral lattice.
For \(L\subseteq L'\) of index \(\iota\) a basis
change gives \(d(L)=\iota d(L')\).

Put \(\Delta_{\rm lat}=b^{n^3 f}\) and \(\mathfrak t=b^{kf/4}\).
For \(0\le l\le n^3\), the weighted sum satisfies
\begin{equation}\label{eq:marked-ramified-weight}
 \sum_c\ \sum_{\substack{L\subseteq\Lambda_c^0\\
          \operatorname{rank}L=k-l,\ d(L)\le\Delta_{\rm lat}}}
      d(L)^{-k}\le \frac{d_C}{N^{kf}}\mathfrak t^{\,l+1}.
\end{equation}

Use the group \(K_X\) of Section~\ref{sec:marked-class-covolume}. Let
\(K_N\) be its subgroup obtained by requiring the distinguished
covector to agree with the identity covector modulo the marked idele
\(\pi_N\), where \([\widehat{\mathcal O}_E:\pi_N
\widehat{\mathcal O}_E]=N^f\). The actual source level lies in
\(K_N\). The stabilizers for the source classes are trivial
at the principal level. Therefore each class has the same
positive weight in quotient Haar measure. For any nonnegative
function \(F_0\) on the classes, a uniform bound
\[
 |K_X/K_N|^{-1}\sum_{\phi\in K_X/K_N}
           F_0([u y_\phi])\le B_0
 \quad(u\in U(X_0)(\mathbb A_f))
\]
implies \(\sum_c F_0(c)\le d_CB_0\).
Indeed integrate the translate averages over the rational
quotient, using right invariance of Haar. For unbounded \(F_0\)
the same argument first applies to its finite truncations.

For fixed \(u\) and \(\phi\), write the chosen representative
as \(\eta u y_\phi j_H\), with \(\eta\) rational unitary and
\(j_H\in J_H\subset K_N\).
In the glued basis of Section~\ref{sec:fixed-vector-common-pairing},
the ramified covector of Section~\ref{sec:fixed-tail-comparison} gives
\[
 \Lambda_c^0=c^\circ\{u\in\mathcal O_f^k:
                 u_{k_0}\in\pi_N\mathcal O_f\},
 \qquad [c^\circ\mathcal O_f^k:\Lambda_c^0]=d(\Lambda_c^0)=N^f.
\]
Here \(c^\circ\) represents \(c\). Thus \(\eta^{-1}\) sends
\(\Lambda_c^0\) into the unimodular lattice
\(U=u\widehat{\mathcal O}_E^k\) and imposes the vanishing on it
of the \(k_0\)-covector of \(y_\phi^{-1}u^{-1}\) modulo \(\pi_N\),
where \(k_0\) is the original index. This is an
injection on sublattices and preserves discriminants. Thus
we may sum over all lattices \(L\subset U\) of rank \(h_0=k-l\)
and \(d(L)\le\Delta_{\rm lat}\), counting the cosets whose covector vanishes
on \(L\). Inverse covectors modulo \(\pi_N\) distinguish the
cosets. If the two covectors coincide, multiplication by
the integral matrix \(y_{\phi'}\) makes the distinguished
covector of \(y_\phi^{-1}y_{\phi'}\) equal to the identity covector
modulo \(\pi_N\).

Let \(V\) be the rational subspace of \(L\). Put \(L^{\rm sat}=V(\mathbb A_f)\cap U\),
\(\iota=[L^{\rm sat}:L]\), and \(d=d(L^{\rm sat})\). Thus
\(d(L)=d\iota\) and \(d,\iota\ge1\). Extend an integral basis
of \(L^{\rm sat}\) to one of \(U\) at the finite places.
Let \(A\) be the matrix of a basis of \(L\) in that
of \(L^{\rm sat}\). To count covectors vanishing on \(L\),
write their value on the first \(h_0\) basis vectors as a covector
\(b_0\) and observe \(b_0 A=\pi_N w\) with \(w\) integral.
The class of \(w\) modulo the covector span of \(A\) determines
\(b_0\bmod\pi_N\), since \(A\) is invertible over the adeles.
The full covector quotient has order \(\iota\). The last \(l\) covector
values have at most \((N^f)^l\) possibilities. Hence the
covector multiplicity for \(L\) is at most \(\iota N^{fl}\).

Put \(\mu=2\varrho+4\). On \(d\iota\le\Delta_{\rm lat}\), one has
\[
 \iota(d\iota)^{-k}
 \le \Delta_{\rm lat}^{\mu+2} d^{-(k+1)}\iota^{-(h_0+\mu)}.
\]
Indeed the ratio to the right-hand power of \(d\) and
\(\iota\) is \(d\iota^{h_0+\mu+1-k}\le(d\iota)^{\mu+2}\).
The sum of \(\iota^{-(h_0+\mu)}\) over finite-index sublattices
in \(L^{\rm sat}\) is bounded by \(\zeta_E(\mu)^{h_0}\).
Locally, triangular echelon bases with diagonal ideals
\(\mathfrak p^{a_1},\ldots,\mathfrak p^{a_{h_0}}\) have at most
\(q^{\sum_{j=1}^{h_0}(h_0-j)a_j}\) choices of off-diagonal entries,
with \(q\) the residue cardinality. Multiplying the resulting
geometric series gives factors \(\zeta_E(h_0+\mu-j)\) with
\(0\le j\le h_0-1\), all bounded by \(\zeta_E(\mu)\).
The bound \(n[E:\mathbf Q]\le 2^{2\varrho}\) and
\(\zeta_E(\mu)\le \zeta(\mu)^{[E:\mathbf Q]}\) yield
\(\zeta_E(\mu)\le2\); for the latter use
\(\log\zeta(\mu)\le (1+2/(\mu-1))2^{-\mu}\).
Thus the index sum is at most \(2^k\).

Write \(\mathrm{rd}(E)=|D_E|^{1/(2f)}\),
where \(D_E\) is the field discriminant. The subspace sum is
\begin{equation}
 \sum_{\operatorname{codim}V=l}d(V(\mathbb A_f)\cap U)^{-(k+1)}
 \le (200 f k\,\mathrm{rd}(E))^{f(k+1)l}.
 \label{eq:marked-discriminant-sum}
\end{equation}
For \(l=0\) the only subspace is \(V=X_0\) and its saturation
in \(U\) is \(U\), of discriminant one. For
\(l>0\), the primitive lattices of \(V\) and \(V^\perp\)
in \(U\) have the same discriminant.
In fact, local unimodularity identifies the quotient by
their direct sum with either discriminant group. The pairing from \(U\)
onto the dual of the first primitive lattice is
surjective because a functional on a direct summand
extends to \(U\). Its kernel is the second primitive lattice.
The image of the first lattice is its own pairing
lattice in the dual. Interchange the two lattices to get
the other identification. Their discriminants, defined
as the square roots of the orders of these groups,
are therefore equal.

Under one embedding from each complex pair, with the standard
Euclidean norm at the infinite places, the real covolume of
\(V^\perp(E)\cap U\) in its span is
\[
 2^{-fl}|D_E|^{l/2} d(V(\mathbb A_f)\cap U).
\]
Choose a rational basis matrix \(Y\) of \(V^\perp\)
and a finite coefficient matrix \(D\) so that \(YD\)
is an adelic lattice basis. The rational coefficient
lattice has real covolume \(v_E^{-l}\operatorname{ind}(\det D)\),
by comparison with a common integral sublattice.

At \(v\), the real Jacobian of \(Y\) in the positive
definite coordinates is \(\det(\Phi_v(Y)^*\Phi_v(Y))\).
The product of these Jacobians times
\(\operatorname{ind}(\det D)\) is \(d(V(\mathbb A_f)\cap U)\),
by the product formula for \(\det(Y^*Y)\).
Minkowski's second theorem \cite[Ch.~VIII, \S4.3, Theorem~V]{Cassels} in dimension \(2fl\), using the
unit Euclidean ball, gives independent \(E\)-vectors
\(x_1,\ldots,x_l\) in this lattice such that
\[
 (\|x_1\|\cdots\|x_l\|)^{2f}
       \le (8 f l\,\mathrm{rd}(E))^{fl} d(V(\mathbb A_f)\cap U).
\]
Write \(\lambda_1\le\cdots\le\lambda_{2fl}\) for the real
successive minima. Lattice vectors of length at most \(\lambda_{2fi+1}\)
span a real space of dimension at least \(2fi+1\). The diagonal
image of the \(E\)-span of \(x_1,\ldots,x_i\) lies in a real space
of dimension \(2fi\). Thus one can choose \(x_{i+1}\) outside that
\(E\)-span with \(\|x_{i+1}\|\le\lambda_{2fi+1}\), and
\[
 \prod_{i=0}^{l-1}\|x_{i+1}\|^{2f}
 \le \prod_{i=0}^{l-1}\lambda_{2fi+1}^{2f}
 \le \prod_{j=1}^{2fl}\lambda_j .
\]
The ball contains the cube of side \(2/\sqrt{2fl}\),
so Minkowski's upper bound with the stated covolume already
gives the displayed inequality with room in its constant.

For distinct \(x,y\in E^k\cap U\), the hermitian square
\(h(x-y,x-y)\) is a totally positive algebraic integer by unitary
integrality at the finite places. Its norm is a positive integer,
so at least one real conjugate is at least one. The diagonal
archimedean images of \(x\) and \(y\) therefore have distance at least one. The packing bound in real
dimension \(d_0=2fk\) gives at most \((1+2R)^{d_0}\) lattice
vectors of length at most \(R\). Dyadic summation at exponent
\(2f(k+1)=d_0+2f\) then gives
\[
 \sum_{x\ne0}\|x\|^{-2f(k+1)}
 \le 5^{d_0}\sum_{j\ge0}2^{-2fj}\le 5^{2f(k+1)} .
\]
The chosen short tuple determines
\(V\) as its orthogonal complement. Raising the short-basis
bound to the \((k+1)\)-st power and summing over tuples
gives \eqref{eq:marked-discriminant-sum}, since \(8\cdot5^2=200\).

The unaveraged sum over \(\phi\) and \(L\) is consequently
at most
\[
  \Delta_{\rm lat}^{\mu+2}2^k
   \left(N^f(200fk\,\mathrm{rd}(E))^{f(k+1)}\right)^l
   \le b^{-f}\mathfrak t^{l+1}.
\]
For the last inequality use \(k\le f\),
\(k/4\ge10^5n^9\), \(N\le b^{60n}\),
\((200fk\,\mathrm{rd}(E))^{1000}\le b\), and
\(60n\cdot1000+(k+1)\le250k\).
In particular, \(\operatorname{rd}(E)\le dq_1\) by
Section~\ref{sec:datum}. Together with \(f,q_1\le x^{12}\) and
\(k<3x^5\), this gives \(200fk\,\operatorname{rd}(E)=O_d(x^{29})\).
By the class count in
Section~\ref{sec:marked-class-covolume},
\([K_X:K_N]=(N^k-1)^f\ge(N^k/b)^f\). Dividing by this
index and applying the Haar average
gives \eqref{eq:marked-ramified-weight}.

\subsection{Counting orbital representatives containing a fixed lattice}
\label{sec:marked-labelled-frames}

\sectionopening{In this subsection, we count bases adapted to the isotropic flag and its final orthogonal
vector inside a fixed lattice. Organizing them by their pairing
matrices gives the multiplicity bound used in
Section~\ref{sec:marked-pair-count} with the representatives of
Section~\ref{sec:marked-full-to-cut}.}

In the rational Witt decomposition write \(A\) for the
isotropic span of \(e_0,\ldots,e_{\varrho-1}\) and take
\(F=(e_0,\ldots,e_{\varrho-1},z)\) as a matrix of columns.
Write \(Z_\gamma=F^*h\gamma F\) for the matrix of their
products and \(P_\gamma\) for its first \(\varrho\) covectors.
Here \(h\) is the matrix of the rational Hermitian form.
Use the same reduced cutoffs as in
Section~\ref{sec:marked-full-to-cut}. A boxed point is
reduced and has \(\ell_v\le b^{6n+2}\) at every place.
A term \(\gamma\) is near if \(y\) and \(\gamma^{-1}y\)
are boxed for some \(y\).
For an orbital calculation one fixes a representative of
each \(U_c^0\)-\(U_{c'}^0\) double coset, choosing a near
representative when there is one.

Let \(\delta_a\) be the leading minor of order \(a\) in \(Z_\gamma\),
with \(\delta_0=1\), and put
\[
 \mathfrak g_\gamma=\delta_n\overline{\delta_n}
             -N^2\delta_{n-1}\overline{\delta_{n-1}} .
\]
We say that \(\gamma\) has cell rank \(j\), \(0\le j\le n\), if
\(\delta_j\ne0\), if \(\mathfrak g_\gamma\ne0\) is equivalent to \(j=n\),
and if there is a single \(\zeta\in E\) with \(\zeta\bar\zeta=1\)
such that the following holds for every \(j\le a<n\).
The spans of the first \(a+1\) columns of \(F\) and \(\gamma F\)
contain a common vector whose two coefficients at index \(a\)
are \(\zeta\) and \(1\), respectively.
Section~\ref{sec:marked-orbital-ranks} obtains these conditions
for the terms used there.

For \(\gamma\in\mathcal T(c,s,c')\), define its term
lattice \(L_\gamma\) to consist of \(x\in\Lambda_c^0\) for which
some lift \(x+M w\), \(w\in A(\mathcal O_f)\),
is orthogonal to \(\gamma F\). In the rational
coordinates this means \(X_\gamma^*x+MP_\gamma^*w=0\)
for some integral \(w\), with \(X_\gamma\) the
definite block of \(\gamma F\).
Choose representatives \(a_{sH_R}\) for the cosets
\(sH_R\) in \(G\), and define \(t\in H_R\) by
\(s=a_{sH_R}t\). This is the parameter of the term.

Fix the left
source class \(c\), the Bessel parameter \(t\), and the
lattice \(L\) of rank \(h_0=k-l\) in \(\Lambda_c^0\),
with discriminant at most \(\Delta_{\rm lat}\). A term counted here
is a pair \((c',\gamma)\), where \(\gamma\) is the fixed near
representative, has a cell rank, and has \(L\) in its
level-\(M\) term lattice. All moves in the proof are in
\(U_c^0\), the rational unipotents of level \(M\) in class
\(c\) fixing the standard basis pointwise.

First, equal bases after such moves identify the terms.
In the finite class bases the equal basis condition implies
that the two residues differ on the right by an element
of \(H_R\), because the quotient of the two matrices fixes
the basis. Their common parameter \(t\) then gives equal residues. The quotient
of the two moved rational elements fixes the basis, and
after transport between the right classes is congruent to
one modulo \(M\). Projecting its Bessel-subgroup component
to \(U(X_0)\) identifies the right classes at their original
source level. Once the right classes are equal, the
definite rational component lies in a principal-level
class stabilizer and is the identity. The quotient is
therefore in the right basis-fixing unipotent group
\(U_{c'}^0\). The two terms represent the same double
coset and, by the fixed representative convention, are equal.

We partition the terms by cell rank \(j\) and integral basis
product matrix \(Z= (\langle f_a,\gamma f_b\rangle)\), where
\(f_0,\ldots,f_{n-1}\) is the standard basis. There are at most
\(n+1\le b^{2f}\) cell ranks. The entries of \(Z\) are integral because
the two bases are integral in the marked class basis,
whose Gram form is integral. Their absolute values are bounded by \(N b^{74n}\le b^{134n}\) at all
complex places.

Indeed both normalized basis columns
have norm at most \(b^{37n}\) by the box bound,
and the product of the two basis scales has
modulus at least \(1/N\). The lattice of integral elements of
\(E\) in the product of the \(f\) complex embeddings has
point separation at least one in the maximum norm, by the
norm formula for a nonzero algebraic integer. Disjoint
products of discs of radius \(1/2\) show that there are at
most \((1+2b^{134n})^{2f}\) values for each entry. Since
\(1+2b^{134n}\le b^{135n}\), the number of matrices is at
most \(b^{270n^3 f}\).

Fix \(j,Z\), let \(Y\) be the matrix formed by the first
\(j\) covectors of \(Z\) and the remaining covectors of the identity,
and put \(\delta=\det Y\ne0\). Write \(P\) for the
first \(\varrho\) covectors of \(Z\). For a term let \(X_\gamma\)
be the \(X_0\)-block of its basis. In the splitting
\(A\oplus(X_0\perp E z)\oplus A^\vee\), the block along
\(A^\vee\) is \(P\), and \(Z\) also determines the
\(z\)-block by pairing with \(z\) of norm \(-N\).
These statements are in the rational basis. In the
finite calculation both transported bases lie in the
same left class lattice.

\smallskip
\subsubsection{Changes of basis on the two blocks}
\label{sec:ordered-basis-block-moves}

\sectionopening{In this subsection, we put the two blocks into the coordinates needed for the count of Section~\ref{sec:marked-labelled-frames}.}

For a matrix \(\eta\) of rational columns in
\(\Lambda_c^0\), a move takes
\begin{equation}
 X_\gamma\longmapsto X_\gamma-M\eta P .
 \label{eq:marked-frame-shear}
\end{equation}
To check it in the indicated splitting, let
\(T=-M\eta:A^\vee\to X_0\perp E z\), and let \(J_0\)
be the middle Gram matrix. Choose an integral scalar
\(\theta\) with \(\theta+\bar\theta=1\), for example a
primitive sixth root in \(E\). The block unipotent
\[
 \begin{pmatrix}
 1&-T^*J_0&-\theta T^*J_0T\\
 0&1&T\\
 0&0&1
 \end{pmatrix}
\]
preserves the form, fixes \(A\) and \(z\), and is
congruent to the identity on \(\Lambda_c\) modulo \(M\).
For the congruence, use integrality of the column
vectors of \(\eta\) in the marked middle lattice and
of the pairings there. Its middle action on the basis
gives \eqref{eq:marked-frame-shear}. Also an integral skew-Hermitian matrix
\(\sigma\) yields the move with upper-right block
\(M\sigma\) and other off-diagonal blocks zero. It changes
the \(A\)-covectors of a basis by \(M\sigma P\) and fixes the
other covectors. Both moves retain the original residue and
the cell rank.

\smallskip
\subsubsection{Lifts of the fixed lattice}
\label{sec:ordered-basis-lattice-lifts}

\sectionopening{In this subsection, we bound the number of lifts after the changes of basis in Section~\ref{sec:ordered-basis-block-moves}.}

Write a finite basis of \(L\) as \(m=y a\), with \(y\)
a rational matrix of independent columns and \(a\)
invertible over the finite adeles. From containment
in the term lattice we have a rational matrix \(w\)
with \(w a\) integral and
\begin{equation}
 X_\gamma^* y+ M P^* w=0.
 \label{eq:marked-frame-lift}
\end{equation}
The defining containment solves this equation
over the finite adeles with \(w a\) integral. A linear
system over \(E\) with a finite-adelic solution has a
rational solution. Its solutions form an affine space
over the rational kernel, whose rational points are
dense in the finite-adelic solutions by additive
approximation. The condition that \(w a\) be integral
is an open neighbourhood of the given solution.
This establishes \eqref{eq:marked-frame-lift} with its original lattice.

Sort the \(\varrho\) covectors of \(w a\) by their classes
modulo the lattice of covectors of \(m^*m\). The number of classes
is at most \(d(L)^{2\varrho}\), since the Gram determinant
has index \(d(L)^2\). In one class, choose a base lift
\(w_0\). Each \(w_0-w\) is \(\eta^* y\) for integral
columns \(\eta\) in the lattice, given by
\[
 \eta=y(y^*y)^{-1}(w_0-w)^*.
\]
The covector congruence means \((w_0-w)a=S^*m^*m\) with
\(S\) integral. Cancelling \(a\) shows \(\eta=m S\) over
the adeles, so its columns indeed lie in \(L\).
Equation~\eqref{eq:marked-frame-shear} makes \eqref{eq:marked-frame-lift} hold with the common \(w_0\).
All moved bases hence have the same matrix of products
of their \(X_0\)-block with \(y\).

\smallskip
\subsubsection{Counting definite columns}
\label{sec:ordered-basis-definite-columns}

\sectionopening{In this subsection, we bound the definite columns for a lift chosen in Section~\ref{sec:ordered-basis-lattice-lifts}.}

For a fixed lift, the differences between two
\(X_0\)-blocks lie columnwise in the lattice
\(L^{\perp}_c=\Lambda_c^0\cap V(\mathbb A_f)^\perp\),
of rank \(l\), with \(V\) the rational span of \(L\).
For the integrality of each difference,
write the rational middle coordinates as \((x,\lambda)\) and put
\(u=(c^\circ)^{-1}x\). In the glued basis of
Section~\ref{sec:period-finite-coordinates} these coordinates are
\[
 \left((u_i)_{i\ne k_0},\ \bar\pi_N u_{k_0},\ \lambda-u_{k_0}/\pi_N\right).
\]
The right class representatives fix the ordered columns of \(F\).
The two transported rational coefficients of \(z\) agree because
\(Z\) is fixed. Subtracting their integral class coordinates therefore
places the difference of their \(X_0\)-parts in \(\Lambda_c^0\).
Their orthogonality
to \(L\) follows from \eqref{eq:marked-frame-lift} with \(w_0\).
Taking residues modulo \(M\delta L^{\perp}_c\) contributes at most \(\operatorname{ind}(M\delta)^{ln}\).

In a residue class let \(v=X_{\gamma'}-X_\gamma\)
be the difference. The matrix \(vY^{-1}/M\) has
columns integral in \(\Lambda_c^0\), since
\(v\) is divisible there by \(M\delta\) and
\(\operatorname{adj}Y\) is integral. Its columns at
positions \(b\ge j\) vanish because the cell
relations supply a shared vector at each such
position, with translated leading coefficient
one, and with higher coefficients zero. Their
translated coefficients in the tail can be combined
triangularly to give tail \(e_b\). The first \(j\)
products against the standard basis vanish, so
the complete coefficient vector is \(Y^{-1}e_b\).
Its image lies in the span of the columns of \(F\) and hence
has zero \(X_0\)-component. The same argument applies after a move, since the move
fixes the shared vectors.

The remaining exceptional position is the last
column in the top cell, where \(Y=Z\). The vector
\(\gamma F Z^{-1}e_{n-1}\) is orthogonal to \(A\)
and has \(z\)-coordinate \(-1/N\). Since it is in
the translated span of the basis vectors its Hermitian norm is
nonpositive. The squared norm of its \(X_0\)-part
is thus at most \(1/N\) at each complex place.
The difference of two such parts has squared norm
at most \(4/N<1\). It is integral in the class
lattice because it is the last column of \(vY^{-1}\).
For any such vector the Hermitian square is an
algebraic integer, by integrality of the class Gram
form. A nonzero positive square cannot have
absolute values below one at every complex place.
So this last column also vanishes. The same proof
works on the moved bases and uses only the
cell-rank and basis identities.

Consequently \(vY^{-1}/M\) has support only in the
first \(\min(j,\varrho)\) columns. Multiplication by
\(Y\) writes \(v=M\eta P\) with integral
\(\eta\) obtained from these columns. Equation~\eqref{eq:marked-frame-shear}
therefore moves all the bases in the residue
class to a common \(X_0\)-block.

\smallskip
\subsubsection{Counting isotropic columns}
\label{sec:ordered-basis-isotropic-columns}

\sectionopening{In this subsection, we complete the count using the bound for the definite columns in Section~\ref{sec:ordered-basis-definite-columns}.}

First sort by the matrix of shared vectors,
meaning the \(A\)-coordinates of the shared columns
of \(\gamma F\operatorname{adj}Y\) at positions \(b\ge j\)
and zero at the other positions. These coordinates
are unchanged by moves and integral because the
isotropic covectors of the basis in class coordinates are
integral and agree with the rational isotropic covectors.
There are at most \(b^{366 n^4 f}\) possible matrices.
Here is the bound on their entries. At each complex
place the transported chosen basis at a boxed point
has column lengths at most \(b^{37n}\). A Bessel
unipotent makes the representative of that point
of norm at most \(b^{7n}\), by the definition of the
Bessel length and the boxed bound \(b^{6n+2}\).

Its action on the standard basis is unitriangular.
The entries of that matrix are at most \(b^{44n}\),
since it is obtained by multiplying the transported basis by an operator of norm at most \(b^{7n}\).
Cramer's rule and the minor bound give, for any linear
combination in the boxed basis, each coefficient
bounded by \(b^{46n^2}\) times the length of the
combination. The exponent is bounded by
\(1+(2+44n)\varrho+7n\le46n^2\).
Apply this to the shared vector at the first point,
whose expression in the other boxed basis uses
a column of \(\operatorname{adj}Y\).

Its coefficients
have absolute values at most \(b^{(2+134n)\varrho}\)
before converting scales. The ratios of any two
chosen basis scale factors are at most \(b^{23\varrho}\),
because \(1\le|\kappa_v|\le b^{23}\).
Thus each shared coordinate has absolute value at
most
\[
 b^{46n^2+(2+134n)\varrho+1+23\varrho+37n}
 \le b^{182n^2}.
\]
Packing the integral coordinates in \(\varrho n\)
positions as for \(Z\) gives
\((1+2b^{182n^2})^{2f\varrho n}\le b^{366 n^4 f}\).

For one shared matrix and one \(X_0\)-block, sort the
remaining \(\varrho n\) isotropic coordinates modulo
\(M\delta\bar\delta\), costing
\(\operatorname{ind}(M\delta\bar\delta)^{\varrho n}\).
Within this congruence class the two bases differ
only in the isotropic block, by
\(\xi=M\delta\bar\delta\,\mu\) for integral \(\mu\).
Since their Gram matrices agree and the difference
lies in the isotropic space, one has
\(\mu^*P=-P^*\mu\).
Put \(\alpha\) equal to the first \(\varrho\) columns of
\(\operatorname{adj}Y\). The columns at \(b\ge j\)
of \(\mu\operatorname{adj}Y\) vanish by equality of
shared vectors. In the top cell its last column
vanishes because \(P\operatorname{adj}Y\,e_{n-1}=0\),
\(P^*\) is injective, and \(P^*\mu=-\mu^*P\).
Consequently \(\mu\alpha P=\delta\mu\).

An integral skew-Hermitian solution is
\[
 \sigma=\bar\delta\mu\alpha-\delta(\mu\alpha)^*
                     -\alpha^*P^*\mu\alpha .
\]
The displayed skew relation gives \(\sigma^*=-\sigma\);
multiplying by \(P\) cancels the last two terms and
gives \(\sigma P=\delta\bar\delta\mu\).
The central move with parameter \(M\sigma\) therefore
joins the two bases. Separation then identifies
their terms. Neither
this correction nor the previous two moves alter
the level or the residue parameter.

All the moduli and Gram indices are positive and
satisfy
\[
 d(L)^2,\quad\operatorname{ind}(M\delta),\quad
       \operatorname{ind}(M\delta\bar\delta)
       \le b^{2n^3 f}.
\]
The first inequality is the discriminant cutoff.
The other two follow from \(M\le b^{23}\) and the
squared minor bound \(b^{270n^2}\) at all complex
places, using \(n\ge10^5\). The counts of ranks,
product matrices and three successive rounds thus
give the upper bound
\[
 b^{\{2+270n^3+366n^4+
        2n^3(\varrho+ln+\varrho n)\}f}
 \le b^{2000n^6(l+1)f}.
\]

\begin{lemma}[Number of representatives containing a fixed lattice]
\label{lem:representatives-fixed-lattice}
Fix \(c,t\) and a lattice \(L\) of corank \(l\) with
\(d(L)\le\Delta_{\rm lat}\). Count the pairs \((c',\gamma)\) over
\((c,t)\) for which \(\gamma\) has a cell rank. Then
\[
 \#\{(c',\gamma):\gamma\text{ is a chosen near representative},
                      \ L\subseteq L_\gamma\}
     \le b^{2000n^6(l+1)f}.
\]
\end{lemma}

\subsection{The weighted sum over nearby pairs}
\label{sec:marked-pair-count}

\sectionopening{In this subsection, we reduce the weighted count of two orbital terms to a count of
lattices in their common subspace.
Section~\ref{sec:marked-ramified-count} supplies the local weights,
and Section~\ref{sec:marked-pair-gain} bounds the relevant
discriminants.}

For a term \(\gamma\), its link consists of pairs of middle
classes of \(w\) and \(\gamma^{-1}w\), where
\(w\in A^\perp\cap(\gamma A)^\perp\).
For two terms \(\gamma,\gamma'\) over a common block,
let \(V_{12}\subseteq X_0\) consist of the first coordinates
of the common link pairs with both coordinates in \(X_0\).
Intersect \(V_{12}(\mathbb A_f)\cap\Lambda_c^0\) with
the two term lattices to get \(L_{12}\).
Fix \(0\le l\le n^3\). Sum over ordered pairs of chosen near
representatives, each having a cell rank, in a common block
\((c,s,c')\) with agreeing residue \(s\). Retain those for which
\(L_{12}\) has rank \(k-l\) in \(V_{12}\) and
\(d(L_{12})\le\Delta_{\rm lat}\).
Section~\ref{sec:marked-pair-gain} shows that these coranks
and discriminants cover all such pairs.

Fix \(c\) and group such pairs by their common parameter
\(t\) and lattice \(L_{12}\). Both representatives
have that parameter and contain the lattice in their
respective term lattices. The assignment to the
ordered pair of terms \(((c',\gamma),(c',\gamma'))\)
is injective, since for those classes the first term
determines the residue. By
Lemma~\ref{lem:representatives-fixed-lattice} there are at most \(b^{4000n^6(l+1)f}\le\mathfrak t\)
ordered pairs for each fixed \(c,t,L_{12}\).
Indeed \(l\le n^3\) and \(k/n^9\to\infty\).
Every pair in that group has weight \(d(L_{12})^{-k}\).
Sum over the lattices, parameters, and left classes and
use \eqref{eq:marked-ramified-weight}. With
\(n_p=|H_R|d_C/N^{kf}\), this gives
\begin{equation}\label{eq:marked-weighted-pairs}
         \sum_{\text{such ordered pairs}}d(L_{12})^{-k}
                        \le n_p\mathfrak t^{\,l+2}.
\end{equation}
The factor \(|H_R|\) counts parameters. There is no
additional multiplicity from the residues.

\subsection{Divisibility of the pairing determinant}
\label{sec:marked-meeting-determinant}

\sectionopening{In this subsection, we deduce divisibility of a determinant of pairings with the two final
vectors from agreement of the finite characters. The resulting product
of residue norms enters the discriminant estimate of
Section~\ref{sec:marked-pair-gain}.}

A residue \(s\) agrees if \(\psi_U(u)=\psi_U(u')\)
whenever \(u,u'\) are reduced integral unipotents
with \(us=su'\), using the character of
Section~\ref{sec:marked-residue-projection}.
Consider one place above \(M\), allowing either member
of each conjugate pair. At the residue field at this
place, write \(g\) for the reduction of the original
transporter, and retain \(F\) for the reduced basis.
Suppose \(Fx=gFy\) for coefficient vectors supported
through index \(j<\varrho\).

Let \(m\) be any covector
annihilating both basis initial segments through \(j\).
Then the two matrices
\[
                  1+t(Fx)m,\qquad 1+t(Fy)mg
\]
are reductions of integral unipotents, for every
residue scalar \(t\). To construct the lifts in the
original lattice basis, lift the basis coefficients
and the covectors \(m,mg\) supported at this one place.
The covectors may be chosen to annihilate the corresponding
standard initial segment, since it consists of basis vectors.

The integral Gram identifies the covectors with Hermitian
products against integral vectors. Use the same
Eichler formula as in Section~\ref{sec:marked-class-covolume},
with the lifted isotropic vector replacing \(e_a\) and
level factor one. It applies because the covector kills the
initial segment. The map is upper unitriangular in the Witt order
since the vector is supported through \(j\) and the covector
vanishes there. At the chosen place the term using the
conjugate of the lifted isotropic vector vanishes.

Outside this conjugate pair the matrix is the identity.
The opposite reduction is forced by unitary adjunction.
There the correction kills the basis, because the
conjugate pairing of the isotropic vector with the basis
is zero. Thus it contributes no simple-root entry.
Thus the reduced unipotents are intertwined by \(s\).

The simple-root sums of the two reductions at the
test place are \(t x_j m(f_{j+1})\) and
\(t y_j m(g f_{j+1})\), since the covector kills the earlier
initial segment on each side. The local additive character on
this root is nontrivial, by the conductor of the
different-normalized character and the factor \(M^{-1}\).
Testing every \(t\) in the agreement condition gives
\[
                   x_j m(f_{j+1})=y_j m(g f_{j+1}).
\]
Therefore \(x_j f_{j+1}-y_j g f_{j+1}\) belongs to
the sum of the two earlier spans, by the annihilator
criterion. Moving that linear combination to the
other side gives a common vector at index \(j+1\)
with last coefficient pair \((x_j,y_j)\).
Starting at the highest index of any nonzero
common vector of the full bases and iterating this
argument gives a relation with a nonzero pair of
coefficients in the final positions.

Let \(T\) have two columns in the original integral
left lattice orthogonal to both isotropic spans
\(A,\gamma A\), and apply the last two pairings with
\(z,\gamma z\) to these columns. Suppose the resulting
two-by-two determinant is invertible over the finite
adeles. At each meeting place, the preceding relation
gives a nonzero kernel vector for this matrix after
taking its adjoint and reducing, since all its other
basis pairings vanish. If \(D\) denotes the two-column pairing matrix in the integral
lattice coordinates, then \(v_w(\det D^*)=v_{\bar w}(\det D)\ge1\)
at every meeting place \(w\). Thus the ideal of \(\det D\) is
divisible by \(\prod_{w\ {\rm meeting}}\bar{\mathfrak p}_w\).
The places over \(M\) are split, and conjugation permutes them and
preserves their residue norms. Multiplying the local contributions
gives \(\operatorname{ind}(\det D)\ge Q_{\cap}(s)\), with each meeting
place counted once.
The integral Gram matrix is included when taking
these pairings in a lattice basis.

\subsection{The discriminant bound for the pair lattice}
\label{sec:marked-pair-gain}

\sectionopening{In this subsection, we compare the discriminant of the lattice common to two orbital terms
with the level and intersection determinants. The calculation of
Section~\ref{sec:marked-meeting-determinant} supplies the local
divisibility used in Section~\ref{sec:marked-pair-count}.}

Use the rational spaces \(A,\gamma A\) and the left
lattice \(\Lambda_c\) throughout. Equivalently one may carry
all three through the original left class basis. A term
over \((c,s,c')\) sends \(\Lambda_{c'}\) to \(\Lambda_c\).
Set \(I=A\cap\gamma A\).
The form on \(A^\perp/A\) has middle
space \(X_0\perp E z\). For the two middle coordinates of a
link pair, exchange their \(z\)-coordinates to obtain two
vectors in the positive space \(X_0\perp E z^+\), where
\(z^+\) has norm \(N\).

The difference of the two middle
forms becomes the difference of the two positive forms.
Both middle coordinates come from one lift, so this
difference is zero on the link. Its dimension is \(k+1\),
as follows by taking the orthogonal complement of
\(A+\gamma A\) and quotienting by \(I\). Definiteness makes both
coordinate projections of the link injective. It is therefore
the graph of an isometry \(\Upsilon_\gamma\) of the positive
space. Its positive metric is the positive form of the
first coordinate, or equivalently that of the second.

The calculations below use the cell rank \(j\) in the
original basis. Put \(j_0=\min(j,\varrho)\), and denote by \(\delta_a\)
the leading minor of order \(a\) of the basis product matrix.
Modulo \(I\), the first \(j_0\) isotropic basis columns
are a basis of each isotropic basis space. Indeed their
pairing is the leading \(j_0\)-minor below the top rank,
and the common-vector flag relations supply all the other
columns modulo \(I\). At the top rank the full basis product matrix
is invertible. Its first \(\varrho\) rows and first \(\varrho\) columns
are each independent. A vector in \(I\) is orthogonal to both full
bases, so \(I=0\). This argument also covers \(\delta_{\varrho}=0\).
Thus a top cell of rank \(n\) can have a vanishing proper minor.
The estimate for open residues in Section~\ref{sec:open-equal-link-bound}
uses the additional condition of Section~\ref{sec:open-rational-cell}.
Set
\[
 \mu_\gamma=
 \frac{|N_{E/\mathbf Q}(\delta_j)|}{N^{2f(j-\varrho)_+}} .
\]
Let \(t_\gamma\) be the index of
\((\Lambda_c\cap A)+\gamma(\Lambda_{c'}\cap A)\)
in \(\Lambda_c\cap(A+\gamma A)\).

Let \(i_\gamma,i'_\gamma\) be the indices of the pairing
lattices of the first \(j_0\)
isotropic columns inside the pairing lattices of all
isotropic columns. Use respectively \(\Lambda_c\cap A\)
paired with \(\gamma F\), and \(\gamma(\Lambda_{c'}\cap A)\)
paired with \(F\). Define the gauge by
\begin{equation}
 G_\gamma=
 \frac{M^{2fj_0}}{i_\gamma i'_\gamma}
 \max\{N^f\mu_\gamma,\mathfrak g_{\rm norm}(\gamma)\},
 \qquad
 \mathfrak g_{\rm norm}(\gamma)
      =\prod_{v\mid\infty}|\mathfrak g(\gamma)|_v .
 \label{eq:marked-level-gauge}
\end{equation}
Here \(|\cdot|_v\) is the complex modulus at one embedding
in a conjugate pair. Below top rank the discriminant term
vanishes, and at top rank both first indices are one.
For a near term both transported real bases are bounded
by \(b^{37n}\) in the box.

Removing the real basis scaling
gives a basis product bound \(N b^{74n}\le b^{134n}\),
since its other scaling factor is a nonnegative power of
\(|\kappa_v|\ge1\). Expanding a minor and using
\(n\le b\) bounds each squared modulus by \(b^{270n^2}\).
For the discriminant, put \(a=\operatorname{adj}(Z_\gamma)e_{n-1}\).
The vector \(\gamma Fa\) has zero dual-isotropic coordinates and
\(z\)-coordinate \(-\delta_n/N\). Its norm equals that of \(Fa\),
namely \(-N|\delta_{n-1}|^2\) at each complex place.
Hence \(\mathfrak g=\delta_n\bar\delta_n-N^2\delta_{n-1}\bar\delta_{n-1}\)
is \(N\) times the squared norm of its \(X_0\)-component,
and is at most the squared full minor. This holds also
when \(Z_\gamma\) is singular. At top rank with \(\delta_\varrho=0\),
\[
 \mathfrak g_{\rm norm}(\gamma)
 =|N_{E/\mathbb Q}(\delta_n)|
 =N^{2f}\mu_\gamma>N^f\mu_\gamma.
\]
This term belongs to the dominant-discriminant range of
Section~\ref{sec:marked-dominant-orbits}. Equation
\eqref{eq:marked-level-gauge},
\(M\le b^{23}\), and \(N\le b^{60n}\) now give
\(0<G_\gamma\le b^{n^3 f}\), using \(n\ge10^5\).

\smallskip
\subsubsection{The lattice associated with one link}
\label{sec:pair-lattice-single-link}

\sectionopening{In this subsection, we describe the lattice for each link of Section~\ref{sec:marked-pair-gain}.}

Use the unimodular quotient lattice
\[
 Q=(\Lambda_c\cap I^\perp)/(\Lambda_c\cap I).
\]
This is unimodular because \(I\cap\Lambda_c\) is a primitive
isotropic direct summand. Its pairing with \(\Lambda_c\)
surjects onto its dual. In a basis consisting of it, a
basis of its orthogonal quotient, and lifts dual to it,
the determinant of the full form is a unit times the
determinant on the quotient. All these bases may be taken
place by place over the valuation rings. Let \(F_1\) be the matrix of the two lists of the
first \(j_0\) isotropic columns in \(Q\),
and \(p=(z,\gamma z)\) read in this quotient.

The classes of the
integral lifts of the link form the primitive orthogonal
lattice to \(F_1\) in \(Q\). In fact a lift is orthogonal
to \(A+\gamma A\), and the list \(F_1\) spans the image of that
space in the quotient, with the deleted kernel \(I\).
Under this lift map, the link metric is the quotient
Gram form \(J\) augmented by
\(N^{-1}J pp^*J\), since the two additional squares are
those of the two values of the \(z\)-form divided by \(N\).

We give the determinant comparison with this augmentation.
Write \(F_0=F_1 a_0\) for a basis of the saturation of \(F_1\)
in \(Q\), \(I_F=[\mathrm{sat}(F_1):F_1]\), and \(v\) for
a basis of the primitive orthogonal lattice. Choose an
integral right inverse \(Q_0\) to \(F_0^*J\), so
\((Q_0,v)\) is integrally invertible. In the ambient space with
Gram \(\widetilde J=\operatorname{diag}(J,N I_2)\),
let \(W=\begin{pmatrix}F_1&p\\0&I_2\end{pmatrix}\) and let
\(v_1=\binom{v}{-N^{-1}p^*Jv}\).
Then \(W^*\widetilde Jv_1=0\), and
\(v_1^*\widetilde Jv_1=v^*(J+N^{-1}Jpp^*J)v\).
A right inverse to \(W^*\widetilde J\) is
\[
 Q_1=\begin{pmatrix}
 Q_0a_0^*&0\\
 -N^{-1}p^*JQ_0a_0^*&N^{-1}I_2
 \end{pmatrix}.
\]
In the basis \((Q_1,v_1)\) the first coordinate block of
\(W\) is \(W^*\widetilde JW\).

Put \(C=(Q_1,v_1)\), \(G_1=W^*\widetilde J W\).
Since \(W^*\widetilde J C=(1,0)\), the matrix
\(C^{-1}(W,v_1)\) is triangular by blocks with
diagonal blocks \(G_1,1\).
Orthogonality gives
\[
 \det(G_1)\det(v_1^*\widetilde Jv_1)
   =\det(\widetilde J)\overline{\det C}\det C\,\det(G_1)^2 .
\]
The bordered determinant computed below is nonzero in each cell.
Cancelling \(\det G_1\), taking indices, and using unimodularity of \(J\) yields
\begin{equation}
  \operatorname{ind}(\det(v_1^*\widetilde Jv_1))
        I_F^2\operatorname{ind}(N)^2
     =\operatorname{ind}(\det(W^*\widetilde JW)).
 \label{eq:marked-quotient-jacobi}
\end{equation}
Indeed \(\det(Q_1,v_1)\) up to sign is
\(\det(Q_0,v)\det a_0^* N^{-2}\), and the first determinant has index one. More precisely, put
\(s_w=\operatorname{length}_{\mathcal O_{E,w}}
 (\operatorname{sat}(F_1)_w/(F_1)_w)\), where \((F_1)_w\) denotes the
column lattice, and \(n_w=v_w(N)\). Then \(v_w(\det a_0)=-s_w\)
and \(v_w(\det a_0^*)=-s_{\bar w}\), so
\[
 v_w(\det(v_1^*\widetilde Jv_1))+s_w+s_{\bar w}+2n_w
                  =v_w(\det G_1).
\]
Taking the product of residue norms accounts for the square \(I_F^2\).
The Gram matrix of \(W\), reordered into the
two isotropic lists with their bordered last vectors, has
zero diagonal blocks and off-diagonal block equal to the
subframe product matrix. On the upper cell this block is
the full matrix.

Below the upper cell a common vector with
last coefficients \((\zeta,1)\), with \(\zeta\bar\zeta=1\),
shows that its determinant is \(-N\zeta\delta_j\).
Reduce the isotropic coefficient vector on the right
modulo \(I\) to its first \(j\) columns. Pairing with the
opposite subframe gives a last column with entries
\((0,\ldots,0,-N\zeta)\) after adding the prescribed
linear combination of the preceding columns. Thus the square root of the
right side of \eqref{eq:marked-quotient-jacobi} is \(N^{2f}\mu_\gamma\) in both cases.
Since \(\operatorname{ind}(N)=N^{2f}\), the link lattice
of integral lifts has discriminant \(\mu_\gamma/I_F\).

Write \(A_L=\Lambda_c\cap A\), \(A_R=\gamma(\Lambda_{c'}\cap A)\),
and denote by \(A_L^0,A_R^0\) the lattices of the first \(j_0\)
columns on the two sides. Let \(\pi\) be the quotient map to \(Q\).
Set
\[
 B_0=\pi(A_L^0+A_R^0),\quad B_1=\pi(A_L+A_R^0),\quad
 B_2=\pi(A_L+A_R),\quad B_3=\operatorname{sat}_Q(B_2).
\]
Pairing with \(\gamma F\) kills \(A_R\) and \(I\cap\Lambda_c\);
it maps \(B_1/B_0\) onto the covector quotient of order
\(i_\gamma\). Pairing with \(F\) kills \(A_L\) and
\(I\cap\Lambda_c\); it maps \(B_2/B_1\) onto the quotient of order
\(i'_\gamma\). Since \(I\cap\Lambda_c\subseteq A_L\), projection
identifies \(B_3/B_2\) with
\[
 \frac{\Lambda_c\cap(A+\gamma A)}{A_L+A_R},
\]
of order \(t_\gamma\). The three indices multiply to
\([B_3:B_0]=I_F\), so \(i_\gamma i'_\gamma t_\gamma\mid I_F\).

Impose the level condition on the lifts by demanding that
their \(A\)-component be divisible by \(M\), after adding
an integral vector of \(I\). This contributes index at most
\([\widehat{\mathcal O}_E:M\widehat{\mathcal O}_E]^{j_0}
=M^{2fj_0}\). The obstruction is the class of that
component in
\[
 (\Lambda_c\cap A)/((\Lambda_c\cap I)+M(\Lambda_c\cap A)).
\]
Its rank before reducing modulo \(M\) is \(j_0\). Denote the resulting full link
lattice by \(L_\gamma^+\). We have proved
\begin{equation}
 t_\gamma d(L_\gamma^+)
   \le \frac{M^{2fj_0}\mu_\gamma}{i_\gamma i'_\gamma}.
 \label{eq:marked-link-lattice}
\end{equation}

\smallskip
\subsubsection{Decomposition of the two link lattices}
\label{sec:pair-lattice-splitting}

\sectionopening{In this subsection, we compare the two lattices constructed in Section~\ref{sec:pair-lattice-single-link}.}

Let \(\gamma,\gamma'\) be two terms of cell ranks \(j,j'\)
over the same agreeing residue block \((c,s,c')\).
Write \(V_1\) for their link intersection and \(V_0\)
for the kernel in \(V_1\) of the two \(z\)-forms.
Let \(i=k+1-\dim V_1\). Under the first
middle projection \(V_0\) is the space of common
\(X_0\)-vectors. Split the first link orthogonally,
first along \(V_1\), then split \(V_1\) along \(V_0\).
The discriminant of its full lattice \(L_\gamma^+\)
is the product of the three discriminants of its
successive intersection and projection lattices.

Indeed the basis matrix in orthogonal coordinates is
block triangular after lifting bases of the projection
lattices; the shears along the earlier subspaces do
not change its determinant. The first piece projects
to a full sublattice of the part of the term lattice
in \(V_0\). The lift is orthogonal to both isotropic
spaces, its two \(z\)-forms vanish, and its \(A\)-part
is divisible by \(M\). Hence it is orthogonal to the
whole translated basis and satisfies the defining term
lattice condition. Write \(d_\gamma\) for the
discriminant of that part of the term lattice. It is
at most the discriminant of the first piece. The
latter metric is the original Hermitian form on
\(X_0\) because both \(z\)-forms vanish.

The second piece is detected injectively by the
two \(z\)-forms. In the positive model they are
pairings, up to signs, against \(z^+\) and
\(\Upsilon_\gamma^{-1}z^+\). If \(u\) is the last
coordinate of \(\Upsilon_\gamma^{-1}z^+\), their
Gram matrix has diagonal \(N,N\) and off-diagonal
\(Nu,N\bar u\). At top rank the adjugate last
column of the basis product matrix sends, by
\(\Upsilon_\gamma\), a vector with last coordinate
\(\delta_{n-1}\) to \(-\delta_n z^+/N\). This follows
by taking the corresponding combination of the
translated basis vectors, orthogonal to \(A\), with
zero second \(X_0\)-coordinate, and first
\(z\)-coordinate \(-\delta_n/N\).
Therefore \(u=-N\delta_{n-1}/\delta_n\), and the
Gram determinant is \(N^2\mathfrak g/|\delta_n|^2\).
At top rank both \(\delta_n\) and \(\mathfrak g\) are nonzero
by Section~\ref{sec:marked-orbital-ranks}. Since \(\mathfrak g\)
is \(N\) times a squared norm, the determinant is positive
at every real place. When \(\delta_{n-1}=0\) it equals \(N^2\).
Below top rank the last common vector gives proportional
\(z\)-forms. Pairing with \(z^+\) is nonzero, so their joint
map on the full link has rank one.

For the second piece, choose enough forms for a nonzero
square pairing determinant.
The values on a projected lattice vector can be
computed on its integral lift because the shear
lies in \(V_0\). They are integral. If the links
agree and the rank is top, the second piece has
dimension two and Section~\ref{sec:marked-meeting-determinant}
applies to its two integral lifts. Thus the determinant has
index at least \(x\) if \(1\le x\le Q_{\cap}(s)\).
In the other cases take \(x=1\), since the selected
determinant is integral and nonzero.

The absolute norm of the Gram determinant of the
selected form vectors is at most
\[
 \left(\frac{\max\{N^f\mu_\gamma,
               \mathfrak g_{\rm norm}(\gamma)\}}{\mu_\gamma}\right)^2.
\]
In rank zero its value is one. In rank one choose either original form
whose restriction is nonzero; its ambient Gram entry is \(N\), of absolute
norm \(N^{2f}\). In rank two the displayed Gram determinant gives
\((\mathfrak g_{\rm norm}/\mu_\gamma)^2\).
Cauchy--Schwarz on the exterior powers at every complex
place, followed by multiplication of the finite basis indices, bounds the index of the pairing
determinant by the product of the discriminant of the
projected lattice and the square root of the absolute
norm of the selected form Gram determinant. The second piece therefore has discriminant
at least \(x\mu_\gamma/\max\{N^f\mu_\gamma,
\mathfrak g_{\rm norm}(\gamma)\}\).
Writing \(c_\gamma\) for the discriminant of the third
piece, the complement to \(V_1\), equation \eqref{eq:marked-link-lattice} now gives
\begin{equation}
 t_\gamma d_\gamma x c_\gamma\le G_\gamma .
 \label{eq:marked-split-gauge}
\end{equation}

\smallskip
\subsubsection{The common residue and the intersection lattice}
\label{sec:pair-lattice-intersection}

\sectionopening{In this subsection, we use the decomposition in Section~\ref{sec:pair-lattice-splitting} to prove the discriminant bound.}

For two terms \(\gamma,\gamma'\) with the same block,
the factor \(m_0=\gamma\gamma'^{-1}\) is congruent to
one on \(\Lambda_c\) modulo \(M\), since unitarity
determines the conjugate reductions from the chosen
ones and \(M\) is a unit at all other places.
On integral lifts
\(y,y'\), the difference form between their two
middle pairings is
\[
  \langle y,y'\rangle-\langle y,m_0y'\rangle
    =\langle y,(1-m_0)y'\rangle\in M\widehat{\mathcal O}_E.
\]
This calculation is in the original lattice
basis. In the positive model the same difference form
between source vectors \(a,b\) is
\(\langle a,(1-\Upsilon_\gamma^{-1}\Upsilon_{\gamma'})b\rangle\).

It vanishes along the link intersection. It pairs the
two complementary spaces perfectly. A vector of the
second link orthogonal to the whole first link for the
difference form lies in the first link, whose graph is
maximal isotropic. The integral lift congruence
descends to the projected complementary lattices because the
shears lie in the intersection. On each complex exterior
power of degree \(i\) one has the determinant bound
\[
 \left|\det\left(\langle a,(1-\Upsilon_\gamma^{-1}
                         \Upsilon_{\gamma'})b\rangle/M\right)\right|
 \le (2/M)^i\sqrt{\det\operatorname{Gram}(a)
                                 \det\operatorname{Gram}(b)}.
\]
It follows by Cauchy--Schwarz and \(\|1-U\|_{\rm op}\le2\)
for a unitary \(U\). Take the product of squared complex
moduli and include the basis determinant indices of the
finite lattices.

The matrix of the pairing divided entrywise by \(M\) on these
finite lattices is integral. Its determinant is nonzero at every
finite place, since the complementary pairing is nondegenerate
over \(E\) and the local bases are invertible. In particular the
determinant before division lies in
\(M^i\widehat{\mathcal O}_E\), and the divided determinant has
index at least one.
Consequently
\begin{equation}
 c_\gamma c_{\gamma'}\ge (M/2)^{2if}.
 \label{eq:marked-complement-gain}
\end{equation}
Lastly the common lattice has index at most
\(t_{\gamma'}\) in the part of the first term lattice
in \(V_0\). For \(v\) in this part choose the marked lift
\(y=v-Ma\) with integral \(a\in A\) and \(y\) orthogonal to
the basis of \(\gamma\). The common middle pair lies in the image of
the rational lift map for the second link. A linear section of this
surjection over \(E\) extends to the finite adeles and gives a lift
\(y'\), with no integrality condition on \(y'\). Thus
\(y-y'\in A\) and \(\gamma^{-1}y-\gamma'^{-1}y'\in A\).
Thus for \(m_1=\gamma'\gamma^{-1}\),
\[
 (m_1-1)y=(y'-y)+\gamma'(\gamma^{-1}y-\gamma'^{-1}y')
                          \in A+\gamma'A .
\]
The vector \(w=(1-m_1)y/M\) is integral on the left
marked lattice by the same-residue congruence.

The products of \(v\) with the
basis of \(\gamma'\) equal those of \(M(a+w)\)
because \(m_1y\) is orthogonal to that basis.
Write
\[
 A_0=\Lambda_c\cap A,\quad A_1=\gamma'(\Lambda_{c'}\cap A),
 \qquad W_0=\Lambda_c\cap(A+\gamma'A).
\]
Let \(P'\) send a vector to its pairings against \(\gamma'F\).
Since \(P'\) vanishes on \(A_1\), the finite module
\(W_0/(A_0+A_1)\) surjects onto \(P'(W_0)/P'(A_0)\).
For \(v\) in the first term lattice restricted to \(V_0\),
the preceding calculation sends \(v\) to \(P'(v)/M\)
in this quotient. Indeed the class vanishes precisely when
\(P'(v)=MP'(a')\) for some \(a'\in A_0\). Then \(v-Ma'\) is an
integral lift orthogonal to \(\gamma'F\), which is exactly the
second term-lattice condition. Membership in the first term
lattice and in \(V_0\) was already imposed. Thus the kernel
is \(L_{12}\), and its index divides \(t_{\gamma'}\), by the
definition of that torsion index.
The same argument in the other order gives
\[
 d\le t_{\gamma'}d_\gamma,\qquad
 d\le t_\gamma d_{\gamma'}.
\]

The first pieces of the two link lattices are full in
\(V_0\), so the finite indices just proved make
\(L_{12}\) a full lattice there. It lies in the
integral definite lattice \(\Lambda_c^0\), hence \(d\ge1\).
Put
\[
 l=k-\dim V_0,\qquad
  X=\begin{cases}
      x,&i=0,\ j=n,\\
      1,&\text{otherwise},
     \end{cases}
 \quad 1\le x\le Q_{\cap}(s).
\]
The equal-link case is \(i=0\), since both links have
dimension \(k+1\). On the graph of \(\Upsilon_\gamma\),
the space with both \(z\)-coordinates zero has dimension
\(k-1\) at top rank, and \(k\) below top rank, by the
two-form calculation above. This also shows that equal
links have the same top-rank status, so the value of
\(X\) is symmetric in the terms. If \(r_1\) is the rank of the two
forms restricted to \(V_1\), then
\[
 \dim V_0=k+1-i-r_1,\qquad l=i+r_1-1
                   \le i+(j-\varrho)_+.
\]
In particular, equal links have \(l=1\) in the top cell and
\(l=0\) in the lower cells.

\begin{lemma}[Discriminant of the pair lattice]\label{lem:discriminant-pair-lattice}
For the original terms over one agreeing residue \(s\), with cell ranks
as in Section~\ref{sec:marked-labelled-frames}, let \(d,X,i,l\) be as
above. For \(1\le x\le Q_{\cap}(s)\),
\begin{equation}\label{eq:marked-pair-discriminant-gain}
       (dX)^2\le (2/M)^{2if}G_\gamma G_{\gamma'},\qquad
       l\le i+(j-\varrho)_+.
\end{equation}
\end{lemma}

The first inequality follows by multiplying the two torsion bounds
and applying \eqref{eq:marked-split-gauge} to each term and
\eqref{eq:marked-complement-gain} to the complement.
For near terms both gauges are at most \(\Delta_{\rm lat}\).
Taking \(x=1\) in \eqref{eq:marked-pair-discriminant-gain}
and using \(M/2\ge b^{18}\) gives
\[
                 b^{18if}d\le\Delta_{\rm lat}.
\]
In particular \(d\le\Delta_{\rm lat}\) and
\(l\le i+1\le n^3\). Hence all such near pairs satisfy
the rank and discriminant conditions of
Section~\ref{sec:marked-pair-count}.

\section{Character cancellation and Schur's test}
\label{sec:orbital-cancellation-analysis}

\sectionopening{In this section, we apply character orthogonality to the rational terms counted in
Section~\ref{sec:orbital-pair-counts}. The resulting cell estimates
and Schur bound give the off-diagonal sums used in
Section~\ref{sec:full-orbital-blocks}.}

\subsection{Character cancellation on the marked blocks}
\label{sec:marked-orbital-cancellation}

\sectionopening{In this subsection, we integrate the two actions of the Bessel unipotent subgroup on the
terms from Section~\ref{sec:marked-full-to-cut}. Character
orthogonality leaves the stabilizer agreement condition analyzed in
Section~\ref{sec:marked-orbital-ranks}.}

Let \(T_0\) be a rational term set invariant under \(U\)
on both sides. On \((T_0\cap\mathcal T(c,s,c'))\times
G_\infty\) the group \(U_c\times U_{c'}\) acts by
\[
 (u,u')\cdot(\gamma,y)=(u\gamma(u')^{-1},uy).
\]
This action preserves counting times Haar measure.
It preserves the full and cut kernels \(K_\gamma^\sharp(y)\)
of Section~\ref{sec:marked-full-to-cut}, because the real
characters on the two class lattices are trivial by the
product formula and the original principal congruence.
The cut uses a left unipotent-invariant length.
One can replace the original weight
\(\beta_c(y)\beta_{c'}(\gamma^{-1}y)\) by any nonnegative
measurable weight with orbit sum one. Insert the new orbit
sum, change variables in each summand, and sum the old
weight. Tonelli and the absolute convergence proved in
Section~\ref{sec:marked-full-to-cut} justify this both for
the norm of the kernel and for the kernel itself. The
same argument applies to the norm of the full-minus-cut kernel.

For a double coset with representative \(\gamma\), put
\(\Gamma_\gamma=U_c\cap\gamma U_{c'}\gamma^{-1}\).
Write its terms uniquely as \(u\gamma(u')^{-1}\), with
\(u\) running over representatives of \(U_c/\Gamma_\gamma\)
and \(u'\in U_{c'}\). After the substitution \(y\mapsto uy\),
the sum of the right cutoffs over \(u'\) is one.
The remaining weight \(\sum_u\beta_c(uy)\) has orbit
sum one for \(\Gamma_\gamma\). The contribution is thus
\(\int_{\Gamma_\gamma\backslash G_\infty}
K_\gamma^\sharp(y)\,dy\).

Say the rational characters agree at \(\gamma\) if
\(\chi_f(u)=\chi_f(u')\) whenever \(u,u'\in U(F_0)\)
and \(u\gamma=\gamma u'\), where \(F_0\) is the
totally real subfield of \(E\) and \(\chi_f\) denotes the
finite Bessel character. On the real unipotent group
\(H_\gamma=U_\infty\cap\gamma U_\infty\gamma^{-1}\), the kernel
transforms on the left by the quotient of the two real
characters. This quotient is trivial on \(\Gamma_\gamma\).
If the rational characters disagree, their rational element
gives a nontrivial value of the real quotient by the product
formula. Integrate in stages over \(H_\gamma\backslash
G_\infty\) with fiber \(\Gamma_\gamma\backslash H_\gamma\)
by the quotient integral formula for the unimodular groups.
Right translation by the real element preserves the fiber
measure and multiplies the integrand by the nontrivial
value. The fiber integral is zero on almost every fiber
by absolute integrability. Therefore every stable set of
rationally disagreeing terms contributes zero.

There is also a finite test on a whole residue block. Let
\(\bar U\) be the reduction of the integral finite unipotent
group, with its induced character \(\psi_U\).
For \(\bar u,\bar u'\in\bar U\), lift them to the integral
finite group. Approximate the lifts in the respective
class bases by rational unipotents \(\alpha,\alpha'\)
with the same reductions. The free coordinates and skew
center give this approximation as in
Section~\ref{sec:marked-residue-projection}.

The class
representatives fix the basis, so this conjugation
preserves the character. The approximants normalize
the class principal unipotent groups since their finite
transports are integral and \(J\) is normal in the
integral stabilizer. Under the change
\((\gamma,y)\mapsto(\alpha\gamma(\alpha')^{-1},\alpha y)\)
the translated weight has orbit sum one in the new block.
By the cutoff identity and the product formula,
\[
 A_{T_0}^\sharp(c,\bar u s(\bar u')^{-1},c')
  =\psi_U(\bar u)^{-1}\psi_U(\bar u')A_{T_0}^\sharp(c,s,c').
\]
In particular an agreeing residue for a nonzero block
must satisfy \(\psi_U(\bar u)=\psi_U(\bar u')\) whenever
\(\bar u s=s\bar u'\).

\subsection{The common flag and the cell rank}
\label{sec:marked-orbital-ranks}

\sectionopening{In this subsection, we use agreement of the characters from
Section~\ref{sec:marked-orbital-cancellation} to compare the isotropic
flags. Their intersections determine which ranks contribute to the
open and closed terms in Section~\ref{sec:marked-orbital-reduction}.}

Suppose the rational characters agree at \(\gamma\).
Write \(Fx=\gamma Fy\) for a common vector supported
in both bases through index \(a<\varrho\), with
coefficient pair \((x_a,y_a)\). Let \(\lambda\) be a
linear functional vanishing on both initial segments through
\(a\), and write \(\lambda=h(v,\cdot)\).
For \(A_1=tFx\) consider
\[
 u(w)=w+h(v,w)A_1-h(A_1,w)
                         \bigl(v+\tfrac12 h(v,v)A_1\bigr).
\]
Expansion using \(h(A_1,A_1)=h(v,A_1)=0\) gives
\(h(u(w),u(w'))=h(w,w')\).
In the marked Witt order the dual coordinates of \(v\)
through index \(a\) vanish, and \(h(A_1,\cdot)\) reads
only these dual columns.

Thus the corrections are
strictly upper triangular in the Witt blocks, with
identity middle block. In particular \(u\in U(F_0)\).
It acts on \(f_b\) by adding \(\lambda(f_b) A_1\), so
its simple-root sum is \(t x_a\lambda(f_{a+1})\).
The conjugate \(\gamma^{-1}u\gamma\) has the same formula
with \(A_1=t\gamma Fy\) written in the second basis,
giving root sum \(t y_a\lambda(\gamma f_{a+1})\).
Put \(c=\lambda(x_a f_{a+1}-y_a\gamma f_{a+1})\).
For \(t=-M\delta_E q\), agreement gives
\(\psi_{E,f}(qc)=1\) for every \(q\in E\), by
Section~\ref{sec:period-real-point}. If \(c\ne0\), take
\(q=(2[E:\mathbb Q]c)^{-1}\). Then
\(\operatorname{Tr}_{E/\mathbb Q}(qc)=1/2\), so the product
formula gives \(\psi_{E,f}(qc)=-1\). Hence \(c=0\).
The annihilator criterion puts this difference in the
sum of the two initial segments. Rearranging supplies a common
vector with coefficient pair \((x_a,y_a)\) at \(a+1\).

Iteration to the last position and comparison of norms
there give \(x_a\bar x_a=y_a\bar y_a\), since the norm of
a basis vector at last coefficient \(x_a\) is
\(-Nx_a\bar x_a\). Applied at the larger of the two
highest indices of a nonzero common vector, this shows
that both indices agree. A nonzero common vector of
least top index \(j\) can be scaled to give a pair
\((\zeta,1)\), \(\zeta\bar\zeta=1\), which then occurs
at every index at least \(j\).

Write \(\delta_j\) for the leading minor of \(Z_\gamma\)
of order \(j\), with \(\delta_0=1\), and put
\(\mathfrak g_\gamma=\delta_n\bar\delta_n-
N^2\delta_\varrho\bar\delta_\varrho\).
For the last adjugate column \(q\) of \(Z_\gamma\),
the products of \(\gamma Fq\) with the basis vanish
except at the last entry \(\delta_n\). Its last
coefficient in the second basis is \(\delta_\varrho\).
It lies in \(A^\perp\) with \(z\)-coordinate \(-\delta_n/N\).
Comparing its norm in these two expressions gives
\(\mathfrak g_\gamma=N h(w_0,w_0)\) for its \(X_0\)-part
\(w_0\). Thus a nonzero \(\mathfrak g_\gamma\) implies
\(\delta_n\ne0\), and proves rank \(n\). If
\(\mathfrak g_\gamma=0\) and \(\delta_n\ne0\), the same
adjugate column gives a nonzero common vector. If
\(\delta_n=0\), any nonzero \(q\in\ker Z_\gamma\)
gives \(\gamma Fq\in A+X_0\) of nonpositive norm,
hence in \(A\). This also gives a nonzero common vector.

For zero discriminant with rational agreement, take the
least top index \(j\) as above. The shared isotropic
vectors of indices \(j,\ldots,\varrho-1\) span
\(A\cap\gamma A\) by descending elimination of
their highest coefficients. If \(j>0\) and
\(\delta_j=0\), a nonzero vector in the first \(j\)
columns of \(\gamma F\) pairs to zero with the first
\(j\) columns of \(F\). It is perpendicular to the
shared isotropic vectors and hence to all of \(A\).
It also pairs to zero with the final shared basis vector, whose coefficient at \(z\) is nonzero,
so it is perpendicular to \(z\). It is isotropic
in \(A+X_0\) and thus belongs to \(A\). Its top
index is below \(j\) in the second basis and therefore
in both bases, contradicting minimality. This gives
\(\delta_j\ne0\) and the remaining cell-rank conditions
of Section~\ref{sec:marked-labelled-frames}. This rank is unique.
No index below \(j\) admits the required common vector. For
\(j<h\le\varrho\), the common vector at index \(j\) lies in
\(A\), is orthogonal to \(F\), and is a nonzero combination of
the first \(h\) columns of \(\gamma F\). Thus \(\delta_h=0\).
The zero discriminant excludes \(h=n\). If \(j=0\), the shared
isotropic basis gives \(\gamma A=A\).

\subsection{Scalar cosets and the surviving terms}
\label{sec:marked-orbital-reduction}

\sectionopening{In this subsection, we classify the terms satisfying the agreement and rank conditions of
Sections~\ref{sec:marked-orbital-cancellation}
and~\ref{sec:marked-orbital-ranks}. This identifies the scalar
contributions and the terms estimated by the orbital bounds.}

If the rational characters agree and \(\gamma A=A\),
the common vector \(f_0\) has top index zero in
both bases. Thus \(\gamma f_0=\zeta f_0\) for
\(\zeta\bar\zeta=1\), and the common pairs above give
\(\gamma f_a-\zeta f_a\in\langle f_b:b<a\rangle_E\)
by successive substitution. Hence \(\zeta^{-1}\gamma\)
is in the rational Bessel subgroup \(R(F_0)=
(U\rtimes H)(F_0)\). Indeed it acts trivially on the
successive isotropic lines and fixes the class of \(z\)
in \(A^\perp/A\). In a term of \(\mathcal T(c,s,c')\)
the first diagonal entry \(\zeta\) of the integral
transporter in the marked class basis is integral at
every finite place. So is \(\zeta^{-1}=\bar\zeta\).
It follows that \(s\in\operatorname{red}(\zeta)H_R\).

Put
\[
 \Gamma_*=
 \{\gamma:\mathfrak g_\gamma\ne0\}
 \ \cup \{\gamma:\mathfrak g_\gamma=0,\ \gamma A\ne A,                       \text{rational characters agree}\}.
\]
This is stable under both unipotent actions. On the
basis they induce upper unitriangular column moves and
lower unitriangular covector moves on the product matrix,
so the leading minors are preserved. They preserve \(A\),
and inner conjugations preserve the unipotent character.
On \(R(F_0)\) the first product column vanishes,
since the first basis vector is fixed and orthogonal
to the basis. Thus \(R(F_0)\) and \(\Gamma_*\) are
disjoint. Outside their union a rationally agreeing
term must preserve \(A\) and hence belongs to a scalar
coset as above. Rationally disagreeing terms outside
this union contribute zero by
Section~\ref{sec:marked-orbital-cancellation}.
For residues outside the nontrivial integral norm-one
scalar cosets we obtain
\begin{equation}\label{eq:marked-off-bessel-reduction}
 A^\sharp_{R(F_0)^c}(c,s,c')
                      =A^\sharp_{\Gamma_*}(c,s,c').
\end{equation}
Every term on the right has a cell rank
\(1\le j\le n\) by Section~\ref{sec:marked-orbital-ranks}.
The nonzero discriminant terms have \(j=n\).

An integral norm-one scalar \(\zeta\) lies in \(\mu_{q_1}\) by
Kronecker's theorem and Section~\ref{sec:splitting-level-characters}.
At each level place reduction is injective on \(\mu_{q_1}\):
if \(\zeta\ne1\) reduces to one, then reducing
\(1+\zeta+\cdots+\zeta^{q_1-1}=0\) gives \(p\mid q_1\), contrary
to \(p\equiv1\pmod{q_1}\). An element of \(\operatorname{red}(\zeta)H_R\)
acts on the marked span by the scalar times a unitriangular matrix.
Thus fixing a nonzero vector forces \(\zeta=1\).
For a covector use the conjugate-place action of
Section~\ref{sec:full-orbital-blocks}. In particular any one
of the prescribed fixers excludes the nonidentity scalar cosets.
On \(H_RG_i\) the untouched factor fixes the first basis vector
and also excludes these cosets. This gives
a common basis vector at each of the marked places
and conjugate places of that factor, with meeting
norm at least \((p_{1-i}^{\rm lev})^{2f}\ge(M/b)^f\), since
\(p_i^{\rm lev}\le b p_{1-i}^{\rm lev}\) by Section~\ref{sec:datum}.
Every scalar coset has vanishing first leading minor
at all marked places, so the open set avoids them all.
For a fixer at every first-prime place, any fixed
nonzero vector in the marked span lies in the intersection
of that span with its image. A fixed covector gives the
same intersection at the conjugate place via the marked
Hermitian pairing and inverse-transpose action.
Thus the meeting norm is at least \((p_0^{\rm lev})^f\)
on the full fixer.

\subsection{The real estimate in the open Gram cell}
\label{sec:real-open-cell-contraction}

\sectionopening{In this subsection, we estimate a real orbital integral when the Gram matrix is in the
open cell. The bounds of Section~\ref{sec:real-differentiated-schur}
control the derivatives in the passage from a Gram neighborhood to a
fixed Gram matrix.}

Work at one real embedding in the marked orthonormal basis
\(E=(e_0,\ldots,e_{\varrho-1},z)\), with \(n=\varrho+1\)
and \(E^*JE=-Q_0\), where \(Q_0\) projects onto the last column.
Use the full Bessel vector \(W\), its quotient mass
\(m_W=\|W\|^2_{U\backslash G}\), and its formal degree \(d_W\)
in \(dg\). Put
\[
 Z=E^*J\gamma E,\qquad
 \Delta(Z)=|\det Z|^2-|\det Z_{<n-1,<n-1}|^2 .
\]
Assume \(\Delta(Z)>0\) and that some \(y_0\) has
both \(y_0^{-1}E\) and \(y_0^{-1}\gamma E\) bounded by
\(\rho=b^{37n}\) in each column.

\smallskip
\subsubsection{Haar density in Gram coordinates}
\label{sec:gram-cell-haar}

\sectionopening{In this subsection, we compute the density for the real estimate of Section~\ref{sec:real-open-cell-contraction}.}

The pointwise basis stabilizer is \(U_0\rtimes H\) with
\(H=U(k)\). Its Haar is \(du\,dh\), with \(dh\) a
probability and \(du\) Lebesgue in the Eichler coordinates.
This Haar is invariant under inversion since \(H\)
preserves the coordinate volume and \(U_0\) is unimodular.

The full Gram fibre has density
\(2^{-r}\operatorname{vol}U(r)\,dg\) in the marked
Hermitian coordinates by Section~\ref{sec:real-frame-haar}.
For a rectangular tuple \(Y\), split \(Y=JEZ+F_0p\),
where \(F_0\) consists of the free isotropic and definite
columns. The blocks \(JE,F_0\) form a Euclidean orthonormal
basis. For invertible \(Z\), write \(Y=Y'Z\).
In \(A\oplus X_0\oplus\mathbb Cz\oplus A^\vee\)
the columns of \(Y'\) have blocks
\[
 Y'=\begin{pmatrix} A_0&a\\ B&x\\0&-1\\I&0 \end{pmatrix}.
\]
For \(T'=(Y')^*JY'\), its first Gram block is
\(A_0+A_0^*+B^*B\), its cross block is \(a+B^*x\),
and its last entry is \(\|x\|^2-1\).
Solving \(A_0=S+T'_{00}/2-B^*B/2\) gives
\(2^{-\varrho}du\) in the skew and free coordinates,
with the remaining factor in \(dT'_{00}\).
The first columns are the Eichler translate of the columns
with \(B=S=0\) at that first Gram block. On the remaining
column, the Eichler action on the isotropic coordinates is
a translation once its definite coordinates are fixed.
Thus solving for \(a\) also gives Jacobian one.
Polar integration in \(x\) gives
\(\tfrac12\operatorname{area}(S^{2k-1})
(1+T'_{nn})^{k-1}\,dh\) times the last real Gram coordinate. The angular measure is the pushforward of probability Haar
under \(U(k)\to U(k)/U(k-1)\).

Right multiplication by \(Z\) scales the measure of the free
coordinates by \(|\det Z|^{2(\varrho+k)}\).
For \(T=Z^*T'Z\), Hermitian volume changes by
\(|\det Z|^{2n}\). In fact unitary factors preserve it,
and diagonal singular values \(s_i\) give \(s_i^2\) on
the \(i\)-th real diagonal and \(s_i s_j\) on each of
the two real upper coordinates for the pair \(i<j\).
The net Gram-fibre factor is \(|\det Z|^{2(k-1)}\).
At \(T=-Q_0\), the radius satisfies
\(1+T'_{nn}=\Delta(Z)/|\det Z|^2\).

The resulting basis fibre in the open cell has density
\[
 2^{-(\varrho+1)}\operatorname{area}(S^{2k-1})
                      \Delta(Z)^{k-1}\,dZ\,du\,dh .
\]
Here \(dZ\) is ordinary complex entry measure. The fibre comparison
holds at the prescribed Gram matrix \(T_0=-Q_0\). Indeed all the
columns in the open chart are independent. At such a matrix \(Y\),
\(Y^*J\) has a right inverse \(C\); for a Hermitian increment \(D\),
\[
 d(Y^*JY)[CD/2]=D .
\]
The fibre integral of a continuous test compactly supported in a
submersion chart is therefore continuous in the Gram variable. Average
over shrinking neighborhoods of \(T_0\) and exhaust the open chart
by such compact tests. Positivity gives domination by the basis
fibre measure.
Completing with dual isotropic and definite columns,
as in Section~\ref{sec:real-frame-haar}, multiplies by
\(2^{-\varrho}du'\) and
\(2^{-k}\operatorname{vol}U(k)\,dh'\), respectively.

Comparison with the full Gram density gives
\[
 \int c_G\Delta(Y)^{k-1}v(s\gamma_Y s')\,dY\,ds\,ds'
       \le \int_G v\,dg,\qquad
 c_G=\frac{\operatorname{vol}U(k)}{\operatorname{vol}U(r)}
                        \frac{2\pi^k}{(k-1)!}.
\]
The left variables range over the open cell and both
basis stabilizers, with the section \(\gamma_Y\) given below.
The inequality of measures extends to nonnegative
measurable tests.

\subsubsection{A neighborhood in the original group}
\label{sec:gram-cell-neighborhood}

\sectionopening{In this subsection, we use the density of Section~\ref{sec:gram-cell-haar} to compare neighborhoods in the original measure.}

In the original Eichler
coordinates of \(U_0\), write its parameters as
\((B,C)\) with \(C+C^*=B^*B\). Its group law is
\[
 (B,C)(B',C')=(B+B',C+C'+B^*B').
\]
Let \(V_R\) be the ball \(\|B\|\le R,\ \|C\|\le R^2\).
The group law shows \(V_R V_{R'}\subset V_{R+R'}\).
The Haar measure is Lebesgue measure in the real coordinates
of \(B\) and the skew part of \(C\). The dilation
\((B,C)\mapsto (RB,R^2C)\) has Haar factor
\(R^{2\varrho(k+\varrho)}\).
For \(T\ge8r\), take
\[
   \Omega=V_{r^2T^2},\qquad A_0=\Omega\{y:\|y\|\le T\}.
\]
Both sets are compact and \(\Omega\) has positive volume.
The block formula gives \(\|u\|\le(1+r^2T^2)^2\) on \(\Omega\),
so \(\|y\|\le T^{10}\) on \(A_0\).

On a nonempty left \(U_0\)-slice there is a representative
\(z\) of norm at most \(T\). A point in the slice has
\(u z=s x\), \(s\in\Omega\), \(\|x\|\le T\).
Then \(s^{-1}u=xz^{-1}\) has norm at most \(T^2\), since
\(\|z^{-1}\|=\|z\|\). Its two Eichler blocks have
norm at most \(T^2\), whence it lies in \(V_{T^2}\).
The slice has volume at most the volume of
\(V_{(r^2+1)T^2}\), at most
\((1+r^{-2})^{2\varrho(k+\varrho)}\operatorname{vol}(\Omega)
 \le 3\operatorname{vol}(\Omega)\).
The equality of volumes before and after changing the
representative uses right invariance of \(du_0\).

For the section \(\gamma_Z\) constructed below, put
\(M_{\rm loc}=\rho^{9n}/\Delta(Z)\).
The boxed columns give \(|Z_{ij}|\le\rho^2\), so
\[
 0<\Delta(Z)\le|\det Z|^2\le(n\rho^2)^{2n}\le\rho^{6n}.
\]
Thus \(M_{\rm loc}\ge\rho\ge8r\) and \(M_{\rm loc}^{-1}\le\Delta(Z)\).
In this local calculation only, write \(M=M_{\rm loc}\),
set \(R=M^{9n}\), and take \(T=R^5\). The section is the
identity outside the span of \(E\) and
\(E'=(e_0^*,\ldots,e_{\varrho-1}^*,x_0)\), with \(x_0\)
the marked definite vector. Its defining basis equations
give the following identity for every \(a<\varrho\):
\[
 e_a^*=\gamma_Z^{-1}E(Z^*)^{-1}\mathbf e_a
             +\tfrac12\sum_{i<\varrho}
                  (Z^{-1})_{i,\mathrm{last}}
                  ((Z^*)^{-1})_{\mathrm{last},a}\,e_i ,
\]
where \(\mathbf e_a\) is the coordinate vector.

It results from the equation taking the section's
\(Z^*\)-dual columns to \(E(Z^*)^{-1}\); the last
positive basis vector occurs only in the last column.
For \(g\) in the support test, the columns of
\(g^{-1}E\) have norm at most \(M\), and
\(\gamma_Zg\) can be moved by \(u\in U\) to \(z'=u\gamma_Zg\)
of norm at most \(M\), by the Bessel length bound.
Indeed approximate the infimum of \(\|s\gamma_Zg\|+1\)
for \(s\in UH\) to within \(1/2\), and remove the
unitary compact factor.

Put \(Z'=E^*J u\gamma_Z E\). Since the action of \(u\)
on \(E\) is upper unitriangular, the leading minors
are unchanged under \(Z\mapsto Z'\), and
\((Z')_{ij}=\langle (z')^{-1}e_i,g^{-1}e_j\rangle_J\)
with the last index interpreted as \(z\). Thus the
entries of \(Z'\) have norm at most \(M^2\);
\(\Delta(Z')=\Delta(Z)\). The adjugate estimate gives
\(\|(Z')^{-1}\|\le R\) and \(\|Z^{-1}\|\le R\).
If \(uE=EU_E\), then \(Z=U_E^*Z'\) and
\(U_E(Z^*)^{-1}=((Z')^*)^{-1}\). Applying \(g^{-1}\)
to the change of basis now replaces the first summand
by \((z')^{-1}E((Z')^*)^{-1}\mathbf e_a\).

It bounds each \(g^{-1}e_a^*\) by
\(nMR+\varrho MR^2/2\le R^4\).
Finally, for \(L=g^{-1}\) use
\(LL^*=J+L(1-J)L^*\). The columns of \(1-J\) are zero
or signed differences of the marked isotropic and dual
vectors, and \(2z\). Therefore
\(\|L(1-J)\|\le(4\varrho+2)R^4\),
so \(\|L\|^2\le1+(4\varrho+2)R^4\|L\|\).
This gives \(\|g\|+1\le8nR^4\le R^5\).
Thus if \(g^{-1}E\) is boxed and the Bessel length
of \(\gamma_Zg\) is at most \(\rho\), then \(\|g\|\le T\).

On the original double coset with Gram matrix \(Z\), write
\(\gamma=s\gamma_Z s'^{-1}\) with \(s,s'\) fixing the
basis. Indeed the common Gram matrix of the two ordered pairs
is \(B(1)\), where
\[
 B(t)=\begin{pmatrix}-tQ_0&Z\\ Z^*&-tQ_0\end{pmatrix},\qquad
 \det B(t)=(-1)^n|\det Z|^2
    (1-t^2|(Z^{-1})_{nn}|^2),\quad 0\le t\le1.
\]
The determinant follows by interchanging the two column blocks and
taking the Schur complement of \(Z\). It is nonzero throughout this
interval since \(\Delta(Z)>0\). Thus \(B(1)\) has the same signature
\((n,n)\) as \(B(0)\). Both orthogonal complements are positive
definite of dimension \(k-1\), so the isometry matching the ordered
pairs extends by matching orthonormal bases there. For \(v\in\Omega\) and \(h\in H\)
choose \(t=s'(vh)^{-1}\). The support test at the section
applies to \(g=(vh)^{-1}y\) because the first basis is
unchanged and Bessel length is left invariant under
\(s\). If the columns of \(y^{-1}E\) are bounded by \(\rho\)
and \(\gamma t y\) has Bessel length at most \(\rho\),
it gives \(\|v^{-1}y\|=\|g\|\le T\), so \(y\in A_0\).
The support implication holds for each shift and all \(y\).

\subsubsection{The transverse integral}
\label{sec:gram-cell-transverse}

\sectionopening{In this subsection, we apply the neighborhood estimate of Section~\ref{sec:gram-cell-neighborhood} to the section of the Gram map.}

Write \(P_0=\operatorname{diag}(1,\ldots,1,0)\)
and \(Q_0=1-P_0\), and put
\[
 \begin{aligned}
  H_Y&=Y^{-*}Q_0Y^{-1},&
  \eta_Y&=(1-|(Y^{-1})_{\rm last,last}|^2)^{1/2},\\
  A_Y&=-Q_0-\tfrac12P_0H_Y(1+Q_0),&
  L_Y&=EA_Y+E'(P_0+\eta_Y Q_0).
 \end{aligned}
\]
The block Gram matrix on \((E,E')\) is
\(\left(\begin{smallmatrix}-Q_0&P_0\\ P_0&Q_0\end{smallmatrix}\right)\).
In particular
\[
  E^*J L_Y=1,\qquad
  L_Y^*J L_Y=-Q_0+A_Y^*P_0+P_0 A_Y+\eta_Y^2Q_0=-H_Y,
\]
where \(Q_0 H_YQ_0=(1-\eta_Y^2)Q_0\).
The isometry sending \((E,L_{Y^*})\) to
\((L_Y Y,EY^{-*})\) exists because the displayed identities
give identical Gram matrices, and both ordered pairs are
bases of the span of \((E,E')\). Extend it by the identity
on the definite orthogonal complement to get \(\gamma_Y\).
In particular it has the original basis products \(Y\).
If \(S_Y=L_Y Y\), its column formula is
\[
 \gamma_Y=1-EE^*-E'E'^*+S_Y E^*
     +(EY^{-*}-S_Y A_{Y^*})(P_0+\eta_Y^{-1}Q_0)E'^* .
\]
These equations give the dual-column identity used above.

Suppose \(P\ge8r\) bounds \(\|Y\|,\|Y^{-1}\|,\eta_Y^{-1}\).
For a real tangent of unit norm,
\[
   \|\dot Y^{-1}\|\le P^2,\quad
   |\dot\eta_Y|\le P^3,\quad
   |(\eta_Y^{-1})^{\boldsymbol\cdot}|\le P^5 .
\]
The product rule gives \(\|A_Y\|\le2P^2\),
\(\|\dot A_Y\|\le2P^3\),
\(\|S_Y\|\le3P^3\), and
\(\|\dot S_Y\|\le4P^4\).
Thus \(\|\gamma_Y\|\le P^{18}\) and
\(\|\dot\gamma_Y\|\le P^{25}\).
The stable section neighbourhood can be taken as
\(\|Y-Z\|<P^{-6}\), with
\(M\ge8r\), \(M^{-1}\le\Delta(Z)\), \(|Z_{ij}|\le M^2\),
\(R=M^{9n}\), and \(P=(R^5)^n\). In fact the adjugate
and determinant estimates give \(\|Z\|,\|Z^{-1}\|,\eta_Z^{-1}\le
M^{8n}\le P/2\). A perturbation of norm \(P^{-6}\) keeps
the inverse below \(P\) and changes it by at most \(P^{-4}/2\).
The absolute change in \(1-|(Y^{-1})_{\rm last,last}|^2\)
is at most \(2P^{-4}\), whereas its initial value is at least
\(4/P^2\). Thus \(\eta_Y^{-1}\le P\).
The determinant ratio of \(Z=(1+(Z-Y)Y^{-1})Y\)
is bounded above by \((1+P^{-5})^n\le9/8\).
The relative loss in \(\eta_Z^2\) is at most
\(2P^{-4}/(4P^{-2})\le 1/4\).
Since \(\Delta(Y)=|\det Y|^2\eta_Y^2\), these bounds give
\(\Delta(Y)\ge (3/4)(8/9)^2\Delta(Z)>\Delta(Z)/2\).

Let \(c=c_G(\Delta(Z)/2)^{k-1}\).
For a nonnegative function \(v\) invariant under the full left \(UH\),
a measurable cutoff of integral one on each left
\(U_0\)-orbit exists by local sections of \(U_0\backslash G\).
In a section chart take a compactly supported continuous
density on \(U_0\) of mass one and multiply it by a partition
of unity on the quotient. Restrict the cutoff to the inverse
image of the Gram ball.

Its \(U_0\)-integral there remains one,
since a basis stabilizer keeps the Gram matrix fixed.
The lower Haar density above and the probability Haar of \(H\)
then give
\[
 c\int_{\|Y-Z\|<P^{-6}}\int_{H\times U_0}
              v(\gamma_Y(uh)^{-1})\,dh\,du\,dY
 \le \int_G \chi(y)v(y)\,dg(y).
\]
In the right integral unfold first along \(U_0\), then
along \(U/U_0\), which acts on \(E\) by unitriangular
matrices. If two points in a \(U\)-orbit lie over the Gram
ball, the adjoint of the transition matrix on \(E\) is the
product of the first Gram matrix with the inverse of the
second. All its entries are at most \(P^2\) in modulus.
Using the original Haar on the upper entries of the
basis matrix, the last unfolding contributes at most
\((2P^2)^{2n^2}\). This proves
\[
 c\int_{\|Y-Z\|<P^{-6}}\int_{H\times U_0}
              v(\gamma_Y(uh)^{-1})\,dh\,du\,dY
 \le (2P^2)^{2n^2}\int_{U\backslash G}v.
\]

For matrix-entry words \(j\) of length at most \(2n^2\),
Section~\ref{sec:real-differentiated-schur} gives
\[
 \int_{U\backslash G}\left\|\int_G\beta(y)W_j(g y)\,dg(y)
                      \right\|^2
 \le P^{2|j|}\frac{m_W}{d_W}\int_G|\beta|^2\,dg ,
\]
since \(b^5\le P\). The derivatives have the same
unitary left Bessel covariance as \(W\).

For a test supported in \(A_0\), the logarithmic tangent
for differentiation at \(gy\) is \(y^{-1}Xy\) when
differentiating at \(g\) along \(gX\).
Since \(\|y\|\le P^{20}\), each matrix-entry coefficient
contributed by this conjugation, divided by \(P^{40}\),
has modulus at most one. More precisely attach the fixed
weight \((y^{-1})_{ac}y_{db}/P^{40}\) to the differentiation generator \(E_{ab}\) and the external coefficient \(X_{cd}\).
After expansion each integral is a convolution with a
weight bounded by \(|\beta|\) and one of the \(W_j\). Differentiation under the
integral uses continuity and boundedness of these
derivatives on the compact support, locally in the external
variable. Each of the \(r^4\) possible new generators contributes at most \(P^{40}\|X\|\).
On the cube of side \(P^{-8}\) based at \(Z\) in
\(2n^2\) entry coordinates, take \(g=\gamma_Y(uh)^{-1}\)
with \(u\in\Omega\), so that \(\|u^{\pm1}\|\le P^{20}\).
For each real entry coordinate of \(Y\),
\[
 X=g^{-1}\dot g
   =(uh)\gamma_Y^{-1}\dot\gamma_Y(uh)^{-1},\qquad
 \|X\|\le P^{20+18+25+20}\le P^{85},
\]
since \(h\) is Euclidean unitary and
\(\|\gamma_Y^{-1}\|=\|\gamma_Y\|\).
Therefore each first derivative has a sum of at most
\(r^4\) terms with coefficients at most \(P^{125}\).

For a Hilbert-valued function on \([0,\epsilon]\),
\[
 \|a(0)\|^2\le 2\epsilon^{-1}\int_0^\epsilon\|a\|^2
                   +2\epsilon\int_0^\epsilon\|a'\|^2 .
\]
Apply it successively in all \(2n^2\) coordinates.
At each step apply it to the separate convolutions
obtained at the preceding step, with the previous
external coefficients already bounded. Each application
adds at most one differentiation generator and leaves the
fixed weights supported on \(A_0\). Per coordinate the coefficient sum is at most
\(2(1+P^{258})P^8\), since \(r^8\le P^8\) in the
squared derivative bound. Apply the Gram-ball inequality
to each word, whose squared norm is left Bessel-invariant.
The combined contribution per coordinate is at most \(P^{275}\).
The quotient Schur bound contributes at most another \(P^{4n^2}\).
This proves the transverse estimate
\[
 c\int_{H\times\Omega}
  \left\|\int_{A_0}\beta(y)W(\gamma_Z(uh)^{-1}y)\,dg(y)
                                                    \right\|^2 dh\,du
   \le P^{2000n^2}\frac{m_W}{d_W}\int_{A_0}|\beta|^2\,dg .
\]
The cube lies in the Gram ball since
\(2n^2P^{-8}<P^{-6}\).

For \(a=(h,u)\), put \(g_a=\gamma_Z(uh)^{-1}\) and use
the shift \(t_a\) with \(\gamma t_a=s g_a\) constructed above.
The Bessel covariance is unitary on the value space, so
\[
 \begin{aligned}
 \int_{A_0}\phi(y)W(\gamma t_a y)W(t_a y)^*\,dg(y)
  = U(s)\left(\int_{A_0}
       \phi(y)W(g_a y)W(y)^*\,dg(y)\right)U(t_a)^* .
 \end{aligned}
\]
Its squared Hilbert--Schmidt norm is the sum of the squared
norms of the inner columns. Writing \(W_j\) here for a coordinate of \(W\), apply the scalar
estimate to \(\beta_j=1_{A_0}\phi\overline{W_j}\) and sum,
using \(\sum_j|\beta_j|^2=1_{A_0}|\phi|^2\|W\|^2\).
Dividing by \(c\operatorname{vol}(\Omega)\) gives the
contraction with normalized measure \(dh\,du/\operatorname{vol}(\Omega)\)
on \(H\times\Omega\). Thus the operator in the parameter \(a\) is a contraction
from \(L^2\) of the measure on the source to \(L^2\) of the normalized measure with Hilbert--Schmidt values. The source measure
has density
\[
 \frac{P^{2000n^2}m_W}{d_W\,c\operatorname{vol}(\Omega)}
             1_{A_0}(y)\|W(y)\|^2\,dg(y).
\]

The same slice volume cancels on unfolding
\(\int_{A_0}\|W\|^2\,dg\), since the slice contribution is at most
\(3\operatorname{vol}(\Omega)\), the upper-entry contribution is at
most \((2P^{40})^{2n^2}\le(MP^{40})^{2n^2}\), since two
points in the tube have norms at most \(P^{20}\) and
the transition matrix on their basis has entries at
most \(P^{40}\), and
\(\|W\|^2_{U\backslash G}=m_W\). Thus the total contribution is
\[
 M^{10^5n^4}\frac{m_W^2}{d_W\,c_G(\Delta(Z)/2)^{k-1}},
\]
using \(3\le R^5\) and
\(P^{2000n^2}R^5(MP^{40})^{2n^2}\le M^{10^5n^4}\).
This bounds the mass of the measure on the source of the
one-place contraction.

\subsection{The contribution of large discriminants}
\label{sec:marked-dominant-orbits}

\sectionopening{In this subsection, we apply the real estimate of
Section~\ref{sec:real-open-cell-contraction} when the discriminant
factor dominates. Its decay can then be combined with the lattice
comparison in Section~\ref{sec:marked-pair-gain}.}

For an agreeing block \((c,s,c')\), denote by
\(\mathcal R_{S_0}(c,s,c')\) the chosen near representatives in a
stable set \(S_0\) having a cell rank. For \(\gamma\) of rank \(j\) put
\[
 D_j=\begin{cases}D_{\rm main},&j=n,\\
       \mathfrak t^{-16}D_{\rm id},&j<n,\end{cases}
 \qquad w_\gamma=\mathfrak t^2\sqrt{\frac{D_j}{n_p G_\gamma^k}},
\]
with \(n_p=|H_R|d_C/N^{kf}\) as in \eqref{eq:marked-weighted-pairs}
and \(G_\gamma\) as in \eqref{eq:marked-level-gauge}.

For a stable subset of the surviving terms, take its part
on which \(\mathfrak g_{\rm norm}(\gamma)>N^f\mu_\gamma\).
Both quantities are stable under the rational unipotent
moves, by the leading-minor and cell-rank invariance.
On this part the cell rank is \(n\), both first indices are
one, and \eqref{eq:marked-level-gauge} gives
\(G_\gamma=M^{2\varrho f}\mathfrak g_{\rm norm}(\gamma)\).
For a near representative write \(x_\gamma=\mathfrak g_{\rm norm}(\gamma)\).
The basis products are integral after the marked transport,
so \(x_\gamma\ge1\) by the norm formula. The box bound in
Section~\ref{sec:marked-pair-gain} gives \(x_\gamma\le b^{270n^2 f}\).
At \(v\) the normalized discriminant is
\[
 \Delta_v=\left(\prod_a a_{v,a}\right)^2
                         |\mathfrak g(\gamma)|_v .
\]
Indeed the full minor scales by the product of all the
squared basis scales, whereas the preceding minor omits
the last one, \(1/N\).
Section~\ref{sec:real-open-cell-contraction} gives the
bound for the local source measure
\[
 P_v=\left(\frac{\rho^{9n}}{\Delta_v}\right)^{10^5n^4}
                 \frac{d_v^2}{\deg_v\,c_G(\Delta_v/2)^{k-1}},
\]
Here \(\deg_v\) is the formal degree of the ambient discrete series in
the chosen real Haar measure. For the compact coefficient of degree
\(a_\tau\) at \(v\), Section~\ref{sec:real-marked-filling} gives
\[
 d_v=\|W_v\|^2_{U_v\backslash G_v}
     =\dim\operatorname{Sym}^{a_\tau}(\mathbb C^k)
     =\binom{k-1+a_\tau}{k-1},
 \qquad d_B=\prod_v d_v,\qquad \mathcal B=\prod_v\deg_v .
\]

\smallskip
\indent\textit{The product contraction.}
Write \(K_v^\epsilon(\lambda,z)=
W_v^\epsilon(\lambda z)\otimes W_v^\epsilon(z)^*\),
with \(\epsilon\in\{\mathrm{full},\mathrm{cut}\}\).
For each \(v\), use the compact set \(A_v\), the probability
\(m_v\), the finite measure \(\nu_v\) and the measurable
basis-fixer shift \(t_v(a_v)\) in the local restriction estimate.
The linear map is
\[
 (T_v\phi)(a_v)=\int_{A_v}\phi(z_v)
       K_v^{\rm full}(\lambda_v,t_v(a_v)z_v)\,dg_v(z_v)
\]
and its norm from \(L^2(\nu_v)\) to
\(L^2(m_v;\operatorname{HS}_v)\) is at most one.
For a bounded measurable \(\phi\) on the product the tensor
operator still has the displayed integral formula with
\(A=\prod_v A_v\), product Haar and the product kernel.

Indeed it has this formula for finite sums of rectangle
indicators by Fubini. The contraction gives the extension
on the Hilbert tensor product, where the squared norm is
computed in the tensor Hilbert--Schmidt basis. To identify that
extension with the integral for general bounded measurable
\(\phi\), the bounded functions for which the formula holds
form a vector space closed under uniformly bounded monotone
limits of real functions. Convergence holds in the source norm by
finite mass and pointwise in the ordinary integral by
dominated convergence, since for a fixed shift every kernel
is continuous on the compact domain. The contraction then
identifies the two limits almost everywhere. The monotone
class theorem applies to the product Borel sets, and the
imaginary part is treated by linearity.

For \(|\omega|\le1\) invariant under the product of basis stabilizers, apply this contraction to \(\omega\). The mean
squared Hilbert--Schmidt norm is at most
\(\|\omega\|^2_{L^2(\prod\nu_v)}\le\prod P_v\).
The finitely many support tests hold on one full
\(\prod m_v\)-measure set, independently of the point tested.
There is a shift \(t\) in that set with squared norm at most
\(\prod P_v\). In fact a nonnegative measurable function
strictly larger than that number throughout the set would
have integral strictly larger than it. Fixer invariance
identifies the value \(\omega(z)\) with \(\omega(tz)\).

Use \(\lambda=\gamma^{-1}\), with the chosen element
\(\lambda^{-1}y_0'=y_0\), \(y_0'=\gamma^{-1}y_0\),
and conjugate the cutoff when taking the adjoint. For the
actual weight \(\omega=1_{\mathrm{red}}\) the conjugation
is trivial. If the translated cut integrand is nonzero at \(z\), then
\(\omega(tz)\ne0\) and \(W^{\rm cut}(tz)\ne0\). Hence \(y=tz\)
is reduced and lies in the cut. Triangular reduction bounds the
columns of \(y_v^{-1}E_v\) at all places. Since \(t\) fixes the basis, the columns of
\((tz)_v^{-1}E_v\) equal those of \(z_v^{-1}E_v\).

The second argument of the cut kernel \(\gamma_v^{-1}t_vz_v\) has Bessel
length at most \(b^{6n+2}\le\rho\). This is exactly the
support test that puts \(z\) in \(A\). The support of the
actual weighted cut is thus contained in \(tA\), although
the indicator alone need have no compact support. All
kernels are bounded on \(tA\), and left Haar gives
\[
 \left\|\int\omega(y)\,K^{\rm cut}_\gamma(y)\,dg(y)\right\|
 \le (\prod_v P_v)^{1/2}
   +\int\omega(y)
        \|K^{\rm full}_\gamma(y)
                 -K^{\rm cut}_\gamma(y)\|\,dg(y).
\]
The error is a nonnegative integral.

Its finiteness for
the selected orbit representatives follows from the
cutoff transfer below. The full kernel is integrated on \(tA\). The local discriminant for
\(\gamma^{-1}\) equals that for \(\gamma\), because their
basis product matrices are adjoints. This uses the product Haar and the same chosen bases.

Write \(\Lambda_v=\prod_a a_{v,a}^{k+2(\varrho-a)}\),
so \(\Lambda_0=\prod_v\Lambda_v\). Put \(q=10^5n^4\). Then
\[
  \prod_vP_v(\gamma)=C_{\rm pc}/x_\gamma^{q+k-1},\qquad
  C_{\rm pc}\le 2^{kf}\mathfrak t\,
       \frac{d_B^2}{\mathcal B c_G^f\Lambda_0^2}.
\]
Indeed \(b^{-60n^2}\le\prod_aa_{v,a}\le b^{46n^2}\),
and the local factor
\(\prod_a a_{v,a}^{k+2(\varrho-a)}\) is at most
\((\prod_aa_{v,a})^kb^{92n^3}\).
Against \(2^kd_v^2/(\deg_v c_G\Lambda_v^2)\), the ratio is at most
\(b^{453n^2q+92n^2+184n^3}\) at each place, whose
product is at most \(\mathfrak t\) by \(k\ge512000n^9\).
In fact putting \(S_v=\prod_a a_{v,a}\), the per-place
ratio, with the discriminant norm removed, is
\(\tfrac12(\rho^{9n}/S_v^2)^q S_v^{-2(k-1)}\Lambda_v^2\).

Put \(v_E=\operatorname{vol}(\widehat{\mathcal O}_E)\) in
the additive Haar at finite places used for the Siegel
calculation, and let \(C_0\) denote the scaled Siegel constant
of the prescribed theta datum. The two numerical comparisons are
\[
 2^{kf}n_pM^{2\varrho fk}\le\mathfrak t C_0v_E^n,\qquad
 C_0\le(1+b^{-9})D_{\rm main}\mathcal B c_G^f v_E^{-n}
                               (\nu\Lambda_0/d_B)^2 .
\]
For the first comparison set \(X=200fk\operatorname{rd}(E)\).
The scale bounds above give \(X^{1000}\le b\). For the one-vector
Siegel constant of Section~\ref{sec:fixed-tail-average}, the bounds
\(v_E\ge X^{-f}\), \((k-1)!\le X^k\), and \(n\le k\) give
\[
 C_{\rm S}v_E^n
 =|D_E|^{1/4}v_E^{k+n}
       \left(\frac{\pi^k}{(k-1)!\,N^k}\right)^f
 \ge N^{-kf}X^{-(2k+n)f}\ge N^{-kf}X^{-3kf}.
\]

Use \(\mathfrak t\ge X^{4kf}\),
\(X\ge2\), and the unipotent order
\(m_U\ge M^{2\varrho fk}\) in \(C_0=|H_R|d_Cm_U C_{\rm S}\), and use
\(n_p=|H_R|d_C/N^{kf}\).
The second comparison is
\(C_0\Delta_0\le(1+b^{-9})\nu^2D_{\rm main}\mathcal B\)
from Section~\ref{sec:open-equal-link-bound}.
Combining gives
\[
 C_{\rm pc} n_pM^{2\varrho fk}\le2\mathfrak t^2\nu^2 D_{\rm main}
                              \le\tfrac14\mathfrak t^4\nu^2D_{\rm main}.
\]
Since \(q+k-1\ge k\) and \(x_\gamma\ge1\), this bounds the local
product square by one fourth of the claimed orbit square.
The absolute cut error will use the other half of the orbit
bound. Its admissibility follows from
\[
 b^{-k^3f}\le
 \mathfrak t^2\sqrt{D_{\rm main}/(n_p(M^{2\varrho f}x_\gamma)^k)},
\]
using \(n_p\le D_{\rm id}\le D_{\rm main}\),
\(x_\gamma\le b^{270n^2f}\), \(M\le b^{23}\), and the rank
inequality. This proves the normalization of the two halves.

Use the reduced-point indicator \(\omega\) from the marked
box partition. It is invariant under the real fixer of the
basis, since the transported columns are unchanged, and
on the real cut its support is in the box of radius \(\rho\). For each orbit of
\(U_c^0\backslash(S_0\cap\mathcal T(c,s,c'))/U_{c'}\)
choose one representative, preferring a near representative
of a smaller orbit with right group \(U_{c'}^0\) from the
fixed list of Section~\ref{sec:marked-labelled-frames}.
This choice suffices because whenever the reduced indicator
and cut kernel are simultaneously nonzero, one can bring the
second cut point to its box by its original class unipotent
lattice. The new term remains in the larger orbit.
Within the smaller orbit boxing is invariant under both
basis-fixing unipotent lattices, so its chosen representative
is near.

For a nonzero-discriminant term the stabilizer of
\(\gamma U_{c'}\) in \(U_c^0\) is trivial.
Indeed if \(a\gamma=\gamma v\), then \(v\in U_{c'}\) fixes
\(\gamma^{-1}F\) pointwise. These columns pair perfectly
with \(F\) since the full basis product matrix is invertible.
Linear combinations therefore give \(\varrho\) fixed
vectors whose \(e_a^*\)-coordinates form the identity.
In Witt blocks such an element has diagonal blocks
\((B,I,B^{-*})\). Fixing the independent dual coordinates
gives \(B=I\); the middle covectors of the fixed-vector equations
kill the middle-to-dual block. The unitary relation kills the
isotropic-to-middle block, and the remaining fixed-vector
equations kill the strictly upper corner block.
Thus \(v=a=1\).

Give \((\gamma,y)\) weight \(\omega(y)\) when \(\gamma\) is the
chosen representative of its larger orbit, and weight zero otherwise. This is an orbit
cutoff on the set of terms times the real group. To check this,
for each right coset of \(U_c^0\) in \(U_c\) exactly
one element of that coset, together with one element of
\(U_{c'}\), takes the term to the representative of the
larger orbit of \(u\gamma\), for \(u\) in that coset.

Existence is the orbit decomposition and uniqueness is the
trivial stabilizer proved above.
The sum of \(\omega\) over the remaining cosets is one
by the box partition. Apply the change of cutoff in
Section~\ref{sec:marked-orbital-cancellation}.
It transfers the full-minus-cut absolute bound as well,
because the norm of the difference of kernels is invariant
under the same action. In particular the absolute tail on
each chosen term is at most \(\nu b^{-k^3f}/2\).

Any chosen term that contributes is near by the boxing
argument. Its integral is bounded by the sum of the two
halves calculated above. A larger orbit charges at most
one smaller-orbit representative, so summing gives
the bound
\[
 \|A^{\rm cut}_{S_0}(c,s,c')\|
       \le \nu\sum_{\gamma\in\mathcal R_{S_0}(c,s,c')}w_\gamma
\]
for \(S_0\) in the dominant-discriminant part. The sum uses
the original fixed near representatives. On a nonagreeing
residue the block is zero by Section~\ref{sec:marked-orbital-cancellation}.

\subsection{The one-place Schur integral}
\label{sec:real-one-place-schur}

\sectionopening{In this subsection, we give the real integral bound for a contributing cell at a single
place. The rank condition comes from
Section~\ref{sec:marked-orbital-ranks}, and the estimate will be
multiplied across places in Section~\ref{sec:marked-schur-orbits}.}

Use a surviving cell of rank \(1\le j\le n\), let
\(i=\min(j,\varrho)\), and put \(I=A\cap\gamma A\).
Put \(\rho=b^{37n}\) and \(\theta=b^{6n+2}\). Throughout, \(y\) is a real
point such that the columns of \(y^{-1}F\) have length at most \(\rho\)
and the Bessel length of \(y\) is at most \(\theta\).
At a real place use the marked orthonormal basis with last
vector of norm \(-1\). Let \(F_i\) consist of the first
\(i\) isotropic columns and the last vector. In a lower
cell the shared columns starting at \(j\) have leading
pairs \((\zeta,1)\) with \(|\zeta|=1\) in the orthonormal basis,
by Section~\ref{sec:marked-orbital-ranks}.

These pairs
retain their coefficients because both bases have the same
column scales. The shared isotropic columns span \(I\).
From the shared last vector remove the columns of \(I\)
in the second basis, to obtain a vector in
\(\operatorname{span}(F)\cap\operatorname{span}(\gamma F_i)\)
with coefficient one at \(\gamma z\) and coefficient of
modulus one at \(z\). Let \(B_1=F_i^*h\gamma F_i\),
\(\delta=\det B_1\). Replacing its last column by the
pairings of that vector preserves the determinant. Those
pairings are zero except for the last, of modulus one.
Thus in a lower cell \(|\delta|\) is the modulus of the
leading \(j\)-minor in the orthonormal basis. In the top cell
this is also true, directly since \(F_i=F\).

Let \(V_-\) be the negative eigenspace of the marked
Hermitian involution \(h\) in the orthonormal basis. The negative
space \(Y_-=yV_-\) pairs perfectly with the entire
basis: a vector in \(Y_-\) orthogonal to the basis must be
zero since the basis orthogonal complement is nonnegative.
Pull the columns of \(F^*h\gamma F_i B_1^{-1}\) back through this
pairing to \(Y_-\), and apply Gram--Schmidt for \(-h\) in reverse
column order. These columns pair to zero with \(I\), which is
orthogonal to \(\gamma F_i\). This gives a negative orthonormal
basis \(\omega\) of \(Y_-\cap I^\perp\) and a lower triangular
invertible \(L\) with
\[
 F^*h\omega=F^*h\gamma F_i B_1^{-1}L,\qquad F_i^*h\omega=L.
\]
The norm of \(y^{-1}\omega_a\) is one, so
\(|L_{aa}|\le\|y^{-1}(F_i)_a\|\), giving
\(|\det L|\le\rho^{i+1}\) on the box of radius \(\rho\).

Use the \(h\)-orthogonal projection onto \(Y_-=yV_-\) and
the volume induced there by \(-h\). If \(E_-\) consists of an
orthonormal basis of \(V_-\), the ratio of the projected volumes is
\[
 \mathcal V(\gamma,y)=
 \frac{\bigl|\det(E_-^*y^{-1}\gamma F)\bigr|}
      {\bigl|\det(E_-^*y^{-1}F)\bigr|},\qquad
 \mathcal V(\gamma^{-1},\gamma^{-1}y)=\mathcal V(\gamma,y)^{-1}.
\]
Indeed \(y^{-1}\) identifies the projection with the ordinary
projection onto \(V_-\). Both determinants are nonzero because
the kernel of the original projection is positive definite and
each basis span is nonpositive.
In a lower cell replace the omitted isotropic columns in
each basis by their shared columns. The changes of basis
have determinant of modulus one by the common leading pairs.
The projected shared wedge volume cancels, leaving volumes
in the orthogonal complement of the projected \(I\) in
\(Y_-\).

This complement is \(Y_-\cap I^\perp\), since
pairing against a vector in \(Y_-\) only sees the negative
projection. Pairing the retained columns with its
orthonormal basis \(\omega\) yields
\[
 \mathcal V(\gamma,y)=
       \frac{|\det((\gamma F_i)^*h\omega)|}{|\det L|}.
\]
Put \(\omega'=\gamma F_i B_1^{-1}L\).
The columns of \(\omega'-\omega\) lie in \(A+X_0\); let
\(V_0\) be the matrix of their \(X_0\)-coordinates, so their
Gram is \(V_0^*V_0\). If \(C=\omega^*h\omega'\), expansion gives
\[
          -C-C^*=I+V_0^*V_0-\omega'^*h\omega'
                         \succeq I+V_0^*V_0 .
\]
For a matrix of positive Hermitian part \(Q\), the factorization
\(Q^{1/2}(I+\mathrm i R)Q^{1/2}\), with \(R\) Hermitian,
shows its determinant has modulus at least \(\det Q\).
Apply this to \(-C\), and use the determinant monotonicity of
positive matrices and \(\det(I+V_0^*V_0)=\det(I+V_0V_0^*)\).
The formula for \(\det C\) from its factors now gives
\begin{equation}
 \mathcal V(\gamma,y)\ge
    \frac{|\delta|\det(I+V_0V_0^*)}{2^{i+1}|\det L|^2}.
 \label{eq:real-schur-negative-basis}
\end{equation}

Changing the transported basis in \(X_0\) by \(A_1^*\) times the first
\(i\) covectors of its product matrix changes \(V_0\) by \(A_1^*\)
times the first \(i\) covectors of \(L\), by multiplying those
covectors by \(B_1^{-1}L\). Let \(L_1\) be the leading \(i\)-block
and \(l\) the final diagonal entry. Lower triangularity leaves
the final column \(v_z\) of \(V_0\) fixed. Thus the determinant
in \eqref{eq:real-schur-negative-basis} is \(\det(G_1+T^*T)\),
with \(T=L_1^* A_1+C_1\), \(G_1=I+v_zv_z^*\), and \(C_1\)
fixed.

In a lower cell the last column of \(\omega'\) is a
multiple of the common vector with coefficient one at \(\gamma z\).
Its norm is \(-|l|^2\) by comparing its last pairing with
\(L\). It is orthogonal to the difference \(\omega'_z-\omega_z\),
so the norm of \(\omega_z\) gives \(|l|^2=1+\|v_z\|^2=\det G_1\).
In the top cell the isotropic pairings of \(\omega_z\) vanish
by triangularity. For \(u\) in the Bessel unipotent, \(u^{-1}z-z\in A\),
so the pairing of \(u^{-1}z\) with \(\omega_z\) equals that
of \(z\). The length bound gives such a \(u\) with
\(\|uy\|\le\theta\), because the infimum defining the length
includes the additional one. Evaluating in the orthonormal basis
after this move gives \(|l|\le\theta\). Thus in both cases
\[
                  |l|^2/\det G_1\le\theta^{2(j-i)} .
\]

Use Lebesgue measure on complex matrix entries. The change
\(T'=(L_1^*A_1+C_1)G_1^{-1/2}\) has inverse Jacobian
\(|\det L_1|^{-2k}\det(G_1)^i\).
The integrand contributes \(\det(G_1)^{-(k+i)}\).
Thus the factor in the integral of the determinant part of
the majorant is \(|\det L_1|^{-2k}\det(G_1)^{-k}\) times
\[
       \int_{\mathbb C^{i\times k}}\det(I+T'^*T')^{-k-i}\,dT'.
\]
To bound it integrate one covector at a time. If
\(Q=I+T_0^*T_0\) accounts for the other covectors, adding a covector \(t\)
changes the determinant to \(\det Q(1+tQ^{-1}t^*)\).
The substitution \(t=uQ^{1/2}\) has Jacobian \(\det Q\).
The remaining exponent is \(-(k+i-1)\), and this covector contributes
the radial integral \(\pi^k\Gamma(i)/\Gamma(k+i)\).
Induction gives a product of these factors, each at most
\(\pi^k/k!\le1\) for \(k\ge7\).
Consequently the explicit determinant majorant for
\(\mathcal V(\gamma,y)^{-(k+i)}\) in the shift parameter
has integral at most
\begin{equation}
       \frac{(2\rho^2)^{(i+1)i}
                   (2^{i+1}\theta^{2(j-i)})^k}{|\delta|^{k+i}} .
 \label{eq:real-schur-majorant}
\end{equation}
The majorant is a measurable function of the parameter alone,
so this does not require a measurable choice of a basis at each
parameter. All integrals use the original complex entry measure.

\subsection{The contribution bounded by Schur's test}
\label{sec:marked-schur-orbits}

\sectionopening{In this subsection, we combine the real Schur estimates of
Section~\ref{sec:real-one-place-schur} with the finite orbital
weights. This controls the part of the near-orbit sum complementary to
the range treated in Section~\ref{sec:marked-dominant-orbits}.}

Let \(U_c^0\subset U_c\) fix the basis pointwise. On the
orbit \(U_c^0\gamma U_{c'}^0\) the product matrix and
the residue in the block \((c,s,c')\) are constant. Use the index \(i_\gamma\) of
\eqref{eq:marked-level-gauge}. In the transported integral
class coordinates it is the index of the first \(i\) isotropic
covectors in all isotropic covectors, using conjugate-transposed covectors
of the basis products.
For \(u\gamma v\) in the orbit, \(v\) fixes the basis, and
\((u-1)/M\) is integral in the class basis. Its middle component
reads only the dual isotropic coordinates. These are exactly the
isotropic covectors of the products.

For two terms \(p,p_0\) of this orbit, their middle difference
in the rational Witt coordinates is \((x(p,p_0),0)\), since the products with \(z\) agree.
In the integral class coordinates it is \(C_c x(p,p_0)\), where
\(C_c\) is the matrix of \(X_0\hookrightarrow X_0\oplus Ez\)
in the middle basis of \(\Lambda_c\). Locally choose columns \(T_c\)
spanning the intersection of \(\operatorname{im} C_c\) with the
integral middle lattice. This intersection is saturated, so \(T_c\)
has an integral left inverse \(L_c\). Put \(D(p)=C_c x(p,\gamma)\).
Then \(T_cL_cD(p)=D(p)\).

The \(k\) columns of \((L_cD(p))^*\) determine at most \(i_\gamma^k\)
classes in \((M\Lambda_{\rm all}/M\Lambda_{<j})^k\), where the two
lattices are generated by all isotropic product covectors and by
the first \(i\), respectively. The adjoint exchanges the two
components at a split place, and multiplication by \(M\) preserves
the index. Let \(\Xi_i\) be the \(i\)-by-\(n\) matrix of the first
\(i\) isotropic pairings in rational coordinates. For two terms in one class, application
of \(T_c\) to the difference gives an integral finite adelic matrix \(W_f\) with
\[
 C_c x(p,p_0)=MW_f\Xi_i .
\]
Choose a rational right inverse \(R_i\) of \(\Xi_i\) using the
nonzero leading \(j\)-minor. In the top cell the full product matrix is
invertible, including when the leading \(\varrho\)-minor vanishes. Thus
\[
 Q_\lambda=M^{-1}x(p,p_0)R_i,\qquad C_c Q_\lambda=W_f,\qquad
 x(p,p_0)=M Q_\lambda\Xi_i .
\]
The last equality follows by applying the injective map \(C_c\).
Integrality of \(W_f\) places each column of \(Q_\lambda\) in
\(\Lambda_c\cap X_0\).
At fixed \(\lambda\) the basis differences lie in \(A\). The
marked packing estimate restricts to \(n\) copies of \(y_v^{-1}A\)
at each real place, of total real dimension at most \(2n\varrho f\).
The separation stays \((N\rho)^{-1}\) and the radius is \(2\rho\),
with \(\rho=b^{37n}\).

Distinct bases thus contribute at most
\(b^{6n^2\cdot 2n\varrho f}\le\mathfrak t=b^{kf/4}\), as in the
packing calculation in Section~\ref{sec:marked-full-to-cut}.
The fixed-basis argument of Section~\ref{sec:marked-full-to-cut}
puts the relative element of two terms with the same basis in
\(U_{c'}^0\). Their right cutoff weights therefore sum to at most one.
The real Eichler shift with covector parameters \((Q,0)\) acts by
adding \(Q^*\) times the isotropic product covectors to the middle
coordinates of the basis after inverse translation. The diagonal rescaling \(\mathcal S_v\) has entries
\(M/d_{v,a}\), \(a<i\), with the signed complex basis scale
\(d_{v,a}=\kappa_v^{\varrho-a}/\sqrt N\).
The change of variables in \eqref{eq:real-schur-majorant}
multiplies the integral by \(|\det\mathcal S_v|^{-2k}\).

Writing \(w_v=|\kappa_v|^{\sum_{a<j}(\varrho-a)}\)
and \(P_v=|\Phi_v(\delta_j)|\), we have
\[
       |\det\mathcal S_v|=(M\sqrt N)^i/w_v,\qquad
       |\delta|=w_v^2P_v/N^j .
\]
The powers of \(w_v\) cancel in the \(k\)-th power and
\(w_v\ge1\) allows us to drop them in the other denominator.
Since \(\theta=b^{6n+2}\), \(2^{i+1}\theta^{2(j-i)}\le b^{13i}\).
In lower cells this follows from \(j=i\) and \(2^{i+1}\le b^i\).
In the top cell use \(i=\varrho\), \(2^{i+1}\le b^{i-17}\) and
\(2(6n+2)=12i+16\).
The shifted majorant has integral at most
\[
 K_v=\left(\frac{(2\rho^2)^{i+1}N^j}{P_v}\right)^i
          \left(\left(\frac{b^{13}}{M^2}\right)^i
                        \frac{N^{j-i}}{P_v}\right)^k .
\]
Then \(\mu_\gamma=\prod_v P_v^2/N^{2f(j-i)}\) is the quantity of
Section~\ref{sec:marked-pair-gain}, since
\(\prod_vP_v^2=|N_{E/\mathbf Q}(\delta_j)|\) and \(j-i=(j-\varrho)_+\).
The rational minor is
integral and nonzero, so \(\prod_vP_v\ge1\). From \(N\le b^{60n}\)
and \(2\le b\), the product of the first factors in \(K_v\)
is at most \(b^{135n^2if}\le\mathfrak t\).

Consequently
\begin{equation}
      \prod_v K_v\le
       \mathfrak t\left(\frac{b^{13}}{M^2}\right)^{ikf}\mu_\gamma^{-k/2}.
 \label{eq:marked-schur-product}
\end{equation}
The lattice of column parameters has Lebesgue covolume at least
one. Pairing two column tuples in the definite lattice gives an
algebraic integer. Because \(E\) contains \(\mathbf Q(\mathrm i)\),
the sum of its real parts over the chosen complex places is the
real part of the trace to \(\mathbf Q(\mathrm i)\), hence an
integer. The real Gram determinant of a lattice basis is therefore
a positive integer. This gives the covolume bound in precisely the
measure used in the matrix integral.
Write \(\beta_c^{\rm box}=\mathbf1_{\rm box}\beta_c\),
where boxed means reduced with \(\ell_v\le b^{6n+2}\) at
every place, as in Section~\ref{sec:marked-labelled-frames}.

For a term \(p\) in the orbit define
\[
 J(p)=\int \beta_c^{\rm box}(y)\|W^{\flat}(y)\|^2
        \beta_{c'}^{\rm box}(p^{-1}y)
        \prod_v\mathcal V(p_v,y_v)^{-(k+i)}\,dy .
\]
For a fixed color with base \(p_0\), write \(p=p_\lambda\)
for any term with lattice parameter
\(\lambda_v=\Phi_v(Q_\lambda)^*\) at each real place \(v\),
allowing several terms at each parameter. Let \(y_0\) be boxed and
let \(u\) belong to the real basis stabilizer \(U_\infty^0\).
Use the Eichler shift \(s(X)\) whose central parameter is
zero and whose \(v\)-covector parameter is
\(\mathcal S_v^*X_v\) in the first \(i\) covectors. Write
\(Z_i\) for the first \(i\) product covectors in the orthonormal basis.

For every term in the color, the product matrix of
\((u s(X))^{-1}p\) is independent of the term and of \(X\).
At a real place the \(X_0\)-parts satisfy
\[
 \bigl((u s(X))^{-1}pF\bigr)_{X_0}
  =\bigl(u^{-1}p_0F\bigr)_{X_0}
       +\bigl(\mathcal S_v^*(\lambda_v+X_v)\bigr)^* Z_i .
\]
Indeed an inverse basis-fixing unipotent with block \(Q\)
adds \(Q^*\) times the dual isotropic covectors to the \(X_0\)-part.
The \(u^{-1}\) additions at \(p,p_0\) coincide because they
have the same product matrix. The \(s(X)^{-1}\) addition
uses precisely \(Z_i\); the rational lattice difference,
read in the orthonormal basis, has coefficient
\((\mathcal S_v^*\lambda_v)^*\), where \(\lambda_v\) is
the conjugate covector realization of the column lattice. The
identity follows. This formula treats \(u\) as fixed
before \(X\), which is the order of right translation
on the real basis-fixer fiber.

Since \(u s(X)\) fixes the basis, \(\mathcal V(p,u s(X)y_0)\)
equals \(\mathcal V((u s(X))^{-1}p,y_0)\). Apply the
one-place majorant with base \(u^{-1}p_0\) and parameter
\(\lambda+X\). It has product integral at most
\(\prod_v K_v\), independently of \(u,y_0\). The basis \(\omega\) and the
matrix \(L\) use the common product matrix and \(y_0\).
The unipotent shifts fix the basis pointwise, so the
common leading pairs used in the same cell are preserved.

At each
lattice point the sum of the second boxed cutoffs is at
most \(\mathfrak t\) by basis packing and the right cutoff
partition at a fixed basis. Hence the color sum at
\(u s(X)y_0\) is bounded by
\(\mathfrak t\sum_{\lambda}\varphi(\lambda+X)\), where
nonnegativity of \(\varphi\) allows the sum to run over the entire
parameter lattice. If \(\mathcal D\) is the
measurable fundamental domain of the \(i\) copies of the
definite lattice in the conjugate-transpose coordinates,
its covolume is unchanged by these coordinate changes, which are
isometries of the real entry spaces. Tonelli gives
\[
 \frac{1}{\operatorname{vol}(\mathcal D)}
  \int_{\mathcal D}\sum_\lambda\varphi(\lambda+X)\,dX
   =\frac{\int\varphi}{\operatorname{vol}(\mathcal D)}
   \le\prod_v K_v.
\]
Use the same domain for each of the at most \(i_\gamma^k\)
colors.

\subsubsection{Summation over the smaller orbits}
\label{sec:orbital-schur-smaller-orbits}

\sectionopening{In this subsection, we use the preceding Schur bounds to sum the smaller orbits required in Section~\ref{sec:marked-pair-weight-sum}.}

For the integration in stages, let \(\mathcal F\) be the
sum over the whole smaller orbit of the second boxed
cutoff times the inverse volume power. This sum is
left invariant under \(U_c^0\), which permutes the terms.
On the fiber through \(y_0\), the first boxed indicator
and the squared Bessel norm are constant. Write its
remaining cutoff as \(a(u)\), so
\(\sum_{\eta\in U_c^0}a(\eta u)=1\).

For each \(X\), right Haar on the nilpotent group gives
\[
 \begin{aligned}
 \int a(u)\mathcal F(uy_0)\,du
 &=\int a(u s(X))\mathcal F(u s(X)y_0)\,du\\
 &=\int a(u)\mathcal F(u s(X)y_0)\,du .
 \end{aligned}
\]
For the second equality insert
\(\sum_\eta a(\eta^{-1}u)=1\) in the first integral,
substitute \(u\mapsto\eta u\) in each term, and sum
\(\sum_\eta a(\eta u s(X))=1\). Tonelli applies as
all weights are nonnegative. Averaging in \(X\) and
using the preceding bound now yields the inequality on
each real fiber. Unipotent disintegration of the first boxed cutoff
times \(\|W^\flat\|^2\) contributes at most \(\nu d_B\).
Indeed the covector cutoff has unipotent integral \(\nu\),
and each cut vector has quotient mass at most the mass
\(d_v\) of the full vector since its multiplier has
modulus at most one.

Combining the colors with \eqref{eq:marked-schur-product} gives
\[
 \sum_{p\in U_c^0\gamma U_{c'}^0}J(p)
 \le \nu d_B\mathfrak t^2\left(\frac{b^{13}}{M^2}\right)^{ikf}
                             (i_\gamma/\sqrt{\mu_\gamma})^k .
\]
The absolute amplitude \(a(p)\) satisfies
\(a(p)^2\le J(p)J(p^{-1})\), with classes switched in the
second integral. This is Cauchy--Schwarz in \(y\): the volume
ratios are reciprocal after \(y\mapsto p^{-1}y\), and on the
support of the cut kernel the boxed cutoffs equal the original
ones. Write \(\mathcal O=U_c^0\gamma U_{c'}^0\).
Inversion bijects this orbit over \((c,s,c')\) with
\(\mathcal O^{-1}=U_{c'}^0\gamma^{-1}U_c^0\) over \((c',s^{-1},c)\).
Thus
\[
 \left(\sum_{p\in\mathcal O}a(p)\right)^2
 \le \left(\sum_{p\in\mathcal O}J(p)\right)
      \left(\sum_{q\in\mathcal O^{-1}}J(q)\right).
\]
The second sum runs over the entire inverse orbit. Its link exchanges
the two quotient coordinates, by taking \(w'=p^{-1}w\) in the
definition of the link. The leading matrix for the inverse is the adjoint,
so its \(\mu_\gamma\) is the same. The common leading pairs
for the inverse are obtained by exchanging the two bases
and normalizing the pair.

For \(a\in\Lambda_{c'}\cap A\) and a basis vector \(f\) of \(F\),
\(h(a,\gamma^{-1}f)=h(\gamma a,f)\). This identifies the full
pairing lattices and the sublattices given by the first
\(\min(j,\varrho)\) columns. Hence inversion exchanges
\(i_\gamma\) and \(i'_\gamma\). These lattice indices are constant
on a smaller orbit, so the identity applies to its fixed
representative as well. Define
\(g_{\rm min}=N^f\mu_\gamma/(i_\gamma i'_\gamma)\). We obtain
\[
 \left(\sum_p a(p)\right)^2
   \le \left(\nu d_B\mathfrak t^2(b^{13}/M^2)^{ikf}\right)^2
                                                (N^f/g_{\rm min})^k .
\]
With \(n_p,D_j\) as in Section~\ref{sec:marked-dominant-orbits}, \(d_B^2N^{kf}=d_BD_{\rm id}/n_p\) and
\(b^{-8ikf}=\mathfrak t^{-32i}\). The bounds
\(b^{13}/M^2\le(b^4M)^{-1}\), \(d_B\le\mathfrak t^8\) and
\(D_j\ge\mathfrak t^{8-32i}D_{\rm id}\) give
\begin{equation}
       \sum_p a(p)\le
       \nu\mathfrak t^2\left(\frac{D_j}
                  {n_p(M^{2if}g_{\rm min})^k}\right)^{1/2}.
 \label{eq:marked-orbit-schur}
\end{equation}
The last bound on \(D_j\) holds in lower cells because \(i\ge1\),
and in the top cell because
\(D_{\rm main}\ge\mathfrak t^{44}D_{\rm id}\).
For \(\mathfrak g_{\rm norm}(\gamma)\le N^f\mu_\gamma\)
the denominator uses \(G_\gamma=M^{2if}g_{\rm min}\),
so \eqref{eq:marked-orbit-schur} is exactly \(\nu w_\gamma\).
A nonzero cut summand with the original two cutoffs puts
both arguments in their boxes. Nearness is invariant
throughout the smaller orbit, because both basis stabilizers
preserve reduction and length. Hence a non-near smaller
orbit contributes zero. Sum the bound over the original
fixed near representatives of the complementary part.

\subsection{Summing the pair weights}
\label{sec:marked-pair-weight-sum}

\sectionopening{In this subsection, we sum the pair multiplicities with the bounds from
Sections~\ref{sec:marked-dominant-orbits}
and~\ref{sec:marked-schur-orbits}. This completes the estimate for the
corresponding terms of the full Petersson matrices in
Section~\ref{sec:full-orbital-blocks}.}

Use the weights \(w_\gamma\) of Section~\ref{sec:marked-dominant-orbits}.
For each agreeing block \((c,s,c')\), choose ordered pairs from
\(\mathcal R_{\Gamma_*}(c,s,c')^2\), using the representatives
fixed in Section~\ref{sec:marked-labelled-frames} for both entries.
Suppose for each such pair of ranks \(j,j'\) that \((d\eta)^2\le G_\gamma G_{\gamma'}\)
and \(D_j,D_{j'}\le D_0\).
Here \(d=d(L_{12})\) and \(l\) is its corank.
If \(\mathfrak t^{l+6}D_0\eta^{-k}\le B_0\)
for every pair of the family, then
\[
 w_\gamma w_{\gamma'}
 \le \frac{\mathfrak t^4D_0}{n_p d^k\eta^k}
 \le \frac{B_0}{n_p\mathfrak t^{l+2}}d^{-k}.
\]
By Sections~\ref{sec:marked-pair-count} and
\ref{sec:marked-pair-gain} the sum at any \(l\) is at
most \(B_0\). There are at most \(n^3+1\le\mathfrak t\)
coranks, so the total is at most \(\mathfrak t B_0\).

For distinct links, where the codimension \(i=k+1-\dim V_1\) of
Lemma~\ref{lem:discriminant-pair-lattice} satisfies \(i\ge1\), take
\(\eta=(M/2)^{if}\) and \(D_0=D_{\rm main}\).
Using \(l\le i+1\) and
\(\xi=\mathfrak t(2/M)^{kf}\le1\) gives
\[
 \mathfrak t^{l+6}D_0\eta^{-k}
  \le \mathfrak t^7\xi^i D_{\rm main}
  \le \mathfrak t^8(2/b^6)^{kf}D_{\rm id}
  \le \mathfrak t^{-12}D_{\rm id},
\]
where the middle step uses \eqref{eq:marked-main-identity-ratio}.
Within one rational link the joint rank of its two
\(z\)-forms is fixed. By Section~\ref{sec:pair-lattice-splitting}
this rank is two in a top cell and one in a lower cell. Hence equal
links cannot mix a top and a lower cell. For equal lower links
\(i=l=0\). Use \(\eta=1\) and
\(D_0=\mathfrak t^{-16}D_{\rm id}\), giving
\(\mathfrak t^{l+6}D_0\eta^{-k}=\mathfrak t^{-10}D_{\rm id}\).
Thus the combined family of distinct links and
equal lower links has total pair weight at most
\begin{equation}\label{eq:marked-other-pair-weights}
                  \mathfrak t^{-9}D_{\rm id}\le b^{-kf}D_{\rm id}.
\end{equation}
For equal top links with meeting norm at least \(z\ge1\),
equation~\eqref{eq:marked-pair-discriminant-gain} gives
\(\eta=z\) and \(l=1\). Take \(D_0=D_{\rm main}\).

\begin{lemma}[Weight of equal top links]\label{lem:marked-equal-link-weight}
Fix \(z\ge1\). In each agreeing block \((c,s,c')\) with
\(Q_{\cap}(s)\ge z\), let \(\mathcal E_z(c,s,c')\) consist of the
ordered pairs in \(\mathcal R_{\Gamma_*}(c,s,c')^2\) whose two
terms lie in the top cell \(j=n\) and have the same rational link in
\((A^\perp/A)^2\). Put \(\mathcal E_z(c,s,c')=\varnothing\)
in all other blocks. Then
\begin{equation}\label{eq:marked-equal-pair-weights}
 \sum_{c,s,c'}\ \sum_{(\gamma,\gamma')\in\mathcal E_z(c,s,c')}w_\gamma w_{\gamma'}
 \le\mathfrak t^8 z^{-k}D_{\rm main}=(b^{2f}/z)^kD_{\rm main}.
\end{equation}
\end{lemma}

For a stable subset \(S_0\subseteq\Gamma_*\) the cut blocks
satisfy
\begin{equation}\label{eq:needed-near-orbit-size}
 \|A_{S_0}^{\rm cut}(c,s,c')\|
 \le \nu\sum_{\gamma\in\mathcal R_{S_0}(c,s,c')} w_\gamma .
\end{equation}
Here \(A_{S_0}^{\rm cut}\) is the cut block of
Section~\ref{sec:marked-full-to-cut}, with the rational
terms restricted to \(S_0\), and \(\mathcal R_{S_0}\) takes
the chosen near representatives in \(S_0\) with cell
ranks over the given agreeing block. Stability refers
to the original unipotent action on both sides.
The same choice of orbit representatives must be used
for every piece. The sum is empty at a nonagreeing
residue. Here stability means invariance under left and right
multiplication by \(U(F_0)\), as required for the character
cancellation of Section~\ref{sec:marked-orbital-cancellation}.
Split each cell at
\(\mathfrak g_{\rm norm}=N^f\mu_\gamma\), assigning equality
to the Schur part.

For a unipotent move the product matrix is
multiplied on either side by triangular matrices with diagonal
one, upper triangular on the right and lower triangular on
the left. Hence its leading minors, including the determinant,
are preserved. The ranks are preserved because the changes
of basis preserve the flags and the common leading pairs.
Sections~\ref{sec:marked-dominant-orbits} and
\ref{sec:marked-schur-orbits} give \eqref{eq:needed-near-orbit-size}
on the two stable parts with the same near representatives.
The nonagreeing block vanishes by the finite cancellation
in Section~\ref{sec:marked-orbital-cancellation}.

Now partition the cut sum by links at top rank and group
all lower ranks in one piece. To see stability of a link,
write its two quotient coordinates as the images of
\(w\) and \(\gamma^{-1}w\) in \(A^\perp/A\).
For a move \(\gamma\mapsto u^{-1}\gamma u'\), use
\(u^{-1}w\) and \((u')^{-1}\gamma^{-1}w\). Both unipotents
fix \(A\) as a subspace and act trivially on \(A^\perp/A\),
so the two quotient coordinates are unchanged.

In one block write \(A_-\) for the lower-cell amplitude and
\(A_L\) for the top-cell amplitude of link \(L\).
Absolute convergence in Section~\ref{sec:marked-full-to-cut} allows
the Hilbert--Schmidt Gram expansion
\[
\begin{aligned}
 \Big\|A_-+\sum_L A_L\Big\|_{\rm HS}^2
   -\sum_L\|A_L\|_{\rm HS}^2
 &=\|A_-\|_{\rm HS}^2
   +2\operatorname{Re}\sum_L\langle A_-,A_L\rangle_{\rm HS}\\
 &\quad+\sum_{L\ne L'}\langle A_L,A_{L'}\rangle_{\rm HS}.
\end{aligned}
\]
The last sum is over ordered pairs. By Cauchy--Schwarz and
\eqref{eq:needed-near-orbit-size}, the right side is at most
\(\nu^2\sum w_\gamma w_{\gamma'}\), summed over the ordered
pairs in this block except those with both terms in the same top
link. The factor two accounts for the two orders of a mixed
lower and top pair. For fixed \(c,c'\), the reductions of
\(h_c^{-1}\gamma_f h_{c'}\) and \(h_c^{-1}\gamma'_f h_{c'}\)
determine their common \(s\) uniquely. In the equal-top case the
first term also determines the rational link indexing the piece.
Thus no pair is counted again at a second residue or link. All
the cross terms and the square of the lower piece count distinct
links or equal lower links.

Equation~\eqref{eq:marked-other-pair-weights}
therefore bounds their normalized total by
\(b^{-kf}D_{\rm id}\).
Applying the same size estimate twice within each
top piece and using \eqref{eq:marked-equal-pair-weights}
bounds the normalized equal-link moment by
\((b^{2f}/z)^kD_{\rm main}\) on residues of meeting
norm at least \(z\).
The partition of the blocks is justified by the
absolute convergence in Section~\ref{sec:marked-full-to-cut}.
Thus the pair summation gives the bounds needed in
Section~\ref{sec:full-orbital-blocks}. The reduction to
the cell ranks used in the sum is
\eqref{eq:marked-off-bessel-reduction}.

\section{The common automorphic family and its translated span}
\label{sec:dimension-short-comparison}

\sectionopening{In this section, we assemble the data of Section~\ref{sec:period} and
Sections~\ref{sec:finite-orbital-analysis}--\ref{sec:orbital-cancellation-analysis}
on one family. The moment inequalities of Section~\ref{sec:marked-moments}
then give the dimension bound in Proposition~\ref{prop:marked-upper-estimates}.}

\subsection{Construction of the common automorphic family}
\label{sec:common-filling-assembly}

\sectionopening{In this subsection, we assemble the real and finite data and verify that the resulting
Poincar\'e map has the specified levels at every sufficiently large
scale. The normalization of Section~\ref{sec:period} and the dimension
in Section~\ref{sec:marked-target-dimension} apply to this same
construction.}

Fix \(d,\epsilon\). For each sufficiently large integer \(x\),
take the primes, weights and skew different of
Section~\ref{sec:datum}. The grading, finite point and
levels in Section~\ref{sec:period} use these markings
and the specified \(u\). The source level is exactly the
preimage of the original principal level under the definite
embedding, by the glued-lattice calculation in
Section~\ref{sec:fixed-vector-common-pairing}. At the chosen split
places reduction of the full integral group is surjective:
lift each prescribed general linear matrix at the chosen
place, use the inverse adjoint at its conjugate and use
the identity at the remaining places. The change of finite isometry has identity reduction at every chosen place.

Use the real signs and weights of Section~\ref{sec:real-marked-filling}.
The different and scales in Section~\ref{sec:datum} give
\[
 |\Phi_v(\delta_E)|\le b,\qquad
 1\le|\kappa_v|\le b^{23},\qquad N\le b^{25m}\le b^{60n}.
\]
Use the adelic point \(x^{\rm pt}\) and the pair \((g_0,t)\)
of Section~\ref{sec:period} in the Poincar\'e map. These
choices precede the selection of forms and residue classes. At each
real place the value space is a determinant twist of the symmetric
power of degree \(a_\tau\le a\) of the standard rank-\(k\)
representation, so its dimension is at most
\((a+k)^k\le b^{2k}\).

In particular \(0<d_B\le b^{2kf}\)
and the source class set is nonempty.
Equation~\eqref{eq:marked-main-identity-ratio} gives both
bounds for \(D_{\rm main}/D_{\rm id}\).
Before imposing the principal level at \(M\), the inverse
image of the glued lattice stabilizer fixes the prescribed nonzero
last covector at every chosen place above \(N\).
Writing \(e\) for the distinguished coordinate column and
\(D_z=\operatorname{diag}(1,\ldots,1,z)\) in an order with \(e\) last,
the middle block of the glued basis is
\[
 L_{\rm mid}=\begin{pmatrix}D_{\bar\pi_N}^{-1}&0\\e^{\mathsf T}/N&1\end{pmatrix},
 \quad
 L_{\rm mid}^{-1}\begin{pmatrix}h-I&0\\0&0\end{pmatrix}L_{\rm mid}
 =\begin{pmatrix}
 D_{\bar\pi_N}(h-I)D_{\bar\pi_N}^{-1}&0\\
 -e^{\mathsf T}(h-I)D_{\bar\pi_N}^{-1}/\pi_N&0
 \end{pmatrix}.
\]
For integral unitary \(h\), the condition
\(e^{\mathsf T}(h-I)\equiv0\pmod{\pi_N}\) gives
\((h-I)e\equiv0\pmod{\bar\pi_N}\) by adjunction. In particular the
last diagonal difference is divisible by \(N\). The characterization
of the stabilizer in Section~\ref{sec:fixed-vector-common-pairing} and
transitivity on nonzero covectors give its relative index
\((N^k-1)^f\ge(N^k/b)^f\). Finally the marked mass
comparison in Section~\ref{sec:open-equal-link-bound} gives
\[
 C_0\Delta_0\le (1+b^{-9})\nu^2D_{\rm main}\mathcal B,\qquad
 \Delta_0=\frac{v_E^n}{c_G^f}\left(\frac{d_B}{\Lambda_0}\right)^2 .
\]
This is the same constant bound used in the dominant orbit
and in the open equal-link estimates. All these conditions
hold on the constructed Bessel data, with the terminal definite
comparison of Section~\ref{sec:marked-target-dimension}.
Their numerical thresholds depend only on the fixed
\(d,\epsilon\). The arithmetic comparisons below use the
measured map already specified by \(g_0,t\) and this level.

\subsection{Selecting the translates}\label{sec:marked-span-proof}
\label{sec:translate-selection}

\sectionopening{In this subsection, we convert the two moment inequalities of
Section~\ref{sec:marked-moments} into a lower bound for the dimension
of a sum of translated subspaces. We then pass from the full source to
the ramified subspace of Section~\ref{sec:ramified-source}.}

\begin{lemma}[A dimension bound for translated subspaces]
\label{lem:translated-span-dimension}
Let a finite group \(G\) act unitarily on \(T\) by \(\rho\).
Let \(p\) be the orthogonal projection onto an invariant subspace \(W\),
and let \(B:S\to T\) be linear between Hilbert spaces with
\(1\le d_S=\dim S<\infty\) and \(1\le D=\dim W<\infty\). Write \(P_U\) for orthogonal
projection onto \(U\subseteq S\). Suppose \(0<\eta_1<1/16\) and
\[
 \|pB P_U\|_{\rm HS}^2\ge\dim U-\eta_1 d_S
 \quad(U\subseteq S),\qquad
 D\,\mathbb E_g\|B^*\rho(g)B\|_{\rm HS}^2\le (1+\eta_1)d_S^2.
\]
Then there is \(t\subseteq G\) such that
\[
 |t|d_S\le\tfrac52\left(1+\log\frac1{16\eta_1}\right)D,\qquad
 \dim\sum_{g\in t}p\rho(g)B(S)\ge(1-16\eta_1)D.
\]
\end{lemma}

\begin{proof}
Set \(C_{\rm av}=\mathbb E_g\rho(g)BB^*\rho(g)^*\).
Expanding the trace of the square gives
\[
 \|C_{\rm av}\|_{\rm HS}^2=\mathbb E_g\|B^*\rho(g)B\|_{\rm HS}^2 .
\]
For \(F\subseteq W\) of dimension \(\alpha D\), some \(g\) satisfies
\[
 \|P_F\rho(g)B\|_{\rm HS}^2
 \le \operatorname{tr}(P_F C_{\rm av})
 \le \sqrt{\alpha(1+\eta_1)}\,d_S
 \le (1+\alpha+\eta_1)d_S/2.
\]
On the preimage \(U=(p\rho(g)B)^{-1}F\),
\(P_F\rho(g)BP_U=p\rho(g)BP_U=\rho(g)pBP_U\). Restrict to \(U\)
in the near-isometry inequality and compare with the full
Hilbert--Schmidt norm. This gives
\(\dim U\le (1+\alpha+3\eta_1)d_S/2\).
By rank-nullity in \(W/F\), adding the new image adds at least
\((1-\alpha-3\eta_1)d_S/2\) dimensions.

Let \(F_j\) be the span after \(j\) choices, with \(F_0=0\).
Put \(m_j=D-\dim F_j\) and \(a_1=2d_S/(5D)\). Apply the
first moment to \(U=\ker(pB)\) to obtain
\[
 (1-\eta_1)d_S\le\operatorname{rank}(pB)\le D,\qquad
 0<a_1\le\frac{2}{5(1-\eta_1)}<1 .
\]
If \(m_j>16\eta_1D\), the increase in dimension is at least
\((13/32)(d_S/D)m_j\ge a_1m_j\), so
\[
 m_{j+1}\le(1-a_1)m_j\le e^{-a_1}m_j .
\]
At termination, \(m_j\le16\eta_1D\). The number \(j\) of choices satisfies
\[
 j\le\left\lceil a_1^{-1}\log\frac1{16\eta_1}\right\rceil,\qquad
 jd_S\le\tfrac52\left(1+\log\frac1{16\eta_1}\right)D .\qedhere
\]
\end{proof}

\begin{proposition}[Span of the marked translates]\label{prop:marked-orbital-span}
For fixed \(d,\epsilon\) and sufficiently large \(x\), there is
\(t\subseteq G\) such that
\[
 |t|\dim S\le5D\log(1+2b^2),\qquad
 \dim\sum_{g\in t}P_g(S)\ge(1-4/b^2)D .
\]
Here \(P_g\) is the same normalized map used for the integral
and norm estimates in Section~\ref{sec:short-images-proved}.
\end{proposition}

\begin{proof}

Use the Euclidean realization \(C(X)\) of the full
source, where \(C=C_XR_H(\eta^{-1})\), with \(\eta\) as in Section~\ref{sec:period}, is the change of
coordinates in Section~\ref{sec:period}.
The geometric map is \(B:C(X)\to T_{\rm full}\) and the
good projection is \(p\). Section~\ref{sec:marked-moments}
gives, for \(U\subseteq C(X)\),
\[
 \|pBP_U\|_{\rm HS}^2\ge\dim U-5b^{-4}d_X,
 \qquad
 D\,\mathbb E_g\|B^*\rho(g)B\|_{\rm HS}^2
          \le(1+9b^{-4})d_X^2 .
\]
The free class coordinates have \(d_X>0\). Taking
\(U=\ker(pB)\) in the first inequality gives
\[
  \dim\ker(pB)\le 5b^{-4}d_X,\qquad
  D\ge\operatorname{rank}(pB)\ge(1-5b^{-4})d_X>0 .
\]
Both error constants are at most \(\eta_1=(8b^2)^{-1}\)
for large \(b\).

The selected translates span all but
\(2D/b^2\) dimensions, and
\[
 |t|d_X\le \tfrac52(1+\log(b^2/2))D
              \le 5D\log(1+2b^2).
\]
Section~\ref{sec:ramified-source} gives
\(\dim(X/S)\le f d_X/(N-1)\le b^{-8}d_X\).
The operator \(R_H(\eta^{-1})\) commutes with the
central scalar averages defining \(S\), so the restricted
source in the Euclidean coordinates is \(C(S)\).
The maps \(p\rho(g)B\) induce the surjection
\[
 \bigoplus_{g\in t} C(X)/C(S)\twoheadrightarrow
 \frac{\sum_{g\in t}p\rho(g)B(C(X))}
      {\sum_{g\in t}p\rho(g)B(C(S))}.
\]
The dimension of the quotient is therefore at most
\[
 |t|\dim(X/S)\le |t|b^{-8}d_X
   \le 5b^{-8}\log(1+2b^2)D\le 2D/b^2.
\]
With \(v_G=\operatorname{vol}(J)\) and \(\nu\) the
unipotent covolume, the normalizations of
Sections~\ref{sec:period} and
\ref{sec:short-images-proved} give
\[
 \begin{aligned}
 B&=(v_G\nu)^{-1/2}\Pi C^{-1},\\
 P_g&=c_B|G|c_{\rm ss}^{-1}p\rho(g)\Pi|_S
     =c_B|G|c_{\rm ss}^{-1}(v_G\nu)^{1/2}p\rho(g)BC|_S.
 \end{aligned}
\]
Since \(e_0\) is central, \(p\rho(g)=\rho(g)p\).
Thus \(P_g=\rho(g)P_1\), and the nonzero scalar in this formula gives
\(\operatorname{im}P_g=p\rho(g)B(C(S))\), yielding the
span estimate on the datum of
Section~\ref{sec:common-filling-assembly}.
The integral generators are chosen in the original
\(S\) in Section~\ref{sec:short-images-proved}.
\end{proof}

\part{Theta identities and the upper covolume bound}\label{part:upper}

\section{The Weil action and the measured seesaw}
\label{sec:weil-seesaw}

\sectionopening{In this section, we verify rational invariance and relate the doubled Weil action to the
normalized theta integral. This fixes the scalar and measures in the
comparison with the Poincar\'e map of Section~\ref{sec:period}.}

\subsection{Rational invariance for the Weil action}
\label{sec:marked-rational-theta}

\sectionopening{In this subsection, we verify rational invariance of the
Weil action used in Section~\ref{sec:marked-doubled-action}.
We compute the Levi scalar in a split polarization and
pass to a general Hermitian space through \(B\perp B^-\).}

\begin{lemma}[Composition of the normalized local Weil operators]
\label{lem:weil-vacuum-composition}
Let \(g,h\) belong to the local unitary group of the given Hermitian
space. In the signed real and normalized finite coordinates write
\(T(x)\) for the symmetric Weyl displacement and \(v_0\) for the unit vacuum.
There is a unitary operator \(U_g\) implementing
\(T(x)\mapsto T(gx)\) with
\[
  \langle v_0,U_gv_0\rangle=1/\overline{\Delta_g}.
\]
Here \(\Delta_g=\overline{\det d_g}\) at a real place, where
\(d_g\) is the negative diagonal block of \(g\). At a finite
place \(v\) of \(F_0\), put \(E_v=E\otimes_{F_0}F_{0,v}\) and
\(L=\mathcal O_{E_v}^{\,n}\) in the normalized coordinates. The
norm and character on \(E_v^\times\) are products when \(v\) splits.
The finite multiplier is
\(\Delta_g=(\upsilon_v|\cdot|_{E_v}^{-1/2})(\det H_g)\),
where \(H_gL=L\cap g^{-1}L\). This scalar is independent of the
basis chosen for the intersection, since \(\upsilon_v\) is unramified.
Then \(U_gU_h=U_{gh}\), also on the restricted tensor product.
\end{lemma}

\begin{proof}
Write \(e(x)=\langle v_0,T(x)v_0\rangle\), which is real and even
in both models. For the self-dual displacement measure,
\[
 P_0=|v_0\rangle\langle v_0|=\int\overline{e(x)}T(x)\,dx .
\]
Indeed, in Schr\"odinger coordinates \(x=(a,b)\), integration over
the modulation \(b\) is Fourier inversion, and integration over
the translation \(a\) gives \(f\mapsto v_0\langle v_0,f\rangle\).
By the Heisenberg intertwining theorem \cite[\S10, Theorem~1]{WeilOperators}, an isometry \(g\)
has a unitary implementer unique up to a scalar. Its image of
\(P_0\) by conjugation is
\(Q_g=\int e(g^{-1}x)T(x)\,dx\).
It satisfies
\[
 \langle v_0,Q_gv_0\rangle=\int e(x)e(g^{-1}x)\,dx=|\Delta_g|^{-2}.
\]
At a finite place the integral is
\(\operatorname{vol}(L\cap gL)=[L:L\cap g^{-1}L]^{-1}\),
since \(g\) preserves volume and the lattice phases agree.
At a real place \(e(x)=e^{-x^*x/2}\). With \(P\) the positive
coordinate projection, set \(D(a)=P+(I-P)a\). Pseudo-unitarity gives
\((I+a^*a)/2=D(a)^*D(a)\), so the normalized complex Gaussian
integral is \(|\det d_g|^{-2}\) after the substitution \(x=gy\).
Consequently \(U_gv_0=\Delta_gQ_gv_0\) fixes the unique required
phase. For \(k=gh\), covariance gives \(U_gQ_hU_g^{-1}=Q_k\), whence
\[
 U_gU_h=c(g,h)U_k,\qquad
 c(g,h)=\Delta_g\Delta_h\overline{\Delta_k}
                 \langle v_0,Q_kQ_gv_0\rangle,\qquad |c(g,h)|=1 .
\]
Writing \(T(x)T(y)=\beta(x,y)T(x+y)\) and substituting
\(u=-k(x+y),\ v=kx\) in this last double integral gives
\begin{equation}\label{eq:weil-cocycle-integral}
 \langle v_0,Q_kQ_gv_0\rangle
  =\iint e(hx)e(ky)\beta(x,y)e(x+y)\,dx\,dy .
\end{equation}
Indeed \(k^{-1}u=-(x+y),\ g^{-1}v=hx,\ u+v=-ky\) and
\(\beta(u,v)=\beta(x,y)\) by alternation and unitary invariance.

At a finite place write \(c_0=(1-j_{\rm W}^{-1})/2\),
\(\psi_0(z)=\psi_{E,v}(j_{\rm W}\alpha_{\rm W}
\bar\alpha_{\rm W}z)\), and \(e_0(x)=\psi_0(c_0x^*x/2)\).
\(c_0=(1+\sqrt{-d})/2\) is integral and satisfies
\(c_0+\bar c_0=1\). The different identity
of Section~\ref{sec:period-finite-coordinates} makes \(\psi_0\)
self-dual on \(\mathcal O_{E_v}\), and the skew sign of \(j_{\rm W}\)
gives \(\psi_0(\bar z)=\psi_0(z)^{-1}\). In these coordinates
\(\beta(x,y)=\psi_0(y^*x/2)\) and \(e=\mathbf1_L e_0\).
The finite translation fixing the vacuum for integral \(x\) is
\(T_\Lambda(x)=e_0(x)T(x)\), as in
Section~\ref{sec:double-string-unfolding}. Its multiplier is
\(e_0(x)e_0(y)e_0(x+y)^{-1}\beta(x,y)\).
Finite unitary isometries preserve \(x^*x\), so both translations
have the same unitary covariance, including at places above two.
The character \(\psi_0\) is trivial on \(\mathcal O_{E_v}\), so
\(e_0^2=1\) on \(L\). Put
\[
 D=\{(x,y):hx\in L,\ ky\in L,\ x+y\in L\}.
\]
On this compact open lattice \(e_0(hx)=e_0(x)\),
\(e_0(ky)=e_0(y)\) and \(e_0(x+y)=e_0(x+y)^{-1}\). Expanding
the three quadratics in \eqref{eq:weil-cocycle-integral} gives the
integrand \(\psi_0(\bar c_0y^*x)\) on \(D\) and zero elsewhere.

At a split place \(g=(A,A^{-\mathsf t})\). If the elementary divisor
exponents of \(A\) are \(a_i\), the intersection exponents at the
two places are \(\max(0,-a_i)\) and \(\max(0,a_i)\).
Thus \(\Delta_g/|\Delta_g|=\upsilon_w(\det A)^{-1}\) at the chosen
factor \(w\), so \(\Delta_g\Delta_h\overline{\Delta_k}>0\).
Writing \(D=D_+\times D_-\) at the two factors, the phase
\(\psi_0(\bar c_0y^*x)\) is a bicharacter between \(D_+\) and
\(D_-\). Integration over \(D_-\) gives its volume times the
indicator of its annihilator in \(D_+\), which contains an open
subgroup. Hence \(c(g,h)>0\), and therefore \(c(g,h)=1\).
This argument applies at the dyadic split places.

At a nonsplit place let \(q\) be the cardinality of the residue
field of \(F_{0,v}\). The extension is unramified quadratic, and
\(\Delta_g=(-q)^{a_g}\), where
\(a_g=\operatorname{length}_{\mathcal O_{E_v}}L/(L\cap g^{-1}L)\).
Here we used \(\upsilon_v(\varpi)=-1\) on a base uniformizer.
Choose \(m\ge0\) so that \(B=(\varpi^mL)^2\subset D\) and
the phase is constant on cosets of \(B\) in \(D\). The
coordinates of \(x,y\) on \(D\) have valuations bounded below.
Taking \(m\) sufficiently large makes the change in \(\bar c_0y^*x\)
integral after adding a vector of \(B\).
With \(\operatorname{vol}(L)=1\) and residue cardinality \(q^2\)
over \(E_v\), \eqref{eq:weil-cocycle-integral} gives
\[
  q^{4nm}c(g,h)=(-q)^{a_g+a_h+a_k}\mathcal S,\qquad
  \mathcal S=\sum_{(x,y)\in D/B}\psi_0(\bar c_0y^*x).
\]
Simultaneous multiplication by an integral unit of norm \(-1\)
conjugates every summand, so \(c(g,h)\) is real and equals
\(\pm1\). Such a unit exists by norm surjectivity on unramified
units. The Teichm\"uller group of order \(q+1\) and norm one fixes
the summands and acts freely on \((D/B)\setminus\{0\}\), since
\(\xi-1\) is a unit for every nonidentity member \(\xi\).
Consequently \(\mathcal S\equiv1\pmod{(q+1)\mathcal O'}\), where
\(\mathcal O'\) is the ring of integers of the cyclotomic field
generated by the finitely many phase values. Reducing the preceding
equality gives \(c(g,h)\equiv1\pmod{(q+1)\mathcal O'}\).
Since \((q+1)\mathcal O'\cap\mathbb Z=(q+1)\mathbb Z\) and
\(q+1>2\), this forces \(c(g,h)=1\).

At a real place put \(J=2P-I\), \(Q=I-P\), and
\(C_a=(I+a^*a)/2=D(a)^*D(a)\). In these coordinates
\(\beta(x,y)=\exp((y^*Jx-x^*Jy)/2)\).
The integral in \eqref{eq:weil-cocycle-integral}, with measure
\(\pi^{-2n}dx\,dy\) in real Lebesgue coordinates, has matrix
\[
 A=\begin{pmatrix}C_h&P\\ Q&C_k\end{pmatrix},\qquad
 A+A^*=\operatorname{diag}(h^*h,k^*k)+
                      \begin{pmatrix}I&I\\ I&I\end{pmatrix}>0.
\]
Thus its value is \((\det A)^{-1}\) by the complex Gaussian
integral (first for positive Hermitian matrices and then by
holomorphic continuation on matrices with positive Hermitian part).
Write \(a=\left(\begin{smallmatrix}a_{11}&a_{12}\\c_a&d_a
\end{smallmatrix}\right)\) in signed coordinates. Since
\(D(a)=\left(\begin{smallmatrix}I&0\\c_a&d_a\end{smallmatrix}\right)\),
the off-diagonal blocks of \(C_a^{-1}\) are
\(-c_a^*d_a^{-*}\) and \(-d_a^{-1}c_a\).
The Schur complement and \(g=kh^{-1}\) give
\[
\begin{aligned}
 \det A
 &= |\det d_h\det d_k|^2
       \det(I-d_h^{-1}c_hc_k^*d_k^{-*})\\
 &= |\det d_h\det d_k|^2
       \frac{\det(d_hd_k^*-c_hc_k^*)}{\det d_h\det d_k^*}
  =\overline{\det d_h\det d_g}\det d_k .
\end{aligned}
\]
This is precisely \(\Delta_g\Delta_h\overline{\Delta_k}\), also
when either signed summand is zero. Hence \(c(g,h)=1\).
The finite integral stabilizers fix the vacuum by the coefficient
formula with \(\Delta_g=1\), so the restricted tensor product is
a representation.\end{proof}

Let \(B\) be the given Hermitian space and \(\omega_B\)
its Weil action before inserting determinant characters.
Write \(J_B\) for its rational Gram matrix, \(X_B\) for its
point matrix, and \(\Gamma_B=X_B^{-1}E^{\dim B}\) in adelic
coordinates before the local rescalings. A rational unitary element
\(\gamma\) acts in these coordinates by \(X_B^{-1}\gamma X_B\).
For \(x,y\in E^{\dim B}\) the symmetric Weyl displacements have
adelic multiplier
\[
 \beta(X_B^{-1}x,X_B^{-1}y)
   =\psi_E\!\left(j_{\rm W} y^*J_B x/2\right)=1 .
\]
Indeed the finite factors of \(\alpha_{\rm W}\bar\alpha_{\rm W}\)
cancel the two normalized coordinate factors, and the signed
real coordinates give the infinite factors of the same rational
trace character. Moreover
\(\beta(z,X_B^{-1}y)^2=\psi_E(j_{\rm W}y^*J_B X_Bz)\).
As \(y\) varies, the covectors \(j_{\rm W}y^*J_B\) fill
\(E^{1\times\dim B}\). The annihilator of \(E\) in
\(\mathbb A_E\) under \(\psi_E\) is \(E\), so triviality
of all these characters is equivalent to \(z\in\Gamma_B\).
In a rational Schr\"odinger polarization the functional
\(\theta_B\) is a nonzero multiple of rational summation.
Indeed rational modulations force its support to be
on the rational lattice by adelic self-duality. At each
support point the modulation differentials span the
real cotangent space and eliminate derivatives of
point masses. Rational translations make all the
point masses equal. Heisenberg covariance implies
that \(\theta_B\omega_B(\gamma)\) has the same rational
Heisenberg invariance for \(\gamma\in U(B)(F_0)\).
Thus
\[
       \theta_B\omega_B(\gamma)=c_B(\gamma)\theta_B,
\]
where \(c_B\) is a character by Lemma~\ref{lem:weil-vacuum-composition}.
We evaluate it using the
multipliers of the action.

First let \(B\) be split, with rational dual isotropic
bases \(k,\ell\) of rank \(p\). In the mixed model
\(f[x]\) is the theta value after displacement by
\(\ell x\) and averaging the \(k\)-modulations on the
additive quotient with probability Haar. In the
Schr\"odinger realization just described this operation
is \(f[x]=C f_{\mathrm{Sch}}(x)\). Indeed, the modulation
average kills all the rational indices except zero.
In particular
\[
 \theta_B(f)=\sum_{x\in E^p} f[x],\qquad
 \int\overline{f[x]}g[x]\,dx=|C|^2\langle f,g\rangle .
\]
The original theta functional has mean square one on the
Heisenberg translates of a unit vacuum. Orthogonality of
the rational modulation characters and unfolding the
translation variable give \(|C|^2=1\), as computed in
Section~\ref{sec:overlap-fourier-inversion}.

For the Levi \(m(A)\) acting by \(A\) on \(k\) and
\(A^{-*}\) on \(\ell\), covariance gives
\((\omega_B(m(A))f)[x]=c(A) f[A^*x]\). Composing with
the inverse substitution commutes with all Heisenberg
operators, so its effect is scalar. The Jacobian and
unitarity give \(|c(A)|^2=|\det A|_{\mathbb A_E}\).

For the phase let \((\ell^\circ,k^\circ)\) be the ordered
hyperbolic frame in the model described below. Let \(u\) carry
this frame to \((\ell,k)\) in the given adelic coordinates.
The two frames have the same Hermitian Gram matrix, are
integral bases at almost every place, and span their respective
rational subspaces over \(E\). Thus \(u\) is adelic unitary
and carries one rational subspace onto the other.
Write \(m_\circ(A)\) for the Levi in the model and
\(v=\omega(u)v_0\). Lemma~\ref{lem:weil-vacuum-composition} gives
\[
 m(A)=u m_\circ(A)u^{-1},\qquad
 \langle v,\omega(m(A))v\rangle
   =\langle v_0,\omega(m_\circ(A))v_0\rangle
   =1/\overline{\Delta_{m_\circ(A)}} .
\]
By covariance, \(\theta_B\circ\omega(u)\) is invariant under
the rational Heisenberg translations of the model. Hence it is
a nonzero multiple of the model's rational summation. Transport
of the displacements and the probability modulation average
shows that the slice of \(v\) is the same multiple of the model
vacuum slice. At infinity the change from the
signed orthonormal basis to the hyperbolic coordinates,
up to the ordering of signs, uses normalized sums and
differences. The negative block of the Levi in the
adapted signed basis is \((A^{-*}+A)/2\). Its conjugate
determinant times \(\det A\) is the positive determinant
of \((I+A^*A)/2\). At finite places an integral change
from the hyperbolic Gram to the identity Gram is given
by the matrix
\[
 \begin{pmatrix}I&-cI\\ \varepsilon I&c\bar\varepsilon I\end{pmatrix},
 \qquad c\bar c=-1,\qquad\varepsilon+\bar\varepsilon=1 .
\]

The norm and trace conditions have integral solutions
with \(c\) a unit. This holds even at the places over two:
at an unramified quadratic place use the residue norm
and trace followed by successive lifts, and at a split
place use the product and sum. In the present family
\(2\) splits in \(K\), so \(E_v=F_{0,v}\times F_{0,v}\)
for \(v\mid2\). There one may take
\(c=(1,-1)\) and \(\varepsilon=(1,0)\).
Multiplying by the hyperbolic Gram and its adjoint gives the identity
Gram, and the determinant of the change is \(c^p\).
It preserves the elementary divisors of the lattice
intersection. In these coordinates, with
\(L=\widehat{\mathcal O}_E^p\) and
\(\chi_f=\upsilon_f|\cdot|_f^{-1/2}\), the finite
multiplier of \(A\) is
\[
 \Delta_f(A)=\chi_f(\det H),\qquad
 HL=L\cap A^{-1}L.
\]
Inversion replaces this intersection by \(AHL\);
transpose preserves its elementary divisors and
conjugation conjugates the multiplier. Hence the
finite multiplier of the pair is
\[
 \Delta_f(A^{-*})\Delta_f(A)
     =\overline{\chi_f(\det A)}|\Delta_f(A)|^2 .
\]
Together the real and finite calculations give
\(\Delta_{m_\circ(A)}\upsilon(\det A)>0\).

The adapted vacuum has slice a nonzero scalar times a
positive real Gaussian and a finite integral-box
indicator. At infinity this follows by computing the
Heisenberg coefficient of the standard Gaussian using
the orthonormal hyperbolic basis: the cross terms cancel
in the product of the paired coordinates. At finite
places use normalized displacement coordinates, dividing
the original coordinates by \(\alpha_{\rm W}\). The
self-dual lattice is \(L\) in these coordinates by the
different identity of Section~\ref{sec:period-finite-coordinates}. The
\(k\)- and \(\ell\)-displacements with normalized
parameters in \(L\) fix the vacuum, by isotropy and
the integral change of basis just computed.

In the mixed realization the modulations force support
in the self-dual box and translations force constancy
there. The product of the vacuum slice and its Levi
substitute therefore has positive integral. By the
slice inner-product formula, the phase of \(c(A)\)
is that of \(\langle v,\omega(m(A))v\rangle
=1/\overline{\Delta_{m_\circ(A)}}\).
Thus
\begin{equation}
 (\omega_B(m(A))f)[x]
 =\upsilon(\det A)^{-1}|\det A|_{\mathbb A_E}^{1/2}
                                     f[A^*x].
 \label{eq:marked-hyperbolic-levi}
\end{equation}

For rational \(A\), the scalar is one by the product
formula and the triviality of \(\upsilon\) on \(E^\times\).
The substitution permutes the rational points of
summation. Each element of either opposite unipotent
radical is a commutator with a rational scalar Levi:
conjugation by the Levi with scalar \(2\) multiplies
the additive radical parameter by \(4\) or \(1/4\).
The character \(c_B\) is therefore one on both radicals.

To see that these elements and the Levi generate, write
the image of \(k\) under a rational isometry as \(ka+\ell b\),
so \(a^*b+b^*a=0\). In a complex embedding
\((a+b)^*(a+b)=a^*a+b^*b>0\) since the image has rank
\(p\). The polynomial \(\det(a+Tb)\) is nonzero.
Choose a skew \(t\in E\) where it is nonzero. One
radical changes the upper block to \(A=a+tb\). The
other, with parameter \(-bA^{-1}\), makes the lower
block zero. This parameter is skew by the isotropy
equation after the first operation. The remaining
element stabilizes \(k\) and belongs to its Siegel
parabolic, generated by the Levi and its radical.
This proves \(c_B=1\) for split \(B\).

For general \(B\), the rational diagonal and antidiagonal
split \(B\perp B^{-}\), where \(B^{-}\) has the opposite
form. In direct-sum coordinates \((\gamma,1)\) acts
on product vectors as \(\omega_B(\gamma)\otimes 1\).
To verify the scalar, the real negative minors multiply,
the finite lattice intersections are direct sums, and
the vacuum is a product. The nonzero vacuum coefficient
is therefore the product coefficient. Covariance and
irreducibility identify the two intertwiners.
In a direct sum of rational polarizations, rational
summation of a product is the product of the two rational
sums. Uniqueness of the three rational Heisenberg functionals
therefore gives a fixed \(z\ne0\) such that
\[
 \theta_{B\perp B^-}(f\otimes f_-)
       =z\,\theta_B(f)\theta_{B^-}(f_-).
\]
Choose \(f_-\) with \(\theta_{B^-}(f_-)\ne0\) and cancel
\(z\,\theta_{B^-}(f_-)\) from the split invariance identity. This proves
\[
       \theta_B\omega_B(\gamma)=\theta_B
                          \quad(\gamma\in U(B)(F_0)).
\]
For the pair \(S,T\) use \(B=\operatorname{Hom}_E(S,T)\).
The determinant characters in the pair action are one
at rational arguments. In particular rational invariance
holds for the normalized theta kernel after all the
automorphic twists used below.

We use the tensor product of the fixed theta functionals on the
standard signed lines. For a marked Hermitian space \(B\) with point
matrix \(X_B\), let \(Y_B=X_B^{-1}E^{\dim B}\) be its rational vectors
in these coordinates. Landherr's theorem
\cite[pp.~246--247]{LandherrHermitian} applies because both forms are standard at the finite places and
have the same signature at every real place. Take a rational isometry
\(P\) with \(P^*J_B P=J_{\rm std}\), and write \(X_{\rm std}\)
for the point matrix of the standard signed space. Then
\[
 g_B=X_B^{-1}P X_{\rm std},\qquad
 g_B(X_{\rm std}^{-1}E^{\dim B})=Y_B .
\]
The point equations show that \(g_B\) is adelic unitary.
With \(\theta_{\rm std}\) the product functional just
specified, the phase convention is
\[
         \theta_B(f)=\theta_{\rm std}(\omega(g_B^{-1})f).
\]
For another rational isometry \(P'\), the quotient
\(g_B^{-1}g'_B=X_{\rm std}^{-1}(P^{-1}P')X_{\rm std}\) is the
adelic action of a rational unitary element of the standard space.
Section~\ref{sec:marked-rational-theta} proves that its action fixes
\(\theta_{\rm std}\). For a block sum take the direct sum of these
maps. The real determinant factors multiply, the finite intersections
are direct sums, and the vacuum is a tensor product, so the block
Weil action is the tensor product of the two actions. Thus
\[
 \theta_{B_1\perp B_2}(f_1\otimes f_2)
       =\theta_{B_1}(f_1)\theta_{B_2}(f_2).
\]

\subsection{The doubled action in the Siegel--Weil formula}
\label{sec:marked-doubled-action}

\sectionopening{In this subsection, we compute the Levi scalar in the doubled Weil action using the
rational normalization of Section~\ref{sec:marked-rational-theta}.
This scalar determines the normalization of the paired lift in
Section~\ref{sec:marked-first-arrow-rallis}.}

Write \(n=\operatorname{rk}_E S\), \(s=\operatorname{rk}_E T\).
Take the mixed model for a rational Lagrangian of
\(S\perp S^{-}\). For the target action \(h\), the substitution
\(X\mapsto h^{-1}X\) has determinant \((\det h)^{-n}\)
on the \(n\) columns of the Hom Lagrangian. This substitution
is the adjoint block \(A^*\) in \eqref{eq:marked-hyperbolic-levi};
hence \(\det A=\overline{(\det h)^{-n}}=(\det h)^n\), since
\(\det h\) has norm one. Its Levi scalar is therefore
\(\upsilon(\det h)^{-n}\).
It cancels the target character \(\upsilon(\det h)^n\)
in the doubled pair action. For a source Siegel Levi
\(A\), the substitution \(X\mapsto XA\) acts on
\(T\otimes S^\vee\) by \(1_T\otimes A^{\mathsf T}\).
The paired Lagrangian block in
\eqref{eq:marked-hyperbolic-levi} is \(\bar A\) on
each of the \(s\) summands. Consequently the scalar is
\[
      \upsilon(\det A)^s|\det A|_{\mathbb A_E}^{s/2}.
\]

On the upper radical the zero term is fixed at the
origin: its scalar there is a character and the radical
is generated by commutators with a scalar Levi.
Write \(u(Z)\) for the radical element
\(\ell\mapsto\ell-k j_{\rm W}^{-1}Z\) with \(Z=Z^*\).
Moving the displacement by \(X\) through \(u(Z)\)
adds a \(k\)-displacement absorbed by the average
and gives
\[
 (\omega(u(Z))f)[X]
 =\psi_E\!\left(\tfrac12\operatorname{tr}(Z X^*J_T X)\right)f[X].
\]
Here \(\psi_E=\psi_{F_0}\circ\operatorname{Tr}_{E/F_0}\)
for the rational trace characters. The matrix trace inside the phase is fixed by conjugation.
To identify the unipotent coordinate, convert Yamana's
matrix convention by \(g\mapsto(g^*)^{-1}\).
The ordered basis \((2j_{\rm W}\ell,k)\) has Hermitian
Gram matrix
\(-2j_{\rm W}\left(\begin{smallmatrix}0&I\\-I&0\end{smallmatrix}\right)\).

Removing the scalar gives the skew-Hermitian matrix of
the classical model with the same isometry group. The
upper unipotent \(n(b)\), for \(b=b^*\), sends
\(2j_{\rm W}\ell\) to \(2j_{\rm W}\ell-kb\) and fixes \(k\).
Thus \(Z=b/2\). The mixed variable on \(k\) is unchanged and
\[
 \psi_E\!\left(\tfrac12\operatorname{tr}(Z X^*J_T X)\right)
    =\psi_{F_0}\!\left(\operatorname{tr}(b X^*J_T X/2)\right).
\]
This is the unipotent law in \cite[\S1.3]{YamanaSingular}.
The rational change of basis preserves probability
Haar on the rational additive quotient. The dual Fourier
measures transport with the pairing. In the opposite
polarization the law follows by self-dual Fourier transform,
with its scalar canceled by conjugation.

These are the Schr\"odinger laws of the splitting
character \(\upsilon^s\) with the additive
character. The two opposite parabolics generate over each local
field. At a nonsplit place choose \(L,R\in\mathrm{GL}_n(E_v)\) with
\(b'=LbR=\operatorname{diag}(I_j,0)\), and put \(a'=L^{-*}aR\).
Then \((a')^*b'+(b')^*a'=0\) gives \(a'_{12}=0\), and
injectivity of \(\binom{a'}{b'}\) gives \(a'_{22}\) invertible. Thus
\[
 \det(a'+Tb')=\det(a'_{22})\det(a'_{11}+TI_j)\ne0
                    \quad\text{in }E_v[T].
\]
Choose \(t+\bar t=0\) away from its roots. The upper radical in
the original basis then has skew parameter \(N_t=tL^*L\), since
\(a'+tb'=L^{-*}(a+N_tb)R\). Writing \(A=a+N_tb\), isotropy gives
\(A^*b+b^*A=0\), so \(-bA^{-1}\) is skew and the lower radical
with this parameter sends \(\binom{A}{b}\) to \(\binom{A}{0}\).
At a split place the two radicals and their common Levi contain
the elementary transvections and the invertible diagonal matrices
of \(\mathrm{GL}_{2n}(F_{0,v})\). The actions
agree on the integral vacua outside a finite set.

In \cite[Theorem~2]{YamanaSW} the division algebra is
\(E\) of index one. The splitting character restricts
to \(\chi_{E/F_0}^{\,s}\). At \(s_0=(s-n)/2\) use the
Siegel section \(g\mapsto(\omega(g,1)f)[0]\). The integrand
of the theta integral is
\[
 \sum_{X\in\operatorname{Hom}_E(E^n,T)}(\omega(g,h)f)[X].
\]
The zero value and the rational sum come from the same mixed
realization, so its fixed scalar multiplies both sides of the
Siegel--Weil formula. In every strict-range
doubling below \(s>2n\), so
\[
         s-\operatorname{Witt}(T)\ge s/2>n .
\]
The ordinary theta integral converges for every Schwartz--Bruhat
test by \cite[\S51, Proposition~8]{WeilSiegel}; the spherical
Eisenstein majorant converges since \(s_0>n/2\).

We verify the local orbit hypotheses of
\cite[\S52, Theorem~5]{WeilSiegel} at an old split place \(v\).
Write \(k=F_{0,v}\). A full-rank tuple in Weil's fibre consists of an injection
\(X:k^n\to k^s\) and a surjection \(Y:k^s\to k^n\), with Gram
matrix represented by \(B=YX\) in one split factor.
The first \(n\) coordinate vectors and the last \(n\) coordinate
covectors give \(B=0\), since \(s>2n\).
For two such pairs \((X_i,Y_i)\) with common \(B\), match
\(X_1a\) with \(X_2a\). The identity
\[
 X_i(k^n)\cap\ker Y_i=X_i(\ker B)
\]
allows us to extend this matching to an isomorphism
\(\ker Y_1\to\ker Y_2\) and hence to the sums
\(X_i(k^n)+\ker Y_i\). Choose a complement to \(\operatorname{im} B\)
in \(k^n\) and match lifts of its basis under the two surjections.
The resulting \(g\in\mathrm{GL}_s(k)\) satisfies
\(gX_1=X_2\) and \(Y_2g=Y_1\), proving transitivity on the full-rank
part of each Gram fibre. For polynomial Fock vectors use
\cite[Theorem~2]{YamanaSW}. For arbitrary real
Schwartz vectors the convergent formula is
\cite[\S52, Theorem~5]{WeilSiegel}. In both cases the coefficient
of the theta integral with probability quotient measure is one.
For the doubled polynomial Fock datum in
Section~\ref{sec:rank-two-doubling-local-integrals}, the Hermitian target
is definite, so its ordinary theta integral converges. Yamana's
\(m=n=2\) case gives \(E(g,0)=2I(g)\) with probability quotient measure
\cite[Theorem~2, p.~237]{YamanaSW}
\cite[\S1.3 and Proposition~5.8(i)]{YamanaSingular}.

\subsection{Translation and scalar normalization in the seesaw}
\label{sec:seesaw-normalization}

\sectionopening{In this subsection, we fix the normalization of the theta operators
used in the seesaw. The source index is the one in
Section~\ref{sec:even-stage-coefficients}, and equivariance carries
the finite group action through the entire composition.}

The lower chain is a composition of the theta
operators \(L_{\xi,j}\) from \(Y_j\) to \(Y_{j+1}\)
with the tame character at the \(j\)-th arrow,
followed by the terminal algebraic coefficient map.
Each \(L_{\xi,j}\) is the original theta integral multiplied
by the source index \(A_{\xi,j}=[K_j^\circ:J_{\xi,j}]\),
where \(J_{\xi,j}\) is the principal subgroup at the
old and twist places. In particular, split reduction gives
\[
 A_{\xi,j}=\bigl|\mathrm{GL}_{r+jt}
                   (\mathcal O_E/(\pi_M Q(\xi)))\bigr|.
\]
Section~\ref{sec:even-stage-coefficients} computes the
transpose with this very index.
Here \(Y_m\) is the lower-chain endpoint, of a different
rank from the dimension-comparison space \(W_m\).
Use the lattice inclusion \(\iota_j\) between the
standard finite coordinates of \(Y_j,Y_{j+1}\).
At the original level places and the additional
twist places, the lattice test has the inclusion
reduction \(\bar\iota_j\). The finite twist factor of
the Weil action on an integral pair is the quotient
of the tame character of its two determinants.

\begin{lemma}[Equivariance of the weighted lower lifts]\label{lem:weighted-lower-equivariance}
For each \(s\in G\) there are integral lifts \(k_j(s)\) with
first-block residue \(\operatorname{diag}(s,I)\) at the old places
and identity at the twist places. They satisfy
\[
 L_{\xi,j}\rho_j(k_j(s))
            =\rho_{j+1}(k_{j+1}(s))L_{\xi,j}.
\]
The successive intertwinings give the action of the original
finite projector on the terminal values.
\end{lemma}

\begin{proof}

For \(s\in G\), choose integral lifts \(k_j(s)\) on
each lower space with reduction \({\rm diag}(s,I)\)
in the first-block coordinates at the original
places and identity at the twist places.
Such lifts exist because these places are split.
At each step
\[
 \overline{k_{j+1}(s)}\,\bar\iota_j
                  =\bar\iota_j\,\overline{k_j(s)}.
\]
The simultaneous translate of the lattice test therefore
preserves its support: integral matrices are carried to
integral matrices, and the inclusion reduction is fixed.

At each old or twist place the two determinants have the same
reduction: the added identity block has determinant one. Their quotient
is a principal unit, so its tame character is one. Away from these places
take the pair to be the identity. The accompanying
real test is unchanged. In the theta kernel, apply the
finite source translation by changing the source integration
variable. The Haar measure is right invariant and the
simultaneous action on the datum has just been shown to
fix it.

Thus
\[
 L_{\xi,j}\rho_j(k_j(s))
            =\rho_{j+1}(k_{j+1}(s))L_{\xi,j}.
\]
The principal kernel \(J_{\xi,j+1}\) in the target variable fixes
the inclusion test and its tame determinant character, as in
Section~\ref{sec:even-stage-coefficients}. Thus \(L_{\xi,j}f\) is fixed
by \(J_{\xi,j+1}\). For \(s,t\in G\) the prescribed residues give
\[
 k_j(ts)^{-1}k_j(t)k_j(s)\in J_{\xi,j}.
\]
Together with the kernel invariance this gives the action of \(G\) on
the translated coefficients, independent of the integral lifts. The
conversion to the algebraic coefficient at the definite endpoint
commutes with this finite action.
Write \(L_\xi\) for the resulting composed lower chain.
Expanding the finite good projector \(p=\rho(e_0)\)
in the original group algebra gives the identity of
terminal values
\[
 \bigl(L_\xi(|G|p\rho(s)\Pi\phi)\bigr)(h)
  =\sum_{t\in G}|G|e_0(t)
                       (L_\xi\Pi\phi)(h\,k_m(ts)).
\]
This uses the same measured \(\Pi\) for every translate.
\end{proof}

For the scalar in the seesaw, suppose the unfolded
pairing gives, on the original source, \(L_\xi\Pi\phi
=c_0\,\mathcal U_\xi(T_\xi)\phi\), where
\(\mathcal U_\xi\) is the upper chain with its terminal
restriction and is linear in its tensor. Suppose the
tensor is a finite combination of marked translated
vacua \(T_\xi=C_0\sum_z b_{\xi,z}v_z\) with fixed
\(C_0\), and put \(B_*=M^{f n_m^2}\) for terminal upper
rank \(n_m\). If \(B_*^{2m}b_{\xi,z}\) is integral
off the twist, and the untwisted sum of coefficient
moduli in each complex embedding is at most \(B_*^m\),
then the coefficients \(B_*^{2m}b_{\xi,z}\) give the
integral tensor with untwisted bound \(B_*^{3m}\).

The common scalar multiplying that tensor is
\(c_0 C_0/B_*^{2m}\) when this is nonzero.
If \(c_0 C_0=0\), use the zero integral tensor and scalar
one. In either case the scalar is nonzero and independent
of the twist. Support and invariance under the upper
levels are inherited from the same evaluated tensor,
provided its translated vacua have the prescribed support.
The unfolded pairing and this evaluated-tensor description
enter this normalization.

\subsection{Rational orbits for consecutive lifts}
\label{sec:adjacent-string-orbits}

\sectionopening{In this subsection, we describe the rational maps that contribute to
the Bessel integral for two consecutive Hermitian spaces. The
character of Section~\ref{sec:common-filling-assembly} determines
these maps up to the Bessel actions, which are used in
Section~\ref{sec:adjacent-unfolding}.}

Use the rational graded coordinates of the two consecutive spaces
\(Y,Y'\), with Hermitian spaces \(V,V'\) and string lengths
\(s,\max(0,s-1)\), respectively. Write \(a_i=s-1-2i\) and
\(a'_b=s-2-2b\) for the string grades, starting at index zero.
The orthogonal definite blocks have grade zero. The Hermitian
forms are conjugate-linear in the first argument. On a
string, \(i^\vee\) denotes the reversed index and the Gram
matrix has entries \(g_i=h(e_i,e_{i^\vee})=1\), except at a
middle index, where \(g_i=-N\). The definite orthonormal
coordinates are their own dual indices. A matrix has
degree at least \(d\) if its entry is zero when the target
grade minus the source grade is less than \(d\).

Let \(c\in F_0^\times\) be the marked string constant
and \(T:V\to V'\) the degree-\(-1\) map which kills
the definite block and the last string vector. Its
other string entries are \(Te_i=t_i e_i'\), with
\[
 t_i=
 \begin{cases}
  1, -Nc, c & s\text{ odd, in grades }>0, =0, <0,\\
  c, 1       & s\text{ even, in grades }>0, <0.
 \end{cases}
\]
Taking the adjoint in the antidiagonal Gram matrices
gives \(T^\dagger T e_i=t_i t_{s-2-i}(g'_i/g_{i+1})e_{i+1}\)
for \(i<s-1\). This coefficient is \(c\), except
at an odd string's grade zero, where it is \(-Nc\),
and at an even string's grade one, where it is \(-Nc^2\).
In particular all the shift coefficients are nonzero.
Write \(R,R'\) for the Bessel subgroups over \(F_0\).

A string vector
of nonnegative grade is fixed modulo the span of vectors
of strictly higher grade. Their matrices and their
inverses have degree at least zero. Indeed the stated
column property preserves the positive flag and, by
orthogonality, the corresponding negative flag.
On the grade-zero quotient the orthogonal complement
of the central string vector, when present, can carry
the definite unitary block. Write \(U_R\subset R\) for
the unipotent group of matrices whose difference from the
identity has degree at least one.

Say that \(w\) agrees with \(T\) on the positive columns
if \(w_{bi}=T_{bi}\) for \(a_i>0\) and \(a'_b<a_i\).
If \(w\) agrees there and \(\gamma\in R(\mathbb A_{F_0})\), then \(w\gamma\)
also agrees: the positive columns are stable under
\(\gamma\), and \(T(\gamma-1)\) has degree at least zero
on them. For \(\delta\in U(V')(\mathbb A_{F_0})\),
\begin{equation}
 \delta w\gamma\text{ agrees with } T
             \quad\Longleftrightarrow\quad \delta\in R'.
 \label{eq:adjacent-agreement-stabilizer}
\end{equation}
For the forward implication put \(\widetilde w=w\gamma\).
In a nonnegative string column \(k\) of \(V'\), use the
positive source pivot \(i\) with \(a_i=a'_k+1\) and \(Te_i=t_i e'_k\).
For every index \(b\) with \(a'_b\le a'_k\), the entry
\(((\delta-1)\widetilde w)_{bi}\) is zero by agreement.

Proceeding in descending order of \(a'_k\) gives
\(0=t_i(\delta-1)_{bk}\):
in column \(i\), all covectors of grade at most \(a'_k\)
are already those of \(t_i e'_k\), and entries of
\(\delta-1\) in higher columns vanish in covector \(b\) by
induction. These are precisely the defining conditions for
\(R'\). Conversely, if \(\delta\in R'\), then
\((\delta-1)T\) has degree at least zero on the positive
columns, as does \(\delta(\widetilde w-T)\).
This proves \eqref{eq:adjacent-agreement-stabilizer}.

Use the additive character \(\psi_E\) of \(\mathbb A_E/E\)
from the absolute trace and the skew element \(j_{\rm W}\)
of Section~\ref{sec:common-filling-assembly}.
Set
\[
 \beta(x,y)=\psi_E\bigl((j_{\rm W}/2)\operatorname{tr}(y^\dagger x)\bigr).
\]
For target grades \(D=0\) or \(D=a'\), the phase
test at \(w\) requires
\begin{equation}
 \beta(Tu,T)=\beta(wu,w)
 \quad\text{if}\quad
 u\in U_R(\mathbb A_{F_0}),\quad
 \deg(u-1)\ge2,\quad \deg_D(w(u-1))\ge1 .
 \label{eq:adjacent-phase-test}
\end{equation}
Here \(D=0\) assigns grade zero to every target coordinate.
The degree-two condition is automatic for a strictly
grade-raising matrix when \(s\) is odd.

Suppose \(w\) passes \eqref{eq:adjacent-phase-test}. Fix
a source index \(k\) of grade \(d\) and an adelic vector
\(v\) supported in grades at least \(\max(1,d+2)\).
Suppose \(wv\) is supported in target grades
\(D>\max(-1,d)\) and \(we_{k^\vee}\) is supported in
\(D>-a_i\) for every \(i\) in the support of \(v\).
\begin{lemma}[Eichler moment on the supported grades]\label{lem:adjacent-eichler-moment}
Under the stated grade hypotheses and the phase test
\eqref{eq:adjacent-phase-test},
\begin{equation}
 [(T^\dagger T)v]_k=[(w^\dagger w)v]_k .
 \label{eq:adjacent-eichler-moment}
\end{equation}
\end{lemma}
Put \(x=\lambda e_{k^\vee}\) and
\(L=v h(x,\cdot)-x h(v,\cdot)\) for arbitrary
\(\lambda\in\mathbb A_E\). Since \(h(x,v)=h(v,v)=0\),
\[
 L^\dagger=-L,\qquad
 L^2=-h(x,x)v h(v,\cdot),\qquad
 L^3=0.
\]
Thus \(u=1+L+L^2/2\) is unitary. The three terms of
\(u-1\) raise the source grade by at least two, and their
images under \(w\) have \(D\)-degree at least one by
the support conditions. For \(A=y^\dagger y\),
\[
 \operatorname{tr}(Au)=\operatorname{tr} A+h(x,Av)-h(v,Ax)
                               -\tfrac12 h(x,x)h(v,Av).
\]
The first and last terms are invariant under conjugation,
and \(h(v,Ax)=\overline{h(x,Av)}\). Since
\(\overline{j_{\rm W}}=-j_{\rm W}\) and \(\psi_E\) is
invariant under conjugation, the phase is
\(\psi_E(j_{\rm W}h(x,Av))\).
Apply \eqref{eq:adjacent-phase-test} for \(y=T,w\).
Indeed, for \(A_T=T^\dagger T\) and \(A_w=w^\dagger w\), this gives
\[
 \psi_E\!\left(j_{\rm W}\bar\lambda\,g_{k^\vee}
            [(A_T-A_w)v]_k\right)=1
                         \qquad(\lambda\in\mathbb A_E).
\]
Here \(g_{k^\vee}=h(e_{k^\vee},e_k)\ne0\), including the
middle string coordinate. Nondegeneracy of the adelic
trace pairing proves \eqref{eq:adjacent-eichler-moment}.

Take first \(D=0\) and \(w\) rational. For positive string
indices \(i,l\), use \(v=e_i, k=l^\vee\) in
\eqref{eq:adjacent-eichler-moment}. The resulting identity
is \(h'(Te_l,Te_i)=h'(we_l,we_i)\). On the span of
these columns \(w\) is injective. In fact if \(wv=0\)
for a nonzero vector supported there, let \(i\) be its
least-grade occupied string index and use \(k=i+1\).
The support conditions hold even if \(a_{i+1}\ge0\),
because \(wv=0\). The \(k\)-th coordinate of
\(T^\dagger Tv\) is a nonzero multiple of \(v_i\),
contradicting \eqref{eq:adjacent-eichler-moment}.
The same positive-column space injects under \(T\).
Witt extension \cite[Ch.~7, \S9]{Scharlau} for the Hermitian space
\(V'\) therefore extends \(we_i\mapsto Te_i\) on these
columns to a rational unitary element. In particular the
rational orbit contains a matrix agreeing with \(T\)
on the positive columns. By
\eqref{eq:adjacent-agreement-stabilizer}, the rational
target elements giving agreement have the form
\(R'(F_0)\delta_0\), also after a source change by \(R(F_0)\).

For the second test assume this agreement and take
\(D=a'\). We show that \(w-T\) has degree at least zero,
by induction in increasing target space grade. A possibly
different entry \((b,i)\) has \(a'_b<a_i\le0\).
Use the positive source pivot \(v=e_j\) with
\(Te_j=t_j e'_{b^\vee}\) and \(a_j=1-a'_b\), and
put \(k=i^\vee\), of grade \(-a_i\). Then
\(a_j\ge2-a_i\). The vector \(we_j\) is \(Te_j\)
plus terms of grade at least \(1-a'_b\), by agreement.

The entries of \(we_i\) of grade at most \(-a_j=a'_b-1\)
vanish by induction and by the degree of \(T\).
These are the conditions for
\eqref{eq:adjacent-eichler-moment}, which now gives
\[
 h'(we_i,we_j)=h'(Te_i,Te_j).
\]
The extra terms of \(we_j\) pair only with the
already matched covectors of \(we_i\) of grade at most
\(a'_b-1\). Their pairing there is zero by the same
degree bound on \(T\). Hence the remaining equation is
\(\overline{(w-T)_{bi}}\,t_j g'_b=0\), and the induction
closes. This includes the definite grade-zero source
columns. In particular all surviving rational terms of
the second test are in the single class of \(T\) modulo
the rational matrices of degree at least zero.

\section{Consecutive theta lifts and their coefficients}
\label{sec:consecutive-theta-lifts}

\sectionopening{In this section, we unfold consecutive theta integrals using the rational orbits of
Section~\ref{sec:adjacent-string-orbits}. The even-step coefficient formula
and the finite support determine the sum evaluated in
Section~\ref{sec:measured-theta-tensor}.}

\subsection{Unfolding the integral for consecutive lifts}
\label{sec:adjacent-unfolding}

\sectionopening{In this subsection, we unfold the adjacent theta integral by the orbit
computation of Section~\ref{sec:adjacent-string-orbits}. The Haar
measures on the original quotients determine the constant in the
resulting expression.}

Use the datum of Section~\ref{sec:adjacent-string-orbits}.
For \(A=\mathbb A_{F_0}\), give the two quotients
\[
   [R]=R(F_0)\backslash R(A),\qquad
   [G']=U(V')(F_0)\backslash U(V')(A)
\]
their inherited Haar measures.
Write \(\rho(w)\) for the Heisenberg translate on
\(\operatorname{Hom}_E(V,V')\), with
\(\rho(w)\rho(z)=\beta(w,z)\rho(w+z)\).
The theta functional \(\theta\) is invariant under
rational Heisenberg translations and under rational unitary
pairs in the Weil action \cite{WeilOperators,WeilSiegel}. For the splitting used here this invariance is proved in Section~\ref{sec:marked-rational-theta}.
Use the splitting characters of the two covectors.
The tame determinant ratio is trivial on rational
points and on the unipotent groups.

For \(D=0,a'\) let \(I_D\) be the space of strictly
positive-degree maps and \(\mathcal C_D\) the rational
maps modulo the rational maps of nonnegative degree.
Reversal of both indices exchanges the degrees \(d,-d\),
so \(I_D\) is isotropic and has as rational dual basis the
opposite coordinates with the inverse Gram entries.
The marked arrow test is Schwartz--Bruhat in rational
Schr\"odinger coordinates. At infinity the creation
polynomial of the joint harmonic acts on the
Gaussian vacuum.

At the finite places the vacuum is
fixed by a small open lattice of Heisenberg translations
and modulations. Translation invariance makes it locally
constant, and modulation invariance cuts the support to
the compact annihilator lattice. The inclusion test
is a finite sum of translates of that vacuum.
A fixed outer Weil translate preserves this class.
Use the same theta normalization in the two gradings.

For a Schwartz test \(f\) in this realization put
\[
 C_D(f;w)=\int_{I_D(F_0)\backslash I_D(A)}
                      \theta\bigl(\rho(z)\rho(w)f\bigr)\,dz ,
 \qquad \int dz=1 .
\]
For rational \(w\), commutation and invariance give the
integrand \(\beta(z,w)^2\theta(\rho(z)f)\).
Thus \(C_D(f;w)\) depends only on the class of \(w\) in
\(\mathcal C_D\). These are the Fourier coefficients
at the rational dual frequencies of \(z\mapsto
\theta(\rho(z)f)\), with the frequency sign specified
by the displayed integrand.

In particular
\[
                 \theta(f)=\sum_{w\in\mathcal C_D} C_D(f;w).
\]
The sum is absolute. In rational Schr\"odinger
coordinates extending the positive block and its dual basis, the \(I_D\) variable acts by a character on the
first Schr\"odinger coordinate. Orthogonality cuts the
theta sum to one such rational coordinate \(\xi\), leaving
the sum of the test over all rational coordinates in
the remaining Lagrangian. The sum of the coefficient
moduli is bounded by the sum of the modulus of the test
over the full rational Schr\"odinger lattice, times the
fixed modulus of the theta normalization.

The finite test
has compact support, so the relevant rational coordinates
lie in a fixed fractional ideal to a finite power.
Multiply an archimedean Schwartz supremum by
\(\sum_\lambda(1+\|\lambda\|)^{-a}\), with \(a\) greater
than the real dimension. This gives a bound uniform on any
bounded set of archimedean Schwartz tests and bounded
finite tests in a fixed finite-dimensional space of
compactly supported tests.

For \(z_0\in I_D(A)\), translation by \(z_0\) fixes
the averaged theta functional. Hence
\begin{equation}
 C_D(f;w)=\beta(w+z_0,w)C_D(f;w+z_0).
 \label{eq:adjacent-positive-shift}
\end{equation}
For a source rational Bessel element \(\gamma\) and
a rational target element \(\delta\) preserving the
\(D\)-filtration, covariance gives
\begin{equation}
 C_D(\omega(\gamma r,\delta h)\Phi;w)
       =C_D(\omega(r,h)\Phi;\delta^{-1}w\gamma).
 \label{eq:adjacent-rational-ct}
\end{equation}
This is rational theta invariance and change of variable
on the compact quotient of \(I_D\). The change preserves
Haar probability. The same covariance holds for adelic
\(u\in U_R\) with \(u-1\) strictly increasing the source
grade and \(\delta=1\), and for a strictly \(D\)-grade-raising
target unipotent. To see this, write \(W=\bigoplus_j W_j\)
for the decomposition of the Hom space by degree.
The form pairs \(W_j\) only with \(W_{-j}\). In particular
\(I_D=W_{>0}\) and \(I_D^\perp/I_D=W_0\).

Put \(E_D(F)=C_D(F;0)\). In partial Schr\"odinger
coordinates it is the residual rational theta functional
on the slice at zero. A distribution fixed by the
\(I_D(A)\)-modulations is supported at that transverse
coordinate, with no derivatives there. If it is also
fixed by rational Heisenberg translations in \(W_0\), the
uniqueness in Section~\ref{sec:marked-rational-theta}
makes it a multiple of \(E_D\).
Use the action of \(U(V)(A)\times U(V')(A)\) of
Section~\ref{sec:marked-rational-theta}. On its subgroup preserving
\(I_D\) and inducing the identity on \(I_D^\perp/I_D\), covariance
shows that \(E_D\circ\omega(g)\) has both invariances: the added
\(I_D(A)\)-component of a residual translation pairs trivially
with \(W_0\). Since this is a representation and \(E_D\ne0\),
\(E_D\circ\omega(g)=c(g)E_D\) for a character \(c\) of this subgroup.

Let \(D_b\) be the grade of the target coordinate \(b\) for \(D\).
On the source and target bases take the rational pair
\[
 d=\bigl(\operatorname{diag}(2^{a_i}),\operatorname{diag}(2^{D_b})\bigr).
\]
Opposite grades pair, so both diagonals are unitary. On the Hom entry
\((b,i)\), the pair acts by \(2^{D_b-a_i}\), hence fixes \(W_0\).
In each unitary factor separately let \(N_k\) consist of the elements
whose difference from the identity raises its own grades by at least
\(k\). Both factors' \(N_1\) preserve \(I_D\) and act trivially on
\(I_D^\perp/I_D\). For \(g\in N_k\), \(k\ge1\), set
\(h=\exp((2^k-1)^{-1}\log g)\). The series are finite and
\((\log g)^\dagger=-\log g\), so \(h\in N_k\) in that same factor.
Conjugation by its component of \(d\) multiplies each degree-\(k\)
entry by \(2^k\). Therefore \([d,h]\equiv g\pmod{N_{k+1}}\).
As \(c([d,h])=1\) and the filtration terminates, descending
induction gives \(c|_{N_1}=1\) in each factor. This applies to both
unipotent actions; their determinant characters are trivial. Moving \(\rho(w)\) through their Weil
operators now gives the claimed adelic covariance.

\subsubsection{Phase cancellation and rational orbits}\label{sec:paired-lifts-rational-orbits}

\sectionopening{In this subsection, we use Lemma~\ref{lem:adjacent-eichler-moment} to identify the terms that survive the phase average.}

Let \(W\) be continuous on \([R]\) with
\(W(ur)=\beta(Tu,T)W(r)\) for \(u-1\) of degree at least
two. By \eqref{eq:adjacent-positive-shift} the product
\(F_w(r,h)=W(r)C_D(\omega(r,h)\Phi;w)\) satisfies
\[
 F_w(ur,h)=\frac{\beta(Tu,T)}{\beta(wu,w)}F_w(r,h)
 \qquad\bigl(\deg_D(w(u-1))\ge1\bigr).
\]
For a class that fails \eqref{eq:adjacent-phase-test},
unfold its rational source orbit. If \(\Gamma_w\) is
its stabilizer, the orbit sum over \([R]\) is the
single integral over \(\Gamma_w\backslash R(A)\), with
quotient measures from counting measure. The sum is
absolutely integrable for each \(h\). Indeed \(R\) is the
semidirect product of its definite unitary Levi and
unipotent radical, so \([R]\) is compact. For each
\(r\) choose a rational left translate into a fixed
compact cover. Equation~\eqref{eq:adjacent-rational-ct}
permutes the classes, and the Schwartz bound applies
to the compact family of translated tests.

Write \(F(ur)=c_1F(r)\) on the stabilizer quotient,
where \(|c_1|=1\) and \(c_1\ne1\). If \(F\) is nonzero,
its covariance under the group generated by \(\Gamma_w\)
and \(u\) extends to the closure \(L\). Indeed evaluation
at one point where \(F\) is nonzero makes the character
continuous and then the identity extends at every point.
Choose a nonnegative cutoff \(b\) on \(R(A)\) with
\(\int_L b(s^{-1}x)\,ds=1\); such cutoffs exist for the
proper action of a closed subgroup by translation.

Using left Haar on \(L\) and counting measure on
\(\Gamma_w\), quotient integration and Fubini give
\[
 \int_{\Gamma_w\backslash R(A)}F
 =\int_{R(A)} b(x)\int_{\Gamma_w\backslash L}F(sx)\,ds\,dx .
\]
This formula follows by inserting the cutoff integral
and setting \(x=s^{-1}r\), first for \(|F|\).
Right translation by \(u\) on the inner quotient
commutes with the left \(\Gamma_w\)-action and scales
its measure by the positive Haar modular factor. Its absolutely
convergent integral is multiplied both by that positive
factor and by \(c_1\). Thus the inner integral is zero
almost everywhere, and the stabilizer integral vanishes.

For \(D=0\), the first phase test and the rational
orbit calculation show that only the translates of
the classes agreeing with \(T\) on positive columns
contribute. Agreement is a condition on entries with
\(a_i>\max(0,a'_b)\), so it is well defined in both
quotients. For a matrix \(v:V'\to V\), put
\(y_{ib}=v_{ib}\mathbf 1_{a_i>\max(0,a'_b)}\).
The sum of the agreeing terms, for either grading, is
\begin{equation}
 \sum_{w\ {\rm agreeing}} C_D(f;w)=
 \int_{\operatorname{Hom}(V',V)(F_0)\backslash
                  \operatorname{Hom}(V',V)(A)}
 \frac{\theta(\rho(y^\dagger)f)}
      {\psi_E(j_{\rm W}\operatorname{tr}(yT))}\,dv ,
 \qquad \int dv=1 .
 \label{eq:adjacent-common-projection}
\end{equation}
Adjunction reverses the two indices, so
\(y^\dagger\in I_D(A)\). The Heisenberg relation and invariance
of the average under \(I_D(A)\) give
\[
 C_D(\rho(y^\dagger)f;w)
  =\beta(w,y^\dagger)^2 C_D(f;w)
  =\psi_E(j_{\rm W}\operatorname{tr}(yw)) C_D(f;w).
\]
Division by the character at \(T\) leaves the character of
\(\operatorname{tr}(y(w-T))\). Its mean is one exactly when
\((w-T)_{bi}=0\) for every \(a_i>\max(0,a'_b)\), and zero
otherwise. This proves \eqref{eq:adjacent-common-projection}
in either grading. The character identity and \(\int dv=1\) give
\[
 \int\sum_{w\in\mathcal C_D}|C_D(\rho(y^\dagger)f;w)|\,dv
       =\sum_{w\in\mathcal C_D}|C_D(f;w)|<\infty .
\]
Thus we may integrate the Fourier series termwise after taking
the \(I_D\)-average in each coefficient.

Evaluate this sum again at \(D=a'\). The rational
Bessel group preserves agreement and fixes the class
of \(T\) in \(\mathcal C_{a'}\). On nonzero graded
pieces it fixes the string coordinates by the positive
flag and its dual, and on the grade-zero piece it fixes
the central string coordinate. The definite grade-zero
part is killed by \(T\). Thus \(T(\gamma-1)\) has degree
at least zero. Likewise \((\delta-1)T\) has degree at
least zero for \(\delta\in R'(F_0)\), since \(T\) has
no component in the definite target block.
The second phase test and orbit cancellation leave
only the class of \(T\). By
\eqref{eq:adjacent-agreement-stabilizer}, the translated
agreeing sets for \(D=0\) are indexed by the cosets
\(\delta R'(F_0)\) in \(U(V')(F_0)\). Their integrals
are obtained from the original agreeing set by replacing
\(h\) with \(\delta^{-1}h\) in
\eqref{eq:adjacent-rational-ct}. We obtain
\begin{equation}
 \int_{[R]}W(r)\theta(\omega(r,h)\Phi)\,dr
  =\sum_{\delta\in R'(F_0)\backslash U(V')(F_0)} I(\delta h),
 \qquad
 I(h)=\int_{[R]}W(r)C_{a'}(\omega(r,h)\Phi;T)\,dr .
 \label{eq:adjacent-unfolded-sum}
\end{equation}
The invariance of the class of \(T\) gives left
\(R'(F_0)\)-invariance of \(I\).

The last single step starts with \(s=0\). Both gradings are zero,
so \(T=0\), \(I_D=0\), \(\mathcal C_D=\{0\}\),
\(R=U(V)\) and \(R'=U(V')\). Thus \(C_D(f;0)=\theta(f)\)
and the sum in \eqref{eq:adjacent-unfolded-sum} has one term.
Pairing it with the terminal test is ordinary integration on the
two definite quotients, with their original Haar measures.

\subsubsection{Absolute convergence and unfolding}\label{sec:paired-lifts-absolute}

\sectionopening{In this subsection, we bound the sum over the orbits of Section~\ref{sec:paired-lifts-rational-orbits} before unfolding.}

For integration over \([G']\), measure each rational vector
in the moved finite lattice in the signed real coordinates
\(v_\tau\), in which the Hermitian matrix \(J_\tau\) satisfies
\(J_\tau^*=J_\tau=J_\tau^{-1}\). Use the length
\(\max_\tau\|v_\tau\|_2\), write \(\lambda_1(h)\) for the least
length of a nonzero lattice vector, and put
\(H(h)=\max(1,\lambda_1(h)^{-1})\). The covolume is fixed,
since a unitary determinant has adelic absolute norm
one. If \(H(h)\le2\), Minkowski's successive minima
bound gives a bounded rational basis in the adelic
coordinates.

Use a full set of bounded independent
\(\mathbb Z\)-lattice vectors and take an \(E\)-basis
among them. Its finite coordinates are integral in
the chosen basis. The rational Gram matrices of these
bases lie in a compact adelic set and therefore take
finitely many values. Fix a rational basis for each
Gram matrix. The map from the moving basis to that
fixed one is a rational isometry. The change of basis
puts the inverses of the resulting translates in a
compact set of adelic matrices, and thus the translates
themselves in a compact set of the unitary group. Here
inversion on the latter uses the fixed Hermitian form.

If \(H(h)>2\), the lattice vectors of length below \(1\)
span a totally isotropic space at each real place.
Their pairings are finite-integral, and at each infinite
place \(\lvert v_\tau^*J_\tau w_\tau\rvert
\le\|v_\tau\|_2\|w_\tau\|_2<1\).
The absolute norm of a nonzero algebraic integer is at least one,
so all these pairings vanish. Use the sign matrix of the real
Hermitian form to take the Euclidean orthogonal opposite
of this isotropic space. Dilate the isotropic space
by \(2\) and its opposite by \(1/2\), and fix the joint
orthogonal complement. This is unitary and both it
and its inverse have operator norm at most \(2\).
The short lengths double. Every other length decreases
by at most a factor of two. The resulting height is
at most \(\max(2,H(h)/2)\). Repetition gives
\(\delta h=z x\), with \(\delta\) rational,
\(z\) in a fixed compact set and \(x\) purely real
with \(\|x_\tau\|\le H(h)\). The dilation count is at
most \(\lfloor\log_2 H(h)\rfloor\).

In the real Schr\"odinger model use the \(L^2\)-norms
of monomials in coordinate multiplication and
differentiation operators. By Heisenberg covariance,
conjugation by the Weil operator sends the linear
operators to linear combinations with coefficients
of the symplectic matrix or its inverse. By
\(L^2\)-unitarity, these norms of the translate of
the test are bounded by the corresponding norms
of the original test times a polynomial in the
matrix and inverse norms.

Sobolev embedding bounds
the weighted suprema above by finitely many such
\(L^2\)-norms. The symplectic action is
\(w\mapsto hwr^{-1}\). Its matrix and inverse are
polynomially bounded on the reduced representatives
with \(r\) in a compact set. At the finite places the
translates of the test over a compact set lie in a
finite set by smoothness of the Weil action. Therefore
\[
          \sum_{w\in\mathcal C_0}|F_w(r,h)|\le C H(h)^B
\]
where \(B\) depends on the fixed spaces and test \(\Phi\), and \(C\)
also includes \(\sup_{[R]}|W|<\infty\), since \([R]\) is compact.
Indeed at \(D=0\)
every rational target isometry preserves the filtration. Equation
\eqref{eq:adjacent-rational-ct} therefore permutes all frequencies
under either rational reduction used in this estimate.

For any continuous automorphic \(y\) with
\(\sup_h H(h)^B|y(h)|<\infty\) for all \(B\), the
product majorant is bounded on \([R]\times[G']\).
Each \(I(\delta h)\) is the integral of the sum over its
own agreeing set at \(D=0\), by
\eqref{eq:adjacent-common-projection} and the second orbit
cancellation. The distinct sets are disjoint, whence
\[
 \sum_{\delta}|I(\delta h)y(h)|
 \le |y(h)|\int_{[R]}\sum_{w\in\mathcal C_0}|F_w(r,h)|\,dr
 \le C\operatorname{vol}[R] H(h)^B |y(h)|.
\]
Both quotients have finite volume. Fubini and quotient integration give
\begin{proposition}[Unfolding consecutive lifts]\label{prop:adjacent-paired-unfolding}
For these data let \(W\) be continuous on \([R]\), with
\(W(ur)=\beta(Tu,T)W(r)\) for \(\deg(u-1)\ge2\). Let \(y\) be
continuous on \([G']\) and satisfy
\(\sup_h H(h)^B|y(h)|<\infty\) for every \(B>0\).
The two integrals below converge absolutely and unfolding with the
inherited target measure gives
\begin{equation}
 \int_{[R]} W(r)\int_{[G']}
        \theta(\omega(r,h)\Phi)y(h)\,dh\,dr
   =\int_{R'(F_0)\backslash U(V')(A)} I(h)y(h)\,dh .
 \label{eq:adjacent-paired-unfolding}
\end{equation}
The quotient measure on the right uses counting measure on the rational
subgroup, and the unfolding has scalar one.
\end{proposition}

\subsubsection{Rapid decay of the projected tests}\label{sec:paired-lifts-projected-tests}

\sectionopening{In this subsection, we verify the decay hypothesis of Proposition~\ref{prop:adjacent-paired-unfolding} for the projected test.}

For the target test coming from an integrable discrete
series projector, rapid decay follows as follows.
Let \(y\) be any bounded finite-level form reproduced
by the coefficient projector of the prescribed
integrable real discrete series. For the target tests in the lower
chain, Section~\ref{sec:even-stage-coefficients} verifies these
hypotheses for the conjugate projector by induction from the definite
endpoint. Write the reproduction identity as
\(y=R(e)y\), where \(e=d_\pi\overline{\langle
v_0,\pi(\cdot)v_0\rangle}\) is the convolution
projector for a unit \(K_\infty\)-finite vector \(v_0\)
of the specified integrable discrete series \(\pi\).

Take the inner product linear in the second variable.
For \(v\) in the Harish-Chandra module of \(\pi\), the map
\[
             v\longmapsto
 d_\pi\int y(hx)\langle\pi(x)v_0,v\rangle\,dx
\]
takes \(v_0\) to \(y\). Denote it by \(T\). On \(K_\infty\) a change
of integration variable gives \(R(k)Tv=T\pi(k)v\);
differentiation of the coefficients in \(L^1\) gives
\(dR(X)Tv=T\,d\pi(X)v\) \cite[Lemma~5-5(i), (iii), (v)]{MuicIntegrable}.
The semisimple result applies on the derived real group, with the
compact center acting by a character.
Each \(Tv\) is bounded, as \(y\) is bounded and the coefficient
is integrable. The quotient has finite volume, so \(Tv\in L^2\).

If \(y\ne0\), the pullback \(\langle Tv,Tw\rangle_{L^2}\)
is a nonzero invariant Hermitian form on the irreducible
Harish-Chandra module of \(\pi\). On each finite-dimensional
\(K_\infty\)-isotypic subspace it is represented, in the Hilbert
inner product of \(\pi\), by a positive semidefinite operator.
Their direct sum intertwines the Lie algebra by infinitesimal
invariance and intertwines \(K_\infty\). Schur's lemma therefore
gives \(\|Tv\|_2^2=c\|v\|_\pi^2\) for one \(c>0\).
Thus \(T\) extends to the Hilbert completion. For a real Lie
algebra element \(X\) and a \(K_\infty\)-finite vector \(v\),
\[
 dR(X)^nTv=T\,d\pi(X)^nv\qquad(n\ge0).
\]
The analytic-vector series for \(v\) converges in norm for small
\(|t|\); the norm identity gives the same convergence for \(Tv\).
Their sums give \(R(\exp tX)Tv=T\pi(\exp tX)v\).
By density and generation by the identity component and
\(K_\infty\), the extension is equivariant. Its closed image
is a discrete-series summand.

At fixed finite level the space has finitely many
arithmetic real quotient components \cite[Theorem~5.1]{BorelAdele}.
On each component write \(G_\infty=Z_cG_\infty^1\), where \(Z_c\)
is the compact scalar torus and \(G_\infty^1\) the product of the
special unitary groups. The determinant of each element of its
arithmetic subgroup \(\Gamma\) is an integral unit of absolute value
one at every embedding, hence a root of unity. Thus
\(\Gamma^1=\Gamma\cap G_\infty^1\) has finite index in \(\Gamma\).
Lift to \(\Gamma^1\backslash G_\infty\). The centre acts by a unitary
character, so integration over \(Z_c\) shows that restriction to
\(\Gamma^1\backslash G_\infty^1\) preserves the squared norm up to a
fixed positive scalar. Here the product map has finite central kernel.
The restriction of \(\pi\) is irreducible because \(Z_c\) acts by
scalars, and remains square integrable by the same central integration.

On each nonzero component, restriction of scalars gives the
semisimple group over \(\mathbb Q\) and its arithmetic subgroup.
It can be represented over \(\mathbb Q\) using the finite-level
lattice, whose stabilizer contains \(\Gamma^1\) with finite index.
The intertwining identity shows that every right derivative of
\(Tv\) is another bounded coefficient integral. Together with
compact finiteness and the infinitesimal character, this puts the
restricted functions in Wallach's automorphic function space.
Theorem~4.3 therefore puts this tempered summand in the cuspidal
spectrum \cite{WallachConstant}. Each rational parabolic of the
unitary group has the same unipotent radical \(N\) as its intersection
with the derived group, and \(\Gamma\cap N=\Gamma^1\cap N\).
To recover the adelic constant term at a finite representative \(h_f\)
of level \(J\), put \(J_N=N(A_f)\cap h_fJh_f^{-1}\).
In characteristic zero, exponential coordinates and additive
approximation make \(N(F_0)\) dense in \(N(A_f)\). Hence
\[
 N(A_f)=N(F_0)J_N,\qquad
 N(F_0)\backslash N(A)/J_N
 \simeq (N(F_0)\cap J_N)\backslash N_\infty .
\]
Integration with quotient probability gives exactly the real constant
term on this component, which is zero. The smooth vector
\(T(v_0)\) in this cuspidal embedding satisfies the hypotheses of
\cite[Theorem~2.24]{MillerSchmidDecay}. Its value on each of the
finitely many Siegel sets is \(O_A(\|g\|^{-A})\) for every \(A>0\).
Central translates have the same absolute value.

The finite
lattice is fixed on each real component, so
\(H(h)\ll 1+\|h_\infty\|\) there. Indeed the original
nonzero lattice vectors have a fixed positive minimum
and the inverse real action decreases lengths by at
most \(\|h_\infty\|\). This proves the required decay
in \(H(h)\) for the projected tests.

\subsection{Two successive Bessel integrals}
\label{sec:double-string-unfolding}

\sectionopening{In this subsection, we combine two copies of the unfolding in
Section~\ref{sec:adjacent-unfolding}. The middle Hermitian space then
appears in a single theta integral, and its constant term gives the
paired operator needed in Section~\ref{sec:even-stage-coefficients}.}

Take three lower spaces \(Y,Y',Y''\) with the same marked
\(c,N\), odd initial string length \(s\), and remaining
lengths \(s-1,\max(0,s-2)\). Write \(T,T'\) for the
two string maps and let
\[
 S=(T^\dagger,T')^{\mathsf T}:V'\longrightarrow V^-\oplus V'',
\]
where \(V^-\) has form \(-h\). For an interior pair,
adjunction in the antidiagonal forms gives
\[
 TT^\dagger e'_i
       = t_{s-2-i}t_{i+1}(g'_i/g_{i+1})e'_{i+1}
\]
before the last coordinate. This is the middle shift,
with coefficient \(c\) except at grade one, where it is
\(-Nc^2\). Thus \(TT^\dagger=T'^\dagger T'\), and
\(S^\dagger S=-TT^\dagger+T'^\dagger T'=0\).
The same adjoint computation for even \(s\) gives the
odd target shift, with \(-Nc\) at grade zero. At \(s=1\)
the maps are zero.

Let \(u\in U_{R'}(\mathbb A_{F_0})\) satisfy
\(\deg(u-1)\ge2\). Target covariance replaces \(T\)
by \(u^{-1}T\), and \((u^{-1}-1)T\) has degree at least
one. Equation~\eqref{eq:adjacent-positive-shift} and
\(u^\dagger=u^{-1}\) give
\[
 \begin{aligned}
 I(uh)&=\beta(T,u^{-1}T)I(h),\\
 \beta(T,u^{-1}T)
 &=\psi_E\bigl((j_{\rm W}/2)\operatorname{tr}(TT^\dagger u)\bigr)
   =\beta(T'u,T'),
 \end{aligned}
\]
since \(TT^\dagger=T'^\dagger T'\).
This gives the middle Bessel character on the subgroup
of degree at least two. Section~\ref{sec:two-bessel-constant-terms}
computes the contribution of the degree-one entries.
Continuity follows from the compact \([R]\) integral
and the local Schwartz bounds. We may therefore use
the resulting \(I\) on the next Bessel group.

The adjoint identifies the symplectic spaces
\(\operatorname{Hom}(V,V')\) and
\(\operatorname{Hom}(V',V^-)\). The Hermitian trace
on the latter is the negative conjugate of the trace
pairing on the former, which preserves the alternating
form with \(j_{\rm W}\). Use the corresponding linear
oscillator transport and tensor it with the second datum.
Write \(\mathcal B(f,f')\) for the joined datum. This
intertwines the Heisenberg translations by \(w\) and
\(w^\dagger\).

For the opposite finite basis, multiply
the original basis by the conjugate of
\(\eta\alpha_{\rm W}/\bar\alpha_{\rm W}\), where
\(\eta\in\widehat{\mathcal O}_E^\times\) has norm \(-1\).
Such a unit exists at every finite place since \(E/F_0\)
is unramified or split there. Put
\(\lambda=\eta\alpha_{\rm W}/\bar\alpha_{\rm W}\)
and write \(A^*=\bar A^{\mathsf T}\) in the finite coordinates.
The pullback on the finite component of an adelic coordinate uses
\(A\mapsto\lambda A^*\); its inverse is \(A\mapsto-\lambda A^*\)
since \(\lambda\bar\lambda=-1\).
In the finite Schr\"odinger test the coordinate is \(A=\alpha_{\rm W}Y\).
Thus \(\lambda(\alpha_{\rm W}Y)^*=\alpha_{\rm W}\eta Y^*\),
and the test on the conjugate places is \(Y\mapsto\Phi(\eta Y^*)\).

For clarity, let \(e_\Lambda\) denote the finite vacuum semicharacter
and \(T_\Lambda(Y)=e_\Lambda(Y)\rho(0,\alpha_{\rm W}Y)\)
the corresponding finite translation in these coordinates.
For two blocks \(A,B\), the norm is additive, and
\(\eta\bar\eta=-1\) gives
\(e_\Lambda(\eta A^*)=e_\Lambda(A)^{-1}\).
Consequently
\[
 T_\Lambda\!\binom{A}{B}\mathcal B(f,f')
   = e_\Lambda(A)^2\,
      \mathcal B\bigl(T_\Lambda(\eta A^*)f,T_\Lambda(B)f'\bigr).
\]
The constant terms below use the adelic translation \(\rho\)
of Section~\ref{sec:adjacent-unfolding}.

In rational coordinates the
forward map is ordinary adjunction.
Transporting a rational Schr\"odinger polarization by
this symplectic map gives the same sum over the rational
Lagrangian. The two theta normalizations therefore
satisfy
\[
 \theta\bigl(\mathcal B(f,f')\bigr)
          = z_\theta\,\theta(f)\theta(f'),\qquad z_\theta\ne0 .
\]
The scalar is fixed by the marked models and is
independent of the two tests.

\subsubsection{The constant terms in the joined block}
\label{sec:two-bessel-constant-terms}

\sectionopening{In this subsection, we group the constant terms before the lower-lift comparison of Section~\ref{sec:seesaw-normalization}.}

Let \(Z_1\) be the zero term along the joined
positive-degree block. The zero term along an isotropic
space \(K\), at a vector in the residual space, is the
theta functional after translating by that vector and
averaging over \(K(F_0)\backslash K(A)\) with probability
measure. The map \((w,w')\mapsto(w^\dagger,w')\) takes
the two positive blocks to the joined block, since
adjunction reverses both grades. It is a rational
bijection and pushes product probability to probability.
Consequently
\begin{equation}
 C_{a'}(f;w) C_{a''}(f';w')
  =z_\theta^{-1}
      \bigl[Z_1\rho((w^\dagger,w'))\mathcal B(f,f')\bigr](0).
 \label{eq:double-constant-term}
\end{equation}

For an element \(n\) of the middle unipotent radical,
the two frequencies in
\eqref{eq:double-constant-term} become \(n^{-1}T,T'n\)
by covariance, so the joined frequency is \(Sn\).
Here \((n^{-1}T)^\dagger=T^\dagger n\). The
Heisenberg multiplication rule has phase
\[
 \beta(S(n-1),S)=
 \psi_E\bigl((j_{\rm W}/2)\operatorname{tr}(S^\dagger S(n-1))\bigr)=1 .
\]
Hence \(\rho(Sn)=\rho(S(n-1))\rho(S)\).
The map \(S(n-1)\) has nonnegative degree. If \(s>1\),
the outer strings have even grades and the middle
string has odd grades. The grade-zero part of Hom
is thus the maps from \(X'\) to the outer grade-zero
space. The two outer middle vectors \(z,z'\) have
norms \(N,-N\) in the joined target. They form the
hyperbolic plane with basis \((z-z')/(2N),z+z'\).
The grade-one middle vector \(e_+\) has
\(Se_+=c(z+z')\): the first coefficient is the adjoint
coefficient \((-Nc)/(-N)\) and the second is \(c\).
It follows that the degree-zero part of \(S(n-1)\)
is \((z+z')b(n)\), with \(b(n)_i=c(n-1)_{+,i}\)
for \(i\in X'\). Its positive part is orthogonal
to the degree-zero part and is absorbed by \(Z_1\).
The product is \(z_\theta^{-1}\) times the value
of \(Z_1\rho(S)\mathcal B(f,f')\) at \((z+z')b(n)\).

The map \(b\) is additive on the middle unipotent,
since the product of two positive-degree differences
has degree at least two. It is onto over \(F_0\) and
over \(A\). To prescribe \(b_i\), take \(x=e_+\),
\(v=\sum_i c^{-1}\bar b_i e_i\) in \(X'\), and
\(L=x h'(v,\cdot)-v h'(x,\cdot)\).
The unitary \(1+L+L^2/2\) is strictly grade-raising
off the identity and has this covector. Denote it by \(u(t)\)
when the prescribed covector is \(t\).
If \(dn\) is invariant probability on the rational quotient
of the middle unipotent, then \(b(nu(t))=b(n)+t\) and right
translation by \(u(t)\) preserves \(dn\). Thus \(b_*dn\)
is translation-invariant probability on the covectors modulo
rational covectors. Its average gives a
second zero term \(Z_2\) along \(z+z'\). The two slices
compose to \(\mathcal Z=Z_2 Z_1\), with Haar probability
on the direct sum of the isotropic directions.

For \(s=1\) the two string maps vanish, all three gradings are
zero and there is no plane to remove. The vector \(z/\pi_N\) has
norm \(N/(\pi_N\bar\pi_N)=1\) in \(V^-\). It gives the last
rational coordinate of \(X''\), whose other coordinates are the
definite part of \(Y''\). Thus \(\widehat k=\operatorname{diag}(k,1)\),
and both zero-term operators are the identity in these coordinates.
Section~\ref{sec:marked-neighbor} computes the image of the original
finite lattice in this basis at the conjugate places above \(N\).
In the interior \(\widehat k=k\).

For the determinant factors, write \(\upsilon_1\) for
the splitting character on norm-one ideles.
On the isotropic block of a parabolic Weil action let
\(A_0\) be its matrix. The scalar of the zero slice,
relative to the action on the residual space, is
\(\upsilon(\det A_0)^{-1}|\det A_0|^{1/2}\).
The modulus is the square root of the Jacobian in
the dual coordinates \(A_0^\dagger x\).
For the phase, use an adapted Gaussian and finite
lattice vacuum.

In the real basis with prescribed signs, the negative
block of the hyperbolic Levi has matrix
\((A_0^{-\dagger}+A_0)/2\). Its conjugate determinant
times \(\det A_0\) is the positive determinant of
\((1+A_0^\dagger A_0)/2\).
At a finite place put \(L=\mathcal O_E^{\dim A_0}\)
in the corresponding local coordinates. The multiplier
for an invertible \(g\) is
\(\chi_f(\det B)\), where \(BL=L\cap g^{-1}L\) and
\(\chi_f=\upsilon_f|\cdot|^{-1/2}\).
For the hyperbolic pair \(A_0^{-\dagger},A_0\) this
has multiplier
\(\overline{\chi_f(\det A_0)}|\Delta_f(A_0)|^2\).

Indeed \(A_0\) carries \(L\cap A_0^{-1}L\) to
\(L\cap A_0 L\), so inversion multiplies \(\Delta_f\)
by \(\chi_f(\det A_0)\). Transposition leaves the
intersection determinant ideal unchanged, by elementary
divisors, and conjugation conjugates \(\Delta_f\).
Thus the hyperbolic multiplier has phase
\(\upsilon(\det A_0)^{-1}\).
The Gaussian overlap and the overlap of the finite
zero slices are positive in the adapted coordinates.
The phase of the scalar is therefore the phase of
this multiplier.

The parabolic radical has trivial
scalar: it acts on the zero slice by a scalar by
Heisenberg covariance and every element of that
radical is a commutator with an isotropic dilation
on its two successive positive-grade quotients.
Equivalently, in the canonical Schr\"odinger
splitting the terms of its phase vanish at the zero
coordinate. This also gives the unipotent covariance
used in Section~\ref{sec:adjacent-unfolding}.

The marked arrow of parameter \(a\) multiplies the
raw action of \((g,h)\) by
\[
 \frac{a(\det h)}{a(\det g)}\,
 \upsilon_1(\det h)^{\lfloor n/2\rfloor}
 \upsilon_1(\det g)^{-\lfloor n'/2\rfloor},
\]
where \(n,n'\) are the ambient ranks.
The adjoint transport on the first arrow contributes
\(\upsilon_1(\det g)^{n'}\upsilon_1(\det h)^{-n}\).
Indeed, under the transpose of the inverse matrix
of the action on Hom, the opposite sign interchanges
the real positive and negative blocks.

Put \(D(w)=hwg^{-1}\) on the first Hom space.
For its signed real realization at \(v\), write
\(\Delta_{\epsilon_v}(D_v)=\overline{\det\big((D_v)_{--}\big)}\).
Jacobi's complementary minor identity and \(|\det D_v|=1\) give
\[
 \Delta_{-\epsilon_v}(D_v^{-1})
   =\overline{\det\big((D_v^{-1})_{++}\big)}
   =(\det D_v)\Delta_{\epsilon_v}(D_v).
\]
At the finite places \(D_f(L\cap D_f^{-1}L)=L\cap D_f L\).
Since \(|\det D_f|_f=1\), this gives
\[
    \Delta_f(D_f^{-1})=\upsilon_f(\det D_f)\Delta_f(D_f).
\]
Transposition and reordering the two matrix indices preserve these
principal minors and finite elementary divisors. Multiplying over
all places, the original multiplier divided by the opposed multiplier
is \(\upsilon_1(\det D)^{-1}\), where
\(\det D=(\det h)^n(\det g)^{-n'}\).
The exponents on the three determinants in the
joined action are consequently
\[
   (\lceil n'/2\rceil,\
          -\lceil n/2\rceil-\lfloor n''/2\rfloor,\
                     \lfloor n'/2\rfloor).
\]
The factors \(a(\det h)/a(\det g)\) and
\(b(\det k)/b(\det h)\) are retained.

Let \(d_0=(s-1)/2\), let \(p_0\) count the positive
outer grades, and let \(q_0\) be one in the interior
and zero at \(s=1\). On the positive Hom block the
outer determinant occurs once per negative middle
coordinate and the middle inverse determinant once
per positive outer coordinate. Both determinants have
norm one. The first slice changes the exponents by
\((-d_0,p_0,-d_0)\). The plane slice changes them by
\((0,q_0,0)\): the plane is fixed and the column
action is \(h^{-1}\). If \(x,x',x''\) are the final
ranks, then
\[
 n'=x'+2d_0,\qquad n+n''=x+x''+2p_0+2q_0 .
\]
Here \(n''=n+2t\), so \(n+n''\) and hence \(x+x''\) are even.
Since the determinant of
\(\widehat k\) equals that of \(k\), substitution
gives the exponents for the definite ranks
\(x,x',x''\). The joined motions of the definite
groups commute with \(\rho(S)\), since they fix
all the string maps. Thus \(\mathcal Z\) carries
the ambient action to the joined definite action.

\subsubsection{The two quotient volumes}
\label{sec:two-bessel-quotient-volumes}

\sectionopening{In this subsection, we compare the quotient measures after the preceding unfolding with the normalization of Section~\ref{sec:period-quotient-measure}.}

Write \(\kappa_R=\operatorname{vol}[R]/
\operatorname{vol}[U(X)]\) and similarly \(\kappa_{R'}\).
The Levi acts on the unipotent radical with modulus
one, since a determinant of its action is a rational
character of a unitary group. Disintegrating the
original quotient Haar therefore gives the Levi
quotient Haar times this constant and Haar probability
on each unipotent fibre. For odd \(s\), the source
unipotent acts with degree at least two. Its phase in
the first constant term cancels the character of
\(W\) by \eqref{eq:adjacent-positive-shift}.
The middle mean then gives \(Z_2\) by the
surjectivity of \(b\).

Let \(\omega^{\rm def}_{a,b}\)
be the joined action on the two definite arrows,
and \(\iota_X,\iota_{X''_0}\) the original definite
group embeddings on the two outer covectors.
The integral on the two Bessel groups, of \(W\)
times the product of the two string-map constant
terms uses the same middle point in both kernels. Write
\[
 D_f(r,r')=C_{a'}(\omega_a(r,r')f;T),\qquad
 D_{f'}(r',h)=C_{a''}(\omega_b(r',h)f';T'),
\]
where the two actions include their rank twists. For continuous
\(W\) on \([R]\) with the prescribed unipotent character,
\begin{equation}
\begin{aligned}
 &\int_{[R']}\!\int_{[R]}W(r)D_f(r,r')
             D_{f'}(r',\iota_{X''_0}(k))\,dr\,dr'\\
 &\quad=\frac{\kappa_R\kappa_{R'}}{z_\theta}
 \int_{[U(X)]}\!\!\int_{[U(X')]}
  W(\iota_X(g))\,
  \theta_{\rm def}\!\left(
     \omega^{\rm def}_{a,b}(g,h,\widehat k)
            \mathcal Z\rho(S)\mathcal B(f,f')\right)\,dh\,dg .
\end{aligned}
 \label{eq:double-unfolded-integral}
\end{equation}
The integrands descend continuously to the compact
Bessel quotients. This justifies the order of the means.
At the endpoint the quotient of the last covector is its
full definite quotient. The coefficient on it is
evaluated at \(\operatorname{diag}(k,1)\) with the
branching normalization of Section~\ref{sec:upper-chain-size}.
The two quotient-mass constants in
\eqref{eq:double-unfolded-integral} are for the
original Haar measures.

\subsection{The coefficients after an even number of steps}
\label{sec:even-stage-coefficients}

\sectionopening{In this subsection, we iterate the paired identity of
Section~\ref{sec:double-string-unfolding}. We keep the source indices
and identify the real coefficients after each pair of theta operators.}

Write \(R_j\) for the Bessel group of \(Y_j\),
\(J_{\xi,j}\) for the principal kernel at the
chosen level and twist places, and
\(A_{\xi,j}=[K_j^\circ:J_{\xi,j}]\) for its index
in the standard compact. Put \(G_j=U(Y_j)\) and write
\(K_{\xi,j}(g,h)=\theta(\omega_{\xi,j}(g,h)\Phi_{\xi,j})\)
for the kernel with the given level test, rank twists and splitting character.
For a source form \(f\) and a test \(z\) of the conjugate target type, the
two operators for the bilinear pairing are
\[
 \begin{aligned}
 (L_{\xi,j}f)(h)&=A_{\xi,j}\int_{[G_j]}K_{\xi,j}(g,h)f(g)\,dg,\\
 (L_{\xi,j}^{\,\mathrm t}z)(g)&=A_{\xi,j}\int_{[G_{j+1}]}
                                  K_{\xi,j}(g,h)z(h)\,dh .
 \end{aligned}
\]
Thus \(\int_{[G_{j+1}]} zL_{\xi,j}f
=\int_{[G_j]}(L_{\xi,j}^{\,\mathrm t}z)f\).
Indeed the compact finite translates give finitely many Schwartz tests.
On reduced representatives the real symplectic matrix for
\(w\mapsto hwg^{-1}\) and its inverse are bounded by powers of the
product of the two heights. The Schwartz seminorm estimate of
Section~\ref{sec:paired-lifts-absolute} gives
\(\lvert K_{\xi,j}(g,h)\rvert\ll H_j(g)^C H_{j+1}(h)^C\)
for the fixed test. The rapid decay of \(f,z\) and finite quotient
volumes make the double integral absolute, so Fubini applies.
In either variable the principal
kernel fixes the lattice-inclusion test and
the determinant character. In the last covector,
an integral element with block-upper-triangular
reduction at the twist and identity at the chosen
level places has leading blocks that lift to the
preceding covectors. The inclusions intertwine those
blocks in the residues. The successive
determinant ratios are the tame characters
on the added diagonal blocks. The initial
block fixes the source vector, which has maximal
level at the twist places. This proves the
terminal finite character.

In the lower grid the added positive blocks
of length \(t=5r\) are centered at \(-w_i\)
and have entries \(-w_i+(t-1)/2-b\) for
\(0\le b<t\). The common half shift at odd
stages leaves all gaps unchanged. The base
tails lie midway between consecutive centers.
Only base entries carry negative sign. Thus
opposite signs have gaps at least
\(\Delta/2-t>500(r+mt)^3\) for large \(x\).
Let \(e_j\) denote the normalized discrete-series coefficient on
\(U(Y_j)_\infty\), with \(R(e)f(g)=\int e(k)f(gk)\,dk\).
Write \(e^\vee(k)=e(k^{-1})=\overline{e(k)}\).
The pair \((Y_j,Y_{j+1})\), \(0\le j<m\), is the horizontal
step in grid \(z=0\) with zero offset, no up blocks and \(j\)
previous down blocks. Its ranks are \(r+jt,r+(j+1)t\);
writing \(c\) for the new centre, its positive block has doubled
entries \(2c+t-1-2b\), \(0\le b<t\). The common odd-stage shift cancels
after the opposite determinant exponent is subtracted. Thus the
signed parameter and joint-harmonic calculation of
Section~\ref{sec:four-unitary-real-projections} applies to this step
and, with conjugate types interchanged, to its transpose.

For clarity, take either orientation, with incoming and outgoing
coefficients \((e,e')=(e_j,e_{j+1})\) or
\((\bar e_{j+1},\bar e_j)\). Write \(P\) for its real harmonic and
\(L_P\) for the integral in the incoming variable with the given
finite test. In the real oscillator put
\[
 p_{\rm in}=\int e^\vee(k)\,\omega(k,1)\,dk,\qquad
 p_{\rm out}=\int e'(k)\,\omega(1,k)\,dk .
\]
The local line identity of
Section~\ref{sec:four-unitary-real-projections} gives
\(p_{\rm out}p_{\rm in}P=p_{\rm in}P\) in this orientation.
For a rapid incoming form \(y=R(e)y\), change the source
variable \(g\mapsto gk^{-1}\) under the bilinear integral.
Right convolution in the target then gives
\[
 L_Py=L_{p_{\rm in}P}y,\qquad
 R(e')L_Py=L_{p_{\rm out}p_{\rm in}P}y=L_Py .
\]
These changes use only the polynomial height bound for the
theta kernel against a rapid source, the absolute Fock integral
bound for the fixed finite datum and the coefficient moments in
Sections~\ref{sec:four-unitary-constant-terms}
and~\ref{sec:four-unitary-real-projections}. They precede any
use of the seesaw. The truncation argument of
Section~\ref{sec:four-unitary-real-projections} now places
\(L_Py\) in the cuspidal coefficient space at its fixed finite
level; Section~\ref{sec:paired-lifts-projected-tests} gives its
rapid decay. Starting at the definite endpoint and applying
this argument successively in the transposed orientation supplies
the rapid test required at every unfolding.

Fix outer points \(g_j=(u_j,y_j)\) and let
\(W_0\) be the original Bessel source coefficient
of \(\phi\) with the functional \(t\).
For \(j\ge0\) define the raw functions
\[
 I_{j+1}(h)=\int_{[R_j]}W_j(r)
 C_{a_{j+1}}\bigl(\omega_{\xi,j}(r g_j,h)
                               \Phi_{\xi,j};T_j\bigr)\,dr,
 \qquad W_{j+1}(r)=I_{j+1}(r g_{j+1}).
\]
The successor covariance of
Section~\ref{sec:double-string-unfolding} gives the required character of
\(W_j\) on \(\deg(u-1)\ge2\) at every step. At an even stage this is the
entire unipotent radical; at an odd stage its degree-one entries contribute
the second isotropic mean of Section~\ref{sec:two-bessel-constant-terms}.
The function \(I_j\) is independent of the
outer \(j\)-th point before its evaluation.
For \(z\) in the conjugate target type the
measured identity is
\[
 \int_{[R_j]}W_j(r)(L_{\xi,j}^{\,\mathrm t}z)(r g_j)\,dr
 = A_{\xi,j}\!
       \int_{R_{j+1}(F_0)\backslash U(Y_{j+1})(A)}
                                      I_{j+1}(h)z(h)\,dh .
\]
This is the unnormalized unfolding for one theta lift with the
source-level factor of the transpose. Put
\(G'=U(Y_{j+1})\) and \(R'=R_{j+1}\). The quotient integral
on the right disintegrates as
\[
 \int_{R'(\mathbb A_{F_0})\backslash G'(\mathbb A_{F_0})}\!
       \int_{[R']} I_{j+1}(r h)z(r h)\,dr\,d\dot h .
\]
Here \(d\dot h\) is the quotient of the given group Haar
measures, since both groups are unimodular. Absolute convergence
in Proposition~\ref{prop:adjacent-paired-unfolding} applies
also to this disintegration. For \(z=L_{\xi,j+1}^{\,\mathrm t}z'\),
fix a representative \(h=g_{j+1}\) in the outer integral.
The inner source is precisely \(W_{j+1}(r)\), so the next
unfolding contributes \(A_{\xi,j+1}\).

For a pair of steps starting at \(j=2i\), move
each lower datum by its two outer points,
using the representation law in \(I_{j+1}\).
Join the translated tests and apply the
\(S\)-translation and both slices of
Section~\ref{sec:double-string-unfolding}.
The result is a pure real factor times a joined
finite factor. Indeed in an adapted adelic
Schr\"odinger polarization the slices are
restrictions at zero in the dual coordinates
of the two isotropic directions.

On a pure
tensor this is the product of real and finite
restrictions. Heisenberg translations, Weil
moves and the adjoint transport also factor
by place. Put the fixed theta normalization in
the real factor. Thus the finite factor is
the joined finite zero slice of \(\rho_f(S_f)\)
on the two translated finite vectors, with the
opposite-basis scale. Denote its inverse image
under the finite tensor identification by
\(F_i(\xi,y)\).

This inverse exists since
compactly supported locally constant tests on
a product are finite sums of product tests,
by a finite rectangular partition. The real
factor depends on the \(u_j\) and fixed weights.
Every finite tame character has trivial real
part, so the real factor is independent of
\(\xi,y\).

For a definite arrow of ranks \(n<n'\), let \(m_{\tau,h}\) count
its columns of height \(h\), as in Section~\ref{sec:marked-column-gain}.
There are no columns of height \(n<h<n'\). A column of height \(n\)
contributes one determinant at the source and remains a column at the
target. In the order of decreasing parameters the highest polynomial
is proportional to
\[
  \prod_{\tau}\prod_{h=1}^{n}\det(Z_{\tau,[1,h],[1,h]})^{m_{\tau,h}},
  \qquad D=\sum_{\tau}\sum_{h=1}^n h m_{\tau,h}.
\]
Indeed each leading minor is highest on both sides and its diagonal
weight counts its first \(h\) coordinates. The compact Cauchy
decomposition \cite[p.~560]{HoweInvariant} gives multiplicity one
for the two resulting types after their determinant twists.

Write \(V,V'\) for the two Weyl spaces with their conjugate Weyl
actions \(\rho,\rho'\). The corresponding polynomial space is spanned
by \(Q_{A,v}(Z)=A\mathcal S(Z)v\), with \(v\in V\), \(A\in(V')^\vee\)
and \(\mathcal S\) the rectangular Schur matrix. At real points
\(u,u'\) the Weil action replaces \((A,v)\) by
\((A\rho'(u'^{-1}),\rho(u)v)\): substitution in the minors gives
the two Schur actions, with the height-\(n\) determinants supplying
the source determinant twist. For a Taylor series \(H\) and
\(Q=\sum q_\alpha Z^\alpha\), the derivative is complex linear in \(Q\),
\[
  Q(\partial)H(0)=\sum_\alpha q_\alpha\alpha!\,[Z^\alpha]H.
\]
This is the Fock monomial pairing
\(\int \bar Z^\alpha Z^\nu e^{-\|Z\|^2}dZ/\pi^{d_F}
=\mathbf1_{\alpha=\nu}\nu!\) in \(d_F=\sum_\tau nn'\) variables, extended linearly in the coefficients
\(q_\alpha\). Thus, with the jet matrix \(J_{c}\) at the fixed scale
\(c=\pi_Ms_{\rm jet}\ne0\) of Section~\ref{sec:marked-ramified-ordinary-jet}, the theta value of \(Q_{A,v}\otimes f\) at
points \((u,g),(u',h)\) equals
\[
  c^{-D} A\rho'(u'^{-1})J_c(\omega_f(g,h)f)\rho(u)v .
\]
Here \(\omega_f\) denotes the finite Weil action with the chosen twist.

Let \(t\in V^\vee\) be the incoming functional. Its source coefficient
at \((u,g)\) is \(t\rho(u^{-1})\phi(g)\). In mass-one real Haar measure,
Schur's lemma and the trace give
\[
  \int \rho(u)(v\otimes t)\rho(u^{-1})\,du
       =\frac{t(v)}{d_\lambda}\operatorname{Id}_V,
  \qquad d_\lambda=\dim V .
\]
All other source types give zero by orthogonality. Let \(K\subseteq K^\circ\)
be the fixed finite level, with \(\operatorname{vol}(K^\circ)=1\).
At any common smaller level \(J\subseteq K\) fixing a scalar integrand,
its class sum (weighted by inverse stabilizer orders) has multiplier
\([K^\circ:J]^{-1}=[K^\circ:K]^{-1}[K:J]^{-1}\).
The factor \([K:J]^{-1}\) gives precisely the class integral normalized
at \(K\) in the algebraic lift. If the matched component of a polynomial
\(P\) is \(\sum_iQ_{A_i,v_i}\), the outgoing functional is therefore
\[
       t'_P=\frac{\sum_i t(v_i)A_i}{d_\lambda[K^\circ:K]c^D}.
\]
This is contraction on \((V')^\vee\otimes V\), independent of the
decomposition and of the finite test, the twist and the source form.
For unit highest vectors and their highest covectors it gives the
factor \(\beta_P/(d_\lambda[K^\circ:K]c^D)\) when the chosen joint
highest polynomial is \(\beta_P\) times the highest Schur coefficient.

For the joined real polynomial, the first
block of variables has the transposed
indices of the first arrow and the second
has those of the second arrow. The sign
change of the first form makes the flipped
Fock variables holomorphic in the new basis.
Products of monomials of the two blocks span
all polynomials. Let \(z_{\rm def}\ne0\) be the theta scalar for the join on
the definite triple \((X,X',X'')\), obtained by the same rational
polarization argument as \eqref{eq:double-constant-term}.
For a product polynomial \(P Q\) and a pure finite tensor,
the joined definite theta kernel is \(z_{\rm def}\) times the
product of the two individual kernels. Apply the first coefficient
identity with \(P\) and the second with \(z_{\rm def}Q\).
Together with \eqref{eq:double-unfolded-integral}, the two changes
of theta normalization and the two quotient volumes contribute
\(z_{\rm def}\kappa_R\kappa_{R'}/z_\theta\) to the coefficient
functional. Linearity gives the identity on the finite tensor
\(F_i(\xi,y)\) with its original normalization.

For a general Schwartz test after the slices,
approximate by Gaussian times polynomials in
the Schwartz topology, by the Hermite expansion.
All the integral evaluations are continuous in
that topology by the compact definite quotients
and absolute theta bounds. For each fixed source functional the possible families of target coefficients,
with the twists, tensors, forms and target points
as indices, form the image of the finite-dimensional
target Weyl dual in a product of copies of \(\mathbb C\).
This image is closed because finitely many
coordinate evaluations separate a basis. Choose a fixed
complement of the kernel of this evaluation map. Finitely many
separating coordinates recover the outgoing functional in the
complement by a fixed linear inverse. Each such coordinate is a
theta integral over compact definite quotients, jointly continuous
in the moved real vector and the incoming functional. Hence the
resulting choice of outgoing functional is continuous in the real
points and works for all the finite data.

At the first pair the incoming functional is the original \(t\).
For the measured period the initial point is
\((g_{0,\infty},c)\) in the finite level trace of
Section~\ref{sec:measured-finite-sum}; the intermediate point is
the common argument of both kernels. At the outgoing place the
real argument can vary with the outgoing finite component held
at \(y_2\). Inductively the even-stage function on
\(U(X_{2i})\) is a coefficient of the first
\(i\) definite pairs with tensors
\(F_0,\ldots,F_{i-1}\). The coefficient
functional depends only on the outer real
points and the fixed datum. Its extension to
\(R_{2i}\) is determined by the unipotent
character. The terminal coefficient is
read at \(\operatorname{diag}(h,1)\), by the
last pair calculation. This statement is
pointwise before any outer integration.
It also applies to the support test for the
finite cuts.

At the terminal space let \(B\) be the
branching map from the Weyl space of
\(X_m\) to that of \(Y_m\). For a terminal
functional \(\ell_u\) and normalized highest
vector \(v_Y\), average
\[
 \int_{U(Y_m)_\infty}
   \sigma_Y(k)(v_Y\otimes\ell_u)
    \sigma_X(\operatorname{diag}(k^{-1},1))\,dk
          =c_{\ell_u} B.
\]
The average intertwines by Haar invariance. The terminal weights
interlace by Lemma~\ref{lem:terminal-branching-norm}: after a common
determinant twist, removing the boxes occupied by the last letter
leaves the smaller diagram, and the removed boxes form a horizontal
strip. Thus the compact branching multiplicity is one. Let \(z\) belong
to the original terminal type and use \(\overline z\) as the test
of the conjugate type in the preceding bilinear transpositions. With the
Hermitian product linear in its second argument,
\[
 \overline{z(k,h)}=\langle z_{\rm alg}(h),\sigma_Y(k)v_Y\rangle .
\]
If \(\psi\) is the upper-chain output, its coefficient at
\((\widehat k,\widehat h)\) is
\(\ell_u(\sigma_X(\widehat k^{-1})\psi(\widehat h))\).
Multiplication by \(\overline{z(k,h)}\) and integration in \(k\)
therefore insert precisely the displayed averaged map. Let \(J_B\)
be the finite class integral of
\[
     \big\langle z_{\rm alg}(h),B\psi(\operatorname{diag}(h,1))\big\rangle
\]
with maximal-compact mass one. At a common fixing level \(J\) this
is its weighted class sum divided by \([K_Y^\circ:J]\), where
\(K_Y^\circ\) is the terminal maximal compact. Here
\(R_m(F_0)=G_m(F_0)\), so the last quotient
\(R_m(F_0)\backslash G_m(\mathbb A_{F_0})\) carries the
ambient Petersson measure. With probability Haar at infinity,
the terminal integral against \(\overline z\) is \(c_{\ell_u}J_B\).
The restriction of Section~\ref{sec:upper-chain-size} is \(B/b_N\),
where \(b_N=\prod_\tau\tau(\bar\pi_N)^{d_\tau}\).
With \(d_Y\) the full terminal Weyl dimension, Schur orthogonality for
the unit vector \(v_Y\) gives
\[
 \langle z,\operatorname{Res}\psi\rangle=(d_Yb_N)^{-1}J_B,
 \qquad c_{\ell_u}J_B=d_Y b_N c_{\ell_u}
                            \langle z,\operatorname{Res}\psi\rangle .
\]
Thus the terminal coefficient uses the same quotient measure and the
same finite representative on both sides.

It separates
into a factor of the real outer points
and the indicated linear expression in the
finite tensors. The two quotient-mass factors
of each pair are included in \(\ell_u\).

\subsection{Finite support on the original Bessel orbits}
\label{sec:marked-seesaw-support}

\sectionopening{In this subsection, we show that the period expression of
Section~\ref{sec:even-stage-coefficients} is supported on a compact
union modulo the original Bessel actions. The lattice inclusions below
give the compact sets used in the class sum of
Section~\ref{sec:measured-finite-sum}.}

For the space \(Y_j\), let \(L_j(x)\) be the lattice in
the chosen basis at the finite point \(x\), and
\(\Lambda_j=L_j(1)\). On its string subspace \(S_j\),
write \(L_j^-=L_j\cap S_j\) and
\(L_j^+=\operatorname{pr}_{S_j}L_j\). The ambient lattices
\(L_j(x)\) and \(\Lambda_j\) are self-dual for the Hermitian form.
A string
vector pairs integrally against \(L_j\) precisely
when it pairs integrally against \(L_j^+\), so
\[
                        (L_j^+)^\#=L_j^-,
                        \qquad (L_j^-)^\#=L_j^+ .
\]
Use \(q_{\rm id}=b_{\rm id}/c_M\), where
\(b_{\rm id}\) is the full modulus idele of the lower
arrow and \(c_M\) is the original level generator.
Then \(q_{\rm id},\bar q_{\rm id}\) are integral and
are units above \(N\). Put \(a_E=\alpha_{\rm W}/\bar c_M\).

We first make a graded representative in a Bessel
orbit. At each local place take a basis \(B\) of
the moved lattice adapted to the decreasing grade
filtration, by extending successive bases of the
saturated intersections. Its degree-zero matrix part
\(D_0\) is invertible and \(BD_0^{-1}-1\) strictly
raises grades. Let \(G=B^*J B\) and \(G_0=D_0^*JD_0\),
where \(J\) is the marked rational Gram matrix.
The form pairs opposite grades.

Thus \(G-G_0\)
has entries with sum of the two grades negative.
After reversing the grading on one axis, \(G\) is
block triangular, with its diagonal blocks those of
the reversed \(G_0\). Since \(G,G^{-1}\) are integral,
the diagonal blocks and their inverses are integral.
Hence \(G_0\) is unimodular. Write \(G_0^{-1}G=1+P\);
\(P\) is self-adjoint for \(G_0\) and strictly raises
grades. At every finite place \(E/F_0\) is split or
unramified, so choose a local integral
\(\lambda\) with \(\lambda+\bar\lambda=1\).

The conjugation by \(1-\lambda P\) removes the
linear term of the error relative to \(G_0\):
if the error raises grades by at least \(a\),
the new error raises by at least \(2a\).
Both the correction and its inverse are integral.
Iterate finitely to get a unitriangular \(H\)
with \(H^*GH=G_0\). The isometry \(BHD_0^{-1}\)
is grade-unipotent and takes \(D_0\widehat{\mathcal O}_E^n\)
to \(L_j\). This is a Bessel move to a graded
lattice. Almost everywhere one starts with the
original graded basis and the move is the identity.

In the coefficient powers of the string shift, the
original string line ideals for length \(s\) are
\[
 \Lambda^-_i=p_{s,i}N^{-\mathbf1_{2i\ge s}}
                 \widehat{\mathcal O}_E,\qquad
 \Lambda^+_i=p_{s,i}N^{-\mathbf1_{2i+1\ge s}}
                 \widehat{\mathcal O}_E,\qquad
 p_{s,i}=a_E^{s-i}\bar a_E^{-1-i}.
\]
To see the exponents, on the upper half of the
string write the original coordinate of its power
as \(c^d\), \(d=i-\lfloor s/2\rfloor\).
On the lower half it is \(Nc^d\) with
\(d=i-\lfloor(s-1)/2\rfloor\). The corresponding
marked original line is scaled by
\(p_{s,i}(a_E\bar a_E)^d\).

The valuations of \(c\) and \(a_E\bar a_E\) agree,
so the intersection ideals are as displayed.
In odd length the central glued vector has
nonzero component in the last definite line, so its
coefficient must vanish in the string intersection.
Its projection adds \(uz/N\) on the middle line,
giving the extra factor \(N^{-1}\) for the
projection exactly there. The shift \(T_{j,f}\)
retains the powers except the final vector it kills,
and \(p_{s,i}=a_Ep_{s-1,i}\); hence
\[
                        T_{j,f}\Lambda_j^+
                              =a_E\Lambda_{j+1}^-.
\]
The quotient \(\Lambda^+/\Lambda^-\) is therefore
zero outside \(N\) and for even length, and one
residue line at each place above \(N\) in odd
length.

\subsubsection{The lattice conditions on a finite slice}\label{sec:seesaw-finite-slices}

\sectionopening{In this subsection, we express the surviving slices of Section~\ref{sec:paired-lifts-rational-orbits} as inclusions of lattices.}

Consider a nonzero finite slice in the step from
\(Y_j\) to \(Y_{j+1}\). In the finite Hom model
write \(L_H\) for the self-dual vacuum lattice,
\(K_I\) for the basis of the positive-degree space
and \(z_T\) for the finite coordinate of \(T_{j,f}\).
In these coordinates use
\(\psi_H(t)=\psi_f(j_{\rm W}\alpha_{\rm W}\bar\alpha_{\rm W}t)\).
The signed Heisenberg operators obey
\[
 \rho_f(x)\rho_f(y)=\psi_H(y^*x)\rho_f(y)\rho_f(x),\qquad
 \rho_f(l)v_{\rm vac}=v_{\rm vac}\quad(l\in L_H).
\]
Let \(\mathfrak m\) be the ideal generated by \(b_{\rm id}\),
\(h=\dim_E\operatorname{Hom}_E(Y_j,Y_{j+1})\), and
\(R=(\mathcal O_E/\mathfrak m)^h\). For the prescribed inclusion
\(a_0\in R\) the test is
\[
 F=\frac1{|R|}\sum_{v\in R}
  \psi_{\mathfrak m}(-a_0\cdot v)\,\rho_f(t_v)v_{\rm vac},
 \qquad
 t_v=\overline{1_{\mathfrak m} b_{\rm id}^{-1}\widetilde v}.
\]
Here \(1_{\mathfrak m}\) selects the modulus places, \(\widetilde v\)
is an integral lift, and \(\psi_{\mathfrak m}\) is the primitive
residue character in the chosen split coordinates. Indeed the sum
of the characters \(\psi_{\mathfrak m}((a-a_0)\cdot v)\), divided
by \(|R|\), is the indicator of \(a=a_0\). Since
\(\bar b_{\rm id}t_v\in L_H\), the commutator of \(\rho_f(b_{\rm id}l)\)
with \(\rho_f(t_v)\) is one for every \(l\in L_H\).
Therefore \(\rho_f(b_{\rm id}l)F=F\).

Let \(g\) be the unitary Hom action of the two finite points, set
\(f_1=\omega_f(g)F\), \(M_1=b_{\rm id}g\) and
\(M_2=\bar b_{\rm id}^{-1}g\). Then \(M_1 M_2^*=1\) and
\(\rho_f(M_1l)f_1=f_1\) by covariance. In the mixed model let
\(\mathcal Z\) denote restriction to zero in the coordinate dual to
the positive-degree space \(I\). With probability Haar on
\(I(F_0)\backslash I(\mathbb A_{F_0})\), character orthogonality
selects exactly this coordinate. On the real and finite tensor the
restrictions factor, so nonvanishing of the adelic constant term
implies \(\mathcal Z(\rho_f(z_T)f_1)\ne0\).
For \(u\in I\cap M_1L_H\), one has \(\mathcal Z\rho_f(u)=\mathcal Z\)
and \(\rho_f(u)f_1=f_1\). Applying \(\mathcal Z\) to
\[
 \rho_f(z_T)\rho_f(u)f_1
   =\psi_H(u^*z_T)\rho_f(u)\rho_f(z_T)f_1
\]
gives \(\psi_H(u^*z_T)=1\).
Choose columns \(C\) so that \(M_2^*K_I C=B_I\)
is an integral basis of the saturation of its
image in \(L_H\).

This is possible over every
local DVR, with the original basis almost everywhere.
Let \(J_I B_I=1\) be an integral left inverse.
Since \(K_I C=M_1 B_I\), character orthogonality
gives \(v=C^*K_I^*z_T\) integral, using the
self-dual vacuum coordinates. Indeed, pairing \(z_T\) with every
integral multiple of each column of \(K_IC=M_1B_I\) gives the trivial
additive character. For \(\ell_I=J_I^*v\) this gives
\[
 (K_IC)^*M_2\ell_I=B_I^*J_I^*v=(J_IB_I)^*v=v=(K_IC)^*z_T.
\]
The columns span the original positive subspace over the local fields,
so \(K_I^*(z_T-M_2\ell_I)=0\).
In the original rational bases the two terms
are \(\alpha_{\rm W}^{-1}T_{j,f}\) and
\(\bar b_{\rm id}^{-1}W\), where \(W\) is the
integral Hom matrix \(\ell_I\) transported to the
actual lattices \(L_j,L_{j+1}\).

Orthogonality to \(I\) means all negative-degree
coordinates of the difference vanish. Thus
\(W-(\bar b_{\rm id}/\alpha_{\rm W})T_{j,f}\)
has degree at least zero. Bessel moves preserve
the degree-\(-1\) part of the string map, by its
string pivots. For the graded representatives take
the degree-\(-1\) part of the integral \(W\), which
continues to map the graded lattices into each
other by the grade projections. Since \(T_{j,f}\)
kills the source definite part and maps into the
target string, the result is
\[
        (\bar q_{\rm id}/a_E)T_{j,f} L_j^+
                                      \subset L_{j+1}^- .
\]
This computation concerns the original finite
factors at these points.

\subsubsection{Exclusion by the ramified character}\label{sec:seesaw-ramified-exclusion}

\sectionopening{In this subsection, we use the source condition of Section~\ref{sec:ramified-source} in the lattice calculation of Section~\ref{sec:seesaw-finite-slices}.}

At stage zero the finite point is in the original
chosen level, with lattice \(\Lambda_0\).
A nonzero unfolded function at the next stage has
one nonzero previous term and a nonzero slice at
those points, so the finite inclusion applies.
Assume at stage \(j\) that
\(q_{\rm id}^j L_j^-\subseteq\Lambda_j^-\)
for the graded representative. Duality and the
standard shift formula give
\[
 \bar q_{\rm id}^{\,j+1}\Lambda_{j+1}^-\subseteq L_{j+1}^-,
 \qquad q_{\rm id}^{\,j+1} L_{j+1}^+\subseteq\Lambda_{j+1}^+.
\]
A failure of the desired upper bound for
\(L_{j+1}^-\) can occur only at a place above
\(N\) on an odd string. There \(q_{\rm id}\) is a
unit and a nonzero vector generates the one
residue line of \(\Lambda^+/\Lambda^-\).
Both inclusions then force \(L^-=L^+=\Lambda^+\)
at that place. At the conjugate place duality
also gives \(L^-=L^+\). In particular the moved
lattice splits orthogonally into its definite
and string parts at the pair of places.

The split option occurs only at an even
stage \(l=j+1<m\).
Let \(w,\bar w\) be its pair above \(N\), choosing
\(w\mid\pi_N\). Let \(z_w\) be the original
norm-one scalar unit supported at that pair,
with primitive reduction at \(w\). Its embedding
\(Z\) acts by that scalar on the definite block
of \(Y_l\) and by one on the string.
The splitting of \(L_l(x_*)\) for the moved
representative \(x_*\) implies
\(x_*^{-1}Zx_*\in J_{\xi,l}\):
it is integral at the split pair and the identity
elsewhere, and the pair is disjoint from the
chosen level and twist places.

Use \(x_*\) at the \(l\)-th outer point
in the even-stage coefficient formula of
Section~\ref{sec:even-stage-coefficients}.
The last lower finite test of that stage,
after the outer move, is fixed by
\(\omega(1,Z)\) by the conjugate level condition.
The exact slice covariance passes this action
to multiplication by \(z_w\) on the last
definite group. Each earlier definite arrow
intertwines scalar translation by \(z_w\) on
its source and target. Indeed their simultaneous
matrix action on Hom is trivial and the finite
determinant characters are unramified, hence
trivial on these units.

In the last arrow the
translation can be moved to the finite test,
where it fixes the evaluated tensor. By linearity
the resulting partial chain \(L\) therefore
satisfies \(L\rho_X(z_w)=L\) on the original
source forms. For \(\phi\) in the marked ramified
source, the sum of its translates over the
residue-unit action at \(w\) is zero. Thus
\[
       (N-1)L\phi=L\sum_{b=0}^{N-2}\rho_X(z_w)^b\phi=0 .
\]
Hence \(L\phi=0\) in the characteristic-zero definite automorphic space. The
even-stage identity with fixed last finite point \(x_*\) therefore
vanishes at \(\gamma(a,x_*)\) for every real point \(a\) and every
\(\gamma\in R_l(\mathbb A_{F_0})\). For the graded representative
\(x_*=r_*x\), take \(\gamma=(1,r_*^{-1})\). This gives zero at the
original point \((a,x)\), before outer integration, contradicting
the nonzero term at that point.

\begin{lemma}[The support on the ramified source]\label{lem:seesaw-ramified-sandwich}
Every contributing graded lattice \(L_j^-\) on the ramified source satisfies
\begin{equation}
          \bar q_{\rm id}^{\,j}\Lambda_j^-
                       \subseteq L_j^-\subseteq
               q_{\rm id}^{-j}\Lambda_j^- .
 \label{eq:marked-seesaw-sandwich}
\end{equation}
\end{lemma}

\subsubsection{Compact representatives of the surviving terms}\label{sec:seesaw-support-representatives}

\sectionopening{In this subsection, we use Lemma~\ref{lem:seesaw-ramified-sandwich} to choose representatives for the measured sum.}

To pass from the string lattices to compact
representatives, suppose \(L(x)\) and \(L(y)\)
have the same string intersection. It is
saturated in both lattices. Its local bases
therefore give two primitive bases in the
standard coordinates, with equal Gram matrices.
At a split pair write the bases as
\((A,A')\), \((B,B')\). The equations for one
matrix are \(gA=B\) and \(B'^{\mathsf T}g=A'^{\mathsf T}\).
Over the residue field, first identify the
basis spans with their given bases and extend
the identification on their intersections with
the two kernels to an isomorphism of the kernels.

The two maps \(A'^{\mathsf T}\), \(B'^{\mathsf T}\)
are surjective and agree on these identified
spans by Gram equality. Complete with lifts
of the remaining quotient basis. This gives
an invertible residue solution. Over the DVR
choose \(DA=1\), \(B'^{\mathsf T}R=1\) and put
\[
   g_0=BD+RA'^{\mathsf T}(1-AD).
\]
Lifting the difference of the residue solution
and \(g_0\) to \(H\), replace \(g_0\) by
\(g_0+(1-RB'^{\mathsf T})H(1-AD)\).
The correction is homogeneous for both equations
and gives the chosen invertible reduction.
The conjugate matrix is \(g^{-\mathsf T}\).

At a nonsplit unramified place, finite-field
Witt extension matches the two primitive
residue bases, allowing degenerate spans.
Lift the isometry by successive Gram
corrections. At each residue step the
equation \(C+C^*=H\) for Hermitian \(H\) is
solvable using residue trace on the diagonal
and one triangle off it. The trace is
surjective also in residue characteristic two.
If the unitary basis images agree modulo
\(\pi^a\), their discrepancy \(D\) at the
next order satisfies \(A^*D+D^*A=0\).

The prescription \(CA=D\) extends to a
skew-adjoint matrix: prescribe the resulting
skew-Hermitian form on the basis and fill
the complementary block with zero.
Then \(1+\pi^aC\) can be corrected to a
unitary lift starting at order \(a+1\),
so the bases agree one order further.
The limit agrees exactly. The resulting
finite integral isometry \(k\) has
\(y k x^{-1}\) fixing the entire string,
since it fixes its full lattice basis.
It therefore lies in the Bessel Levi.
Thus a common string intersection determines
the Bessel orbit modulo the standard compact.

The bounds \eqref{eq:marked-seesaw-sandwich} give finitely many
string intersections. They equal the standard intersections off
\(Q_\xi\cup\overline{Q_\xi}\), with \(Q_\xi\) the chosen twist places.
Begin with a graded representative of each intersection. Off this
union the local frame comparison gives a Bessel Levi element on the
left and a standard compact element on the right taking the component
to the identity. Almost everywhere the component is already compact,
so take the Levi element to be the identity there. Keep the original
components at the twist pairs. The choices assemble adelically and
preserve the graded condition. The resulting right compact cosets
meet the same finite Bessel orbits and form a compact union at each
intermediate stage. At stage zero
use the classes of the original chosen level
modulo \(J_{\xi,0}\).

\section{The measured theta tensor and its integral lattice}
\label{sec:measured-theta-tensor}

\sectionopening{In this section, we evaluate the finite sum from Section~\ref{sec:consecutive-theta-lifts}
with the prescribed Haar measures. The resulting tensor and its comparison
at the additional ramified prime give the local identities used to bound derivatives
in Section~\ref{sec:local-theta-derivatives}.}

\subsection{The measured finite sum}
\label{sec:measured-finite-sum}

\sectionopening{In this subsection, we integrate the paired formula of
Section~\ref{sec:even-stage-coefficients} over the finite classes
furnished by Section~\ref{sec:marked-seesaw-support}. The computation
retains the stabilizer factors and shows how the compact indices
cancel.}

For each intermediate covector choose one finite class
\(xJ_{\xi,j}\) in the compact union of
Section~\ref{sec:marked-seesaw-support} per represented
\(R_j(A_f)\)-orbit. Write \(B_j=R_j(A_f)\) and \(B_j^0=B_j\cap K_j^\circ\).
Let \(\Omega_j\) be the union of the \(B_j^0\)-orbits
of the selected classes. The unitary Levi acts on
the Lie algebra of the unipotent radical with determinant
one: that determinant is a rational character, and
a unitary group has no nontrivial character over \(F_0\).
The Levi and the unipotent radical are unimodular,
so \(R_j\) is unimodular at each place. Take finite
Haar with \(\operatorname{vol}(B_j^0)=1\), rescaling
the real Haar reciprocally to keep the original
Bessel Haar. At an anchor \(xJ_{\xi,j}\) put
\[
 d_j(xJ_{\xi,j})=
 [R_j(A_f)\cap xJ_{\xi,j}x^{-1}:
     R_j(A_f)\cap xJ_{\xi,j}x^{-1}\cap K_j^\circ] .
\]
The Haar measure of the \(r\) with
\(r xJ_{\xi,j}\in\Omega_j\) is this integer on the
represented orbit.

Indeed, with \(Z_c=B_j\cap xJ_{\xi,j}x^{-1}\) at
the anchor \(c=xJ_{\xi,j}\), this set is \(B_j^0 Z_c\).
Its disjoint right translates of \(B_j^0\) are
indexed by \((B_j^0\cap Z_c)\backslash Z_c\).
For a starting point \(b c\) in the same \(B_j\)-orbit
the set is \(B_j^0Z_c b^{-1}\), of the same measure.
Use this anchor's integer on the whole orbit.
If the twist is empty all compact representatives
are integral and \(d_j=1\).
In general \(d_j\) divides a power of the product
of the residue characteristics of the twist places.

Indeed, at each twist place \(w\), let \(K_w(h)\) denote the
principal kernel of depth \(h\) in the integral matrix group.
Choose \(h_w\) with \(x_wK_w(h_w)x_w^{-1}\subseteq K_{j,w}^\circ\).
The level \(J_{\xi,j,w}\) is contained in \(K_w(1)\). The kernel of
\[
 Z_c\longrightarrow
 \prod_{w\mid Q(\xi)}K_w(1)/K_w(h_w),\qquad
 z\longmapsto (x_w^{-1}z_w x_w)_w ,
\]
is contained in \(B_j^0\cap Z_c\), since \(x\) is integral away
from these places. Each successive quotient \(K_w(h)/K_w(h+1)\)
embeds in the additive matrix group over the residue field by
\(1+\varpi_w^hD\mapsto\bar D\). Thus the index \(d_j\) is supported
on the residue characteristics of the twist places.

Choose a nonnegative real cutoff \(\alpha_j\) with
\(\int_{R_j(A_\infty)}\alpha_j(r u)\,dr=1\)
on each real orbit. Such a cutoff comes from the proper
translation action of the closed Bessel subgroup.
It depends only on the fixed real covector. Then
\[
        w_j(u,x)=\alpha_j(u)
             \frac{\mathbf1_{\Omega_j}(xJ_{\xi,j})}
                  {d_j(xJ_{\xi,j})}
\]
has full Bessel orbit integral one on the support
of the unfolded integrand. Outside \(\Omega_j\) the
fraction is zero. Quotient integration in stages
can therefore be performed with \(w_j\), using
counting measure for the rational subgroup and
the inherited Haar for the adelic groups.
Indeed for \(F(g)=I_j(g)z(g)\), Tonelli and quotient integration give
\[
 \begin{aligned}
 &\int_{U(Y_j)(A)}w_j(g)\int_{[R_j]}|F(rg)|\,dr\,dg\\
 &\qquad=\int_{R_j(F_0)\backslash U(Y_j)(A)}
      |F(g)|\int_{R_j(A)}w_j(bg)\,db\,d\dot g\\
 &\qquad=\int_{R_j(F_0)\backslash U(Y_j)(A)}|F(g)|\,d\dot g<\infty .
 \end{aligned}
\]
Here inversion preserves Bessel Haar, the orbit integral is one on
the support of \(F\), and the last integral is finite by
Proposition~\ref{prop:adjacent-paired-unfolding}. Fubini therefore
also gives the identity with \(F\) in place of \(|F|\).

Write \(\Xi_j(z)\) for the integral of \(I_j(h)z(h)\)
on \(R_j(F_0)\backslash U(Y_j)(A)\).
Its remaining outer points are understood as
parameters. The product is right \(J_{\xi,j}\)-invariant
when \(z=L_{\xi,j}^{\,\mathrm t}z'\), by the original
level invariance of the last datum in \(I_j\)
and the transpose. Factor the given adelic Haar on \(G_j\) as
\(du\,dg_f\), with \(dg_f(K_j^\circ)=1\); a change of the finite
normalization rescales \(du\) reciprocally. In the integral with
\(w_j\), a coset of \(J_{\xi,j}\) thus has measure \(1/A_{\xi,j}\). The one-step identity
of Section~\ref{sec:even-stage-coefficients}
has multiplier \(A_{\xi,j}\). These two factors
cancel, leaving exactly
\begin{equation}
 \Xi_j(L_{\xi,j}^{\,\mathrm t}z')=
  \int_{U(Y_j)(A_\infty)}\!\!\alpha_j(u)
       \sum_{c\in\Omega_j}
        \frac{\Xi_{j+1}(z';\,g_j=(u,c))}{d_j(c)}\,du .
 \label{eq:seesaw-cut-peeling}
\end{equation}
The absolute integrability at each peel follows
from the one-covector absolute product estimate with
the original rapid conjugate test, including the
transposed lifts. For \(j=0\), apply the measured
level formula of Section~\ref{sec:period-measured-pairing} with
\(J_{\xi,0}\subseteq J_M\) to the first transpose.
It gives the sum over \(c\in J_M/J_{\xi,0}\), divided
by \([J_M:J_{\xi,0}]\), of the original periods
at the right translate \(g_0(1,c)=(g_{0,\infty},c)\),
where \(g_{0,\infty}\) is the real point of Section~\ref{sec:period-real-point}.
After unfolding, the factor \(A_{\xi,0}\) leaves
\([K_0^\circ:J_M]\) because indices multiply.
It is independent of \(\xi\).

By the terminal calculation of
Section~\ref{sec:even-stage-coefficients}, the last
period is a product of a function \(a_m(u)\) of the
outer real points and the terminal pairing on the
finite tensor
\(\bigotimes_i F_i(\xi,y)\). At each step of
\eqref{eq:seesaw-cut-peeling}, update the finite
factor by the sum over \(c\in\Omega_j\) with weight
\(d_j(c)^{-1}\). With the earlier real variables
fixed, write \(a(u)b_c\) for the factored integrand
before multiplication by \(\alpha_j(u)d_j(c)^{-1}\).
Set the new real factor to \(\int\alpha_j(u)a(u)\,du\)
when this integral is absolute, and set it to zero
otherwise. Absolute integrability in
\eqref{eq:seesaw-cut-peeling} at any coset with \(b_c\ne0\)
implies \(\int|\alpha_j a|<\infty\).
In the divergent case every \(b_c\) therefore vanishes
and the same factorization holds. The rule uses
only the fixed real data and works for all twists
and finite tests. Applying it successively proves
the identity one covector at a time.

Define the evaluated tensor by the weighted sum
\begin{equation}
 T_\xi=\sum_{c_0,\ldots,c_{m-1}}
       \left(\prod_{j=1}^{m-1}d_j(c_j)^{-1}\right)
                    \bigotimes_{i=0}^{m/2-1} F_i(\xi,c),
 \label{eq:seesaw-evaluated-tensor}
\end{equation}
where \(c_0\) runs over \(J_M/J_{\xi,0}\),
\(c_j\in\Omega_j\) for \(j>0\), and the terminal
finite point is one. Each finite tensor uses the
same actual representative as its outer period.
The real cutoffs, integrals, and point \(g_{0,\infty}\) are fixed
before \(\xi\). Define \(c_{\rm meas}\) as the iterated real factor times
the fixed index \([K_0^\circ:J_M]\).
The identity against each terminal conjugate test gives the following
result by nondegeneracy of the Petersson product.

\begin{proposition}[Measured seesaw identity]\label{prop:measured-seesaw}
Let \(\phi\in S\) and let \(\xi\) be an allowed twist. With the fixed
real point and original finite levels, the measured lifts satisfy
\begin{equation}
           L_\xi\Pi\phi
                  =c_{\rm meas}\,\mathcal U_\xi(T_\xi)\phi .
 \label{eq:seesaw-measured-chain}
\end{equation}
The scalar \(c_{\rm meas}\) is independent of \(\xi\).
\end{proposition}
For the trivial twist the number of choices of each \(c_j\) is
at most \(M^{f n_m^2}=B_*\), since the classes
lie in \(K_j^\circ/J_{\xi,j}\) and the principal
index there is a product of \(|\mathrm{GL}_{\dim Y_j}(k_w)|\).
The sum of the cut weights is at most \(B_*^m\)
in that case. The expansion of the \(F_i(\xi,c)\) in translated
vacua is given in Section~\ref{sec:seesaw-integral-tensor}.

\subsection{The lattice of an evaluated pair}
\label{sec:marked-neighbor}

\sectionopening{In this subsection, we calculate the lattice obtained when a summand of
Section~\ref{sec:measured-finite-sum} is restricted to the paired
oscillator variables. At the places over \(N\), its two components
satisfy a common residue condition that determines the sum in
Section~\ref{sec:seesaw-integral-tensor}.}

Use the finite bases in a pair from
\(Y_{2i}\) through \(Y_{2i+2}\). Put
\(R_f=\widehat{\mathcal O}_E\) in this
calculation, let \(\pi=\pi_N\) as a
principal idele, and write \(J_N\) for
the idempotent of the places dividing
\(\pi\). Thus \(J_N\bar J_N=0\).
Write \(\eta_-=\eta\in R_f^\times\) for the norm-\(-1\) unit
in the opposite finite basis of Section~\ref{sec:double-string-unfolding},
so that \(s_-=\bar\lambda\) with the notation there. Put
\[
 \delta=\frac{c_M}{\bar c_M},\qquad
 s_-=\bar\eta_-\frac{\bar\alpha_{\rm W}}{\alpha_{\rm W}},
 \qquad u_j^{\rm str}=(a_E/\bar a_E)^{\lceil(m-j)/2\rceil}.
\]
With \(\beta=\pi_M\) the integral level
generator in valuation, the identities are
\[
 s_-u_{2i}^{\rm str}=\bar\eta_-\delta\,u_{2i+2}^{\rm str},
 \qquad v_w(\bar\beta\delta)=v_w(\beta),
 \qquad \delta=1\text{ above }N .
\]
They follow from \(a_E=\alpha_{\rm W}/\bar c_M\)
and the successive two-step exponents.
In an odd string the lattice contains the
glued vector
\(e/\bar\pi+(u_j^{\rm str}/N)z\)
and \(u_j^{\rm str}z\), where \(e,z\)
are the marked last definite and central string coordinates. The coefficients of a vector with ordinary
coordinates \(x\) and string coordinate
\(u_j^{\rm str}(\pi^{-1}x_e+d)\)
in this pair of lattice vectors are
\(\bar\pi x_e,d\). Thus membership is tested
by those two integral values and the other
ordinary integral coordinates. The two-by-two
Gram block is
\(\left(\begin{smallmatrix}0&-1\\-1&-N\end{smallmatrix}\right)\).
The even string has unglued definite coordinates.
All calculations below use the standard finite
bases of these same unimodular lattices.

Let \(e,e''\) be the last indices of the two
definite blocks in the target of the joined space.
Define
\[
 \begin{split}
 v_0&=e+\bar\eta_-\,\bar J_N e'',\\
 D_N&=J_N(\pi-1)+\bar J_N(\bar\pi^{-1}-1),\\
 \Gamma&=1+D_Nv_0v_0^\dagger,\\
 b_e&=D_N\pi^{-1}\bar J_N,\qquad
 b_{e''}=D_N\pi^{-1}\eta_-J_N .
 \end{split}
\]
Set \(b_j=0\) for the other indices of this
block. The vector \(v_0\) has norm one, and
\(\Gamma\) acts on its line by the norm-one
idele \(1+D_N\). In order \(e,e''\) its
two blocks are
\[
  \begin{pmatrix}\pi&(\pi-1)\eta_-\\0&1\end{pmatrix}
  \quad(w\mid\pi),\qquad
  \begin{pmatrix}\bar\pi^{-1}&0\\
    (\bar\pi^{-1}-1)\bar\eta_-&1\end{pmatrix}
  \quad(w\mid\bar\pi),
\]
and it is the identity elsewhere.
For the column \(x=\Gamma e_j\) with
\(b=b_j\), direct subtraction gives
\[
 \bar\pi x\in R_f^{\dim x},\qquad
 b-\pi^{-1}x_e\in R_f,\qquad
 \bar\eta_-b-\pi^{-1}x_{e''}\in R_f,\qquad
 \delta b=b .
\]
The first and second differences are
\(-[J_N+(1-J_N)\pi^{-1}]\) in the column \(e\)
or \(e''\), respectively, and zero in the
other columns. The bracket is integral.

For an interior pair put \(u=u_{2i}^{\rm str}\).
Lift the column \((x_-,x_+)\) to ordinary
coordinates \((s_-x_-,x_+)\) and an additional
component \(s_-u b(z+z'')\) on the removed
plane. Dividing the first block by its
opposite-basis scale \(s_-\) leaves string
coordinate \(u b\). In the other block it is
\(u_{2i+2}^{\rm str}\bar\eta_- b\).
Both are integral in the required glued lattice
by the two difference congruences. In the
terminal pair the extra target index \(e''\)
is represented by \(z/\pi\) on the negative
source side. Use covector scaling
\(\kappa_{e''}=\delta\), with all other
\(\kappa\)'s one. The corresponding original
source string coordinate is then
\(\pi^{-1}\delta x_{e''}\).
Since \(s_-^{-1}\delta=-\eta_-u\), after
dividing the first block by \(s_-\) its
integrality test is
\[
 -\pi^{-1}x_e-\eta_- \pi^{-1}x_{e''}
 =(b-\pi^{-1}x_e)+\eta_-(\bar\eta_-b-\pi^{-1}x_{e''})
 \in R_f .
\]
The remaining ordinary target entries are
integral. Thus the same lifted procedure
works in both pairs.

Let \(C\) have these lifted columns in the
original finite coordinates. Let \(x_f\) be the finite basis matrix of \(Y_{2i+1}\)
in its graded coordinates, and \(j_0\) the inclusion of its
definite summand. Its definite-coordinate projection is
\[
       R'=j_0^\dagger x_f,\qquad (R')^\dagger=x_f^{-1}j_0 .
\]
Here \(j_0^\dagger\) extracts the definite coordinates, and the
second identity uses the isometry equation for \(x_f\).
The even middle string has unglued definite coordinates, so
\(R'\) is integral.
On matrices the lift \(B:L_{\rm def}\to L_{\rm big}\)
is \(X\mapsto CXR'\), hence integral.

If \(i_f\)
is the orthogonal residual inclusion and \(k_f\)
the isotropic basis in the two slices, its
columns give
\[
       B=i_f g_{\rm nb}+k_f T_{\rm nb},\qquad
       g_{\rm nb}=(\operatorname{diag}\kappa\ \Gamma)\otimes 1 .
\]
Here \(T_{\rm nb}\) is supported above \(N\),
and \(g_{\rm nb}\) is unitary since the covector
scaling is one above \(N\) and has norm one.
Write \(I=\operatorname{im}k_f\), and let
\(L_{\rm big}\), \(L_{\rm def}\) denote the
standard finite vacuum lattices.

The quotient
image of \(L_{\rm big}\cap I^\perp\) in
\(I^\perp/I\) is exactly \(g_{\rm nb}L_{\rm def}\).
One inclusion follows from the integral
columns of \(B\). For the reverse inclusion, self-duality and
\(B L_{\rm def}\subseteq L_{\rm big}\) give
\(B^\dagger L_{\rm big}\subseteq L_{\rm def}\): for any integral
\(y\) and \(x\in L_{\rm def}\), the pairing with \(B^\dagger y\)
equals the integral pairing of \(Bx\) with \(y\).
As \(k_f\) spans the isotropic summand orthogonal to \(i_f\), we get
\[
        B^\dagger(i_f z+k_f v)=g_{\rm nb}^\dagger z
                                =g_{\rm nb}^{-1}z.
\]
Thus every integral lift has \(z\in g_{\rm nb}L_{\rm def}\).

Write \(S_f\) for the joined string shift in the finite
vacuum coordinates, namely \(\alpha_{\rm W}^{-1}\)
times the stacked rational shift in the chosen basis.
It satisfies
\(B^\dagger S_f=0\), because on the
middle covector it kills the columns of
\((R')^\dagger\). For \(y\) vanishing above
\(N\) one therefore has
\[
                 g_{\rm nb} B^\dagger(S_f+y)=i_f^\dagger y .
\]
On the ambient source and target spaces the
denominators are \(\beta,\bar\beta\),
respectively. At the finite places away
from \(N\), \(\Gamma=1\) and the lifted
columns lie in the corresponding block of
the original inclusion. The additional
covector scaling at the terminal index converts
a source bound by \(\beta\) into the target
bound by \(\bar\beta\), by
\(v_w(\bar\beta\delta)=v_w(\beta)\).
As \(B^\dagger\) is integral, the
projection on the right has the same two
allowed denominators. This also applies
after omitting any allowed twist places.
Above \(N\) both generators are units.

\subsection{Integral coefficients of the measured tensor}
\label{sec:seesaw-integral-tensor}

\sectionopening{In this subsection, we expand the tensor of
Section~\ref{sec:measured-finite-sum} using the lattice of
Section~\ref{sec:marked-neighbor}. The resulting translates have
controlled denominators at coefficient places and an absolute
coefficient bound at complex embeddings.}

Put \(d^{\rm H}_j=\dim(Y_j)\dim(Y_{j+1})\), and let
\(\mathfrak m_\xi=(\beta)\prod_{w\in Q_\xi}\mathfrak p_w\)
be the ideal of the lower residue test. The Fourier
expansion of its one prescribed reduction in
\((\mathcal O_E/\mathfrak m_\xi)^{d^{\rm H}_j}\) gives one
character per element of the dual group, with
coefficient \(\zeta/|\mathcal O_E/\mathfrak m_\xi|^{d^{\rm H}_j}\)
for a root of unity \(\zeta\). Multiplying the finite
vacuum by such a character is its Heisenberg translate
in the conjugate split half. Thus the translation
has denominator \(\bar\beta\) away from \(Q_\xi\)
and its conjugates. At a coefficient prime away from
the twist its coefficient denominator divides
\(|\mathcal O_E/(\beta)|^{d^{\rm H}_j}\). When \(Q_\xi\) is empty
the sum of the absolute coefficients is one under every
complex embedding.

Here is the effect of moving that expansion by an
outer cut point. In the original self-dual finite
lattice \(L\) write \(v_L\) for the vacuum and \(\rho\)
for the signed Heisenberg translations. If \(g\) is
the action on the oscillator and \(H=L\cap g^{-1}L\),
then
\[
 \omega(g)v_L=\frac{\Delta(g)}{[L:H]}
       \sum_{z\in L/H}\rho(gz)v_L ,
 \qquad |\Delta(g)|^2=[L:H],\quad
 \Delta(g^{-1})=\overline{\Delta(g)}.
\]
Indeed the fixed line for \(gL\) is the transport of
the vacuum line.

Projection to that line by averaging
the translations over \(gL\) gives the indicated
sum. The translates by distinct cosets are orthogonal,
so unitarity gives the displayed modulus. The
coefficient at the zero coset is the finite Weil
lattice multiplier divided by \([L:H]\). The signed
translations are the vacuum-normalized ones, so
the other phase factors in multiplying translations
are values of the finite additive character, hence
roots of unity.

For a translated vector \(\rho(x)v_L\),
the shifts become \(g(x+z)\). Outside the twist \(g\)
is an integral isometry, so the denominator of the shift
is unchanged there and the local vacuum multiplier
is one. The remaining local lattice multipliers
and splitting character values are units at each
coefficient embedding away from the twist: in the
Schr\"odinger model at the split twist places they
are products of roots of unity, algebraic character
values on powers of the local uniformizers, and
half-integral powers of the residue sizes.

The
character on a norm-one split idele has the
infinity weight applied to the normalized
uniformizer idele and a finite order factor. Its
nonunit prime divisors therefore lie over the
underlying residue characteristic. For this last
assertion one may raise the idele to a class-group
exponent and divide it by a principal idele with
the same ideal. The remaining integral idele has
finite-order character, and all conjugates of the
principal generator are units away from the residue
characteristic.

The extra
pair characters on the integral components have
finite order on the marked compact level. At empty
twist all actions are integral and their coefficients
have modulus one in every complex embedding.
The Hilbert norm normalization of the multiplier
above contributes the same factor as
\(\Delta(g^{-1})^{-1}\).

The arrow product joins the first shift, by its
adjoint into the negative block, to the second shift
in its original order. In the finite vacuum
coordinates its two blocks are
\[
                  z_-=-\eta_-\,{}^t\bar x_1,\qquad z_+=x_2 .
\]
The signed vacuum convention contributes only a root
of unity to this change. The joined translation \(z\)
therefore has denominator \(\beta\) on the first block
and \(\bar\beta\) on the second. As both are units
above \(N\), the \(N\)-component can be dropped on the
ambient vacuum. The retained and removed parts have
zero Heisenberg pairing since they have disjoint
conjugation-stable supports.

Let \(Z_I\) denote the finite zero slice for the
two isotropic bases, and let \(L_{\rm big}\) be the
ambient vacuum lattice, and let \(S_f\) be the marked
string shift. We explain the finite support test and
its coefficient. If \(Z_I\rho(S_f+z)v_{L_{\rm big}}\ne0\),
its commutator against translations by \(L_{\rm big}\cap I\)
must be trivial. For \(\lambda\in L_{\rm big}\cap I\), the signed
translation fixes the vacuum and its phase on the zero slice is
\[
 \psi_{\mathrm{sd},f}\bigl(c_{\mathrm{tr}}h(\lambda,\lambda)/2\bigr)=1,
\]
since \(I\) is totally isotropic. This includes the places above \(2\).

The intersection \(L_{\rm big}\cap I\) is saturated
and the ambient lattice is self-dual. Extending a
local basis of this intersection to a basis of
\(L_{\rm big}\) shows that any integral values on it
are realized by pairing with an element
\(\lambda\in L_{\rm big}\). Taking those values to
be the pairings with \(S_f+z\) gives
\(S_f+z-\lambda=i_f w+k_f v\).
The translation by \(\lambda\) fixes the vacuum,
and the translation by \(k_f v\) acts trivially on
the zero slice.

The result is therefore a phase
times \(\rho(w)Z_I v_{L_{\rm big}}\).
The same argument applies to any translate used
to test whether the zero slice itself vanishes.
The zero slice is nonzero in an adapted split model,
and translates of the finite vacuum span its
Schwartz space. Thus \(Z_Iv_{L_{\rm big}}\ne0\).

The result is fixed by signed translations of the
projected lattice \(g_{\rm nb}L_{\rm def}\) from
Section~\ref{sec:marked-neighbor}, since its integral
lifts in \(I^\perp\) fix the ambient vacuum.
In the Schr\"odinger model the original lattice
invariants are one-dimensional: translation
invariance makes a function constant on additive
lattice cosets and invariance under the dual
characters restricts its support to the integral
coset. Weil transport gives the invariant line
for \(g_{\rm nb}L_{\rm def}\), so the zero slice of
the vacuum is a fixed nonzero multiple of
\(\omega(g_{\rm nb})v_{L_{\rm def}}\).
The residual shift \(w=g_{\rm nb}B^\dagger(S_f+z-\lambda)\)
can be replaced by \(g_{\rm nb}B^\dagger z\) up to
a phase: \(B^\dagger S_f=0\), and
\(g_{\rm nb}B^\dagger\lambda\in g_{\rm nb}L_{\rm def}\)
fixes the slice. Section~\ref{sec:marked-neighbor}
gives the same two denominators for the new shift
and shows that it vanishes above \(N\).

\subsubsection{Translation at the additional level}
\label{sec:seesaw-tensor-translation-N}

\sectionopening{In this subsection, we express the neighbor sum of Section~\ref{sec:marked-neighbor} in translated vacua at \(N\).}

For each \(w\mid\pi\) take a middle covector
\(y_w=(y_{w,1},\ldots,y_{w,n_{2i+1}})\in\mathbb F_N^{1\times n_{2i+1}}\).
Let \(r_y\) have covector \(\widetilde y_w/N\) there and zero at the
conjugate places, for any integral lifts \(\widetilde y_w\). The linked
representative \(n_y\) has last coordinates
\((\eta_-\bar r_y,-\bar r_y)\) in the two blocks.
At \(w\mid\pi\) the matrix \(\Gamma\) has integral
entries, so that factor of the additive quotient is zero.
At \(\bar w\), write \(a,b\) for the two covectors in the
distinguished coordinates. Column by column, their image modulo the
integral lattice is
\[
             (a/\bar\pi,\bar\eta_-a/\bar\pi).
\]
It equals \(n_y\) modulo the lattice precisely
when \(\overline{y_w}\equiv-\pi\bar\eta_- a\pmod{\bar\pi}\)
in every middle coordinate.

The marked split places have residue
field \(\mathbb F_N\), and \(\pi\bar\eta_-\) is a unit
in the conjugate half. Thus every class occurs once.
In fact \(a=\bar\pi\eta_-\bar r_y\) and
\(b=\bar\eta_-a\) give \(n_y\) exactly. Applying the
inverse arrow product to \(n_y\) gives the shifts
\((-{}^tr_y,-\bar r_y)\). As \(y\) ranges
over all residues this is exactly the original
linked gluing, denoted by \(v_x^{\rm gl}\) when applied
to an upper pair with additional translate \(x\).

The two factors are both supported in the prescribed
last coordinates. The signs may simultaneously be
reversed by \(y\mapsto -y\), which permutes the sum.
All pairings between \(n_y\) and the shift away
from \(N\) vanish. In signed vacuum coordinates the adjoint transport
of a first block \(u\) has phase
\(\psi_{\mathrm{sd},f}(c_{\rm tr}u^*u/2)^2\),
where \(c_{\rm tr}+\bar c_{\rm tr}=1\). This follows
because the norm-minus-one adjoint negates the
Hermitian square, and hence inverts the phase in
one factor. For \(n_y\) the first block is supported
on only one split half, so its Hermitian square
is zero and the phase is one.
The entire sum at \(N\) is retained in \(v_x^{\rm gl}\).

Away from \(N\), let \(b_i\) be the number of
classes of \(g_{\rm nb}L_{\rm def}\) modulo its
intersection with \(L_{\rm def}\). The quotient
injects in the quotient of the lattice of the two
allowed denominators \(\beta,\bar\beta\) by the
integral lattice. Its order divides
\(|\mathcal O_E/(\beta)|^{r_i n_{2i+1}}\), where \(r_i\)
is the sum of the two upper block dimensions
in the pair and \(n_{2i+1}\) is the middle definite
dimension.

This follows coordinate by coordinate
from the form \(\operatorname{diag}(\kappa)\) of
the neighbor there and \(\bar\beta\kappa\) integral.
Put the factor \(b_i\) into the common pair scalar
and assign the \(b_i\) terms coefficients of size
\(b_i^{-1}\), including their phases. Since \(\beta=\pi_M\),
\(\beta\bar\beta=M\) and \([E:\mathbb Q]=2f\), we have
\(|\mathcal O_E/(\beta)|=M^f\). Each arrow denominator off the
twist divides \(M^{f d_j^{\rm H}}\mid B_*\), since
\(d_j^{\rm H}\le n_m^2\). The remaining quotient has
\(b_i\mid M^{f r_i n_{2i+1}}\mid B_*^2\), since
\(r_i\le2n_m\). Thus the product of the three denominators
divides \(B_*^4\).

At the empty twist the absolute coefficient sum of the pair is at most
one under every complex embedding. Write the unshifted zero slice as
\(a_i\,\omega(g_{\rm nb})v_{L_{\rm def}}\). For each of the
\(f\) split pairs above \(N\), the quotient just computed has one
residue coordinate per middle column. Thus
\[
 [L_{\rm def}:L_{\rm def}\cap g_{\rm nb}^{-1}L_{\rm def}]
       =N^{f n_{2i+1}} b_i .
\]
The coefficient of each signed vacuum translate is therefore
\(a_i\Delta(g_{\rm nb})/(N^{f n_{2i+1}}b_i)\). Passing to the
average over the \(b_i\) classes away from \(N\) and to the two
integral vacua multiplies this coefficient by
\(b_i/(\kappa_{2i}\kappa_{2i+1})\), where
\(\kappa_j=s_{\rm vac}^{n_j n_{j+1}}\). The common pair scalar is
\[
       \frac{a_i\Delta(g_{\rm nb})}
       {N^{f n_{2i+1}}\kappa_{2i}\kappa_{2i+1}} .
\]
The linked sum at \(N\) in \(v_x^{\rm gl}\) has coefficient one
on each residue. All factors of the common scalar depend only on the
original pair.

Applying this argument to the tensor in
\eqref{eq:seesaw-evaluated-tensor} gives a fixed nonzero
\(C_0\) and an expansion
\[
       T_\xi=C_0\sum_x b_{\xi,x}v_x^{\rm gl}.
\]
Here \(B_*^{2m}b_{\xi,x}\) is integral at every
coefficient embedding off the twist. Indeed the cut
weights have denominators supported on \(q_\xi\)
and each of the \(m/2\) pairs contributes at most \(B_*^4\).
At the trivial twist the cut sum gives
\[
 \sum_x|\sigma(b_{\varnothing,x})|\le B_*^m
 \qquad(\sigma\in\operatorname{Aut}(\mathbb C)).
\] Terms with coincident translates can be
combined by the triangle inequality.

The expanded tensor is fixed by the original
product of upper levels with the terminal action
one. Each upper-level element acts at the corresponding
definite block in the Bessel Levi. Away from \(N\) the block
action preserves the integral lower lattice. Above \(N\), let
\(g\) belong to the upper level, put \(A=g-I\), and write
\(e\) for the last coordinate vector. By the upper level
condition and unitarity,
\[
 e^tA\equiv0\pmod{\pi_N},\qquad
 Ae\equiv0\pmod{\overline{\pi_N}}.
\]
Indeed \(e^tg^{-1}\equiv e^t\pmod{\pi_N}\), and \(g^{-1}=g^*\).
For an even string the restriction of the glued basis to the
definite block is an integral matrix \(R\).
For an odd string this restriction is \(D_{\overline{\pi_N}}^{-1}R\),
where \(D_z=\operatorname{diag}(1,\ldots,1,z)\) and \(R\) is integral,
by the last coordinate of the glued basis.
Thus the difference of the lower action from the identity is
\(R^*AR\) or \(R^*D_{\pi_N}^{-1}A D_{\overline{\pi_N}}^{-1}R\),
respectively. In the latter matrix the last diagonal entry of
\(A\) is divisible by \(N\), since \((\pi_N)\) and
\((\overline{\pi_N})\) are coprime. Both matrices are integral;
the same calculation for \(g^{-1}\) proves lattice preservation.

The embedded element belongs to \(B_j^0=R_j(A_f)\cap K_j^\circ\)
at each intermediate stage by this integral computation and the
definite-block action. It therefore permutes the cut classes in
\(\Omega_j\), a union of left \(B_j^0\)-orbits. The integer \(d_j\)
is constant on each such orbit. At the first stage the action permutes
the chosen level classes. Equivariance
of the two-slice evaluation gives this upper
action on each summand, on both occurrences of
every shared index. Thus it preserves the measured
sum. Before applying the linked sum at \(N\), write each
additional shift as \(x=x^{\rm lev}+x^{\rm away}\), with
\(x^{\rm lev}\) supported above \(Mq_\xi\) and \(x^{\rm away}\)
outside those places. The supports are disjoint and stable under
conjugation, so the Heisenberg pairing of the two parts is zero.
The integral shift \(x^{\rm away}\) fixes the original vacuum, giving
\(\rho(x)v_L=\rho(x^{\rm lev})v_L\) on each arrow. Applying the same
linked sum to these equal tensors preserves the evaluated tensor.

Apply Section~\ref{sec:seesaw-normalization} to
\eqref{eq:seesaw-measured-chain} with this tensor. Put
\(a_{\rm ss}=c_{\rm meas}C_0/B_*^{2m}\) and take
\[
 (c_{\rm ss},\Psi_\xi(x))=
 \begin{cases}
  (a_{\rm ss},B_*^{2m}b_{\xi,x}) & a_{\rm ss}\ne0,\\
  (1,0) & a_{\rm ss}=0 .
 \end{cases}
\]
In the second case \(c_{\rm meas}=0\) since \(C_0\ne0\).
In both cases \(c_{\rm ss}\ne0\), and the measured identity gives
\[
 L_\xi(c_{\rm ss}^{-1}\Pi\phi)
     =\mathcal U_\xi\!\left(\sum_x\Psi_\xi(x)v_x^{\rm gl}\right)\phi
                   \qquad(\phi\in S).
\]
The scalar is common to all twists and the tensor for each twist
works for every source form.
For the empty twist
\[
            \sum_x|\sigma\Psi_\varnothing(x)|
                   \le B_*^{3m}=M^{3fm n_m^2}
\]
for every complex embedding \(\sigma\).
The resulting upper lift evaluates the same
source and uses the same terminal branching as
\(L_\xi\Pi\). The equality on the original
ramified source is now in integral tensor form.

\subsection{The comparison at the additional ramified place}
\label{sec:marked-N-lift}

\sectionopening{In this subsection, we compare the two integral realizations at \(N\)
for the tensor of Section~\ref{sec:seesaw-integral-tensor}. The
comparison gives an integral submodule of the ramified source on which
the local theta estimate holds uniformly.}

Use the spaces \(X_j\), their original finite levels, and the
norm equation \(\pi\bar\pi=N\).
These are the upper definite groups and original glued
vacua of Section~\ref{sec:seesaw-integral-tensor}. Fix an \(N\)-adic embedding
\(\jmath\). Put \(P=\Sigma_N\), the set of conjugates of the
places induced by \(\jmath\) and the marked infinite
embeddings. Put \(S=\{w:w\mid\pi\}\). Each of \(P,S\) contains
one place from every conjugate pair over \(N\), and at each
such place the completion and the residue field are
\(\mathbf Q_N,\mathbf F_N\).

For this coefficient embedding, let \(e=e_{\rm last}\) and define
the unitary adelic point \(\delta_j=\delta_j(P)\) by
\[
 (\delta_j)_w=\operatorname{diag}\bigl(I_{n_j-1},
              N^{\mathbf1_{w\in S}}\bigr),\qquad
 (\delta_j)_{\bar w}=\bigl((\delta_j)_w^*\bigr)^{-1}
              \qquad(w\in P).
\]
It is the identity away from \(N\). At \(w\in P\) it gives a basis of the lattice \(L_{j,w}\) whose
last coordinate is divisible by \(\pi\). In these bases the original
local level fixes \(e\) modulo \(N\). Write \(\rho_j\) for right
translation by the unitary embedding of a matrix at \(P\),
conjugated by \(\delta_j\). The conjugate coefficient embedding uses
\(\bar P\) with the same original level and the same \(S\).

Let
\[
 B=\prod_{w\in P}\mathbf F_N,\quad
 D_j=\operatorname{diag}(1,\ldots,1,N^{-1}),\quad
 \psi_N(y)=\psi_0(-y/N).
\]
In this notation \(D_j\) acts at all of \(P\) and is interpreted
in the appropriate rank. The last formula uses the marked
self-dual character and the reduction at \(P\), so it
is unchanged by changing an integral lift of \(y\).
All functions of a residue matrix below are extended by
zero off the integral matrices.

\smallskip
\subsubsection{Translation laws and the ramified sum}
\label{sec:ramified-translation-sum}

\sectionopening{In this subsection, we apply the local oscillator action to the summands of Proposition~\ref{prop:measured-seesaw}.}

Let \(\Lambda_P\) be the integral matrix lattice in the split
Schr\"odinger model at \(P\), and normalize \(dT\) by
\(\operatorname{vol}(\Lambda_P)=1\). For a factorizable finite
Weil vector \(v_j=f_P\otimes v^P\), insert \(\Phi\) by the map
\[
 f_P\otimes v^P\longmapsto
    \left(\int_{\Lambda_P}f_P(T)\,dT\right)\Phi\otimes v^P .
\]
This takes the coefficient of the unit vacuum
\(\mathbf1_{\Lambda_P}\) at \(P\) and extends linearly to all finite
Weil vectors. Write \(L_j(\Phi)\) for the lift of this datum in the
\(L_j,L_{j+1}\) coordinates. For \(a,b\) invertible over the local
integers, the laws are
\begin{align}
 \rho_{j+1}(b)L_j(\Phi(bT a))\rho_j(a)&=L_j(\Phi(T)),\label{eq:marked-N-law-one}\\
 \rho_{j+1}(D_{j+1})L_j(\mathrm{cov}_e)
 &=\gamma_j L_j(\mathrm{col}_e)\rho_j(D_j).\label{eq:marked-N-law-two}
\end{align}
Here \(\mathrm{cov}_e(T)=\mathbf1_{\bar T_{\rm last\,covector}=e^t}\)
and \(\mathrm{col}_e(T)=\mathbf1_{\bar T e=e}\) on integral
matrices. The split Schr\"odinger action reads \(T\mapsto
b^{-1}Ta\); a change of this variable in the theta pairing
takes the character factor
\[
 \frac{\chi_j(\det a)|\det a|_P^{-n_{j+1}/2}}
      {\chi_j(\det b)|\det b|_P^{-n_j/2}},
 \qquad \chi_j=\text{base change of the \((j+1)\)-st lift character}.
\]
This formula follows from the split action on a test function
and right translation in the source integral for the lift.

It gives \eqref{eq:marked-N-law-one} since the characters
are unramified there. The equality of functions
\(\mathrm{cov}_e(T)=\mathrm{col}_e(D_{j+1}TD_j^{-1})\)
includes their supports. In blocks the change sends
\(\left(\begin{smallmatrix}A&b\\c&d\end{smallmatrix}\right)\) to
\(\left(\begin{smallmatrix}A&Nb\\c/N&d\end{smallmatrix}\right)\).
Testing the last column and integrality therefore tests
\(c\equiv0,\ d\equiv1\bmod N\) and integrality of \(T\).
The determinant character factor in \eqref{eq:marked-N-law-two}
uses \(a=D_j^{-1}\) and \(b=D_{j+1}^{-1}\) in
\(T\mapsto b^{-1}Ta\). Both determinants have component \(N\) at each
place of \(P\), so their character values cancel and
\[
 \gamma_j=(N^{-|P|})^{-n_{j+1}/2+n_j/2}
          =N^{|P|(n_{j+1}-n_j)/2},\qquad |\gamma_j|_N\le1 .
\] Conjugation by
\(\delta_j\) in these calculations uses the same change on
the datum and the source action. Thus the source and target
gauges in the laws refer to \(\delta_j,\delta_{j+1}\).

A ramified source vector \(u\) on the original level has
zero mean at each marked scalar group over \(N\). For each
\(w\in P\) write \(u=(1-\rho_j(c_w))u_w\), using a generator
of that local cyclic residue unit group in the scalar action,
supported at \(w\) and its conjugate. The identity follows
by inverting \(1-\rho_j(c_w)\) off the fixed summand of the
finite cyclic action. At \(j=0\) the source marking is defined
using \(S\), and at \(w\in P\) it reads through the member of
\(S\) in the same conjugate pair.

Conjugation by \(\delta_j\)
does not change a scalar. Every \(L_j(\Phi)\) for a residue
function carries the difference form of ramification to the
target by \eqref{eq:marked-N-law-one}, taking opposite
scalar changes of variables. Moreover, if the datum is
invariant under scaling \(T\) at one place \(w\), then it
annihilates such a difference at \(w\). This applies to the
indicator that a given matrix column or covector reduces to a
vector that vanishes at \(w\). It also applies to the datum
that a specified matrix entry vanishes there.

For a residue column \(y\) in the target let
\(C_y(T)=\mathbf1_{\bar T e=y}\), and for a column in the
source let \(H_y(T)=\psi_N(e^t\bar T y)\), with the integral
support in both cases. Write \(L_j^{\rm d}=L_j(C_e)\).
For the double lift the middle vector \(y\) must be
primitive, meaning nonzero in each residue field. The other
terms in \(\sum_y L_{j+1}(H_y)L_j(C_y)u\) vanish by the
ramified difference property. For primitive \(y\) choose
\(k\) integral invertible with \(\bar k e=y\) by extending
the column to a basis in every residue field and lifting.
The two laws for its insertion in the middle are
\[
 L_j(C_y)u=\rho_{j+1}(k)L_j^{\rm d}u,\qquad
 L_{j+1}(H_y)\rho_{j+1}(k)=L_{j+1}(H_e).
\]
These follow from \eqref{eq:marked-N-law-one}, since
\(\overline{kT}e=\bar k(\bar T e)\) and
\(e^t\overline{T k} e=e^t\bar T y\).
Summing gives
\[
 \sum_y L_{j+1}(H_y)L_j(C_y)u
       = c_{\rm prim}\,L_{j+1}(H_e)L_j^{\rm d}u,
 \qquad c_{\rm prim}=(N^{n_{j+1}}-1)^{|P|}.
\]

Define the same-level operator
\[
 U_j=\sum_{y:\,y_{\rm last}\in B^\times}
        \psi_N(y_{\rm last})\rho_j(D_j k_y),
\]
where the integral invertible \(k_y\) has both last column
\(y\) and last covector \(y^t\) modulo \(N\). For \(y=(v,t)\)
with \(t\) a unit the residue matrix
\(\left(\begin{smallmatrix}1+vv^t/t&v\\v^t&t\end{smallmatrix}\right)\)
has determinant \(t\) by the Schur complement and is such
a lift modulo \(N\). The actual \(U_j\) uses the marked
choice of the lifts. For the actions on mirabolic fixed
vectors only their last columns matter. Conjugating a
mirabolic \(h\) by \(D_j^{-1}\) makes an integral matrix
\(D_j^{-1}hD_j\) whose residue last covector is \(e^t\). Left
multiplication by that matrix permutes the residue \(y\)
with unit last entry, preserving their last entries.
The error after replacing \(k_y\) by the chosen \(k_{\bar
{D_j^{-1}hD_j}y}\) fixes the last column. This proves that
\(U_j\) preserves the original mirabolic fixed vectors.
It commutes with the original level away from \(N\) by
disjoint support. It preserves ramification because it
commutes with the unit scalar actions.

At a ramified source vector one may omit matrices with
nonunit corner from the function \(H_e\), by decomposing
that function according to the corner and using the scalar
difference property at a place where the corner is zero.
Sort the remaining function first by its last column \(y\)
and then, in a separate expression, by its last covector \(y^t\).
Using \eqref{eq:marked-N-law-one} in both sorts and
\eqref{eq:marked-N-law-two} for the covector indicator gives
\[
 \rho_{j+1}(D_{j+1})L_j(H_e)u
     =U_{j+1}L_j^{\rm d}u
     =\gamma_j L_j^{\rm d}U_ju.
\]
These are identities of the same theta lift, so no change of
integral structures occurs when they are used in succession.

\smallskip
\subsubsection{The direct lift at the ramified place}
\label{sec:ramified-direct-lift}

\sectionopening{In this subsection, we identify the gluing of the summed tensors in Section~\ref{sec:ramified-translation-sum}.}

At \(N\) the normalized vacuum projects to the integral
box. In the model at \(P\), the original gluing from \(S\)
is the sum of the tensors
\[
 C_y(T A_j)\otimes H_y(B_{j+2}R),\qquad y\in B^{n_{j+1}},
\]
where \(A_j=\operatorname{diag}(1,\ldots,1,N)\) on \(P\cap S\)
and \(B_{j+2}=\operatorname{diag}(1,\ldots,1,N)\) on
\(P\setminus S\), both with the identity elsewhere.
Write \(t_w=T_we\) and \(r_w=e^tR_w\). With all other entries integral,
the two support conditions and the original residue class \(b\) are
\[
\begin{array}{c|c|c}
 w & \text{integral entries} & \text{class at the member of }S\\ \hline
 P\cap S & Nt_w,\ r_w & b_w=Nt_w\bmod N\\
 P\setminus S & t_w,\ Nr_w & b_{\bar w}=\overline{Nr_w}^{\,t}\bmod N .
\end{array}
\]
Indeed the original translates require \(t_w-b_w/N\) integral
in the first case and \(r_w-\bar b_{\bar w}^{\,t}/N\) integral
in the second. In either case the surviving factor is
\(\psi_{N,w}(Nr_wt_w\bmod N)\), where \(\psi_{N,w}\) is the
local factor of \(\psi_N\). Thus on the common support the column
\(y=(T A_j)e\bmod N\) and the covector
\(e^t(B_{j+2}R)\bmod N\) give the asserted character pairing. In both split coordinates the semicharacter on the translations used in
gluing is one, since each individual translation is
supported in a split isotropic half. The Fourier
interchange uses the self-dual integral box of volume
one. This is the pointwise identity of the glued test
function on integral supports with the stated last
coordinate denominators.

Moving \(A_j,B_{j+2}\) through the lift by the same split
Weil action cancels the middle \(\delta_{j+1}\) translations.
At the ends it gives the existing \(L_j,L_{j+1}\) in
the \(L\)-bases, followed by \(\rho_{j+2}(D_{j+2})\).
With \(\chi_j\) the character of the \((j+1)\)-st lift as above,
the scalar for this pair is
\[
 g_{j,\xi,\jmath}
 =\chi_j(\det A_j)\chi_{j+1}(\det B_{j+2})
   |\det A_j\det B_{j+2}|_P^{-n_{j+1}/2}.
\]
Each \(w\in P\) occurs in exactly one determinant. Through the marked conjugate embedding
a factor \(N\) on \(P\) reads as \(N^{-1}\) in the norm-one
determinant.

The algebraic character formula therefore
gives an \(N\)-adic factor at most \(N^{2b}\) there,
because the lift weight at that embedding is \(\le2b\)
and the modulus power has \(N\)-adic norm \(\le1\).
It follows that \(|\jmath(g_{j,\xi,\jmath})|_N\le N^{2fb}\).
The tame twist has weight zero. Its unramified local factors at
these uniformizers are roots of unity, so they contribute
\(N\)-adic units. For the reading \(\jmath\circ\mathrm{conj}\)
use \(\bar P\) and its partition by the same \(S\). Both
local bounds hold with that reading.
Apply the ramified summation and commute \(U\) through the
direct lifts one at a time.

All intermediate vectors remain ramified. At the \(i\)-th pair,
commuting through the preceding lifts contributes
\(\prod_{j=0}^{2i+1}\gamma_j=N^{|P|(n_{2i+2}-n_0)/2}\).
For the fixed twist and coefficient reading set
\[
 c_{\xi,\jmath}=
 \prod_{i=0}^{m/2-1}g_{2i,\xi,\jmath}
    (N^{n_{2i+1}}-1)^{|P|} N^{|P|(n_{2i+2}-n_0)/2}.
\]
Since the ranks increase, \(|\jmath(c_{\xi,\jmath})|_N\le N^{mfb}\)
uniformly in \(\xi\).
Thus on the ramified source
\[
 \mathcal U_\xi(\Psi)(u)
 =\mathrm{res}_{Y_m}\left(
 c_{\xi,\jmath}\sum_x\Psi_\xi(x)\,
          L_{m-1,x}^{\rm d}\cdots L_{0,x}^{\rm d}
                      U_0^{m/2}u\right).
\]
Here each \(L_{j,x}^{\rm d}\) uses the same translate of the
normalized vacuum as the \(x\)-term of the original chain.
The permitted translates are vacuum-projected above \(N\)
before gluing, as given by admissibility of the chain.

To bound a direct lift, start in the standard gauges at \(1\).
Put \(e_j,e_{j+1}\) for the last column vectors in the source and
target. Character orthogonality in the last column gives
\[
 C_e(T)=\frac{1}{N^{|P|n_{j+1}}}
       \sum_{\ell\in B^{1\times n_{j+1}}}
          \psi_N\bigl(\ell(\bar T e_j-e_{j+1})\bigr)
       \qquad (T\in\Lambda_P),
\]
with value zero off \(\Lambda_P\). Each local character is
nontrivial on \(\mathbf F_N\). Hence \(N^{|P|n_{j+1}}\), which
divides \(N^{[E:\mathbf Q]n_jn_{j+1}}\), clears every coefficient.

Multiplication by a character of
these residue variables is a Heisenberg translate by
a vector with at most simple poles at the conjugate
places \(\bar P\), by the self-dual pairing. For the
projected vacuum the original translate is either
integral above \(N\), or the projection is zero.
All induced places in \(\bar P\) lie above the prime
\(\mathfrak n\) of \(K\) defined by the coefficient embedding \(\jmath\).
Write \(\beta=(1+\sqrt{-d})/2\). Since
\(\mathcal O_K/\mathfrak n=\mathbf F_N\), choose \(c_0\in\mathbf Z\)
lifting the reduction of \(\beta\) and put \(\delta=\beta-c_0\). Then
\[
    \delta\in\mathfrak n,\qquad
    \bar\delta\equiv\bar\beta-\beta=-\sqrt{-d}
                            \not\equiv0\pmod{\mathfrak n}.
\]
Thus \(v_{\mathfrak n}(\delta)\ge1\) and
\(v_{\bar{\mathfrak n}}(\delta)=0\). The first inequality clears
every simple pole over \(\bar P\), while
\(\lvert\jmath(\bar\delta d)\rvert_N=1\).
For the opposite reading \(\jmath\circ\mathrm{conj}\), the pole
set is \(P\), above \(\bar{\mathfrak n}\); taking \(\bar\delta\)
gives the same unit multiplier at that reading. Apply Section~\ref{sec:marked-integral-sections-ordinary-jets}
to the normalized standard
vacuum translated by \(z\) with \(\delta z\) integral.
At its original scale the required gauge factor is
\((|\jmath(\pi_M)|_N/|\jmath(\bar\delta d)|_N)^{\#\text{boxes}}
\le1\).
After dividing by the Fourier clearing factor, the
direct gauge contribution is at most \(N^{2fn_jn_{j+1}}\le N^{fb}\).

The standard-gauge assertion bounds the kernel at every
pair of finite points. Indeed choose rational translates
of the two points independently so that their finite
coordinates above \(N\) are integral. This is possible
by weak approximation on the two unitary groups,
using their rational Cayley charts. At the integral representatives
the action at each \(w\in P\) has the form \(T\mapsto b_w^{-1}T a_w\)
with \(a_w,b_w\) integral and invertible. It preserves the integral
matrix lattice. If \(a_{w,0},b_{w,0}\) are the two reductions, the
transported column condition is
\[
       \bar T a_{w,0}e_j=b_{w,0}e_{j+1}.
\]
The same character expansion applies to this equation. Its linear
forms remain integral in the residue coordinates, and its constant
phases are roots of unity. Thus the Fourier clearing factor remains
\(N^{|P|n_{j+1}}\), and the translating vectors still have at most simple
poles at \(\bar P\). The unramified character factors above \(N\)
are units. For the action away from \(N\), let \(A\) denote its
extension by the identity above \(N\) and \(L\) the vacuum lattice.
The finite Weil expansion sums over \(L/(L\cap A^{-1}L)\).
Its order is prime to \(N\), and representatives \(y\) can be
chosen zero above \(N\). The Weil multiplier and pair characters
are \(N\)-adic units by the character calculation in
Section~\ref{sec:marked-gauge-at-M}, applied to the finite
action with identity components above \(N\). Each translated
vacuum therefore has shift \(A(z+y)\) with the original component
\(z\) above \(N\). After multiplication by \(N^{|P|n_{j+1}}\)
the whole datum belongs to the span over the coefficient valuation
ring of vacua whose shifts are cleared by the same \(\delta\) above \(N\).
The ordinary jet bound of
Section~\ref{sec:marked-integral-sections-ordinary-jets} now applies
at the integral representatives. Rational covariance transports
it back in the Weyl gauges of the original points.
Translating the datum by \((\delta_j,\delta_{j+1})\)
replaces the two gauges by those at \(g\delta_j\) and
\(h\delta_{j+1}\). In particular, writing \(\|v\|_a\)
for the gauge at \(a\), the direct kernel satisfies
\[
 \|K_{j,x}^{\rm d}(g,h)v\|_{h\delta_{j+1}}
          \le N^{fb}\|v\|_{g\delta_j}
                       \qquad\text{for every }g,h .
\]

To sum the products of these kernels, project the
glued tensor onto the original integral vacuum above
\(N\) in each factor. This is the product of the
mass-one additive averages defining the original
vacuum projections. For a nonzero linked residue choose a pair with
\(y_w\ne0\), \(w\in S\). If \(w\in P\), the first vacuum is
translated by a nonintegral column \(-\widetilde y_w/N\), so its
support is disjoint from the integral box. If \(\bar w\in P\),
the same translation multiplies the integral box by a nontrivial
character of mean zero. Only \(y=0\) survives, with coefficient one
and the original vacuum translates. The projected tensor is
\[
 \sum_x \Psi_\xi(x)\bigotimes_{j=0}^{m-1} V_j(x),
\]
where \(V_j(x)\) denotes the original translated
vacuum. The original levels preserve the projection
lattices and their probability Haar, so covariance
makes the projection commute with their simultaneous
action. In particular the displayed tensor is
jointly invariant. The direct insertions also commute
with this action. In their conjugated bases the
original levels preserve the integral box, and the
test \(\bar T e=e\) is equivalent to
\(b^{-1}\bar T a e=e\) for the two residue actions.
Hence the tensor with the direct insertions is
jointly invariant under the same levels.

Let \(u=U_0^{m/2}\varphi\) have unit gauge at
\(g\delta_0\) for every \(g\), as required by the
definition of the preimage lattice. For a fixed
terminal point \(g_m\) the product integral of the
\(m\) kernels, summed with \(\Psi_\xi(x)\), is
\[
 \sum_{(g_j)_{j<m}}\sum_x \Psi_\xi(x)
      K_{m-1,x}^{\rm d}(g_{m-1},g_m)\cdots
      K_{0,x}^{\rm d}(g_0,g_1)u(g_0).
\]
Indeed simultaneous level invariance makes the
contracted integrand constant on each product of the
original level classes. Their stabilizers are trivial
at the old odd principal level and the class masses
in the mean integrals are one. Since \(N\) is prime
to the twist modulus, \(|\jmath(\Psi_\xi(x))|_N\le1\).
The \(m\) bounds multiply to \(N^{mfb}\), and the
ultrametric inequality gives that same bound for
the entire sum in the gauge at \(g_m\delta_m\).
Multiplication by \(c_{\xi,\jmath}\) gives the bound
\(N^{2mfb}\) before restriction.

For \(h\in U(Y_m)(\mathbb A_{F_0,f})\) put
\(\widetilde h=\operatorname{diag}(h,1)\in U(X_m)(\mathbb A_{F_0,f})\).
Let \(w_\tau\) be the place induced by \(\jmath\circ\tau\), and put
\(\chi_\tau=\mathbf1_{\bar w_\tau\mid\pi}\). The weight embedding
reads the component at \(\bar w_\tau\), where
\((\widetilde h\delta_m)^{-1}\) has blocks \(h^{-1}\) and
\(s_\tau=N^{-\chi_\tau}\). By Lemma~\ref{lem:terminal-branching-norm}
the last-coordinate exponent of \(B_Y\) is
\(B_\tau=|\mu(X_m)_\tau|-|\mu(Y_m)_\tau|=a_\tau-mh_0\).
The split factorization \(\pi\bar\pi=N\) gives
\[
 \left|\jmath\!\left(\prod_\tau\tau(\bar\pi)^{-B_\tau}\right)\right|_N
     =\left|\prod_\tau s_\tau^{B_\tau}\right|_N .
\]
Indeed both sides are \(N^{\sum_\tau\chi_\tau B_\tau}\), for
either sign of \(B_\tau\). Replacing \(\jmath\) by
\(\jmath\circ\mathrm{conj}\) replaces \(\chi_\tau\) by
\(1-\chi_\tau\) on both sides. Thus
\[
 u_{\jmath}=
     \jmath\!\left(\prod_\tau\tau(\bar\pi)^{-B_\tau}\right)
                 \prod_\tau s_\tau^{-B_\tau},
 \qquad |u_{\jmath}|_N=1 .
\]
In the transported gauges the restriction is \(u_{\jmath}B_Y\)
at this reading. The integer matrix \(B_Y\) is a contraction, so
for the upper lift \(\Phi\) just bounded,
\[
 \|(\operatorname{res}\Phi)(h)\|_h
       \le \|\Phi(\widetilde h)\|_{\widetilde h\delta_m}
       \le N^{2mfb}
       \qquad\bigl(h\in U(Y_m)(\mathbb A_{F_0,f})\bigr).
\]
This is the unit-base gauge bound at every terminal point. Its logarithmic contribution satisfies
\[
 e_N\log N=2mfb\log N=O(fm^2bB)=O(faB)=o(faB^3),
\]
by \(\log N=O(mB)\), \(m^2\le4x\), and \(a=xb\), as in
Lemma~\ref{lem:total-local-denominators}.

\subsubsection{Integral clearing on the original source}
\label{sec:ramified-source-clearing}

\sectionopening{In this subsection, we bound the colength required for the direct lift of Section~\ref{sec:ramified-direct-lift}.}

Keep the coefficient embedding \(\jmath\) above \(N\).
Set \(\Delta_N=D_0^{-1}\) on the \(P\) half and use its inverse
conjugate transpose on the other half. Thus the dual point
is \(\delta_0^\vee=\delta_0\Delta_N^{-1}\).
At a place in \(P\cap S\) the original \(\delta_0\)
has last entry \(N\); on \(P\setminus S\) it is the
identity. Every embedding in the coefficient gauge
reads the point through \(P\). Therefore
\((\delta_0^\vee)^{-1}\) acts in the Weyl gauge by integral
diagonal matrices. The source representation is polynomial,
with determinant exponent zero, so the unit gauge at \(1\)
implies the unit gauge at \(\delta_0^\vee\).

For a class representative \(c\) of the original source
let \(K_N\) be the product of the integral groups above \(N\).
Choose a rational unitary point \(\gamma_c\) such that
\[
      \gamma_c c\delta_0^\vee\in
                    K_N\cap\Delta_N K_N\Delta_N^{-1}.
\]
Weak approximation here follows from the Cayley transform
\(X\mapsto(1-X)(1+X)^{-1}\) on skew-Hermitian matrices.
The chart is dense in each local unitary group and
the coefficients of \(X\) can be approximated at the finitely
many places.

The required condition is open and nonempty
as a condition on \(\gamma_c\) over the local fields.
Put \(r_c=\gamma_c c\), so \(r_c\delta_0^\vee\in K_N\)
and \(r_c\delta_0\in\Delta_N K_N\).
For \(k\) in the original source level,
\(\delta_0^{-1}k\delta_0\) is integral above \(N\)
and fixes the last column on reduction in \(P\).
At \(P\cap S\) this follows by conjugating the original
condition on the last covector, which divides the lower left block
by \(N\) and multiplies the upper right by \(N\).

At \(P\setminus S\) it follows by applying the condition on the last covector to \(k^{-1}\) on the other half and taking
the inverse conjugate transpose in the unitary coordinates.
Both coordinates have unit determinant. Thus the unit
gauges at the two points are tested in the same class
bases \(r_c\), with the indicated diagonals. Rational
equivariance transports these tests to arbitrary representatives.

For a Weyl basis index \(I\) let \(w_I\) be the total
degree in the last variable over all embeddings. Unit
gauge at \(\delta_0^\vee\) gives integral coordinates,
and unit gauge at \(\delta_0\) requires them to belong
to \(N^{w_I}R_{\jmath}\), where
\[
 R_{\jmath}=\{a\in\overline{\mathbf Q}_N:v_N(a)\ge0\}
          =\jmath(\mathcal O_{\jmath}).
\]
Indeed the evaluated class coordinates of the given tuple, and
of each of its \(U_0\)-iterates, lie in
\(\jmath(\mathbf C)=\overline{\mathbf Q}_N\). The integral
coordinate tests computed in \(\mathbf C_N\) therefore give
the indicated divisibilities in \(R_{\jmath}\).
For a finite tuple of vectors impose these conditions
one covector at a time. In a nonzero covector choose a coefficient
of least valuation, clear the other coefficients by
integral column operations, and multiply the remaining
column by \(N^{w_I}\). Every ratio used to clear another
coefficient by this pivot has nonnegative valuation and lies in
\(R_{\jmath}\). The resulting column operations thus pull
back to \(\mathcal O_{\jmath}\). A zero covector already
satisfies the condition.

The operations preserve all preceding
divisibility against covectors. The determinant contribution is at most
\[
             h_{\rm deg}=\sum_{c,I}w_I\le d_Xfa/k ,
\]
where \(d_X\) is the dimension of the full original source.
Indeed the sum of the degrees in each variable is the
same, by permuting the diagonal in the Weyl representation.
Summing the degrees over all \(k\) variables gives at most
\(fa\) for each \((c,I)\). The source level is free:
a stabilizer at an old odd distinguished prime lies in the
torsion-free principal subgroup proved in
Section~\ref{sec:marked-norm-line}.

The right translation in \(U_0\) at \(y\) is by
\(u_y=\delta_0^\vee k_y\delta_0^{-1}\).
Thus \(u_y\delta_0=\delta_0^\vee k_y\) differs from
\(\delta_0^\vee\) by an integral invertible right factor
above \(N\). For an arbitrary point \(g\) the gauge of
the corresponding term \(u(g u_y)\) at \(g\delta_0^\vee\)
is precisely its gauge at \(g u_y\delta_0\).
The coefficient \(\psi_N(y_{\rm last})\) is a unit.
It follows that \(U_0\) takes the unit-gauge module at
\(\delta_0\) into the one at \(\delta_0^\vee\).
The previous clearing step, applied first to the original
tuple and then to the tuple at each \(U_0\)-iterate, gives
contribution \((m/2+1)h_{\rm deg}\) to obtain unit gauge at
\(\delta_0\) after \(m/2\) iterations. Each clearing acts
on the original tuple by linearity. Since \(a=xb\) and
\(k\ge x\) for sufficiently large \(x\), the contribution is
at most \(mf bd_X\). Intersecting this preimage with
the original ramified source preserves this clearing
bound: every operation is an integral linear combination
of the original ramified columns.

The preimage is fixed by the level and \(\jmath\)
before choosing the twist or translated arrow data.
The gauge loss bound \(2mf b\) has zero saving at \(N\)
since \(N\ge x_1\). The separate branching factor at
infinity occurs in the norm calculation, with the
same branching exponent \(B_\tau=a_\tau-mh_0\).

\section{Integral theta sections and local derivatives}
\label{sec:local-theta-derivatives}

\sectionopening{In this section, we bound the derivatives of the integral theta sections occurring in
Section~\ref{sec:measured-theta-tensor}. The exceptional primes require the
additional Hecke calculation in Section~\ref{sec:exceptional-hecke-analysis}.}

\subsection{Integral sections and ordinary jets}
\label{sec:marked-integral-sections-ordinary-jets}

\sectionopening{In this subsection, we construct an integral CM model and control the
derivatives of translated theta sections in that model. The derivative
estimate applies to the translates in
Section~\ref{sec:seesaw-integral-tensor} and retains their actual
translation denominators.}

Let \(K=\mathbb Q(\sqrt{-d})\), with \(d\) prime and \(d\equiv7\bmod 8\).
Write \(d_K=|\operatorname{disc}(K)|=d\) and
\(\beta=(1+\sqrt{-d})/2\). Let \(\Lambda=\Omega_0\mathcal O_K\), with \(\Omega_0=\omega_0\) the period used in the proof of \eqref{eq:upper-CM-jet-transport}, for the marked CM lattice, \(A\) for its area, and \(t\) for its marked half-period. Modulo \(\Lambda\), the three nonzero points of order two are \(t,\beta t,\bar\beta t\). The scale is fixed by \(\wp''(t)=2\). Put
\[
 x(z)=\wp(z+t)-\wp(t),\quad
 a_1^2=12\wp(t),\quad
 y(z)=\tfrac12(\wp'(z+t)-a_1x(z)).
\]
The equation and differential relations are
\[
 y^2+a_1xy=x^3+x,\qquad
 x'=2y+a_1x,\qquad y'=1+3x^2-a_1y.
\]
For every ideal class and every normalization at a
half-period \(u_i\), the equation in completed-square
coordinates is \(Y^2=X(X^2+3e_i X+1)\).

Its invariant is
\[
 j=256\,\frac{((3e_i)^2-3)^3}{(3e_i)^2-4}.
\]
Complex multiplication makes \(j\) algebraic
\cite[Theorem~12.8]{MilneMF}, so each normalized \(e_i\) and \(a_1\)
is algebraic. The coordinates of the torsion points are
algebraic as well, since the multiplication maps are
defined over \(\overline{\mathbb Q}\).
The analytic origin \(z=0\) corresponds to the point \(T=(0,0)\)
on this equation, and \(z=t\) to the point at infinity. Thus the
invariant differential in this translated coordinate is
\[
 \frac{dx}{2y+a_1x}
    =\frac{dy}{1+3x^2-a_1y}=dz .
\]
The second denominator is one at \(T\), so \(y\) is the local
parameter there, with \(y(0)=0\) and \(y'(0)=1\). Fix a coefficient place \(\kappa=(p,\iota)\) as in
Section~\ref{sec:notation-determinants}, and put \(R=\mathcal O_{\mathbb C_p}\).
In the Taylor series below
\(\iota_p:\mathbb C\xrightarrow{\iota}\overline{\mathbb Q}_p
 \hookrightarrow\mathbb C_p\) acts on each coefficient separately.

\smallskip
\indent\textit{The discriminant at all primes.}
Let \(e_i\) range over the three half-period values on a CM lattice of any ideal class. If \(u_i\) is the corresponding half-period, set
\[
 s(u_i)=16\frac{(e_j-e_k)^2}{(e_i-e_j)(e_i-e_k)}\qquad(\{i,j,k\}=\{1,2,3\}).
\]
This expression is invariant under homothety. The identity
\(\wp''(u_i)=2(e_i-e_j)(e_i-e_k)\) shows that \(s(u_i)\) is the discriminant after normalizing \(\wp''(u_i)=2\). Taking a common denominator in the sum and multiplying the three expressions gives
\[
 \sum_i s(u_i)=-48,\qquad \prod_i s(u_i)=-2^{12}.
\]
For the quotient by the point \(u_i\), translate \(e_i\) to zero. In the equation \(Y^2=X(X^2+aX+b)\) one has \(a=(e_i-e_j)+(e_i-e_k)\), \(b=(e_i-e_j)(e_i-e_k)\). The quotient by \((0,0)\) has equation \(Y^2=X(X^2-2aX+a^2-4b)\), with dual kernel \((0,0)\). Indeed, the isogeny is given off the kernel by
\((X,Y)\mapsto(X+a+b/X,Y(1-b/X^2))\), as substitution in the equations verifies. The other two old half-periods map to \((0,0)\). Hence the two values of \(s\) at the original and dual kernels are \(16(a^2-4b)/b\) and \(2^8b/(a^2-4b)\), respectively.

Index a family of CM lattices by the ideal classes \(c\), including the original lattice in its own class. Since \(2\) splits in \(K\), the module
\((\tfrac12\mathfrak a)/\mathfrak a\) of any invertible ideal
\(\mathfrak a\) is free of rank one over
\(\mathcal O_K/(2)=\mathbb F_2\times\mathbb F_2\). Choose for \(t\)
in each class its unique element nonzero in both summands.
The idempotents \(\beta,\bar\beta\) give the other two nonzero
points. Homotheties preserve these three choices. The quotient by \(\beta t\) replaces an ideal \(\mathfrak a\) by \((1,\beta/2)\mathfrak a\) and carries \(\bar\beta t\) to the nonzero \(\bar\beta\)-half-period of the quotient. In fact \(\beta\) is the projection to the line generated by \(\beta t\) on \(\frac12\mathfrak a/\mathfrak a\), so this is the indicated quotient lattice.

Use \(g\) for the class of \((1,\beta/2)\). With \(s_c,s'_c,s_{0,c}\) the values at \(\beta t,\bar\beta t,t\), the product calculation gives
\[
 s_c s'_{gc}=2^{12},\qquad s_{gc}s_{0,gc}=-s_c.
\]
If \(|s_c|_p>1\), then \(|s'_{gc}|_p\le1\), \(|s_{gc}+s_{0,gc}|_p\le1\), and \(|s_{gc}s_{0,gc}|_p=|s_c|_p>1\). The ultrametric inequality gives \(|s_{gc}|_p=|s_{0,gc}|_p=|s_c|_p^{1/2}>1\). Iterating around the finite cycle contradicts \(|s_c|_p>1\). Interchanging \(\beta,\bar\beta\) proves \(|s'_c|_p\le1\). The sum shows \(|s_{0,c}|_p\le1\), and multiplying the second identity through all classes yields \(\prod_c s_{0,c}=(-1)^{h_K}\). Each \(s_{0,c}\) is a unit. In our mark this gives \(\Delta=a_1^4-64\in R^\times\) and \(a_1\in R\), including at \(p=2\).

\smallskip
\noindent\textit{Theta sections and exact multiplication.}
Let \(\sigma_{\mathrm W}\) be the Weierstrass sigma function and
\(\eta_l\) its quasi-period at \(l\in\Lambda\). With \(A\) the area
of \(\Lambda\), the Legendre relation gives
\(\eta_l=\pi\bar l/A+\gamma l\) for a constant \(\gamma\).
Use the reduced theta function
\(\sigma(z)=e^{-\gamma z^2/2}\sigma_{\mathrm W}(z)\), so
\(\sigma'(0)=1\) and its multiplier has Hermitian form
\(H(u,z)=\pi\bar u z/A\)
\cite[Example~1.9, eqs.~(7)--(8), in the authors' version]{BannaiKobayashiTheta}.
Set
\[
 (T_v^{(m)}G)(z)=e^{-m(H(v,z)+H(v,v)/2)}G(z+v),\qquad
 G[u]_m=(T_u^{(m)}G)(0).
\]
Put \(\theta=T_t^{(1)}\sigma/(T_t^{(1)}\sigma)(0)\).
This is even, since \(\sigma\) is odd and the sigma multiplier at
\(2t\) has sign \(-1\). Its degree-one semicharacter is
\[
 \chi(l)=\exp(\pi i\operatorname{Im}H(\bar\beta l,l)/\pi)
 =(-1)^{|l|^2\sqrt d/(2A)}\qquad(l\in\Lambda).
\]
For the sign calculation, the sigma sign at a period \(v\) is \(+1\) if \(v/2\in\Lambda\) and \(-1\) otherwise. Twisting sigma by \(t\) gives the sign at \(al\), for \(a=\beta,\bar\beta\), as the negative of the sigma sign at \(2t+al\). For \(z=t+al/2\) one has \((1-a)z=(1-a)t+|a|^2l/2\notin\Lambda\) since \(|a|^2=(d+1)/4\) is even. Thus \(\chi(al)=1\). The semicharacter rule at \(l=\beta l+\bar\beta l\) gives the displayed formula. The degree-\(m\) section law is \(T_l^{(m)}G=\chi(l)^mG\).

If multiplication by \(a\) is an isogeny into another such marked lattice of area \(A'\) and \(|a|^2A=NA'\), then \(H'(au,az)=NH(u,z)\) and \(\chi'(al)=\chi(l)^N\). Consequently pullback takes degree \(m\) sections to degree \(mN\), with
\[
 (G\circ[a])[u]_{mN}=G[au]_m .
\]
Also
\(
 (T_v^{(m)}G)[u]_m=e^{\pi i m E(u,v)}G[u+v]_m
\)
where \(E(u,v)=\operatorname{Im}H(u,v)/\pi\). The phase is a root of unity at torsion points since \(E\) is integral on \(\Lambda\). In particular if \(\delta u\in\Lambda\), \(\delta\in\mathcal O_K\setminus\{0\}\), then
\[
 z\longmapsto (T_u^{(1)}\theta)(\bar\delta z)
 \quad\text{has degree }N=\delta\bar\delta .
\]
Indeed \(T_{\bar\delta l}^{(1)}\) commutes with \(T_u^{(1)}\) because \(E(\bar\delta l,u)=E(l,\delta u)\in\mathbb Z\). Its remaining multiplier is \(\chi(\bar\delta l)=\chi(l)^N\).

\smallskip
\noindent\textit{Interpolation on the marked curve.}
The classical Weierstrass addition and duplication formulas give
\[
 \sigma^2=x\theta^2,\qquad
 \theta(2z)=\theta(z)^4-\sigma(z)^4,\qquad
 \sigma(2z)=x'(z)\theta(z)^4.
\]
For the normalization in these formulas, the addition formula at \((z+t,t)\) proves the first identity after comparing the constant at \(z=0\) of \(\sigma(z)^2/(x(z)\theta(z)^2)\). Indeed this quotient is elliptic with no zero or pole and tends to one there. Twisting twice by \(t\) gives the sigma sign \(-1\) at \(2t\). If \(c=(T_t^{(1)}\sigma)(0)\), translating \(\sigma^2=x\theta^2\) by \(t\) gives \(c^4=x(z)x(z+t)=1\), the last identity being the addition formula at a half-period with \(\wp''(t)=2\). The sigma duplication formula at \(z+t\) now gives the last displayed identity, with the sign at \(2t\) cancelling its minus sign. For the middle identity, apply the sigma addition formula first to \((z+t,v)\) and divide out the common exponentials. This gives \(\theta(z+v)\theta(z-v)=\theta(z)^2(\theta(v)^2-x(z)\sigma(v)^2)\). Set \(v=z\).

For \(w(u)=(\theta[u]_1^2,\sigma[u]_1^2)\), the identities imply \(w(2u)=D(w(u))\) with
\[
 D(U,V)=\big((U^2-V^2)^2,UV(4U^2+a_1^2UV+4V^2)\big).
\]
First, the two coordinates of \(w(u)\) are algebraic
when \(u\) is torsion. The identity \(\sigma^2=x\theta^2\)
gives its projective coordinate as \([1:x(u)]\), or \([0:1]\)
at the unique zero of \(\theta\). Write \(w(u)=\lambda v\)
for a nonzero \(v\in\overline{\mathbb Q}^{\,2}\). Choose
\(a<b\) with \(2^a u\equiv 2^b u\bmod\Lambda\). The section
law at torsion gives \(D^b(w(u))=\zeta D^a(w(u))\) for a
root of unity \(\zeta\). In characteristic zero the two
forms of \(D\) have no common projective zero, since the
curve discriminant is nonzero. For a nonzero coordinate
of \(D^a(v)\) the corresponding coordinate of \(D^b(v)\)
is nonzero as well. The homogeneity of \(D\) then gives
\[
 \lambda^{4^b-4^a}
       =\zeta\,\frac{D^a(v)_i}{D^b(v)_i}\in\overline{\mathbb Q}^{\times}.
\]
This justifies the coefficient-place absolute values on \(w(u)\).

The reduction of these forms has no common projective zero. A zero of the first must have \(U=\pm V\ne0\); the second then vanishes only if \(a_1^2=\pm8\) in the residue field, contrary to \(\Delta\in R^\times\). This also applies in characteristic two. Therefore \(\|D(w)\|_p=\|w\|_p^4\) in the maximum norm, by reducing after dividing by a coordinate of largest norm. The norm is unchanged modulo \(\Lambda\) because sigma and theta have sign multipliers at periods and the remaining torsion phases have norm one. A torsion orbit under doubling takes only finitely many norms, all positive. The identity forces every one to equal one.

The section \(G_3=y\theta^3\) is entire and its twisted torsion values are in \(R\), by the monic quadratic obtained from the curve equation,
\[
 G_3[u]_3^2+a_1\theta[u]_1\sigma[u]_1^2G_3[u]_3
 =\sigma[u]_1^6+\theta[u]_1^4\sigma[u]_1^2 .
\]
For \(u_i=t/2^i\), \(i\ge1\), the reductions of both coordinates of \(w(u_i)\) are nonzero. Indeed both coordinate points map under \(D\) to \((1:0)\), which is fixed, whereas \(D^i(w(u_i))\) reduces to \((0:1)\). Thus \(x(u_i),y(\pm u_i)\in R\). The differences \(x(u_i)-x(u_j)\) are units for \(i<j\), by applying \(D^i\) to the projective reductions and comparing \((0:1)\) with the interior point from \(u_{j-i}\). The duplication identity at the normalized torsion values is
\[
 \sigma[2u_i]_1=x'(u_i)\theta[u_i]_1^4 .
\]
Both theta and sigma coordinates are units at \(u_i\). The sigma
coordinate is also a unit at \(2u_i\), including \(2u_1=t\).
Thus \(y(u_i)-y(-u_i)=x'(u_i)\in R^\times\), also at \(p=2\).

Let \(G\) be a degree-\(m\) section whose twisted torsion values are in \(R\). The elliptic function \(G/\theta^m\) has its only possible pole at \(t\), of order at most \(m\). Since \(x,y\) have pole orders two and three there, successive elimination of leading terms gives
\[
 G/\theta^m=P_0(x)+yP_1(x),\qquad
 2\deg P_0\le m,\qquad 3+2\deg P_1\le m
\]
with missing terms omitted. Elimination uses the fact that a function with a sole pole of order one is impossible on an elliptic curve, by the residue theorem.

Evaluating at \(u_i,-u_i\) gives integral values because \(\theta[\pm u_i]_1\) is a unit. Their difference is \(x'(u_i)P_1(x(u_i))\). Unit Vandermonde interpolation implies \(P_1\in R[X]\), then \(P_0\in R[X]\). The curve equation solves for \(x\) in \(R[[y]]\) at the origin, since its partial derivative in \(x\) at \((0,0)\) is a unit. In particular
\[
 \frac{(T_u^{(1)}\theta)(\bar\delta z)}{\theta(z)^N}\in R[[y(z)]]\qquad(\delta u\in\Lambda).
\]
Here the hypothesis on the numerator's torsion values follows from the pullback identity, the torsion translation phase and the norm computation.

For multiplication by any nonzero \(a\in\mathcal O_K\), apply the same interpolation to the pullbacks of \(\theta\) and \(G_3\). It gives
\[
 A_a=\frac{\theta(az)}{\theta(z)^{a\bar a}}\in R[[y(z)]],
 \qquad B_a=\frac{G_3(az)}{\theta(z)^{3a\bar a}}\in R[[y(z)]].
\]
Since \(A_a(0)=1\), division gives \(y(az)=B_a/A_a^3\in R[[y(z)]]\). Let \(Z(Y)\) be the compositional inverse of \(y(z)=z+O(z^2)\)
and \(g=-\log\theta\). For every \(j\), the coefficients of \(Y^j\) in
\[
 y(aZ(Y)),\qquad \theta(aZ(Y))\exp\bigl(sg(Z(Y))\bigr)
\]
are polynomials in \(a,s\) over \(\mathbb C_p\). Indeed, writing
\(U(Y)=\theta(Z(Y))^{-1}-1\in Y\mathbb C_p[[Y]]\), one has
\[
 \exp(sg(Z(Y)))\equiv
    \sum_{i=0}^{j}\binom{s}{i}U(Y)^i\pmod{Y^{j+1}} .
\]
Each coefficient of \(\theta(aZ(Y))\) through degree \(j\) is a
polynomial in \(a\). The two indicated coefficients belong to \(R\) for \((a,s)=(a,a\bar a)\),
\(0\ne a\in\mathcal O_K\), and hence at every limit of these pairs
because \(R\) is closed. At an inert prime choose CM integers
\(a_n\to\zeta\in\mu_{p^2-1}\) in \(\mathcal O_{K,p}\).
Local conjugation sends \(\zeta\) to \(\zeta^p\), so
\((a_n,a_n\bar a_n)\to(\zeta,\zeta^{p+1})\).
At the ramified prime take rational integers
\(a_n\to\zeta\in\mu_{p-1}\subset\mathbf Z_p^\times\), giving the limit pair
\((\zeta,\zeta^2)\). Thus the same even section with \(\theta(0)=1\)
gives both coefficientwise specializations.

For an actual endomorphism \(0\ne a\in\mathcal O_K\), the section quotient \(A_a\) is even, since \(\theta\) is even. In the interpolation formula \(x\) is even and \(y(z)-y(-z)=x'(z)\ne0\), so \(P_1=0\). Thus \(A_a\in R[x]\) with \(2\deg_x A_a\le a\bar a\). For odd \(a\bar a\) the bound is \(a\bar a-1\). This applies to \(a=p\) at an inert prime and to \(a=\sqrt{-d}\) at the ramified prime.

In the same way, the even section \(\sigma(az)^2\) has integral quotient \(P_a(x)=\sigma(az)^2/\theta(z)^{2a\bar a}\) with \(\deg P_a\le a\bar a\). At least one coefficient of \(P_a\) is a unit. At \(u=t/a\), its expression before division by \(\theta^{2a\bar a}\) is a sum of monomial sections \(\theta^{2a\bar a-2i}\sigma^{2i}\), each with integral torsion evaluation, while the pullback identity gives the unit value \(\sigma[t]_1^2\) for their linear combination. The quotient \(x(az)=P_a(x)/A_a^2\) is therefore nonzero after reduction and has order at most \(2a\bar a\) in \(y\). Since \(x=y^2+O(y^3)\) over \(R\), the order of the reduction of \(y(az)\) is at most \(a\bar a\). This proves the needed degree bound on the original formal parameter from the torsion interpolation itself. For the inert multiplication-by-\(p\) calculation at the Teichm\"uller-averaged parameter, the reduced series has zero linear term and every allowed term has degree \(1\pmod{p^2-1}\); thus its first nonzero term has degree exactly \(p^2\).

\smallskip
\indent\textit{A basis with denominator prime to the residue characteristic.}
Use the cyclotomic field \(E=K(\zeta)\), with \(\zeta\) of order \(q=q_1\), and the Weil lattice \(\mathfrak a_0=E\cap\alpha_{\rm W}\widehat{\mathcal O}_E\) of Section~\ref{sec:upper-cm-jet-transport}. In this model \(\mathfrak a_0\) is the product of the inverse relative different at the primes over \(\beta\), and the unit ideal elsewhere. It is stable under \(\operatorname{Gal}(E/K)\), it contains \(\mathcal O_E\), and it is self-dual for \(\operatorname{Tr}_{E/K}(x\bar y)\): conjugation interchanges the two sets of primes of the relative different above the split primes dividing \(q\). Write \(\Phi\) for the embeddings over the fixed embedding of \(K\). The powers of \(\zeta\) give Gram sum \(qI\) under these embeddings by the finite geometric sum. For \(p\nmid q\) this already has suitable length \(b=q\).

For \(p\mid q\), let \(j=\lceil\log_2 q\rceil\) and take \(e_i=\bar\beta^j d_i\), where \(d_i\) is trace-dual to \(\zeta^i\), for \(0\le i<[E:K]\). Then \(e_i\in\mathfrak a_0\). Indeed \(d_i\) is in the relative codifferent. The codifferent denominators are supported over \(q\) and are cleared by \(q\), because \(\Phi_q'(\zeta)\) divides \(q\) by differentiating the factorization of \(X^q-1\). For every rational \(\ell\mid q\), \(v_\ell(q)\le j\) and \(\beta\bar\beta\) is divisible by \(\ell\).

Since \(\beta+\bar\beta=1\), the factor \(\bar\beta^j\) clears the codifferent at primes over \(\bar\beta\). Take \(\zeta^{-k}\) for \(0\le k<q\) and all the vectors \(\zeta^k\sigma(e_i)\) with \(0\le k<q\), \(\sigma\in\operatorname{Gal}(E/K)\). Their Gram sum is \(q(1+\sum_i\nu_i)I\), where \(\nu_i=\operatorname{Tr}_{E/K}(e_i\bar e_i)\) is a nonnegative integer by self-duality and reality. Replace each pair \(\zeta^{-i},e_i\) with \(\zeta^{-i}+e_i\). This adds \((\beta^j+\bar\beta^j)I\) by trace duality, since the products of the two square embedding matrices in either order are identity.

The new scalar \(b=q(1+\sum_i\nu_i)+\beta^j+\bar\beta^j\) is positive and prime to \(q\). At any prime over \(\ell\mid q\), one of \(\beta,\bar\beta\) is zero and the other is one, so the last two terms sum to one modulo \(\ell\). In both cases repeat each vector \(b\) times to obtain \(w_i\in\mathfrak a_0\) with Gram sum \(b^2 I\).

\smallskip
\indent\textit{The finite vacuum expansion.}
Let \(L=\mathfrak a_0^n\), embedded in the real Fock coordinates by \(r(\gamma)_{\tau,A}=a_d\tau(\gamma_A)\), where \(a_d=\sqrt{2\pi/\sqrt d}\). This is the self-dual lattice for the Riemann form. Put
\[
 A_{i,A}(z)=\frac{\Omega_0}{ba_d}\sum_{\tau\in\Phi}
       \overline{\tau(w_i)}z_{\tau,A},\qquad
 S(z)=\prod_{i,A}\theta(A_{i,A}z).
\]
The area \(A=|\Omega_0|^2\sqrt d/2\) and the basis identity give
\(\sum A_{i,A}^*H_C=H_{\rm Fock}\). For \(\lambda\in L\) put
\(s_{i,A}=\operatorname{Tr}_{E/K}(\lambda_A\overline{w_i})\in
\mathcal O_K\), so \(A_{i,A}(r(b\lambda))=\Omega_0s_{i,A}\).
The same basis identity gives
\[
 \sum_{i,A}|s_{i,A}|^2
  =b^2\operatorname{Tr}_{E/K}\!\left(\sum_A\lambda_A\bar\lambda_A\right).
\]
Since \(\chi(\Omega_0s)=(-1)^{|s|^2}\), the product of the
elliptic multipliers is
\( (-1)^{b^2\operatorname{Tr}_{E/K}(\sum_A\lambda_A\bar\lambda_A)}\),
the original Fock sign at \(r(b\lambda)\), including when \(p=2\)
and \(b\) is odd. Thus \(S\) has the signed period law on \(bL\)
and \(S(0)=1\).

The same finite Fourier calculation constructs the product vector and resolves the vacuum. Write \(U_l\) for signed periods and \(T_t\) for ordinary twisted real translations. The groups \(L/bL\) and \(b^{-1}L/L\) are perfectly paired by the translation commutator and both have order \(M_L=b^{2|\Phi|n}\). Let \(\mathcal V_{\rm int}\) be the entire theta image of
\(s_{\rm vac}^{n}v_0^{\otimes n}\), where \(v_0\) is the original
rank-one unit vacuum of \eqref{eq:upper-CM-vacuum}. On the \(bL\)-periodic space,
\[
 P_tS=\sum_{l\in L/bL}U_lT_tS=d_t \mathcal V_{\rm int}
 \quad(t\in b^{-1}L/L).
\]
Indeed the sum is invariant under \(L\), and the line of theta sections on the principally polarized torus is one-dimensional.

The commutator orthogonality gives
\[
 M_LS=\sum_t T_{-t}P_tS=\sum_t d_tT_{-t}\mathcal V_{\rm int} .
\]
This identifies \(S\) as the entire theta image of a finite-part vector \(F\). In the finite Weil model a rational real translation by \(r(\gamma)\) is induced by the operator at the opposite finite component, by rational invariance of the theta functional. To prove injectivity, let \(f\) have zero entire theta
image. The Gaussian factor is nonzero, so
\(\theta(R(z_\infty)(v_\infty\otimes f))=0\) for every
real displacement \(z_\infty\).

For any finite displacement
\(z_f\), choose a rational \(\gamma\) with \(z_f-\gamma_f\)
in an open translation stabilizer of \(f\).
Rational Heisenberg invariance identifies the evaluation
at \(z_\infty+z_f\), up to a unit phase, with that at
\(z_\infty-\gamma_\infty\). Hence all adelic displacement
evaluations vanish. The polarized norm identity of
Section~\ref{sec:overlap-fourier-inversion} gives
\(\|v_\infty\otimes f\|^2=0\). Since \(v_\infty\ne0\),
\(f=0\), and the identities hold in the finite Weil model.

Evaluating at zero, \(M_L=\sum_t d_t(T_{-t}\mathcal V_{\rm int})(0)\), and substituting \(d_t\mathcal V_{\rm int}=P_tS\) gives
\[
 \mathcal V_{\rm int}=M_L^{-1}\sum_t (T_{-t}\mathcal V_{\rm int})(0)\sum_{l\in L/bL}U_lT_tS .
\]
The coefficients of these translates are integral since \(p\nmid b\), the values of the chosen integral vacuum are integral, and the finite translation phases are roots of unity. Every translating point becomes integral after multiplication by \(b\).

The vacuum scalar here is the same nonzero projection
scalar in \eqref{eq:upper-CM-vacuum}. Its finite values are integral by the
torsion computation, and the higher-rank vacuum uses
its coordinate product. The basis prime to \(p\) changes
the expansion and does not change this scalar.

\smallskip
\indent\textit{Ordinary integral jets.}
Let \(f\) lie in the integral span of the signed finite translates of this integral vacuum by \(x\) with \(\delta x\) integral above \(p\), where \(\delta\in\mathcal O_K\setminus\{0\}\). Using the preceding expansion, it suffices to treat finitely many translates of \(F\) with the same condition. In the standard finite Weil coordinates the image of a rational
\(\gamma\in E^n\) is \(\alpha_{\rm W}^{-1}\gamma\), where
\(\mathfrak a_0=E\cap\alpha_{\rm W}\widehat{\mathcal O}_E\).
For the fixed shift \(x\), take the intersection of the open
translation stabilizer of \(F\), the integral conditions above \(p\),
and the kernel of the locally constant finite Heisenberg phase
\(h\mapsto\beta(x,h)\) of Lemma~\ref{lem:weil-vacuum-composition}.
By density choose \(\gamma\) so that
\(h=\alpha_{\rm W}^{-1}\gamma-x\) belongs to this open neighborhood.
Then \(T(x+h)F=T(x)F\) and \(\delta\alpha_{\rm W}^{-1}\gamma\)
is integral above \(p\). Only finitely many other primes contribute
denominators, so a single integer \(m\) prime to \(p\) satisfies
\(m\delta\gamma\in L\) for every term.

For the translate by \(\gamma\), the factor \((i,A)\) has shift
\(
 t_{i,A}=-(\Omega_0/b)\operatorname{Tr}_{E/K}(\gamma_A\overline{w_i}).
\)
Choose \(k=bm\). Then \(k\delta t_{i,A}\in\Lambda\) by trace self-duality. At the argument \(\bar\delta(a_d/\Omega_0)z\), the translated factor with linear form \((w_i/b)^\dagger z\) is therefore \(\theta((w_i/(bk))^\dagger z)^{k^2N}\) times a series integral in \(y((w_i/(bk))^\dagger z)\), with \(N=\delta\bar\delta\). All terms have exactly the same theta prefactor. Summing preserves the integral factor. These assertions concern the Taylor expansion; the multiplication by \(k\) in the argument is the multiplication isogeny from the interpolation argument.

Write \(s_{\rm jet}=p_Fa_d/\omega_0\). For each weight embedding
\(\phi_\tau(a)=\iota_p(\overline{\tau(a)})\), let
\(\phi_{\tau,f}(\alpha_{\rm W})\) denote the image of the component
of \(\alpha_{\rm W}\) at the induced place of \(E\). Then
\(\lvert\iota_p(p_F)\rvert_p
  =\lvert\phi_{\tau,f}(\alpha_{\rm W})\rvert_p^{-1}\).
Indeed \eqref{eq:upper-CM-jet-transport} uses \(p_F=s_0/u\), with \(u\) a unit at every coefficient embedding by the class-cycle argument and
\(s_0^f=(\upsilon(\alpha_{\rm W})|\alpha_{\rm W}|^{-1/2})^{-1}\).
The algebraic weight-one formula for the finite character
gives the product of the absolute values of \(\alpha_{\rm W}\)
at the \(f\) weight embeddings. They are equal since its
ideal is invariant over \(K\). Taking \(f\)-th roots gives
the stated absolute value of \(p_F\).
In particular the fixed jet argument satisfies
\[
 A_{i,A}(s_{\rm jet}z)
 =\frac{p_F}{b}\sum_{\tau\in\Phi}\overline{\tau(w_i)}z_{\tau,A}.
\]
Here the real scale \(a_d\) and period \(\Omega_0=\omega_0\) cancel before taking the coefficient valuation. Since \(w_i/(bk)\in\mathfrak a_0\otimes\mathbb Z_p\) and \(p\nmid bk\), every coefficient of \(\nu=p_F(w_i/(bk))^\dagger\) belongs to \(R\).

For completeness, let \(g=-\log\theta\), so \(g''=g''(0)+x\), \(g'(0)=0\). For \(a=\beta,\bar\beta\), evenness and torsion interpolation give
\(\theta(az)/\theta(z)^{a\bar a}=P(x(z))\) with \(P\in R[X]\).
Since \(x(z)=z^2+O(z^4)\) by \(\wp''(t)=2\), comparison in degree two gives
\[
 \frac{a(\bar a-a)}{2}g''(0)=P'(0)\in R .
\]
Subtracting the two values gives \(\sqrt{-d}\,g''(0)/2\in R\).
Multiplication by \(-2\sqrt{-d}\) gives \(dg''(0)\in R\), so
\(dg''\in R[[y]]\). For \(\mu_i=d\nu_i\), take the ring
generated over \(R\) by integral series in \(y(\mu_i z)\),
together with \(\theta(\mu_i z)\) and \(g'(\mu_i z)\).

Write \(Y_i=y(\mu_i z)\) and \(X_i=x(\mu_i z)\in R[[Y_i]]\).
For \(B\in R[[(Y_i)_i]]\), the chain rule gives
\[
 \partial_j B((Y_i)_i)=
   \sum_i(\partial_iB)((Y_i)_i)\,\mu_{i,j}(1+3X_i^2-a_1Y_i).
\]
The other derivatives are
\(\partial_j\theta(\mu_i z)=-\mu_{i,j}\theta(\mu_i z)g'(\mu_i z)\)
and \(\partial_j g'(\mu_i z)=\nu_{i,j}(d g'')(\mu_i z)\).
Hence partial differentiation preserves the ring. Every element of the ring has integral constant term. Applying any polynomial \(Q(\partial)\) with coefficients in \(R\) and evaluating at zero thus gives an integral value for the actual theta vector at scale \(\bar\delta d\,s_{\rm jet}\).

If \(Q\) is homogeneous of degree \(l\), rescaling gives the ordinary bound at \(c\,s_{\rm jet}\),
\[
 \left|Q(\partial)\Theta_f(c\,s_{\rm jet}\,z)\big|_{z=0}\right|_p
 \le \left|\frac{c}{\bar\delta d}\right|_p^l.
\]
In particular, for a multi-index \(\mathbf m\) with
\(\mathbf m!=\prod_j m_j!\), its Taylor coefficient satisfies
\[
 \mathbf m!\,[z^{\mathbf m}]\Theta_f(c\,s_{\rm jet}z)
    \ \in\ \bigl(c/(\bar\delta d)\bigr)^{|\mathbf m|}R
\]
at the fixed coefficient embedding. For the original complex Taylor
coefficients the same valuation bound holds in
\(\overline{\mathbb Q}_p\), since
\(R\cap\overline{\mathbb Q}_p=\mathcal O_{\overline{\mathbb Q}_p}\).
For the original integral Weyl modules, take a source basis vector
\(v\) and a target dual basis vector \(A\).
The rectangular Schur polynomial
\(Q_{A,v}(Z)=A\mathcal S(Z)v=\sum_{|\alpha|=l}q_\alpha Z^\alpha\)
has integral coefficients by the exterior-minor formula.
The pairing of Section~\ref{sec:even-stage-coefficients} gives
\[
 A J_{c\,s_{\rm jet}}(f)v
   =\sum_{|\alpha|=l}q_\alpha\,\alpha!\,
                   [z^\alpha]\Theta_f(c\,s_{\rm jet}z)
   \ \in\ \bigl(c/(\bar\delta d)\bigr)^lR .
\]
These are the matrix entries in the original Weyl gauge, also
at \(p=2\) and at each \(p\mid q_1\).

\subsection{Valuations of the derivative coefficients}
\label{sec:marked-column-gain}

\sectionopening{In this subsection, we use the highest weights to count the columns
entering the derivative estimates of
Section~\ref{sec:marked-integral-sections-ordinary-jets}. This
expresses the local valuation in terms of the prime powers in the
arithmetic sum of Section~\ref{sec:joint}.}

Fix a coefficient prime \(p\ne N\) and an allowed twist
\(\xi\) with \(p\nmid q_\xi\). For each displacement \(x\) in
the expansion of the evaluated tensor, the translation
conditions away from \(Nq_\xi\) make \(\bar\pi_M x\) integral
above \(p\); if also \(p\nmid M\), then \(x\) itself is integral
there. At \(p=N\) the linked residues have denominators dividing
\(N\), and Section~\ref{sec:marked-N-lift} treats the original gluing.

Use \(n_j=k+j(t+1)\), \(t=5r\), \(\Delta=2r^8\),
and put \(w_j(\tau)=\kappa_\tau+(j+\tfrac12)\Delta\).
The weight on \(X_j\) has determinant exponent zero
at \(j=0\) and last entry \(\lfloor n_{j-1}/2\rfloor-w_j\)
for \(j>0\). Its columns of height \(h<n_j\) have counts
\[
 \begin{array}{c|c}
  h&\text{number}\\ \hline
  1&a_\tau=a\mathbf 1_{\Phi_a}(\tau)\\
  k&w_1(\tau)-\lfloor(k+t+1)/2\rfloor\\
  k+i(t+1),\ i\ge1&\Delta-(t+1).
 \end{array}
\]
All other counts vanish. The successive blocks of the
parameter have size \(t+1\), and have centers
\(-w_i(\tau)\). In each such block the parameter and
the highest-weight shift both decrease by one, so
the highest weight is constant there. At adjacent
block boundaries the parameter centers differ by
\(\Delta\), while the shifts differ by \(t+1\).

For \(j\ge1\), put \(l=(t+1)/2\). Subtracting the rank-\(n_j\)
half-sum of positive roots from the parameter gives the entries
on the first two blocks, in zero-based indices,
\[
 \mu_j(b)=-jl+a_\tau\mathbf1_{b=0}\quad(0\le b<k),\qquad
 \mu_j(k+b)=-jl+\lfloor n_1/2\rfloor-w_1(\tau)
                     \quad(0\le b<t+1).
\]
The common shift \(-jl\) cancels in the difference at height \(k\),
giving the table above. It remains in the determinant exponent.
For the diagram below \(n_{j+1}\), its first
\(k\) covectors each include \(\kappa_\tau+O(m\Delta)\)
boxes from the low columns other than height \(1\).
The remaining covectors have \(O(m\Delta)\) such boxes.
In particular \(2(m+1)\Delta<r^{16}\) gives the additional term on these covectors used in the pointwise size calculation.
For part with index zero its additional term \(b+a/x_1\) absorbs
\(\kappa_\tau\le b\).

For \(j<m\) let \(c_\tau,b_\tau\) count the columns
and the boxes at heights \(1<h<n_{j+1}\), respectively.
The height-\(k\) count is between \(\kappa_\tau\)
and \(\kappa_\tau+2\Delta\), and each subsequent
height has at most \(\Delta\) columns. Thus
\[
 k\kappa_\tau\le b_\tau\le k\kappa_\tau+x^{60},
 \qquad c_\tau\le\kappa_\tau+x^{60},
 \tag{CG1}\label{eq:local-column-gauge}
\]
using \(2k\Delta+n_m^2\Delta\le x^{60}\).

Let \(p<x_1\) be nonsplit in \(K\), \(I_p\) the positive
odd exponents if \(p\) is inert and all positive
exponents if \(p=d\). Put \(v=1\) in the inert case
and \(v=1/2\) when \(p=d\). Write
\(\tau_e=\langle-p^e\rangle\tau\) and
\(\gamma_p=v\sum_{e\in I_p}p^{-e}\).
For \(\mathcal E\subset\Phi\) erase the height-one columns at
\(\mathcal E\), setting \(u_\tau=a\mathbf 1_{\Phi_a\setminus \mathcal E}(\tau)\).
Define \(C_p(\mathcal E)\) as the sum of \(a/p^e\) over
\(\tau,\tau_e\in\Phi_a\setminus \mathcal E\), \(e\in I_p\).
The positive-exponent contribution after erasing is
\[
 D_{\tau,e}=(u_\tau/p^e-u_{\tau_e}-c_{\tau_e})_+
      +(b_\tau/p^e-b_{\tau_e})_+-c_\tau/p^e .
\]
For the full number \(B_j\) of boxes, put
\[
 v\sum_{\tau,\,e\in I_p}D_{\tau,e}+\gamma_p a|\Phi_a\cap \mathcal E|
              -fn_{j+1}^3(1+\log_p\max(B_j,1)).
\]
This gives \(d_{pj}(\mathcal E)\) at inert primes. At \(p=d\) there is
also the exponent-zero subtraction
\[
 v\sum_\tau\bigl(\min(u_\tau,u_{\tau_0}+c_{\tau_0})
              +c_\tau+\min(b_\tau,b_{\tau_0})\bigr),
 \qquad \tau_0=\langle-1\rangle\tau .
\]
This specifies the uncharged jet exponent in the
ramified case. The inert exponent is derived by the
null-direction argument in Section~\ref{sec:exceptional-charged-jet}.

Set \(U=a/(pm)\). The saving contribution
\((a/p^e-\kappa_{\tau_e})_+\) for \(\tau\in\Phi_a\)
is at most
\[
 (u_\tau/p^e-u_{\tau_e}-c_{\tau_e})_+ +x^{60}
       +a p^{-e}\mathbf1_{\mathrm{coll}}
       +a p^{-e}\mathbf1_{\tau\in \mathcal E},
\]
where \(\mathrm{coll}\) means that both large parts
survive. When \(\tau\in \mathcal E\) and \(e=1\), the bound
still holds with \(a/x_1\) added to the left, since
\((a/p-\kappa_{\tau_e})_++a/x_1\le a/p\).
When the covector survives and its partner does not,
use \eqref{eq:local-column-gauge} and the Lipschitz bound for the positive part.
When both survive the collision term bounds the
left side. At \(\tau\notin\Phi_a\) there is no
long-covector saving. Also \eqref{eq:local-column-gauge} yields
\[
 k(\kappa_\tau/p^e-\kappa_{\tau_e})_+
       \le (b_\tau/p^e-b_{\tau_e})_+ +x^{60}.
\]
For \(p^e\ge x_1\) the saving terms vanish because
\(\kappa_{\tau_e}\ge a/x_1\), so no error is needed
in that range.

Summing contributes at most
\(2x^{60}(1+\log_2 x_1)\le U\) per place.
The negative column term contributes
\(\gamma_p c_\tau\le2(b+x^{60})/p\le U\).
At the ramified prime \(\tau,\tau_0\) cannot both
be \(a\)-places or both be \(b\)-places. Thus each
minimum in the exponent-zero subtraction is at most
\(a/(dm)\), using
\(b_\tau\le ka/x_1+x^{60}\le a/(dm)\) at a non-\(b\)-place.
The same bound applies to \(c_\tau\), so the subtraction
is at most \(2U\) per place. Finally
\(n_{j+1}^3(1+\log_p\max(B_j,1))\le U\).
For uniformity in the increasing ranks, use
\(q_1,f\le x^{12}\), \(n_{j+1}\le n_m\le x^6\),
\(B_j\le f(a+kb+x^{60})\), and \(B=\log b\).
Then \(\log\max(B_j,1)\ll B+\log x\), while
\(U=a/(pm)\ge xb/(mx_1)\). Uniformly for \(p\le x_1\)
and \(0\le j<m\),
\[
 \frac{x^{60}(1+\log_2 x_1)+
            n_{j+1}^{3}(1+\log_p\max(B_j,1))}{U}
 \ll \frac{m x_1}{xb}
       \bigl[x^{60}(1+\log x_1)+x^{18}(1+B+\log x)\bigr]=o(1).
\]
Here \(x_1\le b^{1/10^6}\), \(m\le 2\sqrt x\), and
\(B=x^\epsilon+O(1)\) for the fixed \(\epsilon>0\).
Thus the displayed losses admit one cutoff for all these
ranks, primes and indices.
\begin{lemma}[Local derivative valuation]\label{lem:marked-column-valuation}
Fix \(p<x_1\) nonsplit in \(K\), with \(p\nmid q_\xi\), and \(0\le j<m\).
Let \(\mathcal E\subseteq\Phi\) index the erased height-one columns of the
\(j\)-th map. For fixed \(d,\epsilon\) and sufficiently large \(x\),
\begin{equation}
 d_{pj}(\mathcal E)\ge g_p/m-C_p(\mathcal E)+v|\Phi_a\cap \mathcal E|a/x_1
                              -faB^2/(mp).
 \label{eq:marked-column-gain}
\end{equation}
\end{lemma}

Call an inert prime \(p<x_1\) exceptional if \(p\not\equiv\pm1\bmod m\) and
\(o_0=\operatorname{ord}_{q_0}(-p)\) is odd with
\(o_0\le r_p=\lceil\log_p m\rceil\). For such a prime and a coefficient
embedding \(\iota\), a full mark is a set \(\Lambda\) containing exactly
one prime from each conjugate pair induced by \(\Phi_a\) via \(\iota\)
and no other primes.

At \(p=d\) the multiplier is the class of \(-d^e\).
Since \(d\) has order two modulo \(q_0\) and \(d\not\equiv-1\),
this class is either \(-1\) or \(-d\), and is never \(1\).
Thus it cannot carry an \(a\)-place to an \(a\)-place.
At an inert prime a collision requires an odd \(e\)
divisible by the order \(o_0\) of \(-p\bmod q_0\).
For \(p\not\equiv\pm1\bmod m\) and a nonexceptional
prime, such an \(e\) is at least \(r_p+1\), where
\(r_p=\lceil\log_p m\rceil\). For \(p\equiv\pm1\bmod m\)
use \(e\ge1\). The series starting at either lower
bound \(e_0\) is at most \(2fa/p^{e_0}\).
Consequently, at a nonexceptional small nonsplit prime,
\(m C_p(\varnothing)\le L_p=faB^2c_p/p\). Indeed the preceding
geometric series gives \(m C_p(\varnothing)\le 2fa/p\) when
\(p\not\equiv\pm1\bmod m\) and \(m C_p(\varnothing)\le 2mfa/p\)
in the two congruence classes. Here \(B^2\ge2\) for large \(x\).

For an exceptional prime the full mark exists.
Let \(o\) be the order of \(-p\bmod q_1\).
It is even because its reduction modulo \(2^s\)
is nontrivial and has power-of-two order.
Since both \(v_2(p\pm1)<\log_2m\) and \(2^s=m^{22}\),
the identity
\[
 v_2(p^o-1)=v_2(p-1)+v_2(p+1)+v_2(o)-1
\]
gives \(m\mid o\). The identity follows by factoring
differences of squares after removing the odd part
of \(o\). In \(\operatorname{Gal}(E/\mathbb Q)
 =\operatorname{Gal}(K/\mathbb Q)\times(\mathbb Z/q_1)^\times\),
write \(c_K\) for conjugation on \(K\).
The decomposition group is generated by Frobenius \((c_K,p)\),
whereas CM conjugation is \((c_K,-1)\).
Thus \((1,-p)\) acts on the inducing prime by CM conjugation.
If that prime were fixed, \((c_K,-1)=(c_K,p)^j\) for some odd
\(j\); then \((-p)^j=1\bmod q_1\), contrary to \(2\mid o\).
The two induced primes are therefore distinct. For a fixed
coefficient embedding let \(w_\tau\) denote the prime induced by
\(\tau\). The primes \(w_\sigma,w_\tau\) are equal or conjugate
precisely when \((1,\sigma\tau^{-1})\) lies in the subgroup
generated by \((c_K,p)\) and \((c_K,-1)\). An element of this
subgroup fixes \(K\) precisely when the two exponents have
the same parity. Hence
\[
 w_\sigma\in\{w_\tau,\bar w_\tau\}
 \quad\Longleftrightarrow\quad
 \sigma\tau^{-1}\in\langle-p\rangle
             \subseteq(\mathbb Z/q_1)^\times .
\]
Even powers of \(-p\) fix \(w_\tau\), and odd powers give
\(\bar w_\tau\).
Multiplication by \((-p)^{o_0}\) preserves \(\Phi_a\),
so every conjugate pair induced by that set occurs
on both sides. Take one member of each pair to get
\(\Lambda\), with \(\mathcal E\) its inducing set.
Then \(C_p(\mathcal E)=0\). No \(b\)-place induces either
half of the mark, because \(-1\) is outside the
odd-order subgroup generated by \(-p\bmod q_0\).
Multiplication by \(-p\) interchanges the halves, and
\(\kappa_\tau=a/x_1\) on both.
Thus sums on the two halves agree for any determinant
exponent depending only on \(\kappa_\tau\).

For \(\tau\in \mathcal E\) use \(c_\tau\le a/x_1+x^{60}\).
If \(p\le m\), then
\(r_p(a/x_1+x^{60})\le a/(pm)\) for large \(x\).
If \(p>m\), then \(r_p=1=o_0\). The orbit identity gives
\(\mathcal E\subseteq\Phi_a\), since \(-p\equiv1\bmod q_0\).
Thus \(c_\tau\le a/x_1+a/(pm)\) on \(\mathcal E\).
Thus \(r_p\sum_{\tau\in \mathcal E}c_\tau\) is at most
\(|\mathcal E|a/(pm)+|\Phi_a\cap \mathcal E|a/x_1\).
Also \(|\Lambda|\nu_p\le L_p-fa/(pm)\) for
\(\nu_p=fr_p(n_m+r_p)\), with the sharper bound
\(|\Lambda|\nu_p\le L_p/m-fa/(pm)\) since
\(a/(pm)\) dominates every fixed power of \(x\).
This proves both column comparisons required on
the exceptional mark.

At a nonexceptional small nonsplit prime, use the
uncharged jet bound \(p^{-d_{pj}(\varnothing)}\) from
Section~\ref{sec:exceptional-charged-jet} in the inert case and
Section~\ref{sec:marked-ramified-ordinary-jet} in the ramified case.
Every translate in the evaluated tensor is standard
at that prime, since \(p\nmid MNq_\xi\), and the gluing
is supported at \(N\). Inequality~\eqref{eq:marked-column-gain}
gives the full-chain gauge
\(p^{m C_p(\varnothing)+L_p-g_p}\le p^{2L_p-g_p}\).
The terminal branching matrix is integral and its
scalar has unit norm at \(p\ne N\).
At a split prime or \(p\ge x_1\), except \(N\),
the saving is zero. Apply the ordinary jet estimate with
\(\delta=\bar\pi_M\), \(c=\pi_M\) and
\(\lvert c/(\bar\delta d)\rvert_p=1\), since \(p\ne d\).
In each of these ordinary cases the entire integral ramified
source suffices. In particular \(-d\equiv1\bmod8\) gives splitting
at \(2\). Although \(2\mid q_1\), the auxiliary Gram scalar in
Section~\ref{sec:marked-integral-sections-ordinary-jets} is odd:
it is congruent to \(\beta^j+\bar\beta^j\equiv1\pmod2\).
The finite vacuum average thus has odd denominator. More explicitly,
put \(n_2=v_2(q_1)\). A dyadic completion is
\(U(\zeta_{2^{n_2}})\) with \(U/\mathbf Q_2\) unramified.
The derivative of the Eisenstein polynomial
\((1+X)^{2^{n_2-1}}+1\) at \(\zeta_{2^{n_2}}-1\) generates
its different and has valuation \(n_2-1\) for \(v_2(2)=1\).
Thus the two choices of local Weil ideal have valuations
\(-(n_2-1)\) and \(0\). At either reading the valuation of \(p_F\)
cancels that of the chosen ideal, as in
Section~\ref{sec:marked-integral-sections-ordinary-jets}.
For either coefficient reading, \(\delta=\bar\pi_M\) and \(c=\pi_M\) give
\(c/(\bar\delta d)=d^{-1}\in\mathbf Z_2^\times\).
The clearing matrix is the identity and \(e_2=g_2=0\).

\subsection{Twisted derivatives at inert primes}
\label{sec:exceptional-charged-jet}

\sectionopening{In this subsection, we prove the derivative estimate at each
inert prime of Section~\ref{sec:marked-column-gain}. At the exceptional
primes we then apply the estimate to the Hecke operators of
Section~\ref{sec:exceptional-jet-hecke}.}

Fix an inert prime \(p<x_1\), a twist with \(p\nmid q_\xi\), and a
coefficient embedding \(\iota:\mathbf C\simeq\overline{\mathbf Q}_p\).
The prime factors of \(MN\) exceed \(x_1\) by Section~\ref{sec:datum}, so \(p\nmid MNq_\xi\).
Let \(v(p)=1\), \(\mathcal O=\mathcal O_{\mathbf C_p}\), and let
\(\Phi\) be the chosen CM type. For \(e\) odd write
\(\tau_e=\langle-p^e\rangle\tau\), and put \(n_j=k+j(t+1)\).
Take any \(\mathcal E\subseteq\Phi\) and charges satisfying the pairing
condition of Section~\ref{sec:exceptional-jet-valuations}.
For \(\mathcal E=\varnothing\) all charges may be taken to be zero.

\indent{\it The ordinary-coordinate exponential.}
The following one-variable calculation holds for every inert prime
\(p\). Such a prime is odd since \(2\) splits in \(K\). The restrictions
\(p<x_1\) and \(p\nmid q_\xi\) enter when we apply the result to the
translated tensor. By the integral section identities of
Section~\ref{sec:marked-integral-sections-ordinary-jets},
the quotient for \(\theta(pz)\) is
\(R(x)\), \(R(0)=1\), with integral coefficients and
\(2\deg R<p^2\), and \(g=-\log\theta\) satisfies
\(g''=g''(0)+x\), \(g(0)=g'(0)=0\).
The order bound on the reduced multiplication-by-\(p\)
series there also applies after the parameter change below.

Set \(q=p^2\). Average \(y(\zeta z)\) with weight \(\zeta^{-1}\)
and \(g(\zeta z)\) with weight \(\zeta^{-p-1}\) over
\(\zeta^{q-1}=1\), obtaining \(T_0\) and \(g^\flat\), respectively.
The CM pullback formulas extend coefficientwise to the Teichm\"uller
units, for which \(\bar\zeta=\zeta^p\). Applying the formula at
\(\zeta^{-1}\) and substituting \(\zeta z\) gives
\[
 \exp\bigl(\zeta^{-p-1}g(\zeta z)-g(z)\bigr)\in\mathcal O[[y]].
\]
Multiplying over \(\zeta\) and taking the unique constant-one
\((q-1)\)-st root gives \(\exp(g^\flat-g)\in\mathcal O[[y]]\).

Also \(T_0=y+O(y^2)\), so the two parameters give the same integral
series ring. The covariance of \(T_0\) gives
\[
 T_0(pz)=pT_0(z)+b_1T_0(z)^q+
              \sum_{j\ge2}b_jT_0(z)^{1+j(q-1)},\qquad b_1\in\mathcal O^\times .
\]
The order of the reduced parameter under \([p]\) is at most
the degree \(p^2\) of the isogeny. Thus \(b_1\) is a unit. The permitted degrees
above the vanishing linear term start at \(q=p^2\).
Choose \(\varpi^{q-1}=-p/b_1\) and set \(Y=T_0(\varpi z)/\varpi\).
The resulting equation is
\(Y(pz)/p=Y-Y^q+pE(Y)\), with \(E\in U^2\mathcal O[[U]]\).
In each degree \(d\ge2\), division by \(1-p^{d-1}\) determines an
integral coefficient from earlier coefficients. Modulo \(p\), the
equation becomes \(Y-Y^q=z\), whence
\[
 Y\equiv\sum_{u\ge0}z^{q^u}\pmod p .
\]

For clarity, the logarithm calculation giving the nonintegral
exponential is short. Since \(T_0=z+O(z^q)\), integral series in
\(y\) have integral coefficients in degrees below \(q\). For
\(3\le d<q\), \(d(d-1)g_d=[z^{d-2}]x\) gives
\(pg_d\in\mathcal O\). In degree two the CM pullback formula
gives \(a(\bar a-a)g_2\in\mathcal O\). Subtract its instances at the
conjugate integers \(a=(1+\sqrt{-d_K})/2\) and \(\bar a\);
since \(p\nmid d_K\), this gives \(g_2\in\mathcal O\).
Thus \(qg-g(pz)\) lies in \(p\mathcal O[[z]]\) through degree \(q-1\).
Its exponential does also after subtracting the constant, since
\(v(n!)\le(n-1)/(p-1)\) for \(n\ge1\). Comparing coefficients with
\(R(x(z))\), using \(x=z^2+\cdots\) and \(2\deg R<q\), gives
\(R-1\in p\mathcal O[X]\). Its formal logarithm shows
\(qg-g(pz)\in p\mathcal O[[T_0]]\).
Project this equation to degrees congruent to \(p+1\) modulo
\(q-1\). The same covariance in \(T_0\) gives
\[
 qg^\flat(z)-g^\flat(pz)
   =p\bigl(a_0 T_0^{p+1}+T_0^{p+q}H(T_0)\bigr),
 \qquad a_0\in\mathcal O,\quad H\in\mathcal O[[U]] .
\]

\subsubsection{Integral rescaling of the local exponential}
\label{sec:exceptional-rescaled-exponential}

\sectionopening{In this subsection, we normalize the exponential in the local coordinates of Section~\ref{sec:exceptional-charged-jet}.}

Set \(c_\varpi=\varpi^{p+1}/p\) and
\(\Xi=-g^\flat(\varpi z)/c_\varpi\). After rescaling, the leading
scalar \(-p\varpi^{p+1}/(q c_\varpi)\) is a unit, and the
higher terms have the additional factor \(\varpi^{q-1}\in p\mathcal O\).
The coefficient of \(\Xi\) in degree \(d\) is multiplied by
\(1-p^d/q\), a unit congruent to one for \(d\ge p+1\), while all
lower degrees are zero. Thus \(\Xi\) is integral and
\[
 \begin{aligned}
 \theta(\varpi z)&=W(z)\exp(c_\varpi\Xi(z)),
     & W&\in\mathcal O[[z]],\\
 \Xi&\equiv \lambda Y^{p+1}
  \equiv\sum_{e\ \mathrm{odd},\,u\ge0}
           \lambda(z^{p^e}z)^{p^u}\pmod p .
 \end{aligned}
\]
The last equality follows by multiplying the even-index
Frobenius series for \(Y\) by the odd-index series for \(Y^p\).
The degree of a pair with minimum \(u\) and positive odd difference
\(e\) is \(l=p^u(p^e+1)\). Conversely \(u=v_p(l)\) and
\(p^e=l/p^u-1\) recover the two indices. Thus each displayed degree
occurs once.

For the lower estimate we also need the order of its leading coefficient.
Write \(h_j=[z^{p-1}]x(z)^j\). Since \(g''=g''(0)+x\) and the
projection \(g^\flat\) retains degree \(p+1\),
\begin{equation}\label{eq:cm-inert-leading-unit}
 [z^{p+1}]\Xi=-p[z^{p+1}]g=-\frac{h_1}{p+1}.
\end{equation}
We claim \(h_1\in\mathcal O^\times\). The Weierstrass equation gives
\[
  (x^j x')'=(4j+6)x^{j+2}+(j+1)a_1^2x^{j+1}+(4j+2)x^j .
\]
The coefficient of \(z^{p-1}\) on the left belongs to \(p\mathcal O\):
it is \(p[z^p](x^j x')\), and \(x,\,x'=2y+a_1x\) have integral
coefficients below degree \(p^2\) by the parameter calculation above.
Thus the three-term relation for the \(h_j\) vanishes in the residue
field. We have \(h_0=0\) and \(h_{(p-1)/2}=1\) since
\(x=z^2+O(z^3)\). For \(0\le j\le(p-5)/2\) the factor \(4j+6\)
is prime to \(p\). If \(h_1\) vanished in the residue field, the relation
would force \(h_{(p-1)/2}\) to vanish. For \(p=3\), \(h_1=1\)
directly. This proves the claim. Since \(Y=z+O(z^2)\), comparison in
degree \(p+1\) gives \(\lambda\in\mathcal O^\times\).

For the theta series of standard level-one data on the matrix space,
the standard-vacuum resolution writes the series at normalized scale
\(a_d/\Omega_0\) as a product of
\(\theta(u_i^*z)^{m_i}\) times an integral series in \(y(u_i^*z)\),
with \(u_i\) integral above \(p\) and \(\sum_i m_i u_i u_i^*=1\).
Indeed, put \(b=q_1\) and repeat each power of \(\zeta_b\)
\(b\) times. Fourier orthogonality gives the resulting vectors
\(w_j\) Gram sum \(b^2 I\). For the finite sum of translates take
a common \(k\), prime to \(p\), clearing every torsion shift
as in Section~\ref{sec:marked-integral-sections-ordinary-jets}.
In matrix coordinate \(A\) take
\[
 u_{j,A}=\frac{w_j}{bk}e_A,\qquad m_{j,A}=k^2,\qquad
 \sum_{j,A}k^2u_{j,A}u_{j,A}^*=I
\]
in the coordinates of the CM type. The finite Fourier denominator
is a power of \(b\), with \(p\nmid b\). Each translate therefore
has the same theta product, and the remaining integral series can
be summed before rescaling.

Since \(p\nmid dq_1\), every completion of \(E\) above
\(p\) is unramified with uniformizer \(p\). On \(K\) the odd
Frobenius cancels conjugation, and on the cyclotomic part their
composite acts by \(-p^e\). Thus for each odd \(e\) and each
\(u\) integral above \(p\),
\(\overline{\tau(u)}^{p^e}\equiv\tau_e(u)\pmod{p\mathcal O}\)
at the coefficient embedding. Reduction
of the basis identity therefore gives
\[
 \sum_i m_i(u_i^*z)^{p^e}(u_i^*z)
 \equiv \Gamma_e(z):=\sum_{\tau,b,a}
              z_{\tau,b,a}^{p^e}z_{\tau_e,b,a}\pmod p .
\]
Expanding multiplicities as repetitions gives the same assertion for
the \(p^u\)-th powers in the exponential. The correction exponential
is integral because \(v(pc_\varpi)=1/(p-1)\).
In each linear form \(A_{i,A}(c\,s_{\rm jet}z)\) the factors
\(a_d\) and \(\Omega_0\) cancel, as in
Section~\ref{sec:marked-integral-sections-ordinary-jets}.
All primes dividing \(q_1\) split in \(K\), so here \(p\nmid q_1\)
and \(\lvert\iota(p_F)\rvert_p=1\).
Also \(c=\pi_M\) has norm \(M\) prime to \(p\), so the remaining
scalar \(\iota(c\,p_F)\) is a unit.

Writing \(s=\iota(c\,p_F)\), the coefficient of
\(\Gamma_e^{p^u}\) after rescaling can be taken to be
\(l_{eu}=\lambda s^{(p^e+1)p^u}\). In particular \(l_{e0}\)
is a unit for every odd \(e>0\) at the unit scale here.
Thus the actual Taylor series
\(G\), in the ordinary matrix coordinates of the arrow, satisfies
\begin{equation}
 G(\varpi z)=W_0(z)\exp\left(
   c_\varpi\sum_{e\ {\rm odd}\ge1,\,u\ge0}
                       l_{eu}\Gamma_e(z)^{p^u}\right),
 \qquad W_0\in\mathcal O[[z]],\quad l_{eu}\in\mathcal O .
 \label{eq:exceptional-jet-normal-form}
\end{equation}
For the evaluated tensor, the translations may be represented with
support on \(MNq_\xi\). Integral translations at the places
above \(p\) fix the signed vacuum, since \(p\nmid MNq_\xi\).
Expanding the gluing adds translations supported at \(N\),
with the same coefficients after regrouping.
Every arrow in this expansion is therefore standard at \(p\), as used
in \eqref{eq:exceptional-jet-normal-form}.

\subsubsection{Valuations of the jets}
\label{sec:exceptional-jet-valuations}

\sectionopening{In this subsection, we bound the Schur coefficients of the expansion in Section~\ref{sec:exceptional-rescaled-exponential}.}

Let \(n=n_{j+1}\), \(\kappa_{\tau,h}\) be the number of columns of
height \(h<n\), and \(B_j\) the total number of their boxes.
Erase height-one columns at \(\mathcal E\), writing \(B_j'\) for the remaining
number of boxes. Let \(t_\tau,c_\tau,b_\tau\) count the remaining
height-one columns, the other columns, and the boxes of those other
columns, respectively. For each relevant \(\tau,e\) define
\[
 E_{\tau,e}=\min(t_\tau/p^e,t_{\tau_e}+c_{\tau_e})
     +c_\tau/p^e+\min(b_\tau/p^e,b_{\tau_e}).
\]
Consider directions \(y_{\tau,a,k}\in\mathcal O\) and a fixed
target basis \(I'\). Give a covector \(b\) of height \(h\) at \(\tau\)
a charge \(w_{\tau,h,b}\in\mathbf Z_{\ge0}\). Require that one factor
has positive charge for an equal-covector pairing with heights \((1,h)\)
at \((\tau,\tau_e)\) if \(\tau\in \mathcal E\) or if \(h=1\) and
\(\tau_e\in \mathcal E\). Let \(C(I')\) sum the charges over its boxes.

Use the heights with \(\kappa_{\tau,h}>0\) in the original
diagram, including the erased height-one columns. Variables at the
other heights do not occur in the minor product.
For each occurring \((\tau,h)\) change the first \(h\) directions
by a matrix \(U_{\tau,h}\) over \(\mathcal O\). For the odd \(e\)
with \(p^e\le B_j\), the changes make all Frobenius pairings \(\sum_a\beta_a^{p^e}\beta_a'\)
divisible by \(p\) except the charged pairs. The contribution in determinant
valuation, with each height weighted by its column count, is at
most \(\sum_{\tau,e:p^e\le B_j}E_{\tau,e}\). For fixed \((\tau,e)\)
use the following constraints.

\begin{enumerate}
\item For an unerased height one at the source, either multiply that direction
by a \(p^e\)-th root of \(p\), or impose at every nonexempt height
on the partner side one linear congruence against the original
source height-one direction. Choose the cheaper option.
\item For source height above one against partner height one,
impose the linear congruence
\(\sum_a\sqrt[p^e]{y_{\tau_e,a,0}}\,\beta_a=0\pmod{p^{1/p^e}}\)
on the source. Taking \(p^e\)-th powers is additive modulo \(p\).
Use the original partner direction even if its place is erased,
since this pair has source height above one.
\item For heights above one on both sides, make all directions on
the cheaper side divisible by \(p^{1/p^e}\) on the source or
by \(p\) on the partner.
\end{enumerate}

Each linear constraint contributes at most the valuation of its modulus.
Choose a coefficient of least valuation and clear the other components
by integral subtraction before multiplying the pivot direction by the
modulus. Collect the forms in the original directions and impose them
successively on the changed directions. All earlier constraints persist
under integral operations on covectors. A changed height-one direction is a
scalar multiple of its original direction, so the constraints give the
required pairings after all changes. The three contributions are the three
summands of \(E_{\tau,e}\).

In \eqref{eq:exceptional-jet-normal-form} substitute
\[
 z_{\tau,b,a}=\sum_{\substack{h<n,\,\kappa_{\tau,h}>0\\k<h}}
          p^{w_{\tau,h,b}}\beta_{\tau,h,k,a}s_{\tau,h,k,b}.
\]
Only equal first indices pair in each coupling. All pairings are zero
modulo \(p\) by the changes of direction or by a positive charge.
Terms with \(p^e>B_j\) have degree above \(B_j\). Consequently the
substituted series has integral coefficients through degree \(B_j\).
There are at most \(fn^3\) variables \(s\). For a multi-index
\(\alpha\) of total degree \(B_j\), the factorial estimate is
\[
 v(\alpha!)\ge \frac{B_j}{p-1}
       -fn^3\bigl(1+\log_p\max(B_j,1)\bigr).
\]
Apply the product of column determinants in the differential variables
\(\partial_s\) indexed by \(I'\). On a single determinant the chain
rule replaces its derivative matrix by the original matrix times
\(U_{\tau,h}^{\mathsf T}\), with covector factors
\(\varpi p^{w_{\tau,h,b}}\). Thus the derivative is the original
minor-product jet \(J_y\) times
\(\varpi^{B_j}p^{C(I')}\prod_{\tau,h}\det(U_{\tau,h})^{\kappa_{\tau,h}}\).

Using the factorial estimate and the determinant contribution gives
\[
 \begin{aligned}
 v(J_y)+C(I')&\ge
 \gamma_p B_j-\sum_{\tau,e:p^e\le B_j}E_{\tau,e}
   -fn^3\bigl(1+\log_p\max(B_j,1)\bigr),\\
 \gamma_p&=\frac1{p-1}-\frac1{p^2-1}.
 \end{aligned}
\]
If \(B_j=0\) use the integral constant term. Otherwise enlarge the
nonnegative deduction sum to all positive odd \(e\). Since
\(\gamma_p=\sum_{e\ {\mathrm{odd}}\ge1}p^{-e}\), the resulting bound is
\[
 v(J_y)+C(I')\ge d_{pj}(\mathcal E),
\]
Indeed \(B'_j=\sum_\tau(t_\tau+b_\tau)\) and
\(B_j-B'_j=a|\Phi_a\cap\mathcal E|\). For the contribution
\(D_{\tau,e}\) of Section~\ref{sec:marked-column-gain},
\[
 \frac{t_\tau+b_\tau}{p^e}-E_{\tau,e}
 =(t_\tau/p^e-t_{\tau_e}-c_{\tau_e})_+
 +(b_\tau/p^e-b_{\tau_e})_+-c_\tau/p^e=D_{\tau,e}.
\]
Summation over odd \(e\ge1\) gives
\(\gamma_p B_j-\sum_{\tau,e}E_{\tau,e}
 =\gamma_pa|\Phi_a\cap\mathcal E|+\sum_{\tau,e}D_{\tau,e}\).
The series converge absolutely.

The same bound applies to each Schur jet entry \(J_{I',I}\).
Indeed the product of the flag minors of \(z_\tau y_\tau\)
expands as \(\sum_I A_I(y)S_{I',I}(z)\), where \(S\) is the
matrix of the Weyl map and the \(A_I\) are the source flag-minor
basis multiplied, at each \(\tau\), by
\(\det(y_{\tau,<n_j})^{\kappa_{\tau,n_j}}\), using the
first \(n_j\) direction columns of \(y_\tau\).
For the diagram the only possible
heights other than one are \(k+h(t+1)\), so there are no heights
strictly between \(n_j\) and \(n_{j+1}\).
The \(A_I\) are independent after reduction.

Order the variables by the direction column and then by increasing
basis index, putting the earlier variable first in lexicographic
order. Every flag minor has leading coefficient one on its diagonal
monomial. In their product the variables of direction \(k\) give the
multiset of entries in tableau row \(k\); its weak order recovers that
row. Distinct tableaux therefore give distinct leading monomials in
every residue characteristic. The common determinant factor is nonzero
after reduction, so multiplication by it preserves independence.

If all \(J_{I',I}\) vanish there is nothing to bound. Otherwise choose
\(I_0\) maximizing \(|J_{I',I_0}|_p\). The polynomial
\[
  J_{I',I_0}^{-1}\sum_I A_I(y)J_{I',I}
\]
has integral coefficients and nonzero reduction by this independence.
The residue field of \(\mathbf C_p\) is infinite, so some integral
\(y\) gives it a unit value. Then
\( |J_y|_p=\max_I|J_{I',I}|_p\). The bound for every \(J_y\) gives
\begin{equation}
           v(J_{I',I})+C(I')\ge d_{pj}(\mathcal E) .
 \label{eq:exceptional-charged-jet}
\end{equation}

\subsubsection{The resulting Hecke operators}
\label{sec:exceptional-jet-hecke}

\sectionopening{In this subsection, we insert the valuations of Section~\ref{sec:exceptional-jet-valuations} into the integral Hecke action.}

Now suppose \(p\) is exceptional as in Section~\ref{sec:marked-column-gain},
and take a full mark \(\Lambda\) for \(\iota\). Set
\(\mathcal E=\{\tau:\operatorname{ind}_{\iota}(\tau)\in\Lambda\}\).
Odd partners induce conjugate primes, so no two members of
\(\Phi_a\setminus \mathcal E\) are odd partners.
At each \(\lambda\in\Lambda\) an allowed target neighbor has
elementary-divisor matrix \(\operatorname{diag}(pI_i,I_{n_{j+1}-i})\)
with \(0\le i\le r_p\), between two integral invertible matrices.
Its lattice index is \(q_\lambda^i\). Write \(J_\lambda\) for
the \(i\) positions with divisor \(p\). The integral factors
preserve the marked gauge. With the unitary
extension at \(\bar\lambda\), the inverse-gauge exponent of a box
with covector in \(J_\lambda\) is \(+1\) on the inducing side and
\(-1\) on the conjugate-inducing side. For each \(\lambda\in\Lambda\), use the charges
\[
 w_{\tau,h,b}=
 \begin{cases}
  \mathbf1_{h=1}\mathbf1_{b\notin J_\lambda},
       &\operatorname{ind}_\iota(\tau)=\lambda,\\
  \mathbf1_{b\in J_\lambda},
       &\operatorname{ind}_\iota(\tau)=\bar\lambda .
 \end{cases}
\]
At all remaining embeddings put \(w_{\tau,h,b}=0\).
An odd partner sees the same \(J_\lambda\) on the opposite side.
In an exempt pair the height on the inducing side is one:
\(b\notin J_\lambda\) charges that side, and \(b\in J_\lambda\)
charges the conjugate side. This verifies the
charge condition for every neighbor. The determinant weights cancel,
since their sums on the two sets of embeddings inducing \(\lambda\)
and \(\bar\lambda\) agree. The sum of the box exponent and the charge
is zero on the conjugate side, is one in each height-one box on
the inducing side, and contributes at most \(r_p\) per other column there
by strict increase down each column. If
\[
 A_\lambda=a\,|\{\tau\in\Phi_a:
                     \operatorname{ind}_\iota\tau=\lambda\}|,\qquad
 L_j(\mathcal E)=\sum_{\tau\in \mathcal E}\sum_{h\ne1,\,h<n_{j+1}}\kappa_{\tau,h},
\]
then \eqref{eq:exceptional-charged-jet} bounds the neighbor arrow
by the gauge multiplier
\[
           p^{\sum_{\lambda\in\Lambda}A_\lambda
                         +r_pL_j(\mathcal E)-d_{pj}(\mathcal E)}.
\]

To see this at arbitrary source and target class representatives
\(g,h\), write the target neighbor as \(uDv\), with \(u,v\)
integral and invertible above \(p\) and \(D\) the preceding
unitary diagonal. Let \(K,K'\) be the integral compact groups
of the source and target at the places above \(p\). By weak
approximation in the rational Cayley charts, there are rational
unitary elements \(\gamma,\eta\) of the respective groups with
\[
  G=\gamma g\in K,\qquad
  H=\eta h uD\in K'\cap D^{-1}K'D
     \qquad\text{at all places above }p .
\]
Both conditions prescribe nonempty open sets. Rational equivariance
then transports the jet to the datum \(\omega(G,Hv)f\), which is
again a standard datum at \(p\). Indeed the finite vacuum sum in
Section~\ref{sec:upper-cm-jet-transport} has index prime to \(p\)
for a change integral and invertible above \(p\). Its multiplier and
the splitting characters are units there, and the translated vectors
retain their integrality, as in Section~\ref{sec:marked-both-norm-jets}.
At the target,
\[
        \eta h=D^{-1}(DHD^{-1})u^{-1}.
\]
The two right factors preserve the integral Weyl lattice, as does
\(G\) at the source. Thus the target gauge uses the inverse Weyl
action at \(D^{-1}\), giving exactly the diagonal box weights above;
the source gauge is the gauge at \(1\). The ultrametric matrix norm
is bounded by the largest weighted entry. This proves the same
inequality at every pair of representatives. Taking \(D=u=v=1\)
gives the corresponding passage for the uncharged jets.

Fix a uniformizer \(\varpi_\lambda\). Normalize Haar measure on \(\mathrm{GL}_d(E_\lambda)\) by
\(\operatorname{vol}(\mathrm{GL}_d(\mathcal O_\lambda))=1\).
For \(d=n_j\), let \(T_{j,\lambda,i}\) denote the double-coset operator
of \(\operatorname{diag}(\varpi_\lambda I_i,I_{d-i})\), \(0\le i\le d\).
Write \(\chi_{j,\lambda}\) for the local base change of the norm-one
character of the lift \(X_j\to X_{j+1}\), obtained by composition with
\(u\mapsto u/\bar u\). With \(q_\lambda=z_\lambda^2=p^{2h_\lambda}\)
and \(2h_\lambda\le f\), put
\[
 T_{j,\lambda}(U)=\sum_i(-U)^i q_\lambda^{\binom i2}T_{j,\lambda,i}.
\]
The identity is
\[
 \begin{aligned}
 T_{j+1,\lambda}(U)\Theta_{x,j}
  &= R_{j,\lambda}(U)\Theta_{x,j}
             T_{j,\lambda}(z_\lambda^{t+1}U),\\
 R_{j,\lambda}(U)&=\prod_{k=0}^t
     (1-q_\lambda^k z_\lambda^{n_j}\chi_{j,\lambda}(\varpi_\lambda)U).
 \end{aligned}
\]
In the split type-II correspondence the retained Langlands factors
are the contragredients of the smaller factors
\cite[Corollary~6.3(2)]{MinguezHowe}. For the operator identity
on our kernel we compute both double-coset sums. At this split pair the level and twist
are unramified, and the allowed translations preserve the integral
matrix lattice. Thus the local factor is the indicator of
\(M_{n',n}(\mathcal O_\lambda)\), where \(n=n_j\) and \(n'=n+t+1\).
Put \(q=q_\lambda\), \(z=z_\lambda\), and \(c=\chi_{j,\lambda}(\varpi_\lambda)\).
In the split Schr\"odinger model the determinant change of variables
contributes \(q^{ni/2}\) on the target and \(q^{n'i/2}\) on the
inverse source double coset. Write \(\nu\) for the arrow character,
so \(\nu^{\rm bc}(a)=\nu(a/\bar a)\). In either rank \(d=n,n'\)
the splitting contributes
\[
   (\nu\upsilon_1^{d/2})^{\rm bc}\upsilon^{-d}=\nu^{\rm bc}.
\]
Indeed both ranks are even and
\(\upsilon_1^{\rm bc}(a)=\upsilon(a/\bar a)=\upsilon(a)^2\)
because \(\upsilon(a\bar a)=1\)
(Section~\ref{sec:splitting-level-characters}). Thus the character
factor on both cosets is \(c^i\). Explicitly the action is
\[
 (\omega(g,h)\phi)(Z)
 =\chi_{j,\lambda}(\det h/\det g)
     |\det h|_\lambda^{-n/2}|\det g|_\lambda^{n'/2}\,
       \phi(h^{-1}Zg).
\]
The positive target and inverse source cosets therefore have
scalars \(\alpha^i=(z^nc)^i\) and \(\beta^i=(z^{n'}c)^i\).

Write \(K_d=\mathrm{GL}_d(\mathcal O_\lambda)\) and
\(D_i^{(d)}=K_d\operatorname{diag}(\varpi_\lambda I_i,I_{d-i})K_d\).
For each residue \(i\)-plane \(V\), choose \(\gamma_V\in D_i^{(d)}\)
with \(\ker\bar\gamma_V=V\). The lattice
\(\gamma_V^{-1}\mathcal O_\lambda^d\) determines the coset
\(K_d\gamma_V\), and reduction of its product by \(\varpi_\lambda\)
gives \(V\). Thus
\[
 D_i^{(d)}=\bigsqcup_V\gamma_V^{\mathsf t}K_d,\qquad
 (D_i^{(d)})^{-1}=\bigsqcup_V\gamma_V^{-1}K_d,
\]
with each right coset of measure one. The condition that
\(Z\gamma_V^{-1}\) is integral is equivalent to the integrality of
\(Z\) and \(V\subseteq\ker\bar Z\). Transpose this test for the
target cosets. Hence at an integral matrix \(Z\) of residue rank
\(s\), the target and inverse source counts are the numbers of
\(i\)-planes in \(\ker\bar Z^{\mathsf t}\) and \(\ker\bar Z\),
respectively. Outside the integral lattice both sums vanish.
The finite \(q\)-binomial theorem thus gives the polynomials
\(P_{n'-s}(\alpha U)\) and \(P_{n-s}(\beta U)\), where
\(P_b(V)=\prod_{k=0}^{b-1}(1-q^k V)\).
Since \(q^{t+1}\alpha/\beta=z^{t+1}\),
\[
 P_{n'-s}(\alpha U)=P_{t+1}(\alpha U)\,
                         P_{n-s}(\beta z^{t+1}U).
\]
Write \(B(\phi,v)\) for the theta lift with datum \(\phi\) and
source \(v\), and \(\rho_d\) for right translation. Change of variable gives
\[
 B(\omega(g,1)\phi,v)=B(\phi,\rho_n(g^{-1})v),\qquad
 B(\omega(1,h)\phi,v)=\rho_{n'}(h)B(\phi,v).
\]
Inversion carries the Haar measure on \((D_i^{(n)})^{-1}\)
to that on \(D_i^{(n)}\) by unimodularity. These identities give the
displayed kernel comparison on source forms fixed by
\(\mathrm{GL}_{n_j}(\mathcal O_\lambda)\). On such forms the target
is fixed by \(\mathrm{GL}_{n_{j+1}}(\mathcal O_\lambda)\), since
this group fixes the local matrix-lattice indicator and its
unramified determinant factor is trivial on units. The initial level
is hyperspecial at every \(\lambda\in\Lambda\), so the identity
applies successively at every stage.
To check its coefficient ring, let \(y\) be the finite idele equal
to \(\varpi_\lambda\) at \(\lambda\) and to one elsewhere. Choose
\(h>0\) with \(y^h=a u\), where \(a\in E^\times\) and \(u\) is a ray
unit annihilated by the base-change character. Automorphy and the
infinity weight \(-w_{j+1}(\tau)\) express \(c^h\) as
\(\prod_{\tau\in\Phi}\tau(a/\bar a)^{w_{j+1}(\tau)}\).
Since \(p\) is unramified and \(v_p(p)=1\), division by \(h\) gives
\[
 v_p(\iota(c))=
 \sum_{\operatorname{ind}_\iota(\tau)=\lambda}w_{j+1}(\tau)
 -\sum_{\operatorname{ind}_\iota(\tau)=\bar\lambda}w_{j+1}(\tau)=0.
\]
Indeed \(\tau\mapsto\langle-p\rangle\tau\) exchanges the two
sets and preserves \(\kappa_\tau=a/x_1\) there
(Section~\ref{sec:marked-column-gain}). Hence \(c\) is a unit.
The polynomial is independent of the translate and has constant
term one. For the original composite
\(C=C_{x,j+1}=\Theta_{x,j}\cdots\Theta_{x,0}\), substitution gives
\[
 \left(\prod_{a=0}^j R_{a,\lambda}
    (z_\lambda^{(j-a)(t+1)}U)\right)^{-1}
       T_{j+1,\lambda}(U)C
       = C T_{0,\lambda}(z_\lambda^{(j+1)(t+1)}U).
\]
Each factor has constant term one and coefficients in the valuation
ring at \(\iota\), since \(q_\lambda,z_\lambda\) are integers and
the corresponding local lift character is a unit there. The
reciprocal therefore has coefficients in the same ring. Up to sign, the coefficient
of \(U^{r_p}\) on the right is \(p^{u_j}CT_{0,\lambda,r_p}\), with
\[
 u_j=h_\lambda r_p\bigl(r_p-1+(j+1)(t+1)\bigr)
      \le f r_p(n_m+r_p)=\nu_p .
\]
Here \(r_p=\lceil\log_p m\rceil\le m\le k=n_0\),
\(2h_\lambda\le f\) and \(j<m\). Multiplying the coefficient identity
by \((-1)^{r_p}p^{\nu_p-u_j}\) gives integral coefficients
\(c_{j,\lambda,i}\) such that
\[
 \sum_{i\le r_p}c_{j,\lambda,i}
       T_{j+1,\lambda,i}C_{x,j+1}
    =p^{\nu_p} C_{x,j+1}T_{0,\lambda,r_p},
 \qquad \nu_p=fr_p(n_m+r_p).
\]
The coefficients can depend on the unramified local lift character.
The exponent \(\nu_p\) and the source operators are uniform in the
allowed twists and translates.

Put \(H_\lambda=p^{A_\lambda}T_{0,\lambda,r_p}\) and
\(Y_\Lambda=\prod_{\lambda\in\Lambda}H_\lambda\).
Move the outgoing Hecke sums into the data by Weil equivariance,
using the operators \(p^{A_\lambda-\nu_p}\sum_i
c_{j,\lambda,i}T_{j+1,\lambda,i}\) on the target side of each datum.
The original datum is spherical at every distinguished place, so these
operations preserve its original level equivariance. For different
\(\lambda\) the operations commute. The resulting arrow applied
to \(C_{x,j}\) is \(C_{x,j+1}Y_\Lambda\), so the modified full
chain gives exactly the original chain on \(Y_\Lambda^m\).
The factors \(p^{A_\lambda-\nu_p}\) cancel the preceding
\(\sum A_\lambda\) in the gauge exponent. Taking the maximum over
the integral Hecke coefficients gives the per-arrow exponent
\[
              |\Lambda|\nu_p+r_pL_j(\mathcal E)-d_{pj}(\mathcal E).
\]

The marked column comparison in
Section~\ref{sec:marked-column-gain} gives the following
two bounds with \(L_p=faB^2/p\) and \(e_p=2L_p\). At these
primes \(p\not\equiv\pm1\bmod m\), so \(c_p=1\) in the definition of \(L_p\).
\[
 \begin{aligned}
 d_{pj}(\mathcal E)&\ge g_p/m+|\Phi_a\cap \mathcal E|a/x_1-L_p/m,\\
 |\Lambda|\nu_p+r_pL_j(\mathcal E)&\le L_p/m+|\Phi_a\cap \mathcal E|a/x_1 .
 \end{aligned}
\]
The first uses zero collisions on the unerased large parts. Together
they give an exponent at most \((2L_p-g_p)/m\). The composite
therefore has gauge at most \(p^{2L_p-g_p}\) on
\(Y_\Lambda^m M_\iota\), where \(M_\iota\) is the original
integral source. With no erased columns, the same comparison
gives \(p^{m C_p+L_p-g_p}\) on \(M_\iota\), where
\(C_p\le2fa/p\) by the sum of \(a/p^e\) over the colliding
large parts. Thus on \(p^{j_p}M_\iota\), with
\(j_p=\lceil2mfa/p\rceil\), the exponent is at most \(L_p-g_p\).
Ultrametricity gives \(p^{2L_p-g_p}\) on the sum. The terminal
restriction uses the original integral Weyl matrix and the original
scalar, which is a unit here because \(p\ne N\).

Proposition~\ref{prop:source-hecke-colength} gives
\(H_\lambda M_\iota\subseteq M_\iota\) for the scaled operator
\(H_\lambda=p^{A_\lambda}T_{0,\lambda,r_p}\) and
\[
 \operatorname{length}_p\!\left(M_\iota/
        (H_\lambda M_\iota+p^{j_p}M_\iota)\right)
 \le d_X\left(\frac{12A_\lambda}{mp}+\frac{j_p}{m^2f}\right).
\]
Choose a finite extension \(K_p/\mathbb Q_p\) containing the
class-coordinate entries of every \(H_\lambda\) and of the operators
defining \(S\). Compute lengths over its valuation ring and divide by
the absolute ramification index, so that \(v_p(p)=1\). These normalized
lengths are unchanged by extension, by the Smith elementary divisors.
Put \(R=(\mathcal O_{K_p}/p^{j_p})^{d_X}\). For the induced
endomorphisms \(A,B\) the exact sequence
\[
 0\longrightarrow AR/ABR\longrightarrow R/ABR
                  \longrightarrow R/AR\longrightarrow0
\]
has first term a quotient of \(R/BR\), via \(A\).
Applying length additivity \(m\) times to the product over \(\Lambda\)
bounds \(\operatorname{length}_p(M_\iota/(Y_\Lambda^mM_\iota+p^{j_p}M_\iota))\) by
\[
 d_Xm\sum_{\lambda\in\Lambda}
    \left(\frac{12A_\lambda}{mp}+\frac{j_p}{m^2f}\right)
 \le d_X(14fa/p+1/m)\le d_X L_p .
\]
Here \(\sum A_\lambda\le af\), \(|\Lambda|\le f\), and the last
inequality is the parameter inequality
\(14fa+p/m\le faB^2\).

Put \(J=Y_\Lambda^m M_\iota+p^{j_p}M_\iota\).
The equations defining the ramified source \(S\) in characteristic zero are
\[
 \sum_{j=0}^{N-2}R_H(z_w)^j\phi=(N-1)A_w\phi=0
             \qquad(w\mid\pi_N)
\]
by Section~\ref{sec:ramified-source}. Over the same \(K_p\),
after clearing denominators in
the equations, write \(S_{K_p}\subseteq K_p^{d_X}\) for their common
kernel, \(M_{K_p}=\mathcal O_{K_p}^{d_X}\), and
\(J_{K_p}=Y_\Lambda^m M_{K_p}+p^{j_p}M_{K_p}\). The inclusion
\[
 (M_{K_p}\cap S_{K_p})/(J_{K_p}\cap S_{K_p})
                       \hookrightarrow M_{K_p}/J_{K_p}
\]
bounds the length of its source. Flat extension to \(R_\iota\)
preserves the kernels and intersections. Dividing the lengths over
\(\mathcal O_{K_p}\) by its absolute ramification index gives the
normalized colengths over \(R_\iota\), including when \(p\mid N-1\).
The tuple clearing is given explicitly in
Section~\ref{sec:short-images-proved}. The resulting module is fixed after the chosen arithmetic datum
and \((p,\iota)\) and before any twist or translate. The bounds apply
to every twist of level prime to \(p\), and to all evaluated translates.
The mark and the module may depend on the coefficient embedding. The
loss and clearing bounds depend on \(p\) alone.

\section{Hecke operators and colength at exceptional primes}
\label{sec:exceptional-hecke-analysis}

\sectionopening{In this section, we construct the source Hecke operators that supply
the divisibilities in Section~\ref{sec:exceptional-charged-jet}.
The local choices of Section~\ref{sec:marked-column-gain} ensure that
the colength bounds hold on the same source lattice for all permitted twists.}

Keep the exceptional prime \(p\), its coefficient embedding
and the full mark \(\Lambda\) of Section~\ref{sec:marked-column-gain}.
The marked pairs are split over the real subfield. Furthermore,
\(p\nmid d q_1\): the prime \(d\) is ramified in \(K\), while
each divisor of \(q_1\) splits in \(K\). Hence \(p\) is
unramified in \(E\). Since \(p<x_1<\min(p_0,p_1,N)\), the
source level is hyperspecial at every \(\lambda\in\Lambda\). On the rank-\(k\) Hermitian space \(X_0\), let
\(X\) be the full space of algebraic automorphic forms at the original level
\(J_H\) of Section~\ref{sec:ramified-source}. Put
\(R_\iota=\{z\in\overline{\mathbb Q}_p:v_p(z)\ge0\}\), with \(v_p(p)=1\).
Via the given coefficient embedding \(\iota\), let \(M=M_\iota\) be the lattice
of forms of gauge at most one. We may compute the local matrices
over \(\mathcal O=\mathcal O_{\mathbb C_p}\); the last determinant
calculation identifies their colength on \(M\). Set \(d_X=\dim_{\mathbb C}X\),
\(r=r_p=\lceil\log_p m\rceil\), and
\(A_\lambda=a\,\#\{\tau\in\Phi_a:\operatorname{ind}(\tau)=\lambda\}\).
The operator in question is
\(Y_\lambda=H_\lambda=p^{A_\lambda}T_{0,\lambda,r}\) of
Section~\ref{sec:exceptional-jet-hecke}, with the unnormalized split
double-coset convention.

\indent{\it The Frobenius orbit of embeddings.}
Choose \(\tau\in\Phi_a\) inducing the already marked
\(\lambda\). Put \(u=\langle-p\rangle\),
\(e=\operatorname{ord}_{q_0}(-p)\), and
write \(N_{\rm orb}=\operatorname{ord}(u^e)\) for the orbit length in this calculation. The infinite places inducing
\(\lambda\) or \(\bar\lambda\) are the \(u\)-orbit of
\(\tau\), by decomposition at the inert prime of the
imaginary quadratic field. The defining \(q_0\)-condition
of \(\Phi_a\) is preserved by \(u^j\) exactly when
\(e\mid j\). Thus
\[
 t(s)=u^{es}\tau,\qquad s\in\mathbb Z/N_{\rm orb}\mathbb Z
\]
lists precisely the original \(\Phi_a\)-places above
\(\lambda,\bar\lambda\), each once. The integer \(e\) is odd,
and the step \(u^e=\langle-p^e\rangle\) exchanges the two
primes. With \(t(0)=\tau\), the even places induce \(\lambda\).
Hence \(N_{\rm orb}\) is even and \(A_\lambda=aN_{\rm orb}/2\).

Let \(W\) be the valuation ring at \(\lambda\), and put
\(P=p^e\). At an even embedding use the embedding of \(t(s)\),
and at an odd embedding compose that embedding with complex
conjugation on the field. These embeddings \(\iota_s\)
all induce \(\lambda\). On the field the step
\(\langle-p^e\rangle\) followed by conjugation is the
\(e\)-th power of arithmetic Frobenius at \(p\).
Indeed in \(E=K\mathbb Q(\zeta_{q_1})\) the step fixes
\(K\) and takes \(\zeta_{q_1}\) to \(\zeta_{q_1}^{-p^e}\).

Conjugation changes the cyclotomic sign and acts
nontrivially on \(K\), where \(p\) is inert and \(e\)
is odd. Since \(p\) is unramified, this congruence on the integers
extends to \(W\) by inverting elements outside \(\lambda\).
Consequently
\[
 \iota_{s+1}(x)\equiv\iota_s(x)^P\pmod{p\mathcal O},
 \qquad q=|W/\lambda W|=p^{eN_{\rm orb}}=P^{N_{\rm orb}} .
\]
Indeed arithmetic Frobenius is \(u\) times conjugation,
and conjugation has order two and is independent of
\(\operatorname{Gal}(E/K)\). The residue degree is
\(\operatorname{lcm}(\operatorname{ord}(u),2)=eN_{\rm orb}\), since
\(N_{\rm orb}\) is even.

To check the exceptional order condition,
write \(m=2^H\). The order \(eN_{\rm orb}\) satisfies
\(u^{eN_{\rm orb}}\equiv1\bmod 2^{22H+v_2(q_0)}\).
It is even, because an odd exponent would give
\(v_2(u^{eN_{\rm orb}}-1)=v_2(u-1)<H\).
For an even exponent the factorization of the difference
of powers gives
\[
 v_2(u^{eN_{\rm orb}}-1)=v_2(u-1)+v_2(u+1)+v_2(eN_{\rm orb})-1.
\]
One of the first two terms is \(1\), and both are less
than \(H\) since \(p\not\equiv\pm1\bmod m\).
It follows that \(v_2(eN_{\rm orb})\ge H\), so \(m\mid eN_{\rm orb}\). This construction keeps \(\lambda\) and its parameters
fixed.

\indent{\it Coordinates for the exact operator.}
Represent each class \(x\) at the original level by a point
\(a_x\) integral above \(p\). Such representatives exist by
weak approximation on the rational Cayley chart of
Section~\ref{sec:ramified-source-clearing}. Indeed the local condition
for an initial representative \(c_x\) is
\(\gamma_p\in K_{X_0,p}(c_x)_p^{-1}\), where \(K_{X_0,p}\)
is the product of the integral groups above \(p\). Put \(a_x=\gamma c_x\). One may at the same time
take \(\gamma\) in the old principal subgroups at the primes
dividing \(M\), since \(p\nmid M\).
Left multiplication by \(\gamma\) preserves the original class
and transports its value by rational equivariance.
The original level has trivial class stabilizers. Evaluation
at these representatives therefore identifies \(M\) with
the module of all integral coordinate vectors at the classes.
Indeed left rational translation in the gauge cancels the
rational transformation of the value, and right level
translation preserves the integral gauge.

Put \(d=\operatorname{diag}(pI_r,I_{k-r})\) at \(\lambda\).
The incoming edges at \(x\) are indexed by cosets \(b\) of
the parahoric
\[
    \mathcal P=\{g\in\mathrm{GL}_k(W):d^{-1}gd\in\mathrm{GL}_k(W)\}.
\]
For the Haar measure put \(K_\lambda=\mathrm{GL}_k(\mathcal O_{E_\lambda})\)
and \(\mathcal P_\lambda=K_\lambda\cap dK_\lambda d^{-1}\). Reduction
modulo \(p\) identifies both coset spaces with the \((k-r)\)-planes
in \(\mathbb F_q^k\): the upper-right \(r\)-by-\((k-r)\) block
must vanish modulo \(p\), and invertible residue matrices lift
over both the localization \(W\) and its completion.
With \(\operatorname{vol}(K_\lambda)=1\),
\[
 K_\lambda dK_\lambda=\bigsqcup_b\beta_b dK_\lambda,\qquad
 \operatorname{vol}(\beta_b dK_\lambda)=1,\qquad
 \operatorname{vol}(\mathcal P_\lambda)=s_{\mathcal P}^{-1},
 \quad s_{\mathcal P}=[K_\lambda:\mathcal P_\lambda].
\]
Thus each edge occurs with coefficient one in the Hecke sum.
At \(\lambda\) replace the component of \(a_x\) by \(\beta_b d\),
where \(\beta_b\) represents \(b\), and make the dual change
at \(\bar\lambda\). This gives the same Hecke coset as
right multiplication by \(a_{x,\lambda}^{-1}\beta_b d\).
Write the resulting point as \(\gamma_e a_{y(e)}v_e\),
with \(\gamma_e\) rational unitary and \(v_e\) of original
level. At \(\lambda\) this identity gives
\[
        \gamma_e^{-1}=g_e d^{-1}\beta_b^{-1},
        \qquad g_e\in\mathrm{GL}_k(W).
\]
Away from the pair \(\lambda,\bar\lambda\), \(\gamma_e\)
and its inverse are integral at every place over \(p\).
These are equalities in the fixed rational coordinates of
the source, using the localization of the integer ring at
\(\lambda\) for \(W\).

For use on the dual edges, the map
\(e\mapsto(y(e),(g_e^{\mathsf T})^{-1}\mathcal P)\)
is a bijection. If two edges have the same image,
\(g_e^{\mathsf T}(g_{e'}^{\mathsf T})^{-1}\in\mathcal P\).
Taking inverse transpose in the conjugation test defining
\(\mathcal P\) shows that
\(d g_e^{-1}g_{e'}d^{-1}\) is integral with integral inverse.
At \(\lambda\) we have
\[
 \gamma_e\gamma_{e'}^{-1}
 =\beta_b(dg_e^{-1}g_{e'}d^{-1})\beta_{b'}^{-1}
 \in\mathrm{GL}_k(W),
\]
and the component at \(\bar\lambda\) is integral by unitarity.
Write \(s_e\) for the finite right multiplier supported at this pair,
so \(a_xs_e=\gamma_e a_{y(e)}v_e\). With
\(\delta=\gamma_{e'}\gamma_e^{-1}\) and \(y(e)=y(e')\),
\[
 a_{x'}^{-1}\delta a_x=s_{e'}v_{e'}^{-1}v_e s_e^{-1}.
\]
Away from the pair this belongs to the original level since
\(s_e=s_{e'}=1\); at the pair use the integral representatives
\(a_x,a_{x'}\) and the integral \(\delta\). Thus \(x'=x\)
and freeness gives \(\delta=1\). Now
\(d^{-1}\beta_b^{-1}\beta_{b'}d=g_e^{-1}g_{e'}\) is integral
with integral inverse, so \(\beta_b^{-1}\beta_{b'}\in\mathcal P\). This proves
injectivity, and equal finite cardinalities give bijectivity.

At an embedding \(\tau\) the one-covector weight has degree
\(a_\tau=a\mathbf 1_{\Phi_a}(\tau)\) and determinant exponent zero.
The integral tableau coordinates of its evaluation vector are
\(e(z)=(z^\alpha)_{|\alpha|=a_\tau}\), since every column has
height one. For the symmetric-power matrix
\(C(A)_{\beta,\alpha}=[z^\beta](A^{\mathsf T}z)^\alpha\),
coefficient comparison gives
\[
              e(Az)=C(A^{\mathsf T})^{\mathsf T}e(z).
\]
This identity holds over \(\mathbb Z[A]\), also when \(a_\tau=0\).
On the displayed orbit use \(\rho_s(g)\)
for the symmetric power of \(\iota_s(g)\) at even \(s\)
and of \(\iota_s(g^{-\mathsf T})\) at odd \(s\), and let
\(\rho_{\rm let}(g)=\bigotimes_s\rho_s(g)\).
On even embeddings, \(p\) times the transpose of the
conjugated rational matrix is
\(p\iota_s(\gamma_e^{-1})\), with middle factor
\(p d^{-1}\). On odd embeddings the transpose instead is
\(\iota_s(\gamma_e^{\mathsf T})\), with middle factor \(d\).
Outside this orbit, a factor of positive degree lies away from
\(\lambda,\bar\lambda\), where both \(\gamma_e\) and its inverse are
integral. A factor of degree zero has trivial action even above
\(\lambda,\bar\lambda\). Therefore the \(p^{A_\lambda}\)-scaled source
matrix for this edge is the tensor product of an integral invertible
transition on the other Weyl factors and the transpose of
\[
   \rho_{\rm let}(g_e)\,
       \operatorname{diag}_{\mu}(p^{\operatorname{dep}(\mu)})\,
       \rho_{\rm let}(\beta_b^{-1}).
\]
Here \(\operatorname{dep}(\mu)\) counts exponents in coordinates
\(r+1,\ldots,k\) on even embeddings and \(1,\ldots,r\) on odd
embeddings. This follows by taking symmetric powers of the two
diagonal matrices. In particular \(Y_\lambda\) preserves \(M\).
The formula is the edge sum on the original class lattice.

\indent{\it Size conditions for the local calculation.}
Set \(\theta=(m^2f)^{-1}\).
The polynomial estimates below use
\[
  0<2r\le k,\quad 0<\theta\le1,\quad a^4\le q,\quad
             (N_{\rm orb}k\log q/\theta)^5 P^{3r}\le a .
\]
These hold uniformly on the exceptional mark for
sufficiently large \(x\). Indeed \(m\asymp\sqrt x\),
\(k\asymp x^5\), \(f=O(x^{11}\log x)\), \(N_{\rm orb}\le f\),
\(r=r_p=O(\log x)\), and \(e\le r\).
In particular \(2r\le k\) and \(r^2m\le k\).
Since \(a=xb\) and \(\log b=x^\epsilon+O(1)\),
\[
            a^4\le b^5\le\exp(m)\le p^{eN_{\rm orb}}=q .
\]
Indeed \(d\equiv9239\bmod 18480\) gives \(-d\equiv1\bmod8\)
and \(-d\equiv1\bmod\ell\) for \(\ell=3,5,7,11\). All primes
below \(13\) therefore split in \(K\), whereas \(p\) is inert.
Also \(eN_{\rm orb}\ge m\). Also
\(\log q\le eN_{\rm orb}\log x_1\) and
\(P^{3r}\le x_1^{3r^2}\le\sqrt b\), because
\((\log x)^2\log x_1=o(\log b)\).
Finally \((eN_{\rm orb}^2 k\log x_1/\theta)^5\) is bounded by a
fixed power of \(x\), uniformly in \(p,\lambda\).
Its product with \(\sqrt b\) is at most \(a\) for large
\(x\). This gives the second large-degree inequality.

Put
\[
      C_{\rm div}=N_{\rm orb}a\left(P^{-2r}+\frac{r^2}{kP}\right).
\]
Let \(w^2=p\) on extending scalars if necessary. Let
\(b_\mu\) be the diagonal symmetric-power pairing, with
integral complementary weights \(b'_\mu\) satisfying
\(b_\mu b'_\mu=p^{h_0}\).
For the exact common exponent put \(h_0=N_{\rm orb}k^2eN_{\rm orb}\).
If \(M_s=a!/\prod_i\mu_{s,i}!\), take
\(b_\mu=p^{h_0}/\prod_sM_s\) and \(b'_{\mu}=\prod_s M_s\).
Since \(a<q=p^{eN_{\rm orb}}\), the factorial valuation formula
bounds \(v_p(M_s)\) by \(keN_{\rm orb}\). This proves integrality.
The multinomial theorem proves that substitution by a
matrix and by its transpose are adjoint for the weights
\(1/M_s\), and hence for their scaled tensor product.
Finally \(k^2eN_{\rm orb}\,P^{2r}\le a\) follows from the displayed
large-degree bound and \(eN_{\rm orb}\le\log q\), so
\(h_0\le N_{\rm orb}a/P^{2r}\le C_{\rm div}\).
Write \(s_{\mathcal P}=[\mathrm{GL}_k(W):\mathcal P]\)
and \(d_{\rm let}\) for the number of monomials of degree \(a\)
in each of the \(N_{\rm orb}\) embedding factors. Thus
\[
 d_{\rm let}=\binom{a+k-1}{k-1}^{N_{\rm orb}}.
\]

Write \(W_0=\operatorname{diag}_\mu(w^{\operatorname{dep}(\mu)})\).
A saturated halfway restriction is a vector \(W_0F\)
with \(F\) over the coefficient fraction field such that
\(W_0\rho_{\rm let}(g)F\) is integral in every parahoric
direction. Choose \(h_{\rm clr}\ge0\) with
\(F_{\rm int}=w^{h_{\rm clr}}F\) integral. The condition is
\[
 W_0\rho_{\rm let}(g)F_{\rm int}\in
 w^{h_{\rm clr}}\mathcal O^{d_{\rm let}}
 \qquad(g\in\mathrm{GL}_k(W)).
\]

\subsection{The depth count for the endpoint restrictions}
\label{sec:exceptional-source-depth-count}

\sectionopening{In this subsection, we bound the valuations of the elementary divisors
of the two restrictions of Section~\ref{sec:exceptional-hecke-analysis}.
The proof counts coefficients satisfying the divisibility conditions
in coordinates adapted to the parahoric.}

Work over the residue coefficient field \(K_0\) of
characteristic \(p\) for the cycle of embeddings above. Write
\(k=2r+k_1\). A variable \(X_{b,s}\), \(0\le b<k\), is deep
when \(s\) is even and \(b\ge r\), or \(s\) is odd and \(b<r\).
Let \(D_j\) be the space of degree-\(a\) forms in each embedding
whose translates in all parahoric directions have no
coefficient of deep degree less than \(j\).
The condition then holds after every \(\mathrm{GL}_k(W)\)
translate. In fact the parahoric preserves the deep-degree
filtration modulo \(p\) in both parities. The action on the reduced coefficients factors through
\(\mathrm{GL}_k(W/pW)\).

Treat the complementary variables as coefficients in the field
\[
 L_0=K_0\bigl(X_{b,s}:
     (s\text{ even},\, b<r)\ \text{or}\ (s\text{ odd},\, b\ge r)\bigr).
\]
For each deep variable \(v=(b,s)\) put
\[
 \kappa_v=\begin{cases}P,&b<2r,\\P^{2r},&b\ge2r.\end{cases}
\]
Give a monomial in the deep variables weight
\(\sum_v\mu_v/\kappa_v\).
We show that any nonzero form in \(D_j\) has a nonzero
coefficient of weight at least \(j\).

Let \(B\) run through matrices over \(\mathbb F_q\) supported
on entries \((b,b+r)\), \(b<r\), and
\((b,t)\), \(b<r,\ 2r\le t<k\). There are \(r(k_1+1)\)
independent entries. Such matrices satisfy \(B^2=0\).
The translation by \((1+B)^{-1}\) fixes every shallow
variable. It takes a deep variable \(X_v\) to \(X_v-z_v(B)\),
where \(z_{t,s}\) at even \(s\) is
\(\sum_{b<r}X_{b,s}\iota_s(B_{bt})\), for \(t\ge r\),
and \(z_{b,s}\) at odd \(s\) is
\(-\sum_{t\ge r}X_{t,s}\iota_s(B_{bt})\), for \(b<r\).
Since the translates of \(F\in D_j\) have only terms of
deep degree at least \(j\), \(F(X-z(B))\in(X_v:v\text{ deep})^j\).
Substitute \(-B\) for \(B\) to obtain
\(F\in(X_v-z_v(B):v\text{ deep})^j\) at every point \(z(B)\).

We claim that all the coordinate functions
\(\iota_i(B_{bt})\), for any fixed embedding \(i\), are
\(L_0\)-linear combinations of the functions \(z_{v}(B)^{P^u}\)
with \(s+u=i\) and \(P^u<\kappa_v\).
For a column \(t\ge2r\), choose the \(r\) distinct integers
\(0\le u<2r\) for which \(s=i-u\) is even.
The \(r\) values \(z_{t,i-u}(B)^{P^u}\) have coefficient
matrix
\[
                 \bigl(X_{b,i-u}^{P^u}\bigr)_{u,b}.
\]
This uses \(\iota_s(y)^{P^u}=\iota_{s+u}(y)\) on the
residue field. The determinant is nonzero. Distinct
permutations use different monomials, because within any
one column the variables are distinguished either by
their embedding or by the distinct exponent \(P^u\).

Thus these values solve for every entry of the column.
For the entry \(B_{b,b+r}\), use at the embedding \(i\)
the variable \(X_{b+r,i}\) if \(i\) is even and \(X_{b,i}\)
if \(i\) is odd. Its coordinate function has a nonzero
coefficient at precisely this entry among the columns
below \(2r\). Subtract the already solved terms in the
columns \(t\ge2r\) and divide by the nonzero shallow
coefficient. When \(k=2r\), the columns \(t\ge2r\) are absent,
and this last calculation determines every \(B_{b,b+r}\) directly.
When \(r=1\) each interpolation determinant above is a single
nonzero shallow coordinate raised to its indicated power.
This proves the claim.

It follows first that the points \(z(B)\) are distinct.
It also follows, by taking the \(P\)-power or the
\(P^{2r}\)-power of the coordinate expression at its
original embedding, that for every deep variable \(v\)
\[
             z_v(B)^{\kappa_v}=g_v(z(B)),
\]
where \(g_v\) is a polynomial of weight strictly less
than one. Indeed the power moves the coefficient
functions to the corresponding later embedding, where the
claim expresses them using the allowed lower powers.
The product of the \(\kappa_v\) is
\[
         P^{N_{\rm orb}r+N_{\rm orb}rk_1}=q^{r(k_1+1)},
\]
the number of points.

For completeness, the weighted interpolation argument
for these points is as follows. Let
\(\psi_v=X_v^{\kappa_v}-g_v\), of weight one.
The ideals of the points are pairwise comaximal, as are
their \(j\)-th powers. The map to truncated polynomials
of degree less than \(j\) at all these points is therefore
surjective. Division using \(X_v^{\kappa_v}=\psi_v+g_v\)
expresses each polynomial in the span of
\(X^\alpha\psi^\gamma\), \(0\le\alpha_v<\kappa_v\).
In each replacement the term with \(g_v\) strictly lowers
weight and the other term removes \(X_v^{\kappa_v}\)
from the monomial preceding \(\psi^\gamma\).

This induction terminates, since the weights lie in a
discrete nonnegative subgroup of \(\mathbb Q\).
It never increases \(\operatorname{wt}(\alpha)+|\gamma|\).
Modulo the kernel of the truncated map the terms of
\(|\gamma|\ge j\) vanish. The number of remaining products
equals the dimension of the target, since the number
of points is \(\prod_v\kappa_v\). Their images are
therefore independent. If \(F\) had weight less than
\(j\), division would use only products with
\(|\gamma|<j\). Its zero image would force \(F=0\).
The change of shallow variables to coefficients is
injective, so it follows that a nonzero original
coefficient of \(F\) has weight at least \(j\).

Projection onto the monomial coordinates of weight
at least \(j\) is consequently injective on \(D_j\).
A monomial of weight \(u\) is counted at no more than
\(u\) positive integer thresholds. In the uniform
average over monomials of degree \(a\) in each embedding,
each variable has mean exponent \(a/k\). There are
\(N_{\rm orb}r\) deep variables with \(b<2r\), and at most \(N_{\rm orb}k\)
other deep variables. Thus the mean weight is at most
\[
    \frac ak\left(\frac{N_{\rm orb}r}{P}+\frac{N_{\rm orb}k}{P^{2r}}\right)
       \le N_{\rm orb}a\left(P^{-2r}+\frac{r^2}{kP}\right)=C_{\rm div}.
\]
Summing the injective dimension bounds gives
\(\sum_{j\ge1}\dim D_j\le C_{\rm div}d_{\rm let}\),
as required for both endpoint restrictions.

\subsection{The rank-two defect estimate}
\label{sec:exceptional-root-defect}

\sectionopening{In this subsection, we make the root calculation needed for the source
Hecke operator of Section~\ref{sec:exceptional-hecke-analysis}. The
two-dimensional calculation bounds the coefficients on the saturated
restrictions of Section~\ref{sec:exceptional-source-depth-count}.}

Fix a root \((b,b')\) and an embedding \(i\). In embedding \(s\)
write \(X_s,Y_s\) for the two variables, in this order at
even embeddings and in reverse order at odd embeddings.
Thus \(Y_s\) is the positive variable in the defect.
Put \(P_s=P^{(s-i)\bmod N_{\rm orb}}\). For an exponent \(\alpha\)
define
\[
 D=q\sum_s P_s\alpha(X_s),\qquad
 E=q\alpha(Y_i)+\sum_{s\ne i}P_s\alpha(Y_s).
\]
The defect of \(\alpha\) at \(i\) is \((E-D/q)/(q-1)\).

First work over the integral coefficient ring with
\(w^2=p\). Let \(c\) give weights on the variables with
\(1/2\le c(Y_s)-c(X_s)\le1\).
For a coefficient \(a_\alpha\), give the term
\(a_\alpha X^\alpha\) total weight
\(\operatorname{ord}_w(a_\alpha)+c\cdot\alpha\), where for \(a\ne0\)
\[
 \operatorname{ord}_w(a)=\max\{j\in\mathbf Z_{\ge0}:a\in w^j\mathcal O\}
                         =\lfloor2v(a)\rfloor ,
 \qquad \operatorname{ord}_w(0)=+\infty .
\]
We use the corresponding convention over the residue coefficient
field, with every nonzero coefficient of order zero.
Suppose all terms of all translates of \(F\) by the
root \(\mathrm{SL}_2(W)\) have weight at least
\(l+c\cdot\alpha\), where \(a_\alpha\ne0\) and
\(l=\operatorname{ord}_w(a_\alpha)\in\mathbf Z_{\ge0}\).
Thus \(a_\alpha\) is nonzero modulo \(w^{l+1}\). Over the residue
field take \(l=0\) and omit reduction.
We prove \(Eq\le D\).

Put \(\epsilon_s=-1\) if \(s\) has the parity of \(i\),
and \(\epsilon_s=1\) otherwise. In a new variable \(T\)
make the substitution \(\mathcal A_T\) given by
\[
 \begin{aligned}
 X_i&\longmapsto T^qX_i,&Y_i&\longmapsto X_i,\\
 X_s&\longmapsto T^{qP_s}X_s-\epsilon_s T^{P_s}Y_s,&
 Y_s&\longmapsto Y_s-\epsilon_s X_s &&(s\ne i).
 \end{aligned}
\]
All other variables are fixed. Let \(\bar\alpha\) be the
exponent obtained by merging \(Y_i\) into \(X_i\), and
let \(\Phi(T)\) be the coefficient at \(\bar\alpha\)
of \(\mathcal A_TF\), reduced modulo \(w^{l+1}\).

For the expansion at infinity put
\(\rho=(c(Y_i)-c(X_i))/q\). Give \(T\) weight \(-\rho\),
\(X_s\) weight \(c(X_s)+qP_s\rho\), and every other
variable its original weight. The main term of each
substituted variable has its original weight. At \(i\)
this uses \(c(X_i)+q\rho=c(Y_i)\). At \(s\ne i\)
the cross terms have strictly greater weight, since
\[
 P_s\rho\le 1/P<1/2,\qquad qP_s\rho\ge P/2>1 .
\]
These inequalities have a fixed positive additional term.
Thus \(T^D X^{\bar\alpha}\) has weight \(c\cdot\alpha\),
and its coefficient modulo \(w^{l+1}\) comes only from
main terms. The merged exponents and \(D\) recover the original pair by
\[
 \alpha(X_i)=D/q-\sum_{s\ne i}P_s\bar\alpha(X_s),\qquad
 \alpha(Y_i)=\bar\alpha(X_i)-\alpha(X_i).
\]
The other exponents are unchanged. The coefficient is therefore
\(a_\alpha\), nonzero modulo \(w^{l+1}\).
For \(T\)-degree greater than \(D\) the weight is strictly
less than \(c\cdot\alpha\), so the coefficient vanishes
modulo \(w^{l+1}\). Hence \(\deg\Phi=D\).

For each finite point take \(r_0\in W\), put
\(t_0=\iota_i(r_0)\), and shift \(T\mapsto T+t_0\).
The root matrix is
\(\left(\begin{smallmatrix}0&1\\-1&-r_0\end{smallmatrix}\right)\)
if \(i\) is even, with \(+r_0\) in the last entry if \(i\)
is odd. It has determinant one. The action on the two
variables in any embedding sends \(X_s\) to a signed \(Y_s\),
and \(Y_s\) to a signed
\(X_s+\epsilon_s\iota_s(r_0)Y_s\), with the whole
parenthesis sharing its sign. This follows by reading the
matrix for even embeddings and its inverse transpose for odd
embeddings in the reversed order of the two variables.

Compose that root substitution with \(\mathcal A_{T+t_0}\).
The result on each of \(X_s,Y_s\) is the signed image
under \(\mathcal A_T\) of the swapped variable,
up to errors on the image of \(Y_s\) with coefficients
in \(p\mathcal O[T]\).
Indeed for \(s\ne i\) the change in \(\mathcal A_T(X_s)\)
modulo \(p\) is
\[
 t_0^{P_s}(X_s-\epsilon_sY_s)
       =-\epsilon_s\iota_s(r_0)\mathcal A_T(Y_s)
                         \pmod p .
\]
Here the shifts of \(T^{qP_s}\) and \(T^{P_s}\) have
the same constant modulo \(p\), by the Frobenius cycle.
At \(i\) the change is \(t_0^qX_i=t_0X_i\) modulo \(p\),
and \(-\epsilon_i=1\). The errors consist only of
\(p\)-multiples of polynomials times \(X_s,Y_s\), or
of \(X_i\) after merging. This follows by expanding the
two shifted \(p\)-powers. Over the residue field the
errors vanish.

For this finite expansion give \(T\) weight \(+\rho\),
\(X_s\) weight \(c(X_s)\), \(Y_s\) weight
\(c(Y_s)-P_s\rho\) for \(s\ne i\), and \(Y_i\) weight
\(c(Y_i)-q\rho\). The signed image of the swapped
variable has weight at least the weight of the source vector. For \(s\ne i\) the required two inequalities
are \(c(Y_s)-P_s\rho\ge c(X_s)\) and
\(c(X_s)+qP_s\rho\ge c(Y_s)\); at \(i\) they
hold with the stated \(\rho\). Each error still has
weight at least the source weight, because a factor
\(p=w^2\) contributes two, while the difference
lost in either variable is at most \(1+1/P\).
Applying this to the inverse root translate of \(F\)
shows that all terms of \(\mathcal A_{T+t_0}F\)
have weight at least \(l+c\cdot\alpha\) in this
finite expansion. Now \(T^E X^{\bar\alpha}\) has weight
\(c\cdot\alpha\). Every lower \(T\)-degree at that
exponent has zero coefficient modulo \(w^{l+1}\).
Thus \(\Phi\) vanishes at \(t_0\) to order at least \(E\).

Choose one lift \(r_0\in W\) of each class in \(W/pW\).
Differences of distinct lifts are units in \(W\), so their images
under \(\iota_i\) remain units modulo \(w^{l+1}\). Thus the monic
powers \((T-t_0)^E\) are pairwise coprime in this quotient
polynomial ring. Their product divides the nonzero
polynomial \(\Phi\), giving \(Eq\le D\). This proves
that the defect of the extreme term is nonpositive.
Taking \(l=0\) over the residue field with the height
weights proves the least-height fact used in the flag
count.

For the edge divisibility number the coordinates \(0,\ldots,k-1\).
Choose a root across the two blocks, \(b<r\le b'\), and
take \(c\) to be the ordinary depth.
In this case \(Y_s\) is deep and \(X_s\) is shallow in both
parities, so \(c(Y_s)-c(X_s)=1\). Fix \(i\) and change these weights by
subtracting one third of the defect functional at \(i\).
The increments of the changed weights are still in
\([1/2,1]\): the increments of the defect are
\(1+2/(q-1)\) at \(i\) and \(2P_s/(q-1)\) elsewhere,
all in \([0,3/2]\).

Suppose every root translate initially has order plus
ordinary depth at least \(v_0\). If the changed bound
failed in even one translate, choose an extreme term of
minimal order plus changed weight over all translates.
Such a minimum exists, because the exponents lie in a
finite set and nonnegative integral orders with weight
below \(v_0\) are bounded. The estimate just proved says that the extreme term has nonpositive
defect. Its ordinary depth plus order would therefore
be below \(v_0\), a contradiction.
Thus
\[
    \operatorname{ord}_w(a_\beta)+\operatorname{dep}(\beta)
             \ \ge\ v_0+\operatorname{defect}_i(\beta)/3 .
\]

In particular let \(v=w^{-h_{\rm clr}}W_0F\) be a saturated
halfway restriction with \(F\) integral and
\(w^{-h_{\rm clr}}W_0\rho_{\rm let}(g)F\) integral in every
direction \(g\). Apply the last estimate with \(v_0=h_{\rm clr}\). The Levi commutes with \(W_0\), since it
preserves the block degrees. Consequently in every
Levi translate of \(v\), a coefficient of defect at
least \(3u\) is divisible by \(w^u\).
For the pairing with a translated monomial, move its
Levi matrix to the transpose on \(v\). By the diagonal
pairing formula the resulting scalar is divisible
by \(w^u\) at the same defect threshold.

\subsection{Counting forms with bounded local defect}
\label{sec:exceptional-defect-packing}

\sectionopening{In this subsection, we use the two-variable estimate of
Section~\ref{sec:exceptional-root-defect} to bound a dimension in the
residue representation. We count the permitted monomials after
imposing the same conditions under all elements of the Levi.}

Write \(b_0=r-1\) and take the defect bound \(3t\) at the
root \((b_0,r)\), where \(t\) is an integer with \(t\ge2(k+1)\). Put
\[
 k_W=W/\mathfrak m_W=\mathbb F_q,\qquad
 k_{\mathcal O}=\mathcal O/\mathfrak m_{\mathcal O},\qquad
 L_r=\mathrm{GL}_r\times\mathrm{GL}_{k-r}.
\]
Let \(S\) be the \(k_{\mathcal O}\)-space of forms of degree \(a\)
in each embedding for which every \(L_r(k_W)\)-translate has
all defects along \((b_0,r)\) at most \(3t\).
The action in embedding \(s\) uses the residue of \(\iota_s\)
and the prescribed inverse transpose at odd \(s\).
Every other simple root lies within a Levi block.

The rank-two estimate of Section~\ref{sec:exceptional-root-defect}
gives the following fact at the roots inside one Levi block. Among the nonzero coefficients
of all Levi translates of a nonzero polynomial, choose
one of least height, with height of \(X_{b,s}\) given
by \(b\) on even embeddings and \(-b\) on odd embeddings.
The defect at that coefficient is nonpositive at each
embedding for every simple root inside the block.
The required root calculation applies without a
homogeneity requirement on the polynomial, since the
root substitutions are linear and preserve the degree
at each embedding. 

A least-height coefficient occurs at a representative
of a Levi flag. Indeed write a Levi element as \(g=u x\)
with \(u\) lower triangular modulo \(p\) and \(x\) a
chosen representative of its left coset. On even
embeddings an off-diagonal term of \(u\) strictly increases
the variable index, and on odd embeddings inverse transpose
strictly decreases it. Each increases the height.
Thus at the least-height coefficient \(u\) contributes
only its diagonal action, with a nonzero factor.
The coefficient at \(x\) is therefore already nonzero.

For a positive integer \(M=q^j\), take a family
\((F_u)_u\) in \(S\) indexed by the vectors \(u\) with
\(0\le u_{b,s}<M\). In each embedding put
\[
  \gamma_{u,b,s}=u_{b,s}
        +\mathbf1_{b=b_0}\,M\left(
             k-\left\lfloor\frac{\sum_c u_{c,s}}M\right\rfloor
                              \right).
\]
Then \(X^{\gamma_u}\) keeps the original residue \(u\)
modulo \(M\), while the degree of \(\gamma_u\) in each
embedding belongs to \([Mk,M(k+1))\).
Pack the family as
\[
               F_{\rm pack}(X)=\sum_u X^{\gamma_u}F_u(X^M).
\]
This linear map is injective by distinct exponent residues.
The residue entries of every translated matrix lie in the
images of \(\mathbb F_q\), so the substitutions commute
with \(X\mapsto X^M\). Consequently any nonzero coefficient
at \(\alpha\) in a Levi translate of the packed polynomial
comes from a term with exponent
\(\alpha=M\beta+\eta\), where \(\beta\) occurs in a translate
of some \(F_u\) and \(\eta\) occurs in the translate of its
monomial \(X^{\gamma_u}\). The degrees of \(\eta/M\) are in
\([k,k+1)\), because linear substitutions preserve them.

The defects along \((b_0,r)\) of \(\beta\) are at most \(3t\).
In the defect of \(\eta/M\), the term with factor \(q\) is
bounded by \((k+1)q/(q-1)\); the singled-out term with factor \(-1\)
is nonpositive. Including the other weighted differences gives
\[
 \frac{k+1}{q-1}\left(q+\sum_{l=1}^{N_{\rm orb}-1}P^l\right)
   =(k+1)\left(1+\frac1{P-1}\right)\le2(k+1).
\] Thus each of these defects of \(\alpha/M\) is at most
\(3t+2(k+1)\le4t\). Its degree at each embedding is in
\([a+k,a+k+1]\).

We move the boundary-root bound into the zero-defect cone
by a common integral shift. Put \(\mu_b=P^{2(b_0-b)}\)
for \(b\le b_0\) and \(\mu_b=0\) otherwise.
Put \(\nu_{b,s}=\mu_b\) on even embeddings and \(P\mu_b\)
on odd embeddings. Put \(\varepsilon_s=(-1)^s\). The cyclic steps
\(\sigma_{b,s}=
\varepsilon_s(P\nu_{b,s+1}-\nu_{b,s})\) are \((P^2-1)\mu_b\) on even
embeddings and zero on odd embeddings. It is integral and
nonnegative, with degree at most \(P^{2r}-1\) at every
embedding. Along a simple root, its defects are
\(P^2\mu_{b+1}-\mu_b\) on even embeddings and
\(P(\mu_{b+1}-\mu_b)\) on odd embeddings. Thus they are
at most \(-1\) at the boundary root and at most zero
at all other simple roots.

Write \(\mathcal C_0\) for the cone in which all simple-root
defects are nonpositive, and \(\mathcal D\) for the nonnegative
degree slab with the bounds below. For a nonzero packed
family, choose a least-height
coefficient \(\alpha\) at a flag representative \(x\).
The fact about roots inside the Levi and the last
estimates show
\[
  \alpha/M+4t\sigma\in\mathcal C_0\cap\mathcal D,\qquad
  D_s=a+k+1+4t\sum_b\sigma_{b,s}\le a+4tP^{2r}.
\]
Since \(4t\sigma\in\mathbb Z^{kN_{\rm orb}}\), the point belongs to
\(M^{-1}\mathbb Z^{kN_{\rm orb}}\).

Therefore the linear map that lists the coefficients
at \(M(y-4t\sigma)\) in the flag translates, for
\(y\in\mathcal C_0\cap\mathcal D\cap M^{-1}\mathbb Z^{kN_{\rm orb}}\),
is injective on the packed families. Points giving
negative coordinates can be skipped.
It follows that \(M^{kN_{\rm orb}}\dim S\) is bounded by the
number of Levi flags times the number of these lattice
points. Divide by \(M^{kN_{\rm orb}}\) and let \(M=q^j\to\infty\).
The bounded polytope has boundary of measure zero,
and its normalized lattice counts converge to its volume
by the ordinary Riemann sums. This is the required
lattice-point bound for the volume calculation.

\subsection{The volume factor in the residue-defect estimate}
\label{sec:exceptional-pieri-volume}

\sectionopening{In this subsection, we compute the volume ratio in the dimension estimate of
Section~\ref{sec:exceptional-defect-packing}. Ordering the
exponents gives interlacing inequalities. Their volume
normalization follows by determinant expansion.}

Use the same parity sign \(\varepsilon_s=(-1)^s\).
For permutations \(\sigma_s\in S_k\), set
\[
 (T_\sigma \nu)_{b,s}
       =\varepsilon_s(P\nu_{b,s+1}-\nu_{\sigma_s(b),s}).
\]
Write \(q=P^{N_{\rm orb}}\). The sum of the entries at each embedding
is independent of the permutations. Let \(\mathcal D\)
be any slab of nonnegative vectors whose degree in the
embedding \(s\) is in \([D_s-1,D_s]\).
In coordinates \(T_1\nu\), the zero-defect cone
\(\mathcal C_0\) is given by the additional inequalities
\[
 \begin{cases}
  P\nu_{b+1,s+1}\le \nu_{b,s}, &\varepsilon_s=1,\\
  \nu_{b+1,s}\le P\nu_{b,s+1}, &\varepsilon_s=-1,
 \end{cases}
 \qquad (b<k-1).
\]
Indeed put \(\beta=T_1\nu\) and
\(d_s=\nu_{b,s}-\nu_{b+1,s}\). The signed weighted
difference of the two relevant beta coordinates is
\(d_s-Pd_{s+1}\). Summing with weights
\(P^{(s-i)\bmod N_{\rm orb}}/(q-1)\) gives \(-d_i\), because the
cycle closes with \(P^{N_{\rm orb}}=q\). The remaining term of
the defect is \(\beta_{b+1,i}\) if \(i\) is even and
\(\beta_{b,i}\) otherwise. Thus zero defect is the
displayed pair of inequalities.
We prove
\[
 \operatorname{vol}(\mathcal C_0\cap\mathcal D)
       =\frac{\operatorname{vol}(\mathcal D)}
             {\prod_{b=1}^k(1+q+\cdots+q^{b-1})}.
\]

First take \(\nu\) with distinct entries in each embedding,
avoiding also equality in adjacent comparisons. These
restrictions discard only finitely many hyperplanes.
For each \(s\) let \(M_s\) be the \(k\)-square matrix of
indicators of the inequalities
\(\varepsilon_s(P\nu_{b,s+1}-\nu_{c,s})>0\).
The product \(\prod_s\det M_s\) is unchanged if the entries
in any one embedding are independently permuted, since this
permutes the covectors of one determinant and the columns of
another with the same sign.

Sort the entries of \(\nu\)
decreasingly in each embedding. For two decreasing sequences
\(x,y\), the determinant of \((1_{x_b>y_c})_{b,c}\)
is the indicator of interlacing
\(x_0>y_0\ge x_1>y_1\ge\cdots\).
Indeed each covector consists of zeros followed by ones,
and the first positions of the ones are nondecreasing.
The determinant vanishes if two covectors coincide or there
is a zero covector. In the remaining case the first positions
are \(0,\ldots,k-1\) and the matrix is triangular with
diagonal ones. For the reversed inequality transpose
and interchange the two sequences. Thus the product of
determinants indicates the cone inequalities and
positivity on the sorted arrays.

Conversely the cone inequalities and positivity force
the entries of \(\nu\) to be decreasing in each embedding,
by the same interlacing inequalities. Therefore the
number of tuples of permutations of the embeddings sending
\(\nu\) to a point satisfying these conditions equals that
product of determinants. Expanding the determinants
gives the signed sum over the tuples \(\sigma\) of the
indicators of \(T_\sigma\nu>0\), with sign
\(\prod_s\operatorname{sgn}\sigma_s\). Multiply by the
degree-slab condition, common to all terms, and integrate.

To compute the resulting volumes, eliminate the embedding
vectors cyclically in
\(P\nu_{s+1}=\Pi_{\sigma_s}\nu_s+\varepsilon_s\beta_s\),
where \(\Pi_{\sigma_s}\) is the corresponding permutation
matrix. Eliminating \(N_{\rm orb}-1\) vectors gives diagonal factors
\(P\) on each eliminated coordinate. The final block is
\(P(1-q^{-1}\Pi_\sigma)\), with \(\Pi_\sigma\) the product
round the cycle. Thus
\[
 |\det T_\sigma|
       =P^{kN_{\rm orb}}|\det(1-q^{-1}\Pi_\sigma)|.
\]
Each determinant is nonzero since permutation eigenvalues
have absolute value one and \(q>1\).
For a prescribed product \(\pi\) there are \((k!)^{N_{\rm orb}-1}\)
tuples yielding it.

Each reordering of the embedding coordinates has Jacobian of
absolute value one. Writing \(N=N_{\rm orb}\) in this calculation,
the integrated identity is therefore
\[
 \frac{(k!)^N}{|\det T_1|}\operatorname{vol}(\mathcal C_0\cap\mathcal D)
 = \operatorname{vol}(\mathcal D)
   \sum_{\sigma\in(S_k)^N}
   \frac{\prod_s\operatorname{sgn}(\sigma_s)}{|\det T_\sigma|}.
\]
Grouping by the product permutation gives
\[
 \operatorname{vol}(\mathcal C_0\cap\mathcal D)
 =\operatorname{vol}(\mathcal D)\,
  \frac{(1-q^{-1})^k}{k!}
       \sum_{\pi\in S_k}
          \frac{\operatorname{sgn}\pi}{|\det(1-q^{-1}\Pi_\pi)|}.
\]
The indicator determinants and their Jacobians were computed for each
sign separately, so this factor also applies to the interlacing cone
with one positive embedding, \(P=q\), and the unit simplex
\(\sum_b\beta_b\le1\), \(\beta_b\ge0\), of positive volume. In this case the
step map is scalar multiplication by \(q-1\), and the
cone is the cone of \(\beta_b\ge q\beta_{b+1}\),
\(\beta_{k-1}\ge0\). Put
\(d_b=1+q+\cdots+q^b\) and \(\beta_k=0\).
The triangular map
\(\beta_b\mapsto d_b(\beta_b-q\beta_{b+1})\)
maps this cone to the nonnegative orthant, preserves the
sum of coordinates and has determinant \(\prod_b d_b\).
This proves the claimed factor for every \(N_{\rm orb}\).

Here is the consequence of the corresponding lattice-point
bound. Section~\ref{sec:exceptional-defect-packing} shows that the bounded-defect space \(S\) has dimension
at most the number \(F_L\) of flags of the two-block Levi
times \(\operatorname{vol}(\mathcal C_0\cap\mathcal D)\),
with \(1\le D_s\le a+E\) and \(E=4tP^{2r}\).
The parahoric index times \(F_L\) is the number of all
flags of \(\mathbb F_q^k\), namely
\(\prod_{b=1}^k(1+q+\cdots+q^{b-1})\).
A complete flag is uniquely its \((k-r)\)-plane with the
flags on that plane and on the quotient. Thus the volume
factor cancels this index and
\[
       [\mathrm{GL}_k(W):\mathcal P]\dim S
                  \le \operatorname{vol}(\mathcal D).
\]
The nonnegative vectors in one embedding with degree in
\([D_s-1,D_s]\) have volume
\((D_s^k-(D_s-1)^k)/k!\le D_s^{k-1}/(k-1)!\).
If \(8N_{\rm orb}ktP^{2r}\le\theta a\), then
\(N_{\rm orb}(k-1)E/a\le\theta/2\). Therefore
\[
 \operatorname{vol}(\mathcal D)
 \le \exp\!\left(\frac{N_{\rm orb}(k-1)E}{a}\right)
                  \left(\frac{a^{k-1}}{(k-1)!}\right)^{N_{\rm orb}}
 \le (1+\theta)\binom{a+k-1}{k-1}^{N_{\rm orb}}.
\]
The last step uses \(0<\theta\le1\) and
\(\exp(\theta/2)\le1+\theta\).

\subsection{An integral average in one matrix variable}
\label{sec:exceptional-single-average}

\sectionopening{In this subsection, we construct one integral functional on polynomials
in a generic matrix. The invariance and vanishing properties are
chosen for the Levi in Section~\ref{sec:exceptional-hecke-analysis},
while the congruence to evaluation at the identity will control the
pairing in Section~\ref{sec:exceptional-edge-average}.}

Let \(W\) be the local ring of the distinguished prime, with
residue field of order \(q=p^{eN_{\rm orb}}\), and fix one embedding into the coefficient ring \(\mathcal O\).
Let \(L_W\subseteq\mathrm{GL}_k(W)\) be the two-block Levi.
For integral weights \(\omega_i\), write
\[
 w_{\mathrm{in}}(\alpha)=\sum_{i,j}\omega_i\alpha_{ij},\qquad
 w_{\mathrm{out}}(\alpha)=\sum_{i,j}\omega_j\alpha_{ij}.
\]
Call \(X^\alpha\) bad if \(w_{\mathrm{in}}(\alpha)>t_0\).
Suppose \(D+k\le q\) and \(D<q\). There is an integral
functional \(I\) on the polynomials of degree at most \(D\), invariant
under conjugation by \(L_W\), that kills bad monomials and satisfies
\[
    I(F)\equiv p^{k^2eN_{\rm orb}}F(1)\pmod{\mathfrak b}
\]
for each ideal \(\mathfrak b\subseteq\mathcal O\) and each \(F\) of degree at
most \(D\) whose every Levi conjugate has all bad coefficients in \(\mathfrak b\).

Here is the construction. Work in degree \(d\le D\), on
\(U_d=(\mathcal O^k)^{\otimes d}\).
Let \(\mathcal S_d\) be the Schur algebra with basis the
occurrence matrices of pairs of tensor indices with the
same sequence of block parameters. For such an occurrence
matrix \(\alpha\), the corresponding basis element is the
coefficient of \(X^\alpha\) in
\((X_{\rm block}^{\mathsf T})^{\otimes d}\), where off-block
entries of \(X_{\rm block}\) are set to zero. The basis
elements have disjoint supports in the matrix entries.
For independent block matrices \(X,Y\), put
\(A(X)=(X^{\mathsf T})^{\otimes d}\). Comparing coefficients
of \(X^\alpha Y^\beta\) in \(A(X)A(Y)=A(YX)\) expresses each product
of two occurrence operators as an integral combination of these operators.
For an exponent involving an off-block variable the occurrence operator is zero.

The tensors of matrices in \(L_W\) span \(\mathcal S_d\)
over \(\mathcal O\). To verify this, first work over \(W\).
If a homogeneous polynomial of degree \(d\) over
\(\mathbb F_q\) in the block entries vanishes on all
invertible block matrices, its product with the block
determinant vanishes at every point of the affine space.
This product is homogeneous of degree \(d+k\le q\).
A homogeneous polynomial of degree at most \(q\) that
vanishes on all of this affine space is zero.

Indeed
reduction by the relations \(X_i^q=X_i\) gives a
polynomial of degree less than \(q\) in each variable,
and such polynomials are tested injectively by evaluation
on the grid. In degree \(q\) only the pure powers
\(X_i^q\) have to be changed, and their reductions of
degree one cannot cancel the other homogeneous terms.
The block determinant is a nonzero polynomial. Thus the
evaluations at invertible block matrices span the dual of
the space of degree-\(d\) polynomials over \(\mathbb F_q\).
Lift the matrices to \(L_W\), apply Nakayama to the finite
free coefficient space over \(W\), and extend along the
embedding.

For \(|\alpha|=d\), put
\(u_\alpha=p^{k^2eN_{\rm orb}}/\binom{d}{\alpha}\). These weights are
integral. By the factorial valuation formula each of the
\(eN_{\rm orb}\) relevant floors contributes less than \(k^2\) to
\(v_p\binom d\alpha\). Use \(u_\alpha\) to pair the
coefficients of polynomials in the generic matrix
variables. Let \(F^\sharp\in\mathcal S_d\) be the operator
whose coefficient at the occurrence matrix \(\alpha\) is
\(u_\alpha[X^\alpha]F\).
For \(F(X)=\operatorname{tr}(B^{\mathsf T}X)^d\), the multinomial
expansion gives \(F^\sharp=p^{k^2eN_{\rm orb}}(B_{\rm block}^{\mathsf T})^{\otimes d}\).
In \(F(g^{-1}Xg)\) the matrix \(B^{\mathsf T}\) is replaced by
\(g B^{\mathsf T}g^{-1}\). Since \(g\) is block diagonal,
taking diagonal blocks commutes with this conjugation.
Powers of linear forms span the degree-\(d\) space over the
coefficient field by polarization. Consequently
\[
           \bigl(F(g^{-1}Xg)\bigr)^\sharp
            =g^{\otimes d}F^\sharp(g^{-1})^{\otimes d}.
\]
For a tensor index \(j=(j_1,\ldots,j_d)\) let its weight
be \(\sum_l\omega_{j_l}\). Let \(U_+\) be the submodule
generated under \(\mathcal S_d\) by the basis tensors
\(e_{j_1}\otimes\cdots\otimes e_{j_d}\) of weight \(>t_0\). It is finitely generated and torsion-free,
hence free over the valuation ring. It is invariant
under both actions in the last conjugation identity.

Define \(I_d(F)\) to be the trace of \(F^\sharp\) on
\(U_d\) minus its trace on \(U_+\). This is integral and
conjugation invariant. If \(F=X^\alpha\) is bad, its
operator is zero on tensor indices of weight at most
\(t_0\), because the first indices of \(X^\alpha\) are the
column indices of \(F^\sharp\). Its image lies in
\(U_+\), so the two traces agree by the cyclic trace
identity for a map factoring through \(U_+\).
Thus \(I_d\) kills bad monomials.

Suppose now all the bad coefficients of every conjugate
of \(F\) are in \(\mathfrak b\). For a high-weight basis
tensor \(v\), write \(E_\alpha\) for the occurrence operator of
\(\alpha\). Then
\[
 F^\sharp v=\sum_{\alpha:\,E_\alpha v\ne0}
       [X^\alpha]F\,u_\alpha E_\alpha v \in \mathfrak b U_+.
\]
Indeed the input indices in each nonzero term have the weight of
\(v\), hence \(\alpha\) is bad. Also \(E_\alpha\in\mathcal S_d\),
so \(E_\alpha v\in U_+\) before reduction.
For a translate \(g^{\otimes d}v\) the same assertion
follows by the conjugation identity. Such translates
generate \(U_+\) by the integral Schur spanning just
proved. Hence \(F^\sharp U_+\subseteq\mathfrak b U_+\),
so its trace there belongs to \(\mathfrak b\).
Finally the trace on \(U_d\) of \((X^\alpha)^\sharp\)
is zero unless \(\alpha\) is diagonal. For a diagonal
\(\alpha\) there are \(\binom d\alpha\) identical diagonal
coefficients, so that trace is \(p^{k^2eN_{\rm orb}}\).
Thus the trace on \(U_d\) is \(p^{k^2eN_{\rm orb}}\) times
evaluation at 1 in degree \(d\). Summing
\(I_d\) for \(0\le d\le D\) gives the required average.

Conjugation invariance also gives
\(I(X^\alpha)=0\) whenever \(w_{\mathrm{in}}(\alpha)\ne w_{\mathrm{out}}(\alpha)\). Indeed conjugation by
the diagonal matrix with entries \((1+p)^{\omega_i}\)
scales that monomial by a nontrivial integer power of
\(1+p\) when the weights differ. The coefficient ring
has characteristic zero and no zero divisors.

\subsection{The simultaneous average on the coefficient space}
\label{sec:exceptional-edge-average}

\sectionopening{In this subsection, we tensor the functionals of
Section~\ref{sec:exceptional-single-average} across the embeddings in
the local representation. The estimates of
Sections~\ref{sec:exceptional-root-defect} and
\ref{sec:exceptional-defect-packing} yield both a pairing congruence
and a dimension bound for its range after reduction.}

Keep \(N_{\rm orb}=2h\), \(P=p^e\), \(q=P^{N_{\rm orb}}\), and \(r\) as above.
Put \(c_0=k^2eN_{\rm orb}\), \(h_0=N_{\rm orb}c_0\), \(c_1=5h_0\), and
\(t=3kc_1\). Write \(\rho_b=1_{b=r}-1_{b=r-1}\).
For a fixed copy \(i\), give a variable in covector \(b\) and
column \(c\) of the generic matrix in copy \(j\) weight
\[
 \omega_i(j,b,c)=P^{-h}
 \begin{cases}
  \rho_b, & j=i,\\
  q^{-1}P^{(j-i)\bmod N_{\rm orb}}(\rho_b-\rho_c), & j\ne i.
 \end{cases}
\]
Denote the weight of a monomial in all copies by
\(\omega_i(\nu)\). Write \(\operatorname{def}_i\) for the
defect at an embedding at the boundary root, in the convention
of the rank-two calculation.

Take one generic \(k\)-square matrix \(X_j\) for each copy.
At embedding \(s\) use the product of the entrywise
\(P^d\)-th powers of \(X_{s-d}\), in decreasing order of
\(d\), with \(0\le d<h\) in small parts and \(0\le d\le h\)
in deep covectors. In odd embeddings take the cofactor matrix
\(\operatorname{adj}(M)^{\mathsf T}\) of the corresponding
product before taking its covector. Let \(\mathcal B\) be the tensor
product of the symmetric powers of degree \(a\) of these
covector matrices. Its evaluation at \(X_j=1\) for all \(j\)
is \(1\). For a change of basis \(g\), replace the factor
in embedding \(s\) at position \(d\) by
\[
 g_s\bigl(g_{s-d}^{-1}X_{s-d}g_{s-d}\bigr)^{[P^d]}g_s^{-1},
              \qquad g_s=\iota_s(g).
\]
Brackets denote entrywise power. Call the resulting
substitution \(\mathcal B_g\). Modulo \(p\) these
conjugations cancel, because the \(P^d\)-power map
is a ring map there and takes \(g_{s-d}\) to \(g_s\).
The difference from the original factor has all
coefficients divisible by \(p=w^2\).

We give the weight estimate on \(\mathcal B_g\).
Fix \(|\epsilon|\le1/2\) and give the generic variables
weights \(\epsilon\omega_i\), adding the \(w\)-order to
the weight of each monomial coefficient. Every monomial
of any single entry of the factor at \(d\) has degree
\(P^d\) and weight between \(-1\) and \(1\), since
\(|\epsilon\omega_i(j,b,c)|\le P^{-h}\) and \(d\le h\).
Adding \(w\)-order two therefore makes every error term
weigh at least as much as the original entry monomial.
In particular each entry has weight at least
\(\epsilon P^d\omega_i(s-d,b,c)\).

For the matrix product put
\[
 A_{s,d}(b)=\frac{\epsilon\rho_b}{P^h}
                       \frac{P^{d+(s-d-i)\bmod N_{\rm orb}}}q,
                 \qquad u=\frac1{2P^h}.
\]
At \(d=0\), \(|A_{s,0}(b)|\le u\). For each \(d\le h\)
one has
\[
 \left|A_{s,d+1}(b)-A_{s,d}(c)
                   -\epsilon P^d\omega_i(s-d,b,c)\right|
                   \le u .
\]
Indeed the expressions agree unless \(s-d=i\).
At that wraparound the first term supplies exactly
the weight of the part, and the remaining column potential
has magnitude at most \(|\epsilon|P^{d-h}/q\le u\).
Along a path in a product of \(m\le h+1\) factors,
the potentials telescope, so all entries in covector
\(b\) weigh at least \(A_{s,m}(b)-(h+2)u\).
In an odd embedding a cofactor omits its own covector and
takes one entry in each other covector. The potentials
sum to zero over the covectors. Thus in both parities the
covector bound is
\(\varepsilon_s A_{s,m}(b)-k(h+2)u\), with
\(\varepsilon_s=1\) for even embeddings and \(-1\)
otherwise.

For \(m=h+1\) on deep covectors and \(h\) on small parts,
the term \(\varepsilon_s A_{s,m}(b)\) is exactly
\(\epsilon(1-1/q)\) times the coefficient of the
variable \((b,s)\) in the defect at \(i+h\).
For small parts the power simplifies to
\(P^{(s-i-h)\bmod N_{\rm orb}}\) after removing \(P^h\).
For deep covectors it is the same power except at
\(s=i+h\), when it is \(q\), giving the additional
deep term of the defect. The signs are those of the
two root variables, and the other potentials vanish.
Taking the symmetric powers and then the tensor
product adds these weights according to the covector
exponents \(\beta\). Hence, for every monomial \(\nu\)
in an entry of covector \(\beta\) of \(\mathcal B_g\), that
coefficient is divisible by \(w\) to the nonnegative
ceiling of
\[
 \epsilon\bigl((1-1/q)\operatorname{def}_{i+h}(\beta)
                     -\omega_i(\nu)\bigr)-N_{\rm orb}a k(h+2)u.
\]
The covector estimate uses exactly \(a\) factors in each
embedding, one covector factor for each variable counted
with its exponent.

The size hypotheses give \(N_{\rm orb}a k(h+2)+a+k<P^h\).
Indeed \(P^h\ge a^2\), \(h+2\le N_{\rm orb}k\), and
\(a\ge(N_{\rm orb}k)^5\ge(N_{\rm orb}k)^2+2\), with \(k<a\).
Thus the loss \(N_{\rm orb}a k(h+2)u\) is at most \(1/2\).
The sum of the cyclic geometric weights of the
defect is \(1/(P-1)\), and each embedding has degree
\(a\), so
\(|\operatorname{def}_{i+h}(\beta)|/q\le2a/q\le1\).
Taking \(\epsilon=1/2,-1/2\) shows that if the
coefficient survives modulo \(w^{c_1}\), then
\[
 |\operatorname{def}_{i+h}(\beta)-\omega_i(\nu)|
                       \le 2c_1+2\le t.
\]

The degree in each generic copy is at most
\(D=N_{\rm orb}a k(h+2)P^h\). This follows by adding the
degrees of the factors in each product, using at
most \(k\) factors of product entries for a cofactor
and \(a\) covector factors in each embedding. The same bound
holds in any basis. Our strict size inequality gives
\(D+k<q\), so the one-copy average applies.
At each copy \(j\) use its embedding and weights of the parts
\(\rho_b\), with bad threshold \(2tP^h\).
Let \(I_j\) be the resulting invariant functional,
and let \(I_j^0\) be \(p^{c_0}\) times evaluation at
the identity. Both are invariant under the Levi.

Apply some such invariant functionals in all
copies but \(j\), leaving a polynomial in \(X_j\).
If a coefficient of it survives modulo \(w^{c_1}\),
some original term survives and its other-copy
monomials are not killed by the chosen functionals.
Each has equal covector and column weights by invariance
under diagonal conjugation. Consequently for the
surviving term \(\omega_j\) is just its weight of the part
in copy \(j\), divided by \(P^h\).
The last weight bound has two consequences.
A defect above \(3t\) at \(j+h\) forces the weight of the part in this copy above \(2tP^h\), and a bad weight of the part forces defect above \(t\).

For \(g\) in the Levi, write \(C_g\) for the substitution
\(X_s\mapsto g_s^{-1}X_sg_s\) in every copy, and put
\(H_s=g_s\) for even \(s\), \(H_s=g_s^{-\mathsf T}\) for odd \(s\).
In each product defining \(\mathcal B_g\) the adjacent factors
\(g_s^{-1}g_s\) cancel. At an odd embedding we use the polynomial identity
\[
 \operatorname{adj}(g_s A g_s^{-1})^{\mathsf T}
     =g_s^{-\mathsf T}\operatorname{adj}(A)^{\mathsf T}g_s^{\mathsf T}.
\]
The two products of lengths \(h,h+1\) contribute to different
depth blocks. Projection onto either block commutes with \(H_s\).
Taking the symmetric powers and their tensor product therefore gives
the identity over the integral polynomial ring
\[
 C_g\mathcal B=\rho_{\rm let}(g)^{-1}\mathcal B_g\rho_{\rm let}(g).
\]
Fix \(j\) and let \(l_s\) be any of the invariant functionals above
for \(s\ne j\). For an integral coefficient vector \(v\), put
\[
 F_g(X_j)=\left(\bigotimes_{s\ne j}l_s\right)
                (\mathcal B_g)\,\rho_{\rm let}(g)v.
\]
Applying these functionals to the polynomial identity leaves
\[
 F_1(g_j^{-1}X_jg_j)=\rho_{\rm let}(g)^{-1}F_g(X_j).
\]

Now contract with all the \(I_j\) and call the
resulting matrix \(V\). Since the \(I_s\) are invariant under conjugation in their
respective copies, the basis identity gives
\[
 \rho_{\rm let}(g)Vv
 = \left(\bigotimes_s I_s\right)(\mathcal B_g)\rho_{\rm let}(g)v .
\]
The first weight consequence at \(j=i-h\) now shows that every coefficient of defect \(>3t\)
at \(i\) in every Levi translate of \(Vv\)
vanishes modulo \(w^{c_1}\). Indeed, once the other
copies are contracted the only surviving monomials
in copy \(j\) are bad, and \(I_j\) kills them.

For the pairing, replace \(I_j^0\) by \(I_j\) one
copy at a time. Fix the other copies and a saturated
halfway vector \(v'\). Pair the uncontracted
polynomial with \(v'\) using the diagonal weights.
Its degree is at most \(D\). Write this polynomial as
\(\Psi(X_j)=\sum_\beta b_\beta v'_\beta F_{1,\beta}(X_j)\).
The adjunction of \(\rho_{\rm let}(g^{-1})\) with
\(\rho_{\rm let}(g^{-\mathsf T})\) for the diagonal pairing gives
\[
 [X_j^\alpha]\Psi(g_j^{-1}X_jg_j)
 =\sum_\beta [X_j^\alpha]F_{g,\beta}(X_j)\,
       b_\beta\bigl(\rho_{\rm let}(g^{-\mathsf T})v'\bigr)_\beta .
\]
For a bad \(\alpha\), any first factor surviving modulo \(w^{c_1}\)
forces the defect of \(\beta\) to exceed \(t=3kc_1\).
Since \(g^{-\mathsf T}\) belongs to the same Levi, the rank-two estimate
of Section~\ref{sec:exceptional-root-defect} makes the second factor
divisible by \(w^{c_1}\). Thus all the bad
coefficients of every conjugate of the pairing
polynomial are in \((w^{c_1})\). The congruence
property of \(I_j\) shows that replacing \(I_j^0\)
does not change the pairing modulo \(w^{c_1}\).
With all identity evaluations the contraction
is \(p^{N_{\rm orb}c_0}1=p^{h_0}1\). This proves the desired
pairing congruence for \(V\).

Finally take \(C\) to be the integral coefficient
vectors whose Levi translates have coefficients
of defect \(>3t\) divisible by \(w^{c_1}\).
Here the translates in \(C\) range over \(L_r(W)\).
The rank-two estimate puts all saturated halfway restrictions
in \(C\), and the full contraction takes values there.
Given an integral \(v\) with \(w^{c_1-1}v\in C\), lift any
\(\bar g\in L_r(k_W)\) to \(g\in L_r(W)\) by lifting its two
invertible blocks. For every exponent \(\alpha\) of defect \(>3t\)
at some embedding,
\[
 w^{c_1-1}(\rho_{\rm let}(g)v)_\alpha\in w^{c_1}\mathcal O
 \ \Longrightarrow\ 
 (\rho_{\rm let}(g)v)_\alpha\in w\mathcal O\subset\mathfrak m_{\mathcal O}.
\]
Reduction commutes with each symmetric power and inverse transpose,
so the tested coefficient of \(\bar g\bar v\) vanishes.
Thus \(\bar v\in S\).
The flag count uses the inequalities:
\(t\ge2(k+1)\) and
\[
 8N_{\rm orb}ktP^{2r}
    =120N_{\rm orb}^2 k^4 eN_{\rm orb}\,P^{2r}
    \le (N_{\rm orb}k\log q)^5P^{3r}\le \theta a .
\]
For the first inequality use \(eN_{\rm orb}\le\log q\),
\(N_{\rm orb},k\ge2\), and \(\log q\ge40\log2>27\), which
follows from \(q\ge a^4\) and \(a\ge(N_{\rm orb}k)^5\).
The final bound follows from the large-degree
hypothesis and \(0<\theta\le1\).
The flag estimate therefore gives
\(s_{\mathcal P}\dim S\le(1+\theta)d_{\rm let}\).
This supplies both the congruence and the residue
dimension used in the edge Smith argument.

\subsection{The colength of the source Hecke operator}

\sectionopening{In this subsection, we combine the two restriction estimates of
Section~\ref{sec:exceptional-source-depth-count} with the congruence
of Section~\ref{sec:exceptional-edge-average}. Smith normal form gives
an explicit bound on the length of the quotient by the image of the
Hecke operator and the prescribed power of \(p\).}

The depth count of Section~\ref{sec:exceptional-source-depth-count}
bounds the sum of the dimensions of the residue spaces
above all positive depths by \(C_{\rm div}d_{\rm let}\).
Use \(C,V,S\) from Section~\ref{sec:exceptional-edge-average}.
In particular \(s_{\mathcal P}\dim S\le(1+\theta)d_{\rm let}\),
\(C\) contains the saturated halfway restrictions, and
\(w^{c_1-1}u\in C\) implies \(\bar u\in S\). The pairing
of \(V\) with a saturated halfway restriction agrees with
that of \(p^{h_0}1\) modulo \(w^{c_1}\).

Here is the linear algebra that uses those estimates.
On an edge the two restrictions are the origin value
acted on by \(W_0\rho_{\rm let}(g_e^{\mathsf T})\) and the
terminus value acted on by
\(W_0\rho_{\rm let}(\beta_b^{-1})\), respectively.
At either endpoint every class is incident to an edge, by the forward
coset description and the dual-edge bijection. On a fixed edge the
restriction at that class is invertible over the coefficient field,
since \(W_0\) and each change of coordinates are invertible there.
Both restrictions therefore have column rank \(d_X\).
Factor them as \(R_1=Q_1D_1\), \(R_2=Q_2D_2\), with \(D_i\) square
and the saturated bases \(Q_i\) admitting integral left inverses \(L_i\).
At a fixed class and an edge direction \(k_e\), the active
component of a saturated column of \(Q_i\) has the form
\(v=W_0\rho_{\rm let}(k_e)F\) over the fraction field.
The column is integral on every incident edge. Thus
\(W_0\rho_{\rm let}(g)F\) is integral on every representative of
\(\mathcal P\backslash\mathrm{GL}_k(W)\) at that class, using the
dual-edge bijection at the other endpoint.
For \(k'\in\mathcal P\), the matrix
\(W_0\rho_{\rm let}(k')W_0^{-1}\) is integral: each substitution
lowering depth by one has coefficient divisible by \(p=w^2\).
Thus these tests hold for every \(g\in\mathrm{GL}_k(W)\),
and in particular for every \(gk_e\).
Clearing the finitely many denominators of \(\rho_{\rm let}(k_e)F\)
by a power of \(w\) verifies the all-direction condition in
Section~\ref{sec:exceptional-root-defect} for \(v\).
Consequently every active component of \(Q_1,Q_2\) belongs to \(C\).

Let \(A_0=Q_2^{\mathsf T} U_e B\), where \(B\) is diagonal
multiplication by \(b_\mu\) and \(U_e\) is the direct sum of
the integral invertible edge transitions.

Write \(B_{\rm src}\) for the same diagonal \(b_\mu\) on the
input class coordinates. On the active coefficient of an edge,
write \(\rho=\rho_{\rm let}\). Adjointness gives
\(B\rho(g_e^{\mathsf T})=\rho(g_e)^{\mathsf T}B\), hence
\[
 (W_0\rho(\beta_b^{-1}))^{\mathsf T}B(W_0\rho(g_e^{\mathsf T}))
   =\bigl(\rho(g_e)W_0^2\rho(\beta_b^{-1})\bigr)^{\mathsf T}B .
\]
The other tensor factors commute with \(B\). Summing over the
edges gives \(D_2^{\mathsf T}A_0Q_1D_1=Y_\lambda B_{\rm src}\),
whose image lies in \(Y_\lambda M\).
To bound \(v(\det D_i)\), write \(t_j\) for the Smith factors of
one restriction, and \(v_j\) for the corresponding input basis. All
parahoric cosets occur at that endpoint by the two edge descriptions
above. Thus \(t_j\) divides every coefficient of
\(W_0\rho_{\rm let}(g)v_j\) in each active factor at every class,
for every \(g\in\mathrm{GL}_k(W)\). Indeed passage between
representatives acts integrally on the weighted lattice: in either
parity a substitution decreasing the deep degree by one has a
coefficient divisible by \(p=w^2\) for each such crossing. The
remaining tensor factors change by integral invertible matrices.

If \(2v(t_j)>\delta\) for an integer \(\delta\ge0\), every
coefficient of depth at most \(\delta\) in the unweighted translates
of \(v_j\) vanishes modulo the maximal ideal. Thus \(\bar v_j\)
belongs to the direct sum of \(d_X/d_{\rm let}\) copies of
\(D_{\delta+1}\). These reduced basis columns are independent.
Since \(v(p)=1\) and \(w^2=p\), we obtain
\[
 \begin{aligned}
 2v(\det D_i)
 &=\sum_j 2v(t_j)
 \le\sum_{\delta\ge0}\#\{j:2v(t_j)>\delta\}\\
 &\le\frac{d_X}{d_{\rm let}}\sum_{\delta\ge0}\dim D_{\delta+1}
 \le C_{\rm div}d_X .
 \end{aligned}
\]
Applying this at both endpoints gives
\(v(\det D_1)+v(\det D_2)\le C_{\rm div}d_X\).

On the edge space put \(B'=\operatorname{diag}(b'_\mu)\) and
extend \(V\) to each active factor. The invertible transitions
\(U_e\) act on the other tensor factors and commute with \(B,B',V\).
Since \(BB'=p^{h_0}1\) and \(L_2Q_2=1\), the matrix
\(B'U_e^{-1}L_2^{\mathsf T}\) is a right inverse of \(A_0\)
up to \(p^{h_0}\). Apply the average after this matrix, giving
\(B_0=VB'U_e^{-1}L_2^{\mathsf T}\) with values in \(C\). Then
\[
 A_0B_0-p^{2h_0}1
  =Q_2^{\mathsf T}B(V-p^{h_0}1)B'L_2^{\mathsf T}
  \equiv0\pmod{w^{c_1}} .
\]
The congruence pairs each saturated column of \(Q_2\) with
an integral column of \(B'L_2^{\mathsf T}\). The values of
\(Q_1\) also belong to \(C\).

Take Smith form for the image of
\(B_0\) in the complement of \(Q_1\) given by \(L_1\).
The projection \(1-Q_1L_1\) preserves \(C\), since integral
linear combinations of the columns of \(Q_1\) belong to \(C\).
Keep those nonzero divisors \(t_j\) dividing
\(w^{c_1-1}\), and write \(u_j\) for their primitive columns.
Then \(w^{c_1-1}u_j\) lies in \(C\) on each edge, so
each \(u_j\) reduces into \(S\) at every edge.
The columns of \(Q_1\) also reduce into \(S\).
These two lists together are independent modulo the maximal
ideal, since the primitive columns are basis vectors in the
complement. If \(u_{\rm keep}\) columns are kept, independence and the residue
dimension bound give
\[
 d_X+u_{\rm keep}\le
     (d_X/d_{\rm let})s_{\mathcal P}\dim S
       \le(1+\theta)d_X .
\]
Thus \(u_{\rm keep}\le\theta d_X\). The other Smith terms are
divisible by \(w^{c_1-1}\).

Let \(G\) be the sum of the image of \(A_0Q_1\) and the
span of the kept \(A_0u_j\). The near-inverse congruence
gives \(p^{2h_0}\mathcal O^{d_X}\subset
G+w^{c_1-1}\mathcal O^{d_X}\).
Since \(h_0\ge2\), \(w^{c_1-1}\) is a nonunit multiple of
\(p^{2h_0}\). Nakayama's lemma gives
\(p^{2h_0}\mathcal O^{d_X}\subset G\).
For finitely generated lattices \(L'\subseteq L''\) of the same
rank over the coefficient valuation ring, successive elimination
at an entry of least valuation diagonalizes the inclusion. Thus
\(\operatorname{length}_p(L''/L')=\sum_i v(t_i)\), where
\(t_i\) are the elementary divisors and \(v(p)=1\).
This normalized length is additive along inclusions by multiplicativity
of the determinants of the basis changes. Write \(L=\mathcal O^{d_X}\),
\(z=p^{j_p}\), and \(\Phi=A_0Q_1\). All the sums of images to
which we apply this formula are finitely generated and contain \(zL\).

The containment \(p^{2h_0}L\subset G\)
bounds the normalized length of \(L/(G+zL)\) by
\(2h_0d_X\). The quotient between \(\Phi L+zL\) and
\(G+zL\) is generated by the kept columns, each killed
by \(z\), so its normalized length is at most
\(j_p\#\{u_j\}\). Replacing \(\Phi L\) by \(\Phi D_1L\)
adds at most \(v(\det D_1)\), since the intervening
quotient is a quotient of \(L/D_1L\).

Put \(T=\Phi D_1L+zL\). Then
\(D_2^{\mathsf T}T\subseteq D_2^{\mathsf T}\Phi D_1L+zL\)
since \(D_2^{\mathsf T}(zL)\subseteq zL\). Multiplication by
\(D_2^{\mathsf T}\) identifies \(L/T\) with
\(D_2^{\mathsf T}L/D_2^{\mathsf T}T\), whose length is finite since
\(zD_2^{\mathsf T}L\subseteq D_2^{\mathsf T}T\).
Length additivity thus gives
\[
 \operatorname{length}_p\bigl(L/(D_2^{\mathsf T}\Phi D_1L+zL)\bigr)
 \le v(\det D_2)+\operatorname{length}_p(L/T).
\]
The sum of these endpoint valuations is at most
\(C_{\rm div}d_X\) and \(h_0\le C_{\rm div}\).
This proves
\[
  \operatorname{length}_p\!\bigl(M/(Y_\lambda M+p^{j_p}M)\bigr)
           \le (3C_{\rm div}+\theta j_p)d_X .
\]
In the class basis of \(M\), let
\(H=[\,Y_\lambda\mid p^{j_p}I_{d_X}\,]\).
The maximal minors of \(H\) generate the zeroth Fitting ideal of its cokernel.
Unimodular operations preserve this ideal. Diagonalizing \(Y_\lambda\)
therefore gives, with \(v_p(0)=+\infty\),
\[
 \min_{\#J=d_X} v_p(\det H_J)
 =\sum_{i=1}^{d_X}\min\{v_p(s_i(Y_\lambda)),j_p\},
\]
where \(s_i(Y_\lambda)\) are its Smith factors, including zeros.
All entries of \(H\) lie in \(R_\iota\), since they lie in
\(\overline{\mathbb Q}_p\) and have nonnegative valuation. The
same finite list of minors computes the minimum over \(R_\iota\)
and over \(\mathcal O\). This proves the bound on the original lattice.

Finally \(p^r\ge m\), \(r\ge1\), and \(P\ge p\) give
\(P^{2r}\ge mp\). The size bound \(r^2m\le k\) gives
\(r^2/(kP)\le1/(mp)\). Hence
\[
 3 C_{\rm div}\le \frac{6N_{\rm orb}a}{mp}=\frac{12 A_\lambda}{mp}.
\]
\begin{proposition}[Colength of the source Hecke operator]\leavevmode\label{prop:source-hecke-colength}
For each \(\lambda\in\Lambda\), the operator \(Y_\lambda\) preserves the
original source lattice \(M\). With \(j_p=\lceil 2mfa/p\rceil\),
the normalized colength satisfies
\[
 \operatorname{length}_p\bigl(M/(Y_\lambda M+p^{j_p}M)\bigr)
 \le d_X\left(\frac{12A_\lambda}{mp}+\frac{j_p}{m^2 f}\right).
\]
\end{proposition}

\section{Norm and index estimates for the translated images}
\label{sec:integral-poincare-bounds}

\sectionopening{In this section, we combine the derivative estimates of
Sections~\ref{sec:local-theta-derivatives} and~\ref{sec:exceptional-hecke-analysis}
with the calculations at the level primes. The common scalar of
Proposition~\ref{prop:shortness-normalization} gives the upper estimates
on the family of Section~\ref{sec:common-filling-assembly}.}

\subsection{Untwisted derivatives at the ramified prime}
\label{sec:marked-ramified-ordinary-jet}

\sectionopening{In this subsection, we specialize the integral CM calculation of
Section~\ref{sec:marked-integral-sections-ordinary-jets} to \(p=d\).
The ramified uniformizer changes the exponent in the estimate of
Section~\ref{sec:marked-column-gain}, including the contribution at
exponent zero.}

Put \(p=d\), \(\pi=\sqrt{-d}\), and normalize \(v(p)=1\).
Here \(v(\pi)=1/2\), \(p<x_1\), and \(p\nmid MNq_1\).
For twists with \(p\nmid q_Q\), the translations in the evaluated
weak-chain tensor may be taken supported on \(MNq_Q\). The original
vacuum's signed translation by an integral vector at a place fixes
the vacuum there. Thus every arrow is standard of level one at
\(p\). Its analytic scale is \(\pi_M s_{\rm jet}\).
In the linear forms of Section~\ref{sec:marked-integral-sections-ordinary-jets},
\(a_d\) and \(\Omega_0\) cancel, leaving the scalar \(\iota(\pi_M p_F)\).
We have \(\lvert\iota(\pi_M)\rvert_p=1\) since \(\pi_M\bar\pi_M=M\)
is prime to \(p\), and \(\lvert\iota(p_F)\rvert_p=1\) since \(p\nmid q_1\).

On the marked CM curve use \(g=-\log\theta\). Average
\(y(az)\) and \(g(az)\) over \(a^{p-1}=1\), with weights
\(a^{-1}\) and \(a^{-2}\), respectively, and denote the results
by \(T\) and \(g^\flat\). At the ramified place these roots lie
in \(\mathbb Q_p\), so their CM conjugates are themselves.
The pullback gives \(T=y+O(y^2)\) over \(\mathcal O\) and
\(Q_a(z)=\exp(a^2g(z)-g(az))\in1+y\mathcal O[[y]]\).
Since \(y(az)\in y\mathcal O[[y]]\), we have
\[
 \prod_{a^{p-1}=1} Q_{a^{-1}}(az)
     =\exp\bigl((p-1)(g^\flat(z)-g(z))\bigr)\in1+y\mathcal O[[y]] .
\]
The constant-one \((p-1)\)-st root is integral, since \(p-1\)
is a unit. Thus \(\exp(g^\flat-g)\in\mathcal O[[y]]=\mathcal O[[T]]\). The integral pullback of the parameter by
\(\pi\) has reduced order at most \(p\), by the torsion
argument for the original curve. Its root-of-unity covariance
then gives
\[
 T(\pi z)=\pi T(z)+b_1T(z)^p+
             \sum_{j\ge2}b_jT(z)^{1+j(p-1)},\qquad b_1\in\mathcal O^\times.
\]
Choose \(\varpi^{p-1}=-\pi/b_1\) and write
\(Y=T(\varpi z)/\varpi\). The equation
\(Y(\pi z)/\pi=Y-Y^p+\pi E(Y)\), with \(E\in U^2\mathcal O[[U]]\),
gives
\[
 Y\in\mathcal O[[z]],\qquad Y\equiv\sum_{j\ge0}z^{p^j}\pmod\pi.
\]
Indeed the recursion divides in degree \(n>1\) only by the unit
\(1-\pi^{n-1}\), and the reduction is the unique zero-constant
solution of \(Y-Y^p=z\).

The integral even section \(\theta(\pi z)\) gives
\(\exp(pg-g(\pi z))=R(x)\) with \(2\deg R<p\).
For \(2\le n<p\), \(\pi[z^n]g\) is integral. In
degree two use the two CM pullbacks at \(\beta,\bar\beta\)
and subtract their quadratic coefficients. For \(n>2\)
use \(g''=g''(0)+x\), since the factors \(n(n-1)\) are
units and \(x\in\mathcal O[[T]]\) with \(T=z+O(z^p)\).
It follows that \(pg-g(\pi z)\) belongs to \(\pi\mathcal O[[z]]\)
through degree \(p-1\), since \(p=-\pi^2\).

Exponentiation
preserves the congruence through those degrees because
\(k/2-v(k!)\ge1/2\) for \(k\ge1\). Triangular comparison
using \(x=z^2+\cdots\) gives \(R-1\in\pi\mathcal O[X]\).
Taking the formal logarithm gives \(pg-g(\pi z)\in\pi\mathcal O[[T]]\).
The component of degree \(2\) modulo \(p-1\) thus satisfies
\[
 pg^\flat(z)-g^\flat(\pi z)
 =\pi(aT^2+T^{p+1}H),\qquad a\in\mathcal O,\quad H\in\mathcal O[[T]].
\]
With \(c_\varpi=\varpi^{p+1}/p\) and
\(\Xi=-g^\flat(\varpi z)/c_\varpi\), the scalar
\(-\pi\varpi^2/(pc_\varpi)\) is a unit. The preceding identity
gives, coefficientwise, \((1-\pi^n/p)\Xi_n\equiv
\lambda[z^n]Y^2\pmod\pi\) for some \(\lambda\in\mathcal O\).

For \(n=2\) the multiplier is \(2\); for \(n>2\) it is a unit
congruent to one. Hence
\[
 \Xi\in\mathcal O[[z]],\qquad
 \Xi\equiv\lambda(Y^2-z^2/2)\pmod\pi .
\]
In particular the coupling indices now include \(e=0\).
The coefficients of \((z^{p^e}z)^{p^j}\) are \(2\lambda\)
for \(e>0\), \(\lambda\) for \(e=0,j>0\), and \(\lambda/2\)
for \(e=j=0\).

Use the same resolution of the integral vacuum as for the
exceptional jet. The basis entries are integral above \(p\),
since \(p\nmid q_1\). On \(K\), conjugation is identity
modulo \(\pi\); on the cyclotomic generator, the \(p^e\)-power
is the corresponding Frobenius. Therefore
\[
 \overline{\tau(w)}^{p^e}\equiv \tau_e(w)\pmod\pi,
 \qquad\tau_e=\langle-p^e\rangle\tau.
\]
This applies first on \(\mathcal O_E\) and then after clearing
denominators prime to \(p\). The basis identity turns the
single-curve terms into
\(\Gamma_e=\sum_{\tau,b,a}z_{\tau,b,a}^{p^e}z_{\tau_e,b,a}\).
The congruence error has the form \(\pi H\) with integral
coefficients and zero constant term. Since
\(v(\pi c_\varpi)=1/(p-1)\) and
\(v((\pi c_\varpi)^n/n!)=s_p(n)/(p-1)\ge0\), where
\(s_p(n)\) is the base-\(p\) digit sum, its exponential
\(\exp(\pi c_\varpi H)\) is integral coefficientwise. Scaling by the actual integral
factor \(\pi_Mp_F\) preserves this form.
We obtain the same matrix normal form as in the exceptional
case, now for all \(e\ge0\) and with
\(v(\varpi)=1/(2(p-1))\).

Use the null-direction proof with no charges or erasures and
with each congruence modulus \(p\) there replaced by \(\pi\).
The coefficient ring modulo \(\pi\) has characteristic \(p\),
so the same linear congruences, using \(p^e\)-th roots
of \(\pi\) where needed, work also for \(e=0\). Each
determinant contribution is multiplied by \(v(\pi)=1/2\). In detail,
with \(u_\tau=a\mathbf1_{\Phi_a}(\tau)\) and \(c_\tau,b_\tau\)
as in the column counts, write
\[
 E_{\tau,e}
 =\min(u_\tau/p^e,u_{\tau_e}+c_{\tau_e})
       +c_\tau/p^e+\min(b_\tau/p^e,b_{\tau_e}).
\]
The factorial bound gives the lower bound for every minor jet,
and therefore every Schur entry,
\[
 \frac{B_j}{2(p-1)}
 -\frac12\sum_{\tau,e\ge0}E_{\tau,e}
 -fn_{j+1}^3(1+\log_p\max(B_j,1)).
\]
If \(B_j=0\), the constant term is integral.

The positive contribution is
\(B_j/(2(p-1))=\frac12\sum_{e\ge1}B_j/p^e\).
Combining it with the deductions for \(e\ge1\) gives exactly
the positive-exponent terms \(D_{\tau,e}/2\) of the column counts.
The \(e=0\) coupling gives solely \(-\tfrac12\sum_\tau E_{\tau,0}\),
with partner \(\langle-1\rangle\tau\). This is the required
\(d_{pj}(\varnothing)\), including the exponent-zero subtraction.
The argument applies to every arrow with the same original tensor.
Transport of bases and composition of the finite class sums preserve
the gauge estimates. Since \(p\ne N\), the final branching
matrix is integral and its extra scalar is a unit. Thus the
restricted chain has valuation at least \(g_p-L_p\) at \(p=d\),
using the column comparison and the absence of collisions there.

\subsection{Integrality at the two original level primes}
\label{sec:marked-gauge-at-M}

\sectionopening{In this subsection, we treat the two primes dividing \(M\). The tensor
in Section~\ref{sec:seesaw-integral-tensor} can have denominators
there, so we use the actual translation parameter in
Section~\ref{sec:marked-integral-sections-ordinary-jets} to check the
unit bound.}

Let \(\ell\mid M\), so \(\ell=p_0\) or \(p_1\). These primes
split in \(K\) and are distinct from \(d,N\). For a twist
prime to \(\ell\), the admissible translations of the actual
tensor satisfy \(\bar\pi_M x\) integral above \(\ell\).
This is the datum of standard level \(\delta=\bar\pi_M\);
the argument allows translations with denominators at those places.
The genuine arrow scale in the notation of the ordinary jet bound is
\(c=\pi_M\), so for each homogeneous Schur entry of degree \(B_j\)
the ordinary multiplier is
\[
 \left|\frac{c}{\bar\delta d}\right|_\ell^{B_j}
 =|d^{-1}|_\ell^{B_j}=1.
\]
The rational action permits moving both finite adelic arguments
into the integral subgroup at all places above \(\ell\), by the
Cayley chart and weak approximation.

Let \(A\) be the resulting
finite adelic action on the Hom space, \(L\) its vacuum lattice, and
\(H=L\cap A^{-1}L\). At the places above \(\ell\), one has \(A L_w=L_w\);
hence \(\ell\nmid[L:H]\). The vacuum expansion of
Section~\ref{sec:seesaw-integral-tensor} expresses the translate of
\(T(x)v_L\) as a sum of translates \(T(A(x+y))v_L\), \(y\in L/H\).
Their coefficients are \(\Delta_A/[L:H]\) times the character of the
pair and a root of unity. Write \(a=\det H_A\) with \(H_A L=H\).
Put \(\vartheta=\upsilon_E|\cdot|_{\mathbb A_E}^{-1/2}\), where
\(\upsilon_E\) is the full splitting character.
Lemma~\ref{lem:weil-vacuum-composition} gives \(\Delta_A=\vartheta_f(a)\).
At infinity, \(\vartheta_\infty(z)=\prod_v\overline{z_v}^{-1}\).
If \(a^h=\alpha u\) with \(\alpha\in E^\times\) and
\(u\in\widehat{\mathcal O}_E^\times\), then
\[
  \Delta_A^h=\vartheta_f(a)^h=\prod_v\overline{\Phi_v(\alpha)} .
\]
Here \(h\) can be taken to be the class number, and \(\alpha\) is
a unit at every place above \(\ell\) since \(a\) is. Thus
\(v_\kappa(\Delta_A)=0\) at every \(\kappa\mid\ell\). For the determinant
\(t\) of either finite argument, Section~\ref{sec:marked-level-characters}
similarly gives \(t^h=\alpha_1 u_1\) in the norm-one torus for some
\(h>0\), with \(\alpha_1\in T_1(F_0)\) and \(u_1\in T_{1,f}^{0}\).
The finite character on \(u_1\) is a root of unity, and its value on
\(\alpha_1\) is the inverse infinite weight monomial on a unit
at every place above \(\ell\). Thus the full pair character is a
\(\ell\)-unit, even at a place of nontrivial tame character.
Finally \(\delta A(x+y)=A(\delta x+\delta y)\) is integral there.
Thus the span of the allowed translated vacua over the coefficient
valuation ring is preserved, including under the actions at the other
finite places.

Rational equivariance now gives the entrywise
bound in the transported gauges at the original points. The finite
class sums have trivial stabilizers and integral tensor coefficients.

The final branching has integral entries
and unit scalar at \(\ell\ne N\), since \(\pi_N\bar\pi_N=N\).
Consequently the restricted image of the full integral source
lies in the terminal unit ball at every place above \(\ell\).
The saving at \(\ell\mid M\) is zero because its positive partner set is
empty for a split prime. The distinct prime \(N\) uses the original
preimage clearing and has saving zero from \(N\ge x_1\).

\subsection{Norm and index bounds for the Poincar\'e images}
\label{sec:short-images-proved}

\sectionopening{In this subsection, we combine the integral estimates with the complex
norm bound of Section~\ref{sec:upper-chain-size}. The normalized
tensor of Section~\ref{sec:seesaw-integral-tensor} keeps both
estimates on the same Poincar\'e map before applying the scalar of
Proposition~\ref{prop:shortness-normalization}.}

First consider the class-sum normalization of a finite
upper tensor. The tensor is jointly invariant under the
upper levels with the last action one. At an intermediate
class variable the two adjacent kernels transform by
inverse coefficient actions, and the contracted product
with the invariant tensor is unchanged by the level.
The source factor is already invariant in its original
level. Thus the contracted integrand can be summed over
the Cartesian product of the original upper classes.

Each quotient measure at a definite stage is multiplied
by that stage's level index in the definition of the
algebraic lift. Its mass on a class is the reciprocal
of the class stabilizer order. All the intermediate
levels are free by reduction at an old odd distinguished place,
so every class has mass one in this calculation.
One can therefore expand the finite tensor after choosing
these class representatives. Individual translated
vacuum terms need not have the separate level invariance
of the combined tensor. Their terms are evaluations at
the same representatives in this one finite sum.

For each permitted tuple \(x\), write \(V_j(x_j)\) for its translated
upper vacuum on arrow \(j\). Let \(z(y)\) be the tuple of linked
translations in Section~\ref{sec:seesaw-tensor-translation-N}, with
one residue covector for every pair and every place dividing \(\pi_N\).
The components of \(z(y)\) have denominator at most \(N\) and vanish
at every place away from \(N\). Since \(x\) can be taken to vanish
above \(N\), the Heisenberg phases between \(x\) and \(z(y)\) are one.
Consequently
\[
 \sum_x\Psi_\xi(x)v_x^{\rm gl}
   =\sum_{x,y}\Psi_\xi(x)
          \bigotimes_{j=0}^{m-1} V_j(x_j+z_j(y)).
\]
The coefficients remain integral at every \(p\nmid q_\xi\), also
after equal tuples are collected. The original translation
denominators are preserved away from \(N\); above \(N\) the new
denominators are retained. By linearity, applying the upper lifts
and terminal restriction to this tensor identity gives equality on
the full source, before intersection with its ramified subspace.
At \(p=N\) the estimate on that subspace uses the direct lifts of
Section~\ref{sec:ramified-direct-lift}. In the charged calculation
the local Hecke operators act on the spherical place
and commute with the original level actions on these
data, so the modified tensor has the same joint invariance
and the same class-sum formula. A one-arrow gauge bound
in the transported coordinates therefore composes
inside each summand in the class sum. The ultrametric
inequality then preserves the resulting bound under
summing the classes and the integral tensor coefficients.

\begin{proposition}[Norm and index on the original translates]\leavevmode\label{prop:translated-norm-and-index}
Fix \(d,\epsilon\). For every sufficiently large integer \(x\) there
is a spanning set \(\mathcal S\) of everywhere integral forms in \(S\)
such that, for every complex automorphism \(\sigma\) and \(g\in G\),
\[
 \|\sigma\Theta_1P_g\phi\|^2\le e^{A-m\mathcal R+L}
       \qquad(\phi\in\mathcal S).
\]
For each \(t\subseteq G\) and each independent tuple \(y\) of images
\(P_g\phi\) with \(g\in t\) and \(\phi\in S\) everywhere integral,
\[
 \operatorname{Ind}(y)\le2|t|\dim(S)\,faB^3 .
\]
At each coefficient place over \(p\), its clearing matrix works for
every allowed twist of level prime to \(p\).
\end{proposition}

\begin{proof}

Fix \(p\) and a coefficient place \(\kappa=(p,\iota)\).
When \(p\ne N\) is split or satisfies \(p\ge x_1\), use the whole
integral ramified module, with gauge bound one.
At nonsplit \(p<x_1\), use that same module for the
ordinary and ramified cases. In the exceptional
case use
\[
 \bigl(Y_\Lambda^m M_\iota+p^{j_p}M_\iota\bigr)\cap S
\]
from Sections~\ref{sec:exceptional-charged-jet}
and \ref{sec:exceptional-hecke-analysis}, with
\(M_\iota\) the full original integral source. Indeed for
\(\varphi=Y_\Lambda^m u+p^{j_p}v\) in this intersection, the tensor
identity above applies to \(u,v\in M_\iota\). Its two terms have
gauge at most \(p^{2L_p-g_p}\) and \(p^{L_p-g_p}\), respectively.
The ultrametric bound therefore applies to \(\varphi\) even when
\(p\mid N-1\).
At \(N\), use the preimage of the unit gauge at
\(\delta_0\) under \(U_0^{m/2}\), intersected with
the original integral ramified source. These modules
are fixed after the embedding and before choosing any twist
or translate. At an exceptional prime put
\(J_\iota=Y_\Lambda^m M_\iota+p^{j_p}M_\iota\).
There is an inclusion
\[
 (M_\iota\cap S)/(J_\iota\cap S)
                      \hookrightarrow M_\iota/J_\iota .
\]

Choose a Smith basis over \(\mathcal O_{K_p}\) as in
Section~\ref{sec:exceptional-jet-hecke}. After extending to
\(R_\iota=\iota(\mathcal O_\kappa)\), it gives
\(M_\iota=\bigoplus_i R_\iota e_i\) and
\(J_\iota=\bigoplus_i d_i R_\iota e_i\).
All \(d_i\ne0\) since \(p^{j_p}M_\iota\subseteq J_\iota\).
On an integral tuple,
successively impose divisibility by \(d_i\) in coordinate \(i\).
In a nonzero coordinate choose a coefficient of least valuation
and subtract its multiples from the other columns. The ratios
belong to \(R_\iota\), so these operations pull back to
\(\mathcal O_\kappa\). Multiply the pivot column by \(d_i\).
A zero coordinate requires no operation. All preceding divisibilities and
membership in \(S\) are preserved by these column operations.
The resulting square matrix therefore satisfies
\[
 v_\iota(\det U)\le\sum_i v_\iota(d_i)
   =\operatorname{length}_p(M_\iota/J_\iota)\le d_XL_p .
\]
At \(N\) the successive coordinate restrictions of
Section~\ref{sec:ramified-source-clearing} give \(mfbd_X\) directly.
In the other cases the whole integral module suffices. The
determinant valuation in each case is at most \(d_X e_p\). For every allowed
twist prime to \(p\) the chain gauge after restriction
is at most \(p^{e_p-g_p}\) on this module.

Let \(z=c_{\rm ss}^{-1}\Pi\varphi\), using the common
scalar of Section~\ref{sec:seesaw-integral-tensor}.
Thus \(L_\xi z\) is the normalized upper chain at
\(\varphi\) on the original ramified source.
Set
\[
       U_g\varphi=|G|\,\rho(e_0)\rho(g)z .
\]
By the lower-chain equivariance of
Section~\ref{sec:seesaw-normalization},
\(\Theta_\xi U_g\varphi\) is the sum of the values of
\(L_\xi z\) at the finite translates, with
coefficients \(|G|e_0(s)\). They are algebraic integers:
for each irreducible character the coefficient of the
central idempotent multiplied by \(|G|\) is its degree
times the character on the inverse class.

The indicated
terminal translations are integral at the places over
\(p\). The transported gauge for a point and its right
translate by an integral invertible matrix is the same
on a fixed value. Thus the same bound \(p^{e_p-g_p}\)
holds after the projected translate at every terminal
point, with no change of the local source module.
This uses the original \(\Theta_\xi\) and its prescribed
level, so its unit gauges are exactly the lattices tested
in the index bound.

Lemma~\ref{lem:ramified-short-generators},
Proposition~\ref{prop:upper-terminal-norm} and
Lemma~\ref{lem:integral-finite-type-projection} give
\[
 \|\sigma\Theta_1 U_g\varphi\|^2
 \le \exp\!\left(
     A-m\mathcal R+2\sum_{p\in F}g_p\log p+2E_0+x^{99}\right).
\]
The same short generators span \(S\). The gauge exponents are
\(2L_p-g_p=e_p-g_p\) at nonsplit \(p<x_1\) other than \(d\),
at most \(L_p-g_p\le e_p-g_p\) at \(d\), and \(2mfb=e_N\)
at \(N\), where \(g_N=0\). They are zero elsewhere. Using
\(\sum_p e_p\log p\le E_0\), the rational rescaling in
Proposition~\ref{prop:shortness-normalization} now gives
the short length and index bounds for \(P_g=c_B U_g\)
on the original family. The span calculation
uses these same images, which are unchanged by the
nonzero scalar factors. All parameter estimates hold for
each fixed \(d,\epsilon\) at every sufficiently large
integer \(x\).
\end{proof}

\section{The mixed Gram determinant and the product formula}
\label{sec:gram-product-formula}

\sectionopening{In this section, we use the product formula to pass from valuations of
mixed pairings to a global determinant inequality. We use the
upper covolume bounds of Section~\ref{sec:integral-poincare-bounds}, the
critical-value bounds of Section~\ref{sec:common-critical-twist}, and the
lattice completion of Section~\ref{sec:chain-determinants-completion}.}

Use the normalized absolute value \(|\ell|_\kappa=\ell^{-1}\)
at a coefficient place \(\kappa=(\ell,\iota)\), where
\(\iota:\mathbb C\simeq\overline{\mathbb Q}_\ell\) is a field
isomorphism. Write
\(\bar\kappa=(\ell,\iota\circ\mathrm{conj})\). Say that a
family \(f_\kappa\) has height at most \(j\) if there is a
single \(H\ne0\) and bounds \(\alpha\in\mathbb R,\ e_\ell\ge0\)
such that
\[
 |\sigma H|\le e^\alpha,\qquad
 |H f_\kappa|_\kappa\le\ell^{e_\ell},\qquad
 \alpha+\sum_{\ell\in U} e_\ell\log\ell\le j
\]
for every complex automorphism, every coefficient place and
every finite set \(U\) of primes.

Height upper bounds add under
multiplication by multiplying the multipliers and adding the bounds.
For a nonzero constant \(z\), if \(|\sigma z|\le e^u\) and the
constant family \(z\) has height at most \(j\), then \(0\le u+j\).
Indeed, use its multiplier \(H\). The bound for the orbit of
\(Hz\) implies \(Hz\) is algebraic. A transcendental element can be sent to one of arbitrarily large
absolute value by extending a bijection of transcendence bases to
the algebraic closures. The same argument applies to a uniform finite-place
bound for a fixed cleared coordinate. A finite list of such algebraic
coordinates belongs to one number field, and its embeddings are the
restrictions of the existing coefficient or complex maps.

Each embedding of \(\mathbb Q(Hz)\) in \(\mathbb C\) or \(\overline{\mathbb Q}_\ell\)
extends to a map of the required type by matching transcendence
bases and then extending to their algebraic closures. Both fields have cardinality continuum.
For a transcendence basis \(B\), the algebraic closure of
\(\mathbb Q(B)\) has cardinality \(\max(\aleph_0,|B|)\).
Hence the two transcendence degrees are equal.
Write \(K=\mathbb Q(Hz)\) and take the finite set
\[
 U=\{\ell:\ |Hz|_w\ne1\text{ for some finite place }w\mid\ell\text{ of }K\}.
\]
For every \(\ell\in U\), the local degrees above \(\ell\)
sum to \([K:\mathbb Q]\); the archimedean degrees sum to
the same number. Dividing the logarithmic product formula
\cite[Theorem~7.15]{MilneANT} by \([K:\mathbb Q]\) therefore gives
\[
   0\le u+\alpha+\sum_{\ell\in U}e_\ell\log\ell\le u+j .
\]

Let \(w=(y_1,\ldots,y_n,z_1,\ldots,z_s)\) be a basis of the
target space, and \(\Theta_\xi\) its injective lift for twist
\(\xi\), with trivial twist \(1\). Set
\[
 G_\xi=\det\operatorname{Gram}(\Theta_\xi w),\qquad
 Z_\xi=\det(\Theta_\xi^*\Theta_\xi).
\]
Expressing \(w\) in an orthonormal basis gives
\(G_\xi=Z_\xi\det\operatorname{Gram}(w)\).
\begin{proposition}[Mixed Gram determinant inequality]\label{prop:mixed-gram-inequality}
For the basis \(w=(y,z)\) and the injective comparison lifts above,
suppose that the following bounds hold.
\begin{itemize}
\item For every \(\sigma\in\operatorname{Aut}(\mathbb C)\), the Gram determinant of the coordinatewise
  conjugates \(\sigma\Theta_1 y_i\) is at most \(e^c\), and
  each \(\sigma\Theta_1 z_i\) has squared norm at most
  \(e^{b_{\rm short}}\). The positive definite Hermitian matrix
  of the trivial lift's coordinate metric is rational.
\item Fix \(a_\ell\ge0\), independent of the place above \(\ell\),
  with \(\sum_{\ell\in U}a_\ell\log\ell\le\delta\) for every
  finite set of primes \(U\). At each \(\kappa\) above \(\ell\)
  take a clearing matrix \(U_\kappa\) for the \(y_i\), with
  \(\kappa\)-integral entries and
  \(|\det U_\kappa|_\kappa\ge\ell^{-a_\ell}\).
  Its cleared vectors lift
  integrally at \(\kappa\) for every allowed twist at \(\ell\).
\item For each \(\kappa\) choose an allowed twist \(\xi_\kappa\)
  and write \(\gamma=\gamma(\xi_\kappa)\ne0\).
  The vectors \(\gamma\Theta_{\xi_\kappa}z_i\) are integral
  at both \(\kappa\) and \(\bar\kappa\). The pairings of
  the \(\bar\kappa\)-integral lattice against the
  \(\kappa\)-integral lattice have absolute value at most \(1\)
  at \(\kappa\).
\item The families \((\gamma\bar\gamma)^{-1}\) and
  \(Z_1/Z_{\xi_\kappa}\) have heights at most \(j_\gamma,j_Z\).
\end{itemize}
Then
\[
                  0\le c+2\delta+s(b_{\rm short}+j_\gamma)+j_Z .
\]
\end{proposition}

\begin{proof}
\smallskip
\indent\textit{The terminal mixed Gram form.}
The pairing in the determinant is at the original lift
level, principal at the old marked places and parabolic at
the twist places. The dual delta used for the period at the end of the path
has the smaller principal level at the twist places.
The pointwise Weyl gauge checked by those deltas is the
gauge of the same lifted vector. Thus the check applies
to its values on the class representatives at the lift level.

Every stabilizer at the lift level is trivial. At any one
old odd completely split place a stabilizer embeds in
\(1+p_iM_{n_{\rm term}}(\mathbf Z_{p_i})\) after conjugation by the
class representative. A finite-order element of this
group is one by the binomial-depth calculation. Thus
the lift-level Gram pairing is the plain class sum.
Write \(K_{\rm par}\) for this level and \(K_{\rm pr}=K(\pi_MQ(\xi))\)
for the level in \eqref{eq:original-dual-delta-readout}. Above the class
of \(g\), the principal-level classes have representatives \(gk\),
\(k\in K_{\rm par}/K_{\rm pr}\). The two values acquire the same unitary
level character at \(k\), so their Hermitian pairing is unchanged.
The principal-level class sum would therefore carry the factor
\([K_{\rm par}:K_{\rm pr}]\), the ratio of the two level indices in
Section~\ref{sec:marked-chain-composition}. We establish
integrality at each representative \(g\) of the original level.

Write
\(T\) for the transport by \(g^{-1}\) at the embedding \(\kappa\), and \(T^\#\) for the equivalent transport on
the conjugate coefficient vector. With \(a\) the local
matrices of \(g\) read at \(\kappa\), unitarity reads
\(T=\rho(a^{-1})\), \(T^\#=\rho(a^{\mathsf t})\).
The integral rational Weyl Gram matrix \(J\) satisfies
\(\rho(a^{\mathsf t})^{\mathsf t}J=J\rho(a)\), by the
transpose rule on the exterior tensor construction.
Hence \((T^\#)^{\mathsf t}JT=J\).
Consequently the mixed term at \(\kappa\) is
\[
 \iota\bigl(\langle v_-,v_+\rangle_J\bigr)
    =\bigl(T^\#\iota(\overline{v_-})\bigr)^{\mathsf t}
                                      J\bigl(T\iota(v_+)\bigr).
\]
Its coordinates are integral when \(v_-\) has unit gauge at
\(\bar\kappa\) and \(v_+\) at \(\kappa\).
Summing over the free classes is integral. For the trivial
twist the coordinate metric is a direct sum of the same
rational Gram matrices, which is the metric used in the
archimedean exterior-product inequality.

Use the convention that the first variable of the Hermitian
form is conjugate-linear. Fix \(\kappa\) and put \(\xi=\xi_\kappa\). Since
\(\bar\kappa\) lies above the same \(\ell\), its all-twist
clearing matrix applies to this \(\xi\) as well. Use the block
matrices \(\operatorname{diag}(U_\kappa,\gamma I_s)\) and
\(\operatorname{diag}(U_{\bar\kappa},\gamma I_s)\) on the
same \(\Theta_{\xi_\kappa}w\), with the latter matrix on the
conjugated side of the pairing. Taking the determinant of
the matrix of integral mixed pairings gives
\[
 |\det U_{\bar\kappa}|_{\bar\kappa}
 \left|(\gamma\bar\gamma)^sG_{\xi_\kappa}\right|_\kappa
 |\det U_\kappa|_\kappa\le1.
\]
Thus \(((\gamma\bar\gamma)^sG_{\xi_\kappa})_\kappa\)
has height at most \(2\delta\), with multiplier \(1\).
Now
\[
 G_1=((\gamma\bar\gamma)^sG_{\xi_\kappa})\,
      (\gamma\bar\gamma)^{-s}\,\frac{Z_1}{Z_{\xi_\kappa}},
\]
so the constant \(G_1\) has height at most
\(2\delta+s j_\gamma+j_Z\).

On the archimedean side, the rational coordinate metric
identifies \(\sigma G_1\) with the determinant of the mixed
pairing of \((\mathrm{conj}\,\sigma\,\mathrm{conj})\Theta_1 w\)
and \(\sigma\Theta_1 w\). Write \(H_\tau(v)=\det\operatorname{Gram}(\tau\Theta_1v)\).
Gram--Schmidt and the norm bounds give
\[
 H_\tau(w)\le H_\tau(y)\prod_{i=1}^s\|\tau\Theta_1z_i\|^2
                         \le e^{c+sb_{\rm short}} .
\]
Exterior-power Cauchy--Schwarz, with \(\bar\sigma=\mathrm{conj}\circ
\sigma\circ\mathrm{conj}\), gives
\[
 |\sigma G_1|^2\le H_\sigma(w)H_{\bar\sigma}(w)
                         \le e^{2(c+sb_{\rm short})}.
\]
Since \(G_1\ne0\), the
preceding product-formula argument yields
\[
 0\le c+2\delta+s(b_{\rm short}+j_\gamma)+j_Z.
\]
The same twist is needed on the two sides of each mixed
pairing. The individual clearing matrices may depend on the
two coefficient places. The volume and denominator heights
are separate arithmetic estimates on the allowed twists.
\end{proof}

Proposition~\ref{prop:marked-completion-vectors} gives the spanning
set and the clearing-scalar height. Proposition~\ref{prop:chain-determinant-height}
gives the determinant-ratio height. Section~\ref{sec:marked-determinant-assembly}
substitutes them into this inequality to prove
Proposition~\ref{prop:marked-determinant}.

\part{Selmer bounds and Galois congruences}\label{part:congruences}

\section{Length bounds after removing auxiliary Selmer conditions}
\label{sec:selmer-relations}

\sectionopening{In this section, we estimate the change in the length of the cocycle
module when auxiliary local relations are discarded. The local bounds
below are used in the polynomial estimate of
Section~\ref{sec:selmer-polynomials}.}

Let \(\mathcal O\) be the ring of integers in a finite extension
of \(\mathbb Q_\ell\). Normalize \(v(\ell)=1\) and put
\(\mathcal B=\mathcal O/\ell^M\mathcal O\) for \(M\ge1\).
In this section lengths are measured by
\(\lambda(X)=\operatorname{length}_{\mathcal O}(X)/v_{\rm ord}(\ell)\),
where \(v_{\rm ord}\) gives a uniformizer valuation one.

\begin{lemma}[Length lost by imposing local relations]\label{lem:selmer-relations}
Let \(\rho\) be a continuous integral Galois representation
of rank \(n\). At each place in a finite list let \(\phi_j\)
be an arithmetic Frobenius lift or its inverse, let \(\gamma_j\)
belong to inertia, and suppose \(\rho\bmod\ell^M\) is
unramified there. All these places have residue characteristic
different from \(\ell\) and residue cardinality \(1\bmod\ell^N\).
Let \(s_j,y\in\mathcal O\), and let \(\psi\) be a continuous
scalar character into \(\mathcal B^\times\). Suppose
\[
 \psi(\phi_j)=1+y,\quad \psi(\gamma_j)=1+s_jy,\qquad
 s_j\ne0\ \Longrightarrow\ \rho(\phi_j)\equiv I\bmod\ell^M .
\]
For every element of inertia at the listed places, suppose
its scalar \(\alpha\) under \(\psi\) satisfies
\[
  \sum_{a=0}^{\ell^N-1}\alpha^a=0\qquad\text{in }\mathcal B .
\]
Put \(R=\psi(\rho\bmod\ell^M)\). Let \(C\) be an
\(\mathcal O\)-submodule of the continuous \(R\)-cocycles
with values in \(\mathcal B^n\). Write \(C_0\) for its submodule
defined by \(z(\gamma_j)=s_jz(\phi_j)\) for all \(j\). Then
\[
 \lambda(C/C_0)\le
     v\!\left(\prod_j\det((1+y)\rho(\phi_j)-I)\right).
\]
\end{lemma}

\begin{proof}
For \(z\in C\), write \(A_g(u)=z(g)+R(g)u\) for the affine
action on \(\mathcal B^n\). If \(g\) belongs to a listed inertia
group, \(R(g)=\alpha I\), so
\[
 A_g^{\ell^N}(u)=
   \alpha^{\ell^N}u+\left(\sum_{a=0}^{\ell^N-1}\alpha^a\right)z(g)=u.
\]
Indeed \(\alpha^{\ell^N}-1=(\alpha-1)\sum_{a<\ell^N}\alpha^a\).
The finite continuous affine image of wild inertia is trivial:
it is a finite group of order a power of the residue characteristic
and all its elements have order dividing \(\ell^N\).
In the tame quotient arithmetic Frobenius conjugates inertia
by the residue cardinality \cite[Lemma 5.1]{BCT}.
Thus \(A_{\phi_j}\) commutes with \(A_{\gamma_j}\).
Commutation persists when the Frobenius lift is inverted.

Put \(F_j=(1+y)\rho(\phi_j)-I\). Evaluating the commuting
affine maps at zero and applying the condition on
\(\rho(\phi_j)\) gives, on \(\mathcal B^n\),
\[
 F_j z(\gamma_j)=s_jy z(\phi_j),\qquad s_jF_j=s_jyI.
\]
These identities give the injection
\[
 C/C_0\lhook\joinrel\longrightarrow\bigoplus_j\ker F_j,
 \qquad [z]\longmapsto(z(\gamma_j)-s_jz(\phi_j))_j.
\]
Here \(\ker F_j\) denotes the kernel on \(\mathcal B^n\).
If each integral matrix \(F_j\) is nonsingular over
\(\operatorname{Frac}(\mathcal O)\) with Smith diagonal
\((u_{j,i})_i\), its reduction gives
\[
 \lambda(C/C_0)\le\sum_j\lambda(\ker F_j)
  =\sum_{j,i}\min\{M,v(u_{j,i})\}
  \le v\!\left(\prod_j\det F_j\right).
\]
A singular \(F_j\) gives the bound \(+\infty\).
\end{proof}

For the auxiliary twist constructed from homomorphisms
\(\chi_w\) into \(\mathbb Z/\ell^N\mathbb Z\), use variables
\(x_w\in y\mathcal O\) and put
\(\psi(g)=\prod_w(1+x_w)^{\chi_w(g)}\) in \(\mathcal B\).
The scalar condition in Lemma~\ref{lem:selmer-relations}
follows if \(\sum_{a<\ell^N}\alpha^a\) is divisible by
\(\ell^M\) for every \(\alpha\in1+y\mathcal O\).
In particular each \((1+x_w)^{\ell^N}=1\) in \(\mathcal B\).
This makes the character well defined. With a first
coordinate \(x_0=y\), the other coordinates are \(x_w=s_wy\).
At each subsequent place, the character values needed for
the lemma are \(1\) in coordinate \(0\) and \(0\) elsewhere
at \(\phi_j\), and \(1\) in coordinate \(j\) and \(0\)
elsewhere at \(\gamma_j\). These statements concern the
chosen pairs at both conjugate places, with inverse lifts
where used. They give the two evaluations of \(\psi\) in the
lemma. The polynomial whose valuation bounds the length
loss is consequently \(\prod_j\det((1+Y)\rho(\phi_j)-I)\).

For a common lower bound \(v(y)\ge a_0>0\), the choice of
\(N\) ensuring the scalar condition can be made uniformly.
For \(z\in y\mathcal O\) the polynomial identity
\[
 \sum_{a=0}^{\ell^N-1}(1+z)^a
      =\sum_{j=1}^{\ell^N}\binom{\ell^N}{j}z^{j-1}
\]
shows that the right side has valuation at least
\(N-\sup_{j\ge1}\{\log_\ell j-(j-1)a_0\}\).
Here \(j\binom{\ell^N}{j}=\ell^N\binom{\ell^N-1}{j-1}\),
and the supremum is finite. At the first place and its
conjugate use the untwisted specialization \(y=0\), with
slope zero. The scalar condition then reduces to \(N\ge M\).
In this specialization the kernel matrices only depend on
the reductions of the first Frobenius matrices. Thus their
length contribution is bounded by \(\sum_j v(\det(\rho(g_j)-I))\)
for any chosen \(g_j\) with
\(\rho(g_j)\equiv\rho(\phi_j)\bmod\ell^M\), with the sum
over the two first-place parameters. This uses the kernel bound
before replacing the lifts in the determinant.

\subsection{The denominator bound for odd cocycles}
\label{sec:odd-cocycle-budget}

\sectionopening{In this subsection, we isolate the odd cocycles that contribute to the
length bounds of Section~\ref{sec:selmer-relations}. We reduce their
estimation to the annihilator of
Section~\ref{sec:odd-positive-annihilator} and the detection argument
of Section~\ref{sec:odd-large-detection}.}

Set \(N_c=dq_1\), \(t=5r\), and \(y=N_c+t+3\).
The field \(E\) of Section~\ref{sec:datum} embeds in
\(\mathbb Q(\zeta_{N_c})\). For a coefficient DVR
\(\mathcal O\) as above, use ordinary length in this
subsection. Write \(Z^-_{e,\nu}\) for the module of continuous
cocycles \(G_E\to(\mathcal O/\ell^\nu)(-e)\) that vanish on
inertia outside \(\ell\). For \(e>0\) require
\[
 z(cgc^{-1})=-z(g),\qquad
 z|_{D_v\cap\ker\chi_{\rm cyc}}=0
\]
for every decomposition group \(D_v\) at a prolongation
of a place above \(\ell\), using the full \(\ell\)-adic
cyclotomic character. For \(e=0\) require
vanishing on inertia above \(\ell\) and impose no sign.
Lengths are taken on these modules of cocycles themselves.

For \(e=0\) the action is trivial. Since \(E\) has no real
places, global reciprocity \cite[Ch.~V, Theorems~5.3 and~5.5]{MilneCFT} gives
\[
 Z^-_{0,\nu}=\operatorname{Hom}(\mathrm{Cl}(E),\mathcal O/\ell^\nu).
\]
Write \(h_E=|\mathrm{Cl}(E)|\).
If the class group has cyclic factors of orders \(d_i\), then
\[
 \operatorname{length}_{\mathcal O}Z^-_{0,\nu}
   =\sum_i\min\{\nu v_{\rm ord}(\ell),v_{\rm ord}(d_i)\}
   \le v_{\rm ord}(h_E).
\]

\smallskip
\indent\textit{Detection at small coefficient primes.}
Suppose that \(\ell\le y^2\). There is one list of at most
\(y^{20}\) elements of \(G_E\) whose evaluations detect every
cocycle unramified outside \(\ell\) with values in
\((\mathcal O/\ell^\nu)(-e)\), for all \(\nu,e,\mathcal O\).
Put \(m_0=N_c\ell^2\), \(K'=\mathbb Q(\zeta_{m_0})\) and
\(s'=[K':\mathbb Q]\le m_0\). Use representatives of
\(G_E/G_{K'}\), together with lifts of generators of the
maximal abelian quotient of \(G_{K'}\) of exponent dividing
\(m_0\) unramified outside \(\ell\).
By the idelic class sequence its size is at most
\[
 h_{K'}\prod_{w\mid\ell}
            |K'_w{}^\times/(K'_w{}^\times)^{m_0}|.
\]
The valuation factor, finite cyclic torsion, and free
principal-unit factor of rank \([K'_w:\mathbb Q_\ell]\)
bound the local quotient by \(m_0^{2+[K'_w:\mathbb Q_\ell]}\).

Their product is at most \(m_0^{3m_0}\).
In a number field \(L'\) of degree \(s'\), each class has an
integral ideal of norm at most \(\sqrt{|D_{L'}|}\) by
Minkowski's bound \cite[Theorem~4.3]{MilneANT}. There are at most
\(h^{s'}\) ideals of norm \(h\), since over each rational
prime \(p\) there are at most \(s'\) prime ideals and the
number of exponent assignments is at most
\((1+v_p(h))^{s'}\). Hence
\(h_{L'}\le (2|D_{L'}|)^{s'+1}\).
Using \(|D_{K'}|\le m_0^{s'}\) bounds the size of the
class-field quotient by \(2^{m_0^3+5m_0^2+m_0}\).
Thus it has a generating set of size at most
\(m_0^3+5m_0^2+m_0\). With the coset representatives the
total is at most \(m_0^4\le y^{20}\), since \(m_0\ge4\)
and \(m_0\le y^5\).

If a cocycle \(z\) vanishes at those elements, induct on the
power of \(\ell\) annihilating its values. The induction
hypothesis applied to \(m_0z\) gives \(m_0z=0\).
On these values \(G_{K'}\) acts trivially, since it fixes
the \(m_0\)-th roots of unity. The restriction of \(z\)
is now a homomorphism through the indicated class-field
quotient. It vanishes on the generators, hence on \(G_{K'}\),
and the coset representatives give vanishing on all of
\(G_E\) by the cocycle identity. This includes \(\ell=2\).

\smallskip
\indent\textit{Assembly of the bound.}
For the positive twists, take \(\mathcal O\) to be the
integers of a finite extension of \(\mathbb Q_\ell\)
containing a primitive root of unity of order
\(\exp((\mathbb Z/N_c)^\times)\). For \(0<e<t\),
Section~\ref{sec:odd-positive-annihilator} provides an
annihilator \(Y_e\le 2^{4y^6}\) independent of
\(\ell,\nu,\mathcal O\) under this condition.
The two detection arguments, here for \(\ell\le y^2\)
and in Section~\ref{sec:odd-large-detection} for \(\ell>y^2\),
give at most \(y^{20}\) evaluations.
Evaluation therefore embeds \(Z^-_{e,\nu}\) into
at most \(y^{20}\) copies of
\((\mathcal O/\ell^\nu)[Y_e]\), of length at most
\(v_{\rm ord}(Y_e)\) each. Together with the zero twist this
gives one integer
\[
 X_{\rm odd}=h_E\left(\prod_{0<e<t}Y_e\right)^{y^{20}},
 \qquad
 \operatorname{length}_{\mathcal O} Z^-_{e,\nu}
      \le v_{\rm ord}(X_{\rm odd}),\qquad
 \log X_{\rm odd}\le\log h_E+4y^{27}\log 2 .
\]
To remove the assumption on the roots of unity, let \(\mathcal O'\)
be the ring of integers after adjoining them to the fraction field
of \(\mathcal O\). The ring \(\mathcal O'\) is finite free over
\(\mathcal O\). In any \(\mathcal O\)-basis of \(\mathcal O'\), the
cocycle, inertia, local cyclotomic-kernel and parity conditions hold
coefficientwise because the action on the coefficients is scalar. Thus
\[
 Z^-_{e,\nu}(\mathcal O')=
    Z^-_{e,\nu}(\mathcal O)\otimes_{\mathcal O}\mathcal O'.
\]
Both the length and \(v_{\rm ord}(X_{\rm odd})\) multiply by the
ramification index of \(\mathcal O'/\mathcal O\). This proves the same
bound over the original coefficient ring. Dividing by
\(v_{\rm ord}(\ell)\) gives \(v_\ell(X_{\rm odd})\) per exponent.
The ideal-class estimate above, applied to \(E\), and
\(\operatorname{rd}(E)\le N_c\) give
\[
 \log h_E=O(f^2\log N_c),\qquad
 N_c=O_d(x^{11}\log x),\quad t=O(x^5).
\]
Consequently, for every finite set of primes \(U\),
\[
 \sum_{\ell\in U}v_\ell(X_{\rm odd})\log\ell
                   \le\log X_{\rm odd}\le x^{2000}
\]
for all sufficiently large \(x\). Summing the odd contributions of
at most \(t\) ordered exponents therefore contributes at most
\(t x^{2000}\) to the logarithmic denominator bound.

\smallskip
\indent\textit{Application to a paired cocycle test.}
For \(e>0\) let \(S\) be a module of cocycles unramified
outside \(\ell\) satisfying the local vanishing above \(\ell\).
Suppose evaluations at \(g_0\) and a finite set of points
detect all unramified-outside-\(\ell\) cocycles of this type.
Put \(d_e=\chi_{\rm cyc}(g_0)^{-e}-1\).
Assume \(d_e z(g_0)=0\) for \(z\in S\), and that at each test
point \(a\) the paired Frobenius conditions give
\(2(z+z\circ c)(a)=0\), where
\((z\circ c)(g)=z(cgc^{-1})\).
Under these hypotheses
\(z\mapsto z\circ c-z\) sends \(S\) to \(Z^-_{e,\nu}\).
The local conditions are invariant under conjugation by
\(c\).

In the kernel \(z=z\circ c\), hence \(4z(a)=0\) at
all test points. The cocycle \(4d_e z\) therefore vanishes
at every test point and at \(g_0\), so it is zero.
If \(4d_e\mid C\), in particular for the prescribed multiple of \(4d_e^2\),
the kernel is contained in \(S[C]\), and consequently
\[
 \operatorname{length}_{\mathcal O}(S/S[C])
                  \le \operatorname{length}_{\mathcal O}Z^-_{e,\nu}.
\]
Supply the paired tests and separation scalar on the
same cocycle module over the same coefficient ring, with
its roots of unity as above. The length comparison uses
integral multiplication throughout, including at \(\ell=2\).

\subsection{A uniform annihilator for the positive twists}
\label{sec:odd-positive-annihilator}

\sectionopening{In this subsection, we construct a common integer that controls the
positive exponents appearing in Section~\ref{sec:odd-cocycle-budget}.
The distribution identity for the Bernoulli polynomial also supplies
the auxiliary units needed in
Section~\ref{sec:odd-jacobi-derivatives}.}

Fix \(e>0\), abbreviate \(N_c\) to \(N\), and put
\(u=N+e+3\). We construct an integer \(0<X_e\le 2^{u^6}\).
For each prime \(\ell\) it supplies a positive integer
\(a\equiv1\pmod N\), prime to \(\ell\), with
\((a^e-1)(a^{e+1}-1)\mid X_e\).
For a character \(\psi\) of \((\mathbf Z/N)^\times\)
with \(\psi(-1)=-(-1)^e\) and values in \(\mathcal O\), set
\[
 S_m(a,\psi)=
 \sum_{b\in(\mathbf Z/Nm)^\times}
  b^e\psi(b)
  \left(\left\lfloor a\left\langle\frac b{Nm}\right\rangle\right\rfloor
       -\left\lfloor a\left\langle\frac{-b}{Nm}\right\rangle\right\rfloor\right)
       \pmod m ,
\]
where angle brackets denote fractional part.
For \(m=\ell^\nu\), this scalar in \(\mathcal O/m\mathcal O\)
divides \((a^{e+1}-1)X_e\) for every positive
\(a\equiv1\pmod N\) prime to \(\ell\).

\smallskip
\indent\textit{Construction of the integer.}
For the Bernoulli polynomials put
\[
 B(b)=(e+2)!N^{e+1}B_{e+1}(b/N),\qquad
 P(X)=(e+1)!N^{e+2}(B_{e+2}(X/N)-B_{e+2}(0)).
\]
Both have integer coefficients. In fact \((j+1)!B_j\)
is integral by the Bernoulli recursion. In the coefficient
of \(X^k\) in \(P\), \(j=e+2-k\). For \(k\ge2\),
\((j+1)!\mid(e+1)!\), and for \(k=1\) the
binomial coefficient contributes \(e+2\).
The identities \(P'=B\) and
\(P(b+N)-P(b)=N(e+2)!b^{e+1}\) now give
\[
 (e+2)!\sum_{i=0}^{m-1}(b+Ni)^{e+1}
                  \equiv m B(b)\pmod{m^2}.
\]
Indeed, telescope the difference and use the first-order
Taylor expansion of the integer polynomial at increment
\(Nm\), then divide by \(N\).

Extend \(\psi\) by zero on nonunits. Use the sums
\[
 T_m=\sum_{0\le b<Nm}\left\lfloor\frac{ab}{Nm}\right\rfloor
                   b^e\psi(b),\qquad
 U_\psi=\sum_{0\le b<N}B(b)\psi(b).
\]
Multiplication by \(a\) permutes residues modulo \(Nm\)
and preserves \(\psi\). Modulo \((Nm)^2\), expand
\[
 \bigl(ab-Nm\lfloor ab/(Nm)\rfloor\bigr)^{e+1}.
\]
Multiply by \((e+2)!\), sum, group by the residues modulo
\(N\), and cancel \(m\) in the congruence modulo \(m^2\).
This gives
\begin{equation}\label{eq:odd-voronoi-congruence}
 (a^{e+1}-1)U_\psi
      \equiv(e+2)!(e+1)Na^e T_m\pmod m .
\end{equation}

On \(G=(\mathbf Z/N)^\times\) define the integer matrix
\[
 A_{s,t}=2B(t/s)+(-1)^e\mathbf1_{t=s}+\mathbf1_{t=-s},
\]
with arguments read in \([0,N)\). Its character vector
has eigenvalue \(2U_\psi+(-1)^e+\psi(-1)\).
Grouping the Dirichlet series by residue and applying the
Hurwitz special value gives
\(U_\psi=-(e+2)!(e+1)N L(-e,\psi)\).
If \(N=1\), use \(B_{e+1}(0)=B_{e+1}(1)\).
The primitive functional equation gives vanishing at \(-e\)
precisely when \(\psi(-1)=(-1)^e\), since the Euler product
at \(1+e\) converges absolutely to a nonzero value.
Imprimitive Euler factors at \(-e\) are nonzero for
\(e>0\). The two formulas are
\cite[\href{https://dlmf.nist.gov/25.11.E14}{(25.11.14)}
and \href{https://dlmf.nist.gov/25.15.E5}{(25.15.5)}]{DLMF}.
The eigenvalues are therefore \(2(-1)^e\) on the vanishing
parity and \(2U_\psi\ne0\) on the other parity, so
\(\det A\ne0\).

Take
\[
 X_e=|\det A|\prod_{a\in\{1+N,1+2N\}}(a^e-1)(a^{e+1}-1).
\]
The two choices for \(a\) are relatively prime.
The Bernoulli Fourier series
\cite[\href{https://dlmf.nist.gov/24.8.E3}{(24.8.3)}]{DLMF} bounds \(|B_{e+1}(x)|\) by \(17(e+1)!\) on \([0,1]\).
With \(d'=\varphi(N)\) and
\(M'=(e+2)!N^{e+1}(e+1)!\), this gives
\(|\det A|\le d'!(64M')^{d'}\).
Use \(d'\le u\), \(M'\le u^{3u}\) and bound the four
factors by \((2u)^u\) each. Then
\(\log_2 X_e\le3u^3+5u^2+10u\le u^6\) for \(u\ge5\).

For the odd parity the eigenvalue is \(2U_\psi\).
The adjugate identity in the identity coordinate of the
character vector shows \(X_e=2U_\psi q_\psi\) with
\(q_\psi\in\mathcal O\). Multiply
\eqref{eq:odd-voronoi-congruence} by \(2q_\psi\) to
obtain
\[
 (a^{e+1}-1)X_e\equiv 2wT_m\pmod m,\qquad
 w=q_\psi(e+2)!(e+1)Na^e.
\]
The same \(w\) works at every power of \(\ell\).
Write \(T_{\ell^j}=V_j+\ell^e\psi(\ell)T_{\ell^{j-1}}\),
where \(V_j\) is the sum on units modulo \(N\ell^j\).
Subtract the scaled congruence at level \(j-1\), using
\(e\ge1\), to get
\[
 (1-\ell^e\psi(\ell))(a^{e+1}-1)X_e
                                  \equiv 2wV_j\pmod{\ell^j}.
\]
For \(j=1\) the level-zero congruence is automatic.
Replacing the representative \(b\) by that of \(-b\)
changes \(b^e\psi(b)\) to its negative modulo \(\ell^j\),
so \(S_{\ell^j}(a,\psi)=2V_j\) in the quotient.
The scalar \(1-\ell^e\psi(\ell)\) is a unit there. This
proves the asserted divisibility, also for \(\ell=2\).

\subsubsection{The Jacobi quotient}\label{sec:odd-cocycles-jacobi-quotient}

\sectionopening{In this subsection, we compute the split-prime Jacobi quotient for the odd cocycles of Section~\ref{sec:odd-cocycle-budget}.}

Let \(m=\ell^\nu\) with \(\nu>0\), let
\(p\equiv1\pmod{Nm}\) be prime, and fix a place \(B\)
above \(p\). Write \(\theta_j\) for the multiplicative characters of
\(\mathbf F_p^\times\), indexed by
\(j\in\mathbf Z/(p-1)\). Fix a nontrivial additive
character \(\xi\) and put \(G_j=\sum_{b\ne0}\theta_j(b)\xi(b)\).
Normalize \(v_B(p)=1\). Inertia fixes the multiplicative
characters and acts on \(\xi\) by scaling its argument.
The resulting scalars for \(G_j\) multiply in \(j\).
Thus \(G_{j+k}/(G_jG_k)\) is inertia-fixed and has integral
order, so \(j\mapsto v_B(G_j)\bmod\mathbf Z\) is additive.
For \(j\ne0\), reduction of the additive character to
one gives positive order, and
\(G_j\sum_{b\ne0}\theta_{-j}(b)\xi(-b)=p\)
gives order less than one. The product identity follows
by summing first over the ratio of the two nonzero
arguments: the inner additive sum is \(p-1\) at ratio
one and \(-1\) otherwise. For \(j=0\), \(G_0=-1\).
Hence \(j\mapsto v_B(G_j)\bmod\mathbf Z\) identifies the
character group with the \((p-1)\)-torsion of \(\mathbf Q/\mathbf Z\).

If \(x\) corresponds to \(j\), put
\[
 J(x)=\frac{G_j^a/G_{aj}}{G_{-j}^a/G_{-aj}} .
\]
A Galois change of additive character cancels in each
ratio \(G_j^a/G_{aj}\). A change of multiplicative character
sends \(j\) to its cyclotomic multiple. Thus if \(x\) has
denominator dividing \(Nm\), then \(J(x)\in
\mathbf Q(\zeta_{Nm})^\times\), and its conjugate under
\(b\in(\mathbf Z/Nm)^\times\) is \(J(bx)\).
The Gauss product shows that these numbers are units off
\(p\). By the least nonnegative orders above,
\[
 v_B(J(x))=\lfloor a\langle x\rangle\rfloor-
                  \lfloor a\langle-x\rangle\rfloor .
\]

\subsubsection{Annihilation on character components}\label{sec:odd-cocycles-character-annihilation}

\sectionopening{In this subsection, we apply reciprocity to the Jacobi quotient of Section~\ref{sec:odd-cocycles-jacobi-quotient}.}

Write \(C=\mathcal O/\ell^\nu\mathcal O\),
\(K'=\mathbf Q(\zeta_{Nm})\) and
\(\Upsilon=\chi_{\rm cyc}^e\psi\).
Let \(z_\psi:G_{\mathbf Q}\to C\) be a cocycle for
\(\Upsilon^{-1}\), with \(z_\psi(c)=0\) at complex
conjugation \(c\). Assume it vanishes on inertia off
\(\ell\) lying in \(G_{\mathbf Q(\zeta_N)}\), and on
the elements of decomposition groups over \(\ell\)
that fix \(\zeta_N\) and have \(\chi_{\rm cyc}=1\).
Suppose \(\Upsilon(c)=-1\). For this annihilation argument take
\(a\in\{1+N,1+2N\}\) prime to \(\ell\); thus
\((a^e-1)(a^{e+1}-1)\mid X_e\) in \(\mathbf Z\).
The restriction of \(z_\psi\) to \(G_{K'}\) is a homomorphism.
At any place over \(\ell\), choose inertia \(\delta\)
with \(\chi_{\rm cyc}(\delta)=a\). This is possible by
cyclotomic total ramification over \(\mathbf Q_\ell\).
It fixes \(\zeta_N\), since inertia fixes the prime-to-\(\ell\)
part and \(a\equiv1\pmod N\) handles the \(\ell\)-part.
For \(g\in G_{K'}\) in that decomposition group,
\([\delta^{-1},g]\) fixes \(\zeta_N\) and has trivial
cyclotomic character. Its cocycle value is
\((a^e-1)z_\psi(g)\) since \(g\) acts trivially on \(C\).
It follows that \(2(a^e-1)z_\psi|_{G_{K'}}\)
vanishes on the decomposition groups above \(\ell\),
the inertia groups off \(\ell\), and any real
decomposition groups.

Apply global reciprocity over \(K'\) to this homomorphism
and the principal idele \(J(1/(Nm))\).
At the chosen place over \(p\) write \(\phi\) for an
arithmetic Frobenius and choose lifts \(s_b\) of
\(b\in(\mathbf Z/Nm)^\times\). The other places above
\(p\) are \(s_b^{-1}B\). Their Frobenius values are
\[
 z_\psi(s_b^{-1}\phi s_b)=b^e\psi(b)z_\psi(\phi)
\]
because \(\phi\) acts trivially on \(C\). Their orders on
the principal idele are \(v_B(J(b/(Nm)))\).
The sum of local Artin images is zero, giving
\[
 S_m(a,\psi)\,2(a^e-1)z_\psi(\phi)=0 .
\]
Write \((a^{e+1}-1)X_e=S_m k\) in \(C\) and
\(X_e=(a^e-1)(a^{e+1}-1)d_0\) in \(\mathbf Z\).
Multiplication by \(kd_0\) gives \(2X_e^2 z_\psi(\phi)=0\).

The cocycle \(2X_e^2z_\psi\) is zero on \(G_{K'}\)
by Chebotarev's density theorem \cite[Theorem~8.31]{MilneANT}.
Indeed take a finite normal quotient
carrying its values and the cyclotomic quotient modulo
\(Nm\). On the kernel of the latter quotient, conjugacy
changes a cocycle value by a unit, and each conjugacy
class in the kernel is represented by a Frobenius above
a rational prime split in \(K'\). So \(2X_e^2z_\psi\)
factors through the abelian group \(\operatorname{Gal}(K'/\mathbf Q)\).
For a cocycle on that group with value zero at \(c\),
commuting an element with \(c\), which acts by \(-1\),
shows that twice every value is zero. We obtain
\(4X_e^2 z_\psi=0\).

\subsubsection{Integral recombination of character components}\label{sec:odd-cocycles-integral-recombination}

\sectionopening{In this subsection, we pass from Section~\ref{sec:odd-cocycles-character-annihilation} to the integral lattice.}

For \(z\in Z^-_{e,\nu}\), let \(s_v\) be lifts of
\(v\in(\mathbf Z/N)^\times\), with \(s_1=1\). Form the
character components
\[
 z_\psi(g)=\sum_v \Upsilon(s_v)
                  z(s_v[c,g]s_v^{-1}).
\]
Each conjugated commutator lies in
\(G_{\mathbf Q(\zeta_N)}\subseteq G_E\) and acts
trivially on \(C\). For \(h\in G_E\) acting trivially,
the cocycle rule gives
\(z(khk^{-1})=\chi_{\rm cyc}(k)^{-e}z(h)\) for \(k\in G_E\).
It follows that each summand as a function of \(s_v\) is
unchanged by left multiplication by \(G_{\mathbf Q(\zeta_N)}\).
Using \([c,gg']=[c,g]g[c,g']g^{-1}\) and reindexing
\(s_vg\) proves the cocycle rule for \(\Upsilon^{-1}\).
The value at \(c\) is zero. At an element \(g\) in
either prescribed local subgroup, the two conjugates
\(s_vcgc^{-1}s_v^{-1}\) and \(s_vgs_v^{-1}\) are in
the corresponding prescribed local subgroups of \(G_E\).
Their values under \(z\) vanish, and their difference
is the commutator value. Thus the local conditions above
hold for every component.

Assume \(\mathcal O\) contains the roots of unity of
order the exponent of \((\mathbf Z/N)^\times\).
Character orthogonality holds as an identity in
\(\mathcal O\) before reduction. For \(g\in G_E\) it gives
\[
 \sum_\psi z_\psi(g)=\varphi(N)(z(cgc^{-1})-z(g))
                             =-2\varphi(N)z(g).
\]
If the odd components vanish, the even components are
invariant under conjugation by \(c\) by their cocycle rule.
Comparing the sum at \(g\) and \(cgc^{-1}\) gives
\(4\varphi(N)z=0\). Apply this to \(4X_e^2 z\), whose
odd components vanish by the previous argument. Hence
\begin{equation}\label{eq:odd-positive-annihilator}
              Y_e Z^-_{e,\nu}=0,\qquad
              Y_e=16\varphi(N)X_e^2\le 2^{4u^6}.
\end{equation}
The bound is uniform in \(\ell\), \(\nu\), and the coefficient
ring. Its integral character argument includes the primes
dividing \(2\varphi(N)\).

\subsection{Detection at large coefficient primes}
\label{sec:odd-large-detection}

\sectionopening{In this subsection, we use the integer of
Section~\ref{sec:odd-positive-annihilator} to choose a torsion order
at a large coefficient prime. Reciprocity and Jacobi derivatives will
then detect the nonzero odd component from
Section~\ref{sec:odd-cocycle-budget}.}

Fix \(0<e<t\), a character \(\psi\) with
\(\psi(-1)=(-1)^{e+1}\) as in
Section~\ref{sec:odd-positive-annihilator}, a coefficient
ring \(O=\mathcal O\), and the component depth \(\nu\).
Let \(C_{\psi,\nu}\) consist of the continuous cocycles
\(z:G_{\mathbf Q}\to (O/\ell^\nu O)((\chi_{\rm cyc}^{e}\psi)^{-1})\)
with \(z(c)=0\) at the fixed complex conjugation. Over
\(\mathbf Q(\mu_{N_c})\) they vanish on inertia away from \(\ell\)
and on the kernel of \(\chi_{\rm cyc}\) in every decomposition group
above \(\ell\), as in Section~\ref{sec:odd-cocycles-character-annihilation}.
Put \(h=v_\ell(X_e)+1\). We prove
\[
 \exists\,g_1,\ldots,g_h\in G_{\mathbf Q},\qquad
 \{z\in C_{\psi,\nu}:\ z(g_a)=0\text{ for }1\le a\le h\}=0 .
\]
It suffices to detect \(C_{\psi,\nu}[\ell]\): every nonzero kernel contains
a nonzero element killed by \(\ell\), obtained by taking the last nonzero
\(\ell\)-multiple of any one of its nonzero elements.
The inequality \(\ell>y^2\) gives
\(e+1<\ell-1\) and \(\ell\nmid N_c\).
Here choose \(a\equiv1\bmod N_c\) with a primitive residue
modulo \(\ell\), by the Chinese remainder theorem. The divisibility
\(S_{\ell^h}(a,\psi)\mid(a^{e+1}-1)X_e\) of
Section~\ref{sec:odd-positive-annihilator} holds for this choice as well.
Then \(2,\varphi(N_c\ell),a^e-1,a^{e+1}-1\) are units
in \(O\). At a place above \(\ell\) choose
\(\gamma\) in inertia, fixing \(\mu_{N_c}\), with
\(\chi_{\rm cyc}(\gamma)=a\). The existence follows by
restricting to the compositum of the unramified
prime-to-\(\ell\) cyclotomic extension and the
totally ramified \(\ell\)-power cyclotomic extension.
The value of the dual character
\(\Upsilon=\chi_{\rm cyc}^{e+1}\psi\) at \(\gamma\) is
\(a^{e+1}\), with \(\Upsilon(\gamma)-1\) a unit.

Here and below, a cocycle with finite coefficient depth
has open zero set, which is a subgroup. If \(w(g_0)=0\)
and \((\chi_w(g_0)-1)w\ne0\), the zero set cannot contain
the subgroup fixing any cyclotomic modulus. Otherwise the cocycle
is constant on its right cosets, by the cocycle identity. The
cosets of \(g_0g\) and \(gg_0\) coincide since the cyclotomic
quotient is abelian. Their values are \(\chi_w(g_0)w(g)\) and
\(w(g)\), respectively, giving \((\chi_w(g_0)-1)w=0\).
For a nonzero odd component take \(g_0=c\), so its character
difference is \(-2\). For a nonzero normalized dual cocycle
take \(g_0=\gamma\). These differences are units in the
large-prime range.

Suppose no \(h\) evaluations detect the odd component.
For any set \(T\) of at most \(h\) primes
\(r\equiv1\bmod N_c\ell\), use their Frobenius elements
as tests and take the last nonzero \(\ell\)-multiple of a
missed cocycle. This gives a nonzero component \(z\), killed
by \(\ell\), trivial at all test Frobenii. At these split
primes the action on the values of \(z\) is trivial.
It vanishes on inertia, so it vanishes on each tested
decomposition group. Conjugating a tested Frobenius multiplies
its value by the character at the conjugating element, since
the Frobenius action on the coefficients is trivial.
The same applies to inertia, so \(z\) kills every decomposition
group above each \(r\in T\).

For sets \(T\) of primes split modulo \(N_c\ell\), call
\(T\) tight at depth \(h\) when every dual cocycle in
\(O/\ell^h\) killed by \(\ell\) and unramified over
\(\mathbb Q(\mu_{N_c})\) outside \(\ell,T\) is unramified
there outside \(\ell\). The empty set is tight.
If \(T\) is tight and \(z\) is nonzero on a decomposition group
at a new split \(r\) and trivial above \(T\), the
modulo-\(\ell\) reciprocity argument in Section~\ref{sec:odd-tight-reciprocity} implies that
\(T\cup\{r\}\) is tight.

Choose a finite set \(Q'\) of primes
\(r\equiv1\bmod aN_c\ell^h\) detecting every pair \((u,z)\)
in which \(z\) is a nonzero \(\ell\)-killed odd component and \(u\) is a
dual cocycle at depth \(h\), unramified outside \(\ell\)
over \(\mathbb Q(\mu_{N_c})\), and nonzero on the subgroup
fixing \(\mu_{aN_c\ell^h}\). Both cocycle spaces are finite:
restrict to the cyclotomic field killing the coefficient
action, take its finite ray-class quotient of bounded
exponent unramified outside \(\ell\), and then add finitely
many coset values.

On the subgroup fixing
\(\mu_{aN_c\ell^h}\) the two zeros are proper subgroups.
Their union is proper. If neither contains the other,
a product of elements exclusive to the two subgroups
lies in neither. Pass to a finite normal quotient
through which both cocycles and the cyclotomic quotient
factor. Chebotarev gives infinitely many unramified primes in the
chosen conjugacy class. They split modulo \(aN_c\ell^h\), and at
each one a choice of prolongation gives the prescribed Frobenius
image with both values nonzero. One choice
for each pair gives \(Q'\). The preceding abelian
calculation ensures that every nonzero normalized dual
cocycle here qualifies for this pair test.

Choose a nonzero odd component killed by \(\ell\) and
apply its cyclotomic nonvanishing to the modulus
\(N_c\ell^h\prod_{r\in Q'}r\). Chebotarev gives a prime \(p\)
split at this modulus, a distinguished place \(B\mid p\), and
a nonzero component value at its Frobenius.
This uses the same finite-quotient argument as above
with one cocycle. In particular \(p\notin Q'\), and
reciprocity with \(T=\varnothing\) makes \(\{p\}\) tight.
Section~\ref{sec:odd-jacobi-derivatives} gives \(\kappa_S\) for
\(S\subseteq Q'\) at depth \(h\), with this \(p,B,\gamma\).
It uses \(r\equiv1\bmod aN_c\ell^h\) for \(r\in Q'\) and
\(p\equiv1\bmod N_c\ell^h\prod_{r\in Q'}r\).

Prove by descending induction for \(i=h,\ldots,0\) that
\(\ell^i\kappa_S\) is unramified outside \(\ell\) over
\(\mathbb Q(\mu_{N_c})\) whenever \(|S|\le i\) and
\(\{p\}\cup S\) is tight. At \(i=h\) it is zero.
For \(i<h\), if \(u=\ell^{i+1}\kappa_S\ne0\), then it
is unramified by induction and normalized at \(\gamma\).
Since \(|\{p\}\cup S|\le h\), choose \(z\ne0\), killed
by \(\ell\), trivial above \(\{p\}\cup S\).
Use the pair test to choose \(r\in Q'\) with both
Frobenius values nonzero. It lies outside \(S\)
and \(z\) makes \(\{p\}\cup S\cup\{r\}\) tight.
Since \(|S\cup\{r\}|\le i+1\), the induction hypothesis at
\((i+1,S\cup\{r\})\) gives vanishing on inertia at \(r\).
The Frobenius--inertia identity of Section~\ref{sec:odd-frobenius-inertia}
at precisely that place gives
\[
 u(\operatorname{Frob}_r)
   =\ell^{i+1}\kappa_{S\cup\{r\}}(\tau_r)=0,
\]
a contradiction. Thus \(u=0\) as a cocycle and
\(\ell^i\kappa_S\) is killed by \(\ell\). By construction it
is unramified outside \(\ell,\{p\}\cup S\), so tightness
removes the additional primes. This proves the induction.

At \(i=0\) the cocycle \(\kappa_\varnothing\) kills
inertia at \(B\). The base derivative identity gives
\((\Upsilon(\gamma)-1) S_{\ell^h}(a,\psi)=0\) in
\(O/\ell^h\). Cancel the unit and use the Voronoi
divisibility of Section~\ref{sec:odd-positive-annihilator} to get \(\ell^h\mid(a^{e+1}-1)X_e\)
in \(O\). The factor \(a^{e+1}-1\) is a unit.
This contradicts \(h=v_\ell(X_e)+1\), in the
normalized valuation \(v_\ell(\ell)=1\).
This proves existence of the \(h\) component tests.

For each \(\psi\) with \(\psi(-1)=(-1)^{e+1}\), take its
\(h\) tests \(g\).
Evaluate the original cocycle at all \(s_u[c,g]s_u^{-1}\)
in the character sums of
Section~\ref{sec:odd-positive-annihilator}. At most
\(\varphi(N_c)^2(v_\ell(X_e)+1)\le y^{20}\)
points are used, since \(v_\ell(X_e)\le y^6\).
If \(z\) vanishes there, every component of total
character \(\chi_{\rm cyc}^e\psi\) of sign \(-1\) vanishes. Then \(4\varphi(N_c)z=0\) and
\(4\varphi(N_c)<\ell\), so \(z=0\).

Thus these evaluations detect the original module for
\(\ell>y^2\).

\subsubsection{Local reciprocity at an auxiliary prime}
\label{sec:odd-tight-reciprocity}

\sectionopening{In this subsection, we apply local reciprocity at a split auxiliary
prime as part of the detection argument of
Section~\ref{sec:odd-large-detection}. The local calculation
prescribes how an unramified cocycle is evaluated against the
auxiliary units.}

Let \(K=\mathbf Q(\mu_{N_c\ell})\) and suppose
a split prime \(r\equiv1\bmod N_c\ell\) lies outside \(T\).
Let \(x\) be an \(\ell\)-killed odd component, trivial on
the decomposition groups above \(T\) and nonzero at one
Frobenius over \(r\). On the decomposition groups over
\(r\) the action on its values is trivial, and \(x\) is
unramified there. Conjugation therefore shows
\(2(a^e-1)x(\phi)\ne0\) for an arithmetic Frobenius
\(\phi\) at any \(B\mid r\).

Take an inertia element
\(\tau\) at \(B\). Let \(\kappa\) be a dual cocycle for
\(\Upsilon=\chi_{\mathrm{cyc}}^{e+1}\psi\), killed by
\(\ell\) and unramified over \(\mathbf Q(\mu_{N_c})\) off
\(\ell,T\cup\{r\}\).
Write \(z=\kappa(\tau)\).
Take an \(\mathbf F_\ell\)-basis \(b_i\) of \(Oz\)
inside the \(\ell\)-torsion of the coefficient module
and extend its coordinate maps \(L_i\) to that whole
\(\mathbf F_\ell\)-space.
On \(G_K\) the cocycle action on these coefficients
is trivial.

With \(\zeta_\ell\) fixed, Hilbert 90
gives \(r_i\in\overline{\mathbf Q}^{\,\times}\)
with
\[
 g(r_i)/r_i=\zeta_\ell^{L_i(\kappa(g))}\qquad(g\in G_K).
\]
Hence \(y_i=r_i^\ell\in K^\times\).
Apply Artin reciprocity over \(K\) to \(y_i\) and
\(2(a^e-1)x|_{G_K}\). This unramified homomorphism is
zero on the decomposition groups above \(\ell\) by the
cyclotomic commutator calculation in
Section~\ref{sec:odd-positive-annihilator}, and on those
above \(T\) by hypothesis. Elsewhere off \(r\) the
root \(r_i\) is inertia-fixed, so \(y_i\) has normalized
order divisible by \(\ell\).

Such orders contribute zero
since the homomorphism is killed by \(\ell\). Thus only
the places above \(r\) contribute.
For a cyclotomic lift \(s_u\), with
\(u\in(\mathbf Z/N_c\ell)^\times\), put
\(m_i(u)=v_B(s_u y_i)\) with \(v_B(r)=1\).
Fix \(\pi^\ell=r\) and write
\(\tau(\pi)/\pi=\zeta_\ell^j\).
Since \(r_i^\ell=y_i\) and \(\pi^\ell=r\), the element
\(\pi^{-m_i(u)}s_u(r_i)\) has valuation zero at \(B\).
Its quotient under \(\tau\) therefore reduces to \(1\) there.
The quotient lies in \(\mu_\ell\), and reduction
on \(\mu_\ell\) is injective because \(r\ne\ell\).
The equality of exponents is therefore
\[
 j m_i(u)=uL_i(\kappa(s_u^{-1}\tau s_u))\quad
                    \text{in }\mathbf F_\ell .
\]
Since \(\tau\) fixes \(\mu_{N_c\ell}\), its dual
coefficient action is trivial.

The cocycle identity
gives \(\kappa(s_u^{-1}\tau s_u)=\Upsilon(s_u)^{-1}z\).
Together these identities read in the chosen basis as
\[
 (u^e\psi(u))\,\sum_i j m_i(u)b_i=z.
\]
The weighted Artin identity gives
\[
 \left(\sum_u m_i(u)u^e\psi(u)\right)
                         2(a^e-1)x(\phi)=0 .
\]
Each scalar in parentheses thus lies in the maximal
ideal \(\mathfrak m_O\). Summing the basis identity
over \(u\) yields
\(\varphi(N_c\ell)z\in\mathfrak m_O Oz\).
Since \(\varphi(N_c\ell)\) is a unit in this range,
the cyclic module \(Oz\) vanishes by Nakayama.
This holds at all places over \(r\), so \(\kappa\) is
unramified off \(\ell,T\). If \(T\) is tight, it follows
that \(T\cup\{r\}\) is tight.

\subsubsection{The Jacobi derivative cocycles}
\label{sec:odd-jacobi-derivatives}

\sectionopening{In this subsection, we differentiate the Jacobi family built from the
distribution identity of Section~\ref{sec:odd-positive-annihilator}.
The resulting cocycles satisfy the relations needed for the detection
calculation of Section~\ref{sec:odd-large-detection}.}

We use Kolyvagin's derivatives of Gauss sums in the form discussed
by Rubin \cite{RubinGauss}. Use \(N=N_c\), \(m=\ell^h\),
\(L_1=Nm\), and the primes \(r\in Q'\), \(p\) and place \(B\)
from the descent. In
the construction of \(J\) in Section~\ref{sec:odd-positive-annihilator}
use the chosen multiplier \(a\). All the arguments used
below have denominators dividing \(p-1\).
Since \((a,r)=1\), the distribution quotient
\(\prod_{b\bmod r}J(x+b/r)/J(rx)\) is a root of
unity. Its valuations disappear by the floor
distribution identity at \(B\), its conjugate
versions at all primes above \(p\), and
the units away from \(p\).

The equality of absolute values
\(|G_j|=|G_{-j}|\) at each embedding makes every absolute
value of the quotient one, so Kronecker's theorem applies.
The floor distribution follows by writing
each floor as \(a\langle x\rangle-\langle ax\rangle\)
and using
\(\sum_{b\bmod r}\langle x+b/r\rangle
  =(r-1)/2+\langle rx\rangle\) twice for
\(x\) and \(-x\). If \(r\mid p-1\) is prime and
\(r b=0\) in \(\mathbf Q/\mathbf Z\), the Gauss
sums at the shifted indices for \(x+b\) and
\(x\) are congruent at each place above \(r\).

The extra character takes \(r\)-th root
values, which reduce to \(1\), and the
Gauss sums are units there. Therefore
\(J(x+b)/J(x)\) is a principal unit there.
For the derivative system, let \(m=\ell^h\),
choose \(y(x)^m=J(x)\), and define \(F_g(x)\)
by
\(\zeta_m^{F_g(x)}=\gamma y(x)/(g\gamma g^{-1})y(x)\).
On the \(M_S=L_1\prod_{r\in S}r\)-torsion
this quotient has order dividing \(m\), since
the action of the commutator on \(J(x)\)
is trivial. Use the sum
\[
 \mathcal D_S F
   =\sum_{b\in(\mathbf Z/L_1)^\times}
      b^e\psi(b)
      \left[\prod_{r\in S}
       \sum_{u\in(\mathbf Z/r)^\times}
         \log_r(u)\,T_{u/r}\right]
             F\left(\frac{b}{L_1}\right),
 \qquad (T_bF)(x)=F(x+b).
\]
For each \(r\), \(\log_r\) is a fixed surjective homomorphism
to \(\mathbf Z/m\), available since \(m\mid r-1\).

The exponent \(F_g(x)\) is independent of the
choice of \(m\)-th root \(y(x)\): the two conjugate
Galois operators act alike on \(\mu_m\).
If \(b\) is the action of \(g\) on \(\mu_{M_S}\), then
\(g(y(x))\) and \(y(bx)\) differ by an \(m\)-th root of
unity. Cancelling that root gives, for \(g'\in G_{\mathbf Q}\),
\[
 F_{gg'}(bx)-F_g(bx)=bF_{g'}(x).
\]
The quotient on the left is the \(g\)-translate of
\(\gamma y(x)/(g'\gamma g'^{-1})y(x)\).

For each auxiliary prime \(q\), the quotient
\(\prod_{u\bmod q}y(x+u/q)/y(qx)\) is a root of unity
by the Jacobi distribution identity. The operators \(\gamma\)
and \(g\gamma g^{-1}\) agree on roots of unity, so
\(\sum_{u\bmod q}F_g(x+u/q)=F_g(qx)\).
For a finite set \(T\) of auxiliary primes and
\(\mathbf d\in(\mathbf Z/m)^T\), write
\(\mathcal D_T^{\mathbf d}\) for the same sum with weights
\(\log_s(u)+d_s\) at \(s\in T\).
If \(q\notin T\) is an auxiliary prime, put
\(\boldsymbol\lambda_T(q)=(\log_s(q))_{s\in T}\).
Since \(q\equiv1\bmod L_1\), the substitution
\(u'=qu\bmod s\) in each sum gives
\[
 \mathcal D_T^{\mathbf d}\bigl(F(q\,\cdot)\bigr)
   =\mathcal D_T^{\mathbf d-\boldsymbol\lambda_T(q)}F .
\]
Take \(S=T\sqcup\{q\}\) and \(F=F_g\).
For \(h_0\in\mathbf Z/m\), the distribution identity above gives
\[
 \mathcal D_S^{\mathbf d+h_0\mathbf e_q}F
     -\mathcal D_S^{\mathbf d}F
  = h_0\bigl(\mathcal D_T^{\mathbf d|_T-\boldsymbol\lambda_T(q)}F
            -\mathcal D_T^{\mathbf d|_T}F\bigr),
\]
where \(\mathbf e_q\) is the unit vector at \(q\).
Starting at \(T=\varnothing\), induction on \(|S|\) shows
that \(\mathcal D_S^{\mathbf d}F_g=\mathcal D_SF_g\) for every
\(\mathbf d\). More generally, for \(b\) prime to \(M_S\), the
same substitution at the primes of \(S\) and the substitution
\(a'=ba\bmod L_1\) in the base sum give
\[
 \mathcal D_S\bigl(F_g(b\,\cdot)\bigr)
    =(b^e\psi(b))^{-1}\mathcal D_S F_g .
\]
Define \(\kappa_S(g)=\mathcal D_S F_g\). For the exponent \(b\)
of \(g\) on \(\mu_{M_S}\), apply this identity to
\(F_{gg'}(b\,\cdot)-F_g(b\,\cdot)=bF_{g'}\) to obtain
\[
 \kappa_S(gg')-\kappa_S(g)=b^{e+1}\psi(b)\kappa_S(g').
\]
Thus \(\kappa_S\) is a cocycle with coefficients in \(O/mO\)
and character \(\chi_{\mathrm{cyc}}^{e+1}\psi\).
It is continuous because each derivative sum uses finitely many roots.
The cocycle at \(\gamma\) is zero termwise.
Away from \(\ell,p,S\), inertia fixing
\(\mu_N\) fixes \(\mu_{M_S}\). For \(g\) in
this inertia, \(g y(x)/y(x)\) is a principal
unit in \(\mu_m\), since \(y(x)\) is a unit
and its \(m\)-th power is fixed. The same
holds for \(g\gamma y(x)/\gamma y(x)\), since
\((\gamma y(x))^m=J(b_Sx)\), where
\(b_S\in(\mathbf Z/M_S)^\times\) is the action of \(\gamma\) on
\(\mu_{M_S}\). We have \(b_S\equiv a\pmod{L_1}\) and
\(b_S\equiv1\pmod r\) for \(r\in S\), since \(\gamma\)
lies in inertia above \(\ell\).
Injectivity of reduction on \(\mu_m\) gives
\(F_g(x)=0\).

For the base term \(S=\varnothing\), take
\(x\in L_1^{-1}\mathbf Z/\mathbf Z\), so
\(J(x)\in\mathbf Q(\mu_{L_1})\) and \(b_Sx=ax\).
At the marked \(B\mid p\), take the tame generator
\(\tau\) that multiplies the \(m\)-th root \(\varpi_m\)
of \(p\) by \(\zeta_m\). It exists by total ramification
of the uniformizer extension over the unramified field
containing \(\mu_m\). It fixes \(\mu_{L_1}\). Write
\[
 s_x=v_B(J(x))=
          \lfloor a\langle x\rangle\rfloor-\lfloor a\langle-x\rangle\rfloor .
\]
Then \(y(x)/\varpi_m^{s_x}\) is a unit whose \(m\)-th
power lies in \(\mathbf Q(\mu_{L_1})\). The quotient
of this unit under \(\tau\) is in \(\mu_m\) and
reduces to one. Therefore
\(\tau y(x)/y(x)=\zeta_m^{s_x}\), and likewise
\(\tau\gamma y(x)/\gamma y(x)=\zeta_m^{s_{ax}}\),
since \(\gamma(y(x))^m=J(ax)\).
It follows that \(F_\tau(x)=a s_x-s_{ax}\).
Summing over \(x=b/L_1\) and reindexing
\(b\) by \(ab\), one obtains
\[
 a^e\psi(a)\,\mathcal D_\varnothing F_\tau
  =\bigl(a^{e+1}\psi(a)-1\bigr)
             S_m(a,\psi).
\]
This proves the base Stickelberger identity
on the same \(B\).
\subsubsection{Comparison of Frobenius and inertia}\label{sec:odd-frobenius-inertia}

\sectionopening{In this subsection, we compute the Frobenius evaluation of the Jacobi
cocycles of Section~\ref{sec:odd-jacobi-derivatives} in terms of
inertia. This gives the precise local relation used with the
reciprocity calculation of Section~\ref{sec:odd-tight-reciprocity}.}

Retain the Jacobi family and \(m=\ell^h\).
Fix \(r\in Q'\setminus S\). Let \(A\) be any place above \(r\),
let \(\phi\) be any lift of arithmetic Frobenius at \(A\), and
let \(x\) be an \(M_S\)-torsion point. Choose a unit
\(v\bmod r\) with \(\log_r(v)=1\) and choose
\(\tau\) in the inertia group at \(A\) acting
by \(v^{-1}\) on the \(r\)-torsion roots of
unity. It acts trivially on \(\mu_{M_S}\)
because \(r\nmid M_S\). Use additive notation
for \(\overline{\mathbf Q}^{\,\times}\) in the following
calculation. Write \(Y_b=y(x+b/r)\), \(Y_*=y(rx)\),
and \(\lambda(u)\in\mathbf Z\) for any integral
lift of \(\log_r(u)\).

For \(\delta\in G_{\mathbf Q}\) set
\[
 W_\delta=\sum_{b\bmod r}Y_b-(\delta\phi\delta^{-1})Y_0
       +\sum_{u\in(\mathbf Z/r)^\times}
            \lambda(u)\bigl((\delta\tau\delta^{-1})Y_{vu}-Y_u\bigr).
\]
At the conjugate place \(\delta A\), all \(Y_b\)
are units. Its inertia acts trivially on
their reductions and its Frobenius acts on
the residue field by the \(r\)-th power.
With \(Z_b=Y_b-Y_0\), reduction of \(W_\delta\)
modulo principal units there gives
\[
 \sum_{u\in(\mathbf Z/r)^\times}
       \bigl(1+\lambda(v^{-1}u)-\lambda(u)\bigr) Z_u .
\]
Each coefficient is divisible by \(m\);
the Jacobi congruence says \(m Z_u\) is a
principal unit at every place above \(r\).

Thus \(W_\delta\) is a principal unit at
\(\delta A\). This uses the Gauss-sum
congruence at the conjugate place as well
as at \(A\).
Set \(R_u=\tau Y_{vu}-Y_u\) and \(R_*=\phi Y_0-Y_*\).
The action of \(\phi\) on \(\mu_{M_S}\) is the
\(r\)-th power, as reduction is injective there.
Thus \(R_u,R_*\) are \(m\)-torsion by Jacobi
equivariance. The distribution quotient
gives that \(m(\sum_bY_b-Y_*)\) is torsion,
hence \(\sum_bY_b-Y_*\) is torsion.

It follows that \(W_1\) is a root of unity,
so \(\gamma W_1\) is a power of \(W_1\)
and is still a principal unit at \(A\).
Also \(\gamma W_{\gamma^{-1}}\) is a
principal unit at \(A\). The actions of
\(\gamma\) and any of its conjugates agree
on all roots of unity. Expand the difference
of the two terms, using \(\phi Y_0=Y_*+R_*\)
and \(\tau Y_{vu}=Y_u+R_u\), to obtain
\[
 \gamma W_1-\gamma W_{\gamma^{-1}}
  =\sum_u\lambda(u)
        \bigl(\gamma Y_u-(\tau\gamma\tau^{-1})Y_u\bigr)
       -\bigl(\gamma Y_*-(\phi\gamma\phi^{-1})Y_*\bigr).
\]
The \(R_u\) and \(R_*\) terms cancel by the
agreement on roots of unity.

The right side
is \(m\)-torsion and a principal unit.
Since \(r\ne\ell\), reduction on \(\mu_m\)
is injective. The exponent therefore gives
\[
 \sum_{u\in(\mathbf Z/r)^\times}
       \log_r(u) F_\tau(x+u/r)=F_\phi(rx).
\]
Taking \(b=r\) for the chosen Frobenius \(\phi\) gives the local identity
\[
 \mathcal D_{S\cup\{r\}}F_\tau
  =\mathcal D_S(F_\phi(r\,\cdot))
  =\mathcal D_SF_\phi .
\]
Consequently, for this very Frobenius lift \(\phi\) one has
\(\kappa_{S\cup\{r\}}(\tau)=\kappa_S(\phi)\) with
\(\tau\in I_A\). This applies at the prolongation used by the
simultaneous detection argument in Section~\ref{sec:odd-large-detection}.
Thus the Frobenius-to-inertia equality
uses the same Jacobi family and marks
throughout the descent.

\section{Polynomial bounds for the Selmer lengths}
\label{sec:selmer-polynomials}

\sectionopening{In this section, we represent the finite cocycle conditions by a matrix
over a polynomial ring in the twist variables. Its determinantal
ideals control the lengths from Section~\ref{sec:selmer-relations}
after specializing the twist.}

Retain the normalized valuation and length from
Section~\ref{sec:selmer-relations}. Fix a number field \(E\),
a finite set \(\Sigma\) of finite places, an integral
continuous representation \(\rho\) of \(G_E\), and finitely
many continuous characters \(\chi_w:G_E\to\mathbb Z/\ell^N\).
For each \(g\in G_E\) set
\[
 R_X(g)=\rho(g)\prod_w(1+X_w)^{[\chi_w(g)]},
\]
where the brackets denote the representative in
\([0,\ell^N-1]\). Fix a collection of linear relations over \(\mathcal O\),
each involving finitely many cocycle evaluations.
Over the ring of integers \(\mathcal O'\) of a finite
extension of \(\operatorname{Frac}(\mathcal O)\), denote by
\(C(x)\) the continuous functions into
\((\mathcal O'/\ell^M)^n\) satisfying the cocycle equations
for \(R_x\), the chosen linear relations, and vanishing
on every inertia group at the finite places outside \(\Sigma\). The equations make sense for
every integral \(x\). At an actual character specialization
this is the corresponding module of cocycles.

\begin{lemma}[Polynomial minors for Selmer lengths]\label{lem:sharp-selmer}
There is a finite set of integral polynomials \(P_j\) such that
\[
            \lambda(C(x))=\min_j v(P_j(x))
\]
over every such coefficient ring and for each integral \(x\).
If \(j_0\) attains the minimum at \(x_0\), then
\[
 \lambda(C(x_0))=v(P_{j_0}(x_0)),\qquad
 \lambda(C(x))\le v(P_{j_0}(x))\quad\text{for every integral }x.
\]
\end{lemma}

\begin{proof}
Let \(H\) be the open normal subgroup in the kernels of
all \(\chi_w\) and of \(\rho\bmod\ell^M\), and let \(E_H\)
be its fixed field. Every \(z\in C(x)\) is additive on \(H\),
since \(R_x(h)=I\bmod\ell^M\) there. The continuous
homomorphisms from \(H\) to \(\mathbb Z/\ell^M\) unramified
outside the places above \(\Sigma\) form a finite set.
Indeed their kernels cut out cyclic extensions of \(E_H\)
of degree at most \(\ell^M\) with this ramification bound,
and those form a finite set by Hermite's finiteness theorem
\cite[Theorem 8.42]{MilneANT}. Each such field admits finitely
many homomorphisms. Let \(H_1\) be the core in \(G_E\) of the intersection
of their kernels in \(H\). The dual into
\(\mathbf Z/\ell^M\mathbf Z\) separates points of the finite
abelian group \((\mathcal O'/\ell^M)^n\). Applying its
characters to each \(z|_H\) gives
\[
 z|_{H_1}=0,\qquad
 z(gh)=z(g)+R_x(g)z(h)=z(g)\quad(h\in H_1).
\]
Thus \(z\) factors through \(G_E/H_1\).

Write the equations on the finitely many coordinates of functions
from \(G_E/H_1\). The resulting covectors over \(\mathcal O[X]\)
include cocycle, inertia and linear equations. Their span is
finitely generated because \(\mathcal O[X]\) is Noetherian,
so a finite subset of the covectors spans it. Denote the matrix of
these covectors by \(A(X)\), with \(q\) columns. For every
specialization the kernel of \(A(x)\) acting on
\((\mathcal O'/\ell^M)^q\) is exactly \(C(x)\), since all the
equations are equivalent to this finite selection after
evaluation. Put
\[
 A^+(X)=\begin{pmatrix} A(X)\\ \ell^M I_q\end{pmatrix},
 \qquad
 C(x)=\ker\!\left(A^+(x)\bmod\ell^M\right).
\]
Over \(\mathcal O'\), the matrix \(A^+(x)\) has full column rank.
Its Smith invariants \(u_1,\ldots,u_q\) divide \(\ell^M\), since its
covectors span a module containing \(\ell^M(\mathcal O')^q\).
For the maximal minors \(P_j(X)\) of \(A^+(X)\),
\[
 \lambda(C(x))=\sum_{i=1}^q v(u_i)=\min_j v(P_j(x)).\qedhere
\]
\end{proof}

\subsection{The line through the untwisted point}

\sectionopening{In this subsection, we restrict the polynomial matrix of
Section~\ref{sec:selmer-polynomials} to a line through the untwisted
specialization. The resulting divisibility estimate controls the
length after discarding the distinguished local relation.}

Write \(w_0\) for the distinguished place and define the line
\[
 x_{w_0}(Y)=Y,\qquad x_w(Y)=s_wY\quad(w\ne w_0).
\]
The coefficient of \(Y\) at \(w_0\) is one even though its untwisted
local relation has slope zero. Suppose that the other auxiliary pairs
satisfy Lemma~\ref{lem:selmer-relations}.
Write \(C_0(x)\) for the module obtained by imposing
the auxiliary relations at these pairs, so the first
place is excluded from this set of relations. Suppose
\(\lambda(C_0(0))\le\beta\). This is the untwisted
length bound after accounting for the first place and its
conjugate.

Let \(J_{\rm aux}\) index the auxiliary pairs where the
relations are imposed. For each \(w\in J_{\rm aux}\), put
\(\phi_{w,1}=\phi_w\), \(\phi_{w,2}=(\phi_w^c)^{-1}\). Both
evaluations of Lemma~\ref{lem:selmer-relations} enter the product
\[
 D_{\rm aux}(Y)=
   \prod_{w\in J_{\rm aux}}\prod_{i=1}^2
                     \det((1+Y)\rho(\phi_{w,i})-I).
\] Choose by Lemma~\ref{lem:sharp-selmer}
a polynomial \(G\) for \(C_0\) that is sharp at \(0\).
For every \(y\) satisfying the scalar condition of
Lemma~\ref{lem:selmer-relations}, the exact sequence for
\(C_0(x)\subset C(x)\) gives
\[
   \lambda(C(x))\le v(G(x))+v(D_{\rm aux}(y)).
\]
The degree of \(D_{\rm aux}\) is \(D_0=2n|J_{\rm aux}|\),
and its leading coefficient is the unit
\(\prod_{w,i}\det\rho(\phi_{w,i})\).
Section~\ref{sec:auxiliary-descent} bounds \(|J_{\rm aux}|\)
independently of \(N\). Fix a positive rational radius \(a_0\)
and take \(N\) large enough for the scalar condition in
Section~\ref{sec:selmer-relations} before choosing the auxiliary
places and characters at that depth.

For \(q(Y)=\sum_k q_kY^k\) put
\(v_{a_0}(q)=\min_k(v(q_k)+ka_0)\). Set \(g(Y)=G(x(Y))\).
Its constant coefficient and the leading coefficient above give
\[
 v_{a_0}(g)\le v(G(0))\le\beta,\qquad
 v_{a_0}(D_{\rm aux})\le D_0a_0 .
\]
Choose \(y_0\in\overline{\mathbb Q}_\ell\) with \(v(y_0)=a_0\).
For \(q=g,D_{\rm aux}\), divide \(q(y_0U)\) by a coefficient
of least valuation. Choose a unit \(u\) whose residue avoids the
zeros of both resulting nonzero polynomials. A finite extension of
the coefficient field contains \(y_0,u\), and at \(y=y_0u\) both
evaluations have their respective Gauss valuations.
Choose a minor \(P\) for \(C\) attaining its minimum at
\(x=x(y)\). It satisfies
\[
 v(x_w)\ge a_0,\qquad v(P(x))\le\beta+D_0a_0,
 \qquad \lambda(C(x'))\le v(P(x'))\quad\text{for every }x'.
\]

\subsection{Transfer to divisible coefficients}

\sectionopening{In this subsection, we apply the finite-length estimate of
Section~\ref{sec:selmer-polynomials} to divisible coefficient modules
at torsion specializations. We check that the same inertia and linear
conditions identify the finite modules with their torsion subgroups.}

At a tuple of \(\ell^N\)-power torsion points
\(x'_w=\zeta_w-1\) with \(\zeta_w^{\ell^N}=1\), the
specialized twist is a scalar character. Let \(C_\infty\)
be the module of cocycles for this twist with coefficients in
\((\operatorname{Frac}(\mathcal O')/\mathcal O')^n\),
with the same inertia and linear conditions. Division by \(\ell^M\)
gives an equivariant isomorphism
\[
 \mathcal O'/\ell^M\mathcal O'\longrightarrow
 (\operatorname{Frac}(\mathcal O')/\mathcal O')[\ell^M],
 \qquad \bar z\longmapsto \ell^{-M}z\bmod\mathcal O'.
\]
It commutes with evaluation at inertia and with every prescribed
linear relation, so \(C(x')\simeq C_\infty[\ell^M]\).
Every cocycle in \(C_\infty\) is killed by a power of the
uniformizer because its continuous image in a discrete
module is finite. If \(v(P(x'))<M\), there can be no element
of \(C_\infty\) of order greater than the uniformizer power
generating \((\ell^M)\). Otherwise its cyclic submodule
would supply an element of order exactly that power in
\(C(x')\), forcing \(\lambda(C(x'))\ge M\).
It follows that \(\lambda(C_\infty)=\lambda(C(x'))\le v(P(x'))\).

\section{Simultaneous evaluation on torsion}
\label{sec:torsion-specialization}

\sectionopening{In this section, we choose torsion specializations at which finitely
many polynomials satisfy their valuation bounds simultaneously. The
choice will apply to the Selmer minors of
Section~\ref{sec:selmer-polynomials} and the group-ring evaluations of
Section~\ref{sec:joint-twist}.}

Let \(v\) be the additive valuation on \(\overline{\mathbb Q}_\ell\),
normalized by \(v(\ell)=1\), and write \(\mathcal O\) for its
valuation ring. The following evaluation lemma gives a torsion
exponent before the auxiliary primes or their polynomials are
chosen.

\begin{lemma}[Simultaneous torsion specialization]\label{lem:common-torsion-specialization}

Fix a variable bound \(s_0\), an integer \(m\ge1\), a positive
rational radius \(a\), a tolerance \(\epsilon>0\), and a finite
list of nonnegative bounds \(B_i\). Set
\[
 \rho=a/m,\qquad
 B=m\sum_i B_i,\qquad
 \delta=\frac{\min(1,\epsilon)}{s_0+2},
 \qquad \rho_h=\varphi(\ell^h)^{-1}\quad(h\ge1).
\]
Let \(H_1\) be the least positive integer with \(\rho_{H_1}\le\rho\).
Any \(H\ge H_1\) satisfying
\[
 B+1 < \delta\sum_{h=H_1}^{H}\frac1{h+1}
\]
works. For example one can take
\[
 H=\left\lceil(H_1+1)\exp((B+1)/\delta)\right\rceil
\]
by integrating \(1/t\) on \([H_1+1,H+2]\).
For every family of integral polynomials \(P_i\) in the same
\(s\le s_0\) variables and points \(x_i\) such that
\[
 v(x_{i,w})\ge a,\qquad v(P_i(x_i))\le B_i,
\]
there are roots of unity \(\zeta_w^{\ell^H}=1\) with
\(v(\zeta_w-1)\le \rho\) and
\[
     v\big(P_i((\zeta_w^j-1)_w)\big)
                       \le v(P_i(x_i))+\epsilon
                  \qquad(1\le j\le m,\ \text{all }i).
\]

\end{lemma}

\begin{proof}

\indent\textit{One coordinate.}
For a nonzero integral polynomial \(g\), write
\[
 v_t(g)=\min_b\{v(g_b)+bt\}.
\]
This valuation is multiplicative on products in additive
notation. To see this for rational \(t\), scale the variable
by an element of valuation \(t\), then divide each scaled
polynomial by a coefficient of minimum valuation. The reductions
are nonzero polynomials over a field and have nonzero product.
By factorization, with leading coefficient \(g_{\rm top}\),
\[
      v_t(g)=v(g_{\rm top})+\sum_\alpha\min(t,v(\alpha)),
\]
where roots are counted with multiplicity. In particular
\(v_t(g)\le v(g(y))\) for \(v(y)\ge t\), and \(v_t(g)\)
is increasing in \(t\).

Suppose \(v_\rho(g)\le B+1\). The polynomial is integral, so \(v_0(g)\ge0\). Subtracting
the root formula at radius zero from that at radius \(\rho\)
gives a sum of the nonnegative terms
\(\min(\rho,v(\alpha))-\min(0,v(\alpha))\).
Since the radii \(\rho_h\le\rho\) are distinct, the multisets
\(R_h\) of roots with \(v(\alpha)=\rho_h\) obey
\[
 \sum_{h=H_1}^{H}|R_h|\rho_h\le v_\rho(g).
\]
Thus there is an \(h\) with
\(|R_h|\rho_h(h+1)\le\delta\), by the harmonic-sum inequality.
For each \(\alpha\in R_h\), the polynomial
\[
            F_\alpha(Y)=(1+\alpha+Y)^{\ell^h}-1
\]
is monic and has linear coefficient of valuation \(h\),
because \(v(\alpha)>0\).

Its roots include
\(Y=\zeta-1-\alpha\) for the primitive \(\ell^h\)-th roots
\(\zeta\). All roots of \(F_\alpha\) are of positive valuation.
Applying the Gauss valuation at radius \(1\),
\[
 \sum_{\zeta\ {\rm primitive}}
               \min\{1,v(\zeta-1-\alpha)\}
            \le v_1(F_\alpha)\le h+1 .
\]
There are \(1/\rho_h\) such roots of unity. Sum over \(\alpha\in R_h\)
and average to find one \(\zeta\) with the sum of the truncated
valuations at most \(|R_h|\rho_h(h+1)\le\delta\).

Since \(\delta<1\), each truncation is inactive. All primitive
roots of this order have \(v(\zeta-1)=\rho_h\), by taking
the norm of \(1-\zeta\) or using the cyclotomic polynomial
at \(1\). For \(y=\zeta-1\), the roots of \(g\) with valuation
different from \(\rho_h\) have
\(v(y-\alpha)=\min\{\rho_h,v(\alpha)\}\). The other roots give
\[
       v(g(y))-v_{\rho_h}(g)
           =\sum_{\alpha\in R_h}
                    \big(v(y-\alpha)-\rho_h\big)\le\delta.
\]

Now let there be finitely many polynomials \(g_i\), with their
old arguments \(u_i\) of valuation at least \(\rho\)
and \(\sum_i v(g_i(u_i))\le B+1\). Apply this argument to
\(g=\prod_i g_i\).
Since \(v_{\rho_h}(g_i)\le v_\rho(g_i)\le v(g_i(u_i))\) and
\(v(g_i(y))\ge v_{\rho_h}(g_i)\), we obtain
\[
 \sum_i \max\{0,v(g_i(y))-v(g_i(u_i))\}
 \le \sum_i \bigl(v(g_i(y))-v_{\rho_h}(g_i)\bigr)
 =v(g(y))-v_{\rho_h}(g)\le\delta .
\]

\indent\textit{All coordinates and powers.}
For each pair \((i,j)\), \(1\le j\le m\), replace \(P_i(X)\)
by the integral polynomial
\[
            Q_{i,j}(Y)=P_i(((1+Y_w)^j-1)_w).
\]
For each old coordinate \(x=x_{i,w}\) the monic polynomial
\((1+Y)^j-(1+x)\) has \(j\) integral roots whose product
up to sign is \(x\). A root of maximum valuation therefore
has valuation at least \(a/j\ge\rho\), including the case
\(x=0\). Use these roots as the test point of \(Q_{i,j}\).
Its evaluation is \(P_i(x_i)\); the sum of the initial
valuations over \((i,j)\) is at most \(B\).

Process the coordinates one at a time and freeze the others at
their current values for each test point. On the coordinate
currently being replaced the old valuations are at least \(\rho\).
The sum of the evaluation valuations after \(k\) replacements
is at most \(B+k\delta\le B+1\). Hence the one-coordinate
argument applies with the same \(H\) at every step, including
when the previous replacements have valuations below \(\rho\).
They remain integral, which is all that is needed for the
coefficients of the new one-variable polynomials. The common
final points are \((\zeta_w-1)_w\); the error at each \((i,j)\)
is at most \(s\delta\le\epsilon\). This proves the assertion.
\end{proof}

\section{A common twist for the Selmer and Euler-factor conditions}
\label{sec:joint-twist}

\sectionopening{In this section, we choose one twist for the cocycle conditions of
Section~\ref{sec:selmer-polynomials} and the Euler-factor relations of
the norm systems. The auxiliary primes and torsion specialization are
arranged so that both estimates apply to this same character.}

Fix a coefficient prime \(\ell\) and a finite family of the
Selmer data of Section~\ref{sec:selmer-polynomials}.
Include finitely many systems of integral group-ring elements
\(\Theta_Q\), one for each allowed auxiliary set \(Q\),
with the following norm relation. For a character \(\psi\)
factoring through level \(Q\), its evaluation at \(\Theta_{Q\cup\{w\}}\)
is its evaluation at \(\Theta_Q\) multiplied by
\[
 E_w(\vartheta(\phi_w)\psi(\phi_w)),\qquad
 E_w(A)=\prod_{e\in\mathcal E}
              (1-Aq_w^{-e})(1-A^{-1}q_w^{-e}).
\]
Here \(q_w\) is the residue cardinality and \(\mathcal E\) is the
system's finite list of integer exponents. Each system has a continuous
character \(\vartheta:G_E\to\overline{\mathbb Z}_\ell^\times\),
unramified outside the fixed set of excluded places. In particular,
\(\vartheta(\phi_w)\) is independent of the Frobenius lift at every
auxiliary place \(w\).

\subsection{A specialization of a norm system}

\sectionopening{In this subsection, we express each group-ring evaluation from
Section~\ref{sec:joint-twist} as a polynomial in the chosen character
coordinates. The norm relation determines the divisibility along the
line used for the simultaneous specialization.}

Use one list \(J\) of auxiliary primes with distinguished
prime \(w_0\), equipped with characters \(\chi_w\) of order
dividing \(\ell^N\) as in Section~\ref{sec:selmer-relations}.
Each \(\chi_w\) is from a character of the norm-one classes
of level \(w\), is zero on the decomposition groups above
\(\ell\), and takes the value \(1\) at the chosen
tame generator at \(w\). The other characters are zero there.
At the marked Frobenius and its conjugate inverse for
every subsequent prime, the first character has value \(1\)
and the other characters are zero. All \(q_w\) are
\(1\bmod\ell^N\). For a norm-one class represented by
\(u/\bar u\), read \(\chi_w(\operatorname{Art}u)\)
using the induced class character. Write \(h=\ell^N\) and let
\(n_w(c)\in\{0,\ldots,h-1\}\) represent this value for the class \(c\).
If \(\Theta_J=\sum_c t_c[c]\), put
\[
 P_J(X)=\sum_c t_c\prod_{w\in J}(1+X_w)^{n_w(c)}.
\]
Modulo the relations \((1+X_w)^h=1\) the substitution
\([c]\mapsto\prod_w(1+X_w)^{n_w(c)}\) is multiplicative, since the
exponents add modulo \(h\). At \(X_w=\zeta_w-1\) with \(\zeta_w^h=1\)
it evaluates \(\Theta_J\) at \(\prod_w\zeta_w^{\chi_w}\).

Restrict \(P_J\) to the line with \(X_{w_0}=Y\) and
all other variables zero, and call the resulting polynomial
\(P_J^0(Y)\). Let \(R_0(Y)\) denote the polynomial for the
same one-variable evaluation of \(\Theta_{\{w_0\}}\).
Put \(j_0=|\mathcal E|(|J|-1)\). With \(A_w=\vartheta(\phi_w)\),
the product
\[
 R_1(Y)=\prod_{w\ne w_0}\prod_{e\in\mathcal E}
       \bigl(1-A_w q_w^{-e}(1+Y)\bigr)
       \bigl(1+Y-A_w^{-1}q_w^{-e}\bigr)
\]
has degree \(2j_0\) and unit leading coefficient.
The norm relation iterated away from \(w_0\) gives
\[
 (1+Y)^{j_0}P_J^0(Y)\equiv R_0(Y)R_1(Y)
                     \pmod{(1+Y)^{\ell^N}-1}.
\]
Indeed at \(Y=\zeta-1\) the character is \(\zeta^{\chi_{w_0}}\).
Its value on the marked Frobenius at \(w\ne w_0\) is
\(\zeta\), so each pair of factors of \(R_1\) equals
\(\zeta\) times the Euler-factor pair. This gives equality
at every root of the modulus, which is monic and has simple
roots. Polynomial division gives the congruence over the
valuation ring.

For the first-prime Euler factor, fix \(g_0\) with the
following finite bound
\[
 \beta=v(1(\Theta_\varnothing))
                 +2|\mathcal E|v(\vartheta(g_0)-1).
\]
The second term is zero for an empty exponent list.
Choose \(M'>\beta+1\), and require \(N\ge M'\) and
\(v(\vartheta(\phi_{w_0})-\vartheta(g_0))\ge M'\).
If \(\mathcal E\) is nonempty, each of the two factors
for each \(e\) at the first prime and trivial character
has valuation \(v(\vartheta(g_0)-1)\). Indeed \(q_{w_0}^{-e}\)
is \(1\bmod\ell^{M'}\), and \(\vartheta(\phi_{w_0})\)
and its inverse agree with \(\vartheta(g_0)\) and its
inverse, respectively, to that precision.
The valuation \(v(\vartheta(g_0)-1)\) is strictly less than
\(M'\) because the augmentation is integral and
\(\beta<M'\). Thus the norm relation gives \(v(R_0(0))\le\beta\).

Let \(0<a_0\le1\) be rational. The Gauss valuation
of \(R_0R_1\) at radius \(a_0\) is at most
\(\beta+2j_0a_0\), by the constant coefficient of \(R_0\)
and the leading coefficient of \(R_1\).
For \(v(y)=a_0\), the binomial expansion shows
\[
 v((1+y)^{\ell^N}-1)\ge Na_0 .
\]
For its \(j\)-th term use \(v\binom{\ell^N}{j}\ge N-v_\ell(j)\)
and \(j-1\ge v_\ell(j)\), with \(v_\ell(j)\le N\).
If \(\beta+2j_0a_0<Na_0\), take a generic \(y\) of
valuation \(a_0\) attaining the Gauss valuation of the
product, by avoiding the roots of the scaled reduction.
The congruence and \(v(1+y)=0\) then give
\[
 v(P_J^0(y))\le \beta+2j_0a_0 .
\]
This provides a test point of the required depth for
each norm system, on the same auxiliary prime set as
the Selmer tests.

\subsection{The distinguished auxiliary prime}
\label{sec:first-auxiliary}

\sectionopening{In this subsection, we use the class-field conditions of
Section~\ref{sec:joint-twist} to choose the first auxiliary prime. Its
Frobenius lies in the specified neighborhood, and its local character
has the prescribed restrictions at the other places.}

Let \(E\) be CM and let \(g_0\in G_E\) lie in the normal
subgroup generated by inertia at a finite set of places
\(R_{\rm in}\) away from \(\ell\). Fix a neighborhood
\(\mathcal W\) of \(g_0\), a finite set of forbidden
primes, and a finite set \(S_{\rm sp}\) of places at which
the new character must be trivial on decomposition groups.
Require the conjugate closure of \(S_{\rm sp}\) to be
disjoint from \(R_{\rm in}\).
For each \(N\ge1\) there is a prime of prime residue
cardinality \(1\bmod\ell^N\), outside the forbidden set
with its conjugate and distinct from its conjugate,
equipped with a character of the kind used in
Section~\ref{sec:joint-twist}. Its geometric Frobenius lift can be
chosen in \(\mathcal W\) with character value zero.

To prove this, choose a finite set \(T\), stable under
conjugation, containing \(S_{\rm sp}\) and the places
above \(\ell\), and avoiding \(R_{\rm in}\) and its
conjugate. Require the primes in \(T\) to generate the
ideal class group.
Such a set exists by Chebotarev in the Hilbert class
field, which gives a prime in every ideal class outside
any finite set \cite[Ch.~V, Theorems~3.23 and~5.5]{MilneCFT}. Let \(\mathbb A_{E,f}^\times(T)\) denote the finite ideles
that are units outside \(T\). Since \(T\) generates the class group,
the ideal of any finite idele differs from an ideal supported on
\(T\) by a principal ideal. Thus
\[
 \mathbb A_{E,f}^\times=E^\times\mathbb A_{E,f}^\times(T),
 \qquad E^\times\cap\mathbb A_{E,f}^\times(T)
                      =\mathcal O_{E,T}^\times .
\]

Put \(h=\ell^N\) and take the field obtained by adjoining
\(\mu_h\) and the \(h\)-th roots of a finite generating
set of the \(T\)-units. The generating set exists by
the unit theorem, since valuation at \(T\) has kernel
the ordinary unit group and image in \(\mathbb Z^T\).
This Kummer extension is Galois over \(E\) and unramified
at each place of \(R_{\rm in}\): the \(T\)-units are units
there and \(h\) is prime to the residue characteristic.

Their \(h\)-th roots and \(\mu_h\) can be obtained in
an unramified extension by lifting the distinct roots
over a residue field extension. Choose a finite Galois
extension of \(E\) such that the coset of the kernel
containing \(g_0\) lies in \(\mathcal W\), and enlarge it
by the Kummer extension. Prescribe the conjugacy class of \(g_0^{-1}\)
for arithmetic Frobenius in the compositum. Chebotarev gives \(w_0\)
and a place above it with this arithmetic element in the quotient
\cite[Ch.~V, Theorem~3.23]{MilneCFT}. Inverting gives a geometric
Frobenius lift in \(\mathcal W\). We may avoid \(T\),
the forbidden primes and their conjugates, and the
primes ramified over \(\mathbb Q\). We may also take
\(w_0\) of residue degree one over \(\mathbb Q\),
since prime ideals of higher absolute residue degree
have density zero. Then \(w_0\ne\bar w_0\),
as an unramified prime fixed by the nontrivial
conjugation of \(E/E^+\) has relative residue degree two.

The Frobenius of \(w_0\) fixes the Kummer extension, so
\(q_{w_0}=1+hk\) for an integer \(k\).
For each generating \(T\)-unit \(u\), its root \(u^{1/h}\)
reduces to a nonzero element fixed by the residue
Frobenius. Hence the reduction of \(u\) is an \(h\)-th
power in the residue field of \(w_0\). The discrete
logarithm of residue units modulo \(h\) kills these
\(h\)-th powers and therefore all \(T\)-units.

Applying this logarithm to the \(w_0\) component on
\(T\)-ideles descends to a continuous character \(\theta\)
of the idele classes. By reciprocity
\cite[Ch.~I, Theorem~1.1 and Ch.~V, Theorems~5.3 and~5.5]{MilneCFT},
\(\theta(u/\bar u)\) defines an anticyclotomic Galois
character, trivial on the decomposition groups at
\(S_{\rm sp}\) and above \(\ell\), and unramified away
from \(w_0,\bar w_0\).
Write \(\log_{w_0}:k_{w_0}^{\times}\to\mathbb Z/h\) for the
residue logarithm. For a local idele \(u\) at a place of
\(S_{\rm sp}\) or above \(\ell\), both \(u\) and \(\bar u\)
are \(T\)-ideles with component one at \(w_0\). For a unit idele
supported at \(w_0\), only \(u\) contributes there, since
\(w_0\ne\bar w_0\). Thus
\[
 \theta(u/\bar u)=
 \begin{cases}
  0,& u\in E_v^\times,\quad v\in S_{\rm sp}\text{ or }v\mid\ell,\\
  \log_{w_0}(u\bmod w_0),&u\in\mathcal O_{E,w_0}^\times .
 \end{cases}
\]
Normalize the logarithm to take the value \(1\) on the fixed tame
generator under reciprocity. The local image has order \(h\), also
when \(\ell=2\).

Multiplying the Frobenius lift by a power of this tame
generator makes the character value of Frobenius zero.
This correction does not alter the chosen finite Frobenius,
as the compositum used for Chebotarev is unramified
at \(w_0\). The corrected lift still lies in \(\mathcal W\).

\subsection{Selmer length descent and the uniform bound}
\label{sec:auxiliary-descent}

\sectionopening{In this subsection, we iterate the local relations of
Section~\ref{sec:selmer-relations} until the remaining module can be
treated by Section~\ref{sec:terminal-duality}. The argument bounds the
number of added primes independently of the larger torsion order.}

Fix the coefficient ring \(\mathcal O\), its uniformizer
\(\varpi\), the finite data indexed by \(i\) of ranks \(n_i\),
and \(M\). Set \(e=\operatorname{ord}_{\mathcal O}(\ell^M)\).
Assume the residue field has more than \(2en_i+1\) elements
for each \(i\). In this subsection lengths are unnormalized.
For an auxiliary list with prescribed congruences \(J\) and \(1\le a\le e\), let
\(C_{i,a}(J)\) be the untwisted cocycles modulo \(\varpi^a\)
with the original linear conditions, allowed ramification
at \(J\) and its conjugates, and the given congruences at each
auxiliary pair. Let \(C_{i,a}(\varnothing)\) have just the
original ramification and linear conditions. The lengths
are finite by the finite-presentation argument.

Apply Section~\ref{sec:first-auxiliary} at exponent \(N>M\)
to the inertial reference \(g_0\) in the prescribed common
neighborhood \(\mathcal W\), with \(S_{\rm sp}=\varnothing\).
The neighborhood and its precisions are specified below
before increasing \(N\).
Forbid every place above the rational primes dividing the
norms of the original bad places. Start with slope zero
at both parameters of the distinguished prime. The terminal comparison for primitive cocycles is
proved under the specified space hypotheses in
Section~\ref{sec:terminal-duality}. For datum
\(i\) at depth \(a\), suppose each eligible new auxiliary
prime has the following property.

The two Frobenius values
of every member of \(C_{i,a}(J)\), at that prime and its
conjugate inverse, can be realized as the two tame values
of a cocycle with the old congruences and ramification also
allowed at the new prime pair. If \(C_{i,a}(J)\) has a
member with a unit value coordinate, the terminal bound
under this property is \(G_i+L_i\), where \(G_i,L_i\)
are the datum's global and original-place terms, in
unnormalized length.

An eligible prime \(P\) has prime
norm, is distinct from its conjugate, and both parameters
are outside the forbidden places and the previously
chosen prime pairs. The prime \(P\) does not lie over
the rational norm of \(w_0\). Its character is trivial
on the decomposition groups above \(\ell\) and at both members
of each old pair other than \(\{w_0,\bar w_0\}\), and vanishes on its
own Frobenius lift.

On this lift, the old character at
\(w_0\) reads \(1\) and the other old characters read \(0\).
The new prime has the same tame-generator and norm
conditions as the original list. For the selected datum
\(i\), the representation modulo \(\ell^M\) is trivial on
both Frobenius parameters. This makes every nonzero slope
admissible in that datum.

Here is the local calculation used to choose a slope.
At an eligible new prime pair let \(C\) be the enlarged
group with the old congruences, and for this datum and depth write
\(A,B:C\to(\mathcal O/\varpi^a)^{2n_i}\) for the two tame
and the two Frobenius evaluations respectively. Put
\[
 C'=\sum_{u\in\mathcal O}\ker_C(uA-B).
\]
Then \(B(C')\subseteq A(C')\). Let \(L'\) be the inverse
image of \(A(C')\) in \(\mathcal O^{2n_i}\), with reduction
\(\pi:L'\twoheadrightarrow A(C')\).

It is free of rank \(2n_i\) since it contains
\(\varpi^a\mathcal O^{2n_i}\).
Lift \(\pi\) through \(A:C'\twoheadrightarrow A(C')\)
to \(\sigma:L'\to C'\), then lift \(B\sigma\) through \(\pi\)
to an endomorphism \(U'\) of \(L'\).
This gives \((uA-B)\sigma=\pi(uI-U')\).
Exclude the roots of the characteristic polynomial
of \(U'\) modulo \(\varpi\).
There are at most \(2n_i\) excluded residues. Outside
these residues \(uI-U'\) is invertible, so the image
of \(uA-B\) on \(C'\) equals \(A(C')\).

Since its kernel
on \(C\) is contained in \(C'\), the length identity for
the two surjections onto \(A(C')\) gives
\[
 \operatorname{length}\ker_C(uA-B)
   =\operatorname{length}(C'\cap\ker A)
   \le \operatorname{length}\bigl(\ker_C A\cap B^{-1}(A(C))\bigr).
\]
The representations are unramified at the new prime
pair, and the additive inertia restrictions with these
coefficients factor through the pro-\(\ell\) tame quotient.
Thus \(\ker_C A=C_{i,a}(J)\), since the marked generators
detect vanishing on that quotient. For a unit \(u\) the
new congruence has slope \(u^{-1}\), and the inequality bounds
its length by that of the old cocycles satisfying the
Frobenius-value property at the new pair.

If the Frobenius-value property fails at any datum
and depth, choose an eligible prime where the condition fails.
For this datum exclude the union of the bad residues over
\(1\le a\le e\) and zero. The residue-field bound supplies
one unit \(u\) for the chosen datum at all depths. Give it
slope \(u^{-1}\), and give the other data slope zero. The
lengths for the other data also weakly decrease, because
the new congruences with slope zero impose the old unramified conditions.
The sum of lengths over \(i,a\) decreases strictly.
For the initial singleton with slope zero this sum is
at most
\[
 B_0=\sum_i\sum_{a=1}^{e}
                  \operatorname{length}C_{i,a}(\varnothing).
\]
The same inertia argument justifies this bound at the
first prime. It follows that the process terminates
with at most \(1+B_0\) primes, independently of \(N\).

At termination the Frobenius-value property holds at every
depth for each eligible prime. To apply the primitive bound
to the group at depth \(e\), consider any depth \(a\) whose
group has no member with a unit value coordinate. Every
value then lies in \(\varpi\mathcal O/\varpi^a\).
Multiplication by \(\varpi\) on coefficients identifies
the group at depth \(a-1\) with the one at depth \(a\):
all equations on the values are homogeneous and
\(\mathcal O\)-linear. Descend until there is a unit
value coordinate or the depth is zero. Thus the terminal
bound gives length at most \(G_i+L_i\) for \(C_{i,e}(J)\).
The first-place bound of Section~\ref{sec:selmer-relations}
then bounds releasing the distinguished pair at zero.
After dividing by \(\operatorname{ord}_{\mathcal O}(\ell)\)
this gives the bound \(\beta_i\) for the untwisted length
used in Section~\ref{sec:selmer-polynomials}. The argument
uses the hypotheses on the representation of Section~\ref{sec:terminal-duality}.

\subsection{Duality for the final local representation}
\label{sec:terminal-duality}

\sectionopening{In this subsection, we analyze the residual classes at the end of the
descent in Section~\ref{sec:auxiliary-descent}. The Cartier duality
calculation gives the necessary relation between the two
representations at the chosen torsion depth.}

Consider an untwisted specified space at a torsion depth \(a\)
with \(V=T/\varpi^aT\), \(T=\mathcal O^n\), and
\(a\le\operatorname{ord}_{\mathcal O}(\ell^M)\).
Put \(\Gamma=G_E\) and write \(g^c=cgc^{-1}\) for the
specified complex conjugation. Write \(V^*=\operatorname{Hom}
(V,\mu_{\ell^N})\) for the Cartier dual.
Suppose there is \(s\in\Gamma\) satisfying
\[
 \rho(s)=\rho((s^c)^{-1})=\xi I,\qquad
 \chi_{\rm cyc}(s)=1,\qquad \xi^2-1\in\mathcal O^\times.
\]
Suppose \(s\) lies in inertia at an original place
prime to \(\ell\) and the matrices of \(\rho\) span the
full matrix algebra over \(\mathcal O\). The cocycles \(z\) satisfy
\(z(s)=0\). At termination assume the Frobenius-value property
of Section~\ref{sec:auxiliary-descent} at this depth. We prove
its length bound for a group containing a cocycle \(z\) with
a unit coordinate at some group element.

Let \(S'\) contain the original ramification set of the representation,
including the places above \(\ell\), and the later auxiliary
primes and their conjugates. The first auxiliary pair is outside
\(S'\). For \(v\in S'\), let \(A_v\) be the restrictions to
the marked local group of cocycles satisfying the original
local relations and the old congruences, with neither a ramification
constraint nor the normalization at \(s\).

Assume the original local conditions contain the coboundaries.
The congruence conditions also contain them, since inertia acts trivially at
the auxiliary primes and Frobenius acts trivially when the
slope is nonzero. Let \(\mathcal L_v\) be the image of \(A_v\)
in local cohomology. At every finite \(v\notin S'\) impose the unramified
condition. There \(V\) is unramified of order prime to the residue characteristic.
The unramified subgroups for \(V\) and \(V^*\) are exact orthogonal
complements under local Tate duality \cite[Ch.~I, Theorem~2.6]{MilneADT}.
Thus the dual condition is unramified at the first auxiliary pair
and at each new pair used below.
The local length estimate needed here is
\[
  \sum_{v\in S'}\operatorname{length}A_v
       \le (|S'|+f)\operatorname{length}V+L_i .
\]
The old auxiliary places contribute at most
\(\operatorname{length}V\) each because the Frobenius value
determines the tame value by the congruence and determines the
rest of the cocycle with that inertia value. Thus the
remaining local bounds concern the excess \(L_i\) at the original
places away from \(\ell\) and the crystalline rank bound at
the places above \(\ell\).

The cocycle module \(C\) injects into \(H^1_{\mathcal L}(E,V)\).
At the first pair the zero slope forces unramifiedness,
and if a coboundary vanishes at \(s\) its defining vector
is killed by the unit \(\xi-1\). Write
\(D^\vee_{\mathcal L}=H^1_{\mathcal L^\perp}(E,V^*)\)
for the ordinary Selmer group using the local Tate
orthogonal conditions. Since all infinite places of \(E\) are complex, the
archimedean factors below apply also at \(\ell=2\). The Greenberg--Wiles formula
\cite[Theorem 2.19]{DDT}, in unnormalized length, gives
\[
 \operatorname{length}H^1_{\mathcal L}(E,V)
 = \operatorname{length}D^\vee_{\mathcal L}
   +\sum_{v\in S'}\bigl(\operatorname{length}A_v-\operatorname{length}V\bigr)
   - f\operatorname{length}V .
\]
Indeed both global invariants vanish by the action of \(s\).
Since \(A_v\) contains the coboundaries, the local ratio
\(|\mathcal L_v|/|H^0(E_v,V)|\) is \(|A_v|/|V|\).
Unramified places give ratio one and complex places give
\(1/|V|\). Taking logarithms to the residue field cardinality
gives the displayed identity. In particular
\(\operatorname{length}C\le\operatorname{length}D^\vee_{\mathcal L}+L_i\).

Put \(U=\ker(\rho\bmod\ell^M)\cap\ker(\chi_{\rm cyc}\bmod\ell^N)\).
For a dual class \([b]\), write \(y=b|_U\).
This is additive and equivariant under conjugation, and is
independent of the representative since \(U\) acts trivially.
Restriction is injective on dual classes. Indeed its kernel
inflates from \(H^1(\Gamma/U,V^*)\), where the image of \(s\)
is central and acts by \(\xi^{-1}\). Comparing a cocycle
at \(sg\) and \(gs\) shows that such a cocycle is a coboundary
because \(s-1\) acts invertibly on \(V^*\).

Let \(H\) be the subgroup generated by commutators with \(s\)
and \(s^c\). It is normal, stable under \(c\), and lies in \(U\).
The identity \(z([g,s])=(1-\xi)z(g)\) and equivariance on
\(U\) show that the \(\mathcal O\)-span of \(z(H)\) is \(V\):
its reduction contains a nonzero vector, is stable under
all matrices, and Nakayama's lemma applies.

Identify \(\mu_{\ell^N}\) additively using one fixed primitive
root of unity. For \(t\in\mathcal O\) and \(u,u'\in U\cap U^c\)
put
\[
 F_t(u,u')=y(u')(t z(u))-y(u^c)(t z(u'^c)).
\]
For \(h\in H\), apply the prime construction of
Section~\ref{sec:first-auxiliary} to the target
\(\gamma_{w_0}h\). The commutators defining \(H\) lie
in the normal subgroup generated by inertia at the
original place of \(s\) and its conjugate. Together
with the first prime these places form \(R_{\rm in}\).

Let \(J\) index the old auxiliary pairs, with distinguished
representative \(w_0\). Take
\[
 S_{\rm sp}=\bigcup_{w\in J\setminus\{w_0\}}\{w,\bar w\}.
\]
The distinguished pair \(\{w_0,\bar w_0\}\) belongs to \(R_{\rm in}\),
so the splitting conditions apply only to the other pairs.
Exclude the old prime pairs, the original forbidden
primes and all places above the rational norm of \(w_0\).
The target and its conjugate are in \(U\). Every old
character kills \(h\), since \(H\) is generated by
commutators. At \(\gamma_{w_0}\) only the first character
is nonzero and reads \(1\). Prescribe these finitely many
residual and character evaluations, as well as the locally constant values of \(y,z\) and their conjugates, in the
Frobenius neighborhood.

The new character vanishes on its own Frobenius, on every
\(G_{E_v}\) for \(v\mid\ell\), and on \(G_{E_w}\) and
\(G_{E_{\bar w}}\) for \(w\in J\setminus\{w_0\}\).
At an original level place \(v\nmid\ell\) it is unramified.
Anticyclotomicity
preserves the character values on the inverse conjugate
parameter. Hence this produces an eligible pair with
\(\phi,\phi^c\in U\). The cocycles \(y,z\) vanish at the
first tame pair because both local classes there are
unramified and inertia acts trivially. Thus
\(F_t(h,h)=F_t(\phi,\phi)\).

Choose \(z'\) by the terminal property, with
\(z'(\gamma_P)=z(\phi)\) and
\(z'((\gamma_P^c)^{-1})=z((\phi^c)^{-1})\).
Apply global reciprocity to \(b\cup(tz')\). Its local
invariants vanish on \(S'\) by orthogonality, and
outside \(S'\) and the new pair by unramifiedness.
At the new pair the coefficient actions are trivial and
\(b\) is unramified. The local invariant reads the Frobenius
value of \(b\) on the tame value of \(tz'\), with respect to
the generator determined by the fixed root of unity.

For this formula, subtract from \(z'\) the Kummer cocycle
of a uniformizer times the normalized tame value of \(z'\).
The difference is unramified and its cup product with \(b\)
has zero invariant. The remaining cup product is the cyclic
pairing of an unramified character with the uniformizer,
which gives the stated evaluation by local reciprocity
\cite[Chapter III, Proposition 3.6]{MilneCFT}.
The inverse conjugate of a normalized tame generator is
normalized by the same root of unity at the conjugate place.
The two marked generators therefore differ from the
normalized generators by the same unit modulo \(\ell^N\).
Multiplying the reciprocity sum by this common unit gives
\[
 0=y(\phi)(t z(\phi))+
      y(\phi^c)(t z((\phi^c)^{-1}))=F_t(\phi,\phi).
\]
Here \(z((\phi^c)^{-1})=-z(\phi^c)\).
Hence \(F_t(h,h)=0\) on \(H\).

Additivity makes \(F_t\) antisymmetric on \(H\times H\).
Conjugating the first argument by \(s\) replaces \(t\) by
\(\xi t\), and conjugating the second replaces \(t\) by
\(\xi^{-1}t\), by the two scalar actions at \(s,s^c\).
Applying antisymmetry with the first argument conjugated,
at parameter \(\xi t\), gives \(F_{(\xi^2-1)t}=0\).
Because \(\xi^2-1\) is a unit, \(F_t\) vanishes for every \(t\).
It follows that \(z(h)\mapsto y(h^c)\) extends to a unique
\(\mathcal O\)-linear map \(V\to(V^*)^c\).

In fact any linear relation between the \(z(h)\) gives a
relation between the \(y(h^c)\) after evaluating on the spanning
set \(z(H)\) and its scalar multiples, using \(F_t=0\).
Equivariance follows from the conjugation formulas, and the
map depends \(\mathcal O\)-linearly on \([b]\) by uniqueness.
If the map vanishes, \(y|_H=0\); for \(u\in U\) the commutator
\([s,u]\) then gives \(y(u)=y(sus^{-1})=\xi^{-1}y(u)\).
Thus \(y=0\). We have proved the injection
\[
 D^\vee_{\mathcal L}\hookrightarrow
       \operatorname{Hom}_{\mathcal O[\Gamma]}(V,(V^*)^c).
\]
The bound \(G_i\) for the length on the right gives the
terminal bound \(G_i+L_i\) for \(C\). This proof uses the
stated local length and hypotheses on the representation. The first-place determinant losses
are paid separately at the untwisted specialization.

\section{Galois representations, finite types, and local lengths}
\label{sec:galois-types-and-traces}

\sectionopening{In this section, we attach Galois representations to the original Hecke eigenspaces and
compute the normalizations at the finite places. The resulting representations
supply the data for Section~\ref{sec:crystalline-auxiliary-selection}.}

\subsection{The original Hecke system and the normalized trace}
\label{sec:main-trace}

\sectionopening{In this subsection, we isolate the admissible finite type in the
original Hecke eigenspace using
Section~\ref{sec:marked-target-dimension}. We then identify the
normalization of the Frobenius trace needed for the attachment in
Section~\ref{sec:cofinite-spherical-galois}.}

Let \(z\ne0\) have Hecke system \(b=(b_{w,i})\) in the
final good space. On the marked principal level the good
idempotent is a sum of the central idempotents attached
to admissible tuples of finite parameters. Since the sum fixes
\(z\), some term acts nontrivially on \(z\). The corresponding
component keeps \(b\): the unramified Hecke operators act
at places away from the marked residue group and commute
with its action. The joint trace comparison of
Section~\ref{sec:marked-target-dimension} gives a nonzero
component on the definite group with the same marked finite
type and outside-level Hecke system.

The terminal rank-\(r\) space \(W_m\) is definite with its standard
form and finite basis. Its level is the principal subgroup at
\((\pi_M)=(\bar\alpha)\) and the prescribed integral compact elsewhere,
as in Section~\ref{sec:marked-target-dimension}. The additional
covector condition at \(\pi_N\) belongs to the rank-\(k\) source \(X\)
of Section~\ref{sec:ramified-source}. Let \(\sigma\) be the compact
coefficient representation of the marked weight,
\(v\) its unit highest vector and \(d_\sigma=\dim\sigma\).
On a form reproduced by the real projector set
\[
            Lz(g_f)=d_\sigma\int_{U(W_m)_\infty}
                             z(k,g_f)\sigma(k)v\,dk ,
                  \qquad \int dk=1 .
\]
The compact projector kernel in these coordinates is
\(d_\sigma\langle v,\sigma(k)v\rangle\), with the
inner product linear in its second variable. Indeed
\(\langle v,\sigma(k^{-1})Lz(g_f)\rangle=z(k,g_f)\)
by the projector equation and change of variable
in Haar. Thus \(L\) is injective. For a rational unitary
element \(\gamma\), the change \(k\mapsto\gamma_\infty k\)
uses left rational invariance of \(z\) and gives
\(Lz(\gamma_f g_f)=\sigma(\gamma_\infty)Lz(g_f)\).
This is the coefficient transformation of the algebraic form.
The integral commutes with every finite right translation,
so it preserves the original level, finite type projector
and outside-level Hecke system.

\smallskip
\noindent\textit{The split polynomial.}
Let \(w,\bar w\) be a split pair off the level and
twist of a marked descent from a rank \(r_0\) to a
rank \(n=r_0+t_0\) covector. The local Schr\"odinger test
there is the matrix-lattice vacuum
\(\Phi_w=\mathbf 1_{\operatorname{Mat}_{n\times r_0}
(\mathcal O_w)}\). The other local factors are unchanged.
For an \(i\)-space \(U\) in a residue vector space of
dimension \(k\), choose an integral \(\gamma_U\) with
elementary divisors \(\varpi_w\) in \(i\) positions and
\(1\) elsewhere, whose reduction has kernel \(U\).
These kernels parameterize the Hecke representatives.
The target representatives are read by transpose
and those at the opposite source place by inverse.
The split Schr\"odinger rules give the two terms
\[
      \nu_w^i\Phi_w(\gamma_U^{-\mathsf T}X),\qquad
      (\nu'_w)^i\Phi_w(X\gamma_U^{-1}).
\]
The target determinant modulus factor is \(q^{r_0i/2}\),
the source one is \(q^{ni/2}\), and the splitting
characters at the uniformizer give the other factors
of \(\nu_w^i,(\nu'_w)^i\) specified below.

The two terms require \(X\) integral. For integral
\(X\) the tests are \(U\subseteq\ker\bar X^{\mathsf T}\)
and \(U\subseteq\ker\bar X\), respectively, where here
\(\bar X\) denotes reduction. Indeed \(\gamma_U^{-1}\)
has only a simple pole and the image of
\(\varpi_w\gamma_U^{-1}\) modulo \(\varpi_w\) is \(U\).
Let \(s\) be the residue rank of \(X\). For
\(P_d(Z)=\prod_{j=0}^{d-1}(1-q^jZ)\), the subspace
identity
\[
          P_d(Z)=\sum_{i=0}^{d}(-Z)^i q^{\binom i2}
                                             \genfrac{[}{]}{0pt}{}{d}{i}_q
\]
gives target and source series \(P_{n-s}(\nu_wY)\)
and \(P_{r_0-s}(\nu'_wY)\).

\subsubsection{Hecke multiplicities and the trace}
\label{sec:normalized-trace-multiplicities}

\sectionopening{In this subsection, we compute the multiplicities used to normalize the original trace in Section~\ref{sec:main-trace}.}

The identity follows by counting \(i\)-spaces
contained in and transverse to a fixed hyperplane,
which gives the recurrence for multiplying by
\(1-q^{d-1}Z\). Because \(n=r_0+t_0\),
\[
 P_{n-s}(\nu_wY)
       =P_{t_0}(\nu_wY) P_{r_0-s}(q^{t_0}\nu_wY).
\]
Thus on the actual test the target Hecke polynomial
action is the source one at \(q^{t_0}\nu_wY/\nu'_w\)
times \(P_{t_0}(\nu_wY)\). Moving the source action
through the bilinear theta pairing inverts the coset under
the inherited Haar, changing its component at \(\bar w\)
to \(w\). Both actions preserve the original data
at the other local factors. This proves the split
Hecke comparison when the marked lift is nonzero.

We derive the trace identity of the split Hecke
polynomial identity on an attached covector. Fix a descent
pair with ranks \(r_0\) and \(n=r_0+t_0\), with \(n\) even,
and let \(\mu\) be its unitary character before the tame
twist \(\vartheta\). At an unramified split place \(w\) of norm
\(q\), use the reciprocal Hecke polynomial
\[
 P_{b,w}(Y)=\sum_{i=0}^{r_0}(-Y)^i q^{\binom i2} b_{w,i}.
\]
Here \(b_{w,0}=1\). For the lift let \(H_w(X)\)
be the monic degree-\(n\) polynomial in the Galois
normalization.

The split Hecke comparison needed here is
\[
 Y^nH_w(Y^{-1})=
     \prod_{a=0}^{t_0-1}(1-\nu_wq^aY)\,
         P_{b,w}(q^{t_0}\nu_wY/\nu'_w).
\]
The nonzero scalars \(\nu_w,\nu'_w\) are the rank-\(r_0\)
and rank-\(n\) Frobenius values of the splitting characters.
For a norm-one character \(\chi\) and a rank \(n'\),
this value is
\[
 q^{n'/2}\chi(\varpi_w/\bar\varpi_w)\upsilon(\varpi_w)^{-n'},
\]
where \(\upsilon\) is the splitting character of the Weil
data. In the even rank the character for the lift is
\(\chi=\mu\vartheta(\upsilon|_{U(1)})^{n/2}\). By
Section~\ref{sec:splitting-level-characters},
\(\upsilon(\varpi_w/\bar\varpi_w)=\upsilon(\varpi_w)^2\), so
\(\nu'_w=q^{n/2}(\mu\vartheta)(\varpi_w/\bar\varpi_w)\),
where \(\varpi_w\) denotes the uniformizer idele.

Comparing linear terms gives the exact formula
\[
 -\nu_w^{-1}[X^{n-1}]H_w
    =\frac{q^{t_0}}{\nu'_w} b_{w,1}
             +\sum_{a=0}^{t_0-1}q^a .
\]
In the geometric Frobenius convention,
\(\chi_{\rm cyc}(\mathrm{Fr}_w)^{-1}=q\).
The scalar \(q^{t_0}/\nu'_w\) is the product of the
characters at \(\mathrm{Fr}_w\) obtained from
\(\vartheta^{-1}\) and from the algebraic character
\[
 u\longmapsto \mu^{-1}(u/\bar u)|u|^{(r_0-t_0)/2}
\]
by reciprocity in the same convention. This follows
from \(|\varpi_w|=q^{-1}\) and \(n=r_0+t_0\).
Write \(\theta\) for the avatar of the latter character
and \(\vartheta^{-1}_{\ell}\) for the former avatar.

Let \(a\) be the source splitting character of the original
pair. The normalizing avatar \(\alpha_{\rm nor}\) is that of
the algebraic Hecke character
\[
     x\longmapsto a(x/\bar x)^{-1}\upsilon(x)^{r_0}|x|^{r_0/2}.
\]
On the chosen CM type, the last two factors have infinity
type \(z^{r_0}\), by the infinity type of \(\upsilon\).
The first factor has integral powers of \(z,\bar z\) since
\(a\) is a character of the norm-one torus. Its finite unit
action is trivial at the old and twist marks, since the
marked source character is a prescribed power of the norm-one
restriction of \(\upsilon\). At the selected geometric
Frobenius the avatar is \(\nu_w^{-1}\). Multiplying the
Hecke character by its conjugate gives \(|x|^{r_0}\), hence
\(\alpha_{\rm nor}\alpha_{\rm nor}^{\,c_E}=\chi_{\rm cyc}^{r_0}\).

If \(R\) is the representation attached to \(b\) and
\(R_{\rm lift}\) to \(H_w\), put
\(\widetilde R_{\rm lift}=\alpha_{\rm nor}R_{\rm lift}\).
After transporting coefficients by \(\iota\), the
normalized trace equality is
\[
 \operatorname{tr}\widetilde R_{\rm lift}(g)
    =\vartheta^{-1}_{\ell}(g)\operatorname{tr}((\theta R)(g))
                    +\sum_{a=0}^{t_0-1}\chi_{\rm cyc}(g)^{-a}.
\]
For this passage it suffices that the coefficient embeddings
converge to the corresponding characteristic coefficients
along the same split Frobenius filter approaching \(g\).

Take the limit in the linear coefficient identity and
use continuity of the avatars. In the usual exact
unramified attachment this is also obtained by density
of the Frobenius classes of all absolute degree-one
places off the finite excluded set, using both split
coordinates and Chebotarev
\cite[Ch.~V, Theorem~3.23]{MilneCFT}.
Thus the main summand in this normalization is the
single representation \(\theta R\), independently of
the subsequently chosen tame twist.

\smallskip
\noindent\textit{Removing auxiliary character factors.}
Suppose two continuous semisimple representations \(R_i\)
in the same coefficient field have characteristic polynomial
at the prescribed Frobenius elements equal, in the limit, to
a common monic polynomial times the linear factors of a list
of characters \(U_i\). Assume the two character lists are
disjoint as Galois characters. On taking first coefficients
and limits, the virtual characters \(\operatorname{tr}R_i-
\operatorname{tr}U_i\) agree on \(G_E\).
Characters of pairwise nonisomorphic irreducible representations
over an algebraically closed field of characteristic zero are
linearly independent.

Indeed the algebra generated by the
group on their direct sum is finite-dimensional and its
faithful module is semisimple, so its simple factors are the
full matrix algebras on the distinct simple modules. Their
trace functions are independent on these factors.
For any constituent in \(U_i\), comparison with the
other list shows that its multiplicity in \(R_i\)
is at least its multiplicity in \(U_i\).
Thus both \(R_i\) contain \(U_i\) and have the same
semisimple remainder \(R\). The summands are continuous
as restrictions to invariant subspaces.

This proves
the cancellation at the level of representations.
The resulting characteristic polynomials satisfy
\(\operatorname{charpol}(R_i(g))=
\operatorname{charpol}(R(g))\operatorname{charpol}(U_i(g))\).
At the specified Frobenius elements, division by the
monic character factor recovers the common attachment
polynomial in the limit. Indeed coefficients of the monic
quotient are obtained by successively subtracting products
of higher coefficients, so this division is continuous.

If both larger attachments are unramified, crystalline,
or potentially crystalline at a place, these properties pass
to the remainder as a direct summand. The jumps at a
coefficient embedding are obtained by subtracting the
multiset of jumps of the corresponding character list.
At an unramified place, if the two larger annihilating
polynomials are \(P(X)Q_i(X)\) and \(Q_0,Q_1\) are
coprime there, \(P\) annihilates the remainder by the
B\'ezout identity applied to its Frobenius matrix.
These reductions require the two larger attachments and
the local polynomial comparisons on the marked form.

\subsection{Galois attachment and spherical compatibility}
\label{sec:cofinite-spherical-galois}

\sectionopening{In this subsection, we attach a Galois representation to the spherical
eigensystem of Section~\ref{sec:main-trace}. The contragredient
compact type fixes the normalization, which is used again for the
Frobenius tests of Section~\ref{sec:triangle-unit-input}.}

Use a marked eigensystem on a definite group of rank \(n\),
with the chosen compact coefficient representation
\(\sigma_{\rm alg}\). Its scalar coefficient is
\(\langle\sigma_{\rm alg}(k)v,Lz(g_f)\rangle\).
At the chosen CM embedding the coefficient action on Weyl
coordinates is \(k\mapsto S_\mu(\bar k)\), with the determinant
power included in \(S_\mu\); here \(\bar k=(k^{-1})^{\mathsf T}\)
on the definite unitary group. Right translation acts in the
conjugate-linear first variable, so the compact automorphic
constituent has type \(\sigma_{\rm alg}^{\vee}\simeq S_\mu\).
Its Harish--Chandra entries are
\(\mu_q+(n-1-2q)/2\), \(0\le q<n\); at the conjugate embedding
their multiset is negated. This fixes the sign of the raw jumps
in Section~\ref{sec:coefficient-hodge-tate-intervals}. One may choose an irreducible automorphic
constituent containing a component of the eigenvector:
the space is compact modulo rational points, and the
outside-level eigenvalues and the specified finite type
are preserved by taking components. By the compact
coefficient realization in Section~\ref{sec:main-trace}
this is the same marked finite-level Hecke system.

Apply the base change theorem of Labesse
\cite[Corollaire~5.3]{LabesseCM} in the form stated in
\cite[Theorem~2.2]{GuerberoffUnitary}. The field \(F_0\)
has degree at least two, and \(E/F_0\) is unramified at
finite places. The definite groups used here have the
standard positive Hermitian matrix. At a nonsplit
finite place choose a unit \(u\) of norm \(-1\), using
the unit norm surjectivity of
Section~\ref{sec:splitting-level-characters}. The
vectors \(e_{2j-1}+u e_{2j}\), \(1\le j\le\lfloor n/2\rfloor\),
span a totally isotropic subspace of maximal dimension.
Thus the group is quasi-split there. At a split place it
is \(\mathrm{GL}_n\).
The real groups are compact, so their representations
are discrete series and Labesse's condition \((*)\) holds.

The rank-\(n\) transfer is an isobaric sum of discrete
conjugate-self-dual representations over \(E\).
It agrees with the local base change at every split
finite place and every inert place where the representation
is spherical. Its infinitesimal character is the base change
of the compact weight. By M{\oe}glin--Waldspurger
\cite[theorem of the introduction, pp.~605--606]{MWResidual}, each block of rank \(ab\) is a
length-\(b\) Speh representation from a unitary cuspidal
\(\sigma\) of rank \(a\), with exponents
\(u_j=(b-1)/2-j\), \(0\le j<b\).
Conjugate self-duality and uniqueness of the cuspidal
support give \(\sigma^c\simeq\sigma^\vee\).
In both complex coordinates at infinity, the
infinitesimal weights of the full base change lie in
\((n-1)/2+\mathbb Z\) and are pairwise distinct.
Subtracting \(u_j\) shows that the weights of \(\sigma\)
are regular and lie in \((n-b)/2+\mathbb Z\).

Use the unitary Hecke character \(\upsilon\) of
Section~\ref{sec:splitting-level-characters}. It is unramified at
every finite place, satisfies \(\upsilon^c=\upsilon^{-1}\), and has
infinity type \(z/|z|\) at the chosen CM embeddings. Set
\[
 \psi=\begin{cases}
  1,&n-a-b+1\text{ even},\\
  \upsilon,&n-a-b+1\text{ odd}.
 \end{cases}
\]
Then \(\sigma\otimes\psi\)
is regular algebraic and conjugate self-dual, since
its infinitesimal exponents lie in \((a-1)/2+\mathbb Z\).

For its polarizing character on \(F_0\) use \(1\) if
\(a\) is even and the quadratic character of \(E/F_0\)
if \(a\) is odd. Its pullback by the norm is trivial,
and its sign at each real place is \((-1)^a\).
Hence the hypotheses of Barnet-Lamb--Gee--Geraghty--Taylor
\cite[Theorem~2.1.1]{BLGGT} apply for every coefficient
prime \(\ell\), including \(2\).

For each \(j\) the character
\[
 \alpha_j=\psi^{-1}|\cdot|^{(a-n)/2+u_j}
\]
is algebraic. Write \(d_j=a-n+b-1-2j\) and
\(e_\psi=0\) for \(\psi=1\), \(e_\psi=1\) for \(\psi=\upsilon\).
Then \(d_j\equiv e_\psi\pmod 2\). On the chosen CM type
the infinity character of \(\alpha_j\) is
\[
 z^{(d_j-e_\psi)/2}\bar z^{(d_j+e_\psi)/2};
\]
the exponents are exchanged at the conjugate embedding. Let \(\rho_{\ell,\iota}\) be the direct sum over all blocks and \(j\)
of
\[
           r_{\ell,\iota}(\sigma\otimes\psi)
                         \otimes r_{\ell,\iota}(\alpha_j).
\]
Here \(r_{\ell,\iota}(\alpha_j)\) is the class field
avatar in the same geometric Frobenius convention.
The twists total \((1-a)/2+(a-n)/2+u_j=(1-n)/2+u_j\).
Thus this direct sum, on the chosen split coordinate,
has the local Langlands normalization of the base
change twisted by \(|\det|^{(1-n)/2}\). This is
the direct sum computation in the proof of
\cite[Theorem~2.3]{GuerberoffUnitary}, using the
cuspidal attachments for every \(\ell\). At a nonsplit
spherical place \(w\nmid\ell\), Labesse likewise identifies
the unramified base change. The factors \(\psi_w\) and \(\psi_w^{-1}\)
cancel in each summand.
The resulting Weil--Deligne parameter is unramified with zero
monodromy, so the actual representation is unramified there.

At an unramified split place \(w\) let \(\lambda_i\)
be the normalized Satake parameters. With Haar volume
one for the maximal compact and right translation by
the positive diagonal coset with \(j\) uniformizers,
the eigenvalue is
\(t_{w,j}=q^{j(n-j)/2}e_j(\lambda_1,\ldots,\lambda_n)\).
Indeed, in \cite[Ch.~V, (2.7) and \S3]{MacdonaldHall},
the Hall--Littlewood polynomial for \((1^j)\) is \(e_j\).
The spherical transform of the indicated coset is
\[
 q^{-\binom{j}{2}} e_j\bigl(q^{(n-1)/2}\lambda_1,\ldots,
 q^{(n-1)/2}\lambda_n\bigr)
 = q^{j(n-j)/2}e_j(\lambda_1,\ldots,\lambda_n).
\]
\begin{proposition}[Spherical Frobenius polynomial]\label{prop:marked-frobenius-polynomial}
For an unramified split place away from \(\ell\) and the finite
excluded set of the attached system, the characteristic polynomial
of geometric Frobenius, in the chosen split coordinate, is
\begin{equation}\label{eq:actual-spherical-galois}
\begin{aligned}
 \det(XI_n-\rho_{\ell,\iota}(\operatorname{Frob}_w^{\rm geom}))
 &=\sum_{j=0}^n(-1)^j q^{\binom j2}t_{w,j}X^{n-j}\\
 &=\prod_{i=1}^n(X-q^{(n-1)/2}\lambda_i).
\end{aligned}
\end{equation}
\end{proposition}
All coefficients on the left are computed at \(w\); the inverse
Satake tuple belongs to \(\bar w\). Each parity-corrected cuspidal factor gives a regular compatible
system by \cite[\S5.1, final paragraph]{BLGGT}. After a finite
extension of its coefficient field, Lemma~5.3.1(3) of that paper
gives an integral model at every coefficient place. The compatible
systems of the polarized characters \(\alpha_j\) are regular because
they have rank one. For fixed \(\ell\)
take the compositum of the finitely many local coefficient fields.
The tensor products and their direct sum then have a stable lattice
over its valuation ring. Section~\ref{sec:critical-hecke-systems}
also proves the local field-of-definition assertion directly for
every continuous representation of a profinite group.
Thus the coefficients
in the \(\ell\)-adic embedding are integral and the
polynomial annihilates the actual Frobenius operator.
These claims hold at every such split place outside
a finite set including the coefficient and level places.

For fixed \(\ell\), take the union of the finite excluded sets for
the original-level systems in Section~\ref{sec:triangle-unit-input}
before choosing the depth and auxiliary primes. At the level raised
at those primes, Section~\ref{sec:integral-raised-traces} takes the
corresponding finite union for its systems before applying Chebotarev
there. An existing semisimple attachment
specified by convergence to the same Frobenius
polynomials has the same trace by continuity on
the dense selected Frobenius classes. Independence
of irreducible characters as in
Section~\ref{sec:main-trace} identifies the two
semisimple representations. In particular
\eqref{eq:actual-spherical-galois} applies to the
same systems used in the residual comparison.
It supplies the spherical part of
Section~\ref{sec:triangle-unit-input}.

\subsection{Inertial parameters of the finite types}
\label{sec:inertial-labels}

\sectionopening{In this subsection, we read the inertia eigenvalues of the attachment
in Section~\ref{sec:cofinite-spherical-galois} from the original
finite types. These local data verify the spectral conditions for the
length estimates of Section~\ref{sec:main-row-budgets}.}

For a split place of residue characteristic different
from \(\ell\), the attachment of
Section~\ref{sec:cofinite-spherical-galois} has the full
Frobenius-semisimplified Weil--Deligne comparison in the
chosen coordinate. Labesse supplies local base
change at split places, and \cite[Theorem~2.1.1(2)]{BLGGT}
gives the comparison for the cuspidal blocks, including the monodromy
comparison of Caraiani \cite{CaraianiMonodromy}. For a Speh block the local
parameter of its Langlands quotient is the sum of the
shifted parameters of the cuspidal datum.

For a cuspidal block of rank \(a\ge2\), the parity-corrected
representation \(\sigma\otimes\psi\) is cohomological by
\cite[Lemme~3.14, p.~114]{ClozelMotifs}, since it is regular algebraic and all
the infinite places of the CM field are complex. It is conjugate self-dual, so
\cite[Theorem~1.2]{CaraianiMonodromy} gives tempered local
components. The character \(\psi\) is unitary, and for \(a=1\)
the datum is itself a unitary character. Thus each \(\sigma_w\)
is tempered. Ordering the factors
\(\sigma_w|\det|^{u_j}\) by decreasing \(u_j\) gives the
standard module. Its Langlands quotient has parameter
\(\bigoplus_j\operatorname{rec}(\sigma_w)|\cdot|^{u_j}\),
with the monodromy of each summand.
Products of unitary representations of general linear
groups are irreducible under normalized parabolic
induction by Bernstein's theorem \cite[Theorem~2.5(i)]{TadicUnitary},
so the local sum across
the discrete blocks is the same parameter. The algebraic
twists in the direct sum cancel the parity corrections
at this very place. This proves the required comparison
on the same attachment. Frobenius semisimplification preserves
the Weil--Deligne inertia action and the monodromy operator.
When the latter vanishes, the inertia action on the original
\(\ell\)-adic representation at \(w\nmid\ell\) equals its
finite Weil--Deligne inertia action.

We describe the level-zero local calculation for the
finite type of that attachment. Let \(k=\mathbb F_q\)
be the residue field, \(K_w=\mathrm{GL}_n(\mathcal O_w)\),
and \(K_{w,1}\) its principal kernel. For an irreducible
factor of the squarefree type polynomial of degree \(a\), the
finite type is the genuine cuspidal character
\(\tau_{\theta}=(-1)^{a-1}R_T^{\theta}\) of \(\mathrm{GL}_a(k)\),
where \(T(k)=\mathbb F_{q^a}^{\times}\) and \(\theta\) is indexed by a root
as in Section~\ref{sec:marked-inertia-characters}. Its Frobenius
orbit has size \(a\), since the root has degree \(a\) and the
character parametrization commutes with Frobenius. This is the
primitivity hypothesis in \cite[\S2.4]{EmertonGeeHerzig}. Full
multiplicative order is required only at the separately chosen
primitive type polynomials. The corresponding depth-zero supercuspidal has on
inertia the \(a\) Frobenius conjugates of this character,
with zero monodromy
\cite[Proposition~2.4.1(i)]{EmertonGeeHerzig}.
This is a characteristic-zero statement.

For the full parameter, the \(K_{w,1}\)-invariants of a
parabolic induction are the finite Harish--Chandra
induction of the inducing \(K_{w,1}\)-invariants \cite[Proposition~6.18]{ShottonBM}.
Indeed the maximal compact and the parabolic give
Iwasawa decomposition, and reducing the intersection
with the parabolic gives the finite one. Invariants
are exact in characteristic zero by compact averaging.
For a supercuspidal inducing factor, its nonzero principal-kernel
invariants are exactly the finite cuspidal representation of its
depth-zero type, by the Cartan calculation in
Section~\ref{sec:raised-tame-frobenius}. Finite cuspidal support
then determines the multiset of these blocks \cite[\S6.3]{ShottonBM}.
Applying this to the supercuspidal support shows
that the squarefree type polynomial gives one depth-zero factor
for each distinct irreducible factor. If the upper type
also has a determinant-character block of size \(t\),
it gives \(t\) rank-one factors on that tame line.
There is no nontrivial segment on a line occurring once.

On a repeated line, twist the common tame character
out of its block. An essentially square-integrable segment of length
\(a>1\) on the resulting rank-one unramified line is an unramified
twist of Steinberg. Its invariants under the principal kernel of \(\mathrm{GL}_a(\mathcal O_w)\) are finite Steinberg.
Indeed, for \(H_a=\mathrm{GL}_a(k)\) and its upper Borel \(B_a\),
compact averaging and the parabolic quotient defining Steinberg give
\[
 \operatorname{St}_{H_a}=
 \mathbb C[H_a/B_a]\big/
 \sum_{B_a\subsetneq P\subseteq H_a}\mathbb C[H_a/P].
\]
Here \(P\) runs over the standard parabolics, with each summand
pulled back along the flag projection. For \(a>1\) the summand
\(P=H_a\) contains all constant functions, the only \(H_a\)-invariants
in the numerator. Exactness gives \(\operatorname{St}_{H_a}^{H_a}=0\).
By Frobenius
reciprocity the finite Harish--Chandra induction from
such segments cannot contain the trivial representation
of the repeated block.

At a chosen old place \(w\in S_M\), let \(r_0\) and \(t_0\) be
the ranks of the two blocks. The upper parahoric type on the first
block is the prescribed finite type \(\tau_w\) twisted by
\(\omega_w^{-j}\circ\det\); it is trivial on the entire
complementary group \(\mathrm{GL}_{t_0}(k_w)\).
The level and its type projector give the same assertion on every
upper eigensystem at the original or raised level. Thus finite
Frobenius reciprocity gives
\[
 \operatorname{Hom}_{\mathrm{GL}_{r_0+t_0}(k_w)}\!\left(
  \operatorname{Ind}_{P(k_w)}^{\mathrm{GL}_{r_0+t_0}(k_w)}
    ((\tau_w\otimes(\omega_w^{-j}\circ\det))\boxtimes\mathbf 1),
  \pi_w^{K_{w,1}}\right)\ne0 ,
\]
where \(P\) stabilizes the first block. If \(r_0=r\), the original
type has no root of order dividing \(q_2\), so none of its rescaled
roots equals \(1\). If \(r_0=1\), the original polynomial is
\(X-1\), and the rescaled line is \(\omega_w^{-j}\ne1\), since
\(\operatorname{ord}(\omega_w)=q_2>m\ge j\ge1\)
(Section~\ref{sec:marked-level-characters}). Thus the two blocks
have disjoint cuspidal supports in both cases. At an auxiliary
place in the ramification support the two determinant characters
are also distinct. To pass back to \(\mathrm{GL}_n(k)\), group the segments by
their distinct supercuspidal inertial lines and use the corresponding
parabolic \(P\). The given representation is a subquotient of the
induction from the segment representations. Exactness of
\(K_{w,1}\)-invariants embeds each of its finite constituents in
the resulting finite induction, by semisimplicity. Apply finite
parabolic Mackey theory to the Hom space from the prescribed type,
itself induced from the same grouping of the finite cuspidal
parameters. In a double coset other than \(P(k)\), a block of
positive rank moves between two different groups of parameters.
The corresponding Jacquet modules would have to have a common
irreducible constituent on that block. Each of its cuspidal factors
would occur in the supports of both groups, which are disjoint
by the cuspidal factorization in \cite[\S8, Theorem~14]{Green}.
Only the identity double coset remains. It requires the determinant
character on its own block, which the preceding reciprocity
calculation excludes if that block has a segment of length greater
than one. Thus its monodromy is zero.
The same proof applies to a pair of distinct tame
determinant characters on two blocks. In particular
at a split auxiliary prime with marked ramification
the normalized characters are \(\vartheta_{\ell}^{-1}\)
on the original rank block and \(1\) on the added block.
For an inertia element \(g\) the type is annihilated by
\((X-\vartheta_{\ell}^{-1}(g))(X-1)\).
For \(w\nmid\ell\) zero monodromy identifies actual Galois inertia
with this finite inertia of the Weil--Deligne parameter.
At \(w\mid\ell\) the corresponding polynomial acts on the
potentially crystalline periods, as proved below.

\subsubsection{The inertia characters}
\label{sec:marked-inertia-characters}

\sectionopening{In this subsection, we compute the inertia characters of the finite type on the generator used in the trace comparison of Section~\ref{sec:main-trace}.}

To specify the action of the generator, fix the faithful
multiplicative character \(\jmath:\bar k^\times\to
\mathbb C^\times\) from the parameter convention.
If \(\jmath(\xi)=\exp(2\pi i b/(q^a-1))\), the Green
character of the degree-\(a\) field is
\(\jmath|_{\mathbb F_{q^a}^\times}^{\,b}\).
For each \(a\), let \(F_a/E_w\) be unramified of degree \(a\).
On inertia set
\[
 \omega_a(s)=\overline{\operatorname{Art}_{F_a}^{-1}(s^{\rm ab})}
                      \in\mathbb F_{q^a}^{\times},
\]
using geometric reciprocity and abelianization in \(W_{F_a}\).
For \(a\mid D\) the norm relation gives
\(\omega_a=\omega_D^{(q^D-1)/(q^a-1)}\).
Take \(D\) divisible by all degrees in the finitely many
systems at this place. The tame quotient is procyclic, and
\(\omega_D\) maps it onto \(\mathbb F_{q^D}^{\times}\).
Choose one tame generator \(s\) with
\(\jmath(\omega_D(s))=\exp(2\pi i/(q^D-1))\).
For every such system the Green character on \(s\) then equals
\(\jmath(\omega_a(s))^b=\jmath(\xi)\).

Its
Frobenius conjugates are the \(q\)-th powers.
On the lower main summand, the character \(\theta\) of
Section~\ref{sec:main-trace} has smooth inertia character
\(\omega_w^{-j}\) at each chosen old place. On an upper system this
factor is already present on the first parahoric block, and the upper
normalizing avatar \(\alpha_{\rm nor}\) has trivial smooth inertia
there. Thus the finite parameter receives the factor only once. The absolute
norm factor is unramified. Tensoring by this character
multiplies each root of the type polynomial by the corresponding
rank-one root, since pullback of a character from
\(k^\times\) uses the norm with exponent
\((q^a-1)/(q-1)\). For the rank-one main summand the
underlying representation is trivial, so the same
normalization gives precisely that rank-one root.
The auxiliary twist is unramified at the original primes.

At a distinguished place \(w\mid p_\nu\) away from the coefficient
prime \(\ell\), let \(q=p_\nu\) be the residue cardinality
and let \(C_w(X)\) be the normalized parameter of a main
summand of rank \(n\). The preceding local comparison gives finite inertia
and reads the eigenvalues of the specified tame generator
as \(\iota\jmath(\xi)\) on the roots of \(C_w\).
In rank \(r\), the original parameters are monic squarefree of
degree \(r\), with nonzero roots and with no root among the
\(q_2\)-th roots of unity.

In rank one the original parameter
is \(X-1\). Normalization
scales each root at lift index \(j\) by the corresponding
local unit of order dividing \(q_2\). At a marked primitive type polynomial that unit is a power of the inverse parameter of the
character of order \(q_2\); in rank one it is its \(j\)-th
power. Here \(1\le j\le m\) and \(q_2^2\mid q-1\).
In rank \(r\), a normalized root equal to one would make
the inverse multiplier a forbidden original root. In rank
one the multiplier is nontrivial since \(1\le j\le m<q_2\).
Thus every normalized root is nonzero and different from one.

A root of \(C_w\) has degree \(h\le n\) over the residue
field and order dividing \(q^h-1\). It follows that the
inertia eigenvalues at the tame generator have orders
dividing \(q^{n!}-1\). All the characters of inertia in the
preceding decomposition factor through \(\omega_{n!}\), by the norm
relation for \(h\mid n!\). This also holds for the normalizing
character, which factors through \(\omega_1\). Thus every inertia
element has the same image as some power of the chosen generator.
The finite inertia representation is semisimple, and every element
of its image is killed by the prime-to-\(q\) exponent \(q^{n!}-1\).

For any eigenvalue \(\alpha\ne1\) of order dividing \(q^h-1\),
the identity \(\sum_{a=0}^{q^h-2}\alpha^a=0\) gives
\[
            v_\ell(\alpha-1)\le v_\ell(q^h-1):
\]
subtract the geometric sum at \(1\) and divide
by \(\alpha-1\), with integral quotient.
Since \(q^h-1\) divides the order of
\(\mathrm{GL}_{rt}(\mathbb F_q)\), multiplying the
eigenvalue differences proves the determinant bound
\(n v_\ell(A_{\rm aut})\).
At the conjugate place use the inverse conjugate of
the marked element. In the polarization trace relation
the cyclotomic factor is trivial on this inertia.

Applying
it to every power of the marked element gives equal power
traces at the two parameters. Newton's identities give equal
characteristic polynomials and hence the same estimate.
In this way the determinant bounds concern the specified
tame generator at each chosen place and its inverse
conjugate. Choosing one distinguished place on a rational prime
different from \(\ell\) supplies the common reference
element in the bound.

\subsubsection{The matrix span at the coefficient place}
\label{sec:marked-inertia-matrix-span}

\sectionopening{In this subsection, we use the inertia characters of Section~\ref{sec:marked-inertia-characters} to obtain the matrix span for the trace comparison.}

For the full matrix span, take a primitive type polynomial at a distinguished
place above that prime. Its original root generates
\(\mathbb F_{q^r}^\times\). Multiplication by any element of
order dividing \(q_2\) preserves this property: the exponent
of the multiplier in a generator of this group is a multiple
of \((q^r-1)/q_2\). Every prime dividing \(q^r-1\)
divides this quotient, since \(q_2^2\mid q-1\).
Thus the new exponent remains prime to \(q^r-1\).
The normalized roots form the \(q\)-Frobenius orbit
of a generator \(\alpha_0\).

This orbit stays distinct after every \(\ell\)-power.
Indeed \(r\) is a positive power of \(3\) with \(r\ge3\).
Put \(Q'=q^{r/3}\). The factor
\((q^r-1)/(q^{r/3}-1)=Q'^2+Q'+1\) is congruent
to \(3\bmod 9\), since \(9\mid q-1\), and exceeds \(3\).
It has at least two distinct prime divisors.
It cannot divide a power of \(\ell\), so no
\(\alpha_0^{\ell^a}\) belongs to \(\mathbb F_{q^{r/3}}\).
Every proper subfield over \(\mathbb F_q\) lies in that
field. Under the faithful character map into the
coefficient field the orbit consequently has pairwise
unit differences: a root of unity reduces to \(1\)
only when its order is an \(\ell\)-power, by the
separability of roots of order prime to \(\ell\).
The same argument applies if the tame generator raises
all eigenvalues to an exponent prime to their orders.

At such a place, the orbit is the full spectrum of the
inertia generator. To see this from the annihilating polynomial,
one eigenvalue occurs, all its \(q\)-powers occur by tame
Frobenius conjugation, and there are \(r\) eigenvalues counted
with multiplicity. Raising the generator to the exponent
\((q^r-1)/(q-1)\) gives a scalar whose root-of-unity order
is \(q-1\), since every normalized root is a Frobenius
conjugate of a generator.

For the rank-one main pair, its own normalized root
already gives a scalar with order \(q_2/\gcd(q_2,j)\).
Let \(\xi\) be the resulting scalar and \(n_{\rm up}\) the rank of the upper
group. For \(a\ge0\) and \(1\le h\le4n_{\rm up}+2\), the difference
\(\xi^{h\ell^a}-1\) is a unit. Otherwise the order of \(\xi\)
would divide \(h\ell^{a+b}\) for some \(b\), and thus
\(q_2\mid jh\ell^{a+b}\) in either case.
Take \(p_*\in\{2,5\}\) different from \(\ell\). Its \(s\)-th
power divides \(q_2=(q_0d)^{s+6}\). The main rank is \(n=r\) or \(1\), while
\(n_{\rm up}=r+t\) or \(2z\le2r\), respectively. Thus for large \(x\),
\[
 jh\le (4n_{\rm up}+2)m\le(4rt+2)m=O(x^{21/2})
      <x^{11}\le m^{22}=2^s\le p_*^s .
\]
This contradicts \(p_*^s\mid jh\). In particular \(\xi^2-1\) is a
unit. The scalar comes from the original tame inertia.

For the lift numbered \(j\) and a real place \(\tau\), the
two conjugate jumps at index \(u\) are
\((t-1)/2\pm(\lambda_u(\tau)+w_j(\tau))\) at rank \(r\),
and \(z-1\pm c_\tau\) at rank one, by
\eqref{eq:separated-hodge-tate-intervals}
and \eqref{eq:hodge-tate-crystalline-defect}.
Their sums are \(t-1\) and \(2z-2\), respectively. Thus each
pair contains at most one negative jump.

\smallskip
\noindent\textit{At the coefficient place.}
Use \cite[Theorems~1.1 and~3.1]{BLGGTLocalII} for each regular algebraic
conjugate-self-dual cuspidal block of rank at least two after its
parity correction. For every coefficient prime \(\ell\), including \(2\), and every
\(w\mid\ell\), it identifies the semisimplified Weil representations
and bounds the Galois monodromy partitions by the automorphic
partitions on each inertial orbit.
Zero automorphic monodromy means all partitions
are minimal. Hence the Galois monodromy is zero
and the Frobenius-semisimplified parameters agree.

This applies to the marked split type since the
local calculation gives zero monodromy on the sum
of the shifted blocks, and hence on each of them.
For a rank-one algebraic Hecke character with \(\ell\)-adic avatar
\(\delta\), put \(F=E_w\) and choose a uniformizer \(\varpi\).
With geometric reciprocity the definition of the avatar on units is
\[
 \delta(\operatorname{Art}_F(u))=\varepsilon_w(u)
    \prod_{\tau:F\hookrightarrow\overline{\mathbf Q}_\ell}
          \tau(u)^{b_\tau}\qquad (u\in\mathcal O_F^\times),
\]
where \(\varepsilon_w\) is the smooth local units character in the
coefficient field and the integers \(b_\tau\) are the exponents of
the algebraic factor. Extend \(\varepsilon_w\) by
\(\varepsilon_w(\varpi)=1\) and use reciprocity to view it as a
finite Galois character. The Lubin--Tate character \(\chi_\varpi\)
restricts to the identity on units and sends \(\operatorname{Art}_F(\varpi)\)
to \(1\). Hence
\[
 \delta=\delta_{\rm ur}\,\varepsilon_w
            \prod_\tau(\tau\circ\chi_\varpi)^{b_\tau},
 \qquad \delta_{\rm ur}|_{I_F}=1 .
\]
The unramified factor is crystalline of weight zero. Each
\(\tau\circ\chi_\varpi\) is crystalline of weight \(-1\) at \(\tau\)
and zero at the other embeddings
\cite[Example~6.2.6(1),(3), pp.~1095--1096]{KedlayaPottharstXiao}.
Thus the jump at \(\tau\) is \(-b_\tau\). Over the field cut out by
\(\varepsilon_w\), let \(e\) be a basis of the finite-character
factor. Its period \(1\otimes e\) has inertia character
\(\varepsilon_w\). The other factors are crystalline over \(F\),
so inertia acts trivially on their period spaces after base change.
Hence the linear inertia on the periods of \(\delta\) is
\(\varepsilon_w\). For \(F=\mathbf Q_\ell\)
and \(\varpi=\ell\), \(\chi_\varpi\) is the cyclotomic character.
Thus
these attachments are potentially crystalline at
the marked coefficient places, with the specified
tame inertial types.

Suppose \(w\mid\ell\) and neither \(w\) nor \(\bar w\) belongs to the
original level support. The original level contains the stabilizer of
the standard unimodular Hermitian lattice there. This stabilizer also
fixes the raised vector since the auxiliary twist and level changes are
supported away from \(\ell\) (Sections~\ref{sec:first-auxiliary}
and~\ref{sec:integral-raised-traces}). This stabilizer is
hyperspecial. Indeed, over the quadratic \'etale algebra of local
integers the integral unitary group becomes \(\mathrm{GL}_n\).
Projection to one factor determines the other by inverse adjoint.
Smoothness and connected reductive geometric fibres descend, also
in residue characteristic two. Labesse's local base change
\(\Pi_w\) is spherical. Put \(K_m=\mathrm{GL}_m(\mathcal O_w)\).
By the description of the Speh factors in
Section~\ref{sec:cofinite-spherical-galois}, \(\Pi_w\) is a
subquotient of the normalized parabolic induction of all
\(\sigma_w|\det|^{u_j}\), over all blocks and \(j\).
Taking \(K_n\)-invariants is exact by compact averaging.
The Iwasawa decomposition identifies the invariants of the induction
with \(\bigotimes_{\rm blocks}\bigotimes_{j=0}^{b-1}
\sigma_w^{K_a}\): restriction to \(K_n\) identifies an invariant
function with its value at \(1\), and the modulus and the
norm twists are trivial on the integral Levi. Since
\(\Pi_w^{K_n}\ne0\), every \(\sigma_w^{K_a}\ne0\).
The unramified parity character preserves these fixed vectors.

Theorem~2.1.1(4) of \cite{BLGGT} now gives crystalline cuspidal
attachments. The smooth local character of \(\alpha_j\) is trivial
on \(\mathcal O_w^\times\), so the rank-one calculation above also gives
crystallinity of its avatar over \(E_w\). Globally,
for \(d_j=a-n+2u_j\) one has \(\alpha_j^c\alpha_j=|\cdot|_E^{d_j}\). Hence
\(\delta_{E/F_0}|\cdot|_{F_0}^{d_j}\) is a polarizing character
with sign \(-1\) at every real place. Here \(\delta_{E/F_0}\) is the
quadratic character. The same theorem in rank one gives a crystalline
attachment of \(\alpha_j\), which agrees
with its class field avatar by equality of their Frobenius values
off a finite set.
Thus the original direct sum is crystalline over \(E_w\),
including for \(\ell=2\). At a coefficient place the
geometric Frobenius in the local comparison acts on the
Weil--Deligne parameter. Its twist on the \(j\)-th summand is
\(|\cdot|^{(1-n)/2+u_j}\), since the two parity characters cancel.
At every \(w\mid\ell\), each additive auxiliary character \(\chi_q\)
of Section~\ref{sec:first-auxiliary} vanishes on \(G_{E_w}\).
Thus the selected character \(\vartheta=\prod_q\zeta_q^{\chi_q}\)
of Section~\ref{sec:joint-twist} satisfies
\(\vartheta^h|_{G_{E_w}}=1\) for every integer \(h\).
All its powers preserve these original local representations
and their Hodge--Tate numbers.

At a marked coefficient prime \(\ell=p_i\) the
local field is \(\mathbb Q_\ell\).
Each period eigenvalue for a degree-\(a\) parameter
has order dividing \(\ell^a-1\), with \(a\le r\).
Write \(B_w(s)\) for the linear action of inertia on the potentially
crystalline periods. Polarization identifies the action at the
conjugate place by
\[
 B_{\bar w}(c_Es c_E^{-1})\sim (B_w(s)^{-1})^{\mathsf T} .
\]
The Tate power in the polarization has trivial linear period inertia.
Consequently \(c_Es^{-1}c_E^{-1}\) at \(\bar w\) gives the same
eigenvalues as \(s\) at \(w\).
Thus the common exponent
\[
              e_r=\mathop{\mathrm{lcm}}_{1\le a\le r}
                                    (\ell^a-1)
\]
kills inertia on these periods. Put \(m_r=\operatorname{lcm}(1,\ldots,r)\).
Since \(\ell=p_i>r\), one has \(\ell\nmid m_r e_r\).
The unramified extension of degree \(m_r\) contains \(\mu_{e_r}\),
since \(e_r\mid\ell^{m_r}-1\). Adjoining an \(e_r\)-th root of a
uniformizer then gives a totally ramified extension of degree \(e_r\).
The composite has degree prime to \(\ell\).

The finite action of wild inertia is already
trivial. The tame inertia of the extension maps into
the \(e_r\)-th powers of the original tame quotient.
For a de Rham representation the Weil--Deligne
representation is obtained from its potentially
semistable periods. Its restriction here has trivial
inertia and zero monodromy, so the representation is
crystalline over this extension. The same extension
works for the finitely many types under consideration,
including the degree-one normalizing characters.

For a fixed inertia element the eigenvalues
are common to all systems with this type,
and each belongs to an unramified coefficient
extension of degree at most \(r\). The product
of their monic minimal polynomials gives a
common integral annihilator of degree at most
\((r+t)r\). The extra tame degree-one characters
have the same property. These equations concern
the potentially crystalline period actions.
They pass to subspaces and sums of the period
modules with these types. This supplies the
inertial polynomials for the local class of upper
lattices in Section~\ref{sec:relative-crystalline-colength}.

\smallskip
\noindent\textit{The paired jumps.}
The raw rank-\(n\) attachment satisfies
\(R^c\simeq R^\vee\chi_{\rm cyc}^{\,1-n}\):
in each Speh string \(j\) pairs with \(b-1-j\),
and \(\alpha_j^c\alpha_{b-1-j}=|\cdot|^{a-n}\).
Combine this with the polarization of the
rank-\(a\) cuspidal attachment. At the given embedding let \(v\)
be an infinitesimal exponent of the cuspidal datum \(\sigma\), and
let \(b_\psi\) be the infinity exponent of the parity character
there. It is \(0\) for \(\psi=1\) and \(\pm\tfrac12\) for
\(\psi=\upsilon\). By \cite[Theorem~2.1.1(3)]{BLGGT} and the
rank-one computation above, the two algebraic factors
\(r_{\ell,\iota}(\sigma\otimes\psi)\) and
\(r_{\ell,\iota}(\alpha_j)\) have respective integral jumps
\[
 \frac{a-1}{2}-(v+b_\psi),\qquad
 -\left(\frac{a-n}{2}+u_j-b_\psi\right).
\]
Their sum is \((n-1)/2-(v+u_j)\). The parentheses run through
the infinitesimal exponents of the rank-\(n\) base
change.

In the two conjugate embeddings the raw
jumps match \(u\) with \(n-1-u\).
The normalizing character and its conjugate have
product \(\chi_{\rm cyc}^{n-t_0}\) in the rank-\(n\)
attachment of a descent with rank difference \(t_0\).
Thus the normalized jumps pair as \(u,t_0-1-u\).
The main summand keeps this pairing after subtracting
the extra character string, which is invariant
under the same involution. Hence at most one
jump per pair is negative. The rank-one chart has
the same property, with jumps \(z-1\pm c_w\).

\subsection{Local length bounds for a main summand}
\label{sec:main-row-budgets}

\sectionopening{In this subsection, we use the inertial eigenvalues of
Section~\ref{sec:inertial-labels} and the stable coefficient lattices
to bound the lengths needed in Section~\ref{sec:terminal-duality}. The
estimates are normalized by the chosen valuation at \(\ell\).}

Fix the coefficient place \(\kappa=(\ell,\iota)\) and the
original main summand of rank \(n\le r\). We describe the
precise data on the summand that suffice for the previous
count. Work over a finite \(\ell\)-adic coefficient field,
enlarged to contain the marked eigenvalues and the images
of the designated embeddings of the local fields.
The representation is unramified outside the places above
\(\ell p_0p_1\), is de Rham at the places above \(\ell\),
and has trace relation
\[
 \operatorname{tr}\rho(g^c)
    =\chi_{\rm cyc}(g)^{-d_{\rm pol}}\operatorname{tr}\rho(g^{-1}),
 \qquad 1\le d_{\rm pol}+1\le t,\quad t=5r .
\]
Assume the marked tame type gives a cyclic Frobenius orbit of
\(n\) distinct inertia eigenvalues whose pairwise differences
are units at a distinguished place prime to \(\ell\).

There the norm is \(p_\nu\) for \(\nu\in\{0,1\}\).
Assume also a scalar inertia element \(s\) away from \(\ell\)
whose scalar \(\xi\) has \(\xi^2-1\) a unit. At the original
places above \(p_0p_1\) away from \(\ell\) there is a bound
on the exponent of the original inertia image prime to the
residue characteristic. At each such place a specified
inertial element has determinant of \(\rho(g)-I\) of
valuation at most \(n u_\ell\), where
\[
 A_{\rm aut}=\prod_{w\ {\rm marked}}
                      |\mathrm{GL}_{rt}(k_w)|,\qquad
 u_\ell=v_\ell(A_{\rm aut}).
\]
Here \(w\) runs through the primes of \(E\) dividing \(\pi_M\):
for each \(i=0,1\) there is one choice above each of the
\(f=[F_0:\mathbf Q]\) places over \(p_i\). Thus this product has \(2f\)
factors. In the ramification estimates both \(w\) and \(\bar w\)
occur, giving at most \(4f\) local terms.
At the common reference \(g_0\) and its inverse conjugate
require the same determinant bounds. These are local
hypotheses on the original summands.

Take a stable lattice, for example the span of the orbit of
a coefficient lattice, which is finitely generated because the
image is compact and the orbit is bounded. The integral
spectral idempotents of the tame generator split it
into rank-one summands, by Lagrange interpolation with unit
denominators. Frobenius permutes those lines with unit
multipliers in integral bases. The idempotents and the
powers of Frobenius give all the matrix units over the
valuation ring.

For \(g_1\) the \(n\)-th power of this
arithmetic Frobenius, \(\rho(g_1)=\alpha I\) and
\(\chi_{\rm cyc}(g_1)=p_\nu^n\).
The trace relation and the full matrix span show that
\[
 \rho(g)=\alpha_g I\quad\Longrightarrow\quad
 \rho((g^c)^{-1})=\chi_{\rm cyc}(g)^{d_{\rm pol}}\alpha_g I .
\]
Indeed for every \(x\), apply
\(\operatorname{tr}\rho((u^c)^{-1})
     =\chi_{\rm cyc}(u)^{d_{\rm pol}}\operatorname{tr}\rho(u)\)
to \(u=gx^{-1}\), then use the formula at \(x^{-1}\).
Pairing the difference of the claimed matrices with
all \(\rho(x^c)\) gives trace zero. The trace pairing
on the full matrix algebra is nondegenerate.
At \(s\), the cyclotomic value is one by inertiality
away from \(\ell\), giving the two evaluations in
Section~\ref{sec:terminal-duality}.

For \(V=T/\varpi^aT\), an equivariant map
\(V\to(V^*)^c\) is determined by its value on the
first coordinate vector, whose orbit spans \(V\).
The scalars of \(g_1\) on source and target are
\(\alpha\) and \(\alpha p_\nu^{n(d_{\rm pol}+1)}\), respectively.
Hence the evaluation lies in the torsion killed by
\(1-p_\nu^{n(d_{\rm pol}+1)}\). For \(0\ne u\in\mathcal O\),
the Cartier dual satisfies
\[
 V^*[u]=\operatorname{Hom}(V/uV,\mu_{\ell^N}),\qquad
 \operatorname{length}_{\mathcal O}V^*[u]
 =\operatorname{length}_{\mathcal O}(V/uV)
 =n\min\{a,\operatorname{ord}_{\mathcal O}(u)\}.
\]
Indeed \(V/uV\) has exponent dividing \(\ell^N\), so the dual
has the same cardinality. Division by
\(\operatorname{ord}_{\mathcal O}(\ell)\) gives a bound of \(nv_\ell(u)\). For \(1\le n(d_{\rm pol}+1)\le rt\),
\(p_\nu^{n(d_{\rm pol}+1)}-1\) divides
\(|\mathrm{GL}_{rt}(\mathbb F_{p_\nu})|\).
This bounds the normalized global term by \(n u_\ell\).

At an original place away from \(\ell\), write \(b_v\)
for the given exponent of the inertia image.
On cocycles modulo \(\varpi^a\), the affine action on \(V\)
shows that every inertia element raised to \(b_v\) acts
by translation. Thus its order divides \(b_v\ell^j\)
for some common \(j\), prime to the residue characteristic.
The affine action kills wild inertia. Evaluation at a tame
generator has image of length at most \(\operatorname{length} V\).
On its kernel the cocycle vanishes on inertia, and its
Frobenius value is inertia-invariant and determines the
cocycle. It therefore lies in the kernel of
\(\rho(g)-I\) on \(V\) for the chosen inertia element.
By Smith normal form the excess normalized length is
at most \(v_\ell\det(\rho(g)-I)\le n u_\ell\).
Summing over \((S_M\cup\bar S_M)\setminus\{v:v\mid\ell\}\)
therefore costs at most \(4fn u_\ell\) in excess of the
baseline local lengths.

At \(v\mid\ell\), impose the full annihilator of the integral
cocycles whose rational classes lie in \(H^1_f\).
For the de Rham representation \(W\) over the coefficient field
\(K\), put \(d_v=\dim_K(D_{\rm dR}(W)/\mathrm{Fil}^0)\), summed
over all embeddings of \(E_v\) into \(K\).
Bloch--Kato's formula \cite[Corollary~3.8.4]{BK} gives
\[
 \dim_K H^1_f(E_v,W)=d_v+\dim_K H^0(E_v,W),\qquad
 \dim_K B^1(E_v,W)=n-\dim_K H^0(E_v,W).
\]
Thus the preimage of \(H^1_f\) in the rational cocycles has
dimension \(n+d_v\). To see the
lattice assertion, finitely many coordinate evaluations
embed the rational cocycle space in a finite product of
coefficient fields. The integral submodule is then finite
free.

Each rational cocycle can be cleared into it by
compactness of its image. The quotient of the finite-support
evaluation module by the annihilator is a submodule of
the dual of this lattice, free of rank at most the same rank.
Allowed values modulo \(\varpi^a\) define homomorphisms
from that quotient to \(\mathcal O/\varpi^a\), so the
local length is at most \(a\) times the rank.
Thus the sum over the places above \(\ell\) satisfies
the required crystalline bound if the total number of
negative de Rham jumps is at most \(fn\), as follows
from a bound of \(n\) at each complex conjugate pair of
embeddings.

Adding the global term, the original-place excess and
the two first-prime determinant contributions give a normalized
bound of at most
\[
                  (4f+3)n u_\ell\le(4f+3)r u_\ell.
\]
This bound uses the original lattice and all its original local data. For a finite family of such summands a
common torsion cutoff is \(M=(4f+3)r u_\ell+2\).
After putting the covectors into one finite coefficient field,
an unramified enlargement increases the residue cardinality
without increasing the ramification index. It can therefore
meet the residue-field requirement in the length descent
for all the covectors at once.

The extended local equations still annihilate lattice-valued
crystalline cocycles of an allowed twist, at the places
above \(\ell\). There the twist is trivial. To verify the
claim after a finite coefficient extension
\(\mathcal O\subseteq\mathcal O'\), apply an
\(\mathcal O\)-linear functional \(\mathcal O'\to\mathcal O\)
to the values of a cocycle. Applying its rational extension
to the crystalline period-ring equation shows that the
result satisfies the original local condition. Evaluating
a finite-support relation commutes with the functional,
and these functionals separate the elements of the finite free
module \(\mathcal O'\). This proves the required inclusion
of crystalline cocycles in the module tested by the
extended equations. Framing at the scalar inertia element
is preserved because the twist is unramified at its place.

\subsection{The order of the simultaneous choices}
\label{sec:simultaneous-choice-order}

\sectionopening{In this subsection, we specify which choices in
Sections~\ref{sec:auxiliary-descent} and \ref{sec:selmer-relations}
are made before the torsion order grows. This allows the finite Selmer
family and the norm systems of Section~\ref{sec:joint-twist} to use
one specialization.}

\begin{proposition}[One auxiliary twist for the Selmer and norm tests]\label{prop:joint-norm-selmer-twist}
Fix \(m\ge1\), \(0<\eta<1\), the original Galois lattices
of Section~\ref{sec:main-row-budgets}, and finitely many integral
norm systems as in Section~\ref{sec:joint-twist}. Use one inertial
reference \(g_0\) for the determinant bounds of the lattices. For each
norm system require a nonzero augmentation and, if its exponent list
is nonempty, \(\vartheta(g_0)\ne1\). For the signed systems these
conditions are verified in Sections~\ref{sec:critical-signed-systems}
and~\ref{sec:critical-common-specialization}.
One can choose a common bound \(\ell^H\) for the torsion orders before
the auxiliary level \(\ell^N\) and the data \(J,(\chi_w),(P_i)\) at that level. There is then
one tuple \((\zeta_w)_{w\in J}\) with
\[
 \zeta_w^{\ell^H}=1,\qquad \psi=\prod_{w\in J}\zeta_w^{\chi_w},\qquad
 v(P_i((\zeta_w^j-1)_w))\le\beta_i+\eta
                  \quad(\text{all }i,\ 1\le j\le m).
\]
Here \(0<\eta<1\), and the bounds \(\beta_i\) are independent of \(N\).
Each \(\psi^j\) is ramified on \(J\cup\bar J\). For a Selmer test
of rank \(n_i\), let \(O_0\) be the coefficient DVR of the original
lattices \(L_i\). For every finite extension with ring of integers
\(O\supseteq O_0\) containing the chosen \(\zeta_w\), put \(T_{i,j}=(L_i\otimes_{O_0}O)\otimes\psi^j\) and
\(K=\operatorname{Frac}(O)\). Let \(\mathcal S_{i,j}\) consist of the
continuous cocycles with coefficients in \(T_{i,j}\otimes_O(K/O)\)
which vanish at the scalar inertia element \(s_i\) of the summand
and on inertia outside the places above \(\ell p_0p_1\) and
\(J\cup\bar J\). At each \(v\mid\ell\) impose all finite-support
relations annihilating the integral cocycles of \(T_{i,j}\) whose rational
classes lie in \(H^1_f(E_v,T_{i,j}\otimes_O K)\).
With \(v_O\) the uniformizer valuation, \(v_\ell(\ell)=1\), and
\(\gamma_w\) a tame generator, one has
\[
 \frac{\operatorname{length}_O\mathcal S_{i,j}}{v_O(\ell)}
       \le (4f+3)n_i u_\ell+\eta,\qquad
 2\sum_{w\in J}v_\ell\bigl(\psi^j(\gamma_w)-1\bigr)\le\eta
       \qquad(1\le j\le m).
\]
\end{proposition}

\begin{proof}

Use the auxiliary-prime construction of Section~\ref{sec:auxiliary-descent}.
In choosing the cutoffs below, adjoin zero to each finite list before taking its maximum.
After the finite families and the torsion cutoff \(M\) for the
Selmer groups are fixed, there is a bound on \(|J|\) that works
for every sufficiently large \(N\). For these \(J\) the congruence
Selmer lengths at zero satisfy the bounds after the first
place has been released as in Section~\ref{sec:selmer-relations}.
Write \(\beta_i^{\rm Sel}=(4f+3)n_i u_\ell\) for the
bound after releasing the distinguished pair, and choose
\(M>\max_i\beta_i^{\rm Sel}+1\) as above. Independently,
for each norm system with character \(\vartheta_j\)
choose an integer \(M'_j>\beta_j^{\rm norm}+1\), using
its augmentation and first Euler-factor bound.

In the descent require the first Frobenius in
\(\mathcal W\), the intersection at \(g_0\) of
\[
 \begin{split}
 \rho_i(g)&\equiv\rho_i(g_0)\pmod{\ell^M},\\
 \rho_i((g^c)^{-1})&\equiv
                \rho_i((g_0^c)^{-1})\pmod{\ell^M},\\
 \vartheta_j(g)&\equiv\vartheta_j(g_0)\pmod{\ell^{M'_j}},
 \end{split}
\]
over all original main data and signed norm systems.
This is an open neighborhood by continuity. At
\(q_{w_0}\equiv1\bmod\ell^N\), \(N\ge\max_j M'_j\),
the last conditions preserve each first norm bound.
The \(M'_j\) are independent of the Selmer depth \(M\).
All these conditions refer to the original main summands.
The later trace systems at the raised level retain their
marked type and contain the twisted main systems. Write
\(\beta_i\) for the combined list of the Selmer and norm
bounds.

Take \(s_0\ge1\) bounding \(|J|\), the degrees of the
shifted Frobenius products in the Selmer tests, and
\(2|\mathcal E|(|J|-1)\) for each norm system. For a prescribed
number \(m\) of powers and \(0<\eta<1\), choose a positive rational
\(a_0\) with \(s_0a_0\le\eta/2\). Apply Lemma~\ref{lem:common-torsion-specialization} with \(s_0,m,a_0\), tolerance
\(\eta/2\), and the list \(\beta_i+1\). This fixes \(H\)
before the primes or their polynomials. Choose \(N\ge H\)
with \(N>M\), \(N\ge\max_j M'_j\) and
\(Na_0>\max_j(\beta_j^{\rm norm}+s_0a_0)\).
Enlarge it for the auxiliary-prime and scalar estimates.
Then choose \(J\),
the characters, and all the polynomials. Each test has a
point of depth at least \(a_0\) where its valuation is at most
\(\beta_i+s_0a_0\). One tuple \((\zeta_w)_w\) now suffices
for all tests and all powers \(1\le j\le m\).

In particular
\[
 \psi=\prod_{w\in J}\zeta_w^{\chi_w},\qquad
 v(P_i((\zeta_w^j-1)_w))\le\beta_i+\eta
                    \quad (1\le j\le m).
\]
Over a coefficient DVR containing the one used to choose the slopes,
Lemma~\ref{lem:sharp-selmer} bounds the specialized normalized length
by the valuation of the same minor. Since \(\beta_i^{\rm Sel}+\eta<M\),
Section~\ref{sec:selmer-polynomials} gives the bound with divisible
coefficients.

For an arbitrary \(O\) in the statement, take the ring of integers
\(R\) of its compositum with the field used for the slopes. A finite
\(R\)-linear relation annihilating integral crystalline cocycles also
annihilates every scalar extension of an integral crystalline cocycle
over \(O\), since its period primitive extends. In an \(O\)-basis
of \(R\), each coefficient relation over \(O\) therefore annihilates
these cocycles. Conversely, each \(O\)-relation extends to an
\(R\)-relation by coefficient projection, as in
Section~\ref{sec:main-row-budgets}. The twist values lie in \(O\), so
the global cocycle equations, the inertia conditions and the
normalization at the scalar element also hold coefficientwise.
Consequently
\[
 \mathcal S_{i,j}(R)=\mathcal S_{i,j}(O)\otimes_O R .
\]
The ramification index multiplies both the length and the valuation
of \(\ell\), giving the asserted normalized bound over \(O\).
The norm tests are the values of \(\psi^j\) on their systems. Each \(v(\zeta_w-1)\le a_0/m\).
If \(\zeta_w\) has order \(\ell^h\) and \(j=\ell^u j'\) with
\(\ell\nmid j'\), then
\[
 \frac{j}{\varphi(\ell^h)}\le a_0<1
 \quad\Longrightarrow\quad u<h,\qquad
 v(\zeta_w^j-1)=\frac{\ell^u}{\varphi(\ell^h)}\le a_0 .
\]
Thus \(\psi^j\) is ramified at each \(w\in J\). At \(\bar w\) the
values on the marked generators have the same valuation, by
anticyclotomicity and invariance under prime-to-\(\ell\) powers. Hence
\[
 \sum_{w\in J\cup\bar J}v\bigl(\psi^j(\gamma_w)-1\bigr)
                         \le 2|J|a_0\le\eta .\qedhere
\]
\end{proof}

\section{Crystalline bounds and auxiliary prime selection}
\label{sec:crystalline-auxiliary-selection}

\sectionopening{In this section, we bound the relative cocycle lengths for the lattices of
Section~\ref{sec:galois-types-and-traces} and select auxiliary primes
through paired Kummer evaluations. These choices enter the trace determinant
in Section~\ref{sec:trace-determinant-specialization}.}

\subsection{Crystalline colength for the relative cocycles}
\label{sec:relative-crystalline-colength}

\sectionopening{In this subsection, we bound the local indices in the relative cocycle
modules from the original potentially crystalline lattices and their
Tate duals. Appendices~\ref{sec:tame-cup-appendix}
and~\ref{sec:crystalline-colength-appendix} give the local bounds used
in Section~\ref{sec:main-row-budgets}.}

Let \(O=\mathcal O\) be the common coefficient DVR.
For a main or character lattice \(L\), write
\(L^\dagger=\operatorname{Hom}_O(L,O)(1)\).
Fix a descent pair of ranks \((r',r'+t')\), its finite type,
its upper weight, and its lift number \(j\). In the rank-one case
this fixes \(z\) and the character of weights \(-c_\tau\) in
\eqref{eq:hodge-tate-crystalline-defect}. Vary the upper Hecke
system \(x\) within this family. At each \(v\mid\ell\), take
\(\mathcal Q_v\) to be the class of potentially crystalline lattices
whose jump support is contained in the upper jump support at each
embedding and that satisfy the local conditions below. It contains
the restrictions of \(L\) and all these upper lattices \(U_x\).
Their far Hodge--Tate intervals at an embedding over \(\tau\)
have the common starting magnitude \(S_j(\tau)\) of
Section~\ref{sec:coefficient-hodge-tate-intervals}. The verification below
shows that the class is closed under taking lattices that embed
equivariantly into finite direct sums of its members.
The class is fixed before the cocycles are chosen. The estimates in
Section~\ref{sec:coefficient-local-defects} are uniform in the
descent pair and the upper Hecke system.

Write \(Z_f(A)\) for the integral cocycles of a local
lattice \(A\) that become coboundaries over \(B_{\max}\).
This agrees with the usual crystalline condition:
\(\varphi(B_{\max})\subseteq B_{\rm cris}\subseteq B_{\max}\)
\cite[\S13, before Theorem~13.1]{BergerPadic}. Applying \(\varphi\otimes1\)
to a \(B_{\max}\)-primitive gives a \(B_{\rm cris}\)-primitive
for the same cocycle, and the opposite inclusion uses the
ring inclusion.

Define the cup annihilator of \(\mathcal Q_v\) in
\(Z_f(L^\dagger)\) using all members \(Y\in\mathcal Q_v\),
all depths \(\nu\), and all \(O\)-linear forms
\(Y\otimes L^\dagger\to O(1)\) equivariant modulo
\(\ell^\nu\). For each form compose with any
\(\mathbf Z_\ell\)-linear functional \(O\to\mathbf Z_\ell\).
The test is that the cup with each \(Z_f(Y)\), reduced
at \(a=\ell^\nu\), vanish in \(H^2(E_v,\mu_a)\).
By Kummer and Hilbert~90 this is the \(a\)-torsion
subgroup \(\operatorname{Br}(E_v)[a]\).
Let \(\mathcal A_v\subseteq Z_f(L^\dagger)\) be this annihilator
and put \(\Delta_v(L)=\operatorname{length}_O(Z_f(L^\dagger)/\mathcal A_v)\).
We use this \(O\)-length in \eqref{eq:relative-crystalline-colength};
its normalization is \(\Delta_v(L)/\operatorname{ord}_O(\ell)\).
Write \(J_{\rm pair}=\operatorname{Hom}_O(Y\otimes_O L^\dagger,O(1))\) and
\(a=\ell^\nu\). Since \(Y\otimes_O L^\dagger\) is finite free,
every equivariant pairing modulo \(a\) lifts as an \(O\)-linear form \(q\in J_{\rm pair}\).
Then \(z_q(g)=(gq-q)/a\in J_{\rm pair}\) has crystalline primitive \(q/a\).
Replacing \(q\) by \(q+ab\) adds \((g-1)b\) to \(z_q(g)\).
The map \((j,c)\mapsto(j+cb,c)\) identifies the two extensions and carries
the corresponding evaluation \(aj+c(q+ab)\) to \(a(j+cb)+cq\).

\smallskip
\indent\textit{The common integral presentation.}
A relative cocycle \(z:G_E\to L/aL\) obeys all the
\(O\)-linear relations among \(d(g)=(u_x(g)-1)_x\).
Let \(W\) be the finite product of the matrix lattices
of the \(u_x\), acted on by left multiplication, and
let \(U\subset W\) be generated by the \(d(g)\).
The map \(d(g)\mapsto z(g)\) defines \(U\to L/aL\).
It is equivariant since
\[
                  h\,d(g)=d(hg)-d(h).
\]
For \(\nu=0\) the quotient is zero. For \(\nu>0\), Smith normal
form gives an integer \(b_1\) with \(a^{b_1}W\cap U\subseteq aU\).
The map extends by zero on \(a^{b_1}W\) to \(Y=U+a^{b_1}W\).
Both summands are stable, so the extended map is equivariant.
The matrix columns embed \(Y\) equivariantly into copies of the
upper lattices. Moreover \(a^{b_1}W\subseteq Y\subseteq W\), so
\(Y[1/\ell]=W[1/\ell]\) as local representations. Thus \(Y\)
belongs to \(\mathcal Q_v\), including at the dyadic places.
In \(Y[1/\ell]\) the identity tuple \(I=(1)_x\) satisfies
\(d(g)=gI-I\). Consequently \(d\in Z_f(Y)\). The original
relative cocycle at \(v\) is the image of a crystalline
cocycle in this same class under an equivariant map
\(t:Y\to L/aL\).

\smallskip
\indent\textit{Finite Cartier duality.}
Write \(A_\nu,A_\nu^\dagger\) for the reductions of
\(Z_f(L),Z_f(L^\dagger)\) at \(v\), and \(C_\nu\subseteq
A_\nu^\dagger\) for the reduction of the cup annihilator.
The trace against a generator of the inverse different
of \(\operatorname{Frac}(O)/\mathbf Q_\ell\) gives a
perfect \(\mathbf Z_\ell\)-pairing between \(L,L^\dagger\)
with values in \(\mathbf Z_\ell(1)\). Its reduction gives
Cartier duality between \(L/aL\) and \(L^\dagger/aL^\dagger\).
Write bars for the images of cocycles in cohomology.

The image of any relative cocycle as above annihilates
\(\bar C_\nu\). Lift \(t\) to an \(O\)-linear map \(q:Y\to L\)
and use the form \((y,\lambda)\mapsto\lambda(qy)\).
This is one of the allowed finite pairings by equivariance
of \(t\). Cup functoriality gives the claimed orthogonality
in the Brauer group, hence in \(H^2(E_v,\mu_a)\) by the
Kummer sequence and Hilbert 90. The same reasoning with
the reduction of \(L\) itself applies to \(A_\nu\).

The two finite conditions \(\bar A_\nu,\bar A_\nu^\dagger\)
are exact annihilators. For the cardinality calculation let
\(V=L[1/\ell]\), \(h_0=\dim_{\mathbf Q_\ell}H^0(E_v,V)\),
\(d_f=\dim_{\mathbf Q_\ell}H^1_f(E_v,V)\), and let \(Q_L\)
be the torsion of \(H^1(E_v,L)\).
The preimage \(H^1_f(E_v,L)\) of the rational finite condition
is saturated in \(H^1(E_v,L)\) and contains \(Q_L\). Thus
\(\bar A_\nu\simeq H^1_f(E_v,L)/aH^1_f(E_v,L)\). Multiplication
by \(a\) also gives the exact sequence
\[
 0\longrightarrow H^0(E_v,L)/aH^0(E_v,L)
 \longrightarrow H^0(E_v,L/aL)
 \longrightarrow Q_L[a]\longrightarrow0 .
\]
Since \(|Q_L/aQ_L|=|Q_L[a]|\), we obtain
\[
 |\bar A_\nu|=\ell^{\nu d_f}|Q_L[a]|,\qquad
 |H^0(E_v,L/aL)|=\ell^{\nu h_0}|Q_L[a]|.
\]
Use the same identities on the dual. The Bloch--Kato
dimension formula and complementary de Rham filtrations
give
\[
 d_f+d_f^\dagger-h_0-h_0^\dagger
       =[E_v:\mathbf Q_\ell]\operatorname{rank}_{\mathbf Z_\ell}L.
\]
Rational orthogonality gives integral orthogonality by
the injection
\[
 H^2(E_v,\mathbf Z_\ell(1))\longrightarrow
                              H^2(E_v,\mathbf Q_\ell(1)).
\]
The cardinality identities and the local Euler characteristic give
\[
 \bar A_\nu\subseteq(\bar A_\nu^\dagger)^\perp,\qquad
 |\bar A_\nu|\,|\bar A_\nu^\dagger|=|H^1(E_v,L/aL)|.
\]
The inclusion is an equality by finite local Tate duality
\cite[Proposition~3.8 and Corollary~3.8.4]{BK}
\cite[Ch.~I, Corollary~2.3 and Theorem~2.8]{MilneADT}.

If \(S_\nu\) denotes the local image of the relative
cocycles, coboundaries modulo \(a\) lift to integral
coboundaries. The kernel of passage to cohomology on
\(S_\nu\) is therefore contained in \(A_\nu\), and
\[
 \operatorname{length}_O\bigl(S_\nu/(S_\nu\cap A_\nu)\bigr)
 \le \operatorname{length}_O(\bar C_\nu^\perp/\bar A_\nu)
 = \operatorname{length}_O(\bar A_\nu^\dagger/\bar C_\nu)
 \le \Delta_v(L).
\]
For a finite \(O\)-module \(D\) and
\(f_O=[O/\mathfrak m_O:\mathbf F_\ell]\), one has
\(\log_\ell |D|=f_O\operatorname{length}_O D\).
Thus the equality of orders from finite duality gives the equality of
\(O\)-lengths. The last quotient is an image of the defining defect
quotient.

Write \(S_{\nu,v}\) for this local image. For a finitely supported
family \(F_g\in\operatorname{End}_O(L)\), put
\(R_F(z)=\sum_{g\in G_{E_v}}F_g z(g)\), using reduction modulo
\(a\) for cocycles valued in \(L/aL\). The integral crystalline
relations define
\[
 B_{\nu,v}=S_{\nu,v}\cap
      \bigcap_{F:\,R_F(Z_f(L))=0}\ker(R_F\bmod a).
\]
Reduction gives \(S_{\nu,v}\cap A_\nu\subseteq B_{\nu,v}\),
so \(\operatorname{length}_O(S_{\nu,v}/B_{\nu,v})\le\Delta_v(L)\). On the global module \(S_\nu^{\rm glob}\) of
relative cocycles, restriction induces an injection
\[
 S_\nu^{\rm glob}\Big/\bigcap_{v\mid\ell}
            \operatorname{res}_v^{-1}(B_{\nu,v})
 \ \hookrightarrow\,
       \bigoplus_{v\mid\ell} S_{\nu,v}/B_{\nu,v}.
\]

\begin{lemma}[Crystalline colength over the coefficient prime]\label{lem:relative-crystalline-sum}
If \(c_{\rm crys}(L,\nu)\) denotes the global colength for the
crystalline relations at the places above \(\ell\), then
\begin{equation}\label{eq:relative-crystalline-colength}
                   c_{\rm crys}(L,\nu)\le\sum_{v\mid\ell}\Delta_v(L).
\end{equation}
\end{lemma}

\smallskip
\indent\textit{Summing the marked defects.}
On the marked descent pair the upper lattice for its
own parameter is \(T\oplus\bigoplus_{0\le e<t'}O(-e)\), with
\(r'=\operatorname{rank}_O T\ge1\) and \(t'\le t\).
At a coefficient embedding the jumps of this direct
sum are the multiset sum of the original main jumps
and \(0,\ldots,t'-1\). In the Tate dual the jumps \(u\)
are replaced by \(-u-1\) and the inertia operator is
the transpose of the inverse period operator.
Take the coefficient fraction field to be a finite Galois
extension of \(\mathbf Q_\ell\) containing the matrix entries,
the local type eigenvalues, and all conjugates of the marked
embedded completions. Such a field exists by taking the normal
closure of their finite compositum.
For a coefficient embedding extended by
\(g\in G_{\mathbf Q_\ell}\), read the jumps at the
embedding \(g^{-1}e_v\) of \(E\), where \(e_v\) is the
chosen local embedding, transported to the complex side
by the fixed comparison. This choice depends only on
the coefficient embedding, because \(g^{-1}e_v(E)\)
lies in the coefficient field. The upper class uses
the full original upper list at this embedding.

Off \(M\) the local class requires crystallinity over \(E_v\).
For \(v\mid\ell\mid M\) it requires potential crystallinity and,
for every \(s\in I_v\), the two equations on the linear period action
\[
 B_Y(s)^{e_r}=1,\qquad q_{v,s}\bigl(B_Y(s)\bigr)=0 .
\]
Here \(e_r=\operatorname{lcm}_{1\le a\le r}(\ell^a-1)\), and
\(q_{v,s}\in\mathbf Z_\ell[X]\) is the common monic polynomial
of degree at most \((r+t)r\) for the upper type constructed in
Section~\ref{sec:marked-inertia-matrix-span}. An
equivariant inclusion into a sum of these lattices
at each embedding gives a jump multiset contained, with multiplicity,
in that of the ambient direct sum. Its jump support therefore lies in the
prescribed union, and the inertia operators satisfy the same polynomials. Indeed one may read
the crystalline periods after a common finite
crystallizing extension, using the exact crystalline
period functor there. In particular the direct
summands of the upper lattice for its own parameter belong
to that same class.

\subsubsection{Hodge--Tate intervals at the coefficient places}\label{sec:coefficient-hodge-tate-intervals}

\sectionopening{In this subsection, we determine the intervals for the marked lattices used in Appendix~\ref{sec:crystalline-colength-appendix}.}

Write \(h=r^8\), \(G=xb/x_1\), \(Q_*=kt\), \(W_*=4t\), and
\(\eta=h^2+1\). For the fixed lift \(1\le j\le m\) put
\[
 w_j(\tau)=\kappa_\tau+j\Delta+h,\qquad
 \delta_j=j\Delta+h-2t,\qquad S_j(\tau)=\kappa_\tau+\delta_j .
\]
Let \(\varepsilon_\sigma\) be \(1\) if \(\sigma\) restricts to the
chosen embedding of \(K\), and \(-1\) otherwise, and let \(\tau\)
be its infinite place. Write \(J_\sigma\) for the multiset of
main jumps. For the rank-\(r\) marked pair, \(t'=t\) and
\[
 J_\sigma=\left\{\frac{t-1}{2}-\varepsilon_\sigma
                 \bigl(\lambda_q(\tau)+w_j(\tau)\bigr)
                   :0\le q<r\right\}.
 \tag{H1}\label{eq:separated-hodge-tate-intervals}
\]
Indeed, if \(n=r+t\), the upper highest-weight entry \(\mu_q\)
gives the doubled parameter \(P_q=2\mu_q+n-1-2q\).

The raw jump is \((n-1-\varepsilon_\sigma P_q)/2\).
The normalizing character subtracts \(r-r_-\) on the chosen CM
type and \(r_-\) on its conjugate, where \(r_-\) counts the
negative lower signs. Thus the normalized formula replaces
\(n-1,P_q\) by \(t-1,P_q-2r_-+r\). By the parameter
correspondence of the marked descent pair, the latter shifted
entries consist of \(2(\lambda_q+w_j)\) and \(t-1-2a\) for
\(0\le a<t\). In the second block, the ordered parameter entry indexed by \(a\)
contributes \(a\) on the chosen CM type and \(t-1-a\) on its
conjugate. Reindex the conjugate list by \(a\mapsto t-1-a\).
The fixed global summand \(O(-a)\) has jump \(a\) at every embedding,
and its Tate dual \(O(a+1)\) has jump \(-a-1\).
Equivalently one gets \eqref{eq:separated-hodge-tate-intervals} directly by lowering the original
rank-\(r\) jumps by \((r-t)/2+\varepsilon_\sigma w_j\).

For a rank-one marked pair the parameter \(z\) and its character
of weight \(-c_\tau\) satisfy
\[
 m<z\le r,\qquad w_j+r-t\le c_\tau\le w_j,\qquad
 t'=2z-1,\qquad J_\sigma=\{z-1-\varepsilon_\sigma c_\tau\}.
 \tag{H2}\label{eq:hodge-tate-crystalline-defect}
\]
The last equality is the jump of the character obtained by
normalizing the trivial rank-one system. In both cases
\(\varepsilon_{\bar\sigma}=-\varepsilon_\sigma\), with \(\tau\)
unchanged. Corresponding main jumps sum to \(t'-1\), so their
total negative count over the two embeddings is at most \(r'\).

For \(q<k-1\), Section~\ref{sec:real-marked-filling} gives
\[
 |\varepsilon_\sigma u+w_j|
 =\left|\varepsilon_\sigma\frac{t-1}{2}-\lambda_q\right|
 \le\frac{t+k-3}{2}<t .
\]
In \eqref{eq:hodge-tate-crystalline-defect} the same bound by \(t\)
follows from \(0\le w_j-c_\tau\le t-r\) and \(z-1<r\).
The remaining \(m\) entries of \eqref{eq:separated-hodge-tate-intervals}
have \(\lambda_{k-2+i}+w_j=(2(j-i)+1)h\), \(1\le i\le m\). Thus
\[
 \frac h2\le h-\frac{t-1}{2}\le |u|
 \le (2m-1)h+\frac{t-1}{2}<2mh\le h^2 .
\]
The jumps with \(|\varepsilon_\sigma u+w_j|<t\) satisfy
\(|u|\ge w_j-t>2h^2\).

At a coefficient embedding \(\gamma\), use \(\sigma\) as above
and put \(\mathcal U_\gamma=\operatorname{supp}(J_\sigma)
 \cup\{0,\ldots,t'-1\}\). For the Tate dual of an individual
summand \(L\), let \(\mathcal U'_{\gamma,L}\) be its actual
jump set. These sets lie in opposite intervals:
\[
\begin{aligned}
 \mathcal U_\gamma&\subset[-\eta,\eta]\ \cup\
        -\varepsilon_\sigma[S_j(\tau),S_j(\tau)+W_*],\\
 \{-u-1:u\in\mathcal U_\gamma\}&\subset[-\eta,\eta]\ \cup\
         \varepsilon_\sigma[S_j(\tau),S_j(\tau)+W_*].
\end{aligned}
\]
The \(1\) in \(\eta\) absorbs the dual shift for low jumps, and
the far-interval half-width \(2t\) absorbs it for high jumps.
For the main summand, every negative member of
\(\mathcal U_\gamma\cup\mathcal U'_{\gamma,L}\) is at most
\(-h/2\). Its Tate dual has at most
\(\lfloor r'm/k\rfloor\) jumps in \([-\eta,\eta]\), counted
with multiplicities: at full rank there are at most \(m\)
tail indices, and at rank one there are none. For an
individual Tate character of jump \(a\), the dual set is
\(\{-a-1\}\subset[-\eta,0]\).

\smallskip
\indent\textit{Residue-field parameters and sparsity.}
Write \(E_v\) for the embedded local field at \(v\mid\ell\),
with residue field \(k_v\), degree \(d_v\), ramification index
\(e_v^{\rm ram}\) and residue degree \(f_v\).
Then \(e_v^{\rm ram}f_v=d_v=[G_{\mathbf Q_\ell}:G_{E_v}]\)
and \(d_v\le[E:\mathbf Q]\le h\), since
\([E:\mathbf Q]\le 2q_1=O(x^{11}\log x)\) and \(h=r^8\ge x^{40}\).
Choose a primitive \((\ell^{f_v}-1)\)-st root \(\zeta_v\)
in the maximal unramified subfield of \(E_v\). A coefficient
embedding \(\gamma\) has parameter \(\gamma(\zeta_v)\).
Call a parameter thick if it occurs at an embedding whose read
infinite place lies in \(T\), where \(\kappa_\tau=b\).

If \(\ell\nmid q_1d\), the completion is unramified and
\(\zeta_v\) generates it. Two embeddings with the same parameter
agree on the completion, hence read the same \(\sigma\).
On the indices occurring as \(\gamma(\zeta_v)\) this determines
both thickness and sign. The full index set is \(k_v^\times\),
identified with its Teichm\"uller lifts. The parameters of coefficient
embeddings form the orbit
\(\{\zeta_v^{\ell^a}:0\le a<f_v\}\), since \(\zeta_v\)
generates the unramified extension of degree \(f_v\).
Witt Frobenius takes
\(i\) to \(i^\ell\), so the level-\(a\) test at \(i\) reads the
index \(\varphi^{-a}i\). An index occurring at no
embedding is thin and has jump sets \(\{0\}\) on the two original
sides after adjoining zero.
Give it the thin centre \(G+\delta_j\), with either sign in
the unramified case and the common sign specified below in the
ramified case.
If \(\ell\nmid q_1d\), then \(\ell>7\), since
\(2\cdot3\cdot5\cdot7\mid q_1\). Every prime dividing \(q_1d\)
divides \(q_0d\), so is at most \(Q_*\) for large \(x\).
If \(\ell\mid q_1\), the polynomial
\(X^2-X+(d+1)/4\) reduces to \(X(X-1)\) modulo \(\ell\),
since \((d+1)/4\equiv2310\bmod4620\).

Thus \(K\) splits at \(\ell\) and all the read embeddings
have the same sign at fixed \(v\). If \(\ell=d\), the local
cyclotomic field is unramified and \(K_d/\mathbf Q_d\) is ramified
quadratic. Each embedding of the maximal unramified subfield
extends to two embeddings of \(E_v\) with opposite CM signs.
Two thick embeddings with opposite signs would give a power of \(d\)
equal to \(-1\bmod q_0\): the action on the cyclotomic
coordinates is a power of Frobenius \(d\), and both
thick coordinates reduce to \(-1\bmod q_0\) after their
places are represented on the chosen CM type.
This is impossible since the residue \(9239\bmod18480\)
has order \(2\) and is neither \(1\) nor \(-1\).
Thus in the ramified cases one can give all parameters the
common sign of the thick embeddings, with any choice if
there are none. At \(\ell=d\), even at a thick residue parameter
the thin embedding contributes only to \([-2G,2G]\), since
\(G+\delta_j+W_*\le2G\).

Suppose \(\ell\le Q_*\) and three thick parameters are
\(\omega,\omega^{\ell^a},\omega^{\ell^{a+b}}\), where
\(1\le a,b\le\lfloor\log_\ell h^3\rfloor\).
Represent them by coefficient embeddings extended to
\(g_0,g_1,g_2\in G_{\mathbf Q_\ell}\).
Put \(q'=q_1/\ell^{v_\ell(q_1)}\). The root
\(e_v(\zeta_{q_1})^{\ell^{v_\ell(q_1)}}\) has order \(q'\)
and is a power of \(\zeta_v\). On these roots, \(g_2g_0^{-1}\)
acts by the power \(\ell^{a+b}\) and \(g_2g_1^{-1}\) by \(\ell^b\).
Let \(\tau_i\) be the place represented by the read embedding
\(\sigma_i=\iota^{-1}g_i^{-1}e_v\), and write
\(\varepsilon_i=\varepsilon_{\sigma_i}\). Representing each place
on the chosen CM type raises its cyclotomic root to
\(\varepsilon_i\). Hence, in \((\mathbb Z/q')^\times\),
\[
 \tau_0\tau_2^{-1}=\varepsilon_0\varepsilon_2\ell^{a+b},
 \qquad
 \tau_1\tau_2^{-1}=\varepsilon_1\varepsilon_2\ell^b.
\] Since
\[
 0<b<a+b\le 2\lfloor\log_\ell h^3\rfloor\le24s<L_0 ,
\]
the sparsity proved in Section~\ref{sec:datum} excludes
this triple. Here \(2\lfloor\log_\ell h^3\rfloor\le48\log_2 r\le24s\)
for large \(x\), since \(r<3x^5\) and \(s\ge11\log_2 x\), while
\(L_0>27s\). At \(\ell=2\) even two thick indices a positive
distance \(i<L_0\) apart are impossible: their signed ratio
would give \(4^i\equiv1\pmod{3L_0}\), where \(4\) has order \(L_0\).

For a parameter take the union of the jump sets over its
coefficient embeddings and adjoin \(0\). When \(\ell>Q_*\)
the resulting intervals are the displayed ones with the
sign and center read on the parameter. When \(\ell\le Q_*\)
the low radius can be enlarged to \(2G\), since for a thin
embedding \(\eta\le G\) and \(\delta_j+W_*\le G\) put both
of its intervals in \([-2G,2G]\). The other intervals still
have the sign and center read on the thick parameters. For
dual sets the signs of the separated intervals are reversed.

\smallskip
\indent\textit{The Kummer coordinate and the scale inequalities.}
Choose a uniformizer \(\pi_v\) of \(E_v\) and compatible roots
\(\underline{\pi_v}\). In Fontaine's ring
\(A_{\inf}=W(\mathcal O_{\mathbf C_\ell^\flat})\) use
\(Z=[\underline{\pi_v}]\), and embed \(W(k_v)[[Z]]\) by
evaluation, which is injective modulo \(\ell\) by the
valuation of the first nonzero term. Write \(\theta\) for
Fontaine's map \cite[Lemma~3.10 and Remark~3.11]{BMSIntegral}. Lift the unit
\(-\ell/\pi_v^{e_v^{\rm ram}}\) to a unit \(A_v\) of
\(W(k_v)[[Z]]\) by the uniformizer expansion. Then
\(Z^{e_v^{\rm ram}}A_v+\ell\) generates \(\ker\theta\):
it lies in that ideal, and its reduction modulo \(\ell\)
has the same valuation as the reduction of the generator
\([\underline{\ell}]-\ell\).

Their quotient is therefore
a unit. If \(e_v^{\rm ram}=1\), choose \(\pi_v=-\ell\)
and \(A_v=1\). The group fixing \(W(k_v)\) pointwise and
fixing \(\pi_v\) is \(G_{E_v}\), since \(E_v=W(k_v)[1/\ell](\pi_v)\).
If \(\underline\epsilon\) is a compatible
system of primitive \(\ell^n\)-th roots of unity, for every
integer \(a\ge0\) some element of \(G_{E_v}\) sends \(Z\)
to \([\underline\epsilon]^aZ\). Indeed
\(X^{\ell^n}-\pi_v\) is Eisenstein over \(E_v\), so the
closed sets imposing this action at level \(n\) are
nonempty and nested. Compactness produces the result.
The residue action of the arithmetic Frobenius is
\(y\mapsto y^{\ell^{f_v}}\).

The size conditions for these intervals are
\[
\begin{gathered}
 Q_*>0,\quad
 99\bigl(Q_*^2+(W_*+1)Q_*+Q_*+W_*+m\bigr)\le h,\\
 99h^3\le G,\qquad 99(Gh^3+G)\le b,\qquad
 2\log(4b)<m,\\
 0\le\delta_j<\eta,\qquad
 99((\eta+W_*)Q_*+\eta+h)\le h^3 .
\end{gathered}
\]
Indeed \(Q_*\le5r^2\), \(W_*=20r\), \(m<r\), \(h=r^8\),
and \(\delta_j\le(2m+1)h\). For the comparisons with \(G,b\)
use \(b\ge x_1^{10^6}\), \(x_1\ge x^{10^6}\),
\(G/b=x/x_1\), and \((\log b)^{100}\le x\).
At a prescribed level prime \(\ell\mid M\), the congruence
\(\ell\equiv1\bmod q_1d\) makes \(E_v=\mathbf Q_\ell\),
so all coefficient embeddings read the same \(\sigma\).
The tame interval threshold holds because \(\ell\ge b^{10}\):
\[
 S_j(\tau)+6(W_*+\eta)+r^2((r+t)r+1)^2+2<\ell .
\]

For a local cup exponent \(q_v\), meaning that
\(\ell^{q_v}Z_f(L^\dagger)\) lies in the cup annihilator,
the normalized defect is at most
\[
 \frac{\Delta_v(L)}{v_{\rm ord}(\ell)}
 \le q_v\,\operatorname{rank}_O Z_f(L^\dagger)
 \le 2q_v [E_v:\mathbf Q_\ell]\operatorname{rank}_O L.
\]
Indeed, put \(K_O=\operatorname{Frac}(O)\) and
\(V=L^\dagger\otimes_O K_O\). The rational cocycles \(Z_f(V)\)
are the inverse image of \(H^1_f(E_v,V)\) under passage to
cohomology. Their subspace of coboundaries has dimension
\(\dim_{K_O}V-\dim_{K_O}H^0(E_v,V)\). The Bloch--Kato
dimension formula \cite[Corollary~3.8.4]{BK} gives
\[
 \dim_{K_O} Z_f(V)
 =\dim_{K_O}V+
   \dim_{K_O}\bigl(D_{\rm dR}(V)/\operatorname{Fil}^0\bigr)
 \le (1+[E_v:\mathbf Q_\ell])\operatorname{rank}_O L .
\]
Finitely many evaluations on \(G_{E_v}\) separate the cocycles in
this finite-dimensional space. They embed \(Z_f(L^\dagger)\) into a
finite direct sum of copies of \(L^\dagger\), so it is finite free
over \(O\). Each rational continuous cocycle has compact image and
a power of \(\ell\) makes it integral. Hence \(Z_f(L^\dagger)\)
has rank \(\dim_{K_O} Z_f(V)\).

The estimates needed at \(v\) are normalized
defects at most
\([E_v:\mathbf Q_\ell]r'F_\ell\) for \(T\) and
\([E_v:\mathbf Q_\ell] F_\ell/t\) for each character,
where
\[
 F_\ell=10^6\frac{m}{k}
     \left(bv_\ell(M)+v_\ell\!\left((2b)!\!
        \prod_{\substack{b-30h_2^3<j\le b+30h_2^3\\j>0}}
                          j^{h_2^3}\right)\right),
 \qquad h_2=r^8 .
\]
\subsubsection{Uniform bounds for the local defects}\label{sec:coefficient-local-defects}

\sectionopening{In this subsection, we apply the bounds of Appendices~\ref{sec:crystalline-colength-appendix} and~\ref{sec:crystalline-lifting-appendix} to the intervals from Section~\ref{sec:coefficient-hodge-tate-intervals}.}

Put
\[
 \lambda_\ell=v_\ell\!\left((2b)!
   \prod_{\substack{b-30h^3<n\le b+30h^3\\ n>0}}n^{h^3}\right),
 \qquad K_\ell=\left\lfloor\frac{2\lambda_\ell}{Q_*}\right\rfloor .
\]
Then \(\ell(\lambda_\ell+1)>2b\), since each multiple of
\(\ell\) up to \(2b\) contributes at least one to the factorial
valuation. If \(\lambda_\ell<h^3\), no integer in
\((b-30h^3,b+30h^3]\) is divisible by \(\ell\). In this case set
\(N_\ell=6(2(\lambda_\ell+1)+\eta+W_*)\). The scale inequalities
give \(\delta_j+N_\ell<30h^3\) and
\[
 \ell>\frac{2b}{h^3+1}>G+\delta_j+N_\ell.
\]
For either center \(S=\kappa_\tau+\delta_j\), no nonzero multiple
of \(\ell\) is within \(N_\ell\) of \(0\) or of either signed
center \(\pm S\). For \(S=G+\delta_j\) all such integers have
absolute value smaller than \(\ell\). For \(S=b+\delta_j\) take
the absolute value in the separated intervals to reduce to the preceding
exclusion near \(b\).

For \(\ell\le Q_*\), the factorial bound also implies
\[
 Q_*(K_\ell+3)>2\lambda_\ell+2>4b/Q_*.
\]
Since \(b/Q_*^2\) grows faster than any power of \(r\), this gives
\(K_\ell\ge 2b/Q_*^2\) for large \(x\). In particular
\(2(b+\delta_j)<h^2 K_\ell\).
For the normalization of the local defect, write \(\rho\) for the
rank of the summand being tested and \(c_*=1\) on the main
summand, \(c_*=t\) on each Tate character. With
\(\mu=\lfloor\rho m/(kc_*)\rfloor\), \(Q_*=kt\), and \(c_*\le t\), we have
\[
 0\le K_\ell\le\frac{2\lambda_\ell}{kt}
               \le\frac{2\lambda_\ell}{kc_*}.
\]
Consequently the crystalline local quantity, after the local degree
is removed, is bounded by
\[
 10^5(\rho K_\ell m+\mu\lambda_\ell)
 \le 3\cdot10^5\frac{\rho m\lambda_\ell}{kc_*}
 \le \rho F_\ell/c_* .
\]
The off-level estimate in
Section~\ref{sec:off-level-coefficient-defect}
gives the first bound, and the two comparisons use
\(K_\ell\le2\lambda_\ell/(kc_*)\) and
\(\mu\le\rho m/(kc_*)\).
At a tame level prime the cup calculation in
Appendix~\ref{sec:tame-cup-appendix} gives
\[
 q_{\rm tame}=3r^2((r+t)r+1)^2+150(h^2+4t+2).
\]
For \(i=0,1\), Proposition~\ref{prop:marked-level-primes} gives
\(p_i\ge b^{10}>\max(2b,b+30h^3)\) at the common cutoff. Thus
\[
 v_{p_i}(M)=1,\qquad \lambda_{p_i}=0,\qquad
 F_{p_i}=10^6\frac{m}{k}b,\qquad k=r+1-m .
\]
For \(v\mid p_i\) we have \(E_v=\mathbf Q_{p_i}\), so
\(\operatorname{rank}_O Z_f(L^\dagger)\le2\rho\).
The inclusion \(p_i^{q_{\rm tame}}Z_f(L^\dagger)\subseteq\mathcal A_v\)
therefore gives
\[
 \frac{\Delta_v(L)}{\operatorname{ord}_O(p_i)}
  \le 2\rho q_{\rm tame}\le\frac{\rho F_{p_i}}{c_*}.
\]
The last inequality follows from \(c_*\le t\) and polynomial growth
of \(kt q_{\rm tame}\) in \(r\), since \(b\) dominates every
fixed power of \(r\).

For the fixed local class \(\mathcal Q_v\), use the same cup test
to define \(\Delta_v\) on the sum of the character lattices. Then
\begin{equation}\label{eq:fixed-character-cup-annihilator}
 \Delta_v\!\left(\bigoplus_{a=0}^{t'-1}O(-a)\right)
     =\sum_{a=0}^{t'-1}\Delta_v(O(-a)).
\end{equation}
Indeed, restriction of a test pairing to each dual summand is again
a test at the same depth, and the cup of a cocycle tuple is the sum
of its component cups. Conversely every test on one summand extends
by zero on the others. Thus the cup annihilator is the direct sum of
the individual annihilators over the original DVR.

Put \(e_O=\operatorname{ord}_O(\ell)\). Summing
\eqref{eq:relative-crystalline-colength} over the summands of the
original descent pair and using \(\sum_{v\mid\ell}[E_v:\mathbf Q_\ell]=2f\)
gives, at every depth \(\nu\),
\[
 \frac{c_{\rm crys}(T,\nu)+\sum_{0\le j<t'}c_{\rm crys}(O(-j),\nu)}
      {r'e_O}
 \le 2f\Bigl(1+\frac{t'}{r't}\Bigr)F_\ell\le 4fF_\ell .
\]
This is the crystalline contribution per unit rank in
\eqref{eq:display-rb1}.

For every finite set \(I\) of coefficient primes, put
\(B=\log b\) and
\(P_h=\prod_{b-30h_2^3<j\le b+30h_2^3,\ j>0}j\).
Factorization of the integers in \(F_\ell\) gives
\[
 \sum_{\ell\in I}4fF_\ell\log\ell
 \le 4\cdot10^6 f\frac{m}{k}
       \bigl(b\log M+\log((2b)!)+h_2^3\log P_h\bigr).
\]
The interval is open on the left and closed on the right, so it
contains at most \(60h_2^3\) positive integers. As \(h_2=r^8\)
and \(r<3x^5\), for fixed \(d,\epsilon\) and sufficiently large \(x\),
\[
 h_2^3\log P_h\le 60h_2^6\log(b+30h_2^3)
                   \le120h_2^6 B\le bB .
\]
Both primes dividing \(M\) exceed \(2b\), which bounds every
prime factor of \((2b)!P_h\). At the other primes the branches
\(\ell\le Q_*\), \(\ell>Q_*,\ \lambda_\ell\ge h_2^3\) and
\(\ell>Q_*,\ \lambda_\ell<h_2^3\) are disjoint. Each
\(\lambda_\ell\) enters the sum once.
Also \(M\le b^{22}\) and \(\log((2b)!)\le 4bB\).
Dividing the right side by \(fxbB^3/(mk)\) gives at
most \(108\cdot10^6 m^2/(xB^2)\), which tends to zero
because \(m^2\le4x\) and \(B\to\infty\).

\subsection{Cyclotomic-kernel evaluations for the auxiliary primes}
\label{sec:triangle-unit-input}

\sectionopening{In this subsection, we refine the finite detection argument of
Section~\ref{sec:odd-cocycle-budget} to choose elements in the
cyclotomic kernel. The normalization of Section~\ref{sec:main-trace}
lets these elements test the representations in the prime selection of
Section~\ref{sec:triangle-selection}.}

The finite set of evaluation elements in Section~\ref{sec:odd-cocycle-budget}
constructed by adjoining \(\mu_{N_c\ell^2}\) works for every
\(\ell\). The bound \(y^{20}\) on its size was used only for
small \(\ell\). To put its points in the cyclotomic kernel,
let \(P\) be that finite set and suppose \(g_0\) has
cyclotomic value generating the image of \(G_E\) topologically.
For \(p\in P\) choose \(q_p\) in the closure of
\(\langle g_0\rangle\) with \(\chi_{\rm cyc}(q_p)=\chi_{\rm cyc}(p)\).
Such a choice exists by continuity and compactness.
Set \(s_p=pq_p^{-1}\), so \(s_p\in\ker\chi_{\rm cyc}\).
The zero set of a continuous cocycle is a closed subgroup.
If it contains \(g_0\) and every \(s_p\), it contains all
\(p=s_pq_p\), so the cocycle is zero. This procedure detects
all unramified-outside-\(\ell\) cocycles in the stated
cyclotomic characters, without a parity condition. The
chosen points are independent of \(e,\nu,\mathcal O\).

Put \(Y_{\rm tr}=r^8=\Delta/2\), so \(N_c+t+3\le Y_{\rm tr}\) for
large \(x\). The image of \(\chi_{\rm cyc}\) on \(G_E\)
is procyclic, since it is a closed subgroup of
\(\mathbb Z_\ell^\times\) for odd \(\ell\), and of
\(1+4\mathbb Z_2\) at \(\ell=2\) since \(i\in E\).
Choose \(\gamma_\ell\in G_E\) whose cyclotomic value
\(\xi_\ell\) generates that image topologically. If
\(w\) is any value in the image, \(\xi_\ell^a-1\)
divides \(w^a-1\), by taking limits of powers of \(\xi_\ell\)
in the closed ideal generated by \(\xi_\ell^a-1\).
For \(\ell\le Y_{\rm tr}^2\) take \(w=p_i^{\rm lev}\) from
arithmetic Frobenius at a distinguished place not above \(\ell\).
For \(0<a<t\), the integer \(w^a-1\) divides \(A_{\rm aut}\)
since it is a factor of the order of the marked general
linear group of rank \(rt\). For \(\ell>Y_{\rm tr}^2\), inertia at
\(\ell\) fixes \(E\subseteq\mathbb Q(\zeta_{N_c})\) and
its cyclotomic reduction fills \(\mathbb F_\ell^\times\).
Choose \(w\) reducing to a generator. Then \(w^a-1\) is
a unit for \(0<a<t\). Thus, with
\[
 h_\ell=\begin{cases}v_\ell(A_{\rm aut}),&\ell\le Y_{\rm tr}^2,\\
                 0,&\ell>Y_{\rm tr}^2,\end{cases}
\]
every \(\xi_\ell^a-1\), \(0<a<t\), divides \(\ell^{h_\ell}\).

For the triangle use the reference \(g_{\rm tr}=\gamma_\ell^{-1}\)
and characters \(\chi_e=\chi_{\rm cyc}^{-e}\). Then
\(\chi_e(g_{\rm tr})=\xi_\ell^e\). Define
\[
 \Delta_e=\prod_{\substack{0\le j<t\\j\ne e}}
              (\xi_\ell^e-\xi_\ell^j),\qquad C=\ell^{Y_{\rm tr}h_\ell}.
\]
For \(0<e<t\) the two scalars \(4\Delta_e\) and
\(4(\xi_\ell^e-1)^2\) divide \(C\) in \(\mathbb Z_\ell\).
Indeed each difference has valuation at most \(h_\ell\). At
\(\ell=2\), \(4\mid \xi_\ell-1\) implies \(v_2(4)\le h_\ell\);
at odd primes \(4\) is a unit. The inequalities
\(t-1+1\le Y_{\rm tr}\) and \(2+1\le Y_{\rm tr}\) prove the claims.

Let \(R\) be the rank-\(n\) source attachment of
Section~\ref{sec:main-trace} before its character normalization.
The twisted main summand is \(T=\vartheta_\ell^{-1}(\theta R)\).
Sections~\ref{sec:marked-inertia-characters}
and~\ref{sec:marked-inertia-matrix-span} supply an off-\(\ell\)
element \(\gamma\) such that \(T(\gamma)=\xi I\),
\(\chi_{\rm cyc}(\gamma)=1\), and
\(\xi^{a\ell^\nu}-1\) is a unit for \(1\le a\le n\).
Here the auxiliary character is unramified at the original inertia used for \(\gamma\). Fix any \(g\in G_E\)
and depth \(\nu\). The eigenvalues of \(T(g)\) are integral,
since the image is compact and preserves a lattice over
its coefficient field. For \(\lambda\) in this multiset,
at most one \(i\in\{0,\ldots,n\}\) satisfies
\(\overline{\xi^{i\ell^\nu}\lambda}=1\), where bars denote
residue classes. Indeed the \(n+1\) powers of
\(\overline{\xi^{\ell^\nu}}\) are distinct. Choose \(i\)
outside all the forbidden indices, and set \(\delta=\gamma^i\).
Then
\[
 \chi_{\rm cyc}(\delta)=1,\qquad
 \det(1-T(\delta^{\ell^\nu}g))
                   =\prod_\lambda(1-\xi^{i\ell^\nu}\lambda)
                         \in\mathcal O^\times .
\]
The unit condition persists on an open neighborhood of
\(\delta^{\ell^\nu}g\) by continuity. This is the determinant
condition when selecting new Frobenius points for the
triangle.

For an original-level system \(x\) with normalized representation
\(N_x\), call \(x\) a weak lift if
\(\det(1-N_x(g))=0\) for every \(g\in G_E\).
At an off-level split spherical place with residue norm
\(q\), let \(N_H=r_0+t\) be the rank of a weak lift and
\(t>0\) the chain length. Write \(H\) for its monic Hecke
polynomial. Suppose the normalized weak-lift representation
has eigenvalue \(1\) at geometric Frobenius \(\phi\), and
the unnormalized representation at \(\phi\) is killed by \(H\)
in the coefficient embedding. If \(R^{\rm nor}=\chi R\), the unit
eigenvalue of \(R^{\rm nor}(\phi)\) gives the root
\[
 X_0=\chi(\phi)^{-1},\qquad |X_0|=q^{r_0/2}
\]
in the complex realization, by the normalization of
Section~\ref{sec:main-trace}.

At this split place the local representation is identified with
the spherical component of the original unitary automorphic
representation. It is therefore unitarizable before the arithmetic
shift. Tadi\'c's spherical unitary classification
\cite[Theorem~3.2]{TadicSpherical} expresses the Satake
roots in strings. In arithmetic normalization a string
of length \(h\) has terms
\[
 a q^{(N_H-1)/2+\theta-(h-1)/2+j},
 \qquad 0\le j<h,\quad |a|=1,\quad -\tfrac12<\theta<\tfrac12 .
\]
This follows by taking the Satake parameters of the
unitary characters of determinant and of the complementary
pairs in the classification, and applying the common
arithmetic shift \((N_H-1)/2\).
In the string containing \(X_0\), subtract that common
shift from the exponents. The exponent of \(X_0\) is
\((1-t)/2\). If \(\beta\) is the bottom of its string,
then \(\beta\le(1-t)/2\) and the top is \(2\theta-\beta\).
The number of steps from \(X_0\) to the top therefore
exceeds \(t-2\). It is an integer and hence at least
\(t-1\). Thus \(X_0q^j\) is a root of \(H\) for each
\(0\le j<t\); these roots are distinct.

Put \(B_t(X)=\prod_{0\le j<t}(X-q^j)\). In the coefficient embedding the exact chain gives
\[
 H(\chi^{-1}X)=B_t(X)U(X),\qquad \chi\in\mathcal O^\times,
 \qquad \deg H=N_H,
\]
where \(\chi\) is the normalizing character at the chosen
\(\phi\). Let \(C(X)\) be its normalized Galois characteristic
polynomial. Assume the coefficientwise comparison
\(C\equiv\chi^{N_H}H(\chi^{-1}X)\) in the residue field,
with the rescaled polynomial integral, and a residual
factorization \(C\equiv S B_t\) with \(S(1)\) a unit.
Division by the monic integral \(B_t\) gives
\[
 \chi^{N_H}U\in\mathcal O[X],\qquad
                    \chi^{N_H}U\equiv S .
\]
Thus \(U(1)\) is a unit and \(U/U(1)\) is an integral
polynomial of value one at \(1\). For finitely many
residual-near weak lifts at the same prime, multiply
these polynomials to obtain a single such polynomial
divisible by their normalized quotients. 

For an original-level system \(x\) with normalized representation
\(N_x\), put \(C_x(g;X)=\det(X-N_x(g))\in\mathcal O[X]\).
The finite set used in the product consists precisely of the systems
satisfying, for every \(g\in G_E\),
\[
 C_x(g;1)=0,\qquad
 C_x(g;X)\equiv C_{x_0}(g;X)\pmod{\mathfrak m_{\mathcal O}},
\]
where \(x_0\) is the distinguished lift and the congruence is
coefficientwise. Section~\ref{sec:cofinite-spherical-galois} gives
spherical annihilation and coefficientwise compatibility for these
systems outside a common finite set of places. Before choosing the
auxiliary primes, take a basis of each original isotypic space
and exclude the finitely many places where any basis vector fails
to have the specified spherical eigenvalues. At every remaining
split place, each spherical operator thus acts by the specified
scalar on the entire original isotypic space, as required in
Section~\ref{sec:top-coefficient-clearing}. Apply the trace
identity of Section~\ref{sec:main-trace} to the positive powers of
\(g\). Newton's identities over \(\operatorname{Frac}(\mathcal O)\)
give
\[
 C_{x_0}(g;X)=\det(X-T(g))
               \prod_{0\le j<t}(X-\chi_{\rm cyc}(g)^{-j}).
\]
Both sides are integral. Reducing this identity at any coefficient
prime gives the residual factorization for every system in the set.
On the chosen neighborhood \(\det(1-T(g))\) is a unit, so the
local argument applies to all of them.

Eligible Frobenius elements of prime norm are dense
in this neighborhood, also after any further finite
exclusion. In an open subset take a coset from a
finite Galois quotient of \(G_E\), and pass to a
normal closure of that extension over \(\mathbb Q\).
A representative in the normal closure fixes \(E\), which
is Galois over \(\mathbb Q\). Apply Chebotarev over \(\mathbb Q\)
to the inverse conjugacy class for arithmetic Frobenius
\cite[Theorem~8.31]{MilneANT}. Choosing the prolongation realizes
the prescribed geometric Frobenius in the original coset. The
resulting rational primes split completely in \(E\), so yield
prime norm and allow distinct primes
of \(F_0\) as required. This proves abundance at
\(\delta^{\ell^\nu}g\) for
Section~\ref{sec:triangle-selection}, on the
stated scalar inertia and distinguished lift data.
The finite family and its off-level comparisons
are fixed before choosing the depth \(\nu\).

\subsection{The fresh Kummer maps}
\label{sec:fresh-kummer-maps}

\sectionopening{In this subsection, we construct the Kummer maps for adding a prime to
the places allowed to ramify. Their local restrictions are the ones
prescribed in the inductive selection of
Section~\ref{sec:triangle-selection}.}

Fix \(\nu>0\) and \(e>0\). By a \(\nu\)-split place we mean a
degree-one prime \(w\nmid\ell\) of \(E\), with a prolongation and a
geometric Frobenius at that prolongation fixing \(\mu_{\ell^\nu}\).
Take \(k_0\) earlier such places of type \(e\) whose restrictions
to \(F_0=E^+\) are distinct. Let \(S_0\) be the set of their primes in
\(F_0\) together with the primes over \(\ell\). Put
\(F_\nu=E(\mu_{\ell^\nu})\), \(U=G_{F_\nu}\), and
\(\kappa=\chi_{\rm cyc}\chi_{E/F_0}\) on \(G_{F_0}\),
where the second factor has values in \(\{\pm1\}\).
Then \(\kappa|_{G_E}=\chi_{\rm cyc}\) and
\(\kappa(c)=1\) at every real conjugation. It is
unramified off \(\ell\) since \(E/F_0\) is finite
unramified. Let
\[
 M_\nu=(\mathbb Z/\ell^\nu\mathbb Z)(\kappa^{-e}),
 \qquad A=M_\nu[\ell],
 \qquad M_\nu^\vee=\operatorname{Hom}(M_\nu,\mu_{\ell^\nu}).
\]
The earlier primes of \(F_0\) split in \(F_\nu\),
so both coefficient modules are trivial there.

Use primal local conditions of zero at real places and
at the earlier primes, vanishing on
\(D_v\cap\ker\kappa\) at \(v\mid\ell\), and unramified
elsewhere. These give conditions on cohomology classes
as coboundaries obey the required vanishings.
Let \(P\) be a finite set of auxiliary primes split in
\(F_\nu\), outside \(S_0\), where the primal condition is
relaxed to the full local group. Write \(Z_\nu(P)\) for the
resulting group of actual cocycles. The same conditions
for \(A\) give \(Z_A(P)=Z_\nu(P)[\ell]\).

To choose \(P\), take all residual dual classes with
coefficients in \(A^\vee=\operatorname{Hom}(A,\mu_\ell)\)
unramified outside \(S_0\) and infinity. These classes
form a finite group. Their restrictions to \(U\) are
homomorphisms. For each nonzero restriction, take an
element of \(U\) detecting it. In a common finite
quotient that records these classes and \(F_\nu/F_0\),
Chebotarev gives distinct primes of \(P\) with Frobenius
equal to those elements after choosing their
prolongations.

At each finite \(v\notin S_0\cup P\), the coefficients are
unramified of order prime to the residue characteristic. The unramified
subgroups for the module and its Cartier dual are exact annihilators
\cite[Ch.~I, Theorem~2.6]{MilneADT}, both for \(A\) and for \(M_\nu\).
At \(P\) the full primal condition has zero annihilator. Thus each
residual dual Selmer class is unramified outside \(S_0\) and infinity
and vanishes on the chosen Frobenius elements at \(P\). By the choice
of \(P\), its restriction to \(U\) is zero. Inflation--restriction puts it in
\(H^1(\operatorname{Gal}(F_\nu/F_0),A^\vee)\).
The Galois group is generated by at most two elements.
For odd \(\ell\) it is a subgroup of the product of
the order-two group of \(E/F_0\) and the cyclic units
modulo \(\ell^\nu\). For \(\ell=2\), use \(E=F_0(i)\):
at \(\nu=1\) the group has order two and for \(\nu\ge2\)
it is a subgroup of the units modulo \(2^\nu\).
Cocycles are determined by their values on generators,
so the residual dual group has dimension at most two.

Apply Greenberg--Wiles to \(A\) with the relaxed conditions
\cite[Theorem~2.19]{DDT}, which applies to finite modules
of arbitrary order. At \(P\) the local factor is
\(\ell\) by the unramified and tame directions in local
\(H^1\). Each earlier prime contributes \(\ell^{-1}\).
At a real place \(v\), the local condition is zero and
\(\kappa(c)=1\), so \(|\mathcal L_v|/|H^0(F_{0,v},A)|=\ell^{-1}\),
also for \(\ell=2\).
At \(v\mid\ell\), an allowed cocycle factors through the
procyclic \(\kappa(D_v)\) and has at most \(\ell\) possible
values on a lift of a generator. After division by
\(\ell/|H^0(F_{0,v},A)|\) coboundaries the local factor is
at most one. Elsewhere the unramified factor is one. At \(\ell=2\), the character of
\(E=F_0(i)\) is the sign modulo \(4\) of
\(\chi_{\rm cyc}\), so \(\kappa\) takes values in
\(1+4\mathbb Z_2\) and its local images are procyclic.
The global coboundary factor \(\ell/|H^0(F_0,A)|\)
cancels the numerator of the global invariant ratio.
With the residual dual bound this gives
\[
  |Z_\nu(P)[\ell]|\le\ell^{|P|-k_0-f+3}
                         \le \ell^{|P|-k_0-1},
\]
since \(f\ge4\).

At full depth let \(B\subset M_\nu^P\) be the image
of tame evaluation at \(P\) on \(Z_\nu(P)\). Let
\(B^\vee\subset(M_\nu^\vee)^P\) be the Frobenius evaluations
of the global dual classes with the orthogonal conditions
for the unrelaxed primal group. The local pairing at \(P\)
pairs an unramified dual value on Frobenius with the primal
tame value \cite[Ch.~I, Corollary~2.3 and Remark~2.5(b)]{MilneADT}.
Use a common geometric Frobenius convention and a tame
generator acting on an \(\ell^\nu\)-th root of a uniformizer
by the chosen primitive root of unity. The ordering of the
cup product fixes one common sign.
Global cup reciprocity gives \(B^\vee\subset B^\perp\).
The kernels of tame and Frobenius evaluation are the
unrelaxed primal and the strict dual groups, respectively.
The ratio of the two Greenberg--Wiles identities for
\(M_\nu\) with and without relaxation at \(P\) yields
\[
                     |B|\,|B^\vee|=\ell^{\nu|P|}.
\]
Thus \(B^\vee=B^\perp\).

Every character of \(A^P/(B\cap A^P)\) extends to
\(M_\nu^P/B\) by divisibility of \(\mathbb Q/\mathbb Z\),
and therefore arises from one of the dual classes.
The coefficient map \(M_\nu^\vee\to A^\vee\) restricts a
character to \(A=\ell^{\nu-1}M_\nu\). In root-of-unity coordinates,
\(b(\ell^{\nu-1}x)=b(x)^{\ell^{\nu-1}}\), so restriction
reduces the exponent modulo \(\ell\). Coboundaries vanish on
\(U\), and the Frobenius elements of \(P\) lie in \(U\).
Hence the reduced restriction of the dual class to \(U\)
determines its values on \(A^P\).
Moreover \(|B[\ell]|\le |Z_\nu(P)[\ell]|\), by surjectivity
on the quotients by multiplication by \(\ell\) and the
equality of the kernel and cokernel sizes of multiplication
on a finite abelian group. Hence there are at least
\(\ell^{k_0+1}\) different reductions of the restricted
dual classes. Some restriction is outside the span of
the \(k_0\) earlier maps modulo \(\ell\).

The restricted cocycle on \(U\) is a homomorphism \(\psi\)
to \(\mathbb Z/\ell^\nu\mathbb Z\) in the chosen root-of-unity
coordinates. Conjugation acts through
\(\chi_{\rm cyc}\kappa^e\). This gives oddness under \(c\)
and exponent \(e+1\) under conjugation by \(\gamma_\ell\).
The global dual class is unramified outside \(S_0\).
The exploratory set \(P\) can be discarded.

For the reciprocity law, let \(z\) be an even cocycle over
\(E\) allowed to ramify at the later split pairs and above
\(\ell\), vanishing on \(D_v\cap\ker\chi_{\rm cyc}\) for every
\(v\mid\ell\), with earlier tame and type-\(e\) Frobenius tests
zero. Extend it to \(G_{F_0}\) by
\(\widetilde z(gc)=z(g)\) for \(g\in G_E\).
This is a cocycle by evenness and \(\kappa(c)=1\).
Use \(2\widetilde z\) as the primal cocycle. At every
real conjugation \(2\widetilde z\) vanishes by squaring.

For \(g\in D_v\cap\ker\kappa\) at \(v\mid\ell\),
\(2\widetilde z(g)=\widetilde z(g^2)=0\), since
\(g^2\in D_v\cap G_E\) has cyclotomic value one.
At an earlier prime of type \(e\), unramifiedness and the
zero Frobenius value give zero on its decomposition group.
Thus the terms at \(S_0\) and infinity vanish by the orthogonal
local conditions. At every earlier prime of another type both
classes are unramified and their local pairing is zero, as it
is at the other finite primes outside \(S_0\) and the new pairs. At each new prime of \(F_0\) split in \(E\), choose
\(\tau_i^\circ\) in inertia for which
\(\tau_i^\circ(\varpi_i^{1/\ell^\nu})/
\varpi_i^{1/\ell^\nu}=\zeta_{\ell^\nu}\), using a uniformizer
of \(F_{0,v_i}\) and the same primitive root at every place.
In the chosen root-of-unity coordinates, represent the local
class of \(z\) by a Kummer element \(b_i\in F_{0,v_i}^\times\).
An \(\ell^\nu\)-th root of its unit part lies in the maximal
unramified extension, so
\(z(\tau_i^\circ)=v_i(b_i)\bmod\ell^\nu\).
Local reciprocity pairs this class with the unramified dual value
as \(\pm\psi(\phi_i)v_i(b_i)\), with one sign for the choice of
geometric Frobenius and cup-product order. Thus the term for
\(2\widetilde z\) is \(\pm2\psi(\phi_i)z(\tau_i^\circ)\).
This proves the reciprocity relation.
For \(O/\ell^\nu\)-valued cocycles apply the relation
after all linear functionals \(O/\ell^\nu\to
\mathbb Z/\ell^\nu\mathbb Z\), which separate values since
\(O/\ell^\nu\) is free over \(\mathbb Z/\ell^\nu\mathbb Z\). This proves the
fresh-map assertion at every positive depth.

\subsection{The ordered prime selection from the Kummer relations}
\label{sec:triangle-selection}

\sectionopening{In this subsection, we combine the cyclotomic-kernel evaluations of
Section~\ref{sec:triangle-unit-input} with the Kummer maps of
Section~\ref{sec:fresh-kummer-maps}. The order of the choices ensures
that each newly selected prime satisfies the conditions imposed by the
earlier ones.}

Keep \(g_{\rm tr}\), \(C=\ell^{Y_{\rm tr}h_\ell}\), and a finite
set of evaluation elements in the cyclotomic kernel \(P_0\) as in
Section~\ref{sec:triangle-unit-input}. For \(\ell\le Y_{\rm tr}^2\),
the finite detection bound of Section~\ref{sec:odd-cocycle-budget} gives
\[
 m_0=N_c\ell^2\le Y_{\rm tr}^5,\qquad
 |P_0|\le m_0^4\le Y_{\rm tr}^{20}.
\]
For the actual rank increment \(t'\le t\), order the
pairs \((e,s)\), \(0<e<t'\), \(s\in P_0\), lexicographically
with the exponent first. The uniform bound uses \(t\). This list is fixed before the depth is chosen.
For each \(\nu>0\), put \(A_\nu=\mathbb Z/\ell^\nu\mathbb Z\) and
\[
 G_\nu=G_{E(\mu_{\ell^\nu})}
      =\{g\in G_E:\chi_{\rm cyc}(g)\equiv 1\pmod{\ell^\nu}\}.
\]

At each step Section~\ref{sec:fresh-kummer-maps}
gives a Kummer map \(\psi_j\) on \(G_\nu\) with values in
\(A_\nu\) for the earlier split pairs of type \(e\), and
a finite excluded set of primes of \(F_0\). The map is a continuous homomorphism, is odd
under complex conjugation, and conjugation by \(\gamma_\ell\)
multiplies its values by \(\xi_\ell^{e+1}\). Its reduction
modulo \(\ell\) is outside the span of the previous maps of
type \(e\).

The required reciprocity law is as follows.
Let an even cocycle \(z\) of type \(e\) vanish on the full
cyclotomic kernel in the decomposition groups above \(\ell\).
Suppose it is unramified at the previous pairs and outside
\(\ell\) and a finite family \(\{w_i,\bar w_i\}\) of further
\(\nu\)-split pairs whose restrictions to \(F_0\) are pairwise
distinct and lie outside the excluded set. If it vanishes
on the earlier Frobenius elements of type \(e\), then
\[
             \sum_i 2\psi_j(\phi_i)z(\tau_i^\circ)=0.
\]
Here \(\phi_i\) is geometric Frobenius and \(\tau_i^\circ\)
is normalized as in Section~\ref{sec:fresh-kummer-maps}.

The primes over \(\ell\) and the previously specified
local tests belong to the excluded set of the new map.
The set of usable Frobenius points must be abundant
near a translate of every prescribed point. At each depth
\(\nu\) and \(g\in G_E\) there must be
\(\delta\in\ker\chi_{\rm cyc}\) such that every open
neighborhood of \(\delta^{\ell^\nu}g\) contains usable
Frobenius elements of new places of prime norm outside any
given finite excluded set. At those places use the
determinant-unit and marked Hecke conditions of
Section~\ref{sec:triangle-unit-input}.

Under this Frobenius condition, consider the index \(j=(e,s)\).
The earlier maps of type \(e\) and the new \(\psi_j\)
are independent modulo \(\ell\). Their joint evaluation
on \(G_\nu\) has image all of the appropriate power
of \(A_\nu\): modulo \(\ell\) this follows by the absence
of an annihilating linear combination, and Nakayama's
lemma gives the assertion over \(A_\nu\).
Choose \(a\in G_\nu\) on which the new map reads one
and the earlier maps of type \(e\) read zero.
For each \(k\in\{0,\ldots,t-1\}\setminus\{e\}\), replace
\(a\) successively by
\[
 (\gamma_\ell a\gamma_\ell^{-1})^{\xi_\ell^{-1}}
                                  a^{-\xi_\ell^k}.
\]
The exponents are integer representatives modulo \(\ell^\nu\).
Every map of type \(d\) is multiplied by
\(\xi_\ell^{d}-\xi_\ell^k\). Thus the resulting \(a_*\in G_\nu\)
has every earlier value zero and
\(\psi_j(a_*)=\Delta_e\bmod\ell^\nu\).

Apply the auxiliary-prime theorem at
\(g=s csc^{-1} a_*(c a_*c^{-1})^{-1}\).
All factors and \(\delta^{\ell^\nu}\) lie in \(G_\nu\).
An odd Kummer map reads \(2\psi(a_*)\) at
\(\delta^{\ell^\nu}g\), since the first two factors
cancel and \(\ell^\nu\) kills its value on \(\delta\).
An even cocycle of type \(e\), restricted to \(G_\nu\),
is additive and reads \(2z(s)\) there.
The finitely many Kummer evaluations persist on an open
neighborhood.

For the even evaluations take the finitely
many \(A_\nu\)-valued cocycles unramified outside \(\ell\)
using the finite evaluation set. Their values persist on one
open neighborhood. Applying the additive \(A_\nu\)-linear
duals of \(O/\ell^\nu\), which separate its elements,
gives the same equalities for the \(O/\ell^\nu\)-valued
cocycles, on that neighborhood for every coefficient ring.
Intersect also with \(G_\nu\). This intersection contains
\(h=\delta^{\ell^\nu}g\). Choose a finite Galois extension
\(L/E\) such that the coset of \(h\) modulo \(G_L\) lies in
the intersection. The restriction of \(h\) to the normal closure
of \(L/\mathbb Q\) thus prescribes all the evaluations together.
Apply Section~\ref{sec:triangle-unit-input} to choose a geometric
Frobenius in that coset, avoiding the primes of \(F_0\) under
all earlier pairs and the finite exclusions up to this step.
Its prime norm implies it is split over \(F_0\), and
\(\ell^\nu\mid\mathrm Nw_j-1\).
It has
\[
 \psi_i(\phi_j)=0\ (i<j),\qquad
 \psi_j(\phi_j)=2\Delta_e,\qquad
 z(\phi_j)=2z(s)
\]
for the stated unramified even cocycles.

For an even cocycle ramified only on the new pairs and
above \(\ell\), first impose vanishing at all earlier tame
generators. Evenness gives vanishing at their conjugates,
so the cocycle is unramified at those earlier pairs.
Impose the earlier Frobenius tests of type \(e\).
The reciprocity law for \(\psi_j\) now applies to the
current and later pairs. The later coefficients vanish by
construction. The remaining term is
\(2\psi_j(\phi_j)z(\tau_j^\circ)=4\Delta_e z(\tau_j^\circ)\).
Thus \(Cz(\tau_j^\circ)=0\), since \(4\Delta_e\mid C\).
At \(w_j\nmid\ell\) the coefficient character is unramified.
The restriction of \(z\) to inertia factors through its cyclic
tame quotient of order \(\ell^\nu\), generated by the image of
\(\tau_j^\circ\). For the original tame generator \(\tau_j\) we
therefore have \(z(\tau_j)=a_jz(\tau_j^\circ)\) with
\(a_j\in A_\nu\), and hence \(Cz(\tau_j)=0\). This gives the ordered tame test and the reads of
the original evaluation map at the new Frobenius elements. The
total loss exponent, counting the indices and evaluations
points, and the reference point, is bounded by
\[
              ((t-1)|P_0|+|P_0|+1)Y_{\rm tr}h_\ell\le Y_{\rm tr}^{22}h_\ell .
\]
When \(\ell>Y_{\rm tr}^2\) this holds because \(h_\ell=0\).
There is no bound on the norms of the new primes in
this argument.

\subsection{The paired tame and Frobenius tests}
\label{sec:triangle-character-cost}

\sectionopening{In this subsection, the successive primes of Section~\ref{sec:triangle-selection} give two
local evaluations for each relative cocycle. We combine the tame and
Frobenius evaluations with the original local conditions to bound the
length of their common kernel.}

At depth \(\nu\), let \(Z\) be a submodule of the relative
character cocycles for \((O/\ell^\nu)(-e)\) of
Section~\ref{sec:relative-crystalline-colength}, with the same upper lattices.
For the original scalar inertia element \(\gamma_\pi\), the
reference element \(g_{\rm tr}\) of Section~\ref{sec:triangle-unit-input},
and \(\chi_e=\chi_{\rm cyc}^{-e}\), assume
\[
 z\in Z,\quad z(\gamma_\pi)=0
 \quad\Longrightarrow\quad
 (\chi_e(g)-1)z(g_{\rm tr})=0\qquad(g\in G_E).
\]
The calculation with the normalizer below gives this implication
for the congruence modules used in the determinant.
Suppose the old marked tame tests and their conjugate
inverses vanish and cover all original and auxiliary
ramification away from \(\ell\) except the new pairs
\(w_j,\bar w_j\). Outside these places the matrices
\(u_x(g)-1\) vanish for inertia \(g\), so evaluation
at \(g\) is a relative linear relation. At an old place
away from \(\ell\), the character cocycle on inertia is
a homomorphism to an \(\ell\)-primary finite group.
It factors through pro-\(\ell\) tame inertia. The marked
topological tame generator and its conjugate inverse
therefore give vanishing throughout those groups.
Thus \(Z\) is unramified outside \(\ell\) and the new pairs.

Let \(\tau_j\) generate pro-\(\ell\) tame inertia at
\(w_j\), and let the chosen \(\phi_j\) fix
\(\mu_{\ell^\nu}\). Set \(\tau'_j=(c\tau_jc^{-1})^{-1}\)
and \(\phi'_j=(c\phi_jc^{-1})^{-1}\). At the conjugate
prolongation \(c\phi_jc^{-1}\) is geometric Frobenius and
\(\phi'_j\) is arithmetic Frobenius. Consequently, for
\(q_j=\mathrm Nw_j\),
\[
 \chi_{\rm cyc}^{-1}(\phi_j)=q_j,\qquad
 \chi_{\rm cyc}^{-1}(\phi'_j)=q_j^{-1},\qquad
 q_j\equiv q_j^{-1}\equiv1\pmod{\ell^\nu}.
\]
Let \(Z_0\subseteq Z\) require vanishing on the local
sets above \(\ell\) used for \(Z^-_{e,\nu}\) in
Section~\ref{sec:odd-cocycle-budget}. This concerns
inertia for \(e=0\), and the full cyclotomic kernel
in each decomposition group for \(e>0\).
The crystalline linear relations imply this vanishing.
For positive \(e\), the cyclotomic character has infinite
image on \(G_{E_v}\), and \(t_{\rm cyc}^e\otimes v_{-e}\)
generates the de Rham module in \(\operatorname{Fil}^0\),
where \(v_{-e}\) is a basis of the Tate character.
Both the invariant space and the de Rham quotient are zero,
so Bloch--Kato's formula gives
\(H^1_f(E_v,\operatorname{Frac}(O)(-e))=0\).
An integral crystalline cocycle is then a rational coboundary
and vanishes on the cyclotomic kernel.

At \(e=0\), the formula gives dimension one over
\(\operatorname{Frac}(O)\) \cite[Corollary~3.8.4]{BK}.
For \(f_v=[k_v:\mathbb F_\ell]\), solve
\(\varphi^{f_v}u-u=1\) in \(W(\overline{\mathbb F}_\ell)\)
successively modulo powers of \(\ell\), using surjectivity of
\(x\mapsto x^{\ell^{f_v}}-x\) on \(\overline{\mathbb F}_\ell\).
Under its inclusion in \(B_{\rm cris}\), arithmetic Frobenius at
\(E_v\) acts on this Witt ring by \(\varphi^{f_v}\).
Thus the unramified cocycle sending Frobenius to \(1\) has
primitive \(u\), and the finite condition is the unramified line.
Each asserted evaluation is
therefore an integral crystalline relation. It remains
a relation modulo \(\ell^\nu\), including for cocycles
that only obey the relations. Conjugation transfers
vanishing from the designated decomposition group to
its conjugates since the character at an element of the
local set is one. Consequently
\[
         \operatorname{length}_O(Z/Z_0)
                               \le c_{\rm crys}(O(-e),\nu).
\]

For \(z\in Z_0\), paired agreement at either
\((\tau_j,\tau'_j)\) or \((\phi_j,\phi'_j)\) is
equivalent to vanishing of \(z+z\circ c\) at the
first member. In fact the character acts trivially on
both pairs and hence inversion negates the value.
The sum \(z+z\circ c\) is an even cocycle with the same
ramification and local vanishing. Suppose the new
places have the ordered positive types and satisfy the conditions of
Section~\ref{sec:triangle-selection}, with the separation
scalar \(C=\ell^{Y_{\rm tr}h_\ell}\).
Its even-cocycle test at an index of type \(e\) says
that vanishing on earlier tame generators and earlier
Frobenius elements of type \(e\) forces the value at
the current tame generator to be killed by \(C\).
For the paired tests this gives agreement up to \(C\)
at \(\tau_j,\tau'_j\), using all earlier tame pairs
and only earlier Frobenius pairs of type \(e\).

Now let \(S\subseteq Z_0\) require the two tame values
at every new pair to vanish individually and the
Frobenius values to agree for type \(e\). Killing the
tame generators removes all new ramification as above.
For the reference test use the normalizing element for the covector congruences.
Write \(d(g)\) for simultaneous augmentation coordinates
in a finite generating list \(g_i\) for the tuples
\((u_x(g)-1)_x\). Thus
\[
            u_x(g)-1=\sum_i d(g)_i(u_x(g_i)-1)
                              \qquad\text{for every }x.
\]
For a group-algebra covector \(v\), its value is
\(\sum_i v_i(g_i-1)\). The congruence ideal contains the
common action kernel of the \(u_x\) and the left
multiples of the normalizer \(N_0\) by the augmentation
ideal.

Here the normalizer is
\[
 E_\pi=c_\pi(\gamma_\pi-1),\qquad
 N_0=E_\pi+(1-E_\pi)(g_{\rm tr}-1),
\]
where \(c_\pi=(y_\pi-1)^{-1}\) for the scalar
\(y_\pi\) of \(\gamma_\pi\). Its inverse is integral
since the reduction of the scalar differs from one.
The covector \(v_0=c_\pi d(\gamma_\pi)+(1-E_\pi)d(g_{\rm tr})\)
has value \(N_0\) modulo the common action kernel.
Hence \((g-1)v_0\) satisfies the congruences for every \(g\).
Put \(\chi_e=\chi_{\rm cyc}^{-e}\).
Evaluation at \(\chi_e\) kills \(E_\pi\), since
\(\gamma_\pi\) is in inertia off \(\ell\).
The character cocycle given by a functional annihilating
the vectors satisfying the congruences therefore satisfies
\[
    (\chi_e(g)-1)\bigl(c_\pi z(\gamma_\pi)
                                      +z(g_{\rm tr})\bigr)=0 .
\]
This relation holds on the character cocycles from
the vectors satisfying the congruences and their further quotients.

For \(z\in S\) the value on \(\gamma_\pi\) is zero
by unramifiedness, giving
\((\chi_e(g_{\rm tr})-1)z(g_{\rm tr})=0\).
For \(e>0\), use the triangle's detecting points
besides \(g_{\rm tr}\), its prescription that twice the
even value at each point is an appropriate Frobenius
value of type \(e\), and its divisibility
\(4(\chi_{\rm cyc}(g_{\rm tr})^{-e}-1)^2\mid C\).
The paired-cocycle argument in
Section~\ref{sec:odd-cocycle-budget} gives
\(\operatorname{length}_O(S/S[C])\le
\operatorname{length}_O Z^-_{e,\nu}\).
For \(e=0\) there is no index of type zero, and
\(S\) is already everywhere unramified, hence a
submodule of \(Z^-_{0,\nu}\). Thus in both cases
\begin{equation}\label{eq:triangle-character-cost}
 \operatorname{length}_O(Z/Z_0)+\operatorname{length}_O(S/S[C])
       \le c_{\rm crys}(O(-e),\nu)+v_{\rm ord}(X_{\rm odd}).
\end{equation}
Together with the tests for unramified cocycles,
evaluations at both tame generators of each new pair
detect all of \(Z\): their vanishing removes the new
ramification, and the remaining tests give zero.
The reference test uses the original congruence ideal.
The prime triangle uses the scalar inertia, distinguished
lift and residual comparison of the same representation.

\section{Measured norm tests and the integral trace algebra}
\label{sec:norm-tests-and-trace-algebra}

\sectionopening{In this section, we normalize the two theta norm tests for the critical values and construct
the integral trace algebra on the raised levels. The norm tests are used in
Section~\ref{sec:common-critical-twist}, and the algebra is used in
Section~\ref{sec:hecke-trace-comparison}.}

\subsection{Norm tests from a definite line}
\label{sec:marked-norm-line}

\sectionopening{In this subsection, for \(z\ge2\), the theta lift from the definite line gives a measured
norm involving the critical value at \(z\). We compute the finite
factors and the archimedean normalization here, and establish
integrality for the same test in
Section~\ref{sec:marked-both-norm-jets}.}

Let \(p=(\nu,z)\) be a critical pair on the prescribed old level
with \(z\ge2\), allowing trivial residue characters at old places.
The infinity weights of \(\nu\) are
\(-c_v\) with \(c_v\ge z\). Use the standard definite
line and the standard definite group of rank \(a_0=2z\)
over the same \(E/F_0\). In this section \(S_M\)
denotes the chosen halves of the old split level places.
Let \(Q\) be a set of the auxiliary split places
allowed in the marked tests, disjoint from the old places
and their conjugates. Write
\[
 q_Q=\prod_{w\in Q}q_w,\qquad
 S_Q=(S_M\cup Q)\cup(\bar S_M\cup\bar Q),\qquad
 C_G=\prod_{w\in S_M}|\mathrm{GL}_{rt}(k_w)| .
\]
For a norm-one character \(\chi\) write \(\chi^{\rm bc}(a)
=\chi(a/\bar a)\). We use the finite \(L\)-function of this
base change and omit the places in \(S_Q\).

Use the marked vacuum multiplied by \(s_{\rm vac}^{a_0}\).
At each old place restrict the column to the reduction
of the specified basis vector. At a place of \(Q\)
prescribe the distinguished coordinate to be one.
Use the same arrow scale \(\pi_M=\bar\alpha\) and
\(s_{\rm jet}=\gamma=p_Fa_d/\omega_0\) from \eqref{eq:upper-CM-jet-transport}. Use the jet of weight
\(\bigotimes_v\operatorname{Sym}^{c_v-z}(\mathbf C^{a_0})\)
at scale \(\pi_Ms_{\rm jet}\), with the fixed character
\(\nu\).

Denote the resulting kernel by \(K_Q(g,h)\).
Here \(g\) is on the definite line and \(h\) on the
rank-\(a_0\) space, both with the original measures.
For line classes \(g_i\) take the old principal-level
classes times integral lifts of inverse unit residues
at \(Q\). Set \(u_i=\det(1,g_i)\). The values of
\[
                   \Phi_\tau(h)=
       \sum_i \tau(u_i)^{-1}K_Q(g_i,h)
\]
are the class lift of the line character, since summing
over the inverse unit residues gives the test on which
the distinguished coordinate is nonzero and weighted by
the tame character. The sum on the line has no stabilizer
denominators at the old principal level. Its quotient
stabilizer is trivial by reduction at an old odd split
prime in rank one.

On the target the level \(J_Q\) is the old vector fixer
and the parabolic preserving the complementary hyperplane
at each new place. For \(k\in J_Q\), let \(t_w(k)\in k_w^\times\)
be its action on the one-dimensional quotient by that hyperplane,
and let \(\psi_{w,\tau}\) be the residue character of \(\nu\tau\)
at \(w\in Q\). Since \((k^{-1}X)_1=t_w(k)^{-1}X_1\) in the residue
field, the character-weighted column transforms by
\[
 \Phi_\tau(hk)=\prod_{w\in Q}\psi_{w,\tau}(t_w(k))^{-1}\Phi_\tau(h).
\]
The old vector fixers preserve the prescribed column. The finite
character has modulus one, so the squared Weyl norm descends to the
target classes. The class pairing sums the transported Weyl pairings
with weights given by the inverse finite stabilizer orders. Every such order divides \(C_G\).
Indeed the stabilizer is finite, since the real group is definite and its rational integral points are discrete.
After conjugation into an old marked compact group at
an odd split place with \(E_w=\mathbf Q_{p_i}\), the
kernel of reduction is torsion-free. In that kernel
a nonidentity \(1+p_i^sA\), for \(s\ge1\) and \(A\)
nonzero modulo \(p_i\), has the same depth \(s\) after
raising to a power prime to \(p_i\) and depth \(s+1\)
after raising to \(p_i\), by the binomial expansion.
Reduction therefore injects the finite stabilizer
into the finite linear group. The rank is at most \(rt\).

\begin{proposition}[Measured norm of the line lift]
\leavevmode\label{prop:marked-line-norm}
For the marked line lift \(\Phi_\tau\) with the original class pairing
at \(J_Q\),
\begin{equation}
       \|\Phi_\tau\|_{J_Q}^2
           =c_p\,q_Q^{a_0-1}
                 L^{S_Q}(z,((\nu\tau)^{\rm bc})^{-1}),
       \qquad c_p>0 .
 \label{eq:marked-rank-one-norm}
\end{equation}
The scalar \(c_p\) is independent of \(Q\) and \(\tau\).
\end{proposition}
\begin{proof}
Put \(u=\upsilon|_{U(1)}\), \(b=(\nu\tau)u^z\).
Use the column test \(f\) after the sum over inverse unit
residues at \(Q\), and put \(f_g=\omega_b(g,1)f\), where
the source action includes \(b(\det g)^{-1}\).
Let \(\eta=(1,\eta_f)\), \(\eta_f\bar\eta_f=-1\), be
the opposite-form coordinate of
Section~\ref{sec:marked-graph-doubling}. In the two original
blocks the doubled evaluation on theta translates is
\[
     f_g[X]\,\overline{f_{g'}[\eta^{-1}Y]} ,
\]
using the fixed opposite-space transport of
Section~\ref{sec:marked-graph-doubling}.

If the auxiliary character on the common target in
the first factor is \(a\), its opposed character in
the rank-one negative factor is \(a^{-1}u\), by the
intrinsic determinant multiplier of that factor.
Their product is \(u\). Thus this is the target action
of Section~\ref{sec:marked-doubled-action} with Siegel
rank one, with both source translations already in the
test. The partial Fourier transform into the split
polarization uses the original dual additive measures.
The doubled line has a one-dimensional Lagrangian. In
\cite[Theorem~2]{YamanaSW} the Siegel index is therefore \(n=1\),
the Hermitian dimension is \(a_0=2z\), and the Witt index is zero.
Thus \(a_0>n\), \(s_0=(2z-1)/2\), and evaluation at the identity
of the double has coefficient one for target quotient probability Haar.

Every rational isotropic line of the doubled source
is a graph of an isometry \(\delta\), since both
projections are injective by definiteness. Evaluation
at zero in the transverse polarization evaluates the two
blocks at \((M\widehat\delta,\eta M)\) in the original
point coordinates of Section~\ref{sec:marked-graph-doubling}.
Thus the second argument returns to \(M\). Rational
invariance and unitarity give
\[
 \langle f_{g'},\omega_b(\delta,1)f_g\rangle
      =\langle f,\omega_b(g'^{-1}\delta g,1)f\rangle .
\]
The source character here is \(b(\det(g'^{-1}\delta g))^{-1}\),
since \(b(\det\delta)=1\).
Use the original target volume to undo the
probability normalization. The quotient formula
unfolds the rational graph sum to the ambient line
group, leaving one original source quotient volume.
The absolute local sum at an unmarked split place
is bounded by \(\sum_{j\in\mathbb Z}q_w^{-z|j|}\).
The product converges for \(z>1\), and the remaining
local factors are finite. Together with the compact
real groups this justifies the absolute unfolding
and factorization.

Here are the local quantities, with each standard
finite compact of mass one. At a split place outside \(S_Q\), put \(q=q_w=|k_w|\).
For the line element of valuation pair \((j,-j)\), the
square root of the Jacobian times the overlap volume of the
two integral column boxes is
\[
 q^{-a_0 j/2}q^{-a_0\max(0,-j)}=q^{-a_0|j|/2}.
\] The split Weil character factor,
after multiplication by the source character, is
\(A_w^{-j}\) for \(A_w=(\nu\tau)^{\rm bc}(\varpi_w)\):
indeed the determinant factor from the splitting is
\(\upsilon(\varpi_w)^{2zj}\) and the source factor
contains its inverse.

The sum of the overlaps is
\[
 \sum_{j\in\mathbb Z}A_w^{-j}q_w^{-z|j|}
 =
 \frac{1-q_w^{-2z}}{(1-A_wq_w^{-z})(1-A_w^{-1}q_w^{-z})}.
\]
At a nonsplit finite place \(v\) of \(F_0\), let \(w\) be
the place of \(E\) above \(v\) and put \(q=|k_v|\).
The norm-one line group is compact and fixes the test, so its
integral is one. Since \(E_w/F_{0,v}\) is unramified quadratic,
\(|k_w|=q^2\) and a uniformizer of \(F_{0,v}\) is also one of
\(E_w\). It has base-change character value one. The Euler
factors are consequently \(L_w(z)=(1-q^{-2z})^{-1}
=\zeta_{F_0,v}(2z)\).
Let \(S_Q^+\) be the set of finite places of \(F_0\) below
\(S_Q\), and write \(I_v\) for the local integral. Since
\(a_0=2z\) and \(S_M\cup Q\) contains one place above each
\(v\in S_Q^+\),
\[
 \prod_{v\notin S_Q^+,\ v\nmid\infty} I_v
  =\frac{L^{S_Q}(z,((\nu\tau)^{\rm bc})^{-1})}
         {\zeta_{F_0}^{S_Q^+}(2z)}
  =\frac{L^{S_Q}(z,((\nu\tau)^{\rm bc})^{-1})}
         {\zeta_{F_0}(2z)}
    \prod_{w\in S_M\cup Q}(1-q_w^{-a_0})^{-1}.
\]

At a distinguished place a nonunit moves the primitive
column support off itself. The old column has
squared mass \(q_w^{-a_0}\), and among source
units its support is fixed exactly by reduction
one. Every allowed old unit character factors through \(k_w^\times\),
so it is identically one on this stabilizer. The old matrix
coefficient integral is \(q_w^{-a_0}/(q_w-1)\), also when
the character is trivial on all units. At a new place the sum over
the inverse unit residues replaces the point condition
by the character-weighted condition \(X_1\ne0\) on the
distinguished coordinate \(X_1\).

Every source unit
preserves this support. The residue multiplier cancels
the source character, so the coefficient integral is
the mass \((q_w-1)/q_w\). The same statement holds with
a trivial new-place character: the residue sum still
gives the same support with coefficient one. Thus in
that case the new quotient level and volume factor
are the same as for an exact-support place. The passage to the
target class pairing multiplies by \(q_w^{a_0}-1\)
at an old place and \((q_w^{a_0}-1)/(q_w-1)\)
at a new place. These are the coset counts for
the two target stabilizers. Turning the line Haar
lift into the old principal-level class sum multiplies
its norm square by the square of the old source index,
whose old local factor is \(q_w-1\).

At infinity
the line character cancels the rotation of the
selected highest monomial \(X_1^{c_v-z}\) and its
squared norm is \((c_v-z)!\) in the Fock pairing.
For a highest covector of norm one, Schur orthogonality on the compact
group gives the squared scalar coefficient integral as the squared Weyl
norm divided by \(\dim\bigl(\bigotimes_{v\mid\infty}
\operatorname{Sym}^{c_v-z}(\mathbb C^{a_0})\bigr)\). Thus passing to the Weyl norm multiplies by this dimension.
At an old place the two class-sum source indices, the source
coefficient integral, the target index and the removed Euler numerator give
\[
 (q_w-1)^2\frac{q_w^{-a_0}}{q_w-1}
           \frac{q_w^{a_0}-1}{1-q_w^{-a_0}}=q_w-1 .
\]
At a new place the corresponding factor is
\[
       \frac{q_w-1}{q_w}
       \frac{q_w^{a_0}-1}{q_w-1}
       (1-q_w^{-a_0})^{-1}=q_w^{a_0-1}.
\]
In particular, with \(V_j\) the volume of the standard definite
rank-\(j\) quotient for these Haar measures, put
\[
 t_v=c_v-z,\qquad
 d_\infty=\prod_{v\mid\infty}\binom{t_v+a_0-1}{a_0-1}.
\]
For the vacuum and jet scales specified above the constant in
\eqref{eq:marked-rank-one-norm} is
\[
 c_p=\frac{V_1V_{a_0}}{\zeta_{F_0}(a_0)}\,
  d_\infty\prod_{v\mid\infty}t_v!\,
  \prod_{w\in S_M}(q_w-1)\,
  \left|s_{\rm vac}^{a_0}
     (\pi_Ms_{\rm jet})^{\sum_{v\mid\infty}t_v}\right|^2 .
\]
All factors are positive and independent of \(Q,\tau\).
\end{proof}

For the integral coefficient test put
\[
   d_p=M^{2fa_0}(Md_K)^{\sum_v(c_v-z)},\qquad
   F_{p,Q}(\tau)=C_Gd_p^2 q_Q^{1-a_0}\|\Phi_\tau\|_{J_Q}^2 .
\]
Section~\ref{sec:marked-both-norm-jets} proves the unit
bound on \(d_pK_Q\) in the transported coordinates at
every embedding away from \(q_Q\), including the old level primes
and \(2\). To apply it in the pairing, let \(A\) be the tuple of
original coefficient embeddings of \(h\), \(G_{\rm W}\)
the integral Weyl Gram matrix, and \(S\) the weight
representation. The conjugate value of \(h^{-1}\)
is \(A^t\), since the standard definite form is unitary.
The pairing identity
\[
                 S(A^t)^tG_{\rm W}S(A^{-1})=G_{\rm W}
\]
follows on tensor powers of the coordinate pairing
and hence on the Weyl space.

For each target class at level \(J_Q\), fix a representative
\(h\) once for every character of modulus \(Q\). Evaluating the
class norm of the full lift at these representatives and expanding
the Gram form, linear in its second entry, gives
\[
 \begin{split}
  F_{p,Q}(\tau)&=\sum_{i,j}C_{ij}(Q)\tau(u_j u_i^{-1}),\\
  C_{ij}(Q)&=\frac{C_Gd_p^2}{q_Q^{a_0-1}}
       \sum_{[h]}\frac{\operatorname{Gram}(K_Q(g_j,h),K_Q(g_i,h))}
                              {|\operatorname{Aut}(h,J_Q)|}.
 \end{split}
\]
Indeed \(\overline{\tau(u_j)^{-1}}\tau(u_i)^{-1}=\tau(u_j u_i^{-1})\).
At each fixed \(h\), read the second cleared vector at \(\kappa\)
and the first at \(\bar\kappa\). The integral Gram form, the
stabilizer bound and \(\ell\nmid q_Q\) give
\(v_\kappa(C_{ij}(Q))\ge0\). The unitary level character cancels in the squared norm
of the complete lift, so the expansion may use the same class
representatives for every \(\tau\). Equation~\eqref{eq:marked-rank-one-norm}
proves
\[
 \frac{F_{p,Q}(\tau)}{F_{p,\varnothing}(1)}
 =
 \frac{L^{S_Q}(z,((\nu\tau)^{\rm bc})^{-1})}
      {L^{S_\varnothing}(z,(\nu^{\rm bc})^{-1})}.
\]
The denominator is positive by absolute convergence
and pairing the two conjugate Euler factors at each
split place. Using \(\tau\) and \(\tau^{-1}\) gives the
two marked sign tests with the same clearing constant.

\subsection{The rank-two determinant norm}
\label{sec:marked-norm-determinant}

\sectionopening{In this subsection, when \(z=1\), we instead evaluate a determinant period on the rank-two
group. Its ratio to the untwisted period will enter the same integral
comparison as the norm of Section~\ref{sec:marked-norm-line}.}

Use the same marked finite bases, places \(S_M,Q,S_Q\), and
\(q_Q,C_G\) as in the preceding subsection. Let \(p=(\nu,1)\)
be a ramified critical pair, with infinity weights \(-c_v\),
where \(c_v\ge1\). Put \(k_v=c_v-1\) and
\[
 \alpha=\nu\tau\,\upsilon|_{U(1)},\qquad
 P(X)=\prod_{v\mid\infty}\det(X_v)^{k_v}.
\]
Use the original oscillator on the pair of standard definite
rank-two spaces. Write \(H=U(I_2)\), and \(K_2\) for the
stabilizer of its standard finite lattice. Give each finite
compact factor of \(K_2\) and the real compact group mass one.
Write \(v_2\) for the volume of \([H]=H(F_0)\backslash
H(\mathbb A_{F_0})\) for this Haar normalization.

The finite test is \(\chi_{\mathfrak m}(\det X)\) in the
original split Schr\"odinger coordinates at the modulus
\(\mathfrak m=(\pi_M)^2\prod_{w\in Q}\mathfrak p_w\).
The residue character
\(\chi_{\mathfrak m}\) is the finite unit character of
\(\alpha\) in these coordinates, extended by zero on
nonunits. At every other place the finite test is the
original vacuum. Denote by \(f_Q\) this finite test with the
real Fock vector \(P\), and by \(\theta_{f_Q}(g,h)\) its
kernel with the two characters \(\alpha,\alpha\).
The determinant period is
\begin{equation}\label{eq:determinant-marked-period}
 \Lambda_Q(\tau)
   =\sum_{h\in H(F_0)\backslash H(\mathbb A_f)/K_2}
       \frac{\theta_{f_Q}(1,h)}{|\operatorname{Aut}(h,K_2)|}.
\end{equation}

\indent{\it The local actions and the quotient integral.}
At a split place let \(X\) be the \(2\)-by-\(2\)
Schr\"odinger variable. Identify both groups there with
\(\mathrm{GL}_2(F_{0,v})\) by the same chosen member of the
split pair. The action is
\[
 (\omega(g,h)f)(X)=
 B(\det h)B(\det g)^{-1}
 |\det g|_v|\det h|_v^{-1}f(h^{-1}Xg),
 \qquad B=\alpha^{\rm bc}\upsilon^{-2}=(\nu\tau)^{\rm bc}.
\]
Here \(B\) and \(\upsilon\) are read on the chosen split
factor. The powers of the absolute values are the
square roots of the two matrix Jacobians. The original
split self-dual coordinate measure gives the integral
matrix box mass one. The splitting
factor on each side is \(\upsilon^{-2}\), and
\(\upsilon(t/\bar t)=\upsilon(t)^2\) on this split
coordinate.

On integral units \(B\) is precisely the
finite character. In particular the test is
fixed by both unit compacts: multiplying the argument
of \(\chi_{\mathfrak m}\circ\det\) on the left by
\(h^{-1}\) and on the right by \(g\) cancels the two
unit character factors. This holds also on the
noninvertible residue matrices, on which both sides
vanish. Away from the marked places, the original
unit compacts fix the vacuum and the characters are
unramified. At each real place the compact substitution on the Fock
polynomial \(\det(X_v)^{k_v}\) contributes
\((\det h_v)^{k_v}(\det g_v)^{-k_v}\).
Since \(\alpha_v(z)=z^{-k_v}\) on \(U(1)\), the
factor \(\alpha_v(\det h_v)\alpha_v(\det g_v)^{-1}\)
cancels this multiplier.
The oscillator vector and the two theta variables are
therefore invariant under their respective real compact
groups and under \(K_2\) at finite places.

The kernel is left rationally invariant in each adelic
variable. In the finite evaluation in
\eqref{eq:determinant-marked-period}, this includes the
real factor of a rational move: substitution in
\(P\) multiplies it by the inverse power of the rational
determinant, which cancels the real multiplier of that
move. The definite quotients have compact sets of
representatives. The finite translates of the fixed
test over each such set are a finite family, by its
open stabilizer. On the real compact groups its
Schwartz seminorms are uniformly bounded. Accordingly
the rational theta sum converges absolutely and
uniformly on these sets of representatives, and the
kernel is continuous and bounded. Haar disintegration of a class of
representative \(h\) gives the mass
\(|\operatorname{Aut}(h,K_2)|^{-1}\), since the real
compact and \(K_2\) have mass one. Thus
\(\Lambda_Q(\tau)=F_Q(1)\), where
\[
 F_Q(g)=\int_{[H]}\theta_{f_Q}(g,h)\,dh .
\]

\indent{\it Constancy on the original group.}
Fix a chosen split place and regard the integral over
\(h\) as a linear functional in the local test, with
all other factors and the source point fixed. On
\(C_c^\infty(\mathrm{GL}_2(F_{0,v}))\) this functional
satisfies
\[
 T(f(l^{-1}X))=\lambda(\det l)\,T(f),
 \qquad \lambda(t)=B(t)^{-1}|t|_v .
\]
Indeed right translation by \(l\) of the target point
preserves the quotient Haar, and its oscillator action
has scalar \(B(\det l)|\det l|_v^{-1}\).
For a small compact open \(L\) on which \(\lambda\circ
\det\) is trivial, replace each test by its finite
expansion in indicators of left cosets \(lL\).

This
shows that on every such test the functional is a
constant times \(\int f(X)\lambda(\det X)\,d^\times X\).
More explicitly, for any finite set of tests one may
choose one \(L\) so that all their compact supports
are disjoint finite unions of its cosets. The constant
for these tests is \(T(\mathbf 1_L)/\operatorname{vol}(L)\),
by the displayed covariance. Both the marked test
and its conjugate by any fixed matrix satisfy this
condition since their supports are compact subsets
of the open invertible locus. Simultaneous translation
of source and target by the same matrix sends the
test to its conjugate and has scalar one.

Conjugation
preserves the weighted integral. Absorb the target
translation into its Haar integral to obtain right
invariance of \(F_Q\) by the full source split group
at this place. The argument applies at every place
of \(S_M\cup Q\), including a place of a larger
modulus at which \(\tau\) is unramified.

The group \(\operatorname{SU}(I_2)\) is simply connected
and absolutely almost simple. At an old split place
it is \(\operatorname{SL}_2\), which is noncompact.
Strong approximation \cite[Theorem~7.12]{PlatonovRapinchuk} away from
this place implies
\(F_Q(sg)=F_Q(g)\) for every \(s\in
\operatorname{SU}(I_2)(\mathbb A_{F_0})\). Indeed,
approximate \(s\) by rational \(s_0\) away from the
place so that \(g^{-1}s_0^{-1}sg\) is integral at all
other finite places and tends to the identity at the
real places. Apply rational left invariance, right
invariance by the full group at the omitted place,
and continuity. The determinant map is onto the
adelic norm-one group, by \(u\mapsto\operatorname{diag}(u,1)\).
The lift therefore factors through the determinant.

At an unmarked split place both tests are the same
vacuum. The minuscule source and target actions on
it agree when the target acts at \(w\) and the source
acts at \(\bar w\). Namely choose integral elementary
matrices \(\gamma_U\) with determinant valuation one
and reduction kernel \(U\), for the residue lines
\(U\subset k_w^2\). Use \(\gamma_U^{\mathsf T}\) on
the target coordinate at \(w\), and \(\gamma_U^{-1}\)
on the source coordinate at \(w\), the latter being
the positive elementary class at \(\bar w\).

Take
the corresponding right coset representatives. The
target and source translates are respectively
\[
       q A\,\mathbf 1_{\mathrm{int}}(\gamma_U^{-\mathsf T}X),
       \qquad
       q A\,\mathbf 1_{\mathrm{int}}(X\gamma_U^{-1}),
       \qquad A=B(\varpi_w).
\]
They require integral \(X\), and then require \(U\)
to lie respectively in the kernel of \(\bar X^{\mathsf T}\)
and \(\bar X\). Indeed the image of
\(\varpi_w\gamma_U^{-1}\) on reduction is \(U\).
The two sums are therefore equal because these
kernels have the same dimension.

The group on the integrated variable can be moved
through the integral, including the inverse transpose
if that coordinate is used. Thus the corresponding
source Hecke operator acts on \(F_Q\) by \(q+1\).
On a determinant function it acts by \(q+1\) times
translation by the determinant of the diagonal with
one uniformizer (or its inverse). This proves
invariance by that translation and hence by the whole
split group. At a nonsplit finite place every norm-one
element is integral and \(\operatorname{diag}(u,1)\)
belongs to the standard compact. At infinity the
real compact invariance was verified above. This proves
that \(F_Q\) is constant, so
\[
             \|F_Q\|_{[H]}^2=v_2|\Lambda_Q(\tau)|^2 .
\]

\subsubsection{Doubling and the local integrals}
\label{sec:rank-two-doubling-local-integrals}

\sectionopening{In this subsection, we apply the doubled action of Section~\ref{sec:marked-doubled-action} to the determinant norm.}

For this equal-rank calculation put
\(u=\upsilon|_{U(1)}\) and write \(\theta_c\) for the
kernel at the same vector \(f_Q\) with pair characters
\((u,u)\). With \(\chi=(\nu\tau)\circ\det\) one has
\[
       \theta_{f_Q}(a,h)=\chi(a)^{-1}\chi(h)\theta_c(a,h).
\]
On negating a rank-two factor, conjugation inverts
its character \(b\), and the intrinsic Weil multiplier
on the conjugate Hom action contributes \(u^2\) on
each determinant in the respective numerator or
denominator. Hence the opposed character is \(b^{-1}u^2\).
Both centered characters \(u\) are unchanged.
On doubling the integrated group, the pair characters
are \(u\) for the doubled source and \(u^2\) for the
common rank-two target, in the convention that the
action has the target determinant in the numerator.

For every idele \(y\), the identity
\(\upsilon(\bar y)=\upsilon(y)^{-1}\) gives
\(u^{\mathrm{bc}}(y)=\upsilon(y/\bar y)=\upsilon(y)^2\).
The corresponding splitting characters are trivial,
since \(u^{\mathrm{bc}}\upsilon^{-2}=1\) and
\((u^2)^{\mathrm{bc}}\upsilon^{-4}=1\). In the doubled model the source-character factor
contributes \((u^{\mathrm{bc}})^{-1}=\upsilon^{-2}\)
to the untwisted Siegel Levi factor of
Section~\ref{sec:marked-doubled-action}, so the centered
section has the trivial splitting character. The
doubled theta kernel on the pullback is the product of
the two centered theta kernels with the first factor
conjugated. Both inputs use \(f_Q\) before conjugation.
In the corresponding real Fock models the two factors
are \(\overline P\) and \(P\). In the common finite graph coordinates
the tensor is \(\overline{f_{Q,f}}\otimes f_{Q,f}\), with
\(f_{Q,f}\) the determinant test at
\(\mathfrak m=(\pi_M)^2\prod_{w\in Q}\mathfrak p_w\).
On the diagonal this gives \(|f_{Q,f}(X)|^2\), for any
order of the determinant character.
In taking the partial Fourier transform, the passage from
midpoint and difference to the two arguments is
\[
       (Z,U)\longmapsto (Z+U/2,Z-U/2).
\]
Its determinant in each scalar coordinate is \(-1\),
also at the places over two. The transformed test uses
the image of its lattice and the original dual measures.

At each real place, the positive and negative definite
rank-two summands of the doubled source define the maximal compact
\(U(2)\times U(2)\subset U(2,2)\). Use the corresponding oscillator
complex structure on Hom with the definite target. This compact
group preserves the line of the tensor vacuum and the space of
creation operators. The vector \(\overline P\otimes P\) is a finite
sum of products of those operators applied to the vacuum. The
partial Fourier change to the mixed polarization carries the vacuum
and its creation operators together, by differentiating covariance
of the Weyl displacements. Thus the transformed test belongs to the
polynomial Fock space for this maximal compact. To compare with
the compact \(K_\infty\) of \cite[pp.~236--237]{YamanaSW}, write the
compact for the doubled definite splitting as
\(K'_\infty=p_\infty K_\infty p_\infty^{-1}\), with \(p_\infty\) in the real Siegel parabolic.
Indeed the real group acts transitively on the positive and negative
orthogonal splittings and has Iwasawa decomposition \(P_\infty K_\infty\).
Write \(\Phi\) for the transformed tensor. Weil covariance transports
its vacuum line and creation operators, so
\(\Phi_0=\omega(p_\infty^{-1})\Phi\) is polynomial in the standard Fock model.
With the same compacts at the finite places the Iwasawa heights satisfy
\[
 |a_K(gp_\infty)|=|a_{K'}(g)|\,|a_K(p_\infty)|,\qquad
 f_{\Phi,K'}^{(s)}(g)
   =|a_K(p_\infty)|^{-s}f_{\Phi_0,K}^{(s)}(gp_\infty).
\]
Here \(s_0=0\), and \(\Theta(g,h;\Phi)=\Theta(gp_\infty,h;\Phi_0)\).
The scalar is one at zero. The graph arguments are evaluations of
the section attached to the original transformed tensor.

Write \(E_c\) for the Eisenstein series of this section
and \(\iota(h,h')\) for the graph embedding. The norm
integrand carries \(\chi(h)^{-1}\chi(h')\) outside the
Eisenstein series, because
\(\overline{\theta_{f_Q}(a,h)}\theta_{f_Q}(a,h')\)
has that factor. The Hermitian and Siegel ranks are
both two and the Hermitian space is definite. Thus
\cite[Theorem~2]{YamanaSW} at \(s=0\), with the probability
target measure of \cite[\S1.3 and Proposition~5.8(i)]{YamanaSingular}, gives
\[
 \|F_Q\|_{[H]}^2
    =\frac{v_2}{2}
        \int_{[H]\times[H]}
          \chi(h)^{-1}\chi(h')E_c(\iota(h,h'),0)
                                      \,dh\,dh' .
\]
The factor \(v_2\) changes the probability measure to
the original quotient measure.

All rational maximal isotropic subspaces are graphs of
rational isometries by definiteness of the two factors.
The graph zero term is the centered coefficient
\(\langle f_Q,\omega_c(1,g)f_Q\rangle\) at \(s=0\):
the self-dual partial Fourier transform at zero gives
the inner product on the common polarization.
For \(\Re s>1\), extend the coefficient by the
parabolic height to the power \(s\), using the compact
stabilizing the original doubled self-dual lattice.

Its Iwasawa decomposition is the integral Witt
completion of an isotropic direct summand. The change
to the classical skew coordinates in
Section~\ref{sec:marked-doubled-action} can be nonintegral,
so the compact is transported with the lattice.
The choice of extension leaves the value at zero
unchanged: two holomorphic sections agreeing at zero
differ by \(s\) times a holomorphic section, and in
rank two with trivial inducing character
\cite[Theorem~1(2)]{YamanaSW} gives no pole at zero
for the series of the latter section. The diagonal copy of \(H\)
stabilizes the identity graph. Its action on this Lagrangian has
determinant of absolute value one over \(E\), since
\(\det h\,\overline{\det h}=1\). The centered inducing character is
trivial, so left diagonal translation preserves the flat section
for every \(s\). Thus on \(\Re s>1\) the rational graph sum unfolds
with relative variable \(g=h^{-1}\gamma h'\), \(\gamma\in H(F_0)\).

The external factor equals \(\chi(g)\) since
\(\chi(\gamma)=1\). The relative variable has ambient Haar, and
the remaining quotient variable has volume \(v_2\). Writing \(Z(s)\)
for the unfolded integral including \(\chi(g)\), continuation and
the constancy already proved give
\[
 v_2|\Lambda_Q(\tau)|^2=\|F_Q\|_{[H]}^2
       =\frac{v_2^2}{2}Z(0).
\]
For evaluation under the integrals, choose finite
open compacts in the two factors fixing the pullback
of the flat section and the external characters.
The definite finite class sets at these levels are
finite. At a fixed pair of representatives the
real restriction is in a fixed finite sum of compact
matrix coefficient spaces. Indeed the embedded real
groups lie in the doubled maximal compact and the
flat height is right invariant under that compact.

The doubled section at infinity is compact-finite: in the Fock
model the original polynomial tensor belongs to finitely many
homogeneous degrees, each preserved by the real maximal compact.
The flat extension has the same restriction to that compact.
Finitely many point evaluations recover the coefficients
in this fixed space, and every such evaluation is
holomorphic at zero by \cite[Theorem~1(2)]{YamanaSW}.
Integration against the external characters on
the compact quotients is a fixed linear functional
on the finite sum of these spaces. It therefore
commutes with evaluation at zero.

Here are the local integrals of this section. Invert
the ambient variable, preserving its unimodular Haar.
The height is unchanged by inversion since the unitary
matrix and its inverse have equal absolute lattice
intersection index. At the split places the centered operator is
\(\omega_c(1,g^{-1})\) and acts by \(X\mapsto gX\)
with its intrinsic half-density. The external
character becomes \(\chi(g)^{-1}\). In particular
on elementary divisors \(j,k\) it is \(A^{-j-k}\),
where \(A=(\nu\tau)^{\mathrm{bc}}(\varpi_w)\).
In fact
\(\chi(g)^{-1}\omega_c(1,g^{-1})=\omega_{\alpha,\alpha}(1,g^{-1})\).
Thus on the marked compact supports the coefficient is
the squared norm of the original test, which that compact
fixes. At a finite place the doubled compact preserves the doubled
self-dual lattice. A graph intersects it in
\[
 \{(gx,x):x\in\Lambda\cap g^{-1}\Lambda\},
 \qquad \Lambda=\mathcal O_{E,v}^2.
\]
The inverse index of \(\Lambda\cap g^{-1}\Lambda\)
in \(\Lambda\) is the absolute determinant of the
graph coordinate in the Levi, hence the parabolic
height.

This follows by taking an integral basis of
the graph intersection and completing it to a
hyperbolic basis of the doubled lattice. A primitive
isotropic summand in the split or unramified
self-dual lattice admits such a completion: choose
vectors paired dually with its basis and subtract
multiples of the isotropic basis to cancel their Gram
matrix. In the unramified case the diagonal equations
use surjectivity of the integral trace, also at
residue characteristic two.

At an unmarked split pair with norm \(q\) and
\(A=B(\varpi_w)\), the Cartan representative with
elementary divisors \(j\ge k\) has height
\(q^{-|j|-|k|}\), using both members of the pair.
The overlap of the two integral matrix boxes, with
the square-root Jacobian in the local action, gives
the coefficient
\[
              A^{-j-k}q^{-|j|-|k|}.
\]
For example in a coordinate with valuation \(j\)
the matrix Jacobian factor is \(q^{-j}\),
and the overlap condition in the two covector entries
has probability \(q^{-2\max(0,-j)}\).
The double coset has Haar mass \(1\) if \(j=k\),
and mass \(q^{j-k}(1+q^{-1})\) otherwise, by counting
free lines over \(\mathcal O_v/\varpi_v^{j-k}\).
With \(x=q^{-1-s}\), \(t=A^{-1}x\), \(u=Ax\), summation
over the Cartan double cosets gives
\[
 \begin{aligned}
 &\frac1{(1-t)(1-qt)}+\frac1{(1-u)(1-qu)}-1
       +\frac{(1+q^{-1})q^2tu}{(1-qt)(1-qu)}\\
 &\hspace{12mm}=
 \frac{(1-x^2)(1-qx^2)}
      {(1-Ax)(1-A^{-1}x)(1-qAx)(1-qA^{-1}x)}.
 \end{aligned}
\]
The first two terms come from the two closed
equal-sign quadrants, with the origin subtracted once.
The last term is the strict opposite-sign quadrant.

At an unramified nonsplit place let \(q\) be the norm
in \(F_0\), so the norm in \(E\) is \(q^2\).
An integral hyperbolic basis of the standard local
plane exists because the unit norm is onto. It may be
constructed by first taking a primitive isotropic
vector and then making its integral dual vector
isotropic using the trace. The special unitary group in the hyperbolic basis is
\(\mathrm{SL}_2(F_{0,v})\) under conjugation by a suitable
diagonal matrix. Indeed determinant one forces the
diagonal entries to be fixed by conjugation and the
off-diagonal ones to be skew. Choose a skew integral
unit \(\delta\), for example \(z-\bar z\) with the residue
of \(z\) outside the fixed residue field. Conjugating by
\(\operatorname{diag}(\delta,1)\) gives the asserted
isomorphism and identifies the integral compact with
\(\mathrm{SL}_2(\mathcal O_v)\), including above two.

Let \(K_v\) be the unitary integral compact, let
\(K_v^1=K_v\cap\operatorname{SU}(2)\), and put
\(a_j=\operatorname{diag}(\varpi^j,\varpi^{-j})\), \(j\ge0\).
The determinant of \(K_v\cap a_j K_v a_j^{-1}\)
is all norm-one units. In fact the integral isometries
\(\operatorname{diag}(z,\bar z^{-1})\) with
\(z\in\mathcal O_{E_w}^{\times}\) commute with \(a_j\)
and have determinant \(z/\bar z\). A Hilbert 90
preimage of a norm-one unit can be made a unit by
dividing by a power of the fixed-field uniformizer.
In particular every unitary double coset has special
unitary Cartan representative \(a_j\) and
\[
 [K_v:K_v\cap a_jK_va_j^{-1}]
  =[K_v^1:K_v^1\cap a_jK_v^1a_j^{-1}]
  =q^{2j}(1+q^{-1})\quad(j>0).
\]
The last equality counts free lines modulo
\(\varpi^{2j}\). The identity coset has mass one.

The graph height at \(a_j\) is \(q^{-2j}\) by the
intersection lattice formula. In the split-plane
polarization the centered matrix coefficient is the
overlap of the integral box in \(E_w^2\) with its
dilation by the rank-one Levi. In the convention
\(X\mapsto\varpi^j X\), the old box is the smaller
box. The intrinsic half-density is
\(|\varpi^j|_{E_w}^{2/2}=q^{-2j}\) and the centered
splitting character is trivial. The external character
is one on \(a_j\). Thus the vacuum coefficient is
\(q^{-2j}\) in this same model.
The local sum is
therefore
\[
     1+(1+q^{-1})\sum_{j\ge1}q^{-2sj}
              =\frac{1+q^{-1-2s}}{1-q^{-2s}} .
\]

At a chosen split place, overlap of the two
determinant tests requires \(X,gX\in
\mathrm{GL}_2(\mathcal O_v)\) and thus \(g\in
\mathrm{GL}_2(\mathcal O_v)\). Conversely for every such
\(g\) the finite determinant phase cancels by the local
action checked above. The height is one, the ambient
compact has mass one, and the integral of the squared
test is exactly
\[
 \frac{|\mathrm{GL}_2(k_w)|}{q_w^4}
          =(1-q_w^{-1})(1-q_w^{-2}).
\]
The same value holds at the old squared modulus,
since each invertible matrix modulo \(w\) has equally
many lifts modulo \(w^2\) and each supported character
value has modulus one. At infinity the parabolic
height is one on the two compact groups, and the
local integral is \(\|\det(X_v)^{k_v}\|^2\).
In the Bargmann model \cite{BargmannTransform}, polar coordinates give
\[
 \frac1\pi\int_{\mathbb C}z^a\bar z^b e^{-|z|^2}\,dA(z)
      =\delta_{ab}\,a! \qquad(a,b\in\mathbb Z_{\ge0}).
\]
Applying this identity in the four matrix entries gives
\[
 \|\det(X)^{k}\|^2
  =\sum_{j=0}^k{\binom{k}{j}}^2(j!)^2((k-j)!)^2
  =k!(k+1)! .
\]

Let \(\beta=(\nu\tau)^{\rm bc}\) and let \(\xi\) be the
quadratic character of \(E/F_0\). The local formulas
give the absolute Euler product for \(\Re s>1\).
For example the nonidentity contributions at
places away from \(S_Q\) are \(O(q^{-\Re s})\) uniformly
on closed half-planes \(\Re s\ge1+\delta\).
The remaining finite local factors are constant in \(s\). The product away from \(S_Q\) is
\[
 \frac{L^{S_Q}(s,\beta^{-1})L^{S_Q}(s+1,\beta^{-1})}
 {L_{F_0}^{S_Q}(2s+1,\xi)\,\zeta_{F_0}^{S_Q}(2s+2)} .
\]
In a superscript on an \(F_0\)-function, omit the
places below \(S_Q\). At a nonsplit place \(\beta\)
is trivial on the fixed-field uniformizer, which
explains the inert factor. At each such place the local
integral has a pole at zero. We first multiply the local
identities in \(\Re s>1\), then continue the global identity
meromorphically by the Eisenstein series and the Hecke
\(L\)-functions.

The continued Eisenstein pullback may
be evaluated under the compact quotient integrals
at the holomorphic Siegel--Weil point. At zero the
local masses at the omitted places insert exactly the omitted reciprocal
denominator factors. The factorization
\(\zeta_E(s)=\zeta_{F_0}(s)L_{F_0}(s,\xi)\) and the positive
residues of the two Dedekind zeta functions give
\(L_{F_0}(1,\xi)>0\). Hence the denominator
\(L_{F_0}(1,\xi)\zeta_{F_0}(2)\) is nonzero. We obtain
\begin{equation}\label{eq:determinant-marked-ratio-product}
 |\Lambda_Q(\tau)|^2
    =D_p L^{S_Q}(0,\beta^{-1})L^{S_Q}(1,\beta^{-1}),
 \qquad D_p>0 ,
\end{equation}
where \(D_p\) depends only on the original field,
Haar and real test at \(p\). With the stated probability
real measures and unscaled Bargmann test it is
\(v_2\prod_{v\mid\infty} k_v!(k_v+1)!/
(2L_{F_0}(1,\xi)\zeta_{F_0}(2))\).
Using the fixed normalization of the theta vector
throughout multiplies this constant by a fixed
positive factor. The same normalization is used
with and without \(Q\).

For a twist of exact support \(Q\), the conductor
of \(\beta^{-1}\) contains both members of every
marked pair with exponent one. The old factors are
fixed, since \(p\) is ramified at each old place
and the auxiliary support is disjoint. The archimedean
gamma factors are \(\Gamma_{\mathbb C}(s+c_v)\) and
are finite and nonzero at zero and one. Each new split
pair contributes \(q_w^2\) to the conductor norm, so its square
root contributes \(q_w\). The functional equation for the completed
Hecke \(L\)-function has a root number of modulus one. Since
\(\beta\) is unitary, the absolute values at one for \(\beta\)
and \(\beta^{-1}\) agree. Thus \cite[\S\S2.5, 4.4--4.5]{TateThesis}
gives
\[
  |L(0,\beta^{-1})|=D'_p q_Q |L(1,\beta^{-1})| ,
  \qquad D'_p>0.
\]
In this calculation the omitted factors of the full
Hecke function at the exact ramified support are all
one.

Nonvanishing at one for the nontrivial unitary
Hecke character follows from the usual Hecke
nonvanishing theorem. It also follows by applying
\(3+4\cos\theta+\cos(2\theta)\ge0\) to the logarithmic
Euler products for \(\zeta_E(s),L(s,\beta^{-1})\),
and \(L(s,\beta^{-2})\) as \(s\downarrow1\), since
\(\beta^{-2}\) has nonzero infinity weights. These
facts give \(\Lambda_{\varnothing}(1)\ne0\) and
\begin{equation}\label{eq:determinant-marked-ratio}
 \frac{|\Lambda_Q(\tau)|^2}{|\Lambda_{\varnothing}(1)|^2}
   =q_Q\left|
       \frac{L^{S_Q}(1,((\nu\tau)^{\rm bc})^{-1})}
            {L^{S_\varnothing}(1,(\nu^{\rm bc})^{-1})}
       \right|^2 .
\end{equation}
For an unramified enlargement at a new split place \(w\), put
\(q=q_w\), \(A=\beta(\varpi_w)\), and \(t=(qA)^{-1}\).
To compare the periods themselves, take each subspace \(U\subset k_w^2\)
of dimension \(i\) and choose \(h_U\) with
\[
 h_U\mathcal O_w^2=\{y\in\mathcal O_w^2:\bar y\in U^\perp\}.
\]
The local target action on the vacuum is \((qA)^i\) times the indicator
of integral matrices \(X\) such that \(U\subset\ker\bar X^{\mathsf T}\).
Indeed the lattice has index \(q^i\), and its columns satisfy precisely
the displayed reduction condition. Multiply this translate by
\((-t)^i q^{\binom i2}\) and sum over \(U\). If
\(c=\dim\ker\bar X^{\mathsf T}\) equals \(0,1,2\), the resulting
values are respectively \(1,\ 1-1,\ 1-(q+1)+q\).
Thus the sum is the new test \(\mathbf 1_{\mathrm{GL}_2(\mathcal O_w)}\).
In the original Haar integral defining \(\Lambda_Q(\tau)\), each target
translate has the same integral by right invariance of the quotient
measure. The dimensions \(0,1,2\) occur with multiplicities
\(1,q+1,1\), so
\[
 \Lambda_{Q\cup\{w\}}(\tau)
   =\bigl(1-(q+1)t+qt^2\bigr)\Lambda_Q(\tau)
   =(1-q^{-1}A^{-1})(1-A^{-1})\Lambda_Q(\tau).
\]
Since \(|A|=1\), the corresponding multiplier of the squared period is
\begin{equation}\label{eq:rank-two-euler-deletion}
  (1-A)(1-A^{-1})(1-q^{-1}A)(1-q^{-1}A^{-1}).
\end{equation}
This also follows by deleting the split Euler factors at \(s=0,1\)
in \eqref{eq:determinant-marked-ratio-product}. Both identities hold
when the multiplier vanishes.

\subsubsection{Integral coefficients of the rank-two norm}
\label{sec:rank-two-integral-coefficients}

\sectionopening{In this subsection, we express the norm of Section~\ref{sec:rank-two-doubling-local-integrals} in the original finite coordinates.}

Let \(h_c\) be representatives in
\eqref{eq:determinant-marked-period}. For
\(y\in\mathrm{GL}_2(\mathcal O_E/\mathfrak m)\), let
\(\widetilde y\) be the split integral lift in the
original coordinates at the marked places, with
identity components elsewhere, and set
\(h_{c,y}=h_c\widetilde y\), \(u_{c,y}=\det h_{c,y}\).
Let \(K^{\rm pt}_{Q,1}(h)\) be the kernel at the same
modulus with the point indicator of the identity and
with \(\tau=1\). Expand the determinant character
as the sum of the point indicators at invertible
matrices \(y\), weighted by
\(\chi_{\mathfrak m}(\det y)\). Translation of the
identity indicator by \(\widetilde y\) on the target
is exactly this weighted indicator at \(y\), by
the displayed split action. Twisting the two group
characters from \(\nu\upsilon|_{U(1)}\) to \(\alpha\)
then multiplies the point kernel at \((1,h_{c,y})\)
by \(\tau(u_{c,y})\). Thus
\[
 \Lambda_Q(\tau)=
    \sum_{c,y}\frac{K^{\rm pt}_{Q,1}(h_{c,y})\tau(u_{c,y})}
                    {|\operatorname{Aut}(h_c,K_2)|}.
\]
The stabilizer order here divides \(C_G\), by reduction
at an old odd completely split place as in the
preceding subsection.

Use the fixed nonzero integral-jet scale
\[
 s_p=(M^2)^{8f}s_{\rm vac}^{4}
           (M^2d_Ks_{\rm jet})^{2\sum_v k_v}
\]
for the original rank-two point test at modulus
\(\mathfrak m\). Section~\ref{sec:marked-both-norm-jets} gives
\[
 \iota(s_p K^{\rm pt}_{Q,1}(h_{c,y}))
       \in\mathcal O_{\overline{\mathbb Q}_\ell}
     \qquad(\ell\nmid q_Q)
\]
at every coefficient embedding, with the same \(s_p\)
for all \(Q,c,y\).

Set
\[
 a_{c,y}(Q)=
   \frac{C_Gs_p K^{\rm pt}_{Q,1}(h_{c,y})}
        {|\operatorname{Aut}(h_c,K_2)|}.
\]
Its coefficients are integral away from \(q_Q\) by this jet bound. With \(i,j\) ranging over the pairs
\((c,y)\), the squared norm system is
\[
 F_{p,Q}(\tau)=|C_Gs_p\Lambda_Q(\tau)|^2
      =\sum_{i,j}a_i(Q)\overline{a_j(Q)}\,\tau(u_i u_j^{-1}).
\]
The conjugate coefficients are integral by applying
the bound at the conjugate embedding. Formula
\eqref{eq:determinant-marked-ratio} gives its
exact-support ratio, with the same scale \(s_p\)
on numerator and denominator.

\subsection{The integral trace algebra on the auxiliary levels}
\label{sec:integral-raised-traces}

\sectionopening{In this subsection, the attachment of Section~\ref{sec:cofinite-spherical-galois}
identifies traces with Hecke data at a cofinite set of primes. We use
the integral Hecke action there to place traces at all Galois elements
in one coefficient algebra.}

Fix a coefficient embedding above \(\ell\) and any of the
finitely raised levels under consideration. The prescribed type
and the characters at the old and twist places stay fixed.
Raising changes the invariance conditions only at auxiliary
split places away from \(\ell\). Write \(V_{\rm orig}\subset V_{\rm raised}\)
for the corresponding spaces and \(L_{\rm orig},L_{\rm raised}\)
for their Weyl lattices in the common transported gauge. Then
\[
 L_{\rm orig}=V_{\rm orig}\cap L_{\rm raised},\qquad
 V_{\rm orig}\cap aL_{\rm raised}=aL_{\rm orig}\quad(a\ne0).
\]
The second equality follows by dividing by the scalar \(a\) in
\(V_{\rm orig}\).
On the ambient integral space all local translations
supported away from \(\ell\) preserve this gauge. In fact
the gauge of a value at a point is read in the transported
coordinates of that point at the places above \(\ell\).
Right translating by a point with identity components above
\(\ell\) changes neither those coordinates nor the list of
points where the gauge is bounded. The finite local sums
that preserve the raised invariants therefore act on the
raised integral lattice.

Index the eigenspaces by the systems of spherical Hecke
eigenvalues at almost all split places, identifying systems that agree
away from a finite set. For such a system \(x\),
let \(W_x\) be the space of forms with these eigenvalues at almost
all split places. For either level \(V\) its contribution is
\(V\cap W_x\). Thus the inclusion of levels induces
\[
 V_{\rm orig}\cap W_x\ \subseteq\ V_{\rm raised}\cap W_x .
\]
Let \(Y=\{x:V_{\rm raised}\cap W_x\ne0\}\); it is finite by
finite dimensionality and orthogonality of distinct systems.
Local translations at the auxiliary places preserve each \(W_x\)
since they commute with the spherical operators at all other places.
Define \(\mathbb T\) to
be the ring of functions \(Y\to\overline{\mathbb Q}_\ell\)
whose diagonal operators preserve the raised integral lattice.
It contains the scalar valuation ring. It is closed in the
product of the coefficient topologies: for each vector in
the integral lattice and each gauge-coordinate test, the
result of the diagonal operator is a continuous linear
function of the finitely many scalars. The condition that
this result be in the valuation ring is closed, and the
intersection of all these conditions is closed. This
argument uses the original gauge at every class point,
so it is valid with stabilizers as well.

Choose a basis of each \(V_{\rm raised}\cap W_x\).
Away from the finite union of the exceptional places of these
basis vectors and the levels, the spherical operators act on each
summand by its prescribed scalars. At every such split
\(w\nmid\ell\), the minuscule operators are finite sums of the
integral translations above, so their scalar functions on \(Y\)
belong to \(\mathbb T\). Here the auxiliary primes have already been
fixed; this cofinite set is used for the subsequent Frobenius comparison.
The coefficients of the normalized
Hecke polynomial are integral multiples of these
operators, with powers of \(q_w\) as in
Section~\ref{sec:cofinite-spherical-galois}.
Fix \(g\in G_E\). The cofinite Frobenius comparison
for each member of \(Y\), and Chebotarev,
approximate the coefficients of
\(\det(X-R_x(g))\) simultaneously, for all \(x\in Y\),
by these Hecke coefficients.

Indeed for any required
precision, continuity gives an open normal subgroup
on whose coset at \(g\) the coefficients agree to that
precision. The functions are conjugacy invariant.
Chebotarev's theorem \cite[Theorem~8.31]{MilneANT} gives
positive density for the conjugacy class in the finite quotient.
The primes of \(E\) of residue degree greater than one
over their rational primes have zero density, so one can
take prime norm and hence split places over \(F_0\),
excluding the finite raised and bad levels.
Closedness now gives each coefficient function in
\(\mathbb T\).

For an integral character \(a\), putting \(N_x=aR_x\)
multiplies the coefficient of \(X^{n-i}\) by \(a(g)^i\);
hence these twisted characteristic coefficients also
belong to \(\mathbb T\). In particular \(x\mapsto
\operatorname{tr}(N_x(g))\) belongs to \(\mathbb T\)
for every \(g\), including products involving the selected
tame generators and Frobenius lifts. The trace functions
used below are integral linear combinations of these.
For instance expansion of \(p\) in monomials writes
\[
 \operatorname{tr}\bigl(p(N_x(\phi))(N_x(\tau)-1)N_x(g)\bigr)
 =\sum_i p_i\bigl(\operatorname{tr}(N_x(\phi^i\tau g))
                     -\operatorname{tr}(N_x(\phi^i g))\bigr).
\]
All of these diagonal operators commute with the local
translations preserving the decomposition into
outside-level eigensystems. Thus the raised local comparison
uses the same integral endomorphism ring and original
invariant lattice throughout.

\section{Hecke operators and the common trace coefficient}
\label{sec:hecke-trace-comparison}

\sectionopening{In this section, we identify the tame and Frobenius operators in the algebra of
Section~\ref{sec:integral-raised-traces}. Spherical compatibility gives a
common Hecke coefficient to which the Fitting and trace arguments of
Section~\ref{sec:trace-determinant-specialization} apply.}

\subsection{Tame and Frobenius operators at a raised prime}
\label{sec:raised-tame-frobenius}

\sectionopening{In this subsection, we represent tame inertia and Frobenius by operators on the
\(K_1\)-invariants at the same split place. The resulting trace
identities refine the integral trace comparison of
Section~\ref{sec:integral-raised-traces} by retaining the local finite
type.}

Fix a coefficient prime \(\ell\), a chosen split place \(w\nmid\ell\)
off the original level, and a congruence depth \(\nu\). Write \(k=k_w\),
\(q=|k|\), \(H=\mathrm{GL}_n(k)\), \(K=\mathrm{GL}_n(\mathcal O_w)\),
and \(K_1=\ker(K\to H)\). At \(w\) the original level is \(K\)
and the raised level is \(K_1\). The other local factors stay fixed.
We assume \(\ell^\nu\mid q-1\). Choose the uniformizer \(\varpi\)
with local Artin class the geometric Frobenius lift \(\phi\).
Let \(u\) be a unit with local Artin class that of the chosen tame
generator \(\tau\), and let \(\lambda:k^\times\to A=\mathbb Z/\ell^\nu
\mathbb Z\) be the chosen homomorphism with \(\lambda(\bar u)=1\).
Put \(d=\mathrm{diag}(\bar u,1,\ldots,1)\).

Write \(\rho\) for the \(H\)-action on the raised space and
\(\mathcal A\) for the integral endomorphisms of its lattice.
The raised lattice is the relevant invariant space in the ambient
integral lattice on which all translates at \(w\) act. Section~\ref{sec:integral-raised-traces} gives the
integral diagonal trace action on this same lattice.
The outside-level eigensystems decompose the raised space over
characteristic zero, and the local operators at \(w\) preserve each
summand.

On every raised system \(x\) use its semisimple attachment
\(R_x\) and the full split-place comparison from
Section~\ref{sec:inertial-labels}. At a split level place this
comparison follows from the same split base change on each
constituent of the eigenvector. The cofinite comparison of
Section~\ref{sec:cofinite-spherical-galois} identifies the
semisimple attachments of all constituents with system \(x\).
Choose the normalization \(N_x=aR_x\), where \(a(\tau)=1\).
For each Galois element \(g\), write
\[
 F_x=N_x(\phi),\qquad T_x=N_x(\tau),\qquad M_x=N_x(g),
\]
and let \(C_p,D_p\in\mathcal A\) be the diagonal operators
whose entries for an integral polynomial \(p\) are
\[
 C_p(x)=\operatorname{tr}(p(F_x)M_x),\qquad
 D_p(x)=\operatorname{tr}(p(F_x)(T_x-1)M_x).
\]
All scalars are evaluated at the same embedding.

Let \(\bar P\subset H\) be the stabilizer of \(ke_1\),
\(J\subset K\) its inverse image, and \(I_1\subset K\)
the inverse image of the upper unitriangular group.
For a character \(\psi\) of \(A\), put \(\chi=\psi\circ\lambda\).
On the \(H\)-type \(\chi\circ\det\), the inverse determinant
twist has a \(K\)-fixed vector. Its parameter is spherical.
Twisting back gives zero monodromy, and \(\tau\) acts on
the entire Galois representation by \(\psi(1)\), the eigenvalue
of \(\rho(d)\) on the same type.

Consider now the \(J\)-type \(j\mapsto\chi(\bar j_{11})\)
with \(\chi\ne1\). In an irreducible local constituent \(\pi\),
finite Frobenius reciprocity gives a common constituent of
\(\pi^{K_1}\) and \(\operatorname{Ind}_{\bar P}^H(\chi\boxtimes1)\).
The latter embeds into the Borel induction from
\((\chi,1,\ldots,1)\) by transitivity of induction.
Write \(\pi\) as a subquotient of an induction from its
supercuspidal support. Iwasawa decomposition and exactness of
compact invariants give the \(K_1\)-invariants of that induction
as finite induction from the corresponding principal-kernel
invariants of its factors.

A nonzero principal-kernel invariant space of a supercuspidal
factor is the finite cuspidal representation in its depth-zero
compact-induction description
\cite[Propositions~6.6 and~6.8]{MoyPrasadJacquet}. Indeed, in a block of
rank \(b\), write \(K_b=\mathrm{GL}_b(\mathcal O_w)\) and take
Cartan representatives \(s=\mathrm{diag}(\varpi^{v_1},\ldots,
\varpi^{v_b})\), with \(v_1\le\cdots\le v_b\), modulo
\(E_w^\times K_b\) on the left and \(K_b\) on the right.
For any strict cut \(v_i<v_{i+1}\), the reduction of
\(K_b\cap sK_{b,1}s^{-1}\) contains the upper rectangular
unipotent radical at that cut, since conjugation by \(s^{-1}\)
multiplies the entry in covector \(a\le i\), column \(b'>i\), by
\(\varpi^{v_{b'}-v_a}\). The intersection is the same for
\(s k_0\), \(k_0\in K_b\), because \(K_{b,1}\) is normal in
\(K_b\). Cuspidality forces the value of every
\(K_{b,1}\)-invariant vector at those cosets to vanish.
The central Cartan class gives the finite cuspidal factor.

\subsubsection{The restriction to the tame subgroup}
\label{sec:raised-prime-tame-restriction}

\sectionopening{In this subsection, we calculate the tame subspace using the local Hecke data of Section~\ref{sec:cofinite-spherical-galois}.}

Now use permutation representatives in finite Mackey theory
between the Borel and the block parabolic. For each representative,
the intersection in each conjugated Levi block contains the
unipotent radical of a Borel of that block. A finite cuspidal of
rank greater than one has no such invariants, because that radical
contains the radical of a proper parabolic. Thus every block has
rank one. Comparing the characters on the diagonal torus gives
the tuple \((\chi,1,\ldots,1)\), up to permutation. The ramified
factor occurs once. Unramified twists preserve its restriction to
\(\mathcal O_w^\times\), so its segment has length one and lies on
a separate cuspidal line. The classification by segments and the
product over distinct lines give
\[
 \pi=\operatorname{Ind}_{P}^{\mathrm{GL}_n(E_w)}
                    (\chi_0\boxtimes\pi_1)
             \quad\text{with normalized induction},
\]
where \(P\) is the stabilizer of the first coordinate line,
\(\chi_0|_{\mathcal O_w^\times}=\chi\) via reduction, and
\(\pi_1\) has all-unramified rank-one support
\cite[Theorem~6.1 and Proposition~8.6, pp.~188, 197]{ZelevinskyInducedII}.

Apply finite Mackey theory to \(\bar P\backslash H/\bar P\).
For \(n\ge2\) the two representatives are \(1\) and \(s=(12)\).
Choose \(b\in k^\times\) with \(\chi(b)\ne1\). The element
\(h=\operatorname{diag}(1,b,1,\ldots,1)\) belongs to
\(\bar P\cap s\bar P s^{-1}\) and acts trivially by the prescribed
character \(j\mapsto\chi(j_{11})\). On the conjugated inducing
representation it acts by \(\chi(b)\), since
\(s^{-1}hs=\operatorname{diag}(b,1,\ldots,1)\) acts on the
first block alone. The intertwining space for this coset is
therefore zero. The identity coset gives
\(\pi_1^{\mathrm{GL}_{n-1}(\mathcal O_w)}\).
In particular \(\pi_1\) is spherical and evaluation at 1
is injective on the required \(J\)-type.
For \(n=1\) there is only \(\chi_0\) and the evaluation is immediate.

Set \(t=\mathrm{diag}(\varpi,1,\ldots,1)\) and let \(U\)
be the unnormalized operator of \(I_1tI_1\).
For \(b\in k^{n-1}\), put
\(u_b=\left(\begin{smallmatrix}1&\widetilde b\\0&I_{n-1}\end{smallmatrix}\right)\).
Both \(I_1\cap tI_1t^{-1}\) and \(J\cap tJt^{-1}\) impose
precisely the extra divisibility by \(\varpi\) on the first
covector off-diagonal entries. Thus the cosets are \(u_btI_1\) and \(u_btJ\), respectively. The \(J\)-character agrees with
its \(t\)-conjugate on the intersection because the \((1,1)\)
entry is unchanged. Left multiplication by \(j\in J\) permutes
the cosets and contributes its character to each term, so \(U\)
preserves the type. In the induced model every term has value
\[
 f(u_bt)=q^{-(n-1)/2}\chi_0(\varpi)f(1).
\]
There are \(q^{n-1}\) terms. Evaluation at 1 therefore shows
that the \(U\)-scalar is \(q^{(n-1)/2}\chi_0(\varpi)\).

Both blocks have zero monodromy, and the complementary block
has trivial inertia. On the unique \(\psi(1)\)-inertia line the
Frobenius scalar after the twist \(|\det|^{(1-n)/2}\) is
\(q^{(n-1)/2}\chi_0(\varpi)\). Frobenius semisimplification
preserves this scalar on the one-dimensional line. Hence
\(T_x-1\) acts only on this line, where \(F_x\) has the scalar
of \(\widetilde U=a(\phi)U\). For arbitrary \(g\), on the given
\(J\)-type the operator \(D_p\) is \(p(\widetilde U)D_1\).
This and the determinant-type calculation apply on the
corresponding types of every raised eigensystem, by taking
irreducible components.

For an integer-valued weight \(f\) on \(A\), define
\[
 \begin{aligned}
 L_J(f)&=\sum_{k\in\bar P}f(\lambda(k_{11}))\rho(k),&
 L_H(f)&=\sum_{h\in H}f(\lambda(\det h))\rho(h),\\
 B(f)&=p(\widetilde U)L_J(f).
 \end{aligned}
\]
Left multiplication by \(I_1\) preserves the line weight, so
the image of \(L_J(f)\) is \(I_1\)-fixed. The translates in
the coset sum \(U\) act on the ambient integral lattice, and
their sum on \(I_1\)-invariants preserves those invariants.
As \(K_1\subset I_1\), \(B(f)\) is an integral operator on
the raised lattice made from translates at \(w\).
Let \(\mathcal E(f)=B(f)D_1-L_J(f)D_p\). Fourier expansion
in \(A\) and the evaluations on the two types give
\[
 L_H(f)D_p=(\rho(d)-1)L_H(f)C_p,\qquad
 \mathcal E(f(\cdot-n!)-f)=0.
\]
The weight \(\psi^{-1}\) has image in the \(\psi\)-type, and
its coefficient in \(f(\cdot-n!)-f\) is multiplied by
\(\psi(n!)-1\). The equality is
tested in characteristic zero between the integral operators.

Let \(\omega:A\to\mathbb Z\) give the signed representatives.
Taking \(f(s)=\omega(s)(\omega(s)+n!)\) gives
\(f(s-n!)-f(s)\equiv-2n!\,\omega(s)\pmod{\ell^\nu}\), so
\(2n!\mathcal E(\omega)\in\ell^\nu\mathcal A\).
Let \(\sigma\) be a reduction homomorphism on \(\mathcal A\)
which kills every \(X\) with \(2n!X\in\ell^\nu\mathcal A\).
For example, use reduction modulo \(\ell^\nu/(2n!)\) when
that quotient belongs to the coefficient valuation ring.
Write \(\mathcal N_w=\sum_{h\in H}\rho(h)\).
The determinant identity with the constant weight gives
\(\mathcal N_wD_1=0\) exactly.

Choose representatives \(r_s\) with \(r_s\bar P\) running
over the lines, and set
\[
 C=\sum_s\rho(r_s),\quad C^\vee=\sum_s\rho(r_s^{-1}),\quad
 \partial=-CB(\omega)C^\vee.
\]
Write \(hr_s=r_{hs}k_{h,s}\) with \(k_{h,s}\in\bar P\).
In the group algebra the coefficient of \(h\) in
\(CL_J(\omega)C^\vee\) is
\(\sum_s\omega(\lambda((k_{h,s})_{11}))\).
The product \(\prod_s(k_{h,s})_{11}\) is a homomorphism in
\(h\) by the coset cocycle identity and is independent of the
representatives because their changes telescope.
On \(\operatorname{diag}(b,1,\ldots,1)\) the product is \(b\).

For each line other than \(ke_1\) choose a representative
vector with its first nonzero coordinate among coordinates
2 through \(n\) equal to 1. The diagonal element preserves
this normalization, so the only contribution is that of
\(ke_1\). A transvection has residue-characteristic order,
prime to \(|k^\times|\), and therefore contributes 1.
These elements generate \(H\), so the product is the
determinant. It follows that
\[
 CL_J(\omega)C^\vee\equiv L_H(\omega),\qquad
 (\rho(d)-1)L_H(\omega)\equiv-\mathcal N_w
                          \pmod{\ell^\nu\mathcal A}.
\]
The second congruence uses
\(\omega(s-1)-\omega(s)\equiv-1\pmod{\ell^\nu}\).

As the diagonal operators commute with the local ones, we get
\[
 \sigma(\partial D_1)=\sigma(\mathcal N_w C_p).
\]
If \(p(X)=(X-q^b)H_0(X)\), with \(b\ge0\) and \(H_0\) integral,
then \(q^b\equiv1\pmod{\ell^\nu}\) and
\(\sigma(\partial D_1)=\sigma(\mathcal N_w C_{(X-1)H_0})\).
The operator \(\partial\) is independent of \(g\) and uses
the original unnormalized norm on the full raised lattice.
At every selected place the argument uses the same depth
and reduction, with the hypotheses stated at the start of
the subsection.

\subsubsection{Integral clearing from the tame action}
\label{sec:raised-prime-integral-clearing}

\sectionopening{In this subsection, we use the tame restriction of Section~\ref{sec:raised-prime-tame-restriction} to pass to integral vectors.}

For use with clearing, suppose an integral endomorphism
\(\Psi\) and scalar \(c\) satisfy
\[
 \sum_{k\in\bar P}\rho(k^{-1})\Psi\rho(k)=c\,1.
\]
Let \(\mathcal N_{\mathrm{all}}\) be the product of the selected
full norms, including \(\mathcal N_w\), and suppose the
spherical annihilation on the supported original systems gives
\(\delta\mathcal N_{\mathrm{all}}B(1)=0\), with \(1\) the
constant weight. For \(h\in H\) set
\(A_h=\sum_s\omega(\lambda((k_{h,s})_{11}))\rho(r_s^{-1})\).
The equations
\[
 B(f)\rho(k)=B(f(\cdot-\lambda(k_{11}))),\qquad
 r_{hs}^{-1}h=k_{h,s}r_s^{-1}
\]
and the signed weight congruence give
\[
 \partial(\rho(h)-1)\equiv C B(1) A_h\pmod{\ell^\nu\mathcal A}.
\]
Here the difference of the weights at \(k_{h,s}\) is
congruent to the negative of its logarithm.

The double-coset
calculation for the trivial \(J\)-character gives
\(\rho(k)B(1)=B(1)\). Applying the identity for \(\Psi\)
to \(B(1)\) yields \(c CB(1)=\mathcal N_w\Psi B(1)\).
Set \(Z=\Psi B(1)A_h\). Then
\[
 \sigma\bigl(c\partial(\rho(h)-1)\bigr)=\sigma(\mathcal N_w Z).
\]
Before applying \(C\) to that identity for \(\Psi\), multiply
on the left by \(\delta\mathcal N_{\mathrm{all}}\). Norm
invariance gives
\[
 c\delta\mathcal N_{\mathrm{all}}B(1)
       =|\bar P|\delta\mathcal N_{\mathrm{all}}\Psi B(1).
\]
The left side vanishes. Integral endomorphisms have no integer
torsion, so \(\delta\mathcal N_{\mathrm{all}} Z=0\).

\subsection{Spherical root chains on the original level}
\label{sec:marked-spherical-root-chain}

\sectionopening{In this subsection, we factor the normalized spherical polynomial into successive roots in
the pro-unipotent Iwahori space. The construction preserves the
original spherical vector and keeps the local normalization used in
Section~\ref{sec:raised-tame-frobenius}.}

In this subsection \(r\) is the local rank and \(t\) is the length
of the specified chain of roots. Let \(K_0=\operatorname{GL}_r(\mathcal O_w)\) with
residue field of size \(q\), and use the fixed ordered
coordinates and uniformizer \(\varpi\) at the
auxiliary place. Let \(I_1\subset K_0\) be the
pro-unipotent Iwahori. Work in the given smooth
unitary representation with positive invariant
pairing \(B\), conjugate linear in the first
argument. Let \(x\ne0\) be the original
\(K_0\)-fixed eigenvector, with eigenvalues \(t_j\)
for the unnormalized spherical coset sums of
\(\operatorname{diag}(\varpi I_j,I_{r-j})\).

The polynomial is
\[
  P(X)=\sum_{j=0}^r a_jX^{r-j},
  \qquad a_j=(-1)^j q^{j(j-1)/2}t_j,\quad t_0=1 .
\]
Put \(d=\operatorname{diag}(\varpi,1,\ldots,1)\).
The operator \(U\) in the derivative congruence is
the unnormalized \(I_1\)-double-coset sum of
\(d\). On \(I_1\)-fixed vectors, it is
\(q^{r-1} M_{I_1}\rho(d)M_{I_1}\), where \(M_{I_1}\)
is probability Haar averaging.
Indeed \(I_1\cap d I_1d^{-1}\) imposes the
vanishing modulo \(\varpi\) of the off-diagonal
entries in the first covector, giving index \(q^{r-1}\).
The adjoint is
\(U^\dagger=q^{r-1}M_{I_1}\rho(d^{-1})M_{I_1}\).

For \(m,j\ge0\), let \(T_{m,j}\) be the sum of
\(\rho(g)x\) over the lattices \(L=g\mathcal O_w^r\)
between \(\varpi\mathcal O_w^r\) and
\(\mathcal O_w^r\), of colength \(j\), containing
the first \(m\) coordinate vectors. A representative
\(g\) gives a well-defined vector because \(x\) is
\(K_0\)-fixed. In particular \(T_{0,j}=t_jx\).
Put \(T_j=T_{1,j}\).
These vectors are fixed by \(I_1\), which
permutes the relevant lattice sets.

The interval of lattice sums gives a forward
recursion. For each residue covector \(\xi\) with first
entry \(1\), take \(n_\xi\in I_1\) the identity
with first covector lifted from \(\xi\).
For a lattice in \(T_{0,j+1}\), its occurrence in
\(n_\xi^{-1}dT_j\) means that its reduction lies in
the hyperplane \(\xi=0\). To check the condition,
\(n_\xi L\) must have first residue coordinate zero;
then \(d^{-1}n_\xi L\) is integral, contains
\(\varpi\mathcal O_w^r\) and contains \(e_1\)
since \(n_\xi L\supset\varpi\mathcal O_w^r\).
The colength has dropped by one.
There are no such covectors if \(L\) contains \(e_1\).
Otherwise the requirement that \(\xi\) vanish
on a subspace of dimension \(r-j-1\) and take
value \(1\) on \(e_1\) leaves \(j\) free
coordinates, hence \(q^j\) covectors. Applying
\(M_{I_1}\), which kills the action of each
\(n_\xi^{-1}\) on the left, gives
\begin{equation*}\tag{SC1}\label{eq:display-sc1}
             U T_j=q^j(t_{j+1}x-T_{j+1}) .
\end{equation*}
In this notation \(T_0=x\) and \(T_r=0\).

For the inverse count use the representation
\(\rho'(g)=\rho((g^{\mathsf T})^{-1})\).
Under duality the lattice \(L\) becomes
\(L^\vee=(g^{\mathsf T})^{-1}\mathcal O_w^r\)
for the standard integral bilinear pairing.
For \(L\) containing the first \(m\) vectors,
the first \(m\) dual coordinates are integral.
With
\(C_m=\operatorname{diag}(I_m,\varpi^{-1}I_{r-m})\),
the lattice \(C_m^{-1}L^\vee\) is between
\(\varpi\mathcal O_w^r\) and \(\mathcal O_w^r\),
contains those same coordinate vectors,
and its colength is \(r-m-j\).
This is a bijection, by applying duality
and the inverse diagonal scaling.
It proves
\[
 T'_{m,j}=\rho(C_m)T_{m,r-m-j},
\]
where primes refer to \(\rho'\).
In the forward count for \(\rho'\) test by
the linear map \(\Psi=M_{I_1}\rho(C_1^{-1})\).

For every first-covector unipotent \(n_\xi\) of
that count, \(C_1^{-1}n_\xi^{\mathsf T}C_1\)
is in \(I_1\): its off-diagonal first-column
entries are multiplied by \(\varpi\).
Hence \(\Psi\rho'(n_\xi^{-1})=\Psi\),
as required in the same hyperplane count.
Use \(d=C_0^{-1}C_1\). For \(1\le i<r\),
take the dual colength \(j=r-1-i\).
Replacing each of the three dual sums by
its original counterpart gives
\begin{equation*}\tag{SC2}\label{eq:display-sc2}
 U^\dagger T_i
   =q^{r-1-i}\bigl(q^{-(r-1)}t_i U^\dagger x-T_{i-1}\bigr).
\end{equation*}
At the end, \(T_{r-1}\) is the single lattice
of \(C_1^{-1}\), and \(t_r x=\rho(\varpi I_r)x\).
Thus \(t_r\ne0\),
\[
 U^\dagger x=q^{r-1}t_r^{-1}T_{r-1},
 \qquad U T_{r-1}=q^{r-1}t_rx,\qquad
 U U^\dagger x=q^{2r-2}x .
\]
Write \(P_i(X)=\sum_{j=0}^i a_j X^{i-j}\).
The recursion \(P_{i+1}=XP_i+a_{i+1}\) and \eqref{eq:display-sc1} give
the following identities.

\begin{lemma}[The spherical root relation]\label{lem:marked-spherical-annihilation}
For the marked spherical vector \(x\), the Hecke operator \(U\), and
its polynomials \(P_i\), one has
\[
 P_i(U)x=(-1)^i q^{\binom i2}T_i\quad(0\le i\le r),\qquad P(U)x=0 .
\]
\end{lemma}

For \(1\le i\le r\), \eqref{eq:display-sc2} and the endpoint
identity give
\begin{equation*}\tag{SC3}\label{eq:display-sc3}
 U^\dagger P_i(U)x
      =a_i q^{-i} U^\dagger x
        +q^{r-2}P_{i-1}(U)x .
\end{equation*}
For \(i=r\) both terms on the right cancel,
using the formula for \(U^\dagger x\).
Put \(P_{r+1}(X)=XP_r(X)\). For any scalar \(c\), set
\(D_i(X)=(P_i(X)-P_i(c))/(X-c)\) for \(0\le i\le r+1\).
Then \(D_{i+1}=P_i+cD_i\) for \(0\le i\le r\).
By \eqref{eq:display-sc3}, induction gives
\[
 U^\dagger D_{i+1}(U)x
    =q^{-i}P_i(qc)U^\dagger x
         +q^{r-2}D_i(U)x,\qquad 0\le i\le r .
\]
The case \(i=0\) is \(D_1=1\), \(D_0=0\).
In the step use
\(q^{-i}P_i(qc)=a_i q^{-i}
          +c q^{-(i-1)}P_{i-1}(qc)\).

If \(P(c)=0\), put \(z=D_r(U)x\).
Since the constant term of \(P\) is nonzero,
\(c\ne0\). The divided difference identity
and \(P(U)x=0\) give \(Uz=cz\) and
\[
 cU^\dagger z=q^{-r}P(qc)U^\dagger x+q^{r-2}z .
\]
Pair this last identity first with \(U^\dagger x\)
in the first variable. From \(UU^\dagger x=q^{2r-2}x\)
one obtains
\[
        c(q^r-1) B(x,z)=P(qc) B(x,x).
\]
Pairing with \(z\) in the second variable instead
and substituting this equality gives
\[
 (|c|^2-q^{r-2}) B(z,z)=
       \frac{|P(qc)|^2}{q^r(q^r-1)}B(x,x).
\]
Since \(x\ne0\) and \(B\) is positive definite, \(B(x,x)>0\).
If \(P(qc)\ne0\), the first identity gives \(z\ne0\). The second,
with \(B(z,z)>0\), then gives \(|c|^2>q^{r-2}\).

If \(P(qc)=0\), the first identity gives
\(B(x,z)=0\), and the operator identity
gives \(U^\dagger z=q^{r-2}c^{-1}z\).
Therefore \(B(U^j x,z)=0\) for every \(j\),
by moving the adjoint. Since \(z\) is a
polynomial in \(U\) applied to \(x\), it is
orthogonal to itself, and \(z=0\).
Thus when \(c,qc\) are both roots,
\((P/(X-c))(U)x=0\).
Suppose now \(P(X/a)\) is
\(\prod_{i=0}^{t-1}(X-q^i)\,R(X)\),
with \(a\ne0\). Let \(H\) be any polynomial divisible by \(R\).
At the auxiliary prime indexed by \(j\) we use the normalized
annihilating polynomial \(H_j\) constructed from the complementary
factors in Section~\ref{sec:triangle-unit-input}.
The minimal polynomial of \(U\) on the cyclic
space \(\mathcal C=\mathbb C[U]x\)
divides \(P/(X-q^i/a)\) for every \(i<t-1\),
by the calculation for adjacent roots.

The roots in this set are distinct.
Taking the greatest common divisor cancels
one copy of each such factor from \(P\).
Thus \((aU-q^{t-1})R(aU)\) kills
\(\mathcal C\), and so does
\(p(aU)\) for \(p(X)=(X-q^{t-1})H(X)\).
The space \(\mathcal C\) is spanned by
\(T_0,\ldots,T_{r-1}\) and is stable under
\(U^\dagger\) by \eqref{eq:display-sc2}.
The adjoint of \(p(aU)\) applied to \(x\)
belongs to \(\mathcal C\) and is orthogonal
to it, hence is zero. For every \(I_1\)-fixed
\(y\), therefore, \(B(x,p(aU)y)=0\).
This is the orthogonality required for the
operator with prescribed congruences on the original spherical
block, with \(a=a(\phi_w)\).

The same marked calculation also supplies the
full root chain from its initial modulus.
The adjoint of the \(j\)-th spherical double-coset
sum is the \((r-j)\)-th such sum times
\(\rho(\varpi^{-1}I_r)\), by inverting the
diagonal representative and permuting coordinates.
Thus \(\overline{t_j}=t_r^{-1}t_{r-j}\), since
the original vector is a joint eigenvector and
\(t_r\) is the unitary central eigenvalue.
Substitution into \(P\) gives the reciprocal
identity, for \(z\ne0\),
\[
 q^{r(r-1)/2}\overline{P(z)}
   =(-\bar z)^r\bar t_r\,P(q^{r-1}/\bar z).
\]
For example, reindex the right-side term of
order \(r-j\) by \(j\) and use
\(\binom{r}{2}+\binom{j}{2}
=\binom{r-j}{2}+(r-1)j\).
The roots are therefore stable under
\(z\mapsto q^{r-1}/\bar z\).
If \(P(c)=0\) and \(|c|^2q^k=q^r\), this
reflection interchanges \(cq^i\) and
\(cq^{k-1-i}\).
For \(0<i\le(k-1)/2\), the previous root
\(cq^{i-1}\) has squared modulus \(<q^{r-2}\).
The endpoint bound forces \(cq^i\) to be a root.
Induction covers the lower half and reflection
covers the upper half. 
\subsection{The common coefficient of the Hecke polynomial}
\label{sec:marked-ribet-coefficient}

\sectionopening{In this subsection, we construct one polynomial over the integral Hecke algebra of
Section~\ref{sec:integral-raised-traces} on the entire finite set of
systems. The coefficient of interest is isolated by specializing the
common relations on the selected lifts.}

Fix the descent pair, the full set \(Y\) of outside-level eigensystems
on its raised space as in Section~\ref{sec:integral-raised-traces},
its lift subset \(\mathcal X\subseteq Y\), and
the evaluation system \(\pi\in\mathcal X\). Write \(r'\) for
the main rank and \(t'\) for the rank difference. Use
the \(\ell\)-adic embedding in the congruence construction and put
\[
 G=C_G,\qquad v=v_\ell(G),\qquad
 H=Y_{\rm tr},\qquad h=h_\ell,\qquad C=\ell^{Hh},\qquad 0\le h\le v.
\]
Let \(J\) be the ordered set of new primes and
\(\mathrm{ty}\colon J\to\{1,\ldots,t'-1\}\) the monotone type.

The coefficient of \(X_J=\prod_{j\in J}X_j\) in the common
Ribet polynomial at \(\pi\) is \(d\). The bound for the
actual passage to the Hecke algebra is
\[
 v_\ell(G^2d)
 \le \mathrm{sel}+2t'\mathrm{ram}+r'\mathrm{loc}_\ell+\mathrm{err}_\ell ,
 \qquad \mathrm{loc}_\ell=4fF_\ell ,
 \tag{RB1}\label{eq:display-rb1}
\]
where \(f\) is the number of infinite places of \(E\), and
\[
 \mathrm{err}_\ell
  =t\,v_\ell(X_{\rm odd})
   +8 ft\,v+2v+\bigl((4t+1)H^{22}+H\bigr)v.
\]
All data in this bound refer to the actual marked family.

For the relative traces one may take any common multiple of the
ambient stabilizer orders. In the application of
Section~\ref{sec:top-coefficient-clearing} take \(c=G=C_G\).
Both the stabilizer orders and the order of the finite residue group
defining the type projector divide \(C_G\). Thus the same \(c\) clears
that projector, and \eqref{eq:display-rb1} bounds \(v_\ell(c^2d)\). The normalization of the valuation is
\(v_\ell(\ell)=1\).

For this raised family take the finite compositum of the fields
of definition of the representations \(N_y\), \(y\in Y\), the prescribed
lattices, characters, congruence polynomials and block identifications.
Include the chosen torsion values and all conjugates of the marked
completions required in Section~\ref{sec:relative-crystalline-colength}.
Let \(O\) be the valuation ring of its normal closure over
\(\mathbf Q_\ell\), used for every member of the family. On the distinguished
lift \(\pi\) take \(L_\pi=L_0\otimes_{O_0}O\), where \(L_0\)
is the main-summand lattice over \(O_0\) carrying the selected
Selmer bound. Let \(\mathcal S_0\) be the divisible-coefficient
Selmer cocycle module for \(L_0\), normalized by \(z(\gamma_\pi)=0\). In
\eqref{eq:display-rb1} we use
\[
 \mathrm{sel}=\frac{\operatorname{length}_{O_0}\mathcal S_0}
                         {v_{O_0}(\ell)},\qquad
 \mathrm{ram}=\sum_{w\in Q}v_\ell(\psi(\sigma_w)-1),
\]
where \(Q\) contains one place of each twist pair and \(\psi\) is
the power of the auxiliary character used in \(T_\pi\).
Replacing the tame generator raises its \(\ell\)-power root of unity
to an \(\ell\)-adic unit power and leaves the valuation unchanged.
The scalar-extension inequality of Section~\ref{sec:common-critical-twist}
bounds the normalized length for \(L_\pi\) by \(\mathrm{sel}\).

For each lift \(x\in\mathcal X\), denote by \(R_x^{\rm main}\) its rank-\(r'\) main
summand before the auxiliary twist. For the source attachment
\(R\) of Section~\ref{sec:normalized-trace-multiplicities} this summand
is \(\theta R\). Write \(R_\pi=R_\pi^{\rm main}\).
On each other lift take its specified
twisted lattice. In the semisimple block decomposition add
the standard Tate lattices, in the prescribed order. Thus
for \(x\in\mathcal X\) the integral model is
\[
 u_x=T_x\oplus\bigoplus_{e=0}^{t'-1}\xi_e,\qquad
 T_x=\psi R_x^{\rm main},\quad \xi_e=\chi_{\rm cyc}^{-e}.
\]
For each \(y\in Y\setminus\mathcal X\) choose any
\(G_E\)-stable \(O\)-lattice in \(N_y\) and let \(u_y\) be
its representation. Such a lattice is the \(O\)-span of
the translates of an initial lattice. Compactness of the
continuous image bounds all translates in one scalar
multiple of the initial lattice, so this span is a full
finite free \(O\)-module and is stable. All these models
have the specified rank \(n=r'+t'\).

The marked \(\gamma_x\) acts on \(T_x\) by \(y_x\) with
\(y_x-1\in O^\times\), and trivially on all \(\xi_e\).
The \(T_\pi(g)\) span \(\operatorname{Mat}_{r'}(O)\).
The original local conditions in
Section~\ref{sec:relative-crystalline-colength} hold on
every \(u_y\) by inclusion in \(N_y\). The auxiliary primes
are away from \(\ell\). At places over \(\ell\) the original
type projector and the original determinant conditions
are kept on the raised space, so all \(u_y\) belong to the
same class \(\mathcal Q_v\), by the inertial and de Rham
comparisons there. In the chosen basis the integral main actions
satisfy \(T_\pi(g)=R_\pi(g)\) for every \(g\in G_{E_v}\):
the chosen auxiliary character is trivial on this whole group.
Globally \(T_\pi=\psi R_\pi\) carries the selected Selmer bound.

Use the doubled pairs
\((\tau_j,\phi_j)\) and
\((\overline{\tau_j}^{-1},\overline{\phi_j}^{-1})\), with
the same variable \(X_j\) for the two pairs. The raw
rank-\(n\) attachments have polarization exponent \(1-n\).
The normalizing avatar of Section~\ref{sec:main-trace}
has product with its conjugate \(\chi_{\rm cyc}^{r'}\).
Consequently
\[
                 N_y^{c_E}\simeq N_y^\vee\chi_{\rm cyc}^{\,1-t'}
                           \qquad (y\in Y).
\]

Put \(\chi=\chi_{\rm cyc}^{-1}\) and
\(g^\sharp=(c_E g c_E^{-1})^{-1}\). On each \(y\in Y\),
polarization and cyclicity of trace give
\[
 \operatorname{tr}N_y((b^\sharp)^i g)
  =\chi(g)^{t'-1}\chi(b^\sharp)^{i(t'-1)}
                       \operatorname{tr}N_y(b^i g^\sharp),
\]
since the conjugate inverse of \((b^\sharp)^i g\) is
\(g^\sharp b^i\). At \(j\), let \(H_j\) be the product of the
normalized quotients \(U/U(1)\) constructed in
Section~\ref{sec:triangle-unit-input}. Thus \(H_j\in O[X]\)
and \(H_j(1)=1\), also for the empty product.
Write \(P=(X-1)H_j=\sum_i P_iX^i\).
With \(u=(u_y)_{y\in Y}\), use
\(R_j(g)=\operatorname{tr}\bigl(u((\tau_j-1-X_jP(\phi_j))g)\bigr)\)
for the tuple of trace relations on \(Y\),
and put
\[
 R_j^\sharp(g)=\operatorname{tr}\bigl(
       u((\tau_j^\sharp-1-X_jP(\phi_j^\sharp))g)\bigr).
\]
Tame inertia gives \(\chi(\tau_j^\sharp)=1\). The
auxiliary Frobenius condition gives
\(\chi(\phi_j^\sharp)\equiv1\bmod\ell^\nu\).
Therefore \(b_i=(\chi(\phi_j^\sharp)^{i(t'-1)}-1)/
\ell^\nu\) belongs to \(O\), and
\[
 R_j^\sharp(g)_x=\chi(g)^{t'-1}
   \left(R_j(g^\sharp)_x-X_j\sum_i P_i b_i\ell^\nu
                           \operatorname{tr}N_x(\phi_j^i g^\sharp)\right).
\]
The terms in parentheses belong to the original trace
ideal by its ordinary congruences and its \(\ell^\nu\)-multiples
of traces. The coefficients are common to \(Y\).
The same trace identities hold after changing to the
integral realizations \(u_y\).

Since the auxiliary Frobenius fixes the \(\ell^\nu\)-th roots of
unity, its value under each cyclotomic power \(\xi_e\) is
\(1\bmod\ell^\nu O\), also at the conjugate inverse. By integrality
and \(H_j(1)=1\), this gives
\(H_j(\xi_e(\phi))-1\in\ell^\nu O\) on both sides.
Take \(a=g_{\rm tr}=\gamma_\ell^{-1}\) from
Section~\ref{sec:triangle-unit-input}. Its values are
\(\xi_e(a)=\xi_\ell^e\). The cyclotomic image has finite
index in \(\mathbb Z_\ell^\times\) since \(E/\mathbb Q\) is
finite, so its topological generator has infinite order.
The values are pairwise distinct. By Section~\ref{sec:triangle-unit-input},
each \(\xi_\ell^b-1\) for \(0<b<t\) divides \(\ell^h\).
Each difference below is a unit multiple of such a factor.
Since \(t'-1\le H\), its product satisfies
\[
 \prod_{e'\ne e}\bigl(\xi_e(a)-\xi_{e'}(a)\bigr)\mid C
 \qquad(0\le e<t').
\]
Index the tame elements \(\delta_w\) by the places above \(M\)
away from \(\ell\) and by the twist support \(Q\), and include their
conjugate inverses as in Section~\ref{sec:coefficient-old-tame-relations}.
At each of these places \(\chi_{\rm cyc}\) is unramified.
Thus all \(\xi_e(\delta_w)=1\), and the stated local types give
\((u_y(\delta_w)-1)o_w(u_y(\delta_w))=0\) for every \(y\in Y\).
At an old place over \(\ell\), Section~\ref{sec:relative-crystalline-colength}
uses the inertia polynomials on the potentially crystalline periods.
Let \(s'\) consist of the test set \(P_0\) of
Section~\ref{sec:triangle-selection}, the reference \(a\), and
the two tame generators at each new prime pair. The triangle
gives, with \(n_{\rm test}\) counting the tests and \(a\),
\[
 (|J|+n_{\rm test})Hh\le H^{22}h,\qquad
 n_{\rm det}:=|s'|\le 2(|J|+n_{\rm test}).
\]

\subsubsection{The main-block covectors}
\label{sec:coefficient-main-block-covectors}

\sectionopening{In this subsection, we use the trace relations above and the congruence of Section~\ref{sec:triangle-unit-input} to select the main-block covectors for Section~\ref{sec:trace-determinant-specialization}.}

Put \(\Lambda=O[X_j:j\in J]\) and \(A=\Lambda[\mathrm{Gal}(\overline E/E)]\).
Use one finite list \(g_i\), \(i\in I\), generating the
augmentation module
\[
 \mathcal M=\operatorname{span}_O\{(u_y(g)-1)_{y\in Y}:g\in G_E\}
                   \subseteq\prod_{y\in Y}\operatorname{Mat}_n(O).
\]
This module is finitely generated over the DVR \(O\).
Include the old tame elements and \(s'\) in the list.
Let \(z(g)\in O^I\) express \((u_y(g)-1)_{y\in Y}\)
in these generators. The common action kernel is the
kernel of the tuple action on \(Y\).
For a covector \(r\in A^I\), its value is
\(\sum_i r_i(g_i-1)\). The vector satisfying the congruences module \(\mathcal N\)
requires this value to belong to the left ideal generated
by the common kernel, \(\ell^\nu\) times the augmentation
ideal, the paired congruences, and right multiplication of the
augmentation ideal by
\[
 \rho_0=\varepsilon_\pi+(1-\varepsilon_\pi)(a-1),\qquad
 \varepsilon_\pi=(y_\pi-1)^{-1}(\gamma_\pi-1).
\]
Let \(\psi_0\) be evaluation at \(X_j=0\) followed by the
\(T_\pi\) action.

The spanning hypothesis makes \(\psi_0\)
onto \(\operatorname{Mat}_{r'}(O)\).
The zero-variable image of the covector
\(z(\tau)-X_jH_j(\phi)z(\phi)\) is \(z(\tau)\) acting
by scalar entries. The covector
\[
 (\gamma_\pi-1)\bigl((y_\pi-1)^{-1}z(\gamma_\pi)
                                  +(1-\varepsilon_\pi)z(a)\bigr)
\]
satisfies the congruences and has image \(z(\gamma_\pi)\) with scalar
entries, since \(\psi_0(\varepsilon_\pi)=1\). These statements
about values are read modulo the common kernel.
The same kernel contains the values of the cocycle vectors
\(z(gg')-z(g)-g z(g')\), the coordinate covectors
\(z(g_i)-\mathbf e_i\), and the covectors of all linear
relations among \((u_y(g)-1)_{y\in Y}\).

Let \(L\subset O^{I\times r'}\) be the span of the individual
scalar covectors of \(\psi_0(\mathcal N)\). For
\(w\in(K/O)^{I\times r'}\) annihilating \(L\), \(K=\operatorname{Frac}(O)\),
put \(c_w(g)=\sum_i z_i(g)w_i\). The displayed relations
give the cocycle rule for \(T_\pi\), the simultaneous
linear relations, and \(c_w(\tau)=c_w(\gamma_\pi)=0\).
Also \(c_w(g_i)=w_i\), so this map is injective.
The augmentation covectors multiplied by \(\ell^\nu\) belong to
\(\mathcal N\), so \(\ell^\nu c_w=0\). Under the identification
\((K/O)[\ell^\nu]\simeq O/\ell^\nu O\),
\(x+O\mapsto\ell^\nu x+\ell^\nu O\), write \(\widetilde c_w\)
for the resulting cocycle in \(L_\pi/\ell^\nu L_\pi\).
The simultaneous relations make its evaluation factor through
\(\mathcal M/\ell^\nu\mathcal M\). Smith form in the finite free
ambient matrix lattice \(W\) gives \(n\) such that
\(\mathcal M\cap\mathfrak m_O^n W\subseteq\ell^\nu\mathcal M\).
Continuity of the original representations now gives continuity
of \(\widetilde c_w\) and \(c_w\).

The primes \(J\) of the raised Hecke tests are chosen off the
level of the selected twist, as in
Sections~\ref{sec:triangle-selection} and~\ref{sec:raised-tame-frobenius}.
In particular \(J\cup\bar J\) is disjoint from \(Q\cup\bar Q\)
and \(T_\pi=\psi R_\pi\) is unramified there. The inertia
restriction of the cocycle at these test primes is a continuous
homomorphism to an \(\ell\)-primary group. Its wild and
prime-to-\(\ell\) tame restrictions are zero. The two tame generators
test the pro-\(\ell\) tame quotients at the two places of each pair. Off the prescribed support all the tuple
differences vanish on inertia. Let \(D_\nu\) be the image of
\(w\mapsto\widetilde c_w\) in the relative cocycles for this tuple,
and let \(D_{\nu,f}\) consist of its members satisfying the
crystalline relations. Inclusion in the full relative module and
\eqref{eq:relative-crystalline-colength} give
\[
 \operatorname{length}_O(D_\nu/D_{\nu,f})\le
 c_{\rm crys}(T_\pi,\nu)\le\sum_{v\mid\ell}\Delta_v(T_\pi).
\]
The inverse identification \(z+\ell^\nu L_\pi\mapsto\ell^{-\nu}z+L_\pi\)
embeds \(D_{\nu,f}\) in the normalized Selmer module with
divisible coefficients, since all its defining relations are
\(O\)-linear.

At this depth, over the coefficient ring \(O\) of this raised family, the
annihilator has ordinary \(O\)-length at most
\[
 b_T=\operatorname{length}_O\mathcal S_O
               +\sum_{v\mid\ell}\Delta_v(T_\pi),
\]
where \(\mathcal S_O\) is the divisible-coefficient Selmer module with
\(z(\gamma_\pi)=0\). For every choice of depth and raised primes,
the scalar-extension inequality of Section~\ref{sec:common-critical-twist}
and the local bounds of Section~\ref{sec:coefficient-local-defects} give
\[
         \frac{b_T}{v_O(\ell)}\le \mathrm{sel}+2fr'F_\ell .
\]
The finite-depth injection above is applied separately to each raised
family. The common twist and its Selmer bound were fixed at the
earlier cutoff \(M\). Smith form identifies this annihilator
with \(\operatorname{Hom}_O(O^{I\times r'}/L,K/O)\).
A free summand in the quotient would give a \(K/O\)
summand of infinite length in the annihilator. For a
summand \(O/(\varpi^a)\) the two lengths are both \(a\).
It follows that \(L\) has full rank and colength
at most \(b_T\).

Lift an \(O\)-basis of \(L\) to scalar covectors of block
covectors as follows. Each basis covector is a finite sum of
individual covectors of \(\psi_0(\mathcal N)\). For the
\(c\)-th position of a block covector, multiply each
contributing vector satisfying the congruences on the left by a lift of the
matrix unit that puts its chosen scalar covector in
position \(c\), then sum. Such lifts exist by
surjectivity of \(\psi_0\), and the left multiplication
preserves the congruences on the covector. Grouping all basis covectors into
\(|I|\) blocks gives a matrix satisfying the congruences \(B_0\) with
\[
 v_O\bigl(\det\psi_0(B_0)\bigr)
       =\operatorname{length}_O(O^{I\times r'}/L)\le b_T .
 \tag{RB2}\label{eq:display-rb2}
\]
Thus the whole matrix, rather than a multiple of its
determinant by a rank-dependent denominator, realizes
the cocycle length bound.

\smallskip\noindent
\textit{The character matrices and the top coefficient.}
Order the generator coordinates as the disjoint blocks
\(I_{\rm old}\sqcup I_{\rm aux}\sqcup s'\). The first
block consists of the old tame tests and the last
of the test set. Adjoin a finite list \(I_{\rm aux}\)
of generators as needed to span the simultaneous
augmentation tuples. The coordinate relation
\(z(g_i)-\mathbf e_i\) remains valid if a generator
is repeated. Let \(\eta_e:A\to\Lambda\) evaluate each
group element by \(\xi_e\), with the polynomial
variables fixed. We need covectors satisfying the congruences \(U_i\in\mathcal N\),
\(i\in I_{\rm aux}\), whose \(I_{\rm aux}\)-parts are
the respective unit vectors under every \(\eta_e\).

First fix \(e\). Let \(P_e\) be the image of
\(\mathcal N\) under \(\eta_e\) restricted to the
\(I_{\rm aux}\) coordinates. It contains
\(\ell^\nu\Lambda^{I_{\rm aux}}\). Put
\(B_e=O^{I_{\rm aux}}/(P_e\cap O^{I_{\rm aux}})\).
For a functional \(b:B_e\to O/\ell^\nu O\), extend it
by zero on the other two constant coordinate blocks.
The cocycle, simultaneous linear, coordinate and normalizer
rows belong to \(\mathcal N\) and have \(\eta_e\)-values in
\(O^I\). Their auxiliary parts therefore lie in
\(P_e\cap O^{I_{\rm aux}}\), so the extended functional kills
these rows. Thus \(c(g)=b(z(g))\) satisfies the cocycle and
simultaneous linear relations. The Smith form argument for the
simultaneous tuple module gives continuity. The coordinate
relations give zero at all old tame and test points, including
both tame generators of each new pair.
The vectors \((g-1)((y_\pi-1)^{-1}z(\gamma_\pi)
+(1-\varepsilon_\pi)z(a))\) give
\[
   (\xi_e(g)-1)((y_\pi-1)^{-1}c(\gamma_\pi)+c(a))=0 .
\]
These are precisely the conditions for the injectivity criterion
in Section~\ref{sec:triangle-character-cost}, so
\(c=0\). Evaluating at the coordinate generators
gives \(b=0\). Since \(B_e\) is a finite-length
\(O\)-module killed by \(\ell^\nu\), finite DVR
duality gives \(B_e=0\). Thus each unit vector of
\(I_{\rm aux}\) has a lift \(U_{e,i}\in\mathcal N\)
under this evaluation.

For simultaneous lifting, start with \(U_i=0\).
At the next character \(e\) replace \(U_i\) by
\[
 U_i+\sum_{j\in I_{\rm aux}}
               (\mathbf1_{j=i}-(U_i)_j)\,U_{e,j}.
\]
The coefficients multiply on the left in \(A\), so the
result still satisfies the congruences. Its evaluation on \(I_{\rm aux}\) is the
unit vector at \(e\). At every previously processed
character all coefficients of the correction evaluate
to zero. Induction gives \(U_i\) as required. This
construction is integral.

For each \(e\) eliminate the auxiliary block of a
covector \(w\) satisfying the congruences by subtracting
\(\sum_{i\in I_{\rm aux}} w_i U_i\) before evaluating.
This operation makes the auxiliary part zero at \(e\).
It defines a test-coordinate image in
\(\Lambda^{s'}\), the same image used in the next
subsection. For \(J_e=\{j:\mathrm{ty}(j)=e\}\), its
Fitting calculation gives
determinant sums \(d_e(X)\) and polynomials \(\Gamma_e,\zeta_e\)
such that
\[
 d_e+\zeta_e=\Gamma_e\prod_{j\in J_e}X_j,\qquad
 \zeta_e\prod_{\mathrm{ty}(j)<e}X_j\in(X_j^2:j\in J),\qquad
 v_O(\Gamma_e(0))\le b_e+(|J_e|+n_{\rm det})v_O(C).
 \tag{RB3}\label{eq:display-rb3}
\]
Write each \(d_e\) as a weighted sum of test-block
determinants. Each is formed from covectors that lift
to the congruence module after elimination at \(e\).
Choose one such matrix \(B_e^{\rm test}\) for each \(e\)
and denote the eliminated lifts by \(w_{e,l}\), \(l\in s'\).
In the common test block use
\(\sum_e q_e w_{e,l}\), with the separation element
\[
 q_e=\frac{C}{\prod_{e'\ne e}(\xi_e(a)-\xi_{e'}(a))}
                    \prod_{e'\ne e}(a-\xi_{e'}(a)).
\]

The quotient is integral and the evaluations are
\(\xi_{e'}(q_e)=C\mathbf1_{e=e'}\).
Use the common \(U_i\) in the auxiliary block.
For \(w\in I_{\rm old}\), use the covector supported in
that coordinate with entry \(o_w(\delta_w)\).
The congruences follow since \((\delta_w-1)o_w(\delta_w)\)
annihilates every system. In the order
\(I_{\rm old},I_{\rm aux},s'\), evaluation at \(\eta_e\) gives
\[
 \begin{pmatrix}
  \operatorname{diag}_{w\in I_{\rm old}}(o_w(1)) & 0 & 0\\
  * & I_{I_{\rm aux}} & *\\
  * & 0 & C B_e^{\rm test}
 \end{pmatrix}.
\]
The lower middle block vanishes by the elimination with the common
\(U_i\). Expanding first along the old coordinates gives determinant
\(c_0\det B_e^{\rm test}\), where
\(c_0=(\prod_w o_w(1))C^{n_{\rm det}}\).
In particular the separation factor is used only on
the test block. This establishes the simultaneous
specialization for each tuple of determinant summands.

Let \(B_{\rm char}\) be the common matrix just constructed for one
tuple of test-block determinants. In the integral group algebra set
\[
 p_{\rm char}=\prod_{x\in\mathcal X}^{\rm ord}
               \frac{y_x-\gamma_x}{y_x-1},\qquad
 B=(1-p_{\rm char})B_0+p_{\rm char}B_{\rm char},
\]
using left multiplication on each entry. The denominators are units.
On \(T_x\) the factor indexed by \(x\) is zero, and on each
\(\xi_e\) every factor is one. Thus \(B\) satisfies the same
left-module congruences, acts as \(B_0\) on every \(T_x\), and has
the prescribed character matrices on all lifts. The trace
determinant is taken on the full set \(Y\) with this same \(B\).
Sum over tuples with the product of the weights of the chosen
determinants. The common trace
determinant construction applied to these congruence matrices gives a single multiplier \(f\) for all
\(\det(1-u_x(g))\), with specialization on \(\mathcal X\)
\[
 f_x(X)=C\,c_0^{t'}D_x(X)\prod_e d_e(X),
\]
where \(D_x\) is the block determinant. The first
factor \(C\) is the value of \(q_0\) on the trivial
character. In the common determinant construction
one takes the trace of the corresponding projector
times the Ribet polynomial evaluated at \(\rho_0\).
Since \(\xi_0(\rho_0)=0\), only its constant term
contributes on \(\mathcal X\). This gives the
displayed block product.

Replace the factors \(d_e\) in increasing order by
\(d_e+\zeta_e\). At each replacement the difference
is a multiple of
\(\zeta_e\prod_{\mathrm{ty}(j)<e}X_j\). It is zero
modulo \((X_j^2:j\in J)\). Hence on \(\mathcal X\) all the
coefficients of proper divisors of \(X_J\) vanish and
\[
 d=Cc_0^{t'} D_\pi(0)\prod_e\Gamma_e(0).
\]
Together with \eqref{eq:display-rb2}--\eqref{eq:display-rb3} this gives the exact DVR bound
\[
 v_O(d)\le b_T+\sum_e b_e+
 t'\left(\sum_w v_O(o_w(1))+2n_{\rm det} v_O(C)\right)
 +(|J|+1)v_O(C).
 \tag{RB4}\label{eq:display-rb4}
\]

\subsubsection{The old tame relations in the coefficient comparison}\label{sec:coefficient-old-tame-relations}

\sectionopening{In this subsection, we use the tame operators of Section~\ref{sec:raised-tame-frobenius} to bound the remaining coefficient contributions.}

Fix the coefficient prime \(\ell\), the chosen embedding, and the
prescribed twist at this embedding. Recall \(C_G=A_{\rm aut}\) and
\(v=v_\ell(C_G)\). Use all the places above \(M\) prime to
\(\ell\), together with the twist support \(Q\). At an old place
above \(p_i\), the normalized upper representations have finite
inertia and every inertia eigenvalue has order dividing
\(p_i^a-1\) for some \(1\le a\le r\). The conjugate-inverse
element has the same bound, by the marked local types on the
conjugate place. The integer \(p_i^a-1\) divides the order of
the corresponding general linear group in \(C_G\).
Finite order in characteristic zero implies semisimplicity.
Thus, on every upper representation and for either choice of
inertia element, \(X^{C_G}-1\) annihilates its action.
Take \(o_w(X)=\sum_{j=0}^{C_G-1}X^j\), so \(o_w(1)=C_G\).

The old local projector is imposed on the whole raised
space. At a twist place the prescribed two determinant
types give the quadratic annihilator of
Section~\ref{sec:inertial-labels} on every raised system.
Choose the tame generator \(\sigma_w\) used in the ramification
bound. For \(g=\sigma_w\) or its conjugate inverse the
quadratic relation permits \(o_g(X)=\psi(g)-X\). The norm-one character satisfies
\(\psi((cgc^{-1})^{-1})=\psi(g)\). Hence the two copies
give the same valuation \(v_\ell(\psi(\sigma_w)-1)\).
These annihilations pass to all the fixed integral models
by their injections into the representations over the
coefficient field. There are at most \(4f\) old places above
the two rational level primes and at most twice that many
old inertia elements in the list. Thus on this same family
\[
 \sum_g v_\ell(o_g(1))\le 2\mathrm{ram}+8f v .
\]
Places above \(\ell\) omitted here are handled by the
crystalline colength bound. The auxiliary triangle uses
separate places outside both the old and the twist level.

Divide \eqref{eq:display-rb4} by \(v_O(\ell)\). In normalized units,
\[
 \frac{b_T}{v_O(\ell)}=\mathrm{loss}_T+\mathrm{sel}_T,
 \qquad
 \frac{b_e}{v_O(\ell)}=\mathrm{loss}_e+\mathrm{odd}_e .
\]
The local defect estimate bounds the normalized sum of all losses
by
\[
 \sum_{v\mid\ell}[E_v:\mathbf Q_\ell](r'+t'/t)F_\ell
     =2f(r'+t'/t)F_\ell\le4fr'F_\ell
     =r'\mathrm{loc}_\ell .
\]
Here \(r'\ge1\) and \(t'\le t\). The normalized
\(\mathrm{sel}_T\) is at most \(\mathrm{sel}\);
the normalized \(\mathrm{odd}_e\) at most
\(v_\ell(X_{\rm odd})\); and the normalized
old tame sum at most \(2\mathrm{ram}+8fv\).
Finally the two triangle inequalities give
\[
 (2t'n_{\rm det}+|J|+1)Hh
 \le (4t+1)(|J|+n_{\rm test})Hh+Hh
 \le \bigl((4t+1)H^{22}+H\bigr)v .
\]
Adding \(2v\) to \eqref{eq:display-rb4} proves \eqref{eq:display-rb1}.
The next two subsections establish the character Fitting
estimate and construct \(f\) on \(Y\). The annihilation
of \(f\) by the detecting determinants modulo the trace
ideal is proved on \(Y\), and the coefficient bound is
computed by the block evaluation at \(\pi\).
The quantitative bound uses the local defect bounds
of Section~\ref{sec:relative-crystalline-colength}
and the Selmer bound on the prescribed representation.

\section{Fitting ideals and trace determinant specialization}
\label{sec:trace-determinant-specialization}

\sectionopening{In this section, we specialize the common coefficient of
Section~\ref{sec:hecke-trace-comparison} on the chosen characters.
The resulting Fitting inclusion and trace determinant give the
finite coefficient used with the norm tests in
Section~\ref{sec:common-critical-twist}.}

\subsection{The Fitting element for the ordered characters}

\sectionopening{In this subsection, the specialization on a character summand of
Section~\ref{sec:marked-ribet-coefficient} reduces to an inclusion
between Fitting ideals. We derive it by eliminating the unit relations
and applying the bounds on the paired evaluations of
Section~\ref{sec:triangle-character-cost}.}

Fix the character \(\xi_e\) in the common Ribet
construction and write \(I=J_e\), \(s=s'\),
\(R=O[X_j:j\in J]\), \(p=\ell^\nu\) and \(F=R^s\).
Read the vectors satisfying the congruences on \(\xi_e\), drop the old tame
coordinates, and eliminate the auxiliary spanning
coordinates by the unit covectors. Write \(N\subset F\)
for this image plus
\[
 \left((X_j^2:j\in J):\prod_{\mathrm{ty}(j)<e}X_j\right)F .
\]
Write \(\Phi:O^{I_{\rm coord}}\to F\) for the
inclusion of constant coordinate covectors followed
by this evaluated elimination and projection to the
test block. Here \(I_{\rm coord}\) is the full list
of the common augmentation generators.

Write \(y(g)=\Phi(z(g))\).
The cocycle vectors show that the forms on \(O^{I_{\rm coord}}\)
modulo \(p\) which annihilate \(\Phi^{-1}N\)
give the character cocycles by \(z\).
The coordinate relations \(z(g_i)-\mathbf e_i\)
show that \(z\) recovers each such form from its
cocycle. On the test positions \(g\in s\) one has
\(y(g)\equiv\mathbf e_g\pmod N\).
The two congruences are \(y(\tau_j^\pm)\equiv
 X_j y(\phi_j^\pm)\pmod N\), because
\(H_j(\xi_e(\phi_j^\pm))\equiv1\pmod p\) and
\(pF\subset N\). For an earlier \(i<j\) with \(j\in I\),
either \(i\in I\) or \(\mathrm{ty}(i)<e\); in the latter
case \(X_iF\subset N\) by the colon ideal.

For each \(R\)-submodule \(L\) containing \(N\), put
\[
 A_L=O^{I_{\rm coord}}/\Phi^{-1}L,\qquad
 Z_L=\operatorname{Hom}_O(A_L,O/(p)).
\]
The finite module \(A_L\) is killed by \(p\). Via cocycle
evaluation the dual \(Z_L\) is exactly the corresponding
module of character cocycles; this uses the coordinate
relations just noted. We use the following determinant
operation throughout. For \(w\in F\), if \(aw\in L\) for
\(a\in R\), then \(a\,\operatorname{Fitt}_0(F/(L+Rw))
\subseteq\operatorname{Fitt}_0(F/L)\).
Expand a determinant of covectors in \(L+Rw\).
Terms with two or more covectors proportional to \(w\)
are zero, and in each remaining term the factor \(a\)
can be placed in the \(w\)-covector if it is present. The
Fitting ideal here is generated by all determinants of
\(|s|\) covectors, so this proves the inclusion.

For \(b\in Z_L\) put \(c_b(g)=b([z(g)])\) in the notation of
\(A_L\). An old tame generator \(\delta=g_i\) satisfies
\(\Phi(z(\delta)-\mathbf e_i)\in N\) and \(\Phi(\mathbf e_i)=0\),
so \(c_b(\delta)=0\). Write \(a=g_{\rm tr}\). The covector
\((g-1)v_0\) of Section~\ref{sec:triangle-character-cost} satisfies
the congruences. Its evaluation at \(\xi_e\) is the constant covector
\[
 m_g=(\xi_e(g)-1)\bigl(c_\pi z(\gamma_\pi)+z(a)\bigr),
 \qquad \xi_e(\gamma_\pi)=1 .
\]
Deletion of the old coordinates and elimination of the
auxiliary ones gives \(\Phi(m_g)\in N\subseteq L\).
Applying \(b\) gives
\((\xi_e(g)-1)(c_\pi c_b(\gamma_\pi)+c_b(a))=0\).
Thus \(Z_N\) and every \(Z_L\subseteq Z_N\) satisfy the
normalization and the old tame conditions of
Section~\ref{sec:triangle-character-cost}. Take \(Z=Z_N\) there.
Let \(A\subset G\) be the union of the inertia groups at
\(v\mid\ell\) if \(e=0\), and of
\(D_v\cap\ker\chi_{\rm cyc}\) at \(v\mid\ell\) if \(e>0\).
Then \(Z^0=Z_N\cap Z_0\) is the submodule that vanishes on \(A\). The \(O\)-submodule
of \(A_N\) spanned by the \(z(a)\), \(a\in A\),
has length \(b_A=\operatorname{length}(Z_N/Z^0)\),
by finite DVR duality. In fact \(O/(p)\) identifies
with the \(p\)-torsion of \(K/O\), and duality with
\(K/O\) is exact on finite \(O\)-modules.
Choose cyclic direct summands of that submodule, and
lift their generators to constant vectors \(w_i\) in the
preimage of the submodule in \(O^{I_{\rm coord}}\).
If the summand has length \(a_i\),
\(\varpi^{a_i}\Phi(w_i)\in N\), where \(\varpi\) is
a uniformizer. Set \(K_1=N+\sum_iR\Phi(w_i)\).
Applying the determinant operation to the successive
augmentations gives
\[
 \varpi^{b_A}\operatorname{Fitt}_0(F/K_1)
     \subseteq \operatorname{Fitt}_0(F/N).
\]
The generators \(y(a)\), \(a\in A\), belong to \(K_1\).
Consequently \(Z_{L}\subseteq Z^0\) whenever \(L\supset K_1\).

For \(j\in I\) set \(v_j=y(\phi_j^+)-y(\phi_j^-)\).
Starting at \(K_1\), add \(Rv_j\) in increasing order of
\(j\). Immediately before adding \(v_j\), call the
current module \(L\). Every \(c\in Z_L\) vanishes
on the differences of the earlier tame generators:
for \(i\in I\) this follows from \(v_i\in L\) and the
two congruences, and for \(i\notin I\) from \(X_iF\subset N\).
It also vanishes on the earlier Frobenius differences
of type \(e\), by \(v_i\in L\). The triangle condition
therefore gives \(C(c(\tau_j^+)-c(\tau_j^-))=0\).
The finite dual \(Z_L\) separates classes of \(A_L\).
Applied to the constant vector \(C(z(\tau_j^+)-
z(\tau_j^-))\), this gives
\[
 C\bigl(y(\tau_j^+)-y(\tau_j^-)\bigr)\in L,
 \qquad CX_jv_j\in L.
\]
After all augmentations, let \(T\) be the resulting
module. The determinant operation gives
\[
 C^{|I|}\left(\prod_{j\in I}X_j\right)\operatorname{Fitt}_0(F/T)
   \subseteq \operatorname{Fitt}_0(F/K_1).
\]

Let \(L_0\subset O^s\) be the image of \(T\) at \(X=0\).
It contains \(pO^s\). The image of \(\Phi\) at zero
surjects onto \(O^s/L_0\), since its values on
\(z(g)\), \(g\in s\), are the test basis modulo \(N\).
Thus the annihilator \(Z_1=Z_{T+(X_j:j\in J)F}\)
is the dual of \(O^s/L_0\). Every member of \(Z_1\) is
in \(Z^0\), vanishes at both tame generators for each
\(j\) by the two congruences specialized at zero, and vanishes
on the Frobenius differences for \(j\in I\) by \(v_j\in T\).

Thus \(Z_1\subseteq S\) for the module \(S\) of
Section~\ref{sec:triangle-character-cost}, and
\(Z_1/Z_1[C]\) injects into \(S/S[C]\).
Also \(b_A\le\operatorname{length}_O(Z/Z_0)\), by the
inclusion \(Z_N\subseteq Z\). Equation
\eqref{eq:triangle-character-cost} therefore gives
\[
 b_A+\operatorname{length}_O(Z_1/Z_1[C])
             \le c_{\rm crys}(O(-e),\nu)+v_{\rm ord}(X_{\rm odd})=b_e .
\]
Since \(Z_1\subset (O/(p))^s\) via the test basis,
\(\operatorname{length}(Z_1[C])\le |s|v_O(C)\).
Choose a basis of \(L_0\) and lift its elements to \(T\).
Their determinant \(d_T\in\operatorname{Fitt}_0(F/T)\)
satisfies
\[
 v_O(d_T(0))
   =\operatorname{length}(O^s/L_0)
   =\operatorname{length}(Z_1)
   \le b_e-b_A+|s|v_O(C).
\]
Take \(\Gamma_e=\varpi^{b_A}C^{|I|}d_T\).
The two determinant inclusions prove
\[
 \Gamma_e\prod_{j\in I}X_j\in\operatorname{Fitt}_0(F/N),
 \qquad
 v_O(\Gamma_e(0))\le b_e+(|I|+|s|)v_O(C).
\]
Adding the colon-ideal covectors to the original
character image enlarges its Fitting ideal by
at most that colon ideal, by expansion of the
determinant of the covectors. This recovers the determinant
sum \(d_e\), the correction \(\zeta_e\) and the
claimed ordered character multiplier, with the
local and paired tests on this same cocycle module.

\subsection{The trace determinant under the Frobenius relations}
\label{sec:marked-ribet-trace-determinant}

\sectionopening{In this subsection, we use the trace pairing on the algebra of
Section~\ref{sec:marked-ribet-coefficient} to obtain a determinant
over its coefficient ring. Its annihilation property holds on the full
family of representations and permits specialization at the chosen
system.}

Use the coefficient DVR \(O\) fixed for this raised family in
Section~\ref{sec:marked-ribet-coefficient}. With \(\mathbb T\) acting on
the full set \(Y\) as in Section~\ref{sec:integral-raised-traces}, put
\[
  \mathbb T_O=\mathbb T\cap O^Y,\qquad
  S=\mathbb T_O[X_j:j\in J]\subseteq L=\prod_{y\in Y}O[X_j:j\in J].
\]
The characteristic coefficients of each tuple \(u(g)\) belong to
\(\mathbb T\) by the Hecke comparison and to \(O^Y\) by the chosen
integral models. All local relation polynomials have coefficients in
\(O\). The resulting identities map into \(\mathbb T[X_j:j\in J]\)
by inclusion.
In this trace calculation write \(G=G_E\), and extend the tuple
of representations to \(u:S[G]\to\operatorname{Mat}_n(L)\).
Define the scalar ideal and its trace annihilator by
\[
 \mathcal J=\bigl(\ell^\nu\operatorname{tr}u(g):g\in G\bigr)_S
     +\bigl(R_j(g):j\in J,\ g\in G\bigr)_S,
\]
\[
 \mathfrak a=\{w\in S[G]:\operatorname{tr}(u(wv))
                      \in\mathcal J\text{ for every }v\in S[G]\}.
\]
This is a two-sided ideal by cyclicity of the trace,
and it contains \(\ker u\).
Write \(y_i=g_i-1\), and let
\(\mathcal I=\sum_i S[G]y_i\) be the left ideal they generate.

If \(B\) is a matrix of the previously constructed vectors satisfying the congruences, the trace relations imply
\[
 By\equiv B_1y\,\rho_0\pmod{\mathfrak a}
\]
for a matrix \(B_1\) over \(S[G]\).
Indeed the common kernel, the \(p=\ell^\nu\) augmentation
multiples, and the generators of the paired congruences all lie in
\(\mathfrak a\). Any multiple on the left of the
remaining augmentation relation can be written modulo
\(\ker u\) as a combination of the \(y_i\) followed by
\(\rho_0\), by the coordinates of the full tuple in \(\mathcal M\).

The characteristic coefficients of \(u(g)\) lie in \(S\).
The same holds for \(u(w)\), \(w\in S[G]\), and for
all flattened block matrices over this image, also
with polynomial coefficients. For square matrices \(A_1,\ldots,A_h\)
of the same size over a commutative ring, use Amitsur's identity
\cite{AmitsurCharpoly}, in the primitive-word form of
\cite[p.~301, (6)]{ReutenauerSchutzenberger}. As formal power series in \(t\),
\[
 \det(1-t\textstyle\sum_i A_i)=
 \prod_{[v]\ {\rm primitive}}
       \det(1-t^{|v|}A_v),
\]
where the product is over primitive cyclic words and
\(A_v\) is the ordered product of the matrices of a
representative word.

Only words of length at most \(k\) contribute to the coefficient
of \(t^k\). It is an integral polynomial in the characteristic
coefficients of the word matrices. Applying it to scalar
multiples of \(u(g)\) proves the assertion for \(u(w)\).
For block matrices, split into individual blocks
\(E_{ij}\otimes u(w_{ij})\).
Every product is zero or \(E_{ab}\otimes u(w)\).
If \(a\ne b\), the matrix \(1-tE_{ab}\otimes u(w)\)
is block unitriangular after ordering the blocks with \(a\)
before \(b\). Its determinant is one over the coefficient ring.
If \(a=b\) its only contributing diagonal block is
\(u(w)\). This proves coefficient integrality
in \(S\) and in \(S[T]\).

Put
\[
 B_T=B-TB_1,\qquad
 P(T)=\det(u(B_T))\in S[T].
\]
Here and below \(u(B_T)\) is flattened into one
ordinary matrix. Cayley--Hamilton writes its
adjugate as a polynomial in \(u(B_T)\) with
coefficients in \(S[T]\), hence gives a matrix
\(B_T'\) over \(S[G][T]\) such that
\[
 B_T'B_T\equiv P(T)\mathbf 1\pmod{\ker u}
\]
coefficientwise. View \(S[G]/\mathfrak a\) as an
\(S[G][T]\)-module by left multiplication from
\(S[G]\) and right multiplication by \(\rho_0\)
for \(T\). The two actions commute by associativity.
The covector relation says that \(B_T\) annihilates \(y\)
in this module, so the adjugate relation gives
\[
 y_iP(\rho_0)\in\mathfrak a,\qquad
 \mathcal I P(\rho_0)\subset\mathfrak a .
\]
Taking \(T=0\) in the definition yields
\(P(0)=\det(u(B))\).

Let \(p_{\rm char}\) be the ordered product of the factors
\((y_x-\gamma_x)/(y_x-1)\) over the lift systems \(x\),
as in Section~\ref{sec:marked-ribet-coefficient}. On each lift
it acts by zero on the main summand and by one on the characters.
The separation element \(q_0\) acts on \(\xi_e\) by \(C\mathbf1_{e=0}\).
Thus \(\rho_1=q_0p_{\rm char}\) acts on \(\xi_0\) by \(\mu_0=C\)
and vanishes on all other summands of each lift. Now
put \(f_B=\operatorname{tr}(u(\rho_1 P(\rho_0)))\).
The trace belongs to \(S\), by the characteristic
coefficient result applied to the group-algebra
element inside the trace. For \(w\in\mathcal I\)
put \(b=\det(u(w))\in S\). The adjugate of \(u(w)\)
is the image of an element \(w'\in S[G]\), again
by Cayley--Hamilton with coefficients in \(S\).

Thus \(u(w'w)=b\mathbf1\), and
\[
 b f_B
   =\operatorname{tr}\bigl(u(\rho_1\,w'wP(\rho_0))\bigr)
   \in\mathcal J ,
\]
since \(w'wP(\rho_0)\in\mathfrak a\).
At a lift system \(x\), one has \(\xi_0(\rho_0)=0\),
and \(u_x(\rho_1)\) is zero off that character. Hence
\[
 f_B(x)
  =\mu_0P(0)(x)
  =\mu_0\det(T_x(B))\prod_{e=0}^{t'-1}\det(\xi_e(B)).
\]
Every determinant \(\det(1-u(g))\) is covered by the
same \(f_B\), because \(1-g\) belongs to the left
ideal \(\mathcal I\) modulo \(\ker u\). Combining
the matrices satisfying the congruences and summing their integral weights
gives the common \(f\) used above. The argument
does not introduce factorial denominators or require
changing the coefficient embedding or the marked
system set.

\subsection{The highest squarefree coefficient and the original test space}
\label{sec:top-coefficient-clearing}

\sectionopening{In this subsection, the polynomial of Section~\ref{sec:marked-ribet-coefficient} must be
evaluated on the space at the original level. We use the spherical
root construction of Section~\ref{sec:marked-spherical-root-chain} to
track the top squarefree coefficient under this restriction.}

\smallskip
\indent\textit{The type projection and the order of the congruence.}
Write \(r'\) for the source rank of this descent pair and
\(G_c=\prod_{w\in S_M}\mathrm{GL}_{r'}(k_w)\).
For the irreducible finite types \(\lambda\) with the
prescribed parameters the coefficient of \(g\in G_c\) in the
projector is
\[
 |G_c|^{-1}\sum_\lambda \dim(\lambda)\,
                              \operatorname{tr}\lambda(g^{-1}).
\]
Each trace is a sum of roots of unity. The residue action of
\(g\) is right translation by an integral lift of the first
block of \(g\), multiplied by \(\prod_{w\in S_M}\psi_w(\det g_w)\).
The scalar is a root of unity, and right translation by the
lift permutes the points integral over \(\ell\).

The lift is
supported at the specified old places and their conjugates.
The block embeddings in the groups defining \(C_G\) show
\(|G_c|\mid C_G\). Hence \(C_G Qy\) is integral for integral
\(y\), also when \(\ell\) is an old prime. This conclusion
holds in the original level with the type condition imposed:
one takes the given level and character space at the old and
twist places, its \(Q\)-fixed subspace, and the spherical
invariants outside those places. Raising auxiliary level
changes only the last invariance condition.

Fix the chosen original system \(x_0\). There are finitely
many systems at the original level in the fixed type space.
For each original system \(x_k\) outside the weak lifts,
Section~\ref{sec:triangle-unit-input} gives, by definition, an element
\(g_k\in G_E\) with \(\lambda_k=\det(1-N_{x_k}(g_k))\ne0\). These values are
integral: the powers of the continuous Galois matrix are
bounded by compactness, so its eigenvalues have absolute
value at most one. Put \(n_0=\prod_k\lambda_k\), with the
empty product equal to one.

The triangle construction
first gives its index set \(I\), with a choice of primes
and root chains at every positive depth for the weak
original systems congruent to \(x_0\). Put
\[
 n_1=C_G^2n_0,\qquad
 n_2=2n!n_1^{|I|+1}.
\]
Choose a positive integer \(\nu\) with \(v_\ell(n_2)\le\nu\).
Only now select the actual depth-\(\nu\) primes and the
common raised trace algebra. At each raised system use
\(\beta_k(x)=\det(1-N_x(g_k))\) with the same \(g_k\).
The scalar \(\eta=\ell^\nu/(2n!)\) satisfies
\[
 v_\ell(\eta)=\nu-v_\ell(2n!)\ge(|I|+1)v_\ell(n_1).
\]
On passing to the coefficient DVR \(O\) of any resulting raised
family, the valuation of \(\eta/n_1^{|I|+1}\) is
\[
 v_O(\ell)\bigl(\nu-v_\ell(2n!)-(|I|+1)v_\ell(n_1)\bigr)\ge0 .
\]
Thus \(\eta\in n_1^{|I|+1}O\) at the depth fixed from the original
systems and their index set.

Use the full raised trace algebra \(\mathbb T\) acting on its
integral lattice \(L\). The raised places are indexed by \(I\).
Write \(\mathcal N_j,\partial_j\) for the local norm and
derivative from the local comparison at \(j\), and
\(\mathcal N=\prod_{j\in I}\mathcal N_j\). The groups at
different places commute, as do their local operator algebras.
The original-level space is the fixed space for the product
\(H=\prod_j G_j\) of the finite residue groups.
Use \(c=C_G\) for the common multiple of the ambient compact stabilizer orders.

Let \(H_j\) be the polynomial of
Section~\ref{sec:marked-ribet-coefficient} and put \(P_j(X)=(X-1)H_j(X)\).
For every raised system \(x\in Y\) and \(g\in G_E\), put
\[
 t_{j,g}(x)=\operatorname{tr}\bigl((N_x(\tau_j)-1)N_x(g)\bigr),
 \qquad
 s_{j,g}(x)=\operatorname{tr}\bigl(P_j(N_x(\phi_j))N_x(g)\bigr).
\]
Under the identification \(J=I,\ X_j=\alpha_j\), extend the scalar
ideal from \(S\) to
\(\mathcal J_{\mathbb T}=\mathcal J\,\mathbb T[\alpha_j:j\in I]\)
by the coefficient inclusion \(\mathbb T_O\hookrightarrow\mathbb T\).
The generators are \(\ell^\nu\operatorname{tr}N(g)\) and
\(t_{j,g}-\alpha_js_{j,g}\).
In this calculation reductions are modulo
\(\eta=\ell^\nu/(2n!)\) in the coefficient valuation ring.
Section~\ref{sec:raised-prime-tame-restriction} gives on the full raised lattice
\[
 \mathcal N_jt_{j,g}=0,\qquad
 \partial_j t_{j,g}\equiv\mathcal N_js_{j,g}\pmod\eta.
\]
For the second identity the local operator uses
\((X-q_j^{t'-1})H_j(X)\), where \(q_j\) is the residue norm.
The replacement by \(P_j\) in the trace follows from \(q_j\equiv1\bmod\ell^\nu\).
Let \(\delta'\in\mathbb T\) specify the original systems on
which the spherical root chain is required.

Section~\ref{sec:raised-prime-integral-clearing} reduces the construction
of \(Z_{j,h}\) to the relative trace and spherical annihilation verified
below. Its conclusions, for \(h\in G_j\), are
\[
 c\partial_j(\rho(h)-1)\equiv\mathcal N_j Z_{j,h}\pmod\eta,
 \qquad \delta'\mathcal N Z_{j,h}=0 .
\]
For the local and full relative traces (cf.~\cite{HigmanOperators}), take \(K\)
to be the ambient standard maximal finite compact.
Reduction at the original auxiliary primes gives
\(\pi:K\to H\), where \(H=\prod_{j\in I}G_j\) uses
the full rank \(n\) at each place. Put \(K^1=\ker\pi\).
On \(\Gamma\backslash G_f/K^1\), with \(\Gamma\)
the rational left group, let \(D\) be \(H\) or a
line stabilizer in one factor. The stabilizer at
\(x=\Gamma gK^1\) is
\[
            D_x=D\cap \pi(K\cap g^{-1}\Gamma g).
\]
Indeed a lift in \(K\) of a residue element fixing \(x\)
differs from a rational stabilizer by an element of
\(K^1\). Its order therefore divides the order of the
ambient compact rational stabilizer. At an old split place over the
odd prime \(p_i\) its integral action injects under reduction into
\(\mathrm{GL}_n(\mathbb F_{p_i})\): the principal congruence kernel
in \(\mathrm{GL}_n(\mathbb Z_{p_i})\) is torsion-free.
Block inclusion for \(n=r'+t'\le rt\) and the definition of \(C_G\)
in Section~\ref{sec:marked-norm-line} give the asserted divisibility.

On each \(D\)-orbit define an integer-valued weight
\(m_D\) equal to \(c/|D_x|\) at one point and zero
elsewhere. Each orbit point occurs \(|D_x|\) times
under translation by \(D\), so
\(\sum_{d\in D}m_D(xd^{-1})=c\).
Multiplication by the pullback of this weight commutes
with every right \(K^1\)-translation. The old and twist
compact factors, including conjugate values, lie in
\(K^1\) since their places are off the auxiliary support.
The multiplier therefore respects the original projection
\(Q\), both character equations and the auxiliary
principal levels. It preserves \(L\) because it is an
integer scalar at each gauge point. For this
endomorphism \(\Psi_D\) the orbit identity gives
\[
             \sum_{d\in D}\rho(d^{-1})\Psi_D\rho(d)=c\,1_L .
\]
In particular \(\mathcal N\Psi_H v=cv\) on the
original-level invariants. Use \(D\) equal to the
line stabilizer in the local derivative calculation.

For the spherical annihilation at \(j\), write
\(B_j(1)=p(aU)L_J(1)\) for the local operator, so
\(L_J(1)y\) is \(I_1\)-fixed. For an original spherical
vector \(x\) on a system supported by \(\delta'\),
the full norm \(\mathcal N\) is self-adjoint and
acts on \(x\) by \(|H|\). Therefore
\[
 \langle x,\mathcal N B_j(1)y\rangle
             =|H|\langle x,B_j(1)y\rangle=0
\]
by the adjoint orthogonality in
Section~\ref{sec:marked-spherical-root-chain}.
The image of \(S_j=\mathcal N B_j(1)\) lies in the
full original-level invariants. For every original-level
\(w\), the vector \(\delta'w\) is a sum of supported
vectors, and hence \(\langle\delta'w,S_j y\rangle=0\).
The local operators defining \(S_j\) commute with
the diagonal trace operator \(\delta'\). Taking
\(w=S_jy\) and replacing the second variable \(y\) by
\(\delta'y\) gives \(\|\delta'S_jy\|^2=0\).
This proves \(\delta'\mathcal N B_j(1)=0\) on the
characteristic-zero space and on the integral lattice.
Together with the local Higman operator it gives the
two stated properties of \(Z_{j,h}\).

Put \(\Delta=c^2\delta'\) and
\[
 \widetilde{\mathcal N}=\prod_{j\in I}(\mathcal N_j+\alpha_j\partial_j),
 \qquad \widetilde{\mathcal N}_S=[\alpha_S]\widetilde{\mathcal N},\qquad
 \alpha_S=\prod_{j\in S}\alpha_j .
\]
In the polynomial operator ring modulo \(\eta\) and
\(\alpha_j^2=0\), the two local trace equations give
\(\widetilde{\mathcal N}(t_{j,g}-\alpha_j s_{j,g})=0\). Coefficients in
\(\mathbb T\) commute with the local operators. Hence
\([\alpha_I](\widetilde{\mathcal N} B)\equiv0\pmod\eta\) for every
\(B\in\mathcal J_{\mathbb T}\). The quotient by \(\alpha_j^2\) does
not change any squarefree coefficient.

For \(i\ge |S|\) there is an integral \(Y_{S,i}\) such that
\[
 \Delta^i\widetilde{\mathcal N}_S\equiv Y_{S,i}\mathcal N\pmod\eta,
 \qquad Y_{\varnothing,i}=\Delta^i .
\]
Indeed the empty case is \(\widetilde{\mathcal N}_\varnothing=\mathcal N\).
For \(S\ne\varnothing\) put \(X=c\delta'\Delta^{i-1}\widetilde{\mathcal N}_S\).
For a place \(j\notin S\), \(X(\rho(h)-1)=0\) for \(h\in G_j\),
since \(\mathcal N_j\) is a factor. For \(j\in S\), apply the
local derivative congruence at \(j\) and commute \(\delta'\)
to the right of \(\widetilde{\mathcal N}_{S\setminus\{j\}}\).
By induction, \(X(\rho(h)-1)\) reduces to
\(Y_{S\setminus\{j\},i-1}\mathcal N\delta' Z_{j,h}=0\).
Thus \(X\rho(h)\equiv X\) for all \(h\in H\). Multiplying
the full Higman identity on the left by \(X\) gives
\(cX\equiv X\Psi_H\mathcal N\). Since \(cX=\Delta^i\widetilde{\mathcal N}_S\),
take \(Y_{S,i}=X\Psi_H\).

Let \(D(\alpha)=f((\alpha_j)_{j\in I})\), with \(f\) the common
trace multiplier of Section~\ref{sec:marked-ribet-coefficient} for
the same raised space and distinguished lift \(\pi=x_0\).
The trace determinant gives \(\beta_kD\in\mathcal J_{\mathbb T}\)
for every \(k\).
On each lift system \(x\), the ordered factorization modulo
\((\alpha_j^2:j\in I)\) gives
\[
   D(x)\equiv [\alpha_I]D(x)\,\alpha_I,\qquad [\alpha_I]D(x_0)=d .
\]
Write \(D_S=[\alpha_S]D\), and put
\(i=|I|\), \(b=i+1\). Let \(A\in\mathbb T\) be the indicator
of the residual congruence class of the chosen lift.
It belongs to the integral diagonal algebra. To construct it,
for each system outside this class choose an integral
characteristic-polynomial coefficient separating it modulo
the maximal ideal from the chosen lift. Subtract the value
at the outside system and divide by the unit value at the
chosen lift.

The product \(T\) of these factors is zero
outside the class and is a unit on the class. The polynomial
\[
         1-\prod_{x\,\text{in the class}}(1-X/T(x))
\]
evaluated at \(T\) gives the indicator. All scalars here
are in the coefficient valuation ring. Put
\[
 \delta_0=\prod_k(\lambda_k-\beta_k),\qquad
 n_0=\prod_k\lambda_k,\qquad n_1=c^2 n_0,\qquad
 \delta'=A\delta_0 .
\]
Here the \(\beta_k\) vanish on the lift systems, the
\(\lambda_k\ne0\) are the detecting values at the non-weak
original systems, and \(\delta_0\) vanishes on those systems.
Consequently an original system with \(\delta'(x)\ne0\) is weak and
residually congruent to \(x_0\). For each \(j\), its complementary
spherical factor divides \(H_j\) by the product construction in
Section~\ref{sec:triangle-unit-input}. This verifies the root-chain
hypothesis used in \(\delta'\mathcal N B_j(1)=0\).
The trace relation \(\beta_kD\in\mathcal J_{\mathbb T}\) gives
\((\delta_0-n_0)D\in\mathcal J_{\mathbb T}\) by expanding the product.
The first-order lower coefficient vanishing means \(D_S=0\)
on the lift systems when \(S\ne I\).
The original-level choice above gives
\(2n!\,n_1^b\mid\ell^\nu\) in the coefficient valuation ring
before the raised prime selection.

Let \(l,v\) be original-level vectors with \(d_0l\in L\) for
an integral scalar \(d_0\).
Assume \(\delta_0v=n_0v\), \(D_Sv=0\) for \(S\ne I\), and
\(A\delta_0l=n_0 Av\).
On the raised lattice of the prescribed old type take the coefficient
\[
 G=[\alpha_I](\widetilde{\mathcal N}D)
   =\sum_{S\subseteq I}\widetilde{\mathcal N}_{I\setminus S}D_S
     \in\operatorname{End}_O(L).
\]
Each \(D_S\in\mathbb T\) commutes with the local operators. The
equality also holds after reduction modulo \(\eta\).
Since \(\Delta^b-n_1^b A^b\) is divisible by
\(\delta_0-n_0\), the vanishing modulo the congruence ideal and the factorization
of \(\widetilde{\mathcal N}_S\) yield the following congruence.
In each summand write
\(\Delta^b\widetilde{\mathcal N}_{I\setminus S}D_S
 =(\Delta^i\widetilde{\mathcal N}_{I\setminus S})\Delta D_S\)
before applying the factorization on the left. Thus
\[
 n_1^b A^b G\equiv
 \Delta^b G\equiv
 \sum_{S\subseteq I}Y_{I\setminus S,i}\mathcal N\Delta D_S
                         \pmod{\eta}.
\]
Apply this congruence to \(u=\Psi_H(d_0 l)\in L\), so
\(\mathcal N u=c d_0 l\).
The term for \(S\) on the right is
\[
 n_1 c d_0\,Y_{I\setminus S,i} A D_S v .
\]
Only \(S=I\) survives. Since \(Y_{\varnothing,i}=\Delta^i\),
the sum is \(n_1^b c d_0 A^b D_Iv\).
Write \(L=L_{\rm raised}\). Since \(A^bGu\in L\) and
\[
 n_1^b\bigl(c d_0 A^b D_Iv-A^bGu\bigr)\in\eta L
       \subseteq n_1^b L,
\]
cancellation in the ambient vector space gives
\(c d_0 A^b D_Iv\in L\). The functions \(A,D_I\) act by
scalars on each \(V_{\rm orig}\cap W_x\). Hence this vector
belongs to \(V_{\rm orig}\cap L=L_{\rm orig}\) by
Section~\ref{sec:integral-raised-traces}.
Thus the exact clearing function before the type denominator
is
\[
                         s=A^bD_I=AD_I .
\]
At the chosen lift system \(x_0\) it has value \(D_I(x_0)\).

For the fixed descent pair at the original level, let \(Z\) be
the span of a collection of good lift eigenvectors as above, each
of a fixed old type and cofinite Hecke system. Choose a good
ambient type idempotent \(e_0\) whose image contains their types.
The distinguished system \(x_0\) above is the system of one of
these generators. Taking all the generators gives the full good
lift space.
At a split place \(w\)
outside the descent level and its conjugate, write \(q=\mathrm N w\)
and let \(\nu_w\) be the source splitting-character value of
Section~\ref{sec:normalized-trace-multiplicities}. With
\(T_{w,a}\) the spherical double-coset operators on the original
space and \(T_{w,0}=1\), set
\[
 K_w(Y)=\sum_{a=0}^n(-Y)^a q^{\binom a2}T_{w,a},
 \qquad X_w=(\nu_w q^{t'-1})^{-1}.
\]
On a simultaneous eigenvector at \(w\) with monic polynomial \(H\),
this acts as \(Y^nH(Y^{-1})\).
The false-lift subspaces are
\[
            F_w=\operatorname{ran}e_0\cap Z^\perp
                                 \cap\ker K_w(X_w).
\]
Let \(Q\) be the self-adjoint projection to the fixed lift type
used for \(x_0\), with \(\operatorname{ran}Q\subseteq
\operatorname{ran}e_0\).

Each lift generator of \(Z\) has a fixed old type and is an
outside-level Hecke eigenvector by Section~\ref{sec:main-trace}.
Orthogonality of the type idempotents makes \(Q\) zero or the
identity on each generator. Thus \(QZ\) is spanned by lift
vectors of the selected type, and all its systems belong to
\(\mathcal X\) on inclusion in the raised space. Let \(P_x\)
be the orthogonal projection to the original summand of a cofinite
system \(x\). The spherical operators away from the level form a
commuting algebra closed under adjoints. Simultaneous diagonalization
and grouping the eigenspaces by their cofinite systems give these
projections. Each \(P_x\) commutes with the old type projections and
preserves \(Z\) and \(Z^\perp\), since the generators of \(Z\) are
outside-level eigenvectors. We use \(P_x\) only over
characteristic zero.
For an original integral test \(y\perp F_w\) for all \(w\), put
\(l=Qy\), \(v=Q\pi_Zy\), with \(\pi_Z\) the orthogonal projection.
On \(\mathcal X\) all \(\beta_k\) vanish and
\(D_S=0\) for \(S\ne I\). Hence
\[
       \delta_0 v=n_0v,\qquad D_Sv=0\quad(S\ne I).
\]
Choose a split \(w\nmid\ell\) outside the levels, the exceptional
places of a basis of each original isotypic summand
(Section~\ref{sec:integral-raised-traces}), and those of the Galois
comparison (Section~\ref{sec:cofinite-spherical-galois}). At this
\(w\) the monic polynomial \(H_{x,w}\) is common to the entire
summand of \(x\). For every weak \(x\),
\(\det(1-N_x(\mathrm{Fr}_w))=0\). The normalizing
avatar takes the value \(\nu_w^{-1}\) at geometric Frobenius.
Section~\ref{sec:triangle-unit-input} therefore gives
\[
 H_{x,w}(\nu_w q^j)=0\quad(0\le j<t'),\qquad
 K_w(X_w)|_x=X_w^nH_{x,w}(\nu_w q^{t'-1})=0 .
\]
For each weak \(x\), the vector \(v_x=P_xQ(y-\pi_Zy)\) lies in
\(\operatorname{ran}Q\subseteq\operatorname{ran}e_0\), in
\(Z^\perp\) and in \(\ker K_w(X_w)\). Thus \(v_x\in F_w\).
Since \(QP_xv_x=v_x\),
\[
 \|v_x\|^2=\langle y-\pi_Zy,QP_xv_x\rangle
           =\langle y-\pi_Zy,v_x\rangle=0.
\]
Here \(y\perp F_w\) and \(\pi_Zy\in Z\).
On the other systems \(\delta_0\) vanishes by the detecting factors.
Thus \(\delta_0(l-v)=0\) and \(A\delta_0l=n_0Av\).

The integral realization of \(Q\) at its base level uses
\(cQy\in L\) for integral \(y\). Taking \(d_0=c\) gives the following bound.

\begin{proposition}[Clearing on the original test space]
\label{prop:clearing-on-original-tests}
The operator \(c^2sQ\pi_Z\) is integral on the original integral
tests perpendicular to \(F_w\) for all \(w\). Its coefficient at
the selected system satisfies
\[
 v_\ell\bigl(c^2s(x_0)\bigr)
 \le \mathrm{sel}+2t'\mathrm{ram}
                  +r'\mathrm{loc}_\ell+\mathrm{err}_\ell .
\]
\end{proposition}
Here \(r'\) is the rank of the source, \(t'=n-r'\), and the inequality is
the quantitative first-order bound of
Section~\ref{sec:marked-ribet-coefficient} on \(c^2D_I(x_0)\).
The coefficient extraction introduces no further valuation
loss. The \hyperref[sec:simultaneous-original-clearing]{simultaneous
clearing argument in Section~\ref*{sec:compression-trivial-norm}}
combines the restrictions to the original space for all basis
generators and gives this allowance at every basis vector.

\part{Period comparison and the lower determinant bound}\label{part:lower}

\section{Period vanishing and the integral comparison lattice}
\label{sec:comparison-vanishing-lattice}

\sectionopening{In this section, we use the finite support of Section~\ref{sec:adjacent-unfolding} to
determine the terms that survive in the comparison periods. The integral
first factors and their common scalar give the lattice used in
Section~\ref{sec:comparison-operator-first-lifts}.}

\subsection{Vanishing of the marked comparison periods}
\label{sec:marked-comparison-period-vanishing}

\sectionopening{In this subsection, the finite support of the data in Section~\ref{sec:adjacent-unfolding}
forces certain kernels to vanish after integration. We establish the
vanishing with the original local characters and measures before using
it in Section~\ref{sec:original-comparison-tests}.}

Use the marked pair \(W,V=I_n\), the original inclusion
\(\iota_0:W\hookrightarrow V\) on first indices, and the
split sets \(S_M,Q\) of chosen and twist places. The
places in \(S_M\) are the divisors of \(\pi_M\), and every
residue character on the exact support \(Q\) is nontrivial. These sets
and their conjugates are disjoint in the construction.
Let \(S=S_M\cup Q\). At \(w\in S\) write \(k_w\)
for its residue field and \(\chi_w\) for the exact residue
character in the descent pair. Fix the false lift \(\Xi\):
it belongs to the good idempotent, is perpendicular to the
good lift image at this level, and is killed by the marked
Hecke polynomial at a split place off \(S\cup\bar S\).

At a chosen place and a nonzero residue covector \(\lambda\) of
length \(r=\dim W\), put
\[
 H_\lambda=\{1+u\lambda:\det(1+u\lambda)\ne0\},\qquad
 \mathcal A_\lambda
    =\sum_{s\in H_\lambda}\chi_w(\det s)^{-1}s .
\]
In a basis with \(\lambda=(1,0,\ldots,0)\), \(H_\lambda\)
is the product of the lower unipotent radical for the
\((1,r-1)\) parabolic and the first \(\mathrm{GL}_1(k_w)\).
The operator \(|H_\lambda|^{-1}\mathcal A_\lambda\)
first projects to unipotent invariants and then to type
\(\chi_w\) on the first \(\mathrm{GL}_1\).

For a squarefree Green parameter \(c_w\), the finite
Harish--Chandra support is the collection of cuspidal
types of the irreducible factors of \(c_w\). Any
\(\mathrm{GL}_1\) of type \(\chi_w\) in those unipotent
invariants would give, by finite parabolic induction and
Frobenius reciprocity, the factor of degree one named by
\(\chi_w\). This contradicts the good-parameter condition:
\(\chi_w^{q_2}=1\) and no \(q_2\)-torsion root of
\(k_w^\times\) occurs in the polynomial. The
\(q_2\)-power condition is for the original \(\chi_w\).
The auxiliary twist is trivial on the unit group at each
old chosen place, since its conductor is supported on \(Q\).
Thus the weighted sum kills every good type at \(w\)
and hence kills \(\Xi\). This is the parabolic product
in Green's classification \cite[\S2, pp.~410--411, and \S8, Theorem~14]{Green}.

Let \(D_\eta\) be the normalized descent for the fixed twist.
For an integral finite source element \(k\), let \(s_w\) be its
reduction at \(w\in S_M\). On the target take an integral lift of
\(\operatorname{diag}(s_w,I_{n-r})\) at these places and the
identity outside the old split pairs. The simultaneous action fixes the original inclusion
matrix modulo each old place. At \(w\in Q\), right multiplication
of the selected square submatrix by \(k_w\) multiplies its residue
character by \(\chi_w(\det k_w)\), which cancels the inverse factor
in the Weil action. Thus the block datum is multiplied by
\(\prod_{w\in S_M}\chi_w(\det s_w)^{-1}\). Moving the target
translation through the class pairing gives
\[
 (D_\eta\Xi)(gk)=D_\eta\bigl(\rho_\eta(s)\Xi\bigr)(g),
\]
where \(\rho_\eta(s)\) is translation by this lift multiplied
by \(\prod_{w\in S_M}\chi_w(\det s_w)\).
Taking \(s=1\) gives the original principal source level.
The twist has weight zero. The real coefficient projection and
the square-integrability argument of
Sections~\ref{sec:bottom-descent-real-type}
and~\ref{sec:marked-adjoint-good-holomorphic} therefore apply
termwise to the finite target class sum at this twist.
Unfolding that sum pairs \(D_\eta\Xi\) against each source form
\(y\) by pairing \(\Theta y\) with \(\Xi\), up to the fixed nonzero
normalizing scalar.

Insert the self-adjoint idempotent \(e_0\) on \(\Xi\) and
move it to \(\Theta y\). The finite intertwining relation
gives \(e_0\Theta y=\Theta(e_0y)\), a good lift, so the
pairing is zero. The normalized descent lies in that source
space and therefore vanishes. At the original block
finite datum the kernel at the harmonic highest vector
is exactly this normalized descent up to conjugation
and a nonzero scalar.

\subsubsection{The real type in the bottom descent}\label{sec:bottom-descent-real-type}

\sectionopening{In this subsection, we determine the type for the descent used in Section~\ref{sec:original-comparison-tests}.}

At a place \(\tau\), write the decreasing source stem
as \(\varsigma_0,\ldots,\varsigma_{r-1}\).

Write \(a=k+j-1\), \(b_-=m-j\), \(n=r+t\), and
\(w=w_j(\tau)\). Then \(a+b_-=r\). The matrices for
the positive source sector use the first \(a\) stem
coordinates in decreasing order. Those for the
negative sector use the last \(b_-\) in increasing order.
The two families of column counts are
\[
 \begin{split}
 k^+(h)&=\bigl(\varsigma_{h-1}
       -\max(\varsigma_h,(t-1)/2-w)-1\bigr)_+,\\
 k^-(h)&=\bigl(\min(\varsigma_{r-h-1},-w-(t-1)/2)
                       -\varsigma_{r-h}-1\bigr)_+ .
 \end{split}
\]
Here one uses the first formula only through height \(a\)
and the second only through height \(b_-\).
At a missing endpoint the respective middle block endpoint
is used. The inequality
\(\varsigma_i+w\ge \Delta/2\) for \(i<a\), and
\(\varsigma_i+w\le-\Delta/2\) for \(i\ge a\),
makes all entries beyond these heights zero.

In the compact
target the column multiplicity at height \(h\) is
\(k^+(h)+k^-(n-h)\), and the determinant exponent is
\(-\sum_h k^-(h)\).
The differences of consecutive twice Harish--Chandra
parameters are twice these column multiplicities plus two.
At position \(a\), the determinant exponent cancels the
whole negative contribution. It follows that after
subtracting \(2u-1\), where
\(u=b_-+w-\lfloor r/2\rfloor\), the compact twice
parameter is the source twice stem with the inserted block
\[
 -2w+t-1,\ -2w+t-3,\ \ldots,\ -2w-t+1
\]
between the two sectors. This is the regular discrete-series
theta correspondence with one inserted compact block,
after the known determinant shifts of the Weil action.
After removing the determinant twists, the retained Harish--Chandra
entries are \(\eta_i=\varsigma_i+w\). The inserted entries are
\(\gamma_b=(t-1)/2-b\), \(0\le b<t=n-r\). In these units,
\[
 \min_i|\eta_i|\ge\Delta/2\ge(t+1)/2,\qquad
 \min_{i,b}|\eta_i-\gamma_b|
       \ge(\Delta-t+1)/2>500(r+n)^3
\]
for sufficiently large \(x\). The positive source sector has
\(a\) positive entries and the negative sector has \(b_-\)
negative entries. Thus the retained entries all have positive
signature on the target, and the inserted string adds \(t\)
positive directions, giving \(U(a+b_-+t,0)=U(n,0)\).
Li's regular discrete-series correspondence therefore gives
nonvanishing on this target as well as the indicated compact type
\cite{LiThetaCohomology}, in the parameter convention of
\cite[Theorem~2.7(b)]{PaulFirstOccurrence}. See also
\cite[Lemma~8.2]{IchinoRealTheta}.

The polynomial is the product of powers of leading
minors in the two sectors. For the positive sector use the
first target spaces in decreasing order and the positive source
order just given. For the negative sector use the last target spaces in reverse order and the negative source order just
given. These two sets of target spaces are disjoint because
\(a+b_-=r<n\).

The determinant polynomials are nonzero.
A raising operation either kills a given minor or duplicates
one of its covectors or columns. A mixed Laplacian differentiates
one positive variable and one negative variable with the
same target space. This gives zero by the disjoint covector sets.
Thus the polynomial is jointly harmonic and highest in
the two compact orders. Its target weight of the part is obtained
by adding the positive part sizes and subtracting the
negative reversed lengths, plus the vacuum determinant
shift, which is canceled by the splitting character.

It is exactly the compact representation with column
multiplicities and determinant exponent described above.
The polynomial is the image of its marked highest vector
by the Cartan product, since evaluating both highest
vectors on the ordered coordinate arrays gives these same
leading minors. Thus projection to that compact target
highest line is nonzero. Howe's compact-member
duality makes the projected oscillator one irreducible
representation of the source group. This proves the
occurrence used in the compact bump argument.

The local oscillator correspondence
expresses the lift with any polynomial Fock vector at that
same finite datum as a real convolution of the harmonic lift. The normalized descent therefore
vanishes there for every polynomial Fock vector.
For this assertion let \(K=U(n)\) at one real place, with
probability Haar measure, and let \(v\) be the unit highest vector
in the compact type \(\tau\) of the harmonic. Set
\(c(k)=\langle v,\tau(k)v\rangle\), \(d_\tau=\dim\tau\).
Schur orthogonality gives the matrix unit
\[
 p=\int_K d_\tau\overline{c(k)}\,\omega(1,k)\,dk
\]
on the oscillator. The conjugate scalar coefficient \(y\) of
\(\Xi\) satisfies \(R(d_\tau c)y=y\). In the bilinear descent,
changing \(h\) to \(hk^{-1}\) replaces \(c(k)\) by
\(c(k^{-1})=\overline{c(k)}\); hence the descent of \(Q\)
equals the descent of \(pQ\). Take the product over the real places.

The projected joint harmonic is the original highest vector.
Its orbit under the smaller real group has dense linear span
in the matched irreducible theta representation.
A polynomial vector projected to it is compact-type finite.
For its finitely many compact types the image of compactly
supported smooth bump averages of the projected harmonic is
dense and has finite dimension after the compact-type projection.
It is therefore the entire finite-type subspace.

The compact-type
projection can be absorbed in the smooth bump by averaging
over the real maximal compact. This expresses the projected
polynomial exactly as one compact bump average. Moving that
average to the source variable gives the claimed convolution.
The finite vector stays fixed and the compact support justifies
the interchange on the definite target quotient. Trivializing the second character of the
kernel multiplies the descent by a character of \(\det g\),
so leaves its vanishing intact.

Here is the extension from the block datum to every
finite test off the original vacuum places.
Fix a real polynomial and a source point \(g\).
Call the corresponding descent pairing \(B(\Psi,\Xi)\),
linear in \(\Psi\) and conjugate-linear in \(\Xi\).
At \(w\in S\), write a matrix as \(z=(z',z'')^{\mathsf t}\)
in the marked blocks, with \(z'\) an \(r\)-by-\(r\) block.
Say that the block ratio is allowed at \(w\) if
\(z'\) is invertible over the local field and
\(z''z'^{-1}\) is integral, with zero reduction at
\(w\in S_M\). The block function \(\Psi_{\rm bl}\) on
integral matrices is the indicator of the marked inclusion
modulo \(w\in S_M\), multiplied at \(w\in Q\) by
\(\chi_w(\det z')\), extended by zero at singular
reductions. It has the original vacuum at the other
places. The conjugate place is prescribed by the split
unitary identification.

Suppose first that \(z\) has allowed block ratio at every
place of \(S\). Take the finite source element \(A\)
whose component at each \(w\in S\) is \(z'^{-1}\)
and which is the identity off \(S\cup\bar S\).
Then \(\Psi_0(x)=\Psi_{\rm bl}(xA)\) takes the value one
at \(z\). A source translation shows
\(B(\Psi_0,\Xi)\) is the original block descent at \(gA\)
times an invertible Weil scalar. Thus it is zero.

The nonzero support of \(\Psi_0\) is one orbit of the
marked target level, with its character action, in the
\(S\)-coordinates. Indeed after right multiplication by
\(A\), a matrix in the support extends to an integral
invertible block matrix with that matrix as its first
columns. At \(S_M\) these columns are the marked coordinate
columns modulo the residue place, and at \(Q\) the completed
matrix is block lower triangular with the indicated first
block. These are exactly the two level conditions. On
this orbit all equivariant functions are determined by
their value at the original inclusion multiplied by
\(A^{-1}\).

Let \(C=\prod_{w\in S}(z_w+\varpi_w^{a_w}M_{n,r}(\mathcal O_w))\).
First suppose that the ratio is allowed at every point of \(C\).
Then every possible first block \(z'+\varpi_w^{a_w}B\) is invertible.
In particular every entry of \(\varpi_w^{a_w}z'^{-1}\) lies in the
maximal ideal. Otherwise, for an entry \(u\) of modulus at least one,
take \(B\) to have the single transposed entry \(-u^{-1}\).
The rank-one determinant formula then gives determinant zero.
It follows that \(x'z'^{-1}\equiv I\bmod\varpi_w\) and
\(x''z'^{-1}\equiv z''z'^{-1}\bmod\varpi_w\) for every \(x\in C\).
Thus \(C\) is contained in the orbit supporting \(\Psi_0\). Average
\(\mathbf1_C\) over this same compact target level, including
the conjugate of its level character. The translates have
finite span and factor through a finite quotient.
Equivariance of the Weil action and covariance of \(\Xi\)
give the same value of \(B(\cdot,\Xi)\) before and after
averaging. The averaged function is supported on this orbit.
The average is therefore a scalar multiple of \(\Psi_0\).
It follows that \(B(\mathbf1_C,\Xi)=0\).

Otherwise choose a point \(z\in C\) where the ratio fails at a
place \(w\), and use that point as the center of the same ball. There
exists an integral covector \(l=(\lambda,\lambda')\) with
\(lz=0\), \(\bar\lambda\ne0\), and \(\bar\lambda'=0\)
when \(w\in Q\). If \(z'\) is singular take an integral
multiple of a nonzero covector of its left kernel, normalized
to have a unit entry. Otherwise use a covector of
\((z''z'^{-1},-I)\) whose first part has a coefficient of
modulus at least one at \(S_M\), or strictly greater than
one at \(Q\).

Divide by an entry of largest modulus in
that first part. This gives exactly the asserted integrality
and residue conditions. For each \(s=1+\bar u\bar\lambda\)
in \(H_{\bar\lambda}\), lift \(\bar u\) to an integral
column \(u\) and take the target shear
\[
                 h_s=1+\iota_0(u)l .
\]
It is integral invertible since its determinant reduces
to \(\det s\), and fixes \(z\). Extend it by the identity
at the other split places with the corresponding
conjugate components.

Since \(h_s\) fixes \(z\) and preserves
\(M_{n,r}(\mathcal O_w)\), it fixes each such additive ball. Its level
decomposition is upper block triangular at a chosen
place, and at a twist place the reduction of the
off-diagonal top-right block is zero. By that decomposition,
its action on \(\Xi\) is \(\chi_w(\det s)^{-1}\) times the
action of \(s\) at a chosen place, and just
\(\chi_w(\det s)^{-1}\) at a twist place.

The finite Weil translation identity implies
\(B(\mathbf1_C,h_s\Xi)=B(\mathbf1_C,\Xi)\).
At a chosen place the sum of these actions kills \(\Xi\)
by \(\mathcal A_{\bar\lambda}\). At a twist place it also
kills \(\Xi\), since \(\det:H_{\bar\lambda}\to k_w^\times\)
is onto with equal fibers, and \(\chi_w\ne1\) on its
exact support. Adding the pairings therefore gives
\(|H_{\bar\lambda}|B(\mathbf1_C,\Xi)=0\).

Every compactly supported locally constant test on the
finite split coordinates is a finite linear combination
of these cosets, each of which is covered by one of the two cases.
This proves the bottom vanishing for all finite
Schwartz--Bruhat factors with the prescribed vacuum off
\(S\cup\bar S\). Polynomial Fock vectors and such factors
have dense span in that vacuum subspace. For each fixed
source point the theta pairing with \(\Xi\) is continuous
on the datum space, by the moderate kernel estimate and
the compact definite target quotient. Passing to the
closure gives the all-datum bottom vanishing used in the
tower. 

\subsubsection{Extension through the hyperbolic planes}\label{sec:bottom-descent-planes}

\sectionopening{In this subsection, we extend the type of Section~\ref{sec:bottom-descent-real-type} through the original tower.}

Keep the original pair, level, support \(S\) and false lift
\(\Xi\) of the bottom-descent argument above.
Write \(V=I_n=I_{d_1}\oplus I_{d_2}\) for the prescribed gluing
blocks, with \(2r+2d_1+3<n\), and let \(\mathbb H^l\) be the
standard marked hyperbolic summand of rank \(2l\).
In the rank-\(r\) chain \(n=r+t\), \(t=5r\), and
\(d_1=r+9m+1\). The displayed inequality is then
\(4r+18m+5<6r\), which follows from the original bound
\(100m+9<k\) and \(r+1=k+m\).

Let \(Y\) denote the conjugate of the matrix coefficient
of \(\Xi\) at its original highest vector.
The chosen split place of the false-lift test is \(w\)
with norm \(q\), off \(S\cup\bar S\).
Conjugation of this scalar coefficient commutes with right
translation and conjugates the spectral argument of the
Hecke polynomial. Thus \(Y\) is spherical at \(w\) and
\(\mathcal P_{n,w}(X)Y=0\), where
\[
 |X|=q^{1-n+r/2},\qquad
 \mathcal P_{a,w}(X)
     =\sum_i(-X)^iq^{i(i-1)/2}T_{w,i}.
 \tag{F1}\label{eq:display-f1}
\]
The \(T_{w,i}\) are the original right-coset sums,
using compact mass one.

The parameter \(X\) in \eqref{eq:display-f1}
is \(\overline{(q^{n-r-1}a_{r,w})^{-1}}\), where
\(a_{r,w}\) denotes the rank-\(r\) Frobenius value of
the original source character at \(w\). Its modulus
comes from the rank-\(r\) character value at \(w\),
of modulus \(q^{r/2}\), and the exponent \(n-r-1\)
in the last root of the complementary Hecke string.

First suppose that the descents to \(W\oplus\mathbb H^{l-1}\)
vanish for all data vacuum off \(S\cup\bar S\), for the
source character \(a\upsilon^{l-1}\) where
\(a=\chi_W\) and \(\upsilon\) denotes its original
norm-one splitting character here. Set
\(W_l=W\oplus\mathbb H^l\), \(r_l=r+2l\).
Split off the last plane, of Gram matrix
\(J_{\mathbb H}=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)\).
For its finite adelic coordinates take the fixed integral trace-one
element \(e=c_{\mathrm{tr}}\) and a unit \(c\) of norm \(-1\)
by Section~\ref{sec:splitting-level-characters}. The matrix
\[
 B_f=\begin{pmatrix}1&-c\\ e&c\bar e\end{pmatrix},
 \qquad B_f^*J_{\mathbb H} B_f=I_2,\qquad \det B_f=c
\]
identifies the hyperbolic lattice with the original finite unitary
lattice, including at dyadic places. At infinity use
\(2^{-1/2}\left(\begin{smallmatrix}1&-1\\1&1\end{smallmatrix}\right)\),
which is orthogonal and carries \(J_{\mathbb H}\) to
\(\operatorname{diag}(1,-1)\). Removing successive planes only
reorders these blocks and leaves the summand \(W\) fixed.

Write \(g=n_0(u,g_0)k\) in Iwasawa form. At a split place the
integral compact moves an isotropic line to the specified line by
extending its primitive vector inside the kernel of its primitive
dual covector to a basis. At a nonsplit finite place the extension
is unramified. For a primitive isotropic vector take an integral
dual vector with pairing one, then subtract a multiple of the
isotropic vector to make the dual vector isotropic, using the
surjective integral trace. These two vectors split off a unimodular
plane. Its orthogonal complement admits an integral orthonormal
basis: lift a vector of nonzero norm over the quadratic residue
field, normalize by surjectivity of the unit norm, and repeat.
A nondegenerate residue Hermitian form has such a vector even in
characteristic two, by nondegeneracy of the residue trace pairing.
These local choices are integral at almost all places and give the
adelic decomposition. Let \(\theta_0\) denote the isotropic zero
slice of the theta functional. The compact
factor carries the vacuum subspace at every place off
\(S\cup\bar S\) to itself, and the radical \(n_0\) acts as the
identity on the zero slice.

The slice of the Levi action
is the Weil action of the smaller pair at \(g_0\), times
\[
 \bigl((1)_{n}(\det u)\bigr)^{-1}
                            |\det u|_{\mathbb A_E}^{n/2}.
 \tag{F2}\label{eq:display-f2}
\]
Here \((1)_n\) is the rank-\(n\) space character associated
to the trivial target automorphic character. The restriction
of the enlarged source character is \(a\upsilon^{l-1}\)
in this slice. This is the original mixed-model Levi
formula, including its change-of-variables determinant.
The zero-slice datum is still vacuum off the same set,
so its pairing with \(Y\) is zero by induction.

The remainder gives a bounded descent on \(U(W_l)\).
Here are the analytic details. Write
\(\Lambda=\theta-\theta_0\) and denote by \(k_0\) the
rational isotropic column of the plane. The zero slice is
the probability mean of the theta functional along the
adelic isotropic translations
\[
 Z=\{z k_0^*J:z\in E^{n\times1}\}
                     \subset\operatorname{Hom}_E(W_l,V).
\]
Indeed averaging the mixed-model translation characters
removes all nonzero rational basis indices, leaving that
slice. In particular \(\Lambda\) is invariant under the rational
translations \(Z(E)\), and its probability mean along
\(Z(\mathbb A)/Z(E)\) vanishes on every datum.

\subsubsection{The mixed-model height bound}\label{sec:bottom-descent-height}

\sectionopening{In this subsection, we bound the mixed theta sum used in the vanishing argument after Section~\ref{sec:bottom-descent-planes}.}

Let \(\delta\) be the first Euclidean minimum of the
moved integral source lattice, with its original positive
Euclidean archimedean metric.

Put \(H=\max(1,\delta^{-1})\).
If \(\delta<1/4\), the \(E\)-span of the vectors of length
\(<4\delta\) is totally isotropic. Indeed, the pairings of
such vectors are integral at every finite place and have
absolute value \(<1\) at every embedding, so vanish by
the product formula. At each infinite place \(\tau\), with sign
matrix \(J_\tau\), the completion \(I_\tau\) of this isotropic subspace
and \(J_\tau I_\tau\) are Euclidean orthogonal and dual for the signed
pairing. At every \(\tau\) simultaneously, in the Euclidean splitting
into \(I_\tau,J_\tau I_\tau\), and their common orthogonal complement,
multiply the first factor by two, the second by \(1/2\), and the
third by one.

This is a
signed unitary map of norm at most two. It doubles the
lengths of the short vectors and decreases the others
by at most a factor of two. The new first minimum
is therefore at least \(2\delta\). Iteration of the inverse
moves on the adelic point puts its minimum above \(1/4\),
using a purely real product of norm \(O(H)\).
For the resulting point, the lattices in the Euclidean coordinates
have fixed covolume, since \(g\) is unitary, and first minimum
at least \(1/4\). Minkowski's second theorem bounds their
last minimum. Choose a full set of independent lattice
vectors of bounded length. They span a sublattice of bounded
index by Hadamard's inequality. Its possible enlargements,
in the coordinates of these vectors, lie between
\(\mathbb Z^N\) and \(\frac1{D}\mathbb Z^N\), where \(N\) is the
real dimension and \(D\) is a common multiple of the possible
indices. There are finitely many such enlargements. Choosing
a basis in each gives a uniformly bounded \(\mathbb Z\)-basis
of the moved lattice, with uniformly bounded inverse basis
matrix since its covolume is fixed.

In the corresponding rational basis, the matrices for
multiplication by a fixed integral basis of \(\mathcal O_E\)
have bounded integer entries. The signed Hermitian pairings
of the basis vectors lie in the fixed fractional ideal of
pairing values and are bounded at every embedding, so they
also have only finitely many possible values.
Two bases with the same multiplication matrices and
pairings are carried into one another by an \(E\)-linear
unitary map defined over \(F_0\). Fix one rational basis
and one finite lattice representative for each realized
set of these values. After the corresponding rational
left translation, the finite point lies in that representative
times the compact stabilizer of the original finite lattice.
The real point and its inverse are bounded because they
carry the fixed real basis to the bounded moved basis.
This gives a compact set of representatives for all points
with first minimum at least \(1/4\).
The definite target has a positive uniform lower bound
on its first minimum, by integrality of the signed
pairing and the product formula. The same argument
gives a compact set of representatives there.

The theta distribution on a rational Schr\"odinger
polarization is a rational lattice sum. On a fixed finite
Schwartz space it is bounded by a finite-order Schwartz
seminorm at infinity, by summing a decaying power on
the rational lattice. Compact sets of finite translates
of such a space are contained in another fixed finite
Schwartz space. At infinity compact sets of Weil
translates act boundedly on each fixed seminorm, allowing a
higher fixed seminorm on the source vector.

For a general real
move the conjugation formula on the position and
differentiation operators is its linear symplectic action.
Together with unitarity on \(L^2\), this bounds a
fixed Hermite Sobolev norm of the image by a polynomial
in its matrix norm times a fixed Hermite Sobolev norm
of the source vector. The real symplectic action of the pair is
the linear Hom action, whose norm is polynomial in
the two matrix norms. Rational invariance of theta
and the preceding compact reduction consequently give
\[
  |\theta(\omega(g,h)\phi)|\le C H^A p(\phi)
\]
with one fixed Schwartz seminorm \(p\) on the finite
Schwartz spaces in use, uniformly in the definite
target \(h\).

In the short-translation argument each difference is
conjugated past \(\omega(g,h)\), after choosing the rational
representative with the fixed short isotropic vector.
The transformed finite shifts fix the test because its
finite stabilizer contains the fixed ideal used for the
coefficient representatives. The real shifts have size
\(O(H^{-1})\) and are in one isotropic family, so commute.
The fundamental theorem of calculus along a real
Heisenberg one-parameter group bounds a difference by
its length times the seminorm of the corresponding
position or derivative operator. Repeating for \(A\)
or more differences gives a factor \(H^{-A}\) in a
higher fixed seminorm of the original polynomial Fock test.
The following averaging identity applies this estimate directly to
the full theta functional.

If \(H>2\), choose a shortest rational integral source
vector of length at most \(2/H\). Its norm pairing is
integral at finite places and of absolute value less than
one at the archimedean places, so it is isotropic by the
product formula. Witt's theorem moves it to \(k_0\) by a
rational translate \(\gamma\) of the source. Rational
invariance of the full kernel allows the descent at
\(\gamma g\) in place of \(g\); the zero-slice integral at
that point is again zero. At the definite target, a rational
basis in its moved lattice has uniformly bounded lengths:
Euclidean covolume is fixed and the first minimum is
bounded below, so Minkowski's second theorem bounds the
last minimum. With this basis \(d_j\), the maps
\(d_j k_0^*J\) span \(Z\), are integral in the moved Hom
lattice, and have real lengths \(O(H^{-1})\).

Choose a fixed compact open additive ideal in the finite
coefficient coordinates which makes the transformed finite
shifts act trivially on the fixed Schwartz vector. Such an
ideal works uniformly because the moved finite rank-one maps
are integral. Additive approximation gives representatives for
the adelic quotient with finite coefficients in this ideal,
and the archimedean coefficients can then be taken in a fixed
compact fundamental domain for the corresponding rational
coefficient lattice.

Give \([Z]=Z(E)\backslash Z(\mathbb A)\) probability Haar measure.
For \(j\ge1\) and the moved datum \(f\), rational periodicity and
isotropy give
\[
 (\theta-\theta_0)(f)
  =\int_{[Z]^j}\theta\!\left(\prod_{i=1}^j
                     (1-\varrho(z_i))f\right)\prod_{i=1}^j dz_i.
\]
Indeed each nonempty term of the expanded product averages to
\(\theta_0(f)\), since translation preserves Haar measure on
\([Z]\); their signed coefficients sum to \(-1\). The rational basis
\(d_j k_0^*J\) identifies this probability measure with that on the
coefficient quotient, independently of the chosen basis. After conjugation
each finite shift fixes the test and each real shift has length
\(O(H^{-1})\). Integrating its Heisenberg generator gives one factor
\(H^{-1}\) per difference in the Schwartz seminorm bound.

For the polynomial Fock datum all the resulting Schwartz
seminorms are finite. Taking \(j\ge A\) bounds the
remainder uniformly, by
\(C' H^A H^{-j}\). For \(H\le2\) use the initial
operator norm bound directly. The short translations act in the Schwartz model of the
same pair, and their seminorm bounds apply to every fixed
finite Schwartz factor at \(S\). Integrating against bounded \(Y\) on the
compact definite target proves boundedness of the descent.

The local Hecke transfer now kills this bounded function.
For a polynomial Fock datum with the required off-level
vacua write \(F_l\) for its descent to \(W_l\),
\(k=n-r_l\), \(\alpha=\mathrm{frob}_{r_l}(a\upsilon^l,\bar w)\),
and \(\beta=\mathrm{frob}_n(1,\bar w)\).
The vacuum at \(w,\bar w\) makes \(F_l\) spherical and
gives the exact adjoint transfer
\[
 0=\prod_{i=0}^{k-1}(1-q^i\alpha X)
          \mathcal P_{r_l,w}(X')F_l,\qquad
                   X'=q^k\alpha\beta^{-1}X .
 \tag{F3}\label{eq:display-f3}
\]
In the transpose descent the original target Hecke
operator moves by right-invariant Haar integration to
its inverse double cosets at \(\bar w\).

The split
inverse-transpose relation reads these at \(w\) in the
source group. The determinant factors on the vacuum have
moduli \(|\alpha|=q^{r_l/2}\), \(|\beta|=q^{n/2}\).
There is no conjugation of \(X\) at this step, since the
kernel integration with \(Y\) is linear.
To check the local rectangular vacuum identity in \eqref{eq:display-f3},
use the split coordinate at \(v=\bar w\), whose residue field
has order \(q\). Put \(\Lambda=\mathcal O_v^a\). For each
\(U\subseteq k_v^a\) choose \(\gamma_U\) with elementary divisors
\(1,\varpi_v\) and \(\ker\bar\gamma_U=U\). Then
\[
 \gamma_U^{\mathsf t}\Lambda/\varpi_v\Lambda=U^\perp,
 \qquad
 \varpi_v\gamma_U^{-1}\Lambda/\varpi_v\Lambda=U,
\]
where the orthogonal complement is for the standard dot product.
These equalities classify the right cosets by their image lattices.
Thus the representatives in the coordinate at \(v\) are
\(\gamma_U^{\mathsf t}\) for the positive elementary double coset
and \(\gamma_U^{-1}\) for its inverse at the conjugate place.
On an \(n\)-by-\(r_l\) matrix \(Z\), the large group's inverse
left substitution is \(\gamma_U^{-\mathsf t}Z\) and the small
group's right substitution is \(Z\gamma_U^{-1}\). Hence in the
vacuum test the matrix is \(Y'\gamma_U^{-1}\), with
\(Y'=Z^{\mathsf t}\) and \(a=n\) on the large side, and
\(Y'=Z\) and \(a=r_l\) on the small side. In a basis adapted to \(U\),
\[
 Y'\gamma_U^{-1}\text{ integral}
 \quad\Longleftrightarrow\quad
 Y'\text{ integral and }U\subseteq\ker\overline{Y'} .
\]
Indeed the columns in the directions of \(U\) must be divisible by
\(\varpi_w\); the remaining columns must be integral. Thus both
operators vanish off the integral matrices. On an integral matrix
of residue rank \(a_0\), the contributing subspaces lie in kernels
of dimensions \(n-a_0\) and \(r_l-a_0\), respectively. Both base
change characters at \(\bar w\) are unramified, since the original
source character and \(\upsilon\) are unramified there, and the target
character is trivial. A subspace of dimension \(i\) therefore
contributes determinant factor \(\alpha^i\) or \(\beta^i\).
For a residue space of dimension \(d\), the finite binomial identity is
\[
 \sum_{U\subset k_w^d}(-s)^{\dim U}q^{\binom{\dim U}{2}}
                  =\prod_{j=0}^{d-1}(1-q^js).
\]
With \(\beta X'=q^k\alpha X\), the two sums are consequently related by
\[
 \prod_{j=0}^{n-a_0-1}(1-q^j\alpha X)
 =\prod_{j=0}^{k-1}(1-q^j\alpha X)
    \prod_{j=0}^{r_l-a_0-1}(1-q^j\beta X').
\]
This gives \eqref{eq:display-f3} for all \(X\) in the original Haar
normalization.

The factors in \eqref{eq:display-f3} are nonzero: by \eqref{eq:display-f1},
\[
 q^k|\alpha X|=q^{1-l}\le1,\qquad
 q^{r_l+1}|X'|
      =q^{(r_l+r+4-n)/2}\le1 .
\]
The second inequality follows from \(2r+2d_1+3<n\)
and \(l\le d_1\). For a bounded spherical function \(F\)
on the source, the absolute sum of the coefficients of
the Hecke right-coset operator \(\mathcal P_{r_l,w}(X')\)
is
\[
 \sum_{U\subset k_w^{r_l}}q^{\binom{\dim U}{2}}|X'|^{\dim U}
  =\prod_{i<r_l}(1+q^i|X'|)
  \le\exp(q^{r_l}|X'|)\le e^{1/2}<2.
\]
The term from \(U=0\) has weight one and acts as the
identity.

Isolating it proves
\(\|F_l\|_\infty\le(e^{1/2}-1)\|F_l\|_\infty\), so
\(F_l=0\). This uses no spectral decomposition of the
noncompact source. Density of polynomial and finite
Schwartz factors extends this to every datum fixed by
the off-level vacuum projection. Induction starting
with the bottom-descent argument above gives
vanishing at \(l=d_1\). Every conjugate matrix coefficient
of \(\Xi\) has the same vanishing: translates of the highest
vector span the irreducible Weyl space, and a real
translation of the coefficient corresponds to the inverse
real translation of the datum, leaving its finite
projection fixed. 

Next we pass from these descents to the prescribed block
period. Write \(T\) for the complement of \(S\cup\bar S\).
For a continuous function \(Y_0\) on \([U(V)]\) fixed by
the integral group at \(T\), suppose first that its
descents to the split space \(\mathbb H^{d_1}\) with
character \(\upsilon^{d_1}\) vanish for all data vacuum at
\(T\). Fix \(h_1\in U(I_{d_1})(\mathbb A)\) and set
\[
 g_0=\operatorname{diag}(h_1,1),\qquad
 I(h)=\int_{[U(I_{d_2})]}
                 Y_0(\operatorname{diag}(h_1,h_2)h)\,dh_2 .
\]
Let \(o_1\) be the original orthonormal first-block basis
and define
\[
  x(g)=g^{-1}o_1 h_1,\qquad
  W(x)=|\mathrm{vac}(\alpha_0 x)|^2,\qquad
  \psi_u(x)=\psi\!\left(\delta\sum_{i,j}
                             u^{\circ}_{ij}x_{ij}\right).
\]
Use the rational skew element \(j_{\rm W}=-1/\sqrt{-d}\) and the
finite idele \(\alpha_{\rm W}\) of Section~\ref{sec:period-finite-coordinates}.
The idele \(\alpha_0\) has finite component
\(\alpha_f=(\alpha_0)_f=\alpha_{\rm W}\) and component
\((2\pi\operatorname{Im}\tau(j_{\rm W}))^{-1/2}\) at \(\tau\).
The vacuum support is \(\alpha_f\widehat{\mathcal O}_E\) in each finite
coordinate, so \(W(x)>0\) precisely when \(x_f\) is integral.
The idele \(\delta=j_{\rm W}\alpha_0\bar\alpha_0\) generates the
inverse different at finite places, and \(u^\circ\) removes the
finite components of \(u\) at \(T\) and their conjugates.

Parametrize the Siegel center by the skew block \(C-C^*\), for
\(C\in\operatorname{Mat}_{d_1}(\mathbb A_E)\). Write
\(G_z=z^*Jz\) for a rational matrix \(z\) in the mixed theta sum and
\(\psi_E\) for the additive character through the absolute trace.
The mixed term has multiplier \(\psi_E(-j_{\rm W}\operatorname{tr}(G_z C))\):
in its half-trace formula \(\operatorname{tr}(G_z C^*)=
\overline{\operatorname{tr}(G_z C)}\) and \(\bar j_{\rm W}=-j_{\rm W}\).
Multiply the zero descent by
\(\psi_E(j_{\rm W}\operatorname{tr}(I_{d_1} C))\) and average
over adelic matrices modulo rational matrices with probability Haar.
Additive orthogonality gives
\[
 \int \psi_E\!\left(j_{\rm W}\operatorname{tr}((I_{d_1}-G_z)C)\right)\,dC
       =\mathbf1_{G_z=I_{d_1}}.
\]
For \(d_1>0\) this kills the zero matrix and all matrices of deficient rank.
For \(d_1=0\) the empty matrix is the unique term.
The surviving matrices are isometric rational embeddings.
They are one rational orbit by Witt's theorem, with
stabilizer the original rational \(U(I_{d_2})\).
Fix the Siegel Levi point and take compact sets of representatives
for the definite quotient and for the additive unipotent quotient.
The finite supports of the translated mixed slices impose
\(z\in\mathfrak a^{n d_1}\) for a fixed fractional ideal
\(\mathfrak a\) of \(E\). Their real Schwartz seminorms are
uniformly bounded on these compact sets, and the unipotent
character has modulus one. Thus the sum of absolute values is at most
\[
 C_N\sum_{z\in\mathfrak a^{n d_1}}(1+\|z\|)^{-N}<\infty,
 \qquad N>n d_1[E:\mathbb Q].
\]
The last inequality follows by counting lattice points in dyadic
annuli. The bounded factor \(Y_0\) preserves this majorant.
We may therefore take the coefficient term by term and unfold
the surviving orbit to the quotient by its rational stabilizer
with the original ambient Haar measure.

Read the coefficient at the Siegel Levi element with
matrix \(\alpha_0 h_1\), and use the Heisenberg translate
of the original vacuum by the isotropic vector whose
adapted coordinates are \(\alpha_0\overline{u^\circ}\).
It is vacuum at \(T\). Its mixed slice at \(\alpha_0 x\)
is a common nonzero scalar times \(W(x)\psi_u(x)\):
the slice of the vacuum is the squared Gaussian with
integral finite support, and the translation supplies
the displayed character, since the half pairing on the
isotropic slice doubles there to \(\delta\).

The Levi scalar is the nonzero factor \eqref{eq:display-f2} for
\(\alpha_0 h_1\). Neither scalar depends on the basis
being integrated. After canceling them and integrating
first over the unchanged stabilizer quotient, the
vanishing coefficient gives
\[
 \int_{U(I_{d_2})(\mathbb A)\backslash U(V)(\mathbb A)}
          W(x(g))\psi_u(x(g))I(g_0^{-1}g)\,d\dot g=0
                           \qquad\text{for every }u .
 \tag{F4}\label{eq:display-f4}
\]
The quotient measure is the quotient of the original
group Haar measures, and the inner integral defining
\(I\) uses the original adelic quotient Haar measure.

The positive weight in \eqref{eq:display-f4} detects the period at the
chosen basis. On its support the finite basis is integral
and orthonormal. Integral Witt extension at each finite
place extends this basis to an integral unitary matrix.
At a split place this is completion of a direct summand;
at an inert place the basis splits off a unimodular
orthogonal summand, whose complement is isometric to
the standard complement (unramified Hermitian lattices
are classified by rank when unimodular).

This applies
also at residue characteristic two, where the
unramified trace map is still onto. Here the nonsplit finite extensions are unramified:
primes dividing \(q_1\) split in \(K\), and at \(d\)
the total conjugation is nontrivial on the unramified
cyclotomic component. At other primes the compositum is
unramified. Taking the compact
real extension as well, every nonzero-weight basis
is read on the product of the real compact and the
finite integral group.

More precisely, put \(G=U(V)\), \(H_2=U(I_{d_2})\), and
\(K=G_\infty\prod_{v<\infty}G(\mathcal O_v)\) for the standard
lattice. When \(W(x(g))>0\), choose \(k\in K\) with
\(x(g)=k^{-1}o_1\). Then \(gk^{-1}o_1=o_1h_1\), whence
\[
 g\in H_2(\mathbb A)g_0K.
\]
The support of the integral in \eqref{eq:display-f4} is therefore
contained in the compact image of \(g_0K\) in
\(H_2(\mathbb A)\backslash G(\mathbb A)\). The inner period is
unchanged by left multiplication of \(g\) by \(H_2(\mathbb A)\),
by right invariance of its quotient measure. Two integral
representatives with the same characters \(\psi_u\)
have identical basis coordinates off \(T\), by nondegeneracy
of the additive pairing. Multiplying on the right by
the \(T\)-component of their relative integral matrix
then identifies their full bases and leaves \(Y_0\) fixed.
Thus \(\overline I\) is a continuous function of the array
of these characters on the compact character image.

The character span on this compact image contains \(1=\psi_0\),
is closed under products and conjugation by
\(\psi_u\psi_v=\psi_{u+v}\) and \(\overline{\psi_u}=\psi_{-u}\),
and separates points. By Stone--Weierstrass choose finite character
sums \(p_j\) converging uniformly to \(\overline I\).
Equation~\eqref{eq:display-f4} gives \(\int W(x)p_jI=0\), and
\[
 \left|\int W(x)(p_j-\overline I)I\right|
       \le \|p_j-\overline I\|_\infty\int W(x)|I|\longrightarrow0
\]
by the unfolded absolute convergence. Thus \(\int W(x)|I|^2=0\).
Continuity and full support of quotient Haar measure
give \(W(x)|I|^2=0\) everywhere. At \(g=g_0\) the basis
is \(o_1\), which has strictly positive vacuum weight.
Hence \(I(1)=0\), the desired block period.
This argument uses the chosen basis and complement
throughout. 

\subsubsection{Vanishing for the gluing adjoint}\label{sec:gluing-block-period-vanishing}

\sectionopening{In this subsection, we apply the vanishing calculation of Section~\ref{sec:bottom-descent-height} to the original false-lift coefficient.}

Allow a finite right translate \(\gamma\) of \(\Xi\) supported
on \(S\), as in the prescribed divided lattice.
The proved vanishing for \(W\oplus\mathbb H^{d_1}\) remains
valid after this translate because the transported datum
is unchanged at \(T\). Let \(\phi_2\) be the actual
\(W,I_{d_2}\) datum of the slice, with target character
\(b\), and fix its source point \(g\).

Choose a rational Schr\"odinger polarization for \((W,I_{d_1})\),
with coordinate space \(L\) over \(F_0\). Take the original finite
vacuum \(f_f\). Its translate \(f'_f\) by \((g_f,h_{1,f})\) is a
nonzero Schwartz--Bruhat function. By additive approximation some
\(x_0\in L(F_0)\) satisfies \(f'_f(x_0)\ne0\). The rational points
in its compact finite support lie in a fixed fractional lattice.
Choose \(f'_\infty\in C_c^\infty(L(F_{0,\infty}))\) equal to one at
\(x_0\) and supported in a ball containing no other point of that
lattice. In the real factor of \(\phi_1\) take the inverse oscillator
translate of \(f'_\infty\) by \((g_\infty,h_{1,\infty})\).
The rational theta sum at \((g,h_1)\) has the single nonzero term
\(f'_f(x_0)\); the normalization and splitting character multiply
it by a nonzero scalar. This supplies the required first kernel for
the target character \(b^{-1}\), with the original vacuum at \(T\).

For the conjugate coefficient \(Y\) and
\(\Phi=\phi_1\boxtimes\phi_2\), put
\[
 Y_0(h)=Y(h\gamma)\,\theta^{a,1}_{W,V}(\Phi;g,h),
 \qquad 1=b^{-1}b .
\]
Both factors are continuous and left invariant under \(U(V)(F_0)\).
If \(k\) is integral and supported on \(T\), then \(k\gamma=\gamma k\)
and \(Y(h\gamma k)=Y(h\gamma)\). The second factor is fixed because
the vacuum projection at \(T\) fixes \(\Phi\) and the character \(a\)
is unramified there. This applies at every source point \(g\), since
the two group actions on the Weil representation commute.
The split-space descents of \(Y_0\) vanish, since the
product with the \(\mathbb H^{d_1},V\) kernel is the
\(W\oplus\mathbb H^{d_1},V\) kernel with the box datum
and source character \(a\upsilon^{d_1}\).
On the block \(I_{d_1}\oplus I_{d_2}\), the \(W,V\)
kernel factors as the product of the two chosen kernels.
Its first factor is the fixed nonzero value at \((g,h_1)\).
Cancel it from the block period and conjugate to obtain
zero for the pairing of the original translated
matrix coefficient with the conjugate \(W,I_{d_2}\)
kernel. Let \(b_t\) range over the negative tableau minor
products and write \(\theta_t(g;u,h)\) for their kernels at second
argument \((u,h)\), with \(u\) real and \(h\) finite.
Put \(v(g,h)=(\overline{\theta_t(g;1,h)})_t\).
For the conjugate Weyl action \(\rho_-\) on the second block,
\[
 [\rho_-(u^{-1})v(g,h)]_t=\overline{\theta_t(g;u,h)} .
\]
Indeed the source character has weight \(m-j\) for the original
pair of index \(j\), the number of negative source directions.
It cancels the compact vacuum character. The remaining action on
a negative tableau polynomial substitutes \(u^{-1}\) in its variables;
expansion in the basis of minors gives the displayed formula.

For fixed first-block vector \(y_1\) write
\(C(v)=\operatorname{Cartan}(y_1,\bar v)\). If \(\rho_V\)
is the original conjugate Weyl action, then
\[
 \rho_V(\operatorname{diag}(1,u))C(v)=C(\rho_-(u)v).
\]
Indeed a complemented minor of height \(n-h\) contributes one
determinant and a minor of height \(h\) of the inverse transpose.
At each infinite place the full exponent
\(-\sum_h\mu^-_\tau(h)\) cancels these determinants.
The first block of \(\operatorname{diag}(1,\bar u)\) is the identity,
and the inverse transpose on the second block is \(u\).
Apply this identity with \(u^{-1}\) to both vectors in the invariant
Hermitian pairing. Conjugate-linearity of \(C\) and of the first
entry of that pairing gives a sum of the coordinate periods above,
each at the prescribed finite translates.

Write \(\varpi=\pi_M\). The finite function is fixed by
\(J(\varpi^2)\).
On the kernel vector, a right integral action
precomposes the residue function by the inverse
of the matrix reduction at that level. This reduction
is the identity, and the determinant factor in the
kernel transformation is one for these integral
translates, since the source splitting character is
unramified there. Conjugation by a divided lattice point with
\(\varpi\mathcal O^n\subset L_i\mathcal O^n\subset\mathcal O^n\)
loses at most one factor of \(\varpi\) in the conjugated
difference from the identity.

Hence it is the identity
modulo \(\varpi\) at the chosen places. At a twist
place the divided lattice point is the identity and the
second block fixes the original first-block covectors,
with level character one. This verifies the exact
right invariance in the original finite level.
Normalize the maximal finite compact and the compact real
group to have mass one, or use the same common positive
constant on both sides.

Each class at \(J(\varpi^2)\) then
has measure \( [K_{\rm std}:J(\varpi^2)]^{-1}/|\Gamma_c|\).
The level \(J(\varpi^2)\) is principal at the old split place,
so Lemma~\ref{lem:marked-source-freeness} gives \(\Gamma_c=1\). Thus the vanishing
measured integral is the plain sum over the second-block
classes of the given gluing map times one positive constant.
For a second-block class \(c\), let \(h_c\) be its finite
representative, and put \(\kappa(g,h_c)\) equal to the vector of
\emph{conjugates} of the second-block theta kernels in the negative
tableau basis. Here the two characters are
\(\upsilon^{m-j},\upsilon^{m/2-j}\) and the residue test is the
inclusion modulo \(\varpi^2\). Write \(\eta_{i,g}\) for the tuple
supported on choice \(i\) with value \(\overline{\kappa(g,h_c)}\)
at \((i,c)\). We use the inner product linear in the second variable.

\begin{lemma}[Vanishing against the gluing adjoint]
\leavevmode\label{lem:marked-gluing-period-vanishing}
For the gluing map \(G_\vartheta\) of
Section~\ref{sec:original-comparison-tests}, each false lift \(\Xi\)
at this twist satisfies, for every \(i,g\),
\[
 \overline{K^\circ_{(G_\vartheta^*\Xi)_i}(g)}
    =\langle\eta_{i,g},G_\vartheta^*\Xi\rangle=0 .
\]
Here \(K^\circ\) is the component pairing of
Section~\ref{sec:v2-measured-gluing-adjoint}.
\end{lemma}

Indeed, put \(l_c=\overline{\kappa(g,h_c)}\) and let \(G_-\)
be the matrix of the Weyl form in negative tableau coordinates.
At each infinite place, let \(a_1,\ldots,a_{m-j}\) index the
negative source coordinates in their prescribed reverse order.
For a tableau column of height \(h\) with entries
\(1\le i_1<\cdots<i_h\le d_2\), the corresponding minor is
\[
       \det\bigl(Z_{i_\alpha,a_\nu}\bigr)_{1\le\alpha,\nu\le h}.
\]
By Section~\ref{sec:bottom-descent-real-type}, \(h\le m-j\).
The substitution uses distinct source coordinates and retains every
target coordinate \(1,\ldots,d_2\). It therefore carries the standard
minor products \(b_t\) injectively to a basis of the indicated
polynomial tests. For \(j=m\) the diagram is empty and its basis is \(1\).
Since \(G_-\) is real positive definite, the polynomials
\(\sum_t (G_-z)_t b_t\), as \(z\) ranges over the complex Weyl
module, span precisely these tests.
Hence, for any tuple \(\zeta\) in the \(i\)-th component,
\[
 K^\circ_\zeta(g)=\sum_c l_c^{\mathsf T}G_-\overline{\zeta_c},
 \qquad
 \overline{K^\circ_\zeta(g)}
     =\sum_c\bar l_c^{\mathsf T}G_-\zeta_c .
\] Write
\(y_i(h)=\overline{c''\Upsilon_{\vartheta,i}(h)}\) for the first
factor constructed below. By adjunction the inner product is
\[
 M^{l_1}\!
 \sum_{[h]\bmod J_\Lambda}
 \sum_c \left\langle
  \operatorname{Cartan}\bigl(y_i(h),\overline{\kappa(g,h_c)}\bigr),
  \Xi\bigl(\operatorname{diag}(h,h_c)L_i\bigr)
 \right\rangle_{\rm W}.
\]
The stabilizer weights are one at these free levels. For each
fixed \(h\), the inner sum is the vanishing block period just proved.

\subsection{The lattice for the comparison operator}
\label{sec:marked-comparison-lattice}

\sectionopening{In this subsection, we decompose the target lattice into the two Hermitian summands used
in Section~\ref{sec:original-comparison-tests}. The calculation
identifies the subgroup and quotient of the original level needed for
the tensor contraction.}

On the \(j\)-th pair \(W_j,V_j\) the target splits
in its fixed order of the covectors as \(V''\oplus V^\circ\), of
ranks
\[
 d_+=r+9m+1,\qquad d_-=t-9m-1 .
\]
The first \(r\) coordinates in the definite space \(V''\) carry
the index set of \(W_j\). In the separate signed space
\[
 W'=W_j\perp I_j^-\perp I_{3m-j}\perp I_{6m+1},
\]
the complement of \(W_j\) has \(j\) negative and \(3m-j\) positive
directions from the first two summands and \(6m+1\) definite
directions from the short-covector class. We use the same coordinate
index set for \(W'\) and \(V''\). The first comparison factor
takes values on the definite space \(V''\).

The second factor uses
\(V^\circ\) with its original level \(J(\pi_M^2)\).
Let \(I_e,I_z\) denote the inclusions of \(r\) columns
in the fixed coordinates of \(V'',V^\circ\),
respectively. Let \(a_0=3m\) be the rank of the
carrier. The residue choices are matrices
\(\Lambda\in M_{a_0,d_+}(\mathcal O_E/(\pi_M^2))\)
and the marked \(6m+1\) covector class with its short covectors. For each choice use the level \(J_\Lambda\)
on \(V''\) that is \(1\) modulo \(\pi_M\),
fixes \(\Lambda\) modulo \(\pi_M^2\), and has the
identity columns off \(W_j\) modulo \(\pi_M^2Q\).
Thus \(J_\Lambda\) contains the indicated principal
level and is contained in the original free
chosen level.

Here is the matrix of the lattice point in this
description. It suffices to construct it at each
place dividing \(\pi_M\), in its split matrix realization, and extend by inverse conjugate transpose.
Put \(\pi=\pi_M\) locally and lift \(\Lambda\) to an
integral matrix. Let \(D\) be a basis matrix for the
lattice of covectors generated by the covectors of
\(\binom{\Lambda}{\pi I_{d_+}}\).
That lattice of covectors contains \(\pi\mathcal O^{d_+}\)
and lies in \(\mathcal O^{d_+}\), so both \(D\) and
\(B_+=\pi D^{-1}\) are integral. The equality of
the covector lattices gives, for all matrices \(X,Y\)
of compatible size, the equivalence modulo \(\pi^2\)
\[
 D X=D Y
 \quad\Longleftrightarrow\quad
 \binom{\Lambda}{\pi I_{d_+}}X
      =\binom{\Lambda}{\pi I_{d_+}}Y .
\]
Write \(J_z=I_zI_z^{\mathsf t}\).

Set
\[
 A=\begin{pmatrix}D&-D I_e I_z^{\mathsf t}\\
                 0&\pi J_z+1-J_z\end{pmatrix},
 \qquad
 C=\begin{pmatrix}B_+&I_e I_z^{\mathsf t}\\
                 0&J_z+\pi(1-J_z)\end{pmatrix}.
\]
The product is \(CA=\pi I\). Permute the target covectors of \(A\) and the source columns of \(C\)
inversely, so that the bottom \(z\)-covectors of \(A\)
are the prescribed inclusion covectors of the original
pair. Take \(L_i=C\) at this place, and
use the identity away from the chosen pairs.
In particular \(L_i\) is chosen using the old
modulus only and is independent of the twist.

To verify the exact block congruence, write \(x_+,x_-\)
for the blocks of \(x\) and put \(x_z=I_z^{\mathsf t}x_-\).
The condition \((\pi L_i^{-1})x=\pi I_{\rm incl}\)
modulo \(\pi^2\) says
\[
       x_z\equiv I\pmod\pi,\qquad
       (1-J_z)x_-=0,\qquad D(x_+-I_e x_z)=0
                                      \pmod{\pi^2}.
\]
The first condition determines the unique unit
\(Y=x_z^{-1}\) modulo \(\pi^2\) with \(Y\equiv I\)
modulo \(\pi\) for which \(x_-Y=I_z\).
Then the last condition is \(D(x_+Y-I_e)=0\).
By the covector-lattice equivalence it is exactly
\[
       x_+Y\equiv I_e\pmod\pi,\qquad
       \Lambda x_+Y=\Lambda I_e\pmod{\pi^2}.
\]
The implications reverse by multiplication by \(Y^{-1}\).

Thus the original inclusion indicator equals the sum
over \(Y\equiv I\bmod\pi\) of the two block indicators.
At every residue point this sum has zero or one term.
The character of a member of this congruence group
is trivial, since the original determinant twist factors
through reduction modulo \(\pi\). When the class periods
are assembled, the right changes by these matrices
give equal integrals on the original good source,
which is fixed by this old congruence group. Consequently
the unnormalized sum in that period contributes its
actual order, once.

For the denominator estimate, a change of columns in
\(V''\) puts the kernel of \(\Lambda\bmod\pi\) on
all but at most \(a_0\) coordinates. In these coordinates
the corresponding columns of \(D\) are zero modulo
\(\pi\), by the same equality of lattices of covectors. Thus
\(L_i^{-1}=\pi^{-1}A\) is integral on every
first-block basis vector except at most \(a_0\);
on the second block all \(d_-\) vectors may be divided
once.

Cofactor matrices at the conjugate places are
given by the unitary inverse transpose convention, and
the integral inverse there follows from the displayed
integral \(C\). For a height-\(s\) column of the first
or second Weyl diagram, the exterior minor contains
at most \(a_0\) or \(d_-\) divided variables,
respectively. This gives the common clearing exponent
\[
 l_1=\sum_\tau\left(a_0\sum_{s<d_+}\mu_\tau^+(s)
                  +d_-\sum_{s<d_-}\mu_\tau^-(s)\right).
\]
Since \(\pi_M\bar\pi_M=M\), the rational integer
\(M^{l_1}\) clears these denominators at every coefficient embedding.
To check the Cartan map on the dual tableau lattices, put
\(n=d_++d_-\) and \(\check\mu^-_\tau(h)=\mu^-_\tau(n-h)\)
for \(1\le h<n\). Let \(\nabla_\kappa\) denote the
\(\mathbf Z\)-span of the standard products of minors of shape \(\kappa\).
Multiplication has an integral right inverse:
\[
 \nabla_{\mu^+}\otimes\nabla_{\check\mu^-}
       \longrightarrow \nabla_{\mu^++\check\mu^-}.
\]
For each standard tableau \(T\) of the combined shape and each
height, give the first \(\mu^+_\tau(h)\) columns to \(T_+\)
and the others to \(T_-\), in their original order. Each
subtableau is semistandard, and \(b_{T_+}b_{T_-}=b_T\).
The transpose on the dual lattices is therefore a split injection.
Jacobi's complementary-minor identity changes the second factor
from \(\check\mu^-\) to \(\mu^-\) with inverse-transpose action
and the determinant twist. On exterior coordinates this change and
its inverse take complementary index sets with signs, so both are
integral. Denote the resulting embedding by \(C\) and an integral
left inverse by \(B\), so \(BC=1\).

The tensor of the two highest vectors on the disjoint coordinate
blocks is the image under \(C\) of the combined highest vector:
evaluation of the minor products on the ordered bases gives this
identity, with the opposite order in the second block. Independent
block changes of basis and linearity give the same inclusion in
\(\operatorname{im}C\) for the tensor of any two block vectors,
since the highest vectors generate their representations in
characteristic zero. The Cartan product on these tensors is thus
given by \(B\). After a unitary move the two Schur actions read
the first columns of its matrix and the second columns of its
inverse transpose; the latter are read at the conjugate embedding.
The preceding exterior-minor estimates clear these columns by the
stated \(M^{l_1}\) on the tensor. The integral matrix \(B\) preserves
the resulting lattice, including at \(\ell\mid M\).

\subsection{A common integral scale for the first factors}
\label{sec:marked-first-factor-bounds}

\sectionopening{In this subsection, from the lattice decomposition of
Section~\ref{sec:marked-comparison-lattice}, we bound denominators and
archimedean norms of the first factors on one integral scale. These
bounds are uniform over all the finite classes in the subsequent
comparison.}

Write \(d_K\) for the positive quadratic parameter \(d\) of the
datum. In this subsection the letter \(d\) denotes a polynomial degree.
Fix the original \(j\) and the gluing choices of
Section~\ref{sec:marked-comparison-lattice}.
The space \(V''\) has rank \(d_+=r+9m+1\).
Use the same modulus \(\mathfrak m_\vartheta=\varpi^2Q\)
and the original split residue coordinates.
The first factor is a vector \(\overline{c''\Upsilon_{\vartheta,i}(h)}\)
of weight \(\mu^+\) at \(h\in U(V'')(\mathbb A_f)\),
where \(\Upsilon_{\vartheta,i}\) is the left class series
on the original levels. The scalar \(c''\) is
independent of \(\vartheta,i,h\).

We use the following normalized definite kernel.
Let \(K(P,\Psi;g,h)\) be the kernel on the standard definite pair
\((I_l,I_n)\), with its two automorphic characters of the prescribed
integral weights and tame finite parts, at the finite points \((g,h)\).
Let \(P\) be homogeneous of degree \(d\). Put
\[
 s_{l,n,d}
   =(M^2)^{2f ln}\,s_{\rm vac}^{ln}
                  (M^2d_Ks_{\rm jet})^d .
 \tag{I1}\label{eq:display-i1}
\]
Here \(s_{\rm vac}\) is the rank-one vacuum scale,
\(s_{\rm jet}\) the marked jet scale, and \(d_K\) the
positive integer of the original quadratic field.
All factors are nonzero. Let \(q_Q=\operatorname{Nm}Q\).

If \(q_QM^2\) belongs to the modulus ideal, the residue
values of \(\Psi\) are integral away from \(q_Q\), and
\(\ell\nmid q_Q\), then at integral points above \(\ell\)
one has
\[
           |s_{l,n,d}K(P,\Psi;g,h)|_\iota\le1
 \tag{I2}\label{eq:display-i2}
\]
whenever \(P\) has integral coefficients at \(\iota\).
Indeed the residue datum applied to the integral vacuum
is a finite Fourier expansion in translates of that
vacuum, with translation coordinates integral after
multiplication by \(q_QM^2\).

Put \(B_{l,n}=\mathrm{Mat}_{n\times l}(\mathcal O_E/\mathfrak m)\).
Fourier inversion on this additive group has denominator \(|B_{l,n}|\).
Since \(\ell\nmid q_Q\), localization of
\((q_QM^2)\subseteq\mathfrak m\) at \(\ell\) gives
\[
 v_\ell(|B_{l,n}|)\le 2fln\,v_\ell(M^2).
\]
The character values are roots of unity, and multiplication by
\(M^2\) makes the dual translates integral above \(\ell\).
For the vacuum scaled by \(s_{\rm vac}^{ln}\), multiplication by
\((M^2)^{2fln}\) therefore puts the finite datum in the
\(\ell\)-integral span of its translates used in
Section~\ref{sec:marked-integral-sections-ordinary-jets} with \(\delta=M^2\). The two integral
group points preserve it by the finite Weil action
and the prescribed norm-one character weights.
The jet at scale \(M^2d_Ks_{\rm jet}\) is integral
on that module. Applying the homogeneous polynomial
gives precisely the scale \eqref{eq:display-i1}, by the homogeneous jet formula in
Section~\ref{sec:marked-integral-sections-ordinary-jets}.

We also use the conjugate size part of the same jet
estimate. Suppose \(l,n\le\Delta\), \(d\le M\), and the
split modulus \(\mathfrak m\) satisfies \(M^2\in\mathfrak m\).
A bound \(A_0\) for all
conjugates of the residue values and a bound \(B_0\)
for the conjugate polynomial on the polydisc
of radius \(M^4\) give
\[
   |\sigma(s_{l,n,d}K(P,\Psi;g,h))|
               \le e^{x_1}A_0B_0 .
 \tag{I3}\label{eq:display-i3}
\]
The total conjugate absolute value of the Fourier coefficients is at most
\[
 |\mathcal O_E/\mathfrak m|^{ln}A_0
   \le (M^2)^{2f ln}A_0,
\]
since \((M^2)\subseteq\mathfrak m\) and \([E:\mathbb Q]=2f\).
This includes the unit modulus of \(K_0\) in \eqref{eq:display-i5},
whose constant datum gives just the vacuum.

\subsubsection{Bounds for the normalized derivatives}
\label{sec:first-factor-derivative-bounds}

\sectionopening{In this subsection, we apply the derivative estimates of Part~\ref{part:upper} to the first factors of the original lift.}

The normalized derivative estimate applies to each
translated vacuum and to every finite point of the
definite groups. The usual homogeneous rescaling
uses
\[
 \frac{(M^2d_K)^2}{\Omega}(2d+2)\le (M^4)^2
\]
in its coefficient ball, where \(\Omega\) is the original
positive period parameter. At radius \(R\) in the squared
norm of that ball, homogeneity bounds the polynomial
by \(B_0 e^{dR}\), because \(\sqrt R\le e^R\).
The jet exponential factor is
\[
 \exp\bigl(C_0(q_1ln+1)^2+fln\log(2d+2)\bigr)
\]
in the original numerical notation. Multiplying by
the Fourier cardinality and the denominator-clearing
factor gives at most \(e^{x_1}\) by the cutoff inequality.

Here is the polynomial to which to apply \eqref{eq:display-i2}--\eqref{eq:display-i3}.
Write \(w_{\mathrm{off}}=a/x_1\) for the weight at the
non-\(b\)-places. The parameter bounds give \(w_{\mathrm{off}}\le b\).
The total determinant count in the specified space is bounded by \(q_*\), where
\[
 q_*=f(b+w_{\mathrm{off}}+\Delta+m\Delta).
\]
Let \(Y\) be the square matrix of short covectors of the
\(W^\flat=I_{6m+1}\) class in the choice \(i\).
The product of stacked determinants consists of constant
covectors, some given by \(Y\), over variable covectors.

Separate
the \(W_j\) positive variables from the ones on
\[
 W^{\mathrm{add}}=I_{3m-j}\oplus W^\flat\oplus I_{3m}.
\]
Let \(Z\) denote the positive variables of \(W_j\), let \(b_s(Z)\)
be the standard tableau products of minors in those variables, and
let \(G_{\rm W}\) be the Gram matrix of the corresponding integral
Weyl basis. For the stacked
determinant product \(P\), the Weyl coordinates \(\zeta(Y)\)
are characterized over the coefficient field by
\[
 P=\sum_s \bigl(G_{\rm W}\zeta(Y)\bigr)_s b_s(Z).
\]
Both the coefficients of this expansion and the entries of
\(\zeta(Y)\) are polynomials in the added variables. The number of
variable columns remaining in a determinant attached
to height \(h\) is \(d_+-h\). For \(1\le h<k-1\) the consecutive
stem entries \(\varsigma_{h-1},\varsigma_h\) of
Section~\ref{sec:marked-comparison-period-vanishing} differ by one.
Thus
\[
 \mu^+_\tau(h)=
 \bigl(\varsigma_{h-1}-\max(\varsigma_h,(t-1)/2-w_j)-1\bigr)_+=0 .
\]
The height-zero count also vanishes. Every contributing height
therefore satisfies \(d_+-h\le d_+-(k-1)=10m+1\).
Consequently their common homogeneous degree is
\[
 d=\sum_{\tau,h}(d_+-h)\mu^+_\tau(h)
           \le(10m+1)q_*\le M .
\]
The constant covectors contain only \(0,1\) and entries
\(\Phi_\tau(Y_{ab})\) at the complex embeddings of the CM type.

Let \(d_s(Y)=(G_{\rm W}\zeta(Y))_s\).
Integral straightening for products of minors
\cite[Theorem~II.2.16]{ABWSchur} puts the coefficients of each
\(d_s(Y)\) in the ring generated by the constant covectors. In the convention of that theorem
the lengths of the exterior factors are the column heights used here;
its Schur map alternates each column and multiplies the entries in
each horizontal line, giving exactly the products of minors.
\subsubsection{Inverse Gram matrices in the chosen coordinates}
\label{sec:first-factor-inverse-gram}

\sectionopening{In this subsection, we pass from the derivative bounds of Section~\ref{sec:first-factor-derivative-bounds} to the integral Gram scale.}

To pass to the dual Weyl coordinates \(\zeta_s\), let
\(\Delta_u(T_\tau)\) be the leading principal minor of order \(u\) and put
\[
 F_\vee(T)=\prod_{\tau}\prod_{1\le u<d_+}
       \Delta_u(T_\tau)^{\mu^+_\tau(d_+-u)}
       =\sum_\alpha a_\alpha T^\alpha,\qquad
 H=F_\vee(\partial)F_\vee(0)=\sum_\alpha \alpha!a_\alpha^2 .
\]
Here \(F_\vee(I)=1\), so \(H\) is a positive integer.
Complementation in exterior powers, with reversed
order of the covectors and application of the determinant tensor,
is an integral isometry between the Gram spaces
for the complementary shapes. On the exterior tensor
basis it permutes the complementary column fillings
with signs.

It takes the highest generated rational
subspace to the corresponding complementary subspace,
by the exterior inverse-transpose law. For either shape let
\(F_{T,s}\) be the coefficient of \(b_s\) in the straightening of
the exterior filling \(T\), as in Section~\ref{sec:original-comparison-fock}.
For a standard filling \(S\), \(F_{S,s}=\delta_{S,s}\). Projection
\(\pi\) to the coordinates of these fillings satisfies \(\pi F=I\).
Hence, if \(x\) is rational and \(Fx\) is integral, then
\(x=\pi Fx\) is integral. This identifies the Weyl lattice of each
shape with the intersection of its rational subspace and its exterior
tensor lattice. Thus the signed isometry and its inverse are integral
on the Weyl lattices. By the Fock Gram
identity in Section~\ref{sec:original-comparison-fock}, applied to
this complementary shape, its Fock matrix inverts
its Gram matrix up to the factor \(H\).

Conjugating by that integral isometry shows that
\(H\) times the inverse Gram matrix of \(\mu^+\)
is integral. Thus every \(H\zeta_s(Y)\) has integral
coefficients whenever those entries of \(Y\) are
integral, at the same embedding.
The complementary shape has \(d\) boxes. Expanding each determinant
by permutations gives \(\sum_\alpha|a_\alpha|\le d!\), since the
product of the factorials of the column heights divides \(d!\).
As \(\alpha!\le d!\), we obtain \(H\le(d!)^3\le d^{3d}\),
with \(H=1\) when \(d=0\).
All choices of covectors have the same \(d,H\).

For the norm estimate, specialize the added variables
to a point of the \(M^4\)-polydisc at the chosen conjugate embedding. The short-covector entries of \(Y\)
also have absolute values at most \(M^4\) there.
For one determinant of height \(h\), a block
unipotent covector operation clears all but the first
\(h\) variable columns from the positive block.
Indeed the remaining positive columns meet fixed
unit covectors, which subtract their coordinate entries
from each variable covector.

Let \(C\) be the matrix of the remaining specialized columns.
Laplace expansion in the first \(h\) columns gives the exterior
coordinates \(\pm\det C_{I^c}\), where \(I\) ranges over the
\(h\)-subsets of the variable covectors. Cauchy--Binet and
Hadamard give
\[
 \sum_I |\det C_{I^c}|^2\le \det(C^* C)
                \le \prod_{s}\|C_s\|_2^2 .
\]
The number of columns of \(C\) is
\(\dim W^{\mathrm{add}}+\operatorname{posRank}(W_j)-h
   \le12m+1\).
Each squared column length is at most
\((r+11m+1)M^8\le M^9\).
The Cartan product has norm at most the product of
norms, since on the exterior tensor model it is
orthogonal projection of the tensor product.

For a polynomial \(V\), write \(V^\sigma\) for the result of
applying \(\sigma\) to its coefficients before evaluating the
added variables. Thus for \(V=H\zeta(Y)\) and \(\|z\|_\infty\le M^4\),
\[
      \big\|V^\sigma(z)\big\|_{\rm Gram}
          \le B:=H M^{9(12m+1)q_*/2}.
 \tag{I4}\label{eq:display-i4}
\]
For a linear functional \(L(z)=\sum_s a_s z_s\) of Gram dual
norm one, put \(Q=\sum_s\sigma^{-1}(a_s)V_s\). Then
\[
       Q^\sigma(z)=L(V^\sigma(z)),\qquad
       \sigma(K(Q))=L\bigl((\sigma(K(V_s)))_s\bigr),
\]
where the remaining arguments of the kernel \(K\) are fixed.
The first identity and \eqref{eq:display-i4} give the bound \(B\)
on the polydisc. Apply \eqref{eq:display-i3} to \(Q\).
The common scalar \(s_{l,n,d}\) commutes with \(L\) after applying
\(\sigma\), so taking the supremum in the second identity gives the
same bound for the vector of normalized kernel values.

To expand the first factor, let
\[
 c_0=s_{m,3m,0},\qquad
 c_1=s_{j,d_+,0},\qquad
 c_2=s_{\dim W^{\mathrm{add}},d_+,d}.
\]
For the scalar kernel \(K_0\) on \((I_m,I_{3m})\), the
finite modulus is the unit ideal, the polynomial and the finite datum
are both \(1\), and the two characters are \(\chi_M^j\vartheta\) and \(1\). The second
kernel \(K_1\) is on \((I_j,V'')\) with polynomial
one and the prescribed inclusion indicator acted on
by the norm-minus-one residue unit. Its second
character is the inverse of the first-factor character
times \(\upsilon^{d_+}\). For the corresponding kernel \(K_-\) with source \(I_j^-\),
the negative-source identity in the Weil model reads
\[
 \epsilon K_-=\overline{K_1},\qquad |\epsilon|=1 .
\]
The scalar \(\epsilon\) depends only on the fixed pair and is
independent of \(\vartheta,i,h\).
The third kernel \(K_2\) is the linear map on polynomials
for \((W^{\mathrm{add}},V'')\) with the first-factor
character on both sides. Write its residue matrix in the three added
blocks as \((z_0,z_\flat,z_3)\). On the locus where \((z_0,z_\flat)\)
equals the prescribed inclusion modulo \(\mathfrak m_\vartheta\), its
datum is
\[
 \sum_{A\in\mathrm{GL}_{3m}(\mathcal O_E/(\varpi^2))}
           \psi_{\Lambda}\bigl((z_3\bmod\varpi^2)A\bigr),
\]
where \(\psi_\Lambda\) is the trace character of the chosen residue
matrix \(\Lambda\). The datum is zero elsewhere. Its values are integral and every
conjugate absolute value is at most
\[
 \mathcal N=|\mathrm{GL}_{3m}(\mathcal O_E/(\varpi^2))|.
\]
The double class sum is over \(I_{3m}\) and \(I_m\)
at their integral levels. Both class weights are the
reciprocals of the actual stabilizer orders. Put \(n_A=C_G\):
reduction at an old odd split prime embeds each stabilizer into a
finite general linear group of rank at most \(rt\), so its order divides \(n_A\).
Expanding that sum and the coordinate minor product
gives the identity
\[
 \begin{split}
 c''&=n_A^2c_2 H c_0\overline{c_1}\epsilon\ne0,\\
 \overline{c''\Upsilon_{\vartheta,i}(h)}
   &=n_A^2\sum_{w,v}^{\mathrm{cl}}
      \overline{(c_0K_0(v,w))\,
         \overline{c_1K_1(h)}\,
         c_2K_2(H\zeta(Y);w,h)} .
 \end{split}
 \tag{I5}\label{eq:display-i5}
\]
In \eqref{eq:display-i5} the arguments of \(K_2\) on the first group
are \(\operatorname{diag}(1,h^\flat,w)\).

For \eqref{eq:display-i2}, integral representatives can be chosen
by rational translation at all places over \(\ell\).
When moving the representative of the short covectors by
\(\gamma_1\), transport the matrix \(Y\) to
\(Y\gamma_1^{\mathsf t}\).
This matrix is integral at the conjugate embedding
because
\[
       \gamma_1Y^{\mathsf t}
              =(\gamma_1 h^\flat)((h^\flat)^{-1}Y^{\mathsf t})
\]
is a product of two integral matrices there.
The last factor is integral by the original choice
of short covectors from that moved lattice.
Rational covariance of the kernel brings the transformed
value back to the gauge at the original \(h\).
For source and target rational elements \(\Gamma,\gamma'\)
and character exponents \(e_\tau,e'_\tau\), the exact
complex identity is
\[
 \begin{aligned}
 K_P(\Gamma g,\gamma'h)
   &=\left(\prod_\tau
       \tau(\det\gamma')^{-e_\tau}
       \tau(\det\Gamma)^{e'_\tau}\right) K_{P^{A,B_1}}(g,h),\\
 P^{A,B_1}(X)&=P\bigl((A_\tau^{\mathsf t}X_\tau
                                      B_{1,\tau}^{\mathsf t})_\tau\bigr),\\
 A_\tau&=\tau(\gamma'^{-1}),\qquad B_{1,\tau}=\tau(\Gamma).
 \end{aligned}
\]

Rational invariance of theta and the compact Fock action
at the inverse real pair give the identity before any
coefficient embedding. In the stacked case use
\(B'=\operatorname{diag}(1,B_1)\) on the full column set. Each stacked determinant changes by
\(\det(A)\det(B')\). Write \(e^{(1)}_j=j+\lfloor(t+k-1)/2\rfloor\) for the first-factor character exponent.
There are exactly \(\kappa_j(\tau)-e^{(1)}_j\) such determinants at \(\tau\). The exponent of
the first-factor character is the negative of this
number, so these determinants cancel the two
character factors of the kernel. The remaining
Schur action on conjugate coordinates is exactly
the gauge transformation at \(\gamma'h\).
Thus no polynomial coefficient integrality is
asserted before moving the rational representatives.

In the conjugated product in \eqref{eq:display-i5}, use the embedding
\(\iota\circ\mathrm{conj}\) for \(K_0,K_2\) and
\(\iota\) for \(K_1\).
The scalar kernels have the indicated integral
values after moving their representatives, with
constant polynomials. Both exponents of \(K_0\)
are zero. In \(K_1\) the source stays at one and
the character on the target determinant is trivial.
Thus the rational moves preserve each scalar value. The vector kernel is integral
in the original gauge by the covariance just proved.
The factors in the two class denominators divide
\(n_A^2\). Therefore \eqref{eq:display-i5} has gauge at most one for
every \(\iota\) above every \(\ell\nmid q_Q\).

Suppose the auxiliary conductor is empty, so that
\(M^2\in\mathfrak m_\vartheta\); this includes \(\vartheta=1\).
For \(\phi\in\operatorname{Aut}(\mathbf C)\) put
\(\sigma=\phi\circ\mathrm{conj}\). For every prescribed pair
\((h^\flat,Y)\), trace matrix \(\Lambda\), and finite points \(h,w,v\), the \(K_0,K_1,K_2\) factors of the
\(\phi\)-image of the summand in \eqref{eq:display-i5} are evaluated
at \(\sigma,\phi,\sigma\), respectively. Their bounds, in that order, are
\[
 e^{x_1},\qquad e^{x_1},\qquad e^{x_1}\mathcal N B
\]
by \eqref{eq:display-i3}--\eqref{eq:display-i4}, using the short
covectors chosen for \(h^\flat\).
The triangle inequality and \(|\Gamma_c|^{-1}\le1\) bound the
squared Weyl norm by
\[
 \bigl(n_A^2 h_{3m}h_m e^{3x_1}\mathcal N B\bigr)^2,
\]
where \(h_a\) denotes the number of classes of \(I_a\)
at its integral level. The lattice count in the proof of
Lemma~\ref{lem:terminal-class-count} applies at ranks \(m,3m\)
with this level. Thus \(\log h_a=O(x^{52})\). Also
\(\mathcal N\le (M^2)^{2f(3m)^2}\) and
\(\log B\le 3d\log M+
            \frac92(12m+1)q_*\log M\).
The logarithm of the displayed square is thus at most
\[
 4\log n_A+O(x^{52})+6x_1+
 8f(3m)^2\log M+
            \bigl(6d+9(12m+1)q_*\bigr)\log M
        \le fmb(\log b)^2 .
\]
Indeed \(q_*=O(fb)\), \(d=O(fmb)\), and \(\log M\le22\log b\).
The definition of \(n_A\) gives \(\log n_A\le f(rt)^2\log M\).
The ranks and \(f\) grow at most polynomially in \(x\), while
\(x_1\le b^{1/10^6}\) by Section~\ref{sec:marked-level-prime-selection}.
The displayed left side is therefore \(o(fmb(\log b)^2)\)
for fixed \(d_K,\epsilon\) as \(x\) tends to infinity. 
Thus the scale in \eqref{eq:display-i5} gives both first-factor bounds
for the marked gluing. Its nonvanishing precedes
both the three-exchange identity and the carrier-peak
injectivity used to prove \(c'_\vartheta\ne0\).

\section{The comparison operator and the first theta lifts}
\label{sec:comparison-operator-first-lifts}

\sectionopening{In this section, we define the contraction on the lattice of
Section~\ref{sec:comparison-vanishing-lattice} and compute the Gram forms
and paired periods that enter the exchange of
Section~\ref{sec:normalized-period-exchange}.}

\subsection{The comparison operator on the original lattice}
\label{sec:original-comparison-tests}

\sectionopening{In this subsection, we contract the target tensor against the first factors of
Section~\ref{sec:marked-first-factor-bounds}. The operator takes
values in the measured direct sum over the original classes, and the
vanishing of Section~\ref{sec:marked-comparison-period-vanishing}
identifies the period terms it retains.}

Keep the actual twist \(\vartheta\), original descent
level and quotient measures fixed. The tuple space
\(\mathcal H\) is the direct sum over the gluing choices
and the \(J(\pi_M^2)\)-classes in \(V^\circ\) of the
second-factor Weyl spaces with their Gram forms.
This direct sum has its plain class metric, since the
second-factor level is free. Put \(n_A=C_G\).
For the gluing classes the bottom covectors \(\pi_M I\)
of the stabilizer matrix force the reduction of every
element of \(J_\Lambda\) to be the identity at each
old place. A definite class stabilizer is finite.

At
one old odd split place it injects into a conjugate
of the torsion-free principal congruence subgroup,
so it is trivial. The same argument applies to the
second-factor \(J(\pi_M^2)\)-classes.
Consequently the reciprocal stabilizer weights in the
original gluing operator \(G_\vartheta\) are all one,
and the operator is
\[
 G_\vartheta f
   =M^{l_1}\sum_{i,c}\sum_{[h]\bmod J_\Lambda}
       \delta_{(h,c_f)L_i}
        \bigl(\phi''_{\vartheta,i}(h)\cdot f(i,c)\bigr).
\]
The dot is the integral Cartan product in the original
block order.

The notation \(\delta_z(v)\) means the
class form obtained by K-equivariant averaging of the
specified value \(v\) at \(z\); its values sum over the
class stabilizer without division. In the target pairing
against an equivariant value this multiplicity cancels
the reciprocal target stabilizer order, so
\(\langle\delta_z(v),a\rangle=\langle v,a(z)\rangle\).
The first-factor
coefficient is \(\overline{c''\Upsilon_{\vartheta,i}(h)}\)
from Section~\ref{sec:marked-first-factor-bounds}.
Its gauge is at most one. For the second factor we use the integral vectors constructed below. Section~\ref{sec:marked-comparison-lattice}
shows that the power \(M^{l_1}\) clears the divided
lattice in the Cartan product; the point-form evaluation
sums unitary quotient transports with unit level
characters, so preserves gauge. This verifies the
integral gluing for these definite coordinates.

To construct this finite family, work first with the fixed
column shape \(\mu^-\). Let \(b_i(X)\) denote the standard
minor products and \(F\) the integral matrix of the
embedding of their dual coordinates into the tensor product
of the exterior powers for the columns. Explicitly, the
covector of \(F\) at a tableau \(T\) is the list of
coefficients of its product of minors in the \(b_i\).

The matrices here use the original space enumerations.
Writing \(G\) for the Gram matrix in the coordinate
space, Cauchy--Binet in every column gives
\[
 K(X,Y)=\sum_T b_T(X)b_T(Y)
       =\sum_{i,k}G_{ik}b_i(X)b_k(Y),\qquad G=F^{\mathsf t}F.
\]
Here \(K(X,Y)\) is the product of the prescribed leading minors
of \(Y^{\mathsf t}X\). In the sum over \(T\), take an increasing
list of indices independently in each exterior column, including
each choice for repeated columns. The indices \(i,k\) enumerate the
semistandard tableaux. Integral straightening expresses the
coefficients of each exterior column filling in that basis and
gives the integral matrix \(F\).
Let
\[
 H_{ik}=b_i(\partial)b_k(0),\qquad
 h_-=b_{\rm high}(\partial)b_{\rm high}(0).
\]
The last integer is positive because the highest minor
product takes the value one on the standard array, and
the Fock pairing of a polynomial with real coefficients
with itself is a positive weighted sum of its squared
coefficients.

\subsubsection{The comparison in the Fock model}
\label{sec:original-comparison-fock}

\sectionopening{In this subsection, we evaluate the comparison operator on the marked monomials in the metric of Section~\ref{sec:first-factor-inverse-gram}.}

For \(P=\sum_\alpha p_\alpha X^\alpha\) and
\(Q=\sum_\alpha q_\alpha X^\alpha\), put
\[
 B(P,Q)=P(\partial)Q(0)=\sum_\alpha\alpha!p_\alpha q_\alpha,
 \qquad (S_aP)(X)=P(aX).
\]
The chain rule gives \(B(S_aP,Q)=B(P,S_{a^{\mathsf t}}Q)\).
The Hermitian Fock form \(\langle P,Q\rangle_F=B(\overline P,Q)\)
therefore has \(S_a^*=S_{\overline a^{\mathsf t}}\).
Both forms give \(H\) on the integral basis \((b_i)\).
The algebraic kernel obeys the transpose rule for \(B\). Therefore
\(HG\) commutes with the dual Schur action on the
coordinate space, and is scalar by irreducibility.
At the standard array \(Y_0\), write
\(v=(b_i(Y_0))_i\). Then
\(v^{\mathsf t}Gv=K(Y_0,Y_0)=1\) and
\(K(\cdot,Y_0)=b_{\rm high}\) in the prescribed enumeration.
Consequently
\[
    v^{\mathsf t}GHGv=h_-,\qquad HG=GH=h_-I.
\]
Thus for a vector \(e_T\) of the orthonormal basis of the full
exterior tensor product, the vector \(\eta_T=HF^{\mathsf t}e_T\) has integral
coordinates and
\[
   F\eta_T=h_-\operatorname{pr}_{\operatorname{im}F}(e_T).
\]
It follows that
\[
 \sum_T\langle\eta_T,\xi\rangle_G\eta_T=h_-^2\xi,
 \qquad \|\eta_T\|_G^2\le h_-^2.
 \tag{A}\label{eq:original-comparison-test-covector}
\]
For a given prime \(\ell\nmid\operatorname{Nm}Q\),
move each original second-factor representative \(h_c\)
by a rational unitary element \(\delta_c\), so that
\(\delta_c h_c\) is integral above \(\ell\).

Here weak approximation is over \(F_0=E^+\).
For an adelic point \(g\), let \(K_v\) be the integral lattice stabilizer. The conditions
\(\delta_v\in K_vg_v^{-1}\) at \(v\mid\ell\) are open.
At any other finite set of places one may also require
\(\delta_v\in g_v J_vg_v^{-1}\) for prescribed open level
subgroups \(J_v\), so that \(\delta_vg_v\in g_vJ_v\).
Choose a point \(u_v\) in each such open set with
\(\det(1+u_v)\ne0\). Indeed a norm-one scalar arbitrarily
close to one avoids the finitely many forbidden eigenvalues.
The Cayley parameters \(A_v=(1-u_v)(1+u_v)^{-1}\) are
skew-Hermitian. Approximate them by a single rational
point \(A\) of this \(F_0\)-vector space. Then
\(\delta=(1-A)(1+A)^{-1}\) satisfies all the open conditions.
The inverses here are in the local fields, also at \(v\mid2\).

Only finitely many places above \(\ell\)
are involved. Transport \eqref{eq:original-comparison-test-covector} at coordinate \((i,c)\) by
\[
 \eta_{c,T}=\overline{\rho(\delta_c^{-1})\overline{\eta_T}},
 \qquad
 \rho(\delta_c)\overline{\eta_{c,T}}=\eta_T .
\]
Here \(\rho\) is the Weyl action of weight
\(\mu^-\) and determinant exponent zero. The transport
is Gram-unitary, since the rational point is unitary at
every embedding and the Gram matrix is real.
After any \(\sigma\in\operatorname{Aut}(\mathbb C)\),
the entries of the transport are read at the embedding
\(\sigma\tau\) of the CM field; it is again Gram-unitary.

Therefore each tuple \(f_a\), supported at the single
coordinate \((i,c)\) with value \(\eta_{c,T}\), has squared
norm at most \(h_-^2\) at every \(\sigma\), and these tuples
have sum of rank-one operators \(h_-^2I\) in \(\mathcal H\).
Rational covariance of the gauge and the displayed integral
coordinate identity show that the value of \(f_a\) at
\(h_c\) has gauge at most one at every embedding above
\(\ell\).

In this calculation the embedding applied to the unbarred coordinate is the conjugate of the embedding applied to
\(\rho(\delta_c)\overline{\eta_{c,T}}\).
The same spanning family therefore works at both coefficient embeddings.
Write \(v_a=G_\vartheta f_a\).
All \(v_a\) are integral at every embedding above \(\ell\)
when \(\ell\) is prime to the twist modulus.
Define the comparison operator by
\[
 U_\vartheta=n_A h_-^2G_\vartheta G_\vartheta^*
   =n_A\sum_a v_a\langle v_a,\,\cdot\,\rangle .
\]
The equality follows by summing the rank-one operators
in \eqref{eq:original-comparison-test-covector} over the class coordinates.

At the chosen embedding use the conjugate coefficient embedding in
the first Gram factor. The two transported coordinates
cancel by the transpose identity for the Weyl Gram matrix.
The rational class weights have denominators dividing
\(n_A\). For integral \(z\), the coefficients
\(n_A\langle v_a,z\rangle\) are therefore integral.
This proves preservation of the original integral
target lattice by \(U_\vartheta\).

For the fixed twist the comparison identity is
\(c'_\vartheta G_\vartheta^* u_{j,\vartheta}=P\),
proved below, with \(c'_\vartheta\ne0\) on a nonzero
good source. The individual kernel pairing of \(G_\vartheta^*\xi\),
for \(\xi\in F_w\), reduces to the original block period
in Section~\ref{sec:marked-comparison-period-vanishing}.
Write \(\eta_{i,g}\) for the tuple supported on the
fixed gluing choice \(i\), with entries the second-block
kernel vectors at the source point \(g\).
Expanding the original gluing adjoint gives
\[
 \langle\eta_{i,g},G_\vartheta^*\xi\rangle
    =\sum_a c_{i,a}\sum_b
          \langle V_{i,a,b}(g),\xi(x_{i,a,b})\rangle=0 .
\]
Here \(a,b\) index the first- and second-block classes,
\(x_{i,a,b}\) is their original glued point, and
\(V_{i,a,b}(g)\) is the Cartan product of the fixed
first-block vector and the second-block kernel vector.
The weights \(c_{i,a}\) are those of the gluing adjoint.
For each fixed \(i,a,g\) the inner sum is the class
sum of the vanishing block period at \(J(\pi_M^2)\).
The second-block stabilizers are trivial, so this is
the required weighted class sum and is zero.

For \(z=u_{j,\vartheta}y\), the comparison identity gives
\(U_\vartheta z=n_Ah_-^2(c'_\vartheta)^{-1}G_\vartheta Py\).
For \(\xi\in F_w\), move \(G_\vartheta\) to its adjoint.
The period for \(\langle G_\vartheta^*\xi,Py\rangle\) is zero
by the individual kernel pairing vanishing. Hence

\begin{equation}
 \langle \xi,U_\vartheta z\rangle=0
 \qquad(\xi\in F_w,\ z=u_{j,\vartheta}y,\ \text{every }w).
 \label{eq:block-period-compression-orthogonality}
\end{equation}
Thus \(U\) sends
integral vectors in \(Z\) to integral tests for the same
false-lift subspaces. In particular a clearing operator
\(\Lambda\) with the bound above makes
\(\Lambda\pi_Z U|_Z\) preserve the original integral lift
lattice. This proves the required compatibility of the
clearing and comparison operators on that lattice.

\indent{\it Nonvanishing of the real first-arrow constant.}
At one real place let \(P\ne0\) be the prescribed joint
harmonic polynomial. In the source action the variables
are grouped by target index. In each such group, the
source signs give the two Fock signs up to a common
reversal. The polynomial is termwise harmonic:
\(\partial_\alpha\partial_\beta P=0\) when the two
variables have opposite signs in a single such group. Use the
source discrete-series parameter \(\lambda\) so that its
lowest compact highest weight is the weight of \(P\)
for the oscillator action, including the determinant
twist. In the real factor of the doubled integral
\(\overline{e_j(g)}/e_j(1)\) is then the conjugate of the
normalized coefficient \(c_\lambda(g)\) of the unit
highest vector of this discrete series. This convention
is the contragredient on the scalar form side.

If \(z\) is a positive definite element of the source
unitary group, its action on the matrix space is
positive definite, since on each group of variables with
a common target index it is
a copy of \(z\), its transpose, or its inverse
transpose in the indicated sign conventions. Its
blocks on the positive and negative Fock variables
are positive definite. Its determinant twist is one,
since \(\det z=1\).

In the Gaussian Bargmann kernel
for this action the two pure quadratic terms involve
only opposite-sign pairs with the same target index. The
mixed bilinear term has positive definite coefficient
given, up to transposition with the variables, by the
inverse of the complex-linear part of the action.
Indeed that linear part is the direct sum of the
positive sign blocks, with complex conjugation on
the negative variables. The scalar of the kernel
is the positive vacuum coefficient. It is the
reciprocal determinant of the negative principal
block in the unitary normalization.

\subsubsection{The Gaussian pairing}
\label{sec:original-comparison-gaussian}

\sectionopening{In this subsection, we evaluate the corresponding Gaussian integral in the Fock model of Section~\ref{sec:original-comparison-fock}.}

Pair the Gaussian kernel against \(P\) in both
Bargmann variables by differentiation at zero.
Every contribution from a pure quadratic term
vanishes by termwise harmonicity. The remaining
mixed kernel pairs \(P\) with its linear substitution
by the positive definite coefficient matrix \(T\).
For the positive definite square root \(D=T^{1/2}=D^*\),
\[
 \langle P,S_TP\rangle_F=\langle S_DP,S_DP\rangle_F>0,
\]
since \(P\ne0\) and \(D\) is invertible.
Consequently
\[
                   \langle P,\omega(z)P\rangle>0 .
\]
The determinant twist and the scalar multiplying the
Bargmann kernel are fixed by continuity at the
identity on the positive cone.

To deduce the assertion about the projector, let
\(K_\infty\) be the maximal compact of this source
group, with probability Haar, and \(d_K\) the dimension
of its lowest compact type. Insert Sun's positive-factor
formula for this coefficient, as in the real coefficient
decay calculation, and average the integrand over
\(K_\infty\times K_\infty\). At a positive factor \(z\)
the result is
\[
 \begin{split}
 &\int_{K_\infty^2}\overline{c_\lambda(k_1^{-1}zk_2)}
                   \langle P,\omega(k_1^{-1}zk_2)P\rangle
                                                  \,dk_1\,dk_2\\
 &\qquad =\frac{1}{d_K}\int_{K_\infty}
 m_{-\lambda-\rho}(u^{-1}zu)^{-1}
                   \langle P,\omega(u^{-1}zu)P\rangle\,du.
 \end{split}
\]
In fact Sun's formula is an integral of rank-one
compact projectors times the displayed weight of the
positive factor. For a fixed \(u\), substitute
\(k_1\mapsto uk_1,\ k_2\mapsto uk_2\) and apply compact
Schur orthogonality on each side of the oscillator
matrix coefficient.

The two factors \(d_K^{-1}\)
cancel one of the factors from the compact integral
formula, leaving the displayed \(d_K^{-1}\).
A preceding compact factor in the polar decomposition
is absorbed by Haar in \(k_1\).
For \(Z=u^{-1}zu\) we have \(\det Z=1\) and \(Z^{-1}=JZJ\).
Jacobi's complementary-minor identity gives \(D_I(Z)=D_{I^c}(Z)\).
Since \(\{i:-a_i\ge t\}=\{i:a_i\ge1-t\}^c\) for integral \(a\),
the definition in Section~\ref{sec:real-coefficient-decay} gives
\(m_{-a}(Z)=m_a(Z)>0\). Thus either sign of \(a=\lambda+\rho\)
gives the displayed weight, with \(\rho\) indexed in decreasing
\(\lambda\) order. The right side is strictly positive. Absolute integrability follows from
integrability of the original sufficiently separated
discrete-series coefficient and the unitary norm
bound for \(\omega\). Integrating over the real group
proves nonvanishing. The tensor product over the real
places gives the nonzero constant in the original
doubled first-arrow formula.

\subsection{Gram forms for the first lifts}
\label{sec:marked-first-arrow-rallis}

\sectionopening{In this subsection, we compute the Gram form of the initial theta lift with the finite and
archimedean data fixed. Along with the paired period of
Section~\ref{sec:marked-square-analytic-pairing}, this identity
determines the normalization for composing the lifts.}

We use the doubling seesaw of \cite[\S11.3, pp.~820--821]{GanQiuTakeda}.
At the ranks below the strict-range formula of
Section~\ref{sec:marked-doubled-action} applies to every translated
Schwartz--Bruhat test. Unfolding its graph terms gives
the Gram identity with the local masses of the specified vectors
and compact subgroups.

Put \(j=i+1\), \(\mathfrak m=\pi_M Q(\xi)\) and let \(S\)
be the union of its support and the conjugate support.
Write \(r\) for the original source rank and \(d=r+t\)
for the rank at the first arrow, so \(d>2r\).
Let \(K_0\) be the original standard compact in the finite
source group. The finite bases identify this group and
\(K_0\) for every space in the calculation. Give every local
factor of \(K_0\) mass one. Denote the source principal
level at the old places by \(J_M\) and at the whole
modulus by \(J_{\mathfrak m}\).

The character on the target side of the first lift in the sequence indexed by \(i\) is the vertical character of index \(i\) evaluated
at the rank \(d\). It is
\[
       b_j=\mu_j\xi^j(\upsilon|_{U(1)})^{\lfloor d/2\rfloor}.
\]
For the single lift on \(W_j\) at \(\xi^j\), the rank twist
of its defining character is the same expression. This
is the character in the source factor of each Weil
matrix coefficient. The first-column identification sends the Hermitian form \(J\)
to \(-J\) and keeps the ordered Harish--Chandra parameter
\(\lambda\). The equations \(g^*Jg=J\) and \(g^*(-J)g=-J\)
define the same group in these coordinates. The compact roots and
the inducing character for \(\lambda\) are unchanged. Thus the
normalized coefficient and the Haar measure agree, and pullback
is a complex-linear isometry commuting with finite right translations.
The contragredient parameter is used separately for a reversed theta
arrow in Section~\ref{sec:four-unitary-real-projections}. The finite target character is unramified
off \(S\) on both source spaces.

\subsubsection{The masses of the first lifts}\label{sec:first-lift-sharp-masses}

\sectionopening{In this subsection, we compute the local measures required for Proposition~\ref{prop:first-lift-gram}.}

At a chosen member of a chosen split pair use the
original Schr\"odinger matrix \(X\in M_{d,r}(E_w)\).
For \(g\) in the source integral compact, the action on
the residue test is
\[
       F(X)\longmapsto b_{j,w}(\det g)^{-1} F(Xg).
\]
Here the finite character is read on the chosen split
coordinate. The absolute-value factor on such \(g\)
is one and the unramified Weil splitting has trivial
unit factor. The opposite coordinate is already
accounted for by the dual basis in this model.
On the triangle the test at every distinguished place is
the point \(\binom{I_r}{0}\). On the single lift it is
this point at an old place, and at a new place it is
\[
       F_w\left(\binom UV\right)=\chi_w(\det U),
       \qquad U\in M_r(k_w),\quad V\in M_{t,r}(k_w).
\]
The value is zero for noninvertible \(U\).
Here \(\chi_w\) is the unit character of \(b_{j,w}\).
At the other places both data are the original vacuum.

Every matrix in either prescribed support has an integral
left inverse. If \(X\) and \(Xg\) belong to their
respective supported integral boxes, applying these left
inverses shows \(g,g^{-1}\) are integral. For the point
support the overlap then occurs exactly when \(g\equiv
I_r\). On the new block support the transformation
\(\chi_w(\det(Ug))=\chi_w(\det U)\chi_w(\det g)\)
cancels the phase. The stabilizer of the coefficient of
the block test is therefore the entire integral source
group at that place.

At an old place the stabilizer is
the principal subgroup. Normalizing the residue
measure by the original integral matrix box of mass
one, put
\[
 B_\xi=|M_{d,r}(\mathcal O_E/\mathfrak m)|,\qquad
 w_0=[K_0:J_{\mathfrak m}]
       =|\mathrm{GL}_r(\mathcal O_E/\mathfrak m)|.
\]
The matrix-coefficient integrals on the two marked
products are exactly
\[
 c_{\triangle}=\frac{B_\xi^{-1}}{w_0},\qquad
 c_{\rm single}
    =B_\xi^{-1}
       \frac{\prod_{w\mid Q(\xi)}
                   |\mathrm{GL}_r(k_w)|q_w^{rt}}
            {\prod_{w\mid\pi_M}|\mathrm{GL}_r(k_w)|}.
\]
Indeed the coefficient is the squared norm of the
local test on its stabilizer and zero elsewhere.
The squared norm of a block test is its support
proportion, and that support has \(rt\) unconstrained
entries and an invertible \(r\)-block. There is no
extra Haar factor at a conjugate distinguished place.

For the single lift multiply \(c_{\rm single}\) by the
target level index and by the Weyl dimension, to pass
from the scalar Petersson pairing to the algebraic class pairing. Compact Schur orthogonality
gives the Weyl dimension for the original normalized
real coefficient. The Weyl dimension is independent of
the twist. Write
\[
 F_w=\prod_{h=t+1}^{t+r}(1-q_w^{-h}).
\]
At an old place the index of the target vector-basis stabilizer is the number of full-rank \(d\)-by-\(r\)
matrices, namely \(q_w^{dr}F_w\).

At a new place the single-lift level is the opposite parabolic
\(P^-=\{\left(\begin{smallmatrix}A&0\\ C&D\end{smallmatrix}\right)\}\).
Its action on the first block of \(\binom UV\) factors through
\(A\), so the test transforms by its determinant character.
Conversely, let \((A\ B)\) be the upper blocks of a residue matrix
preserving the support. Testing \((U,V)=(I_r,0)\) gives
\(A\in\mathrm{GL}_r(k_w)\). If \(Bb\ne0\), take
\(a=-A^{-1}Bb\ne0\) and choose \(V\) with \(Va=b\). Then
\((A+BV)a=0\), contradicting support preservation at \((I_r,V)\).
Thus \(B=0\), which proves the asserted stabilizer.
Inverse transpose identifies \(P^-\) with the parabolic
\(P^+\) preserving the first \(r\)-dimensional subspace. The action
of \(P^+\) on its ordered bases is transitive, with stabilizer the
pointwise fixer above. Thus the index of \(P^-\) is the old
pointwise-fixer index divided by \(|\mathrm{GL}_r(k_w)|\). The target index times
\(c_{\rm single}\) consequently contributes
\(F_w/|\mathrm{GL}_r(k_w)|\) at each old place and
\(q_w^{rt}F_w\) at each new one. The first group of
factors is fixed and the second is precisely
\[
               c_Q(\xi)=\prod_{w\mid Q(\xi)}q_w^{rt}F_w .
\]
For the triangle Petersson pairing there is no such
target conversion at the first arrow.

\subsubsection{Doubling and the common series}\label{sec:first-lift-doubling-series}

\sectionopening{In this subsection, we use the masses of Section~\ref{sec:first-lift-sharp-masses} to compare the two Gram forms.}

Let \(A\) be the complement of \(S\) and put
\(G_A=U_r(\mathbb A_{F_0,A})\), with the finite
restricted product interpreted in the original finite
bases. Let \(K_A\) be its standard integral compact.
Take representatives \(\gamma\) for \(G_A/K_A\), with \(1\)
representing \(K_A\). Extend them by the identity at \(S\) and write
\[
 u_j(\gamma)
     =\bigl(b_j(\det\gamma)\Delta(\gamma)^d\bigr)^{-1},
 \qquad
 R_j=\sum_{\gamma\in G_A/K_A}u_j(\gamma)R(\gamma).
\]
The coefficient is bi-\(K_A\)-invariant. Both source levels contain
\(K_A\), so \(R(\gamma k)y=R(\gamma)y\) for \(k\in K_A\) and for
each source vector \(y\) to which the series is applied.
On each of the \(d\) target covectors the source acts through
\(\gamma^{-\mathsf t}\). Transposition preserves the intersection
elementary divisors, and \(\Delta(\gamma^{-1})=\overline{\Delta(\gamma)}\).
The vacuum coefficient \(1/\overline{\Delta(\gamma^{-\mathsf t})}\)
therefore contributes \(\Delta(\gamma)^{-1}\) per covector.
In particular its absolute value is
\[
 |u_j(\gamma)|=\left(\prod_{w\in A}
     [\gamma\Lambda_w:\gamma\Lambda_w\cap\Lambda_w]\right)^{-d/2},
\]
where the product includes both members of split pairs.
This follows by multiplying the integral lattice
overlap by its unitary square-root factor. The
splitting character in the overlap is the same one
in both cases, since \(b_j\), \(d\), and the matrix in the chosen coordinates are identical.

Absolute convergence and injectivity can both be
seen by a lattice count in the present ranks
\(t=5r\), \(d=6r\). At a split pair a lattice at the
chosen place determines its dual at the other.
If it is not contained in \(\Lambda_w\), choose
\(x\) in it with \(\varpi_wx\) primitive in \(\Lambda_w\).
Enlarge \(\Lambda_w\) by \(x\) and take its dual
at the opposite place. The intersection at the
chosen place is multiplied by a factor \(q_w\), and the old
intersection at the opposite place is still contained
in the new dual, by the integral pairing with \(x\).
If containment is strict in the other direction,
start on the opposite member. Each enlargement is
specified by the line of \(\varpi_w x\) in the residue
space of dimension \(r\). Thus there are at most
\(2(1+q_w+\cdots+q_w^{r-1})\) moves at one split pair.

At a nonsplit unramified place the two lattices are
self-dual. Choose \(\varpi_w=\varpi_v\) in the fixed field. If the
lattices differ, take \(x\) as above in
\(\Lambda'_w\) and put \(y=\varpi_wx\). The lattice
\(\Lambda_0=\{z\in\Lambda_w:h(y,z)\in\varpi_w\mathcal O_w\}\)
has index \(q_w\). The integral lattice
\(\Lambda_0+\mathcal O_w x\) is self-dual, since it
also contains \(\Lambda_0\) with index \(q_w\).
The original intersection lies in \(\Lambda_0\),
and the new intersection is multiplied by a factor at least
\(q_w\) by adjoining \(x\). For a fixed residue line
of \(y\), two choices of \(x\) differ by \(z\in\Lambda_w\)
after fixing that line's representative. Modulo \(\varpi_v\) one has
\[
 \varpi_v\bigl(h(x+z,x+z)-h(x,x)\bigr)
    \equiv\operatorname{Tr}_{k_w/k_v}h(\bar y,\bar z).
\]
The residue pairing with \(\bar y\ne0\) identifies
\(\Lambda_w/\Lambda_0\) additively with \(k_w\). Since
\(k_w/k_v\) is finite separable of degree two, its trace is
surjective, also in characteristic two. Thus at most
\(|k_v|=\sqrt{q_w}\) classes give an integral square for this line. Each new self-dual lattice is isometric to the original one.
Indeed its reduction is a nondegenerate Hermitian space over
\(k_w/k_v\). If every vector had zero norm, polarization with
\(x+ay\) for every \(a\in k_w\) would give
\(\operatorname{Tr}_{k_w/k_v}(a h(x,y))=0\) for all \(a,x,y\),
contradicting nondegeneracy of the residue trace pairing.
Lift a vector of nonzero norm and scale its norm to one by
surjectivity of the norm on units
(Section~\ref{sec:splitting-level-characters}).
Its orthogonal complement in the lattice is self-dual.
Induction gives an integral orthonormal basis, also at places above two.

For each such fixed move choose an isometry taking
the new standard lattice back to the original one.
Repeat on the moved \(\Lambda'\). The product of
indices in \(|u_j|\) decreases by a factor at least
\(q_w\) at each step. Reversing the resulting word
recovers the original lattice coset. Its coefficient
is bounded by the product of the step weights
\(q_w^{-d/2}\).
The sum of those step weights over all choices of a
single step is
\[
 \eta \ll [E:\mathbb Q]\sum_{n\ge2} n^{-2r}
             \ll [E:\mathbb Q]\,2^{-2r}.
\]
Indeed either count above is \(O(q_w^r)\), and there
are at most \([E:\mathbb Q]\) places of a given prime
power norm.

Here \([E:\mathbb Q]\ll x^{12}\) and
\(r\ge x^5\), so \(\eta<1/3\) for all sufficiently
large \(x\). Choose one word for each nonidentity coset. The geometric series gives
absolute convergence in operator norm and
\[
 \|R_j-I\|\le\sum_{\gamma\ne1}|u_j(\gamma)|
                \le\frac{\eta}{1-\eta}<\frac12 .
\]
If \(R_{j,<L}\) contains the representatives with chosen
word length less than \(L\), the same count gives
\[
 \|R_j-R_{j,<L}\|\le\sum_{h\ge L}\eta^h
                          =\frac{\eta^L}{1-\eta}\qquad(L\ge1).
\]
These estimates hold on the full space, uniformly in the prescribed
support, which only removes places from the count. In particular
\(R_j\) is injective.

The doubled action is identified in Section~\ref{sec:marked-doubled-action}.
The doubled source has dimension \(2r\) and Siegel rank \(r\).
For the target Witt index \(i(V)\), we have \(d-i(V)\ge d/2>r\).
The all-Schwartz formula of \cite[\S52, Theorem~5]{WeilSiegel}
therefore applies to the separately translated factors, as verified
in Section~\ref{sec:marked-doubled-action}.
The Siegel--Weil factor in this range is one. The doubled datum is the original
tensor times the conjugate tensor on the opposite
source. In a rational Schr\"odinger polarization the
partial Fourier transform in the difference variable
gives the product of the theta kernels on the diagonal
group, and its graph zero term gives the original
unitary matrix coefficient. The finite opposite-basis
scale cancels against its inverse in the conjugate tensor.
The graph change of variables preserves the probability
measure on the additive quotient, by the calculation
in the \hyperref[sec:marked-graph-doubling]{principal-level doubling calculation}.

Let \(f_g=\omega_{b_j}(g,1)f\) for the original source vector.
If \(C\) is the antiunitary map to the opposite space, the doubled
test on a pair of translates is \(f_g\otimes\eta_0 C f_{g'}\),
where \(\theta_-(\eta_0 Cw)=\overline{\theta_+(w)}\).
The opposite source character is \(b_j^{-1}\upsilon_1^{d}\):
conjugation inverts \(b_j\), and changing the Hom sign contributes
\(\upsilon_1^d\) on the source determinant. The graph parameter
\(Z\mapsto X_T^{-1}J_T^{-1}ZJ_SX_S\) transports probability
Haar on the rational additive quotients. Thus the term for
\(\delta\in U_r(F_0)\) is exactly
\(\langle f,\omega_{b_j}(g'^{-1}\delta g,1)f\rangle\), by
Section~\ref{sec:marked-graph-doubling}.

For clarity, the other rational Lagrangians give no
term on either of the present tests. If a Lagrangian of
the doubled source is not a graph, its intersection
with the first source has a nonzero vector. Indeed
if its second projection is injective it is an
isomorphism, and the isotropy equation then makes
the first projection an isometry. A vector in that
intersection yields a Heisenberg translation in the
first tensor factor alone under which the doubled
zero-term functional is invariant.

In the split
Schr\"odinger coordinates at an old place this
translation is multiplication by
\(\psi_w(\operatorname{tr}(Z Xc))\), for arbitrary
\(Z\), where \(c\ne0\) is the transported first-source
vector at \(w\). Invariance forces the functional to
be supported on \(Xc=0\). To see this directly,
partition a compact open support in \(X\) into finitely
many compact open pieces on each of which some one
multiplier is a constant different from one. Test
invariance on each piece. The support has injective
\(X\), so all pieces are of this kind. This is the
usual open-graph unfolding with a full-rank
Schr\"odinger test.

In the convergent range the absolute sum of the
Siegel--Weil sections is bounded by a Schwartz
seminorm of the transformed datum times the
convergent spherical Eisenstein series at the
identity. This follows by writing each section in
Iwasawa coordinates and bounding its restriction to
the maximal compact by that seminorm. At reduced
representatives of the two source quotients the
seminorm of the tensor of the Weil translates grows
polynomially in the reduction height.
For the original two theta kernels the required absolute bound
is the integral over the target of their absolute product.
If \(\Phi_{g,g'}\) is the mixed realization of the translated
doubled test, this integral is at most
\[
 J(\Phi_{g,g'})=\int_{[U_d]}\sum_{X\in \operatorname{Hom}_E(E^r,V)}
                          |\Phi_{g,g'}(h^{-1}X)|\,dh .
\]
Section~\ref{sec:marked-graph-doubling} bounds \(J\) by a
Schwartz seminorm for each fixed finite factor. This applies to
both original residue tests; in reduced source representatives their
finite translates range over a finite set.

The source
forms in the prescribed real coefficient types are
rapidly decreasing by the coefficient-projector
argument in Section~\ref{sec:adjacent-unfolding}.
That argument applies to every bounded finite-level
form of these types. Hence the graph expansion can
be integrated absolutely on those quotients. The
same argument applies to the other test form even
if it is not fixed by \(J_{\mathfrak m}\).
Unfolding the rational graph sum by the quotient
Haar formula leaves the integral over the original
adelic source of the Weil coefficient times
\(\langle x,R(g)y\rangle\), multiplied by the original
target quotient volume.

At infinity a rank-one discrete-series coefficient
projector gives
\[
 \langle x,R(g_\infty)z\rangle
     =\frac{\overline{e_j(g_\infty)}}{e_j(1)}
                                        \langle x,z\rangle .
\]
This is the compression of the real right regular
action to the unit highest coefficient line, by
Schur orthogonality. The source form in the second variable is fixed by \(J_{\mathfrak m}\) for the triangle
and by \(J_M\) for the single lift. Fubini therefore
gives the local masses computed above and the same series over the remaining
places. The real factor is
\[
 \operatorname{vol}([U_d])
  \int_{U_r(F_0\otimes\mathbb R)}
   \langle v_j,\omega(g_\infty,1)v_j\rangle
      \frac{\overline{e_j(g_\infty)}}{e_j(1)}\,dg_\infty .
\]

For the two pairs use their respective joint harmonic
and quotient volume. These constants are independent
of \(\xi\), since the real parameters and vectors do
not include the tame twist. At a real place let \(d_\lambda\)
be the formal degree for the given Haar and
\(p_\lambda=\omega(d_\lambda\overline{c_\lambda})\).
Schur orthogonality makes \(p_\lambda\) an orthogonal projection.
For the prescribed harmonic \(P\), the local integral is
\[
 \int \langle P,\omega(h)P\rangle\overline{c_\lambda(h)}\,dh
     =d_\lambda^{-1}\|p_\lambda P\|^2>0,
\]
where strict positivity follows from the compact average of
Section~\ref{sec:original-comparison-gaussian}.
The same calculation applies to the first true
return: the rank \(r+1\) source and rank \(r+t\)
target have the common entries and inserted block
computed in the signed parameter comparison.
Their joint harmonic has only one Fock sign in
each group of variables with the same target index,
so both pure quadratic terms vanish in the
Bargmann pairing as above.

For \(x,y\) in the original full triangle base, \(y\) is fixed
by \(J_{\mathfrak m}\), as required in the unfolding. This gives the
following two identities in the original Petersson metrics.

\begin{proposition}[Gram forms of the first lifts]
On\label{prop:first-lift-gram} the full triangle base, with \(\mathcal V_i\) the convergent
spherical series,
\[
  w_0\langle a_{i,0}j_i x,a_{i,0}j_i y\rangle
           =C_i B_\xi^{-1}\langle x,\mathcal V_i y\rangle .
\]
For \(j=i+1\), the restriction of \(\mathcal V_i\) to the good
base is \(R_j\). On the good single-lift base,
\[
    \langle u_{j,\xi^j}x,u_{j,\xi^j}y\rangle_{\rm class}
          =A_j c_Q(\xi)\langle x,R_j^W y\rangle ,
\]
where \(R_j^W\) uses the same coefficients and cosets
as \(R_j\), acting on \(W_j\). On each right-hand side use the
Petersson pairing on the corresponding source. The two restrictions
satisfy \(\det R_j=\det R_j^W\).
\end{proposition}

For either lift \(U\), write \(K\) for its spherical operator and
\(c\) for the scalar multiplying its quadratic form. The Haar, Gaussian
and finite factors give \(c>0\). The preceding series estimate gives
\[
 \|U y\|^2=c\operatorname{Re}\langle y,Ky\rangle
    \ge c(1-\|K-I\|)\|y\|^2\ge\tfrac{c}{2}\|y\|^2
\]
in the respective source and target metrics.

\subsubsection{The two spherical actions}\label{sec:first-lift-spherical-actions}

\sectionopening{In this subsection, we compare the actions of the coefficient series of Proposition~\ref{prop:first-lift-gram} on the good spaces.}

For a double coset \(K_A\gamma K_A\), its right cosets
are represented by \(k\gamma\) with \(k\) ranging over
\(K_A/(K_A\cap\gamma K_A\gamma^{-1})\). Because
\(u_j\) is bi-invariant, the portion of the series
on this double coset is exactly \(u_j(\gamma)\)
times its unnormalized Hecke operator. These
operators commute with the finite residue action on
the good subspace.

Each finite sum over double cosets
acts through the common spherical Hecke algebra on
both source good spaces. Absolute convergence of the
vacuum weights implies operator-norm convergence
by unitarity. The joint image of the Hecke algebra
in the two finite-dimensional endomorphism spaces
is closed, so the limit is one common image element.
Apply \eqref{eq:marked-full-spherical-trace} to the powers of this
common element. Newton's identities give
\(\det R_j=\det R_j^W\) on the two original good spaces.
The trace identity uses the finite Hecke action; each source keeps
its own Petersson pairing in the two Gram formulas.

Finally the first-column adjoint return preserves
the original base level. Write \(\operatorname{red}_{\mathfrak m}\)
for reduction at the chosen split places of the full triangle modulus.
For each integral source element \(u\), lift
\(\operatorname{diag}(\operatorname{red}_{\mathfrak m}u,I_t)\)
to an integral target element \(h\), using inverse transpose at the
conjugate places. With \(X_0=\binom{I_r}{0}\) in the residue module,
\[
    (\operatorname{red}_{\mathfrak m}h)^{-1} X_0
       \operatorname{red}_{\mathfrak m}u=X_0 .
\]
Off the modulus the integral actions preserve the vacuum line.
Thus the simultaneous Weil action on the finite test is a scalar
\(\chi\) of absolute value one. In the quotient integral the first
arrow \(a\) satisfies \(R(h)a=\chi\,aR(u)\). In particular
\[
 \langle aR(u)x,aR(u)y\rangle
   =\langle R(h)ax,R(h)ay\rangle=\langle ax,ay\rangle ,
\]
which gives \(a^*aR(u)=R(u)a^*a\). Hence
\(a^*a\) preserves the old principal level.
On this entire base, the preceding lower bound gives
\[
 \langle y,a^*a y\rangle=\|a y\|^2
     \ge \tfrac{c}{2}\|y\|^2 .
\]
Thus the restriction of \(a^*a\) to the original base level is injective.
The first adjoint descent gives this same return
on the next isometric base copy.

\subsection{The period pairing for the four unitary groups}
\label{sec:marked-square-analytic-pairing}

\sectionopening{In this subsection, we write the composition of the two theta lifts as a paired period on
the direct sum of the source and target spaces. This places both
choices of intermediate space in the normalization fixed in
Section~\ref{sec:marked-first-arrow-rallis}.}

Let \(U_1\) and \(U_2\) be the source and target Hermitian
spaces and \(A\) and \(A'\) the two middle spaces. All quotient
integrals below use the measures of the theta operators.
Write \([B]=U(B)(E^+)\backslash U(B)(\mathbb A_{E^+})\).
Set \(W=U_1\perp U_2\), in the given order of the covectors.
Write \(X=(X_1,X_2)\) and \(Y=(Y_1^{\rm t},Y_2^{\rm t})^{\rm t}\)
for the two marked point arrays. Write
\[
 T_X=D_{2,X_2}L_{1,X_1},\qquad
 T'_Y=L'_{2,Y_2}D'_{1,Y_1}.
\]
Each arrow uses the indicator of the indicated block at the
modulus and the original vacuum away from it. The two lower
real polynomials are \(P'_1,P'_2\), and the two upper real
polynomials are \(P_1,P_2\).

We use the following measured period comparison on \(W\).
Put \(\gamma=\nu^{-1}\upsilon^{\dim(W)/2}\), where \(\upsilon\)
is the splitting character. For the fixed lower real tensor
\(v_-=P'_1P'_2\) (with its standard Fock Gaussian), the
comparison supplies a real Fock vector \(v_+\) of finite
moments, before choosing the admissible modulus or character.
For matched finite arrays \((\Phi,\Psi)\) it gives
\begin{equation}
 \int_{[A]}K_{W,A}^{\gamma,b_1}(\Phi,v_+;g,h)\,dh
 =
 c_\xi\int_{[A']}K_{A',W}^{b'_1,\gamma}(\Psi,v_-;h',g)\,dh'
 \qquad(g\in[W]).
 \label{eq:marked-square-paired-period}
\end{equation}
Here \(c_\xi\ne0\). If \(\dim A-\dim A'=2t\), the comparison
asserts
\[
 |c_\xi|^2 =
 C\prod_{w\mid\mathfrak m}q_w^{\,t^2}
       \prod_{k=1}^t\big|L^{S_{\mathfrak m}}(k,\nu)\big|^2,
 \qquad C>0.
\]
The constant \(C\) and \(v_+\) may depend on the ordered
real spaces, the fixed lower datum and archimedean weight.
The finite characters and arrays are varied after this choice.
Equation~\eqref{eq:marked-square-paired-period} is a period
comparison for two kernels, with the individual original
quotient measures of \(A\) and \(A'\).

Write \((a_i,b_i)\) for the upper splitting pairs and
\((b'_i,a'_i)\) for the lower splitting pairs. The rank
corrections give
\[
 a_1a_2=a'_1a'_2=b_1b'_1=b_2b'_2=\gamma,\qquad
 \nu_0=b_1/b_2=b'_2/b'_1 .
\]
In each product the two ranks sum to \(\dim W\), and the product
of the corresponding rank-specific space characters is
\((\nu^{\rm bc})^{-1}\). The norm-one character calculation preceding
Proposition~\ref{prop:normalized-period-exchange} gives the common
value \(\nu^{-1}\upsilon^{\dim W/2}\).
The calculation for the shallow squares is in
Section~\ref{sec:marked-square-finite-extension}, and that for the deep
squares is in Section~\ref{sec:deep-measured-square}.
In particular \(b_1b'_1=\gamma\) is the condition for applying
Proposition~\ref{prop:normalized-period-exchange} in
\eqref{eq:marked-square-paired-period}.
Our convention is
\(K^{a,b}(g,h)=a(\det h)b(\det g)^{-1}K^{1,1}(g,h)\).
Multiplying the upper kernel with a pure real tensor by
\(\nu_0(\det g_2)\) changes the factor
\(b_1(\det g_2)^{-1}\) to \(b_2(\det g_2)^{-1}\).
Multiplying the lower kernel by the same factor changes
\(b'_1(\det g_2)\) to \(b'_2(\det g_2)\).
The untwisted product formula in both cases follows by splitting
the rational theta sum into the two matrix blocks. The Gaussian,
the real pure tensor and the finite point indicator are products
in those blocks. Thus the two corrections have the same sign.

Take the source vector \(f\) and the target vector \(z\) in their original real
types, and set \(f_1=f\), \(f_2=\overline z\). Pairings of
automorphic forms are linear in the second argument.
For a real Fock vector \(v\) set
\[
 H_{\xi,X,f,z}(v)=
 \int_{[U_1]\times[U_2]\times[A]}
  f_1(g_1)f_2(g_2)\nu_0(\det g_2)
  K_{W,A}^{\gamma,b_1}
       (\mathbf{1}_X,v;g_1\oplus g_2,h)\,dg_1\,dg_2\,dh .
\]
Only primitive \(X\) are needed. Indeed, the support of a matched
\(\Phi\) is formed by the last covectors of \(k^{-1}\), and the
support of its partner \(\Psi\) by the first columns of \(k\),
for invertible \(k\). Thus \(X\) has a right inverse and \(Y\)
has a left inverse at every factor of the nonempty modulus.

We prove a bound uniform in the integrated middle
variable. Write \(\rho=\operatorname{ht}_W(g)\) and
\(H=\operatorname{ht}_A(h)\) for the reciprocal minima
as in Section~\ref{sec:adjacent-unfolding}. In the real
Schr\"odinger model write \(u\) for the image of \(v\).
With the finite test fixed, reduction in both variables
and Weil covariance of position and differentiation
give the bound
\[
             |L_{g,h}(u)|\le C(\rho H)^A s_j(u)
\]
for the evaluation \(L_{g,h}\) of the kernel and a fixed
Schwartz seminorm \(s_j\). Indeed the reduced finite
translates range over a finite set and the real changes
of variable have matrix and inverse norms bounded by
powers of \(\rho H\). Take \(A\) to be a positive integer.

\subsubsection{Uniform bounds for the two kernels}
\label{sec:four-unitary-constant-terms}

\sectionopening{In this subsection, we bound the kernels in \eqref{eq:marked-square-paired-period} by averaging over a rational isotropic subspace.}

When \(H>2\), take a shortest vector \(d\) of the moved
middle lattice. Its integral Hermitian norm has absolute
value below one at every infinite place, so it is isotropic.
In the kept lattice take an \(E\)-basis of vectors \(c_j\)
with lengths \(O(\rho^a)\), for a fixed \(a\ge1\).
Indeed the real lattice has fixed covolume and first
minimum at least \(\rho^{-1}\), so Minkowski's second
theorem bounds its last minimum by \(O(\rho^{D-1})\)
in real dimension \(D\). Among \(D\) independent
\(\mathbb Z\)-lattice vectors one can take an \(E\)-basis.

For the upper kernel average the theta functional over
the adelic quotient of the rational isotropic space
spanned by \(dc_j^*J_W\), with probability Haar.
In the moved finite coordinates these displacements
are integral. As in Section~\ref{sec:marked-mixed-absolute-summability},
the modulations at a split place read
\(d_h^*\widetilde X C_g\), where \(C_g\) is the moved
basis matrix and \(\widetilde X\) is a local matrix in
the support with residue \(X\). This covector is nonzero
over the local field: right invertibility of the residue
implies right invertibility of \(\widetilde X\).

For the lower kernel take the short isotropic vector \(c\)
in the middle source and a basis \(d_j\) in the kept target.
The modulations read \(D_g^*\widetilde Y c_{h'}\),
nonzero by left invertibility of \(\widetilde Y\)
over the local field. In either case, partition
the compact finite support into pieces on each of which
one modulation is a constant different from one.
Invariance of the averaged functional under this
modulation makes it vanish on the piece for every real
vector \(u\).

Rational Heisenberg invariance and additive strong
approximation allow computing the average with bounded
real coefficients of the rational generators and with
finite coefficients in a fixed ideal of
\(\widehat{\mathcal O}_E\). The ideal can be chosen so
that every such finite displacement fixes the finite
test, by integrality of the generators in the moved
coordinates. This yields an average \(A_h\) of real
translations and modulations of size \(O(\eta)\),
where \(\eta=\rho^a/H\). The vanishing gives
\(L_{g,h}(A_hu)=0\) for every \(u\). For \(\eta\le1\),
differentiating the real Heisenberg law along the segment
from zero to each displacement gives
\(s_j((1-A_h)u)\le C_j\eta s_{j'}(u)\) with a higher
fixed seminorm \(s_{j'}\). Now
\[
 |L_{g,h}(u)|=|L_{g,h}((1-A_h)^A u)|
    \le C(\rho H)^A\eta^A s_{j''}(u)
    =C\rho^{A(a+1)}s_{j''}(u).
\]
For \(\eta>1\) use \(H<\rho^a\) in the initial bound.
For \(H\le2\) the initial bound suffices.

In the Fock coordinates the coherent-state
formula is
\[
 v(w)=\pi^{-d}\int_{\mathbb C^d}v(y)
 e^{-(|w|^2+|y|^2)/2+\bar y\cdot w}\,dy.
\]
The inverse Bargmann transform of the exponential
is a translated and modulated normalized Gaussian,
up to a unit scalar, by the Gaussian integral in the
Bargmann transform. By Leibniz's rule and translation
of the polynomial weights, its \(s_{j''}\)-seminorm
is \(O((1+|y|)^N)\) for a fixed \(N\).

Integration in that seminorm gives
\(s_{j''}(u)\le C p_N(v)\). Thus
\[
 \left|K_{W,A}^{\gamma,b_1}(\mathbf{1}_X,v;g,h)\right|
 \le C_X p_N(v)\operatorname{ht}_{W}(g)^B
 \qquad\text{uniformly in }h.
\]
For every integer \(D\ge0\), the same argument applies to the
lower kernel, with an integral left inverse at a chosen split
place, and gives rapid decay in the moving source. Indeed apply
\(A+D\) differences instead of \(A\). When
\(H>2\) and \(\eta=\rho^a/H\le1\), this replaces the bound by
\[
 C_D(\rho H)^A\eta^{A+D}s_{j_D}(u)
  = C_D\rho^{A+a(A+D)}H^{-D}s_{j_D}(u).
\]
If \(H\le2\) or \(\eta>1\), then \(H\le2\rho^a\) and the initial
bound gives the same estimate up to a constant.
The bound for the upper kernel, with an integral right inverse,
follows identically. This argument also applies to a finite sum
of residue tests supported on matrices of the indicated rank. It applies to
\(K_{A',W}^{b'_1,\gamma}(\mathbf{1}_Y,v_-;h',g)\).
Here \(p_N\) is the weighted absolute Fock \(L^1\) moment in
the prescribed normalization. The direct sum height of
\(g_1\oplus g_2\) is bounded by a power of the product of the
two heights. The source tests are rapidly decreasing, and
the quotient measures are finite. These inequalities give
absolute integrability and, for each fixed
\(j=(\xi,X,f,z)\), the continuity bound
\[
            |H_j(v)-H_j(v')|\le C_j p_{N_j}(v-v').
\]
The constants \(C_j,N_j\) can vary with \(j\). In particular these
bounds do not change the normalization of the quotient measures.

With lower real datum \(v_-\), the block product formula and
Fubini give the integral of the two transposed lower kernels
against \(f_1,f_2\), paired bilinearly on \([A']\).
By transposition of the second lower arrow this is exactly
\(\langle z,T'_Y f\rangle_{[U_2]}\).
The identical upper calculation with datum \(P_1P_2\) gives
\(\langle z,T_X f\rangle_{[U_2]}\). These transpositions use
the product quotient measure and introduce no indices.

For an arbitrary upper pure polynomial tensor \(Q_1Q_2\),
the real edge convolution identity proved below expresses the two lifts on
\([A]\) as \(C_{\alpha_1}F_1\), \(C_{\alpha_2}F_2\), where
\(F_j\) are the lifts with \(P_j\), and
\[
 C_{\alpha}F(h)=\int_{U(A)_\infty}\alpha(k)F(hk)\,dk .
\]
The smoothing functions depend on the real edge and \(Q_1,Q_2\),
and precede the finite arrays and forms. The real types of \(F_1\)
and \(F_2\) are conjugate. Primitivity concerns the combined
matrix \(X=(X_1,X_2)\) or \(Y=(Y_1^{\mathsf t},Y_2^{\mathsf t})^{\mathsf t}\).
For the individual blocks we use the Gaussian estimate below
to justify each coefficient projection and prove square integrability.

Consider one edge of source and target ranks \(a,b'\),
with the joint harmonic \(P\) and a rapidly
decreasing source test. At each infinite place use the
lowest compact type coefficient projectors \(e_S,e_T\)
for the source and target lines, with the inverse in the
source convolution as prescribed by the invariant
pairing. Both kernels are integrable with weight
\(\|k\|^{ab'}\). Indeed the opposite-sign gaps in the
marked types exceed \(500d_*^3\), where \(d_*\) bounds
the individual ranks, by the half-gap comparison of
the base and inserted blocks. Let \(t_0=5r\) be the block
parameter. At every node of either grid,
\[
 N=r+z+i(t_0+z)+j(t_0-z)\le d_*:=r+1+2mt_0
 \qquad(0\le i,j\le m,\ z=0,1).
\]
Since \(m<r\) and \(\Delta=2r^8\), the lower bound
\(\Delta/2-(5r+2+2m)\) exceeds \(500d_*^3\) for large \(x\). Reversing or conjugating the parameters
preserves the gaps. Section~\ref{sec:real-coefficient-decay}
gives at least the exponent \(ab'+8d_*^2+1\).

The Cartan density of \(U(p,q)\), \(p+q\le d_*\),
in coordinates \(t_1\ge\cdots\ge t_{\min(p,q)}\ge0\)
is a product of powers of \(\sinh\alpha(t)\).
The restricted roots have at most \(2d_*^2\) total
multiplicity and \(|\alpha(t)|\le2t_1\), so the
density is \(O(e^{4d_*^2t_1})\). Since
\(\|k\|=e^{t_1}\) on the Cartan part, the stated
moment is integrable. The compact cases are immediate.

For a fixed finite test the rational theta functional
is bounded by the real Fock \(L^1\) norm. In the
coherent integral above each normalized coherent
vector is a translated and modulated Gaussian. Its
absolute rational sum is bounded uniformly in the
modulation and the real translate, by summing a
Gaussian on each fixed fractional lattice occurring
in the finite test. Reduce the source point using
Section~\ref{sec:adjacent-unfolding}. At one real place put \(d_0=ab'\), let \(v_0\) be the
normalized vacuum and write \(H(u)\) for Heisenberg
translation by \(u\). For the signed Hom action \(\sigma\)
the coherent integral in these coordinates is
\[
 \omega(\sigma)v=\Delta(\sigma)
    \int_{\mathbb C^{d_0}} v(y)H(\sigma y)v_0\,
                         \frac{dy}{\pi^{d_0}} .
\]
For the bound on the scalar, denote the integral operator by \(B_\sigma\).
The coherent resolution of the identity and \(|\det\sigma|=1\)
make \(B_\sigma\) bounded by Cauchy--Schwarz. The Heisenberg
multiplication law gives
\(B_\sigma H(u)=H(\sigma u)B_\sigma\), by changing \(y\) to \(y+u\).
Irreducibility gives \(B_\sigma=c_\sigma\omega(\sigma)\).
The Gaussian integral of its vacuum coefficient gives
\[
 0<\langle v_0,B_\sigma v_0\rangle
  =\det_{\mathbb R}\!\bigl((I+\sigma^{\mathsf t}\sigma)/2\bigr)^{-1/2}
  \le |c_\sigma|.
\]
Here \(\sigma^{\mathsf t}\) is the transpose for the real Euclidean
structure of the signed coordinates. Since \(\sigma\) is symplectic,
its \(2d_0\) singular values pair as \(s,s^{-1}\), with \(s\ge1\).
Each pair contributes \((s+s^{-1})/2\le \|\sigma\|\) to the square
root of the determinant. Thus
\(|\Delta(\sigma)|=|c_\sigma|^{-1}\le\|\sigma\|^{d_0}\).
The Gaussian sum just estimated is uniform in the
displacement \(\sigma y\).

For a fixed target
\(h\) the resulting kernel at \((g,hk)\) is bounded
by
\[
             C_h\operatorname{ht}_S(g)^B
                      \prod_{v\mid\infty}\|k_v\|^{ab'} .
\]
This follows from
\(\|\sigma_v\|\le\|(h k)_v\|\|g_v^{-1}\|\) and the
finitely many finite translates in the reduction.
Integrating the rapid source test gives the same
bound in \(k\) for the lift. The analogous bound in a source real translation justifies moving
the source projector through the source integral. Indeed, write
\(L_f(\phi)\) for the lift of \(f\) with the original finite datum
and real vector \(\phi\). Right invariance of quotient Haar gives
\[
 L_f(\omega_S(u)\phi)=L_{R(u^{-1})f}(\phi),\qquad
 L_f(\omega_T(h)\phi)=R(h)L_f(\phi).
\]
Thus \(L_f(p_S\phi)=L_f(\phi)\) for the prescribed source line:
its convolution kernel on scalar forms is \(e_S(u^{-1})\).
On the target \(L_f(p_T\phi)=R(e_T)L_f(\phi)\).

\subsubsection{The real line projections}
\label{sec:four-unitary-real-projections}

\sectionopening{In this subsection, we derive the real convolution identity, using the uniform bounds of Section~\ref{sec:four-unitary-constant-terms} to justify integration.}

On the real oscillator, let \(p_S,p_T\) be the line
projections given by these coefficients, with the
dual source representation used in the pairing.
We first verify the parameter rule and \(p_S P\ne0\)
for the following block insertions. Write \(z=0,1\) for
the two grids. For \(i\) up blocks and \(j\) down blocks the node has rank
\(N=r+z+i(t_0+z)+j(t_0-z)\).
Its unlowered doubled entries are the stem \(2\lambda_a+z\)
and the block entries \(2c+d-1-2b\), \(0\le b<d\),
with \(d=t_0+z\) for an up block and \(d=t_0-z\) for a down block.
The lowering \(\epsilon_N\) is \(1\) at odd \(i+j\)
in grid \(0\), and \(0\) otherwise. For either kind of
edge the opposite rank \(N'\) has parity \(\epsilon_N\).

For a down insertion at \(c\), the opposite determinant
exponent is \(c+\lfloor N'/2\rfloor\). Its shifted entry
is therefore \((u-\epsilon_N)-2(c+\lfloor N'/2\rfloor)+N'
=u-2c\) for an unlowered entry \(u\). For an up insertion
at \(c\), the conjugate parameter and opposite exponent
\(-c+\lceil N'/2\rceil\) give
\((-u+\epsilon_N)-2(-c+\lceil N'/2\rceil)+N'=-u+2c\).
Thus the matched shifted entries coincide. The inserted
entries form the length \(d\) compact block with a single
signature sign. The signature of a retained entry contains
one factor \(-1\) per absent down centre above it and
per absent up centre below it. Inserting \(c\) changes this
factor precisely for a negative shifted entry. Here are the insertions in both grids, before reversing any arrow.
A node \((i,j)\) has its first \(i\) up blocks. With offset \(o\)
its down blocks have indices \(o+1,\ldots,o+j\).
\[
 \begin{array}{c|cc}
  \text{step} & \text{centre }c & \text{length }d\\ \hline
  (i,j)\longrightarrow(i+1,j),\ o=0
     & w_{i+1} & t_0+z\\
  (i,j)\longrightarrow(i,j+1)
     & -w_{o+j+1} & t_0-z\\
  (o+1,0,j)\longrightarrow(o,0,j+1)
     & -w_{o+1} & t_0-z
 \end{array}
\]
The triples on the last line list offset, number of up blocks, and
number of down blocks. In the rectangular grids \(o=0\), and in the
triangles of Section~\ref{sec:four-unitary-marked-application} there
are no up blocks. At stem index \(p\), put \(a=(p+1-k)_+\).
The stem in Section~\ref{sec:marked-deep-separation} lies below the
first \(a\) down centres. Of these, \(\min((a-o)_+,j)\) are present.
Its signature is therefore
\[
 (-1)^{o+a+\min((a-o)_+,j)}.
\]
A present up block has \(o=0\) and no missing centre contributes to
its sign. A present down block has exactly \(o\) missing down centres
above it, which cancel the offset sign. Thus each inserted block
is positive in the arithmetic signatures. If two indices at the same
node have different signs, their missing-centre counts differ modulo
two. Some missing centre therefore lies strictly between their doubled
entries. Each entry lies at distance at least \(\Delta-t_0-2\) from
that doubled centre, by the half-gap for the stem and the block widths.
Their separation in the undoubled parameter is at least
\(\Delta-t_0-2\). This is the opposite-sign gap used for the coefficient
moment in Section~\ref{sec:four-unitary-constant-terms}.

On the last line of the table, give the smaller space the opposite
form to put both signature rules over \((-1)^o\), then insert the missing
first down centre.

For the prescribed opposite characters and parameters
use the substitution
\[
 (l,l',s,s';\gamma,\gamma')
 \longmapsto (-l,-l',-s,s';N-\gamma,N'-\gamma'),
\]
where \(s,s'\) are the two sign vectors for this insertion.
The shifted entries change sign and the smaller signature
returns to its original one. The retained rule is again
equal signs at positive entries and opposite signs at
negative entries. The two commuting actions on the same
oscillator give the reverse arrow with the same harmonic \(P\).
Its source and target coefficient kernels are
\((\overline{e_T},\overline{e_S})\), since interchanging the
source and target in the bilinear theta pairing takes both
automorphic representations to their contragredients.

To apply Li's discrete-series correspondence \cite{LiThetaCohomology}
in the form of \cite[Theorem~2.7(b)]{PaulFirstOccurrence}, remove the
determinant twists and use the tensor realization
\(\operatorname{Hom}(S,T)=S^\vee\otimes T\):
on the source dual the compact weights change sign and their order
in each compact factor reverses. More explicitly, if \(s_a,s'_b\)
are the two signatures, the vacuum weights after removing the scalar
twists are \(-s_a\sum_b s'_b/2\) and \(s'_b\sum_a s_a/2\)
in the Hom model. Dualizing the first factor gives exactly the two
vacuum weights of \cite[Lemma~2.5]{PaulFirstOccurrence}.
The resulting genuine Harish--Chandra entries are the shifted
entries divided by two.
They are integral for odd rank difference and half-integral for even
rank difference. Let \(n_{\epsilon,\eta}\) count the retained entries
with signature \(\epsilon\) and shifted sign \(\eta\) on the smaller side.
They contribute
\[
     (n_{+,+}+n_{-,-},\ n_{-,+}+n_{+,-})
\]
to the larger signature. The remaining entries are
\((d-1)/2,(d-3)/2,\ldots,(1-d)/2\), all in one compact factor.
The distance of a retained entry from the centre is
\(|\xi_a|/2\ge(d+1)/2\). In undoubled units the separation bound
\[
 (\Delta-t_0-2)/2>500(2d_*)^3\ge500(N+N')^3
\]
holds for large \(x\), since \(d_*=r+1+2mt_0=O(r^2)\) and
\(\Delta=2r^8\).
The retained-entry bound \(|\xi_a|\ge d+1\) and the placement of
the compact string verify the two alternatives in Paul's
Theorem~2.7(b). The stronger cubic gap supplies the coefficient
moment in Section~\ref{sec:four-unitary-constant-terms}.
Simultaneous reversal of the two Hermitian
forms preserves the correspondence. Reversing just one form
conjugates the oscillator and takes the contragredient on both
representation factors
\cite[Proposition~2.9 and Corollary~2.10]{PaulFirstOccurrence}.

At retained indices write \(\xi_a\) for the doubled shifted entry,
and use \(\xi_b\) also for the inserted string in the larger parameter.
In the convention of \eqref{eq:display-tp1}, let \(C_a\) and \(R_b\)
be the relative lowest compact weights of the dual smaller and the
larger factors. The formula \(\lambda+\rho-2\rho_K\) and the vacuum
weights give
\[
 \begin{aligned}
 2C_a&=-\xi_a+s_a
     \left(\sum_{a'}s_{a'}\operatorname{sgn}(\xi_a-\xi_{a'})
                              +\sum_{b'}s'_{b'}\right),\\
 2R_b&=\xi_b-s'_b
     \left(\sum_{b'}s'_{b'}\operatorname{sgn}(\xi_b-\xi_{b'})
                              +\sum_{a'}s_{a'}\right).
 \end{aligned}
\]
Set \(\eta_a=\operatorname{sgn}\xi_a\), so that \(s'_a=s_a\eta_a\)
at a retained index. In \(2(R_a+C_a)\) the contribution of another
retained index \(a'\), divided by \(s_as_{a'}\), is
\[
 (1-\eta_a\eta_{a'})\operatorname{sgn}(\xi_a-\xi_{a'})
                             +\eta_{a'}-\eta_a=0.
\]
The contribution of an inserted index \(b\), divided by \(s_as'_b\),
is \(1-\eta_a\operatorname{sgn}(\xi_a-\xi_b)=0\). At an
inserted index \(b\) the retained terms in \(2R_b\) cancel since
\(\operatorname{sgn}(\xi_b-\xi_a)=-\eta_a\). The signed sum over
the other inserted positions equals \(\xi_b\) after multiplication
by \(s'_b\), because the string has a common sign and spacing two.
Therefore
\[
 R_a=-C_a,\qquad R_b=0\ \text{on the inserted string},\qquad
 \operatorname{sgn}R_a=\eta_a .
\]
For a retained stem or block the distance from the new doubled
centre satisfies
\[
 |\xi_a|\ge
 \min\{2w_v-k-1,\ \Delta-1,\ 2\Delta-t_0\}
 > 2d_*\ge N+N'
\]
for sufficiently large \(x\), with \(w_v=\kappa_\tau+\Delta/2\)
as in Section~\ref{sec:marked-deep-separation}.
Indeed the head has modulus at most \(k+1\). At a tail entry the
distance from a down centre is \(\lvert (2h+1)\Delta+z\rvert\)
for an integer \(h\), and the up centres lie on the opposite side.
A previously inserted block has radius at most \(t_0\) and a
different doubled centre at distance at least \(2\Delta\).
Since \(|2R_a-\xi_a|\le N+N'-1\), this gives the asserted sign.

In each of the four sign quadrants take the product of minors on the
matched positions with \(|R_a|\ge h\), for positive integers \(h\).
These are initial segments in the decreasing compact order for
positive weights and in the dual order for negative weights.
They are nested on both sides because the relative weights have equal
magnitudes at the matched positions and are dominant in their compact
orders. In the signed Fock coordinates each compact raising operator
either kills a minor or replaces an index by one already present in
it. Evaluation at the matrix with ones on the matched
positions and zeros elsewhere gives a product of determinants \(\pm1\).
Each individual source or target index occurs with just one oscillator
sign. The mixed derivatives with opposite oscillator signs and a common
index thus kill \(P\) for both compact groups. The construction therefore
gives the nonzero harmonic for the two lowest compact types.
The pair occurs with multiplicity one in the joint harmonics,
so the prescribed highest polynomial spans the same line
\cite[Theorem~2.2(1) and Lemma~2.5]{PaulFirstOccurrence}.

The positive Bargmann pairing and compact Schur averages of
Section~\ref{sec:original-comparison-gaussian} now apply
to either group as source. In the Hom model a positive source factor
\(g\) acts on the matrix variables by \(X\mapsto Xg^{-1}\)
and a positive target factor \(h\) acts by \(X\mapsto hX\).
The induced matrices \(1\otimes g^{-\mathsf T}\) and \(h\otimes1\)
are Hermitian positive. At either positive factor the determinant
twist is one, the pure quadratic terms
vanish by the mixed derivative calculation, and the
mixed term gives the squared Fock norm after an invertible
substitution, times the positive vacuum coefficient.
The two compact Schur averages against the source matrix
coefficient consequently have strictly positive integral
at each positive factor. Integrate in the polar decomposition
and multiply by the positive formal degree.
The coefficient moment verified above justifies this step
and gives \(\langle P,p_S P\rangle>0\).

Write \(c_S(g)=\langle v_S,\pi_S(g)v_S\rangle\) for the coefficient
in the source oscillator convention. The convolution calculation of
Section~\ref{sec:real-reproducing-coefficient} gives
\(p_S\omega(g)p_S=c_S(g)p_S\), and similarly for the target.
For any unit \(u\in\operatorname{im}p_S\), its source translates
therefore have the same Gram matrix as the translates of \(v_S\).
Their closed span is a copy of \(V_S\) under
\(\pi_S(g)v_S\mapsto\omega(g)u\). In particular \(p_SP\) belongs
to the full source discrete-series isotypic component.

Let \(Q_S\) project onto this component of the oscillator Hilbert
space \(\mathcal H_\omega\).
This is a central projection in the source von Neumann algebra. On
\(Q_S\mathcal H_\omega=V_S\widehat\otimes M\), the source algebra
is \(\mathcal B(V_S)\overline\otimes1\). Howe's commutant theorem
\cite[Theorem~6.1]{HoweDuality}, restricted by this central
projection, identifies the target algebra with
\(1\overline\otimes\mathcal B(M)\). Thus \(M\) is irreducible and
admissible. Scalar twists leave these algebras unchanged.

The map \(Q_S\) intertwines both derived actions on Fock polynomials
and has dense polynomial image in \(V_S\widehat\otimes M\).
Projection onto any fixed \(K_S\times K_T\)-type preserves the
polynomials, since the compact action preserves degree. The
image fills this finite-dimensional isotypic space by density and
admissibility. Consequently \((V_S)_{K_S}\boxtimes M_{K_T}\) is a
quotient of the polynomial oscillator module. Its target factor is
the one identified by the preceding discrete-series correspondence,
using the smaller group first and reciprocity for the reversed
orientation.

On this component \(p_S=P_{v_S}\otimes 1\), where \(v_S\) spans
the source compact highest line. Since \(p_S\) commutes with the
target action, \(0\ne p_SP\) has the target compact highest weight
computed above. This lowest compact type has multiplicity one by
\cite[Theorem~8.5]{AS} on the derived group: adjoining the compact
central circle with its fixed character preserves the multiplicity.
For a definite group this is ordinary highest-weight theory.
Its highest line is consequently one-dimensional, so \(p_Tp_SP=p_SP\).

The nonzero vector \(p_SP\) is cyclic in the target
representation. Smearing its translates by smooth
compactly supported functions has dense linear span.
Project this span onto the finite sum of target compact
types of \(p_S Q\), for a polynomial \(Q\). This sum is
finite dimensional by admissibility. The projected span
is therefore the whole sum, and its projection is still
obtained by smooth compactly supported convolution, by
averaging the convolution functions over the target
compact group with the compact-type character projectors.
Thus one such function sends \(p_SP\) to \(p_SQ\).

Use the product over infinite places and linearity for
polynomials in the product Fock space. The integrability
bounds above permit evaluation after the source
projection and this compactly supported smoothing,
on the same finite datum. This proves the asserted
replacement of each real polynomial lift. The same
bounds let us evaluate the target coefficient projector
on the lift of \(P\). To justify evaluation of the oscillator
identities, let \(p_0(v)=\int |v(z)|\,dz/\pi^d\) in the
Gaussian-included Fock realization of complex dimension \(d\).
Use the complete norm \(\|v\|_2+p_0(v)\) on the intersection
of the Hilbert Fock space with \(L^1\). In the coherent integral
for \(\omega(k)v\), the normalized vacuum at displacement \(kz\)
has constant \(p_0\)-norm by translation invariance. The
determinant multiplier bound above therefore gives
\[
 p_0(\omega(k)v)\le C\|k\|^{ab'}p_0(v)
\]
at one real place, and the product bound at all places.
Translations of a modulated Gaussian depend continuously on
the displacement in \(L^1\); dominated convergence in the
coherent integral gives strong \(L^1\) continuity. Hilbert
continuity follows from unitarity and the continuous oscillator
action. The weighted coefficient moments and compact support
of the smoothing functions thus give convergence of all these
integrals in both norms. Their Hilbert equalities identify their
\(L^1\) representatives almost everywhere. For our fixed finite
test the theta functional is bounded by \(C p_0\), by the shifted
Gaussian sum in Section~\ref{sec:four-unitary-constant-terms}.
At a fixed target point the extra source height factor is
polynomial and integrable against the rapid source form.
This proves the evaluated identities by Fubini for the same
finite test. Consequently the lift \(F\) satisfies
\(R(e_T)F=F\) as an absolutely convergent pointwise
integral, with the same finite datum and quotient
Haar.

For the fixed finite datum choose a compact open subgroup \(J\)
of the target that fixes its finite Weil vector, including the
splitting-character action. Then \(F\) and its truncations
\(F_j^{\rm tr}=F\mathbf 1_{\{|F|\le j\}}\) are right \(J\)-invariant.
The quotient has finite volume, so \(F_j^{\rm tr}\in L^2\).
Put \(u_j=R(e_T)F_j^{\rm tr}\). Real convolution preserves level
\(J\). Schur orthogonality gives \(e_T*e_T=e_T\), so
\[
 R(e_T)u_j=u_j,\qquad \|u_j\|_\infty\le j\|e_T\|_1 .
\]
Section~\ref{sec:paired-lifts-projected-tests} puts each \(u_j\) in
the cuspidal space with the prescribed compact type, infinitesimal
character and central character. At level \(J\) there are finitely
many arithmetic quotient components. On each derived real group,
Harish-Chandra's finiteness theorem for the specified compact type
and infinitesimal character gives
\(\dim\operatorname{span}\{u_j:j\ge1\}<\infty\)
\cite[Theorem~1]{HarishChandraAutomorphic}.

The continuous representatives of the projected
truncations are given pointwise by convolution, since
\(e_T\in L^1\) and \(F_j^{\rm tr}\) is bounded.
Dominated convergence with the weighted estimate
above gives \(R(e_T)F_j^{\rm tr}\to F\) pointwise.
Take finitely many evaluations that are injective
on the finite-dimensional space. Convergence at
these points gives convergence of the coefficients
in a basis, so \(F\) lies in that same space.
In particular the two individual upper lifts and
the two transposed lower lifts are square-integrable.
They are rapidly decreasing by
Section~\ref{sec:paired-lifts-projected-tests}.

For fixed real elements \(s,t\) of the source and target, respectively,
the translated harmonic satisfies
\[
 p_S\omega_S(s)P=b_s p_SP,\qquad
 L_f(\omega_T(t)\omega_S(s)P)=b_s R(t)F .
\]
Indeed \(p_S\omega_S(s)P\) lies in the source line tensored with the
same target compact highest line as \(p_SP\), since both operators
commute with the target compact action. This line is one-dimensional
and \(p_SP\ne0\). For \(e_T^t(k)=e_T(t^{-1}kt)\), unimodularity gives
\(R(e_T^t)R(t)=R(t)R(e_T)\). The real translation preserves the finite
level and commutes with the left unipotent integral defining each
constant term. The two reciprocal lattice minima \(H(ht)\) and \(H(h)\)
differ by factors bounded in terms of \(t,t^{-1}\), so the translated
lift has the same rapid decay for each fixed \(t\).

Write \(e_A\) for the normalized
matrix coefficient of right translation on the real line of
\(F_1\). With the projector kernel \(e\) of this type, its
argument convention is \(e_A(g)=e(g^{-1})/\overline{e(1)}\).
Then
\[
 \int_{[A]} F_2(u)F_1(ug)\,du
      = e_A(g)\int_{[A]}F_2(u)F_1(u)\,du
       \qquad(g\in U(A)_\infty).
\]
To see the independence of this identity from multiplicity,
pair the real isotypic summands: the real right action acts on
the representation factor and trivially on the multiplicity
factor. On the two distinguished lines the bilinear pairing
is therefore the normalized representation coefficient times the
pairing on the multiplicity factors.

The change \(u=hk_2\) preserves the Haar measure of \([A]\).
Consequently, for real edge data \(Q_1,Q_2\),
\begin{align*}
 H_j(Q_1Q_2)
 &= r(Q_1,Q_2)\langle z,T_X f\rangle_{[U_2]},\\
 r(Q_1,Q_2)
 &=\int_{U(A)_\infty^2}\alpha_1(k_1)\alpha_2(k_2)
        e_A(k_2^{-1}k_1)\,dk_1\,dk_2 .
\end{align*}
Fubini here also follows directly from Cauchy--Schwarz,
unitarity of the real translations on \([A]\), and compact
support of the smoothing functions. The integrals are
bilinear, so neither smoothing function is conjugated.
Every polynomial in both blocks is a sum of pure tensors,
and the same conclusion holds with a scalar \(r(Q)\).

To approximate \(v_+\), use the marked signed Fock coordinates
\(\zeta(w)\) and Gaussian \(G(w)=e^{-|w|^2/2}\).
For each \(m\), the degree-\(m\) Taylor kernel
\[
 G(w)G(y)\sum_{k=0}^{m}
             \frac{(\overline{\zeta(y)}\cdot\zeta(w))^k}{k!}
\]
integrated against \(v_+(y)\,dy/\pi^d\) gives a polynomial
Fock vector \(v_m(w)\), where \(d\) is the complex dimension.
The full exponential is the Fock reproducing kernel, by
the Gaussian integral for orthogonal monomials.
The absolute value of each partial kernel and of its limit
is at most \(e^{-(|w|-|y|)^2/2}\).

For every \(N\) there is
a constant \(C_{d,N}\) such that
\[
 \int_{\mathbb C^d}(1+|w|)^N e^{-(|w|-|y|)^2/2}\,dw
 \le C_{d,N}(1+|y|)^{N+2d-1}.
\]
Indeed, use polar coordinates and bound the polynomial in
the radial variable \(r\) by a constant times
\((1+|y|)^{N+2d-1}(1+|r-|y||)^{N+2d-1}\).
For \(d=0\) the Fock space consists of constants.
Thus dominated convergence in \((y,w)\) proves
\(p_N(v_m-v_+)\to 0\) for every \(N\), using the finite
moments of \(v_+\). Set
\(B_j=\langle z,T_X f\rangle_{[U_2]}\).

If some \(B_{j_0}\ne0\), the identities for polynomials give
\[
 H_j(Q)B_{j_0}=H_{j_0}(Q)B_j .
\]
Continuity for each \(j\) gives the same formula at \(v_+\);
put \(\kappa=H_{j_0}(v_+)/B_{j_0}\in\mathbf C\). If all the \(B_j\)
vanish, all the \(H_j(v_+)\) vanish, and we may take
\(\kappa=0\). In both cases
\[
       H_j(v_+)=\kappa\langle z,T_X f\rangle_{[U_2]}
       \qquad\text{for every }j.
\]
This gives one \(\kappa\) for the entire family.

Integrate \eqref{eq:marked-square-paired-period} at
\(g=g_1\oplus g_2\) against
\(f_1(g_1)f_2(g_2)\nu_0(\det g_2)\).
Expanding the two finite point arrays and applying the preceding
identities yields
\[
  \kappa\sum_X\Phi(X)\langle z,T_X f\rangle_{[U_2]}
  =c_\xi\sum_Y\Psi(Y)\langle z,T'_Y f\rangle_{[U_2]} .
\]
The target pairing is nondegenerate. Thus the two composites
on the original four Hermitian spaces satisfy the matched operator identity
\[
          \sum_Y\Psi(Y)T'_Y
       =\frac{\kappa}{c_\xi}\sum_X\Phi(X)T_X .
\]
This argument permits \(\kappa=0\). Its needed nonvanishing
for the forward triangle follows from injective first returns
and the weighted chain argument.

\subsubsection{Application to the marked unitary groups}
\label{sec:four-unitary-marked-application}

\sectionopening{In this subsection, we apply the two pairings of Section~\ref{sec:four-unitary-real-projections} with the original levels and measures.}

For the forward square the nodes \(U_1,U_2,A,A'\) are
\[
 (i,n+1),\qquad(i+1,n+1),\qquad(i,n+2),\qquad(i+1,n),
\]
respectively. For grid parameter \(z_0\in\{0,1\}\), the rank in
column \(j\) is \(d_j=r+z_0+j(t_0-z_0)\). Hence
\(\dim W=2d_{n+1}=d_n+d_{n+2}\) and the exchange
defect is \(t=t_0-z_0\).
The signs of the added blocks are positive. On a fixed
base coordinate with excess \(a\), the sign in column \(j\)
at offset \(i\) is
\[
            (-1)^{i+a+\min((a-i)_+,j)} .
\]
Moving \((i,n+1)\) to \((i,n+2)\) and \((i+1,n+1)\)
to \((i+1,n)\) flips both signs exactly when \(a-i\ge n+2\).
In that case the two old signs are opposite. Thus the number
of negative signs agrees between the two diagonals, as the
period comparison requires. That number is at most
\(2(r+z_0)<d_{n+1}\), using \(t_0\ge r+6\).
The inverse quotient character in the comparison has weight
\((n+1)\) times the original gap at each real place. The
inequality \(d_{n+1}\le(n+1)\Delta\) gives
\(\dim W\le 2(n+1)\Delta+2q\), with \(q\) the number
of negative signs in \(W\).

For the reversed square in the \(z_0=0\) triangle,
the source and target are \((i+1,n)\) and \((i,n+2)\).
The upper and lower middle nodes in the ordered comparison
are then \((i+1,n+1)\) and \((i,n+1)\). Their ranks are
equal, so \(t=0\) in the measured period comparison. Interchanging
the two diagonals keeps their common negative index \(q\) and
their common total rank \(2d_{n+1}\). The inverse quotient
character still has weight \((n+1)\Delta\); hence
\[
  2q+2\le 2d_{n+1}\le 2(n+1)\Delta+2q .
\]
Apply the same paired calculation with the two reversed Fourier
edge data, in their chosen order of the covectors. The modulus of the
period scalar is constant on this family.

To identify the adjoint consequence, let \(A_0,A_1\) be
the two reversed lifts with the Fourier data of the original
test and its extended test, \(B_0,B_1\) the corresponding
transposed descents, and \(L_+,L_-\) the upper and lower
ordinary lifts. Let \(S_n,S_{n+1}\) be the two original
central reversal translations. Write the two reflection identities,
the reversed square and the central intertwining as
\begin{align*}
 \langle B_0x',y\rangle&=d_0\langle x',A_0 S_n^{-1}y\rangle,\\
 L_+ A_0&=g_0 A_1 L_-,\\
 L_-S_n^{-1}&=\eta S_{n+1}^{-1}L_-,\qquad |\eta|=1,\\
 \langle x,A_1 S_{n+1}^{-1}u\rangle&=d_1\langle B_1x,u\rangle .
\end{align*}
For \(x'=L_+^*x\), the second-linear convention gives
\(\langle x',v\rangle=\langle x,L_+v\rangle\).
It follows directly that
\[
     \langle B_0x',y\rangle
       =d_0g_0\eta d_1\langle B_1x,L_-y\rangle .
\]
In particular none of the four scalars is conjugated in this
passage. The finite products of field sizes in the moduli of
\(d_0,d_1\) belong to the two reflection identities. The
reversed square itself contributes the modulus of its real
constant divided by the modulus of its equal-rank period scalar.

\section{Real restrictions and self-dual Fourier tests}
\label{sec:local-period-transforms}

\sectionopening{In this section, we compute the local restrictions of the paired periods of
Section~\ref{sec:marked-square-analytic-pairing}. The real slice and the
finite self-dual transform give the normalization for the exchange in
Section~\ref{sec:normalized-period-exchange}.}

\subsection{The real restriction of the larger period}
\label{sec:marked-real-slice-period}

\sectionopening{In this subsection, the real integrals in the paired periods of
Section~\ref{sec:marked-square-analytic-pairing} involve the original
Fock vectors. We evaluate the larger and smaller real slices with
their quotient measures to determine the factor in the exchange.}

Let \(W_0=H\perp W\) have rank \(2j\), let \(B_0=U^-\)
have rank \(b\), and let \(X=H^b\perp W_0\). Use the original
two isotropic bases of \(X\) and the original mixed
Schr\"odinger--Fock models for its pairs with
\(B_0\perp W_0\) and \(B_0\). Fix the lower real Schwartz
vectors \(v\) for \((W_0,B_0)\) and \(v_1\) for
\((W_0,W_0)\). Fix the common infinity weight
\(\mu=(\mu_\tau)_\tau\). It is positive on the admissible
family, so the exponents \(2\mu_\tau\) below are nonnegative
integers. All matrices in the real formula are families at
the infinite places. Let \(J=\operatorname{diag}(J_1,J_2)\)
be the matrix of \(B_0\perp W_0\), and set \(x_0=(1;0)\).

\medskip
\noindent\emph{The two real vectors.}
Near \(x_0\), choose a smooth unitary \(k(y)\) carrying
\(\operatorname{im}x_0\) onto \(\operatorname{im}y\).
For the graph of \(T:\operatorname{im}x_0\to W_0\), the
derivative at zero of the graph chart on the action of
\[
 \exp\begin{pmatrix}0&-J_1^{-1}T^*J_2\\T&0\end{pmatrix}
\]
is \(T\mapsto T\). The real inverse function theorem produces
the section on a neighborhood. Multiplying its Lie-algebra
coordinates by a cutoff and exponentiating extends \(k\)
smoothly while keeping it unitary. Take a smooth compactly
supported nonnegative bump \(\sigma\) in a smaller neighborhood
of \(x_0\), with \(\sigma(x_0)=1\).

For \(x^\dagger=x^*J\) choose a smooth matrix function
\(\iota\) equal to inversion on a neighborhood of
\(x_0^\dagger x_0\) and of all the Gram matrices from the
support of \(\sigma\). This is obtained by multiplying
inversion by a smooth cutoff supported where the determinant
is nonzero. Set
\[
 P(x)=x\,\iota(x^\dagger x)x^\dagger x_0,\qquad
 x^\flat=k(P(x))^{-1}x.
\]
The large real vector \(\Phi\) and small real vector \(\Lambda\)
have the following slices in the initial polarization:
\begin{align}
 \Phi[x]
  &=\kappa\,\sigma(P(x))\sigma(x^\flat)
       \prod_\tau\overline{\det (x^\flat_\tau)_1}^{\,2\mu_\tau}
       \ \omega_{j-\mu}(1,k(P(x)))(v\boxtimes v_1),        \label{eq:marked-real-slice-big}\\
 \Lambda[B]
  &=\kappa\,\sigma(x_0B)
       \prod_\tau|\det B_\tau|^{2(j+\mu_\tau)}\,v .         \label{eq:marked-real-slice-small}
\end{align}
In the first formula \((x^\flat_\tau)_1\) is the first
\(b\)-block. The second-group determinant exponent in
\(\omega_{j-\mu}\) is \(j-\mu_\tau\) at each place.

These sections are Schwartz in the mixed model. In the first
formula \(x=k(P(x))x^\flat\), so the support is contained
in the compact image of the two bump supports. All
scalar factors are smooth, including at rank-deficient matrices,
since no inverse is taken outside the invertible Gram
neighborhood. On that compact support the Weil operators
form a smooth compact family on Schwartz functions.
For every derivative and Schwartz seminorm this follows
locally from the linear-change, quadratic-multiplier
and Fourier formulas for the metaplectic action.

The small section is supported on a compact set because
\(B\mapsto x_0B\) is a closed linear embedding.
The mixed-model isomorphism therefore gives Schwartz
vectors with these slices. Equivalently, in signed Fock
coordinates the condition on the real source can be stated as
finiteness of all weighted absolute moments. To see that
this condition gives the Schwartz estimates, use the
coherent-state reproducing integral. The modulus of its
kernel in real coordinates \(x,y\) is
\(e^{-|x-y|^2/2}\), and differentiation contributes a
polynomial in \(x,y\). For any prescribed weighted
derivative, bound the resulting Gaussian times the
weight by a fixed polynomial in \(|y|\), uniformly in
\(x\), and use finiteness of the corresponding moment.

In the opposite source polarization the zero slice is the
integral of the slices in the initial polarization, with
the Fourier measure of the chosen bases. To compute its
normalization for \(\Lambda\), write
\(t_\Lambda(B)=\sigma(x_0B)\prod_\tau|\det B_\tau|^{2(j+\mu_\tau)}\).
Choose \(\kappa\) so that the real integral of \(\kappa t_\Lambda\)
is the real integral of the scalar vacuum slice. The integral
of \(t_\Lambda\) is positive since it is continuous, nonnegative,
and equal to one at the identity.

The Gaussian vacuum integral is nonzero. With any finite
complementary test, the adelic opposite zero slice factors
into this real integral and the same finite slice integral
as for the vacuum. The marked linear change of slice variables
carries the self-dual Haar to the same positive multiple of the
product real and finite Haar in these two evaluations.
Equality of the real integrals therefore gives equality for
every finite test. The vacuum has the normalized opposite
zero slice equal to the smaller
vacuum. Consequently the opposite zero slice of \(\Lambda\)
is \(v\). This normalization uses the actual mixed model and
places no condition on the finite data later used in the period.

\medskip
\noindent\emph{A single translate for every test.}
Fix a real point \(h\in U(B_0\perp W_0)_\infty\) and put
\(x_h=h^{-1}x_0\), \(y=P(x_h)\), and \(\rho(h)=\sigma(y)\).
Here \(P\) uses the true inverse, since the Gram matrix of
\(x_h\) equals that of \(x_0\). The function \(\rho\) is
nonnegative and equals one at the identity. It depends
only on the plane \(\operatorname{im}(h^{-1}x_0)\).

If \(\rho(h)\ne0\), \(y\) is a basis spanning the plane
of \(x_h\). Since \(k(y)x_0\) and \(x_h\) have the same
Gram matrix and span, there is \(u_1\in U(B_0)_\infty\)
such that \(k(y)x_0u_1=x_h\). The isometry \(hk(y)\)
preserves the first summand and its orthogonal complement.
Write
\[
 hk(y)=\operatorname{diag}(u_1^{-1},u_2),
 \qquad p=\operatorname{diag}(u_1,u_2^{-1}).
\]
Regard \(p\) as an adelic point with finite component \(1\).
For every invertible \(B\) in the chosen adelic basis,
the relevant real basis is
\[
 x=(ph)^{-1}x_0B=x_hu_1^{-1}B,\qquad
 k(y)^{-1}x=x_0B,\qquad phk(y)=1 .
\]
If \(\sigma(x_0B)\ne0\), the Gram matrix of \(x\) is that of
\(x_0B\) and the inversion in \(P(x)\) is genuine.

The
orthogonal projection is independent of the choice of basis
of the same plane, so \(P(x)=y\).
If \(\sigma(x_0B)=0\), a nonzero value in
\eqref{eq:marked-real-slice-big} would force
\(k(P(x))^{-1}x\) to lie in the bump. Its Gram matrix is
the Gram matrix of \(x\), so again the projection is genuine
and \(P(x)=y\). This makes the second bump
\(\sigma(x_0B)=0\), a contradiction.
If \(\rho(h)=0\), choose \(p=1\). The same argument
shows that the large slice at \((ph)^{-1}x_0B\) vanishes,
since otherwise the first bump would equal \(\rho(h)\).
\begin{lemma}[Real slice at a common translate]\label{lem:common-real-slice}
For each \(h\in U(B_0\perp W_0)_\infty\), there is
\(p=p(h)\in(U(B_0)\times U(W_0))_\infty\), with finite component \(1\),
such that for every invertible \(B\) in the chosen adelic basis,
\begin{equation}
 \omega_{j-\mu}(1,ph)\Phi[(ph)^{-1}x_0B]
    =\rho(h)\kappa\,\sigma(x_0B)
       \prod_\tau\overline{\det B_\tau}^{2\mu_\tau}
       \ (v\boxtimes v_1).                                  \label{eq:marked-real-slice-cancel}
\end{equation}
\end{lemma}
\medskip
\noindent\emph{The marked product and denominator.}
Let \(\nu\) be an admissible split tame character of weight
\(\mu\), with finite residue character \(\chi\). Let \(S\) be its
nonempty tame support on the chosen split side, so that
\(\chi_w\ne1\) for every \(w\in S\), and put
\(\gamma_0=\nu^{-1}\upsilon^j\). For \((W_0,W_0)\) at the
finite places use the original determinant datum
\(\phi_\chi=\mathbf1_{\mathrm{GL}_{2j}(O_S)}
\chi^{-1}(\det)\) at \(S\), with the original vacuum off
the support. Let \(F\) be any finite Schwartz vector
for \((W_0,B_0)\). The real vectors are evaluated against
the theta distribution on the finite vector
\(F\boxtimes\phi_\chi\) and its small member \(F\),
respectively. In the large functional the Heisenberg
translate is \((c,0)\), the group point is
\((g,y_0\oplus l)\), and the splitting characters are
\((\gamma_0,\gamma_0\beta_0)\).

On the small functional
these data read \(c,(g,y_0)\) and \((\gamma_0,\beta_0)\),
for any remaining splitting character \(\beta_0\).
The block product of the rational lattice sums, together
with the direct-sum Heisenberg action, factors the theta
functional of \(v\boxtimes v_1\) into that small functional
times the equal-rank kernel of \(v_1,\phi_\chi\) at \((g,l)\)
with characters \((\gamma_0,\gamma_0)\).
This formula is for the original coordinates.
The second Heisenberg move is zero and the determinant
twist is the product of the twists of the two blocks.

The equal-rank kernel has absolutely convergent period
on \([W_0]\) by the primitive support of \(\phi_\chi\)
and the marked target-bounded theta estimate. Its period
is independent of \(g\), as follows. For a source element
\(s\) supported at the chosen split places, simultaneously
translate the target by \(s\). The split Weil action on the
square finite matrix reads
\(\phi(X)\mapsto\phi(s^{-1}Xs)\) with scalar one, since
the two ranks and characters are equal.

Set \(\lambda(a)=\nu^{\rm bc}(a)|a|^j\) on the split
local factors. If \(I_g(\phi)\) is the integrated kernel,
the split target action and right invariance give
\[
 I_g\bigl(\phi(l^{-1}\,\cdot)\bigr)=\lambda(\det l) I_g(\phi).
\]
Thus \(I_g\) on compactly supported locally constant
functions on the invertible matrices depends through
\(\int\lambda(\det X)\phi(X)\,d^\times X\).
Indeed, choose a common compact open subgroup \(K\)
on whose right cosets the tests are constant and on which
\(\lambda\circ\det=1\).

The equality on each coset
\(lK\) follows from the target-action formula, giving
the assertion by finite linearity. This weighted integral
is invariant under conjugation by \(s\). The determinant
period is therefore right invariant at the chosen split
places, and off them it is invariant under the original
standard compact level away from both selected split halves.

Strong approximation \cite[Theorem~7.12]{PlatonovRapinchuk}, applied to
\(\operatorname{SU}(W_0)\) now gives invariance under left
translation by \(\operatorname{SU}(W_0)(\mathbb A_{E^+})\).
Since \(W_0\) contains the hyperbolic plane \(H\), we have
\(2j\ge2\). Its special unitary group is simply connected and
absolutely almost simple. At each of the selected split places it is
\(\operatorname{SL}_{2j}\), which is noncompact.
Explicitly, for \(s'\in\operatorname{SU}(W_0)(\mathbb A_{E^+})\),
approximate \(s'\) outside the selected places by a rational
point \(s_0\) so that \(g^{-1}s_0^{-1}s'g\) lies in the
original level at the other finite places and tends to
the identity at infinity. At the selected places the full
right factor is allowed. Automorphy and continuity give
the claimed left invariance.

The period therefore equals its normalized radical mean
on the one-plane parabolic of \(W_0\).
For this equal-rank datum the marked one-plane unfolding
has lower source and target ranks equal, with empty deleted
block. At its source Levi point \((a_0,g_0)\), the
unfolded integrand uses the idele variable \(a\) solely in
the combination \(aa_0\): the source and target Levi
powers combine to \(|aa_0|^{h+1}\), multiplied by the
mixed slice factor \(|aa_0|^{-h/2}\) in lower rank \(h\).

The character and the slice variable are likewise read at
\(aa_0\). Right translation in the absolutely convergent
idele-class integral proves that the mean is independent
of \(a_0\). Hence the period at \(\operatorname{levi}(a_0,1)\)
equals its value \(I_0\) at \(1\). The determinant of the
Levi point is \(a_0/\bar a_0\). Local Hilbert 90, with unit
representatives away from finitely many places, gives every
norm-one idele this way. As two points of equal
determinant differ by the special unitary group, the
equal-rank period is the constant \(I_0\).
This uses the equal-rank one-plane unfolding on the same
finite determinant datum.

Finally let \(z_B\) be the idele with component \(\det B_\tau\)
at infinity and \(1\) at every finite place. With the
normalized complex absolute value,
\[
 |z_B|^j=\prod_\tau|\det B_\tau|^{2j},\qquad
 \nu^{\rm bc}(z_B)
       =\prod_\tau(\det B_\tau/|\det B_\tau|)^{2\mu_\tau}.
\]
Consequently
\[
 \prod_\tau\overline{\det B_\tau}^{2\mu_\tau}
     =\frac{\prod_\tau|\det B_\tau|^{2(j+\mu_\tau)}}
                 {\nu^{\rm bc}(z_B)|z_B|^j}.
\]
Use \eqref{eq:marked-real-slice-small} and
\eqref{eq:marked-real-slice-cancel}, and integrate the
equal-rank factor over its original \([W_0]\)-measure.
The result is the small functional of \(\Lambda[B]\)
multiplied by
\[
              \frac{\rho(h)I_0}{\nu^{\rm bc}(z_B)|z_B|^j}.
\]
This holds simultaneously for every \(B,\beta_0,F,c,g,y_0\),
with the fixed choice of \(p(h)\). The real vectors, bump,
normalizing constant \(\kappa\), and correction \(p(h)\)
are chosen before the character and modulus.

\subsection{Extension of the self-dual Fourier tests}
\label{sec:marked-primitive-fourier-transfer}

\sectionopening{In this subsection, to pass from the real computation of
Section~\ref{sec:marked-real-slice-period} to an adelic identity, the
finite data must match under self-dual Fourier transform. We establish
the required Fourier identity on the full-rank locus and then extend
the period formula.}

Let \(D\) be the \(b\)-plane basis of the large source
\(X\), and \(A\) the additional marked plane inside its
complement. The \(D\)-basis embeds from the complement of
\(A\). All conjugate-transpose and Fourier coordinates
are those of these bases. Let \(S\) be the nonempty set
of selected split places of \(E\), and let \(P\) be the
finite places outside \(S\cup\bar S\). Use the marked
compact level at \(P\) and normalized probability measure
for all unipotent rational quotient averages.

In this subsection write \(N=\dim X=2b+2j\) and
\(a=\dim(B_0\perp W_0)=b+2j\), so \(N=a+b\).
In the ordered hyperbolic basis \((K_D,I_D,L_D)\), the coordinate
covector \(s=L_D^\vee\) is the Hermitian pairing with \(K_D\).
In particular \(sK_D=0\) and \(sL_D=I_b\). At \(S\) put
\[
 \Psi_0(Y)=\chi^{-1}(\det(sY))
       \quad(Y\text{ integral},\ \det(sY)\text{ a unit}),
\]
with zero value elsewhere.

\smallskip\noindent\emph{The common-section space and the equivariant difference.}
Let \(F_S=\prod_{w\in S}E_w\), let \(O_S\) be its integral
subring and put \(\lambda(u)=\nu^{\rm bc}(u)|u|^{N/2}\) on
\(F_S^\times\). For a full-column-rank matrix \(Y\), define a
section as follows. In each rank write
\(G=\mathrm{GL}(F_S)\) and \(K=\mathrm{GL}(O_S)\).
Choose a fixed set of representatives simultaneously for
\(G/K\) and \(K\backslash G\). Indeed each compact double
coset has equally many left and right cosets by unimodularity,
with each coset of measure one when \(K\) has measure one.

Each left and right coset in \(KgK\) meet, since
\(k_1gk_2\in k_1gK\cap Kgk_2\).
Pair the two finite sets and select an element in each
intersection. Define
\[
         S_Y(\Psi)=\sum_r \lambda(\det r)\Psi(Yr).
\]
On \(X^{\mathsf t}\) use the same construction with
\(\mathrm{GL}_a\). This defines
\[
          S_X^{\mathrm{cov}}(\Phi)=
                 \sum_r\lambda(\det r)\Phi(r^{\mathsf t}X).
\]
Use Schwartz--Bruhat functions compactly supported in the full-rank
locus. For fixed full-rank \(Y\), the map \(r\mapsto Yr\) identifies
\(\mathrm{GL}_b(F_S)\) with a closed subset of that locus, cut out
by the condition that every column belongs to \(\operatorname{im}Y\).
The preimage of the support is therefore compact.
The preimage meets only finitely many right \(K\)-cosets, so the
section sum is finite. The covector section has the same property
by transposition. In the column space \(W\subset E_w^N\) of a
full-rank matrix, the intersection \(W\cap O_w^N\) is
a saturated lattice. Its basis gives the integral
reference for comparing the fractional lattice generated
by the matrix columns.

Indeed, set \(L(Y)=\{v\in F_S^b:Yv\in O_S^N\}\). If \(A Y=1\),
then for \(Y'\) sufficiently close to \(Y\) the matrix
\(u=1+(Y'-Y)A\) belongs to \(\mathrm{GL}_N(O_S)\) and \(uY=Y'\).
Thus \(L(Y')=L(Y)\). Writing \(Y=Y_0t\) with \(Y_0\) primitive gives
\(L(Y)=t^{-1}O_S^b\), which determines the coset \(Kt\).
Only finitely many such cosets occur on a compact support.
Transposition gives the covector statement.
The integral determinant covariance is
\(\Psi(Yu)=\lambda(\det u)^{-1}\Psi(Y)\) for
\(u\in \mathrm{GL}_b(O_S)\), and
\(\Phi(vX)=\lambda(\det v)^{-1}\Phi(X)\) for
\(v\in \mathrm{GL}_a(O_S)\). Integral matched functions
have these covariances by changing the complementary
block of an integral completion. Both are preserved by
all split source translations. With them each weighted
summand is independent of the choice within its right
coset \(rK\).

For \(k\in\mathrm{GL}_N(F_S)\), take \(Y\) to be its first
\(b\) columns and \(X\) the last \(a\) covectors of \(k^{-1}\).
Take pairs of Schwartz--Bruhat functions on the full-rank
loci with those integral covariances and satisfying
\[
                S_X^{\rm cov}(\Phi)=\lambda(\det k)S_Y(\Psi)
                \quad\text{for every }k.
\]
For an integral matched pair, choose bases \(a_0X,Yb_0\) of
the saturated covector and column modules. The corresponding covector
and column sections each have only one potentially nonzero
term, up to the integral change of bases. Its weight cancels
the determinant covariance on the integral group. Put
\(Y_0=Yb_0\) and \(X_0=a_0X\). Since \(Y_0\) spans the saturated
lattice in \(\ker X\), its integral image equals \(\ker X_0\).
Choose an integral matrix \(B_0\) with \(X_0B_0=I_a\).
Then \(k_0=[Y_0\ B_0]\) is unimodular and the last \(a\) covectors of its
inverse are \(X_0\). The block upper triangular matrix \(k^{-1}k_0\)
has diagonal blocks \(b_0,a_0^{-1}\), so
\(\det k_0=\det k\det b_0/\det a_0\). The integral matching law at
\(k_0\) proves the section identity. All bases here can be chosen
separately at the places of \(S\). The section space is stable under
\[
 (\Phi,\Psi)\longmapsto
 \bigl(\lambda(\det g)\Phi(\,\cdot\, g),
                    \Psi(g^{-1}\,\cdot\,)\bigr).
\]
In fact its identity at \(k\) is the old one at \(g^{-1}k\),
multiplied by \(\lambda(\det g)\).

\subsubsection{Factorization through the Fourier test}
\label{sec:selfdual-fourier-factorization}

\sectionopening{In this subsection, we use the real restriction of Lemma~\ref{lem:common-real-slice} to compare the large period and its Fourier test.}

The large period \(\mathcal L(\Phi)\) factors linearly through
\(\Psi\) on this space. To prove this, split the compact
support of \(\Phi\) into the finitely many clopen coset pieces
\(\Phi_r\) for which \(X^{\mathsf t}r^{-1}\) is primitive
integral. If \(X^{\mathsf t}=Y_0t\) for a primitive basis
\(Y_0\), this is exactly \(t r^{-1}\in K\). Thus the
partition uses the left-coset property of the common
representatives. At a primitive covector \(X\), the term
\(\Phi_r(r^{\mathsf t}X)\) equals \(\Phi(r^{\mathsf t}X)\),
and the same representatives enumerate the right cosets
in the section sum.

Translate each piece to primitive integral covectors,
with datum \(\Phi_r(r^{\mathsf t}X)\). By changing the target
variable at the selected split places and using the determinant
multiplier of the Weil action,
\[
 \mathcal L(\Phi_r)
        =\lambda(\det r)\mathcal L\bigl(\Phi_r(r^{\mathsf t}\,\cdot\,)\bigr).
\]
Consequently \(\mathcal L(\Phi)\) is the large period of the
function \(S_X^{\rm cov}(\Phi)\) on primitive integral covectors,
extended by zero. At each such \(X\), choose an integral
completion \(k_X\) with that last block.

The section
identity reads this function directly from \(\Psi\) as
\(\lambda(\det k_X)S_{Y(k_X)}(\Psi)\). Thus it depends
linearly on \(\Psi\). All changes of target variable are
justified by the full-rank target convergence, and they use
its original Haar measure. Fix \(\nu\) and use the scalar
\(c_{\mathrm{top},\nu}\) of the self-dual coefficient calculation
\eqref{eq:period-open-orbit-scalar}. If \(\mathcal L_{\rm sm}(\Psi)\)
is the small period on the original column datum, set
\[
 \mathcal D(\Psi)=\mathcal L(\Phi)-c_{\mathrm{top},\nu}
                                   \mathcal L_{\rm sm}(\Psi).
\]
The factorization above makes this independent of the covector
partner \(\Phi\). It is linear in \(\Psi\) on the image of the
section space, including when \(c_{\mathrm{top},\nu}=0\).

Let \(d\) be the finite idele equal to \(\det g_S\) at \(S\) and
one elsewhere. On the large side translate the covectors by
\(X\mapsto Xg_S^{-1}\), with section multiplier \(\lambda(d)^{-1}\).
Since \(a+b=N\), the resulting scalar is
\[
 \bigl((\nu^{\rm bc})^{-1}\upsilon_E^b\bigr)(d)^{-1}
       |d|^{a/2}\lambda(d)^{-1}
       =\bigl(\upsilon_E(d)|d|^{1/2}\bigr)^{-b}.
\]
On the small side the transposed columns at the conjugate places
read the determinant \(\bar d^{-1}\). Their rank-\(b\) character
is \(\upsilon_E^b\); hence their scalar is
\[
 \upsilon_E(\bar d^{-1})^{-b}|\bar d^{-1}|^{b/2}
       =\bigl(\upsilon_E(d)|d|^{1/2}\bigr)^{-b},
\]
since \(\upsilon_E(d\bar d)=1\). The identity holds with
the original quotient measures in \(\mathcal L\) and \(\mathcal L_{\rm sm}\).

The self-dual tests first force only those central coefficients
of \(f=\mathcal D(\Psi_0)\) whose index is primitive at the
selected split places to vanish. The finite Fourier combination
\(B\) will then satisfy \(\mathcal D B=0\), and the translates
of its dilate span the locally constant matched column data.
For rank \(b=0\) there is one column datum up to scalar and
one central coefficient with empty determinant equal to one.
The self-dual test already gives its vanishing on the full
parabolic, which in this case is the whole group. The line
shifts and the Gauss sum are unnecessary in that case.

In these coordinates the covariance is
\[
 \mathcal D(\Psi\circ g_S)(xg_S)
   =(\upsilon_E(\det g_S)|\det g_S|^{1/2})^{-b}
                 \mathcal D(\Psi)(x).
\]
Its values are continuous and automorphic with the marked compact
level at \(P\), by the absolute summability in the calculation
of the self-dual coefficients.

\medskip
\noindent\emph{Interchange of the two line averages.}
For \(T\in M_b(E)\), write \(n_D(M)=1+K_D(M-M^*)s\). In the
original bases the central coefficient is
\[
 F_T(g)=\int_{M_b(E)\backslash M_b(\mathbb A_E)}
       \psi_E(\operatorname{tr}(TM))\,f(n_D(M)g)\,dM,
 \qquad \int dM=1.
\]
Translation of \(M\) gives
\(F_T(n_D(Z)g)=\psi_E(-\operatorname{tr}(TZ))F_T(g)\).
Since every Hermitian \(Z\) acts trivially, a nonzero coefficient
requires \(T^*=-T\), by nondegeneracy of the trace pairing.
Let \(n_+(a)\) and \(n_-(b')\) be the shifts using the
two opposite isotropic lines of \(A\), where \(a,b'\)
are covectors of length \(b\). Define
\[
 \phi_g^+(a)=\int_{E^b\backslash\mathbb A_E^b}
                 F_T(n_-(b')n_+(a)g)\,db',
\]
and use the opposite order for \(\phi_g^-\).
Multiplication of the two unipotent block matrices gives
\[
 n_+(a)n_-(b')=n_D(-a^*b')\,n_-(b')n_+(a).
\]
To move \(n_+(a)\) to the left in the opposite mean, use this identity
in reverse order. The intervening \(n_D(a^*b')\) contributes
\(\psi_E(-\operatorname{tr}(Ta^*b'))\). Hence
\[
 \phi^+_{n_+(a)g}(u)=\phi_g^+(u+a),\qquad
 \phi^-_{n_+(a)g}(b')
       =\psi(-\operatorname{tr}(T a^*b'))\phi^-_g(b').
\]
For a rational covector \(a_0\), move \(n_+(a_0)\) across the
opposite shift and use rational automorphy. The value
\(\phi_g^+(a+a_0)\) is then the Fourier coefficient at
\(-Ta_0^*\) of \(b'\mapsto F_T(n_-(b')n_+(a)g)\), with
the displayed Fourier sign. If \(\det T\ne0\), these are
all the characters of the covector quotient. Therefore
\(\phi_g^+\) determines these translated coefficients
by Fourier uniqueness on the compact covector quotient.
The same proof with the two lines exchanged shows that
\(\phi_g^+\) and \(\phi_g^-\) determine one another,
compatibly with scalar multiplication.

\medskip
\noindent\emph{Shears on the actual standard datum.}
At a point fixing the \(D\)-basis away from \(P\), the
partial mean at a shifted point, as a linear evaluation
on the equivariant data, is invariant under
\[
                  Y\longmapsto Y+u w sY
                  \qquad(w\in M_{1,b}(E_S)),
\]
where \(u\) is the moved extra-line vector at \(S\).
Indeed these are the split components of the opposite
root shifts used in the mean. They have determinant
one in the split covariance, and right translation
of the covector quotient preserves its Haar measure.
The covector here is still \(s\): it is the adjoint covector of
the fixed basis, and the added extra-line vector is
orthogonal to it. Consequently \(su=0\).
For a general allowed rank-one split shear the change
in the local datum is \(Y\mapsto Y+u rY\), with \(ru=0\).
The other split half has the conjugate unitary coordinates.

Such a shear also fixes the value of this linear evaluation
on \(\Psi_0\). Average the two functions over the restricted
maps \(Y\mapsto Y+u r t sY\) with \(t\) in the compact
additive group \(M_{\dim X,b}(O_S)\). If for some covector
\(\rho\) the point \(Y+u\rho\) lies in \(\operatorname{supp}
\Psi_0\), then \(sY\) is integral invertible and
\(t_0=(Y+u\rho)(sY)^{-1}\) is integral. Since \(ru=su=0\),
\[
 Y+urY+urtsY=Y+ur(t+t_0)sY .
\]
Translation by \(t_0\) preserves Haar on the compact group,
so the two averages agree. If no such \(\rho\) exists the
averages vanish. The averages are finite linear combinations
of translates because the datum is smooth for the compact
group. The restricted invariance therefore proves the needed
invariance under the full split shear with the exact datum.

For either extra line this gives partial-mean invariance under
the adelic line radical, between the points under consideration.
First, its centre fixes the partial mean for rational parameters
by automorphy and for parameters supported on the selected split
half by the shear argument. The centre is an additive vector group over \(F_0=E^+\).
At a selected split place the coordinate on the chosen half
determines the full local central parameter. Additive strong
approximation away from these places shows that the sum of the
rational parameters and the parameters supported there is dense
in the full adelic centre. Continuity gives invariance under that centre.
Averaging over this centre now writes the partial mean as the
coefficient of the combined isotropic basis with index
\(\operatorname{diag}(0,T)\).

The mixed blocks of its centre
give the opposite line shift already integrated in the mean.
A rational parameter in the line radical acts on the combined
basis by an upper block unipotent and preserves this bordered
index by congruence. The parameters supported on the selected
split half fix the same coefficient by the preceding calculation.
Additive strong approximation in the remaining radical
coordinates, with commutator errors in its centre, gives the
stated invariance by continuity.

\medskip
\subsubsection{Integral extension of the Fourier test}
\label{sec:selfdual-fourier-integral-extension}

\sectionopening{In this subsection, we extend the test of Section~\ref{sec:selfdual-fourier-factorization} in the local self-dual coordinates.}

Suppose \(F_T(g)\ne0\) at a point fixing the \(D\)-basis
away from \(P\), with \(\det T\ne0\). The line interchange
gives a nonzero shifted mean. At the places in \(P\), act
on the right by the marked integral group so that the
action on the combined isotropic basis is upper block
triangular for the flag given by the extra line and the
\(D\)-plane. This is the integral flag decomposition:
intersect the two isotropic spaces of the transported flag
with the standard lattice, take primitive bases in succession,
and complete to an integral Witt basis.

The orthogonal
complement at each step is unimodular. By
Section~\ref{sec:splitting-level-characters}, every nonsplit
finite place of \(E/E^+\) is unramified. For a primitive isotropic
column \(e\) choose an integral dual column \(v\) with
\(h(e,v)=1\). Take \(z\) integral with
\(z+\bar z=h(v,v)\); then \(v-ze\) is isotropic and still dual
to \(e\). Such \(z\) exists also above \(2\), since the residue
trace is surjective and a lift of a residue element of trace one
has unit trace. At a split place one extends a basis and its dual. The compact action is trivial at the
other places. The complementary factor of the upper-triangular
action is in the extra-line radical, which may be discarded
by the invariance just proved. This leaves a point which at
\(P\) agrees with a block action on the chosen bases with
scalars \(t,t'\) on the two lines and matrix \(\gamma\) on
the \(D\)-basis, where \((t')^*t=1\). Call it a straight
point. It still fixes the \(D\)-basis off \(P\).

Put \(\delta=j_{\rm W}\alpha_0\bar\alpha_0\), the additive scale, and set \(C=\delta^{-1}\gamma^*T\gamma\) at
\(P\). At every straight point where the shifted mean is
nonzero, \(C\) is integral at \(P\).
Indeed some shifted value of the coefficient is nonzero at a
point with the same \(D\)-basis action. The compact level
allows all integral central translations at \(P\) there.
At \(w\in P\), take the integral matrix parameter
\(M=aE_{ji}\), \(a\in\mathcal O_w\), supported at that place.
The central translation has integral skew block \(M-M^*\).
Put \(T'=\gamma^*T\gamma=\delta C\). Since \((T')^*=-T'\),
\[
 \tfrac12\operatorname{Tr}_{E/F_0}\operatorname{tr}
       \bigl(T'(M-M^*)\bigr)
   =\operatorname{Tr}_{E/F_0}\operatorname{tr}(T'M).
\]
If \(gK_D=K_D\gamma\) on \(P\), then
\(g n_D(M)g^{-1}=n_D(\gamma M\gamma^*)\) for \(M\) supported there.
The level fixes the right translate, whereas central translation
on the left gives
\[
 F_T(g n_D(M))=\psi_{E,w}(-\delta_w aC_{ij,w})F_T(g).
\]
Here \(\operatorname{tr}(MC)=aC_{ij,w}\) at \(w\) and
\(\psi_{{\rm sd},w}(u)=\psi_{E,w}(\delta_w u)\).
The element used for this test is integral also above \(2\). The multiplier fixes the nonzero coefficient. Since the annihilator of
\(\mathcal O_w\) is \(\mathcal O_w\), every entry of \(C\) is
integral, also at places above two. Choose a straight point with
nonzero shifted mean minimizing the positive integer
\[
                 I(C)=\prod_{w\in P}q_w^{v_w(\det C)}.
\]
This is the lattice index in the dual, with the conventional
choice of counting both conjugate components if present.
The same minimum applies with the two lines exchanged by
the line interchange above.

For a covector \(a\) with \(\phi_g^+(a)\ne0\), one has
\begin{equation}
              \gamma^{-1}a^*t\in O_P^b.                    \label{eq:primitive-transfer-lattice-plus}
\end{equation}
Otherwise the shifted point has basis matrix with lower left
block \(-a^*t\) and lower right block \(\gamma\).
Straightening again expresses this basis matrix as a block
upper-triangular matrix of lower right block \(\gamma'\)
times an integral matrix \(M\), the basis action of the
inverse right compact move. Thus
\(-a^*t=\gamma'M_{21}\) and \(\gamma=\gamma'M_{22}\).
Failure of \eqref{eq:primitive-transfer-lattice-plus} implies
that \(M_{22}\) is a nonunit at some place in \(P\).
The new Gram is integral since the new mean is nonzero,
and
\[
 C=M_{22}^*\,(\delta^{-1}(\gamma')^*T\gamma')\,M_{22}.
\]
Writing \(C'=\delta^{-1}(\gamma')^*T\gamma'\), and using
\(\bar P=P\), we obtain
\[
 I(C)=I(C')\prod_{w\in P}q_w^{2v_w(\det M_{22})}>I(C').
\]
This contradicts minimality. The opposite argument gives
\(\gamma^{-1}(b')^*t'\in O_P^b\) whenever
\(\phi_g^-(b')\ne0\).

Take any column \(x\) with \(Cx\in O_P^b\), and set
\(a=(\gamma x(t')^*)^*\) on \(P\) and zero at the
other places. On the support of \(\phi_g^-\) the
multiplier of the shift \(n_+(a)\) is one. Indeed the
scaled argument of its additive character is
\(-(\gamma^{-1}(b')^*t')^*Cx\), which is integral.
Off \(P\) the argument is zero. Thus \(a\) is a period of
\(\phi_g^+\) by the interchange. Apply
\eqref{eq:primitive-transfer-lattice-plus} to a nonzero
point of \(\phi_g^+\) and its translate by \(a\), and
subtract. Since \((t')^*t=1\), this gives \(x\in O_P^b\).
Use the columns of \(C^{-1}\) as \(x\). The minimizing
Gram is therefore unimodular at every place in \(P\).

A nonzero shifted mean gives a nonzero coefficient at a
point with this same \(D\)-basis action on \(P\) and identity
on that basis elsewhere, because both line shifts fix \(D\).
Suppose now that \(\delta^{-1}T\) is primitive at \(S\).
Both \(T\) and \(\delta\) are skew under the adjoint, so
\(D_0=\delta^{-1}T\) and \(D_0^{-1}\) are Hermitian. Integrality
of each at \(w\in S\) gives integrality at \(\bar w\) by conjugate
transposition. Write \(T=j_{\rm W}\beta\) and let
\(q=\alpha_0 q_0\) be the Levi matrix of the coefficient point.
It acts by \(\gamma\) at \(P\) and by the identity at the selected
split pairs. Consequently
\[
 Q=(q_0^*\beta q_0)_f=(\delta^{-1}q^*Tq)_f,\qquad
 Q|_P=C,\qquad Q|_{S\cup\bar S}=D_0|_{S\cup\bar S}.
\]
Thus \(Q\in\mathrm{GL}_b(\widehat{\mathcal O}_E)\) is Hermitian.
The split and unramified integral basis constructions in
Section~\ref{sec:marked-mixed-absolute-summability} give
\(k\in\mathrm{GL}_b(\widehat{\mathcal O}_E)\) with \(k^*Qk=I_b\). If \(\beta\) is outside the
real congruence class of the marked \(B_0=U^-\), use the
off-class vanishing in the self-dual test. For the chosen real slice
this follows from its support and the empty small orbit in
Section~\ref{sec:marked-mixed-absolute-summability}. For the
arbitrary real vectors used in Section~\ref{sec:marked-equal-rank-vanishing},
that section proves the requisite vanishing by compact averaging.

Otherwise Landherr's theorem \cite[pp.~246--247]{LandherrHermitian}
gives \(c\in\mathrm{GL}_b(E)\) with \(\beta=c^*J_{B_0}c\):
the finite forms have orthonormal bases and their real signatures
agree. Let \(m_D(c)\) be the rational Levi element acting by \(c\)
on \(K_D\). Substituting \(M=cM'c^*\) in the central integral gives
\[
 F_{j_{\rm W}J_{B_0}}(m_D(c)g)=F_T(g).
\]
Indeed \(n_D(c M'c^*)m_D(c)=m_D(c)n_D(M')\), and rational
automorphy removes \(m_D(c)\) from the integrand. The substitution
preserves rational matrices and the normalized Haar on their
additive quotient. Its local Jacobians also have product one by
the product formula for \((\det c\,\overline{\det c})^b\).
The new Levi matrix is \(\alpha_0 c q_0=\alpha_0 X_{B_0}Y\)
with \(Y=X_{B_0}^{-1}c q_0\). The original finite basis satisfies
\((X_{B_0}^*J_{B_0}X_{B_0})_f=I_b\), hence
\[
          (Y_f k)^*(Y_f k)=k^*Qk=I_b .
\]
This is the self-dual coefficient at the prescribed index and
Levi matrix, so it vanishes. The
contradiction proves that \(F_T(1,g_f)=0\) when
\(\delta^{-1}T\) is primitive at \(S\) and \(g_f\) is
trivial there and at the conjugate split places.

\medskip
\noindent\emph{Finite detection of the other coefficients.}
Use the opposite ordering \((K,L)=(L_D,K_D)\) in this calculation.
Then \(s=K^\vee=L_D^\vee\), \(K^\vee L=L^\vee K=0\), and
\(K^\vee K=L^\vee L=I_b\). Thus \(LzK^\vee\) is the original
central block \(K_D z L_D^\vee\) at the selected split places.
For \(z\in M_b(E_S)\) put
\[
           \Psi_z(Y)=\Psi_0(Y+LzK^\vee Y).
\]
At the indicated points \((1,g_f)\) the determinant-one
central shear acts on the datum by composition. Split covariance
therefore acts on the coefficient point by the inverse shear. The
central translation formula gives
\[
 \Lambda_{T,g}(\Psi_z)
   =\psi_S(\operatorname{tr}((\delta^{-1}T)_S z))
                  \Lambda_{T,g}(\Psi_0),
\]
where \(\Lambda_{T,g}\) is the central coefficient of
\(\mathcal D\) at \(g\) as a linear form of the datum. Here
\(\psi_S(u)=\prod_{w\in S}\psi_{E,w}(\delta_w u_w)\). Each
local character has conductor \(\mathcal O_w\), so
\(r\mapsto\psi_S(\varpi^{-1}\widetilde r)\) on scalar residues
is well defined and nontrivial on each field factor.
Let \(k_S\) be the product of residue fields, and let
\(\widetilde r\) be integral lifts of their matrices
with \(\widetilde1=1\). Put
\[
 B(Y)=\sum_{r\in M_b(k_S)}
          \chi^{-1}(\det r)\Psi_{\varpi^{-1}\widetilde r}(Y).
\]
The character is extended by zero on nonunits.

If \(\Lambda_{T,g}(\Psi_0)\ne0\), invariance under
integral shears forces \((\delta^{-1}T)_S\) integral.
Its reduction is singular somewhere by the primitive test
already proved. At a singular factor choose an invertible
\(u\) fixing the matrix on the right and scaling one line
in its kernel by a unit of nontrivial \(\chi\)-value.
Reindex the Gauss sum by \(r\mapsto ur\).
The additive term is unchanged and the determinant character
changes by a nontrivial scalar. Thus the sum is zero.
This also handles a singular rational \(T\), and all other
terms with \(\Lambda_{T,g}(\Psi_0)=0\) are already zero.

The skew coefficients exhaust the characters of the central
quotient in the original convention. Fourier uniqueness
gives \(\mathcal D B(g)=0\) at these points.
Their rational translates are dense by weak approximation for
the unitary group at the specified real and split finite places,
with all other finite components unrestricted.
Weak approximation here follows from its rational Cayley chart
and weak approximation for the vector space of skew matrices.
Continuity and automorphy give \(\mathcal D B=0\).

Translate by \(Y\mapsto-\varpi^{-1}Y\) on the split source.
If a summand at that point is nonzero, there is an integral
argument \(X\) of \(\Psi_0\) with
\(Y=L\widetilde r(K^\vee X)-\varpi X\).
It follows that \(Y\) is integral,
\(L^\vee Y\equiv r(K^\vee X)\pmod\varpi\),
and the value of the summand is
\(\chi^{-1}(\det(L^\vee Y))\).
Thus \(B(-\varpi^{-1}Y)\) is the opposite standard
datum times a nonnegative integer multiplicity.
That multiplicity is positive at \(Y=L-\varpi K\), where
the term \(r=1\) has argument \(K\).

Let \(\Psi\) be the locally constant column function of any integral matched pair.
Put \(P(Y)=B(-\varpi^{-1}Y)\), \(p=L^\vee\), and
\(x_0=L-\varpi K\). The kernel of \(\mathcal D\) is stable under
the split translations, so \(P\in\ker\mathcal D\).
We have \(px_0=I_b\) and \(P(x_0)>0\).
Choose \(c\ge1\) so that translation by \(\varpi^c\) times any
integral matrix preserves \(\Psi\). Such a depth exists by
local constancy and compact support. Let
\[
             d_c=x_0p+\varpi^{-c}(I-x_0p).
\]
For \(k\in\mathrm{GL}_N(O_S)\), if \(Z=d_ckY\) lies in
the support of \(P\), then \(g=pZ\in\mathrm{GL}_b(O_S)\) and
\[
 Y=k^{-1}x_0g+\varpi^c k^{-1}(Z-x_0g).
\]
Thus \(\Psi(Y)=\chi(\det g)^{-1}\Psi(k^{-1}x_0)\).
Since \(P(Z)\) is a nonnegative integer times
\(\chi(\det g)^{-1}\), it follows that
\[
        \Psi(k^{-1}x_0)P(d_ckY)=|P(d_ckY)|\Psi(Y)
\]
for every \(k,Y\), including the zero terms. The average over
\(k\) on the left is a finite linear combination of translates
of \(P\); the translates of this Schwartz--Bruhat function are
constant on cosets of an open subgroup of the compact group.
The integral of \(|P(d_ckY)|\) is constant on primitive integral
columns by transitivity under \(\mathrm{GL}_N(O_S)\).
Its value there is positive since \(d_cx_0=x_0\) and
\(|P(x_0)|>0\). The average is therefore a nonzero scalar multiple
of \(\Psi\) in \(\ker\mathcal D\). This proves the period comparison
for all the integral matched data used below.

\section{The normalized period exchange}
\label{sec:normalized-period-exchange}

\sectionopening{In this section, we compare the periods using the local factors of
Section~\ref{sec:local-period-transforms}. The real identity and its
extension to the finite tests supply the comparison used in
Section~\ref{sec:period-gluing-operator}.}

\subsection{The normalized comparison of the two periods}
\label{sec:marked-partner-period}

\sectionopening{In this subsection, we compare the paired periods of
Section~\ref{sec:marked-square-analytic-pairing} by removing
hyperbolic planes. The real factor from
Section~\ref{sec:marked-real-slice-period} and the finite Fourier
transform of Section~\ref{sec:marked-primitive-fourier-transfer} fix
the final scalar.}

Let \(W,V,U\) be the marked Hermitian spaces of ranks
\(N,a,b\), with their original standard unimodular models at the
finite places. Each space has a fixed signature at all infinite
places. Write \(q(W),q(V),q(U)\) for their respective common
negative indices. Assume that \(N=a+b\) and \(a-b=2t\) for
some \(t\in\mathbf Z\), and that
\[
 q(W)=q(V)+q(U),\qquad
 2q(W)+2\le N\le2\mu_\tau+2q(W)\quad(\tau\mid\infty).
\]
Fix the ordered splitting into \(b,a\) coordinates and a
real Fock vector \(y\) for \((U,W)\) of finite moments.
For the admissible split tame character \(\nu\), put
\[
 \gamma=\nu^{-1}\upsilon^{N/2},\qquad
 M_\nu(j)=\prod_{w\in S}q_w^{\,j^2}
                 \prod_{k=1}^{j}|L^S(k,\nu)|^2
 \quad(j\ge0),\qquad M_\nu(-j)=M_\nu(j)^{-1}.
\]
Here \(\upsilon_E\) is the fixed splitting Hecke character
and \(\upsilon\) is its restriction to the norm-one ideles.
The modulus has nonempty split support \(S\), disjoint from
\(\bar S\). Its tame character satisfies \(\chi_w\ne1\) for
each \(w\in S\). The base-change character is ramified exactly
at \(S\cup\bar S\), whose Euler factors are omitted in \(L^S\). The characters have weight
\(\mu\) at infinity, which is fixed. The Haar measures and
vacua throughout are the original ones for the marked models.

We give the assembly from the Fourier and constant-term
identities, specifying the versions needed to normalize the
comparison. For the top calculation use
\[
 W_0=H\perp W,\qquad X=H^b\perp W_0,\qquad
 V_{\mathrm{top}}=U^-\perp W_0 .
\]
The small side is \((X,U^-)\), with \(U^-\) the opposite
space. Write \(j_0=\dim W_0/2\). We use the real slice
of Section~\ref{sec:marked-real-slice-period} with \(j=j_0\).
Given the two fixed real vectors, one for the small side and
one \(z_0\) for \((W_0,W_0)\), the marked slice identity on the
original self-dual finite lattices has coefficient
\[
  \frac{\rho(h)I_{W_0,\nu}(z_0)}
                 {\nu^{\rm bc}(z_B)|z_B|^{j_0}} .
\]
Here \(B\) is the invertible small slice matrix, \(z_B\) is
\(\det B\) at infinity and \(1\) at finite places, and
\(I_{W_0,\nu}(z_0)\) is the equal-rank \([W_0]\)-period
for the finite determinant datum \(\chi^{-1}(\det)\).

The real factor and the real coordinate corrections are chosen
before \(\nu,B\) and the finite data. The self-dual Fourier
unfolding and the primitive-coefficient vanishing and spanning
on its marked test space give the identity on standard partners
with scalar
\[
 c_{\mathrm{top},\nu}
    =R_0\kappa_0\varepsilon\,\nu^{\rm bc}(d_0)
                I_{W_0,\nu}(z_0),\qquad
 \kappa_0=(v_{\mathrm{big}}/v_{\mathrm{sm}})|d_0|^{j_0}.
 \tag{1}\label{eq:period-open-orbit-scalar}
\]
The nonzero vacuum constants \(v_{\mathrm{big}},v_{\mathrm{sm}}\)
and the coordinate-change idele
\(d_0=\det(\alpha_0 X_{U^-})\) belong to the original splittings, with \(X_{U^-}\) the small adelic basis.

At \(S\) let \(B_D\) be the integral basis matrix with columns
\((L_D,K_D,I_D)\) in the prescribed order, and put \(s=L_D^\vee\).
For a matrix \(Z\) of covectors, adjoining \(s\) to \(Z\) in that
order gives a square matrix \(C_s(Z)\). In block coordinates
\[
 C_s(Z)B_D=\begin{pmatrix}I_b&0\\ ZL_D&Z(K_D,I_D)\end{pmatrix},
 \qquad \det C_s(Z)\det B_D=\det\bigl(Z(K_D,I_D)\bigr).
\]
On the integral unit support this gives
\[
 \chi^{-1}(\det C_s(Z))=\varepsilon\chi^{-1}\!\left(\det\bigl(Z(K_D,I_D)\bigr)\right),
 \qquad \varepsilon=\chi(\det B_D).
\]
Hence \(\lvert\varepsilon\rvert=1\). The column partner is
\(\chi^{-1}(\det(sY))\) on its original unit support.
The positive integral \(R_0\) is the integral of
\(\rho(h)\mathbf 1_{H_fK_f^{\rm std}}(u)\) on the quotient
by the block stabilizer. In particular the compact set in this
integral is the full fixed standard level. The exponent here
is \(j_0\) because the complement in the mixed model is \(W_0\).

\subsubsection{Absolute summability of the mixed terms}\label{sec:marked-mixed-absolute-summability}

\sectionopening{In this subsection, we justify the unfolding needed for Proposition~\ref{prop:normalized-period-exchange}.}

Write \(A=(K,I)\) for the rational basis of \(K^\perp\) in the
fixed source splitting \(D\). At a source point \(g\) in its
parabolic let \(A_g\) be its coordinates in the moved source
lattice. Write \(Y\) for a matrix in the finite Schr\"odinger model.
It is sufficient that \(YA_g\) have full rank on the dual side on the datum's
support at one selected split place. For the large standard-covector datum in the self-dual test, the support is given by a unit
minor of \(Y(K,I)\) in the finite basis. For the small
standard-column datum, read its transpose at the conjugate split
places. Its support requires the square block on \(K\) to be
invertible. The parabolic preserves \(K^\perp\), and the transported basis is obtained by an invertible change of columns on
\((K,I)\). Thus both support conditions give the stated rank
condition. The rank-zero target has one term and needs no estimate.

For a fixed source point let \(q_x\) denote the theta functional
of the mixed slice at the rational matrix \(x\). Let \(h\) be the
target point and \(H=H(h)\) its reciprocal lattice minimum cut off
below at one. There are \(A_0,M\) and \(C_g\) such that, for an
arbitrary real Schwartz vector \(u\) and the fixed finite datum
\(f_f\),
\[
 \sum_x |q_x(\omega(g,h)(u\otimes f_f))|
       \le C_g H^{A_0}p_M(u).
\]
Here \(p_M\) is a fixed finite-order Schwartz seminorm.

Indeed the
absolute sum is invariant under rational target translation,
which permutes the rational matrices \(x\). Reduce \(h\) to a point
in a fixed adelic compact set followed by a real move of norm
\(O(H)\), by the minimum-doubling reduction. In any rational
polarization of the smaller mixed block, the absolute sum of the
slice theta evaluations is bounded by the sum of the absolute
Schwartz values over the rational coordinates of both blocks.

The finite coordinates in play are in fixed compact subsets,
so these rational coordinates lie in a fixed fractional lattice.
Summing \((1+\|x\|+\|y\|)^{-M}\) for sufficiently large \(M\)
gives the claimed bound before the real move. The position and
differentiation operators transform by the real symplectic
matrix under Weil conjugation. Their finite products, Sobolev's
inequality and unitarity give the stated polynomial factor for
the real move, increasing the fixed order \(M\) if needed. The
finite translates in the compact reduction are taken from a
finite set by smoothness.

For \(H>2\) choose a nonzero rational isotropic vector \(d\)
in the moved target lattice with length at most \(2/H\).
It is obtained by taking a shortest vector, since its integral
Hermitian norm has absolute value below one at every infinity
place. Multiply the columns \(c_j\) of the fixed rational basis
of \(K^\perp\) by a single positive integer to put them in the
moved source lattice.

Their lengths are bounded in terms of
\(g\). Let \(Z\) be the rational isotropic span of the maps
\[
                         d\,c_j^*J_X .
\]
These maps have integral finite coordinates and real lengths
\(O_g(H^{-1})\) in the moved Hom space. Each kills \(K\), so
translation by its rational points fixes every \(q_x\): in the
mixed model the slice stays at \(x\), its residual translation
is rational, and its additive phase is the value at a rational
number. Therefore any finite phase-weighted sum \(L\) of the
\(q_x\)'s, with phases of modulus one, has a probability mean
\(L_0\) over \(Z(E)\backslash Z(\mathbb A_E)\). Use this mean
on the translated datum, with Weil covariance for the source
and target action.

The mean annihilates the translated datum. In the moved finite
coordinates, the covector \(d_h^*Y A_g\) is nonzero at a selected
split place whenever the datum at \(Y\) is nonzero. Indeed
\(d_h^*\) is a nonzero covector there and \(YA_g\) has a right
inverse. In the opposite split component the corresponding
Heisenberg shift multiplies the Schr\"odinger datum by the
additive character paired with this covector. For every support
point one can choose a parameter for which this character is
different from one. It is constant on a small open neighborhood.
A finite partition of the compact support into such neighborhoods,
and invariance of \(L_0\) under the corresponding shifts, show
that \(L_0\) vanishes on each piece, with any real part.

For clarity the estimate for the difference from this mean is
as follows. Choose a positive integer \(m_0\) such that all
finite Heisenberg shifts in \(m_0\widehat{\mathcal O}_E\) in
the chosen integral coordinates fix the fixed finite datum.
For each coefficient of the displayed generators, reduce
modulo \(E\) to an adele with finite part in
\(m_0\widehat{\mathcal O}_E\) and bounded real part. This uses
additive strong approximation followed by a fundamental
parallelepiped of \(m_0\mathcal O_E\).

It gives measurable
representatives of the mean for which the translated finite
part is fixed and the real shift \(s\) has length \(O_g(H^{-1})\).
Denote by \(A_h\) the average of these real Heisenberg operators.
On the fixed finite tensor factor, \(L-L_0\), after the Weil
translate, annihilates \(A_h u\) for every real \(u\), by
translation invariance of the mean. For every integer \(n\ge0\),
its value on \(u\) therefore equals its value on
\((1-A_h)^n u\).

The real translation and modulation formulas,
by integrating their first derivatives along \(ts\), give
\[
 p_j((1-A_h)u)\le C_{g,j}H^{-1}p_{j'}(u),\qquad
 p_M((1-A_h)^nu)\le C_{g,M,n}H^{-n}p_{M_n}(u).
\]
All translated real vectors here stay in a bounded set of
translation parameters, so each derivative requires only a higher
fixed Schwartz seminorm. The initial bound applies to \(L\) and
to the average \(L_0\), with constants independent of the finite
set of \(x\)'s and their phases.

Taking phases so that the finite
sum is the sum of the absolute values, then increasing the
finite set, gives
\[
       \sum_x |q_x(\omega(g,h)(u\otimes f_f))|
                 \le C_{g,n}H^{A_0-n}p_{M_n}(u).
\]
At \(H\le2\) use the first bound. In particular this is bounded
on the target quotient, which has finite volume. The marked radical quotient is compact. Over a compact
set of representatives its source points stay in the
parabolic, so the same rank proof applies.

The constants
can be taken uniformly there. The bounded representative
set has compact finite projection, so a single integer clears
the coordinates of the fixed rational basis throughout, and
its real basis coordinates are uniformly bounded. The initial
Schwartz bound is uniform on that compact set as well.
The central parameter itself only multiplies each mixed term
by a unit phase. Thus the absolute sum is integrable also
in the radical variables.

Tonelli and Fubini now justify
both the extraction of the central coefficient term by term
and the subsequent unfolding of the surviving rational orbit.
Replacing \((K,I)\) by a full rational source basis and replacing
\(q_x\) by the whole theta functional gives the same argument
for the ordinary theta integral of any compactly supported
finite datum of full rank on the dual side. In that version the initial bound
and the source lattice basis may be taken uniformly on compact
sets of source points. This gives continuity of the ordinary
period by dominated convergence. All constants in this
paragraph are for the chosen finite datum. No bound as its
level changes is required.

Here is the scalar computation on the original self-dual tests.
Put \(B_0=U^-\), let \(\beta=J_{B_0}\) be its rational Hermitian
matrix, and take the skew Fourier index \(T=j_{\rm W}\beta\).
Let the parabolic Levi matrix be
\(q=\alpha_0 X_{B_0}Y_0\), where \(Y_{0,f}k\) is unitary
for an integral finite invertible matrix \(k\).
For a rational matrix \(x\) of Gram matrix \(G_x\), use the
central coordinates \(C-C^*\) of
Section~\ref{sec:bottom-descent-height}. Orthogonality on
\(\operatorname{Mat}_b(\mathbb A_E)/\operatorname{Mat}_b(E)\)
with probability Haar gives
\[
 \int \psi_E\!\left(\operatorname{tr}((T-j_{\rm W}G_x)C)\right)\,dC
     =\mathbf1_{G_x=\beta}.
\]
Over \(F_0=E^+\), Witt extension gives one orbit of the ordered
isometric embeddings on each side, with
representatives \((1;0)\) and \(1\), and stabilizers
\(U(W_0)(F_0)\) and \(1\). For the radical parameter
\(c\in\operatorname{Mat}_{2j_0\times b}(\mathbb A_E)\), set
\(d_c=X_{B_0}^{-1}c^*J_{\rm std}\), where \(J_{\rm std}\) is the
Gram matrix of \(W_0\) in its adelic basis. The two Heisenberg
translations are \((d_c;0)\) and \(d_c\). For the unreduced radical
parameter \(z\), the multiplier of a
representative of Gram matrix \(G_x\) is
\(\psi_E(\tfrac12\operatorname{tr}(zG_x))\). The skew block \(C-C^*\)
is represented by the change \(z\mapsto z-2j_{\rm W}C\), since
\[
 -\frac{1}{2j_{\rm W}}
      \bigl((-2j_{\rm W}C)+(-2j_{\rm W}C)^*\bigr)=C-C^*.
\]
This gives \(\psi_E(-j_{\rm W}\operatorname{tr}(G_x C))\).
Both representatives have \(G_x=\beta\), so their multipliers
agree before integration.
This gives the large unfolded quotient by \(U(W_0)(F_0)\) and
the small unfolded integral over \(U(B_0)(\mathbb A_{F_0})\), with the
original Haar normalizations. The bump in
\eqref{eq:marked-real-slice-big} may be supported where the Gram
matrix has the signature of \(\beta\) at every real place.
A nonzero large slice then has \(x^\flat\in\operatorname{supp}\sigma\),
and \((x^\flat)^*Jx^\flat=x^*Jx\) because \(k(P(x))\) is unitary.
The source basis change acts by invertible congruence, preserving
inertia and rank. Thus an index of different signature or of deficient
rank contributes zero. For a nondegenerate index of different
signature the small orbit is empty. For a singular index an associated
small square matrix is singular, so \(\sigma(x_0B)=0\).

A nonzero finite slice forces the large group point to
lie in \(H_fK_f^{\rm std}\), where \(H_f\) is the block
group for \(B_0\perp W_0\). Indeed multiply the integral
basis by \(k\) to obtain an integral orthonormal basis.
It extends to a unitary integral basis by splitting off its
unimodular orthogonal complement. At split places extend
the chosen basis and its dual by a complementary basis.
At an unramified nonsplit place, reduction of the
complement is a nondegenerate Hermitian space over the
quadratic residue extension. A vector of nonzero norm
exists by the residue trace pairing. Lift it and scale
its unit norm to one using surjectivity of the local
unit norm. Induction on dimension diagonalizes the
complement. This proves the claim in all the finite models, which are split or unramified.

At \(w\in S\) write \(\Phi_w(Z)=\chi_w^{-1}(\det C_s(Z))\)
on the integral unit support. For an integral target element
\(k_w\), changing \(Z\) to \(k_w^{-1}Z\) multiplies
\(\Phi_w\) by \(\chi_w(\det k_w)\). The target Weil multiplier
on units is \(\chi_w^{-1}(\det k_w)\), since the character is
\(\nu^{-1}\upsilon^{\dim X/2}\). At finite places away from
the selected split pairs the integral group fixes the vacuum.
Thus the full finite target compact fixes the large test.
Reduce to the block point and put \(B=u^{-1}Y_0\), \(X_f=B_f\),
where \(u\in U(B_0)(\mathbb A_{F_0})\) is its small group variable.
Both data vanish unless \(X_f\) is integral. On this support
\(X_fk\) is integral unitary, so its adjoint is its integral inverse.
As \(k\) is integral invertible, \(x=\det X_f\) is a unit at every
finite place. In the complementary variables \(Z_1,Z_2\) at
\(w\in S\), the large determinant is
\[
 \det\begin{pmatrix}X_{f,w}&Z_1\\0&Z_2\end{pmatrix}
       =\det X_{f,w}\,\det Z_2 .
\]
Its slice is the integral vacuum on \(Z_1\) times the original
determinant datum on \(Z_2\), with scalar
\(\varepsilon_w\chi_w^{-1}(\det X_{f,w})\), where
\(\varepsilon_w=\chi_w(\det B_{D,w})\).
On the small side the residual variable carries the same integral
vacuum, with scalar \(\chi_w^{-1}(\overline{\det X_{f,\bar w}})\).
Conjugation here identifies \(E_{\bar w}\) with \(E_w\).
The two character factors have quotient
\[
 \frac{\chi_w^{-1}(x_w)}{\chi_w^{-1}(\overline{x_{\bar w}})}
    =\chi_w(x_w/\overline{x_{\bar w}})^{-1}.
\]
The product over \(S\) is \(\nu^{\rm bc}(x)^{-1}\), since away from
these split pairs the base-change character is trivial on units.
The large side also has the phase \(\varepsilon\).
The small rank twist changes by the factor
\(\nu(\det u)^2\) between the two formulas. The ratio
of the Levi factors contributes
\(\nu^{\rm bc}(\det q)|\det q|^{j_0}\).
Since
\(z_B=\det(Y_0)(\det u)^{-1}(\det X_f)^{-1}\)
as ideles, and \(\nu^{\rm bc}(\det u)=\nu(\det u)^2\),
the resulting phase and positive factor are exactly
\[
 \frac{\nu^{\rm bc}(\det q)}
      {\nu^{\rm bc}(z_B)\nu^{\rm bc}(\det X_f)\nu(\det u)^2}
        =\nu^{\rm bc}(d_0),\qquad
 \frac{|\det q|^{j_0}}{|z_B|^{j_0}}=|d_0|^{j_0}.
\]
The remaining block stabilizer quotient integral of the
bump gives the factor \(R_0\) of \eqref{eq:period-open-orbit-scalar}.

\subsubsection{The measure on the open orbit and the signed comparison}

\sectionopening{In this subsection, the first stage of the comparison in
Section~\ref{sec:marked-partner-period} unfolds over the full-rank
orbit. We keep track of the quotient measure and the source involution
to identify its signed scalar.}

Let \(G=U(B_0\perp W_0)(\mathbb A_{E^+})\),
\(L=U(B_0)(\mathbb A_{E^+})\),
\(H_1=U(W_0)(\mathbb A_{E^+})\), and
\(H=L\times H_1\) inside \(G\).
Let \(\Gamma=U(W_0)(E^+)\) in its block embedding.
The groups \(G\) and \(H\) are unimodular, and \(H\) is closed.
Give the homogeneous space \(H\backslash G\) the invariant quotient
measure determined by \(dG\) and \(dL\,dH_1\)
via \cite[Theorem~2.51 and (2.52)]{FollandAbstract}. The same Haar disintegration, first by
\(\Gamma\) and then by \(H\), gives for an integrable
unfolded term \(F\)
\[
 \int_{\Gamma\backslash G} F
  =\int_{H\backslash G}\int_L\int_{\Gamma\backslash H_1}
          F((l,h_1)g)\,dh_1\,dl\,d\bar g.
\]
This follows from the quotient integral formula first
for compactly supported lifts to \(G\), then for
integrable functions by applying the positive formula
to their absolute values. Right translation by each
component of \(p(h)\) in the two inner integrals preserves
the original Haar, including the measured \([W_0]\).
Fix the source point and the matched self-dual test. Denote by
\(A_{\rm sm}\) its small Fourier coefficient, unfolded as the
integral over \(L\) of the term at the identity basis.
Applying \eqref{eq:marked-real-slice-cancel} inside the two inner
integrals gives
\[
 \int_L\int_{\Gamma\backslash H_1} F((l,h_1)g)\,dh_1\,dl
 =\kappa_0\varepsilon\nu^{\rm bc}(d_0)I_{W_0,\nu}(z_0)
      A_{\rm sm}\,\rho(g_\infty)\mathbf1_{H_fK_f^{\rm std}}(g_f).
\]
The \(H_1\)-integral contributes the equal-rank period, and the
\(L\)-integral is precisely \(A_{\rm sm}\) with its original
Haar measure. The only dependence on the outer coset is in the
last two factors.

This weight descends to \(H\backslash G\). The finite
indicator is left \(H_f\)-invariant. At infinity
\(\rho(h)\) depends only on the span of \(h^{-1}x_0\).
On its support \(hk(P(h^{-1}x_0))\in H_\infty\), so
the corresponding cosets lie in the compact image of
\(k(\operatorname{supp}\sigma)^{-1}\).
At finite places the supported cosets are the image
of \(K_f^{\rm std}\), also compact. The weight is
positive on a neighborhood of the identity coset.
Its integral is therefore the positive finite
\(R_0\) in \eqref{eq:period-open-orbit-scalar}, before the modulus and character.
This construction even gives the same \(R_0\) when
\(I_0=0\).

For completeness, at each plane removal the old target
need not initially exhibit the next marked hyperbolic
summand. If its rank and negative count are those of
the new target plus one plane, form \(H\perp V\) with
its standard chosen basis and permute the basis so that
its signs agree entry by entry with the old target.
At infinity the forms are thus identified.

At finite
places the marked forms have the same standard
unimodular model, and Landherr's theorem
\cite[pp.~246--247]{LandherrHermitian} gives a rational isometry \(C\). If \(X_{\rm old}\)
and \(X_{\rm ad}\) are their adelic bases, write
\(X_{\rm old}=C^{-1}X_{\rm ad}u\) with \(u\) adelic
unitary. Their rational groups in chosen coordinates
are conjugate by \(u\). Their theta distributions have
the same rational vectors after the corresponding
unitary change of point.

The real representation and
the finite vacuum and test, in chosen coordinates,
are unchanged because they depend on the common
signs and on the given covector ordering.
Transport the theta functional by this isometry. Then the
two kernels are related by left translation \(h\mapsto uh\)
and the factor \(\alpha(\det u)^{-1}\), with \(\alpha\)
the character of the kept source. If the two normalized
functionals have already been chosen, uniqueness of rational
summation and its unit-vacuum normalization in
Section~\ref{sec:marked-rational-theta} contribute a single
constant of modulus one to this comparison.
Conjugation preserves the counting measure on rational
points and left translation preserves ambient Haar,
so this map preserves the induced quotient measure.

Thus the same finite covector datum occurs, and only a unit
phase changes in the scalar. In the block-reindexed
adapted model the plane basis and the new target
inclusion have their prescribed integral and
orthonormal forms. We compute the two radical constant terms in these coordinates.
Through the entire source
sequence use the fixed plane blocks and fixed
complement in the original adapted basis.
Successive zero slices are evaluations in the product
mixed model, so they give its combined zero slice.
The same choice of coordinates thus supplies the adapted vectors
at every removal.

For a single plane removal write \(e\) for the new defect
\(h-N_1/2\), using the new target rank \(h\) and source rank
\(N_1\). The old defect is \(e+1\). Under the quotient radical
mean the standard partner covector \(p\) is read on the old spaces
as \(p\,\mathrm{pr}_{W_1}\), where \(\mathrm{pr}_{W_1}\)
is the projection in the marked dual basis. The two
constant-term formulas on this datum have the form
\[
       \mathrm{CT}\,\Theta_{\mathrm{old}}^+
                  =\gamma_{\mathrm{pl},\nu}\Theta_{\mathrm{new}}^+,
       \qquad
       \mathrm{CT}\,\Theta_{\mathrm{old}}^-
                  =\kappa_A\Theta_{\mathrm{new}}^- .
 \tag{2}\label{eq:plane-removal-constant-terms}
\]
The lower small vector is the zero slice of the old one.
The large vector is the cone slice at \(s(e)=e+1\) for
\(e\ge0\), or its dual cone slice at \(s(e)=-e\) for \(e<0\).
The small vacuum slice scalar \(\kappa_A\ne0\) depends on
the splitting and the fixed measures. These operations
choose the new real vectors before the finite data and twist.

\subsubsection{The two radical terms after removing one hyperbolic plane}
\label{sec:marked-plane-removal-proof}

\sectionopening{In this subsection, one hyperbolic-plane removal involves two unipotent integrals. We
unfold each separately and apply
Section~\ref{sec:marked-primitive-fourier-transfer} to see how the
lower-rank datum and normalization arise.}

Use the adapted decompositions \(\widetilde W=H\perp W_1\)
and \(\widetilde V=H\perp V\) on the original tower.
Put \(N_1=\dim W_1\), \(h=\dim V\), and \(e=h-N_1/2\).
Retain the given middle and isotropic bases. Let \(p\)
be the integral covector parameter in the lower basis. The two
upper data use \(p\operatorname{pr}_{W_1}\), where the
projection is the middle dual covector of the source decomposition.
The upper determinant test on covectors and its column partner
are the functions \(\chi^{-1}(\det[p\operatorname{pr}_{W_1};Y])\)
and \(\chi^{-1}(\det(p\operatorname{pr}_{W_1}Z))\),
respectively, restricted to integral matrices with unit
determinant in the indicated formula.

\medskip
\noindent\emph{Finite restriction of the upper space.}
Write \((K,I,L)\) and \((K^\vee;I^\vee;L^\vee)\)
for the column and dual covector bases of the source, and use
the same notation with subscript \(V\) for the target.
At the selected split places these are integral inverse
bases. Extend the target basis to the stacked test by
the identity on the fixed covectors of \(p\). The resulting
square change of basis \(G\) takes the first and last
line coordinates to \(K_V,L_V\) on the moving block
and acts on the middle by the identity on the fixed
covectors and by \(I_V\) on the moving covectors.

Let
\(R=(K^\vee;I^\vee;L^\vee)\); both \(G\) and \(R\)
have integral inverses. In the two partial Fourier models,
the matrix inside the determinant is \(G M_\pm R\), with
\[
 M_+=
 \begin{pmatrix}
   a & z_1 &0\\
   0 &[p;Y]&z_2\\
   0 & 0 &u
 \end{pmatrix},\qquad
 M_-=
 \begin{pmatrix}
   u & z_1 &0\\
   0 &[p;Y]&z_2\\
   0 & 0 &a
 \end{pmatrix}.
\]
The middle column \(z_2\) is zero on the fixed covectors.
These block expressions are in the chosen order of the covectors:
multiplication by \(R\) reads the three dual source
coordinates, and multiplication by \(G\) restores the
target coordinates on the three moving blocks.
On the fixed covectors the diagonal line blocks vanish and
the middle \(p\) is read by precisely
\(\operatorname{pr}_{W_1}=I^\vee\).

Thus restriction to the marked line leaves the old
fixed covectors on the same middle coordinates. Integrality
of the determinant test is equivalent to integrality
of \(M_\pm\), and
\(\det(GM_\pm R)=\det(RG)\,a\,u\,\det[p;Y]\).
The basis phase is
\(\varepsilon=\chi^{-1}(\det(RG))\), of absolute value
one. The two diagonal line entries merely switch places.

The slice at \(\alpha_0 a\) in the self-dual
measure Fourier transforms \(z_1,z_2,u\), with zero
frequency except at \(u\), where the frequency is
\(\bar a\) in the scaled coordinates. The integrals
along \(z_1,z_2\) are one since their Haar gives their
integral lattice measure one. Let \(\varpi=(\varpi_w)_{w\in S}\)
on the chosen split side. The \(u\)-integral at \(w\in S\)
is
\[
 \int_{O_w^\times}\chi_w(u)^{-1}\psi_w(\bar a_w u)\,du
 =
 \begin{cases}
  g_w\,\chi_w(\varpi_w\bar a_w),&
                   \varpi_w\bar a_w\in O_w^\times,\\
  0,&\text{otherwise},
 \end{cases}
 \qquad |g_w|=q_w^{-1/2}.
\]
The additive character has conductor \(O_w\) in this
coordinate. The formula follows by integration on residue
classes of \(O_w^\times\) and finite Gauss orthogonality.
Together with the diagonal \(a\) in \(M_\pm\) it gives
the standard lower covector datum on the same \([p;Y]\),
with scalar \(l_\pm\mathfrak g\,F_\varpi(a_f)\).
Here \(l_\pm\) is the nonzero vacuum slice constant in
the indicated Fourier model,
\[
 \mathfrak g=\varepsilon\prod_{w\in S}g_w,\qquad
 F_\varpi(a_f)=\chi^{-1}(a_S)\chi((\bar a\,\varpi)_S)
\]
on \(a_S,(\bar a\,\varpi)_S\in O_S^\times\) and
\(a\) integral outside \(S\cup\bar S\), and zero otherwise.
Away from the two split halves the integral is the
original vacuum slice. The sign choice affects the
fixed \(l_\pm\), while the same \(F_\varpi\) occurs
on both sides. In particular both line data have zero
value at the zero line coordinate.

\medskip
\noindent\emph{The large radical mean.}
At a source Levi point \((u,g)\), take \(u=1\), or allow
arbitrary \(u\) if \(h=N_1\). In the mixed theta expansion
the central average of the source line retains exactly
the rational vectors of zero Hermitian norm in
\(\widetilde V\). Its other radical coordinates produce
the line zero-term functional for each retained nonzero
vector. More explicitly, for an isotropic vector
\(\xi k_V\) with \(\xi\in E^\times\), the change of
the additive radical coordinate by \(\xi\) and conjugation
is an automorphism of its compact rational quotient.
The probability mean is therefore the linear functional
of the indicated partial Fourier line term, with no
rational scale factor. The zero vector does not contribute:
its finite determinant of the covectors has the zero line block, as
in \(M_\pm\).

\subsubsection{Unfolding the isotropic line orbit}
\label{sec:radical-isotropic-line-orbit}

\sectionopening{In this subsection, we group the nonzero radical terms before the equal-rank vanishing in Section~\ref{sec:marked-equal-rank-vanishing}.}

Witt extension gives one orbit of rational isotropic lines.
Group the nonzero vectors by this orbit, then by their
coordinate \(\xi\in E^\times\) on the line.
Use the inverse line coordinate \(a\) in the target Levi.
The quotient density \(|a|^{h+1}\) is computed below in this basis.

Let \(\ell_\pm(z;h_0,k)\) be the lower kernel at the
line slice at the actual parameter \(z\),
target point \(h_0\) and old target compact point \(k\);
the retained source point is \(g\).
The two partial Fourier models use the arguments
\(au\) and \(\overline{au}^{-1}\). The Weil half-densities
are \(|au|^{-N_1/2}\) and \(|au|^{-(N_1+2)/2}\),
respectively. When \(u\) is present, the source Levi
contributes \(|u|^{h+1}\) precisely in the equal-rank
case permitted here.

These half-densities against the
orbit density give the powers \(e+1\) and \(e\).
The space character of the rank-twisted source is
\((\nu^{\rm bc})^{-1}\), so its inverse contributes
\(\nu^{\rm bc}(au)\) in both formulas.
Thus the unfolded normalized mean is \(c_{\rm unf}\)
times the value at \(s=e+1\) of
\[
 Z(s)=\int \nu^{\rm bc}(au)|au|^s
       \sum_{\xi\in E^\times}\ell_+(\xi au;h_0,k)
                 \,d^\times a\,dh_0\,dk,
\]
where \(a\in E^\times\backslash\mathbb A_E^\times\).
The scalar \(c_{\rm unf}\ne0\) is fixed by the original
orbit and quotient measures.

All the quotients and the
compact factor retain their prescribed Haar measures. The Fourier
formula in the two opposite line coordinates gives
\[
 |a|\sum_{\xi\ne0}\ell_+(\xi a;h_0,k)
   =\sum_{\xi\ne0}\ell_-(\xi\bar a^{-1};h_0,k).
\]
Indeed let \(F\) be the common zero slice in the complementary
coordinates, with the lower and compact points fixed. In the residual
hyperbolic plane, let \(S_+(\xi)\) and \(S_-(\xi)\) denote the two
rational line slices, and let \(\theta_0\) be the lower theta
functional. Their normalizations give
\[
 \sum_{\xi\in E}\theta_0(S_+(\xi)F)
 =\theta_{H\perp\operatorname{Hom}(W_1,V)}(F)
 =\sum_{\xi\in E}\theta_0(S_-(\xi)F).
\]
In either polarization the individual terms are the Fourier
coefficients of the same rational theta evaluation translated along
the corresponding isotropic line. The zero coefficient is its mean
on \(E\backslash\mathbb A_E\) with probability Haar, and Fourier
inversion at the identity gives the middle value in both expansions.
In the trace pairing with conjugation the two line coordinates are
Fourier dual. For
fixed lower and compact variables the resulting line function is
Schwartz--Bruhat: summing over the lower rational lattice preserves
each Schwartz bound in the line variable by taking sufficiently
many additional powers of decay in that lattice. With the self-dual
Haar measure, dilation \(f(x)\mapsto f(ax)\) has transform
\(y\mapsto |a|^{-1}\widehat f(\bar a^{-1}y)\).
Adelic Poisson summation on \(E\) \cite[Lemma~4.2.4]{TateThesis}
now gives the displayed equality
in the rational coordinate, before passing to the finite test at
\(z/\alpha_0\). Both evaluations at zero vanish by the support
calculation above.
Put \(a'=\overline{au}^{-1}\). Then
\(\nu^{\rm bc}(a')=\nu^{\rm bc}(au)\) and
\(|a'|=|au|^{-1}\). Multiplicative Haar on the idele class group
is invariant under translation, conjugation and inversion.
Substituting the Poisson formula shows that \(Z(s)\) uses the
negative line sum with exponent \(1-s\).
In the equal-rank case, \(a\mapsto au\) shows directly
that the constant term is independent of \(u\).

For \(s>1\) unfold the sum over \(E^\times\) in the positive-sign formula for \(Z(s)\) or in the negative-sign formula for
\(Z(1-s)\). From the finite factor just obtained, the
idele translation is \(K=\alpha_0 c_0^{-1}\), where
\(c_0\) is \(\bar\varpi_w\) at \(\bar w\) and one
elsewhere. Thus \(|K|=|\alpha_0|Q_S\), with
\(Q_S=\prod_{w\in S}q_w\).
At the original parameter \(z\) both line slices use \(z/\alpha_0\).
Substitute \(z=Ka\). Since \((c_0)_\infty=1\),
\[
 (z/\alpha_0)_\infty=a_\infty,\qquad
 F_\varpi((z/\alpha_0)_f)=F_1(a_f),
\]
where \(F_1\) denotes \(F_\varpi\) with \(\varpi=1\). The same
substitution in the multiplicative character and norm contributes
\(\nu^{\rm bc}(K)|K|^s\); multiplicative Haar measure is invariant.

Normalize the local multiplicative measures by
\(\operatorname{vol}_{d^\times a_w}(\mathcal O_{E_w}^\times)=1\)
and take their restricted product on the finite ideles.
The original finite measure is \(v_\pm\) times this product, where
\(v_\pm>0\) is its mass on \(\widehat{\mathcal O}_E^\times\), fixed before \(S\).
At \(w\in S\cup\bar S\) the translated function is supported on units
and \(\nu^{\rm bc}F_1=1\) there, so the normalized local integral is one.
Elsewhere the integral is
\(\sum_{n\ge0}\nu_w^{\rm bc}(\varpi_w)^n q_w^{-ns}\), since each
multiplicative shell has mass one. The full finite factor is therefore
\(v_\pm L^S(s,\nu^{\rm bc})\), abbreviated to \(v_\pm L^S(s,\nu)\) below.
In absolute value the sum is bounded
by the partial Dedekind zeta series at \(s>1\).
The real integral is the cone vector \(C_\pm(s)\)
formed by integrating the real line slice against
\(\nu^{\rm bc}(a_\infty)|a_\infty|^s\) and the original
target compact Haar. For a finite point \(k\) of the original
target compact, let \(k_S\) be its components at the chosen split
places. Write \(\phi_p(Y)=\chi^{-1}(\det[p;Y])\) on the
integral unit support and zero elsewhere. Since
\([p;k_S^{-1}Y]=\operatorname{diag}(I,k_S^{-1})[p;Y]\),
the support is preserved and
\[
 \phi_p(k_S^{-1}Y)=\chi(\det k_S)\phi_p(Y),\qquad
 (\nu^{-1}\upsilon^{\dim(\widetilde W)/2})(\det k)
     =\chi(\det k_S)^{-1}.
\]
The second identity uses the unramified splitting character and
the prescribed tame character on units. Thus the full finite
compact fixes the vector in the twisted Weil representation.

For \(s>0\) the real vector integral is convergent in
each Schwartz seminorm. In a compact set of such \(s\),
a power \(|a_\tau|^{2\min s}\) suffices at zero, and
the Schwartz slice gives arbitrary decay at infinity.
The bounds hold uniformly on the compact factor.
To give the bound before integrating in the lower target variable,
write \(U_\pm(z_\infty,k_\infty)\) for the two real line
slices and \(L_{g,h_0}\) for the lower theta functional with the
retained finite covector test. In the support of that test
the stacked matrix \([p;Y]\) is invertible, so its last
\(h\) rows admit a right inverse. The whole-kernel estimate of
Section~\ref{sec:four-unitary-constant-terms}, using all source basis
vectors, therefore gives
\(\sup_{h_0}|L_{g,h_0}(v)|\le C_g p_M(v)\) for some fixed
Schwartz seminorm. For every \(B>0\), restriction of the
Schwartz vector to the line in either Fourier model gives
\[
 \sup_{k_\infty}p_M(U_\pm(z_\infty,k_\infty))
       \le C_B\prod_{\tau}(1+|z_\tau|)^{-B}.
\]
Indeed the compact translates have bounded Schwartz seminorms
and the partial Fourier transform preserves the Schwartz space.
At \(z=\alpha_0a\) this bounds \(|\ell_\pm(z;h_0,k)|\)
by a fixed multiple of
\( |F_\varpi(a_f)|\prod_\tau(1+|a_\tau|)^{-B}\),
uniformly in \(h_0,k\). The lower target quotient has finite
volume. For positive real part the real majorant is integrable
against \(|a_\infty|^s d^\times a_\infty\) with \(B\)
sufficiently large; for \(\Re s>1\) the finite integral
is bounded by a constant times \(\zeta_E(\Re s)\).

This justifies termwise unfolding and Fubini for each
sign when its own exponent has real part greater than \(1\).
For the Mellin integral on the original quotient, write
\[
 D(a,h_0,k)=\nu^{\rm bc}(au)
       \sum_{\xi\in E^\times}\ell_+(\xi au;h_0,k),
 \qquad r=|au|.
\]
The positive unfolding bounds the integral of
\(|D(a,h_0,k)|r^{\sigma_+}\) for \(\sigma_+>1\).
For \(\sigma_-<0\), apply Poisson summation to the sum
before taking its absolute value. The zero terms vanish as above.
With \(a'=\overline{au}^{-1}\), Poisson summation gives
\[
 |D(a,h_0,k)|\,r^{\sigma_-}
 = |a'|^{1-\sigma_-}
   \left|\sum_{\xi\in E^\times}\ell_-(\xi a';h_0,k)\right|
 \le |a'|^{1-\sigma_-}
   \sum_{\xi\in E^\times}|\ell_-(\xi a';h_0,k)|.
\]
The integral on the right is finite by the negative unfolding,
since \(1-\sigma_->1\) and \(d^\times a'=d^\times a\).

Consequently \(r^\sigma\le r^{\sigma_-}+r^{\sigma_+}\) for
\(\sigma_-\le \sigma\le \sigma_+\) gives an integrable majorant
for the grouped integral. Widening the interval absorbs every
power of \(\log r\), which gives holomorphy of this Mellin integral. This justifies the unfolded constant
term at \(e+1\), including \(0\) and \(1\).
To identify this integral with the upper constant term, first
integrate the whole upper theta kernel over the compact radical
and the target quotient. The bottom rows of the integral invertible
upper stack have a right inverse. Apply the whole-kernel bound of
Section~\ref{sec:four-unitary-constant-terms} using all source basis
vectors. The source heights are bounded on a compact set of radical
representatives, so this bound justifies Fubini there.
At each fixed target point its Schwartz expansion is absolutely
summable, uniformly over those representatives. Take the radical
mean there and group its nonzero terms by their rational isotropic
line. For the chosen line \(L=Ev_L\), let
\(\Phi_L=\sum_{\xi\in E^\times}\operatorname{CT}_{\xi v_L}\),
where \(\operatorname{CT}_x\) denotes the radical mean of the
term with vector \(x\). Rational covariance carries this sum to that
for each other line and makes it independent of the generator.
Put \(P_L=\operatorname{Stab}(L)\), with unipotent radical \(N_L\).
For \(n\in N_L(\mathbb A_{E^+})\), the first slice stays at
\(\xi v_L\), since \(n v_L=v_L\). On the target zero slice, \(n\)
acts trivially on \(L^\perp/L\), so it commutes with the remaining
Heisenberg action and acts by a scalar. Conjugation by a line
dilation of factor \(2\) fixes this scalar character and acts by
\(2\) on the vector quotient and \(4\) on the center of \(N_L\).
Its commutators generate first the center and then the vector
quotient. Thus the scalar is one and \(\Phi_L(nh)=\Phi_L(h)\).

With the inverse line coordinate \(a\), Levi conjugation on the
radical coordinates is \((c,b)\mapsto
(h_0c/\bar a,b/(a\bar a))\). Its Jacobian \(|a|^{-h-1}\) gives the
quotient density \(|a|^{h+1}\). The rational
unipotent quotient is compact: its vector quotient and its center
are additive adelic quotients by rational points. Integrating first
on this radical quotient gives its fixed positive volume. The two
remaining rational Levi quotients are \(E^\times\backslash
\mathbb A_E^\times\) and \([U(V)]\). Thus the integral of
\(|\Phi_L|\) on \(P_L(E^+)\backslash U(\widetilde V)(\mathbb A_{E^+})\)
is the integral of \(r^{e+1}|D(a,h_0,k)|\) times the fixed positive
measure factor. This integral is finite by the
two bounds above. Tonelli applied to the absolute values of the
line sums now permits unfolding the orbit of \(L\) at \(s=e+1\).

The value required in both cases is \(Z(e+1)\). For
\(e\ge0\), the positive cone has Mellin exponent \(s(e)=e+1\);
for \(e<0\), the negative cone has exponent \(s(e)=1-(e+1)=-e\).
At \(e=0,-1\) the two boundary values are
\(Z(1)=\lim_{t\downarrow1}Z(t)\) and
\(Z(0)=\lim_{t\downarrow1}Z(1-t)\), respectively.
The real cone factors are continuous at one by their Schwartz bounds.
The nontrivial Hecke \(L\)-function is regular there.
The exact scalar multiplying the lower measured
period in the respective model is
\[
 \gamma_{\pm,\nu}
  =c_{\rm unf}\,l_\pm\,v_\pm\,
       (\mathfrak g\sqrt{Q_S})\,\nu^{\rm bc}(K)\,
       |\alpha_0|^{s(e)}Q_S^{\,s(e)-1/2}L^S(s(e),\nu).
\]
In particular \(|\mathfrak g\sqrt{Q_S}|=1\).
This gives the first identity of \eqref{eq:plane-removal-constant-terms} and its stated
constant with all measure-dependent quantities
\(c_{\rm unf},l_\pm,v_\pm\) fixed before the twist.

\medskip
\subsubsection{The small radical mean and its zero term}\label{sec:radical-local-line-terms}

\sectionopening{In this subsection, we compute the second radical integral of Section~\ref{sec:marked-plane-removal-proof} and show that only its zero term remains.}

For the small side read the transposed column datum
at \(\bar S\). In the original paired bases the
middle projection read at \(S\) is the transpose
of the middle inclusion read at \(\bar S\).
Consequently the test in the old basis only reads
the lower complementary block of the transpose
inside \(\det(pZ)\). All other factors are the
integrality conditions of the original lattice.
Its source-line slice at \(\alpha_0x\) is zero unless
\(x_f\) is integral, and otherwise equals the standard
lower column datum, times the real slice at \(x_\infty\)
and the fixed vacuum slice constant \(\kappa_A\ne0\).
Indeed the extra sliced coordinates have exactly the
constant integral-indicator test of the vacuum in
this projection basis. In particular the slice at zero
uses exactly the same lower finite datum at \(\bar S\).

Take the source radical mean of this small kernel at
\(\operatorname{levi}(1,g)\).
The central average again retains the isotropic rational
vectors of the fixed small space \(U\).
At a nonzero isotropic vector, its line term is obtained
by first taking the source slice, then its target zero
term on the isotropic line. The latter, composed with
the theta distribution, is invariant under all
Heisenberg translations along the transported target
line.

The transported line vector at any selected place
is nonzero. In the finite Schr\"odinger polarization
at \(\bar S\) this invariance is invariance under all
multiplications by the additive characters paired
against \(x^*Z^{\rm t}\), where \(x\) is that line
coordinate and \(Z\) the column variable.
On the support, \(pZ\) is invertible, so \(Z\) is
left-invertible; hence \(x^*Z^{\rm t}\ne0\).
Nondegeneracy of the additive pairing makes one of
these multipliers different from one at each support
point.

It is constant on a sufficiently small compact
open neighborhood. Compactness gives a finite
disjoint refinement of this cover, and on each part
the invariant functional must be zero. This proves
vanishing of the whole nonzero isotropic term, with
no size estimate and no change of finite datum.
Anisotropic terms have already vanished in the
central mean.

Only the zero source slice remains. At that slice the
retained group action is the old one restricted to
\(W_1\) and \(U\). The source splitting character drops
by the prescribed one power of \(\upsilon\) when the
rank drops by two, which is the lower rank twist.
The finite part is exactly the same standard column
datum and the small real vector is the zero slice.
Thus the small radical mean is \(\kappa_A\) times
the lower measured period, as asserted in \eqref{eq:plane-removal-constant-terms}.
For \(U=0\) this argument simply retains the unique
zero vector on the zero-group quotient.

In particular,
\[
 |\gamma_{\mathrm{pl},\nu}|=C_{\mathrm{pl}}L_\nu^\sharp(s(e)),
 \qquad L_\nu^\sharp(s)=|L^S(s,\nu)|\prod_{w\in S}q_w^{s-1/2},
 \tag{3}\label{eq:plane-period-local-norm}
\]
where \(C_{\mathrm{pl}}>0\) includes the original line-orbit,
slice and unit-volume factors, all fixed before the twist.

For the real section needed below, let \(x_B\) be the
target marked isotropic vector. Give the lower vector \(v\)
a target-line mixed-model extension \(v_B\) by tensoring
with a Schwartz function of value one at zero in the
removed coordinates. Write \(x_B=(x_{B,v})_{v\mid\infty}\).
At each real place \(x_{B,v}\ne0\), and Witt extension makes
\(U(\widetilde V_v)\) transitive on its nonzero isotropic vectors.
The orbit of \(x_B\) is consequently
\[
 \prod_{v\mid\infty}
   \{x_v\in\widetilde V_v\setminus\{0\}:h_v(x_v,x_v)=0\}.
\]
The local orbit maps are submersions. Their smooth sections near
\(x_{B,v}\) give \(u_x x_B=x\) on this product near \(x_B\),
with \(u_{x_B}=1\). Extend the sections in local Lie-algebra
coordinates to an ambient neighborhood. Choose a smooth
compactly supported nonnegative function \(\beta\) there, with \(\beta(x_B)=1\)
and \(\|x_{B,v}\|/2<\|x_v\|<2\|x_{B,v}\|\)
on its support at every real place. The product below then
extends by zero to a Schwartz slice.
Prescribe on the source-line mixed model the slice
\[
            \beta(x)\omega_{N_1/2-\mu}(1,u_x)v_B .
\]
On the support of the cone integral at \((\kappa,a_\infty)\)
we have \(x=\kappa_\infty^{-1}x_Ba_\infty\).
Then \(\kappa_\infty u_x\) sends \(x_B\) to
\(x_Ba_\infty\).

On the orthogonal quotient
\((E_\infty x_B)^\perp/(E_\infty x_B)\) this element induces
\(h\in U(V)_\infty\). In an adapted Witt basis its diagonal
blocks are \(a_\infty,h,\bar a_\infty^{-1}\).
On the zero slice the unipotent radical fixes the remaining
Heisenberg coordinates, so its action there is scalar.
Conjugation by the Levi dilation of factor \(2\) preserves this
scalar and acts by \(2\) on the vector quotient and \(4\) on the
centre. The corresponding differences are surjective on both
additive spaces, so the scalar is one. At \(\tau\) put
\(u_\tau=a_\tau/|a_\tau|\), with \(|a_\tau|_{\mathbb C}=|a_\tau|^2\).
On \(\operatorname{Hom}(W_{1,\tau},\mathbb C x_{B,\tau})\)
the isotropic block is \(a_\tau I_{N_1}\).
By \eqref{eq:marked-hyperbolic-levi} its intrinsic multiplier is
\(u_\tau^{-N_1}|a_\tau|_{\mathbb C}^{N_1/2}\).
The determinant ratio to \(h_\tau\) is
\(a_\tau/\bar a_\tau=u_\tau^2\). The source slice lowers the
determinant exponent from \(N_1/2+1-\mu_\tau\) to
\(N_1/2-\mu_\tau\), so the relative scalar at \(\tau\) is
\[
 u_\tau^{-N_1}|a_\tau|_{\mathbb C}^{N_1/2}
       (u_\tau^2)^{N_1/2-\mu_\tau}
   =|a_\tau|_{\mathbb C}^{N_1/2}u_\tau^{-2\mu_\tau}.
\]
The product of these phases cancels \(\nu^{\rm bc}(a_\infty)\).
The translation by \(h\) disappears from the lower
period by right invariance on its original quotient.

The cone period of the constructed real vector is
therefore the prescribed lower period times
\[
 B(s)=\int_{\kappa,a_\infty}\beta(\kappa_\infty^{-1}x_Ba_\infty)
            |a_\infty|^{s+N_1/2}\,d\kappa\,d^\times a_\infty .
\]
On the support the \(a_\tau\)'s are in a compact annulus
by invariance of the Euclidean norm under \(\kappa_\infty\).
Thus \(B(s)\) is entire, positive at every real \(s\),
and independent of the modulus and finite character.
At a fixed positive exponent we may divide the real
vector by \(B(s)\) to have exactly the desired period.
For the continued plus identity at a negative exponent
the same section works without altering its finite test.

 The Euler product proves nonvanishing for \(s>1\).
At \(1\), the positive logarithmic Euler-product inequality
from \(3+4\cos\theta+\cos 2\theta\ge0\), applied to
\(\zeta_E^3|L(s,\nu^{\rm bc})|^4|L(s,(\nu^{\rm bc})^2)|\),
rules out a zero. The square character is nontrivial
because the weights are positive, so its \(L\)-function is
regular at \(1\) by the Hecke continuation theorem.

Since \(M_\nu(j+1)/M_\nu(j)=L_\nu^\sharp(j+1)^2\)
for \(j\ge0\), and \(M_\nu(-j)=M_\nu(j)^{-1}\), \eqref{eq:plane-period-local-norm} gives
\[
  |\gamma_{\mathrm{pl},\nu}|^2 M_\nu(e)
          =C_{\mathrm{pl}}^2 M_\nu(e+1).
\]
In \eqref{eq:plane-removal-constant-terms} the new identity therefore has scalar
\(c_{\mathrm{new},\nu}=c_{\mathrm{old},\nu}\kappa_A/
\gamma_{\mathrm{pl},\nu}\). The positive normalizing factor
changes from \(D_{\mathrm{old}}\) to
\(D_{\mathrm{old}}C_{\mathrm{pl}}^2/|\kappa_A|^2\), so
\[
 \frac{D_{\mathrm{new}}|c_{\mathrm{new},\nu}|^2}{M_\nu(e)}
   =\frac{D_{\mathrm{old}}|c_{\mathrm{old},\nu}|^2}{M_\nu(e+1)} .
 \tag{4}\label{eq:plane-removal-ratio}
\]
Under the rank and signature conditions this identity holds for either sign
of the integral defect \(e\). In \eqref{eq:plane-period-local-norm} the
Mellin exponent is \(e+1\) for \(e\ge0\) and \(-e\) for \(e<0\).
At \((J,0,J)\) the last removal has \(e=-k\).
In \eqref{eq:plane-period-local-norm}, \(s(e)\ge1\) and
\(\nu\) is nontrivial, so the plane coefficient
\(\gamma_{\mathrm{pl},\nu}\) is nonzero. The scalar
\(c_{\mathrm{old},\nu}\), and hence
\(c_{\mathrm{new},\nu}\), may vanish until the equal-rank vector
is chosen below.

At the top the factor is \(D_{\mathrm{top}}=
(R_0|\kappa_0|)^{-2}\) and the value of this invariant
is
\[
          R_{W_0,\nu}(z_0)
           =|I_{W_0,\nu}(z_0)|^2/M_\nu(j_0).
 \tag{5}\label{eq:period-invariant-value}
\]
The top pair has \(b+1\) extra planes on both sides.
The sum of the negative signs at the top is correct because
\(q(U^-)=b-q(U)\), hence \(q(V_{\mathrm{top}})=q(V)+b+1\).
Successive source zero slices compose, since they are
evaluations of separate blocks in the product mixed model.
Choose the enlarged small vector in the extra coordinates
with the prescribed terminal zero slice, using a fixed
Schwartz tensor of value one. After \(j\) removals the target rank
is \(b+N+2-2j\), so its defect relative to the small rank \(b\) is
\[
         e_j=(N+2)/2-j,\qquad e_{b+1}=(a-b)/2=t.
\]
At each step \eqref{eq:plane-period-local-norm} uses \(e_j+1\)
if \(e_j\ge0\), and \(-e_j\) otherwise. Thus
\eqref{eq:plane-removal-ratio} reaches \(W,V,U^-\) with the
prescribed small real vector for either sign of \(t\).

\medskip
\noindent\emph{From standard data to the actual finite data.}
In the product \(F_S=\prod_{w\in S}E_w\), put
\(O_S=\prod_{w\in S}\mathcal O_w\). Let \(p\) be an
integral block of size \(b\) and use the two standard
data \(\chi^{-1}(\det[p;X])\) and
\(\chi^{-1}(\det(pY))\), each supported on integral
arguments with unit determinant in the indicated formula.
For \(X\) the last covectors of \(k^{-1}\) and \(Y\) the
first columns of \(k\), one has
\[
                   \det[p;X]\det k=\det(pY).
\]
Thus these are matched, with factor \(\chi(\det k)\).

For use with the equivariant difference of the two theta
periods, we prove finite generation.
A locally constant matched column function \(\Psi\) is
supported on primitive integral columns. It satisfies
\(\Psi(Yu)=\chi(\det u)^{-1}\Psi(Y)\) for
\(u\in\mathrm{GL}_b(O_S)\): replace a completion \(k\)
by \(k\,\mathrm{diag}(u,1)\).
Choose \(x_0\) primitive and an integral \(p\) with
\(px_0=1\). Let \(F(Y)=\chi^{-1}(\det(pY))\) on its
standard support. Take a common depth \(c\ge1\) of local
constancy of \(\Psi\), and the product uniformizer
\(\varpi=(\varpi_w)_{w\in S}\).

Set
\[
 d=x_0p+\varpi^{-c}(1-x_0p),\qquad K=\mathrm{GL}_N(O_S).
\]
If \(F(dkY)\ne0\), put \(Z=dkY\) and \(u=pZ\).
Then \(u\) is invertible and
\[
 Y=k^{-1}x_0u+\varpi^c k^{-1}(Z-x_0u),\qquad
 \Psi(Y)=\Psi(k^{-1}x_0)F(dkY).
\]
Conversely any nonzero value of \(F(dkY)\) forces \(Y\)
primitive integral. Thus
\[
 \int_K\Psi(k^{-1}x_0)F(dkY)\,dk
       =c_F\Psi(Y)
\]
everywhere, where \(c_F=\int_K|F(dkx_0)|\,dk>0\).
To see constancy of \(c_F\) on primitive \(Y\), use the
transitivity of \(K\) on primitive columns. Positivity
follows on a neighborhood of \(k=1\).

All functions of \(k\) in the average are locally constant.
The translated \(F\)'s themselves range over finitely
many functions on \(K\), by smoothness of the translation
action on locally constant compactly supported functions.
Consequently this is a finite linear combination of translates
of \(F\). The split covariance of the difference \(\mathcal D\)
takes the form
\[
 \mathcal D(\Psi\circ g_\Sigma)(xg_\Sigma)
    =\lambda_b(\det g_\Sigma)^{-1}\mathcal D(\Psi)(x),
 \qquad \lambda_b(u)=(\upsilon_E(u)|u|^{1/2})^b.
\]
Its kernel is therefore stable under the translates.
The common-section calculation in
Section~\ref{sec:marked-primitive-fourier-transfer} identifies
the domain with the original integral matching and its
split translates. This proves the comparison for every
locally constant matched pair.

For a modulus at \(S\), the reduction
\(O_S\to\mathcal O_E/\mathfrak m\) is surjective and detects
units by the Chinese remainder theorem. Each invertible
residue matrix lifts to an invertible integral matrix by
lifting its entries and using the determinant test. A
primitive integral covector or column block extends to such a
matrix by completion over each local ring. The residue
matching law and its support thus lift exactly, by pullback
and extension by zero, to the same law and support on
\(O_S\). The unit character is the same product of nontrivial
residue characters on the selected support \(S\).
Inflation to arbitrary positive powers of those primes
changes neither this support nor the conductor.
Outside \(S\cup\bar S\) the prescribed vacua are identical.
In particular the change from the finite ring to the local
integral model introduces no level indices or measure ratios.

\medskip
\subsubsection{The equal-rank normalizer}\label{sec:marked-equal-rank-vanishing}

\sectionopening{In this subsection, we use the invariant period ratio \eqref{eq:plane-removal-ratio} to normalize the comparison in Section~\ref{sec:gluing-three-exchanges}.}

Write \(N=2k+2q(W)\), so that \(\mu_\tau\ge k\ge1\).
First take the definite space \(J\) of rank \(2k\) and
\(Y=H\perp J\). For each \(\nu\) the equal-rank period
\(I_{Y,\nu}(z)\) with determinant datum is constant in its
unitary variable by the special-unitary invariance and the
one-plane Levi calculation in Section~\ref{sec:marked-real-slice-period}.

Fix a split tame character of the indicated weight.
Suppose that every equal-rank period of \((Y,Y)\) with
the finite determinant datum is zero.
In the large space \(X=H^{2k}\perp Y\), with target
\(J^-\perp Y\), consider an arbitrary real Schwartz
vector. In the self-dual test with rational Hermitian index
\(J_{J^-}\) and the prescribed adelic basis, the representative
\((1;0)\) has orthogonal complement \(Y\). Its mixed orbit
integral in the \(Y\)-block therefore has the original determinant
datum and zero Heisenberg displacement. Rationally congruent
indices give the same calculation after the corresponding change
of basis in Section~\ref{sec:selfdual-fourier-integral-extension}.

It is zero even for nondecomposable real vectors.
To see this, denote the moved mixed slice by \(w\).
Use the coherent-state resolution of the identity on
the real Fock product to write
\[
 w=\int w(u_1,u_2)\,v_{u_1}\boxtimes v_{u_2}\,d u_1\,d u_2 ,
\]
where \(w(u_1,u_2)=\langle v_{u_1}\boxtimes v_{u_2},w\rangle\)
for the unit coherent vectors \(v_{u_i}\). In each block of
complex dimension \(d_i\) the notation \(d u_i\) denotes
\(\pi^{-d_i}\) times Lebesgue measure on \(\mathbf C^{d_i}\),
as in Section~\ref{sec:four-unitary-constant-terms}.
With the first finite vector and first test point held
fixed, the small theta evaluation \(T(v_{u_1})\) has
at most polynomial growth in \(u_1\), by the finite
order Schwartz bound for the theta evaluation.

Moreover \(p_M(v_{u_2})\ll_M(1+\|u_2\|)^M\), since its
absolute value is a displaced Gaussian.
It follows by the finite moments of \(w\) that the
contraction
\[
 w_2=\int w(u_1,u_2)T(v_{u_1})v_{u_2}\,d u_1\,d u_2
\]
is a real Fock vector with all moments finite.
At the fixed source point, the determinant datum is supported on
invertible matrices at a selected split place. For its theta evaluation
\(L_h\), Section~\ref{sec:four-unitary-constant-terms} therefore gives
\(\sup_{h\in[Y]}|L_h(v)|\le C p_N(v)\). Writing \(u=(u_1,u_2)\), with the product measure \(d u\), gives
\[
 \int_{[Y]}\int |w(u)T(v_{u_1})L_h(v_{u_2})|\,d u\,dh
 \le C'\operatorname{vol}([Y])\,p_{N'}(w)<\infty
\]
for a sufficiently large weighted absolute moment \(p_{N'}\).
The tensor kernel product therefore identifies the
inner integral with the assumed zero period of \(w_2\) at each
outer point. By the absolute unfolding of
Section~\ref{sec:marked-mixed-absolute-summability}, integrating
these zero inner periods gives a zero coefficient for every upper
real vector.

Off the negative real class, that vanishing requires a
separate argument for arbitrary real vectors. If the
orbit is nonempty, choose a real place where the
nondegenerate span of the basis vectors contains a positive vector.
By a unitary change of coordinates take this vector
to the first positive coordinate of the target.
In the smaller mixed Fock space the source \(Y\)
has positive and negative dimensions
\(p_Y=2k+1\) and \(q_Y=1\), respectively. The target
has \(b+q_Y\) negative coordinates, where \(b=2k\).
Its real determinant exponent after the source slice
is \(m_\tau=k+1-\mu_\tau\le1\).

Fix a point of the signed polynomial Fock coordinates.
Choose a unit covector \(r\) in the negative target coordinates
which kills the negative projections of the \(b\) basis columns and the conjugates of the \(q_Y\) evaluation
columns with negative source sign. There are at most
\(b-1+q_Y\) independent conditions, since the span of the basis vectors
contains the first positive coordinate. Hence such \(r\)
exists.

The negative line corresponding to \(\bar r\)
is orthogonal to the basis, so the circle rotating it
by \(\bar\eta\) lies in the basis stabilizer and the
adapted real maximal compact.
The negative-block vacuum multiplier and the twist
give together \(\eta^{p_Y-m_\tau}\). In the signed
polynomial coordinates the components along this
line scale by \(\bar\eta\) on the negative source
columns and by \(\eta\) on the positive source
columns.

The former components vanish at the
chosen evaluation point. If a polynomial vector
is invariant under the stabilizer's compact
subgroup, its evaluation at this point is
therefore the mean on this circle of a
polynomial in \(\eta\) all of whose exponents
are at least \(p_Y-m_\tau>0\).
This mean is zero. As the point was arbitrary,
there is no invariant polynomial vector.
The compact group preserves each homogeneous polynomial subspace.
Finite Hermite sums converge in every Schwartz seminorm, and the
compact average acts continuously in these seminorms. Its vanishing
on polynomials therefore gives its vanishing on every Schwartz vector.

Unfold the Fourier term over the rational basis
stabilizer as in the self-dual calculation.
Disintegrate through the adelic stabilizer and
average over the compact subgroup just used,
conjugated back to the given basis.
Right multiplication by the compact subgroup
preserves the stabilizer Haar, since the modular
character is trivial on compact groups.
The mixed-model slice commutes with this
stabilizer action at the chosen vector, with
the lower source rank twist. Thus its compact
average vanishes by the Fock calculation.
The coefficient therefore vanishes off the negative
class for an arbitrary upper real vector. If no
rational basis realizes the index, it is an empty sum.

Apply the primitive coefficient argument of
Section~\ref{sec:selfdual-fourier-integral-extension} to the large
period alone, taking the small functional in the equivariant
difference to be zero. The preceding two cases give the required
vanishing at every self-dual test. Hence the large period vanishes
at every point for every upper real vector and standard covector datum.
To descend this vanishing, take any proposed lower
period \(I\) and the common real bump section on
the cone, whose scalar is \(B(s)>0\) for every real \(s\).
The positive-sign Mellin integral for \(s>1\) is
\[
       d_\nu|\alpha_0|^s Q_S^{s-1/2}
                     L^S(s,\nu)B(s) I,\qquad d_\nu\ne0 .
\]
Its left side is holomorphic in \(s\) by the two
Poisson summation formulas and absolute integrability established
in the plane-removal proof.

The right side is holomorphic on \(\Re s>-k\) by
Tate's continuation theorem \cite[\S\S4.4--4.5]{TateThesis};
the compact annulus defining \(B(s)\) gives an entire factor.
The identity theorem therefore extends the equality to this
half-plane. At each needed integer \(s=e+1>-k\) this
Hecke factor is nonzero. For \(s>1\) the Euler product
converges absolutely; at \(s=1\) use the nonvanishing argument
following the definition of \(B(s)\) above. For \(s\le0\) the
infinity factors are \(\Gamma_{\mathbb C}(s+\mu_\tau)\)
and \(\Gamma_{\mathbb C}(1-s+\mu_\tau)\) at the two
reflected points. Their arguments are positive,
and the Hecke functional equation reduces the assertion
to nonvanishing at \(1-s\ge1\) for the dual character.

The Euler factors removed at \(S\cup\bar S\)
are already the ramified factors in that equation.
By the upper vanishing the left side is zero at
\(s=e+1\), so \(I=0\).
Apply this at the successive \(2k+1\) planes from
\((H^{2k}\perp Y,J^-\perp Y)\) to \((J,0)\).
The successive lower defects are \(k,k-1,\ldots,-k\), so the
smallest argument used in the continued positive formula is
\(s=1-k>-k\). Whenever \(s\le0\) in this list,
\(s+\mu_\tau\ge1\) and \(1-s+\mu_\tau\ge1+\mu_\tau\)
at every infinite place. At the bottom choose the source point \(1\), the real vacuum,
and the identity covector array \(p=I_{2k}\) in the given order.
The zero Hom space has just one rational point and its finite
factor is \(\chi^{-1}(\det I_{2k})=1\). Its period is therefore
the positive volume of the rank-zero quotient. This contradiction proves
the required nonvanishing of some \(I_{Y,\nu}(z)\).

Fix a vector \(z\) on \((Y,Y)\) for which the ratio is
positive at one admissible \(\nu\). The standard exchange
constructed by \eqref{eq:period-open-orbit-scalar}--\eqref{eq:plane-removal-ratio}, allowing its scalar to vanish,
applies at \((J,J,0)\) and \((J,0,J)\), with defects \(k\)
and \(-k\). At the latter triple the upper target
\(J^-\perp H\perp J\) is split: the diagonal and antidiagonal in
\(J^-\perp J\) are complementary rational isotropic subspaces.
In the common finite unimodular coordinates of the two copies of \(J\),
choose an integral \(c\) with \(c+\bar c=1\). The integral trace is
surjective at split and unramified quadratic places, including those
above two. The two isotropic spaces with columns \((u,u)\) and
\((-cu,(1-c)u)\) have cross pairing \(\langle u,v\rangle_J\);
their block change of basis has determinant one. This gives an
integral hyperbolic decomposition of the original finite lattice.
Its \(2k+1\) plane removals end at the zero target with
\(e=-k\), using \(L_\nu^\sharp(k)\) in
\eqref{eq:plane-period-local-norm}. Use the real image under the first map as the argument of
the second, before varying \(\nu\).
In both applications \(N=2k\). For \(b=0\) the empty Gram
matrix is nondegenerate, with determinant one. The two shift
spaces and the central Fourier quotient for this block are
singletons, so the unique coefficient is the function itself.
The real slice uses \(B\in\mathrm{GL}_0=\{1\}\), and the
finite matched pair is
\[
 \Phi(X)=\mathbf1_{\mathrm{GL}_N(O_S)}(X)\chi^{-1}(\det X),
 \qquad \Psi(0)=1 .
\]
The open orbit quotient in \eqref{eq:period-open-orbit-scalar}
is then a point; its quotient measure and the inner \(U(0)\)
measure together give the original ambient Haar. For \(a=0\)
the top Fourier index has size \(b=N\); the zero target occurs
only after the last removal. Taking \(p=I_N\) gives
\[
 \Phi(0)=1,\qquad
 \Psi(Y)=\mathbf1_{\mathrm{GL}_N(O_S)}(Y)\chi^{-1}(\det Y).
\]
Each displayed pair spans the integral matched pairs at its endpoint,
by determinant covariance on \(\mathrm{GL}_N(O_S)\). The zero
Hom space has one rational term, and integration over \([U(0)]\)
contributes the original mass \(v_0=\operatorname{vol}([U(0)])\).

The adjoint conversion to the original small quotient below
applies to the preliminary identity for either sign of the defect,
including when its scalar vanishes. Use the original \((J,J)\)
real vector and the same square determinant datum in both
applications, with \((\alpha,\alpha')=(1,\gamma)\).
Write \(K_\nu=K_{J,J}^{\gamma,\gamma}\) for this kernel.
In the \((J,J,0)\) identity,
\[
 K_{J,J}^{\gamma,1}(g,h)=\gamma(\det g)K_\nu(g,h).
\]
The zero-source kernel contributes the same \(\gamma(\det g)\)
times the quotient mass \(v_0\). Cancel this character.
In the \((J,0,J)\) identity the small kernel is \(K_\nu(h,g)\)
and the rank-zero target kernel with characters \((\gamma,1)\)
is the fixed scalar coordinate \(\zeta_0\). With fixed real constants
\(B,C\), fixed zero-space scalar \(\zeta_0\) and positive
zero-group quotient volume \(v_0\), they read
\begin{align*}
 \int_{[J]}K_\nu(g,h)\,dh&=c_+v_0,
 & B|c_+|^2&=M_\nu(k)R_{Y,\nu}(z),\\
 c_-\int_{[J]}K_\nu(h,g)\,dh&=v_0\zeta_0,
 & C|c_-|^2&=M_\nu(-k)R_{Y,\nu}(z).
\end{align*}
On the compact product \([J]^2\), the theta kernel is continuous
and bounded: over compact sets of representatives its finite
translates form a finite set and its real Schwartz seminorms are
uniformly bounded. Write \(V_J=\operatorname{vol}([J])\) in the
original quotient measure. Integrating in the two orders gives
\[
 c_-c_+ v_0 V_J
  = c_-\!\int_{[J]^2}K_\nu(g,h)\,dg\,dh
  =v_0\zeta_0 V_J .
\]
Since \(v_0V_J>0\), this gives \(c_+c_-=\zeta_0\).
Multiplication, using \(M_\nu(k)M_\nu(-k)=1\), gives
\[
                     R_{Y,\nu}(z)^2=BC|\zeta_0|^2.
\]
Its initially positive value is therefore independent of
\(\nu\).

An equal-rank step from rank \(2j\) to rank \(2j+2\)
uses \eqref{eq:plane-removal-constant-terms} on the standard equal-rank determinant datum.
The larger period is constant, hence equals its normalized
constant term. For every given lower vector a real
isotropic-line bump supplies the same upper cone section
before \(\nu\), normalized by its positive real integral
at \(s=j+1\). Equations \eqref{eq:plane-period-local-norm}--\eqref{eq:plane-removal-ratio} say that the ratio at
the upper vector is a fixed positive multiple of the
lower ratio.

Iterate through \(q(W)\) planes. Identify the
resulting marked space with \(W_0\) by the rational
Hermitian isometry and changes of adelic basis in the
marked model. The rational group, adelic compact
normalization and quotient Haar are transported, and the
constant period changes at most by a phase. The rational
isometry follows from Landherr's theorem
\cite[pp.~246--247]{LandherrHermitian}, since the signatures and the
finite local marked forms agree. This gives a single \(z_0\) for
which \eqref{eq:period-invariant-value} is a fixed positive \(R_0'\).
If the admissible character family is empty the assertion
has no instances and a vacuum can be chosen.

\medskip
\noindent\emph{Return to the original small quotient.}
The standard small comparison uses \((W,U^-)\).
Let \(c_f\) be the fixed integral unit of norm \(-1\)
in the finite Weil model. In the scaled finite
coordinates the adjoint is \(B\mapsto c_fB^*\);
at infinity it is the signed adjoint. It gives the
rational involution \(B\mapsto J_W^{-1}B^*J_U\)
on the corresponding rational maps.
The opposite Hermitian sign cancels the sign from
adjunction in the Heisenberg form. The adjoint preserves
the finite vacuum lattice and the real Gaussian, so the
two normalized theta distributions differ by a phase.
Indeed, in a rational Schr\"odinger polarization, rational
modulation and translation characterize the distribution
as a multiple of the sum over the rational points.
The normalized mean square on vacuum translates fixes the
absolute value of that multiple.

For characters \((a_1,a_2)\) on \((U,W)\), the flipped
characters on \((W,U^-)\) are
\[
       (a_2^{-1}\upsilon^N,\ a_1^{-1}\upsilon^b).
\]
The real complementary-minor identity and the finite
elementary divisors give the multiplier ratio
\[
 \frac{\upsilon(\det h)^N}{\upsilon(\det g)^b},
 \qquad (h,g)\in U(U)\times U(W).
\]
The absolute determinant powers cancel because the
unitary determinants have norm one. For a matched column
datum \(\Psi\), replacing the finite \(c_fB^*\) by \(B^*\)
changes the value by the unit constant
\(\chi((c_f)_S)^b\), by the right covariance proved above.

The rational groups of \(U\) and \(U^-\) have the same
matrix realizations, since their marked points differ by a
scalar. Their compact subgroups and Haar normalizations
likewise coincide. Thus the original small integral is
related by a unit scalar and no volume ratio. More
precisely, starting with \((\gamma,\gamma)\) on
\((U,W)\), the standard small period obeys
\[
 \gamma(\det g)\Theta_{\rm small}(g)
   =\varepsilon_{\rm ad}\int_{[U]}
        K_{U,W}^{\gamma,\gamma}(\Psi,y;h,g)\,dh,
      \qquad |\varepsilon_{\rm ad}|=1 .
\]
On the standard large side, multiplication by
\(\gamma(\det g)\) changes the characters from
\((\gamma,\gamma)\) to \((\gamma,1)\).

Absorb \(\varepsilon_{\rm ad}\) into the scalar in \eqref{eq:plane-removal-ratio}.
Since \eqref{eq:period-invariant-value} is \(R'_0>0\), the resulting scalar \(c_\nu\)
is nonzero, with
\[
                   |c_\nu|^2=(R'_0/D_{\rm final})M_\nu(t).
\]
Finally, the product of the two rank-specific space
characters equals \((\nu^{\rm bc})^{-1}\) precisely when
\(\alpha\alpha'=\gamma\). This follows by multiplying
the two powers of the splitting character and using
the surjectivity of \(x\mapsto x/\bar x\) on the norm-one
ideles, by local Hilbert 90, choosing units at the unramified
finite places.

For \(\mathfrak m=\prod_{w\in S}\mathfrak p_w^{e_w}\), reduce entries by
\[
 \rho:\prod_{w\in S}\mathcal O_w\longrightarrow
 R=\prod_{w\in S}\mathcal O_w/\mathfrak p_w^{e_w}.
\]
An element and its reduction are units simultaneously. Thus every
\(k\in\mathrm{GL}_N(R)\) lifts to an integral invertible matrix, by
lifting its entries at each place. Pull back each residue array by
\(\rho\) on integral matrices and extend by zero elsewhere.
On the support, the columns have an integral left inverse and the
covectors an integral right inverse, since they belong locally to
invertible completions modulo \(\mathfrak p_w\). In an integral
completion the matching identity follows by reduction, as the
character on units factors through \(\prod_{w\in S}k_w^\times\).
These locally constant functions are exactly the factors of the
two prescribed finite Weil data at \(S\), with their original vacua
off the split pairs. This proves the identity at the full exponents
\(e_w\).

Replacing \((1,\gamma)\) by
\((\alpha,\alpha')\) on the two middle groups multiplies
both kernels by \(\alpha(\det g)^{-1}\).
\begin{proposition}[Normalized period exchange]\label{prop:normalized-period-exchange}
Suppose \(a=b+2t\) with \(t\ge0\). For these spaces, Haar measures,
infinity weight \(\mu\), and real Schwartz vector \(y\) for
\((U,W)\), one can choose a real Schwartz
vector \(x\) for \((W,V)\) and
\(R'_0/D_{\rm final}>0\) before the split tame modulus and
character \(\nu\).
For every such modulus \(\mathfrak m\) with nonempty chosen split
support \(S\), and every admissible \(\nu\) whose tame character
on \(k_w^\times\) is nontrivial for every \(w\in S\), there is
a scalar \(c_\nu\ne0\) such that,
for all \(\alpha,\alpha'\) with \(\alpha\alpha'=\gamma\), all
matched arrays \((\Phi,\Psi)\) over \(\mathcal O_E/\mathfrak m\)
for its induced residue character, and every adelic \(g\),
\[
\begin{aligned}
 \int_{[V]}K_{W,V}^{\gamma,\alpha}(\Phi,x;g,h)\,dh
   &=c_\nu\int_{[U]}K_{U,W}^{\alpha',\gamma}(\Psi,y;h,g)\,dh,\\
 |c_\nu|^2&=(R'_0/D_{\rm final})M_\nu(t).
\end{aligned}
\]
\end{proposition}

\subsection{The finite extension of the period identity}
\label{sec:marked-square-finite-extension}

\sectionopening{In this subsection, after the analytic exchange of
Proposition~\ref{prop:normalized-period-exchange}, finite Fourier inversion
gives an identity on the entire matrix space. We determine the
resulting next datum, including the inverse determinant character and
its scalar.}

Let \(R=\mathcal O_E/(\pi_MQ(\xi))\), a product of finite
fields at the chosen split members, and let \(\chi\)
be the character of \(R^\times\) of the quotient
character. Extend multiplicative characters by zero
on nonunits. A paired residue datum on \(a\)-by-\((b+a)\)
matrices \(X\) and \((b+a)\)-by-\(b\) matrices \(Y\) is
supported, respectively, on the last \(a\) covectors of
\(k^{-1}\) and the first \(b\) columns of \(k\) for
\(k\in\mathrm{GL}_{a+b}(R)\), and satisfies
\[
                     \Phi(X)=\chi(\det k)\Psi(Y)
\]
on such pairs. The order of the covectors in this definition is
\(b,a\). The matched point data from the
measured square is the following. The scalar tested
composites \(P(X),P'(Y)\) on the prescribed four Hermitian spaces
satisfy
\[
 \begin{split}
 P(gX)&=\chi(\det g)P(X),\qquad
 P'(Yh)=\chi(\det h)P'(Y),\\
 \sum_Y\Psi(Y)P'(Y)&=c\sum_X\Phi(X)P(X)
                 \qquad\text{for paired data }(\Phi,\Psi).
 \end{split}
\]
Here the test functional in the top covector is arbitrary;
the scalar \(c\) is independent of it and of the
residue arrays. The first line is the finite
determinant covariance. The second line is the
measured identity for the paired data.

For the shallow triangle, \(i,n\ge0\) and \(i+n+2\le m\).
In column \(n\) the rank is
\(r+nt\). The two kept spaces at \((i,n+1)\) and
\((i+1,n+1)\) have rank \(r+(n+1)t\); the two
integrated spaces at \((i+1,n)\) and \((i,n+2)\)
differ by rank \(2t\). The negative counts on the
two diagonal pairs agree. For a stem entry with
excess parameter \(a_*\), its sign in covector \(o\) and
column \(j\) is
\[
                 (-1)^{o+a_*+\min(j,(a_*-o)_+)}.
\]
If \(a_*\le i+n+1\), the two column changes leave
both signs unchanged.

If \(a_*\ge i+n+2\), both
signs change and they were opposite. All added
entries are positive. The common negative count is
at most \(2r<r+(n+1)t\). Moreover the positive
weight of the inverse quotient is
\((n+1)\Delta\), greater than \(r+(n+1)t\).
These are the rank, sign and weight inequalities for
the exchange. In the reversed square interchange the
two roles of the diagonal pairs. The two integrated
ranks now agree, so the rank defect is zero.

Write \(u=\upsilon|_{U(1)}\) and
\(\mu_j=\mu_0(u^{-\Delta}\chi_M)^j\). The horizontal
and left-pair determinant twists at ranks \(p,q\)
in the square respectively have factors
\[
  \mu_{i+n+2}\xi^{i+n+2}u^{\lfloor p/2\rfloor},
  \qquad
  \mu_{i+1}^{-1}\xi^{-(i+1)}u^{\lceil q/2\rceil}.
\]
The second is the inverse of the first-column
character at rank \(q\), multiplied by \(u^q\).
Since \(p+q=2(r+(n+1)t)\), its product with the
first is the rank twist of
\((\mu_{i+n+2}/\mu_{i+1})\xi^{n+1}\).
In the split Weil characters the two rank
corrections therefore cancel, leaving the base
change of that quotient. The paired finite
determinant character is its inverse.
The individual lift indices satisfy \(1\le i+1<i+n+2\le m\),
and the quotient has exponent \(1\le n+1\le m-1\).
Thus it is nontrivial at every old and new chosen place
by the order constraint for powers up to \(m\).
Thus the finite character used above is exactly
the one on \(R^\times\) of the marked square.

\subsubsection{Fourier transform in the complementary blocks}
\label{sec:period-finite-fourier-blocks}

\sectionopening{In this subsection, we calculate the finite transform for the exchange identity in Proposition~\ref{prop:normalized-period-exchange}.}

Write \(X=(X_1,X_2)\) and \(Y=\binom{Y_1}{Y_2}\)
with square blocks \(X_2,Y_1\). For a fixed
\(w\in M_{a,b}(R)\) use
\[
 \Phi(X)=\chi^{-1}(\det X_2)\,
             \mathbf1_{\{X_2^{-1}X_1=w\}},
 \qquad
 \Psi(Y)=\chi^{-1}(\det Y_1)\,
             \mathbf1_{\{-Y_2Y_1^{-1}=w\}},
\]
defined to be zero if their square block is not
invertible. These functions are paired. For supported
pairs \(XY=0\). For a given \(k\), \(Y_1\) is invertible
if and only if \(X_2\) is invertible, by complementary
inverse blocks. When they are invertible, block
elimination gives
\[
 X_2^{-1} X_1=-Y_2Y_1^{-1},\qquad
             \det k=\det Y_1/\det X_2 .
\]
Conversely, a supported \(X\) is completed to the last
covectors of an inverse by adjoining a complementary covector
basis, since \(X_2\) is invertible. A supported \(Y\)
is completed to a column basis in the same way.
The verification works over \(R\) factor by factor.

Using the covariance on each supported basis, the two
weighted sums reduce to
\begin{equation}\label{eq:triangle-square-block-test}
 |\mathrm{GL}_b(R)|P'\binom{I_b}{-w}
     =c\,|\mathrm{GL}_a(R)|P(w,I_a).
\end{equation}
For example \(Y=\binom{I_b}{-w}Y_1\); its character
cancels \(\chi^{-1}(\det Y_1)\) and every \(Y_1\)
contributes the same scalar. The left block is similar.

Now take the successive ranks \(N,N+t,N+2t\) at
the square. In the transposed-lift square \(Y\) has
\(N\) columns, \(X\) has \(N+2t\) covectors, and the
fixed outer blocks adjoined to each datum are the
original inclusions. The abstract sizes in the next
calculation are \(n=N+t\), \(a=N\), and \(b=t\). Write
\(p\) for a datum of size \(n\)-by-\(a\) and define
\begin{equation}\label{eq:triangle-exact-next-datum}
 p^+\begin{pmatrix}\eta&s\\0&I_b\end{pmatrix}
       =\frac{p(-\eta)}{|R|^{nb}},
 \qquad s\in M_{n,b}(R),
\end{equation}
with value zero on all other matrices. In the order
\(n,a,b\), the two full arguments are
\[
 Y=\begin{pmatrix}-\eta\\I_a\\0\end{pmatrix},\qquad
 X=\begin{pmatrix}I_n&\eta&s\\0&0&I_b\end{pmatrix}.
\]
To obtain them in \eqref{eq:triangle-square-block-test},
use the decomposed order \(a,(n,b)\) and take
\(w=\binom{\eta}{0}\).

Multiplying the covector argument by
\(\begin{psmallmatrix}I_n&s\\0&I_b\end{psmallmatrix}\)
introduces the displayed \(s\). This shear has
determinant one, so the covariance preserves the
tested value. Average over \(s\) and then sum with
weight \(p(-\eta)\) over \(\eta\). It follows that the
weighted sum of the lower composite at \(p\) times
\(|\mathrm{GL}_a(R)|\) equals \(c\) times the weighted
sum of the other composite at \(p^+\) times
\(|\mathrm{GL}_{n+b}(R)|\). Thus the weights on the
actual square are the orders at the two outer ranks, and the datum of the
next descent is exactly
\eqref{eq:triangle-exact-next-datum}. In column
notation the weights are \(w_n,w_{n+2}\).

For the forward square let \(k_{i,n}\) be the archimedean scalar
\(\kappa\) of Section~\ref{sec:four-unitary-real-projections} on
this square. It is independent of \(\xi\), and the paired-data
scalar is \(c=k_{i,n}/c_\xi\).
The two intermediate ranks differ by \(2t\). In
Proposition~\ref{prop:normalized-period-exchange} the real constant
is fixed, the old primes occur in both moduli, and each new place
contributes \(q_w^{t^2}\) to \(M_\nu(t)\). Thus
\[
 \frac{|c_\xi|^2}{|c_1|^2}
     =q_\xi^{t^2}Q_{i+1,i+n+2}(\xi)^2,
\]
where \(Q_{i+1,i+n+2}\) is the product over the critical points
\(1,\ldots,t\) of the absolute ratios for the quotient character
at \(\xi^{n+1}\). For a nonzero original source space,
\eqref{eq:chain-gram-propagation} gives \(k_{i,n}\ne0\), and
\(\beta'_{i,n}=\overline{c_\xi/k_{i,n}}\) has the same
squared-modulus ratio.

\indent{\it Fourier extension for the reversed square.}
Write \(\mathcal F p(Z)=\sum_X p(X)\psi(\operatorname{tr}(ZX))\)
for the unnormalized matrix Fourier transform with
the original primitive additive character of \(R\).
For block \(Z=\begin{psmallmatrix}A&B\\C&D\end{psmallmatrix}\)
compatible with \eqref{eq:triangle-exact-next-datum},
character orthogonality gives
\[
  \mathcal F(p^+)(Z)=
       \mathbf1_{\{C=0\}}\mathcal Fp(-A)\,
                                     \psi(\operatorname{tr}D).
\]
Indeed the trace in the Fourier phase is
\(\operatorname{tr}(A\eta)+\operatorname{tr}(Cs)
+\operatorname{tr}(D)\). The mean over \(s\) is zero
unless \(C=0\), by primitivity and the matrix trace
pairing. The change of variable \(\eta\mapsto-\eta\)
accounts for the sign.

\subsubsection{The finite determinant Gauss sum}
\label{sec:period-finite-determinant-sum}

\sectionopening{In this subsection, we evaluate the determinant factor in Section~\ref{sec:period-finite-fourier-blocks}.}

We use the following exact determinant Gauss sum over a
residue field \(k\) of size \(q\). If a function \(f\)
on \(M_b(k)\) transforms by the nontrivial character
\(\chi(\det g)\) under left multiplication, it is zero
on singular matrices. A singular matrix has a left
stabilizer with arbitrary determinant, obtained by
scaling a line complementary to its image. Thus
\(f(D)=\chi(\det D)f(I_b)\) on all matrices with
the zero extension convention.

The additive Fourier
transform of \(\chi\circ\det\) transforms by the inverse
determinant character on the opposite side. It is
also zero on singular matrices, using their right
stabilizer. Consequently it equals
\(\mathcal G\,\chi^{-1}\circ\det\), where
\(\mathcal G\) is its value at \(I_b\). In the normalization
\(\mathcal F f(Y)=\sum_D f(D)\psi(\operatorname{tr}(YD))\),
Average the defining sum for \(\mathcal G\) over left
multiplication by upper unitriangular \(u\). This preserves
\(\chi(\det D)\), while
\(\operatorname{tr}(uD)=\operatorname{tr}D+\sum_{i<j}u_{ij}D_{ji}\).
The average kills every matrix with a nonzero entry below the
diagonal. The upper triangular invertible matrices give
\[
 \mathcal G=q^{\binom b2}
    \left(\sum_{t\in k^\times}\chi(t)\psi(t)\right)^b ,
\]
the full-rank case of \cite[Theorem~2.1]{LiHuMatrixGauss}.
Parseval for the unnormalized Fourier transform on
the \(b^2\)-dimensional matrix space gives
\[
                   |\mathcal G|^2=q^{b^2}.
\]
The original modulus is squarefree, and the quotient character is nontrivial in each field factor,
because its old and new tame powers have full support.
The additive character is primitive in each factor.
Taking products proves the same formula with \(|R|\)
in place of \(q\).

In the reversed square the abstract block sizes are
\(n=N\), \(a=N+t\), \(b=t\). Thus the two
linear-group orders in \eqref{eq:triangle-square-block-test}
are equal after the shear extension, since \(a=n+b\).
Put \(p_*=\mathcal F(\bar p)\). In the sum weighted by
\(\mathcal F(\overline{p^+})\), the last formula leaves
only matrices with lower-left block zero. At fixed
\(\eta,s\), the tested value as a function of the
lower-right block \(D\) transforms by
\(\chi(\det g)\) under \(D\mapsto gD\), by applying
\(\operatorname{diag}(I_n,g)\) to the whole covector argument.

The sum over \(D\), with its Fourier phase, is therefore
\(\mathcal G\) times the value at \(D=I_b\).
The extra factor \(|R|^{nb}\) converts the unrestricted
sum over \(s\) into the mean in \(p_*^+\). Hence
\[
 \sum_X \mathcal F(\overline{p^+})(X)P(\iota,X)
     =\mathcal G|R|^{nb}\sum_X p_*^+(X)P(\iota,X),
\]
where \(\iota\) is the fixed inclusion adjoined to the
covector argument. The squared modulus of the coefficient
here is \(|R|^{b(b+2n)}\). Combining it with the
paired-data law for \(p_*\) gives the reversed
commutation coefficient with the additional inverse
factor \((\mathcal G|R|^{nb})^{-1}\). The remaining
paired-data scalar for that square has twist-independent
modulus because its two middle ranks agree, and the
critical product is empty. Thus the reversed
commutation scalar has modulus a fixed constant times
a fixed half-integral power of \(q_\xi\).

\indent{\it Matrix reversal in the original two bases.}
Let \(S,T\) have ranks \(u,v\), and let
\(R=\mathcal O_E/\mathfrak m\) have the original selected
split support. Denote by \(K_{S,T}^{a,b}(D,P;g,h)\)
the theta kernel with residue datum \(D\) and real
Fock polynomial \(P\). Write
\(\psi_0(\bar x)=\psi_f(j_{\rm W}\alpha_f\bar\alpha_f
x/t_{\mathfrak m})\), where \(t_{\mathfrak m}\) is the
chosen generator on this support. Let
\(s_{\mathfrak m}=\overline{t_{\mathfrak m}\alpha_f}/
(t_{\mathfrak m}\alpha_f)\) at the finite places.
With the unnormalized matrix Fourier transform
\[
 \widehat{\bar D}(Z)=
       \sum_{X\in\operatorname{Mat}_{v\times u}(R)}
           \overline{D(X)}\,\psi_0(\operatorname{tr}(ZX)),
\]
the exact kernel identity is
\[
 \overline{K_{S,T}^{a,b}(D,P;g,h)}
   =\tau_{\mathfrak m}
      K_{T,S}^{b,a}(\widehat{\bar D},\operatorname{flip}(\bar P);
                                                  h,g s_{\mathfrak m}),
 \qquad
 |\tau_{\mathfrak m}|^2=|R|^{-uv}.
 \tag{MR}\label{eq:display-mr}
\]
The signed real transpose is the line calculation on each
coordinate, \(X_{i,j}\mapsto-s_jt_i X_{j,i}\) for the
respective source and target signs.

First conjugate with the source replaced by \(S^-\).
Negating the Hermitian form negates the symplectic form
on \(\operatorname{Hom}(S,T)\), so conjugation intertwines
the Heisenberg actions with the two opposite central
characters. In the chosen coordinates the real sign of
every variable changes, so conjugation replaces its
holomorphic polynomial coefficients by \(\bar P\) on the
opposite signs. At the finite places the coordinate change
is multiplication by \(u_0^{-1}\), for the fixed unit
\(\bar u_0u_0=-1\).

Its preservation of the integral boxes
changes \(D(X)\) to \(\overline{D(u_0^{-1}X)}\).
The two determinant weights become
\(a^{-1}\upsilon^u,b^{-1}\upsilon^v\).
These powers are the change from each split Weil
normalization to its complex conjugate: the underlying
splitting character of \(E^\times\backslash\mathbb A_E^\times\)
is conjugated to its inverse, while the fixed standard
splitting on a rank \(h\) space contributes \(\upsilon^h\).
The rational matrices coincide under passage to \(S^-\)
when the coordinate change is undone. Equivariance for
rational Heisenberg translations identifies the transported
functional with a scalar multiple of the normalized theta
functional. To determine the modulus, write \(J\) for the
unitary or antiunitary transport. It carries the rational
translation lattice onto the new one and preserves probability
Haar on the quotient. In the self-dual Schr\"odinger measures,
\[
 \int |\theta'(\rho'(x)Jv_0)|^2\,dx
    =\|Jv_0\|^2=1 .
\]
Indeed, integration in the modulation variable gives the
sum of squared Schr\"odinger values by Parseval and integration
in the displacement variable unfolds this to their squared
norm. The same identity holds for the original unit vacuum.
Consequently the scalar has modulus one. The adjoint
transport below has the same property before the finite dilation.

Next apply the Hermitian adjoint on the opposite-source
pair, which returns to the original \(S\) as the second
space. In rational coordinates it is
\(X\mapsto J_{S^-}^{-1}X^*J_T\), a bijection of the rational
matrix sets. The signed real transpose and the original
finite basis scalar are the entrywise transports in the
line calculation. On the original source group the basis
scalar moves the finite argument by
\(\bar\alpha_f/\alpha_f\). Swapping again inverts the
determinant weights and inserts the same respective rank
powers, so the two weights are now \(b,a\).

To verify the finite factor, use a point indicator at
\(X_0\) after the opposite-source transport. Its pre-dilation
vacuum displacement has box \(X-X_0/t_{\mathfrak m}\)
integral at the selected places. The split source
dilation by \(t_{\mathfrak m}^{-1}I_u\) gives the box
\((X-X_0)/t_{\mathfrak m}\) integral. In rank \(u\)
the determinant norm of the dilation is \(|R|^u\).
The split Weil factor is its \(v/2\)-power, giving
squared modulus \(|R|^{uv}\) for the multiplier from
the displaced vacuum to the point datum.

The Hermitian transpose sends the displacement to the
conjugate places, where the Heisenberg relation turns it
into multiplication on the original integral box by
\(\psi_0(\operatorname{tr}(Z(-\bar u_0)X_0))\).
This is the entrywise trace pairing, so the computation
for one column extends to the full matrix without a second
measure factor on the conjugate split side. The normalized
theta transport under adjoint is a unit phase. The source
dilation moves to the group argument and combines with
the basis scalar, giving precisely \(s_{\mathfrak m}\).
Solving for the original kernel inverts the displacement
multiplier, giving the stated value of \(|\tau_{\mathfrak m}|^2\).

Finally sum the point identities with coefficients
\(\overline{D(u_0^{-1}X_0)}\). The substitution
\(X_0=u_0X\) cancels the shift in the additive character
because \(-\bar u_0u_0=1\). This gives exactly
\(\widehat{\bar D}\) under the unchanged primitive character
\(\psi_0\), proving \eqref{eq:display-mr}.
For the two tested adjoint identities use \eqref{eq:display-mr} on the two
left-pair kernels, then trade the reversed polynomial for
the distinguished reversed joint harmonic by the fixed
real edge convolution. In the first comparison the tested
factor is \(\tau_{\mathfrak m}\bar k_0\), and in the second
it is \(\tau_{\mathfrak m}^{-1}k_1\), with the relevant
ranks in \(\tau_{\mathfrak m}\) on each edge. Both \(k_j\)
are independent of the finite modulus and data. In
\eqref{eq:chain-terminal-gram} these two factors are read at
\(R=R_0\). Their product with the reversed-square factor
has squared modulus \(C|R_0|^{t^2}\), with \(C\ge0\)
independent of the twist.

\section{The leading coefficient and the four-block test}
\label{sec:four-block-coefficient}

\sectionopening{In this section, we estimate the leading Taylor coefficient on the prescribed Weyl lattice
and construct the four-block test. The reference norm determines the
normalization of the critical ratios in Section~\ref{sec:common-critical-twist}.}

\subsection{A lower bound for a coefficient in twelve coordinates}
\label{sec:marked-twelve-sharp-coefficient}

\sectionopening{In this subsection, the four-block test of Section~\ref{sec:v2-four-block-main-numerator}
requires the leading Taylor coefficient from its first twelve
coordinates. We compare this coefficient with its Weyl norm in the
prescribed lattice and normalization.}

Write \(V_0=s_{\rm vac}\), \(\Lambda_{12}=\mathfrak a_0^{12}\), and
\(\delta=\bar\pi_M\). Use the original \(12\)-coordinate
Weil vacuum \(v\). The Taylor map \(\mathcal T\) includes
the scale \(\pi_Ms_{\rm jet}\).
For nonnegative integers \(\lambda_\tau\) satisfying
\(\kappa_\tau\le\lambda_\tau\le\kappa_\tau+x^{42}\), put
\[
 n_\#=\lceil6b/k\rceil,\quad
 B_\tau=\prod_{j=1}^{n_\#}((\lambda_\tau-n_\#)_++j),
 \qquad P_p=\sum_\tau S_p(\kappa_\tau,\tau).
\]
We construct one nonzero \(t_0\), depending on the
datum and the \(\lambda_\tau\), with
\[
 \log|\sigma t_0|\le fmb/k\qquad\text{for every }\sigma.
\]
At each embedding above a prime \(p\), we will find
an exponent \(\alpha\) satisfying
\[
 \sum_c\alpha_{\tau,c}=\lambda_\tau
\]
and a residue cell \(x_0\bmod\pi_M\) with indicator \(I_{x_0}\)
such that
\begin{equation}
 v_p\!\left(\frac{V_0^{12}}{t_0}
      \prod_\tau\lambda_\tau!\,
       [Z^\alpha]\mathcal T I_{x_0}\right)\le P_p.
 \label{eq:marked-rank-twelve-sharp}
\end{equation}

\begin{lemma}[Field of definition of the coefficient test]\label{lem:normalized-elliptic-jet-base-change}
For every residue cell \(x_0\) and multi-index \(\alpha\), the coefficient
\(c_{\alpha,x_0}=V_0^{12}[Z^\alpha]\mathcal T I_{x_0}\) is algebraic.
For any embedding \(\iota:\overline{\mathbb Q}\hookrightarrow\mathbf C_p\),
its image is the coefficient obtained from the corresponding CM sections
using the base-changed invariant differential, torsion translations and
finite character sums.
\end{lemma}

\begin{proof}
Work over a number field defining the CM elliptic curve, its invariant
differential, its CM action and the distinguished point \(t=-t\ne0\).
The bundle \(\mathcal O([t])\) is symmetric, its period sign has order at
most two, and its Hermitian form satisfies \(H(az,w)=H(z,\bar a w)\)
for \(a\in\mathcal O_K\). The section has value one at the origin.
Consequently its reduced theta series and its normalized torsion
translates have algebraic coefficients in the logarithm coordinate
\(z\) of this differential
\cite[Prop.~2.1 and Thm.~2.9 in the authors' version]{BannaiKobayashiTheta}.
More precisely, let \(F\) be the field of definition above, enlarged
to contain \(K\). Since \(0\notin[t]\), the local equation at zero can
be taken to be \(1\); the normalized value there is \(1\).
For \(N_u u\in\Lambda_C\), set \(n=2N_u\), write \(\pi_C\) for the
uniformization and retain the division point
\(Q_u=\pi_C(u/(2n))\in C[4N_u^2]\). The symmetric line bundle and the
pair \((Q_u,2Q_u)\) determine the rational function
\(R_u\in F(C[4N_u^2])(C)\) given by
\[
 R_u(\pi_C(v))
   =\frac{(U_u^M\vartheta_C)(nv)}{\vartheta_C(nv)},\qquad
 (U_u^M\vartheta_C)(z)
   =e^{-\pi(z\bar u+|u|^2/2)/A_C}\vartheta_C(z+u)
\]
\cite[Cor.~2.4 and Lem.~2.7 in the authors' version]{BannaiKobayashiTheta}.
Indeed, the auxiliary trivialization at \(Q_u\) and its inverse enter
the symmetric translation together, so their scalar factors cancel.
Under \(\iota\), the curve, divisor and division point therefore give
the rational function \(\iota R_u\) on \(C^\iota\).
For the semicharacter \(\chi_C\) and \(\lambda\in\Lambda_C\), the
period law gives
\[
 U_{u+\lambda}^M\vartheta_C
   =\chi_C(\lambda)\exp\!\left(\frac{\pi(u\bar\lambda-\lambda\bar u)}
                                     {2A_C}\right)U_u^M\vartheta_C .
\]
The phase is a root of unity, since
\(\operatorname{Im}(u\bar\lambda)/A_C\in N_u^{-1}\mathbb Z\).
Let \(y_{\rm W}\) denote the affine coordinate in the Weierstrass
model with origin at infinity. The parameter at the analytic origin is
\(y(P)=y_{\rm W}(P+t)\), as in
Section~\ref{sec:marked-integral-sections-ordinary-jets}. It satisfies
\(y(0)=0\) and \(y'(0)=1\) in the invariant logarithm coordinate.
Take \(g_u=y\) if \(\pi_C(u)=t\), when the translated divisor has a
simple zero at the origin, and \(g_u=1\) otherwise.
Theorem~2.9 of the same reference gives
\(g_u^{-1}U_u^M\vartheta_C\in F(C[4N_u^2])[[z]]^\times\).
Multiplication by \(g_u\) gives the translated series, including its
zero constant term when \(\pi_C(u)=t\), for every torsion order.

The forms in Lemma~\ref{lem:upper-cm-transport} satisfy
\[
 A_{k,i}(\pi_Ms_{\rm jet}Z)=
 \frac{\pi_Mp_F}{q_1}\sum_\tau\overline{\tau(\zeta_{q_1}^k)}Z_{\tau,i},
 \qquad p_F=s_0/u\in\overline{\mathbb Q}^{\times}.
\]
Here \(s_0\) has a power in \(K\), and \(u\) is obtained by taking a root
of the product of algebraic isogeny multipliers and discriminants in the
same lemma. The finite translates of its seed are products of the
preceding torsion series in these forms, up to roots of unity. This
holds at every finite translate by rational approximation modulo the
open stabilizer. Tensoring \eqref{eq:upper-CM-vacuum} twelve times
therefore gives the asserted algebraicity for every translate of
\(V_0^{12}v\).

On the residue group \(D\) at the prescribed places the identity
\[
 {\bf1}_{\bar x=x_0}=|D|^{-1}
         \sum_{\chi\in\widehat D}\chi(-x_0)\chi(\bar x)
\]
expresses the cell indicator times the vacuum as a finite combination
of its translates by the dual lattice. The perfect pairing is given in
Section~\ref{sec:twelve-coordinate-finite-pairing}. All coefficients
and substitutions in this expression lie in a number field. In the
model of Section~\ref{sec:marked-integral-sections-ordinary-jets}, let
\(x(Y)\in YF[[Y]]\) be the unique solution of
\(x^3+x-a_1xY-Y^2=0\). The invariant differential gives
\[
 z=\log_C(y)=\int_0^y\frac{dY}{1+3x(Y)^2-a_1Y}=y+O(y^2).
\]
In each degree, inversion of this series and substitution of
\(y(z/n)\) in \(R_u\) commute with every characteristic-zero embedding.
Thus the same translated section gives \(\iota(c_{\alpha,x_0})\) after
coefficient extraction.
\end{proof}

\smallskip
\noindent\textit{The one-variable tests.}
Use the marked integral parameter \(y=z+O(z^2)\)
and \(R=\mathcal O_{\mathbf C_p}\).
The formal group is integral: the translated identity
is the section \((0,0)\) of the good Weierstrass model,
and the group law transported by this section gives a
series in \(R[[y_1,y_2]]\). Differentiation preserves
\(R[[y]]\) since \(y'=1+3x^2-a_1y\).
Let \((\pi,q)\) be \((p,p)\) if \(p\) splits,
\((p,p^2)\) if it is inert, and \((\sqrt{-d},p)\)
if \(p=d\). Section~\ref{sec:marked-integral-sections-ordinary-jets}
gives \(y(az)\in R[[y]]\) for \(a\in\mathcal O_K\),
and the reduced order \(i(a)\) is at most \(a\bar a\)
when \(a\ne0\), by the unit torsion value of
\(\sigma(az)^2\) at \(t/a\).
For split \(p\), take a principal power
\(\mathfrak p^h=(a)\) of the chosen split prime.
Then \(a\bar a=p^h\), \(\bar a\) is a unit at the chosen embedding, and \(i(\bar a)=1\). Composition of reduced
parameter series gives \(i(p)^h=i(a)i(\bar a)\le p^h\).
Thus \(i(\pi)\le q\) in every case.

Average \(a^{-1}y(az)\) over \(a^{q-1}=1\). These
Teichm\"uller values are limits of CM integers at the chosen embedding, so the result \(T=y+O(y^2)\) is integral.
Root-of-unity covariance gives
\[
 T(\pi z)=\pi T(z)+b_1T(z)^q+
             \sum_{j\ge2}b_jT(z)^{1+j(q-1)},
 \qquad b_1\in R^\times ,
\]
where the reduced order bound gives the unit assertion.
This also works at \(p=2\), when \(q-1=1\).
For \(\varpi^{q-1}=-\pi/b_1\) put
\(\rho=v_p(\varpi)=v_p(\pi)/(q-1)\).
The coefficients of \(Y=T(\varpi z)/\varpi\) are
integral. Its equation is \(Y(\pi z)/\pi=Y-Y^q+\pi E(Y)\)
with \(E\in X^2R[[X]]\), and the recursion divides
in degree \(n>1\) by the unit \(1-\pi^{n-1}\).
Thus \(Y\equiv\sum_{j\ge0}z^{q^j}\pmod\pi\).

Put \(c_n=\max_{H\in R[[y]]}|n![z^n]H|_p\).
Since \(y=z+O(z^2)\), the ultrametric inequality gives
\[
 c_n=\max_{0\le i\le n}|n![z^n]y^i|_p,\qquad c_0=1.
\]
Thus one of the rational functions \(1,y,\ldots,y^n\) attains the maximum.
Integral differentiation
gives \(c_n\le1\), and the integral group law gives
\(c_{m+n}\le c_mc_n\) by taking the \(z^m w^n\)
coefficient of \(H(z+w)\) and multiplying by \(m!n!\).
Since \(T(z)=\varpi Y(z/\varpi)\) belongs to \(R[[y]]\),
\([z^n]T=\varpi^{1-n}[z^n]Y\) and \([z^{q^j}]Y\) is a unit.
Taking \(H=T\) and using Legendre's formula gives
\[
 c_{q^j}\ge p^{-\gamma_p(q^j-1)},\qquad
 \gamma_p=\frac1{p-1}-\rho .
\]
For \(n\ge1\), write \(q^j=an+b\) with \(0\le b<n\).
Submultiplicativity gives
\(c_{q^j}\le c_n^a\). Let \(j\) tend to infinity to get
\(c_n\ge p^{-\gamma_p n}\).
Consequently in each degree \(n\) some \(H\in R[[y]]\) has
\(v_p(n![z^n]H)\le\gamma_p n\).

Put \(g=-\log\theta\). The normalized pullback
\(\exp(a\bar a\,g(z)-g(az))\in R[[y]]\)
extends to limits of \((a,a\bar a)\).
For \(\delta'\in\mathbf Z_p\) approximate \(\delta'\)
by ordinary integers, obtaining the same assertion
with \(\bar a a=(\delta')^2\).
There are four elements of \(\mathbf Z_p\)
whose squares sum to \(-1\), by four squares
modulo \(p^u\) and compactness. Adjoin \(1\) and \(0\)
to this list to give \(\delta_0,\ldots,\delta_5\),
with \(\delta_0=1\), and \(\sum_c\delta_c^2=0\).
It follows that
\(\prod_{c=0}^5\theta(\delta_c z)\in R[[y]]^\times\)
by multiplying the six pullbacks.

\smallskip
\noindent\textit{The weighted Gram identity.}
Use the finite family \((w_i)_i\) in the trace-dual lattice
\(\mathfrak a_0=E\cap\alpha_{\rm W}\widehat O_E\),
whose positive integral multiplicities \(c_i\) satisfy
\[
 \sum_i c_i\tau(w_i)\overline{\sigma(w_i)}
       =M\delta_{\tau,\sigma},\qquad c_i\ge6fb.
\]
Combine the family of powers of \(\zeta_{q_1}\) and the family
constructed from the trace-dual basis in
Section~\ref{sec:marked-integral-sections-ordinary-jets},
before squaring either scalar. Their scalar
constants are \(q_1\) and \(h\) respectively, with
\((h,q_1)=1\). They can both be taken at most \(b\).
In the mixed basis the dual vectors are
\(\bar\beta^{\lceil\log_2q_1\rceil}b_i/\Phi'_{q_1}(\zeta)\),
with \(b_i\) the coefficients of \(\Phi_{q_1}(X)/(X-\zeta)\).
The bound for \(h\) follows from
\(\Phi_{q_1}(X)=\Phi_{q_0}(X^{q_1/q_0})\), which bounds
\(|b_i|\) by \(q_1 2^{q_0}\) at every embedding and gives
a lower bound \(c(q_0)q_1/q_0\) for the derivative there.
Thus \(h\) is polynomial in \(q_1,d^{\lceil\log_2q_1\rceil}\),
whereas \(b\) exceeds every fixed power of \(x\).
Put \(m_0=\lceil6fb\rceil\).
The scale \(M\ge b^{20}\) ensures
\(M-m_0(q_1+h)\ge q_1h\).
Write the left side as \(u q_1+v h\) with \(u,v\ge0\):
choose \(0\le v<q_1\) in the required residue class first.
Give each vector of the first family multiplicity \(m_0+u\)
and each of the second multiplicity \(m_0+v\). The two scalar
Gram matrices then add to \(MI\).

Write \(\mu_i(Z)=p_F\sum_\tau
\overline{\tau(w_i)}Z_\tau\). At every coefficient embedding these forms
have integral coefficients by the period-factor
valuation. At least one \(\mu_i\) has only unit coefficients.
At weight embeddings outside \(\beta\)-primes use the
vector \(1\). At the primes over \(\beta\) use the vector
\(\zeta\bar\beta^{\lceil\log_2q_1\rceil}/\Phi'_{q_1}(\zeta)\).
This is \(\zeta e_{f-1}\) in the notation of
Section~\ref{sec:marked-integral-sections-ordinary-jets}, since the
top coefficient of \(\Phi_{q_1}(X)/(X-\zeta)\) is \(1\). Its entry
in the family of translates survives the replacements at \(k=0\).
The denominator cancels the period factor in valuation.
Either case applies to all weight embeddings together,
since their restrictions to \(K\) are equal.
At an inert prime the \(\mu_i\) span the coordinate forms
integrally up to a unit, by the powers basis and its
Vandermonde determinant, since \(p\nmid q_1\).

Put
\(\Theta(Z)=\prod_i\theta(\mu_i Z)^{c_i}\) and let
\(\mathcal A\) be the integral power series in
\(y(\mu_i Z)\). For a degree vector \(\nu\) write
\(q_N(\nu)\le u\) if some coefficient of combined degree
\(\nu\) in a product of \(N\) independent copies \(H\Theta\),
\(H\in\mathcal A\), has valuation at most \(u\).
Products on distinct copies add bounds. An integral linear
substitution of copies within each coordinate preserves the
combined degree, and each new coefficient is a finite
integral combination of the old ones.

For the six-copy general bound,
\(U(Z)=\prod_{c=0}^5\Theta(\delta_c Z)\) is a unit of
\(\mathcal A\) by the one-variable identity. In the
first copy take \(H=H_1(\mu_{i_0}Z)/U(Z)\) with
\(\mu_{i_0}\) the unit form, and in the other five take
\(H=1\). Substitute \(Z_c=\delta_c Z\). The product
becomes \(H_1(\mu_{i_0}Z)\), whose coefficient is obtained
from the one-variable test and multinomial formula.
Thus
\begin{equation}
 q_6(\nu)+v_p(\nu!)\le\gamma_p|\nu|,
 \qquad \nu!=\prod_\tau\nu_\tau!.
 \label{eq:marked-twelve-six}
\end{equation}
At inert \(p\), the spanning property also gives
\(q_6(\nu)\le0\): multiply the integral series with
linear terms \(Z_\tau\), to powers \(\nu_\tau\), by
\(\Theta\). The lowest term in total degree is the
desired monomial with unit coefficient.

\subsubsection{The inert expansion and valuation}
\label{sec:twelve-coordinate-inert-expansion}

\sectionopening{In this subsection, we apply the original expansion of Section~\ref{sec:exceptional-charged-jet} to the coefficient in twelve coordinates.}

The inert marked normal form has
\(\Theta(\varpi Z)=W(Z)\exp(K\Xi(Z))\),
\(K=\varpi^{p+1}/p\), with \(W\) an integral unit
and \(\Xi\) reducing modulo \(p\) to
\[
 \sum_{e\text{ odd},\,j\ge0}\lambda_{e,j}
       \left(\sum_\tau Z_\tau^{p^e} Z_{-p^e\tau}\right)^{p^j},
 \qquad \lambda_{e,0}\in R^\times.
\]
Equation~\eqref{eq:cm-inert-leading-unit} gives the unit coefficient
on the original elliptic curve for every inert \(p\). For odd \(e>0\), put \(u_e(\tau)=-p^e\tau\). Since
\(p\nmid dq_1 M\), the completions of \(E\) above \(p\)
are unramified and the \(w_i\) are integral there.
Frobenius on the cyclotomic factor raises \(\zeta_{q_1}\) to
\(\zeta_{q_1}^p\); on \(K\) it induces conjugation.
Hence \(\overline{\tau(w_i)}^{p^e}\equiv
u_e(\tau)(w_i)\pmod{pR}\) at the chosen embedding. The
weighted Gram identity gives
\[
 \sum_i c_i\mu_i(Z)^{p^e}\mu_i(Z)
 \equiv M p_F^{p^e+1}\sum_\tau Z_\tau^{p^e}Z_{u_e(\tau)}
                       \pmod{pR[[Z]]}.
\]
At \(j=0\) the coefficient is therefore multiplied by the unit
\(M p_F^{p^e+1}\).

Let selected starts \(\tau\) have odd exponents \(e_\tau\)
and ends \(u_\tau=-p^{e_\tau}\tau\). For each selected
\(\tau\), assume that every selected \(\sigma\) and every
positive odd \(e\le e_\tau\) satisfy
\[
 -p^e\sigma=u_\tau \quad\Longrightarrow\quad
 (\sigma,e)=(\tau,e_\tau).
\]
Use this coupling
\(j_\tau\) times, with degrees
\(\nu'=\sum_\tau p^{e_\tau}j_\tau[\tau]\) and
\(\nu''=\sum_\tau j_\tau[u_\tau]\); put \(J_c=\sum j_\tau\).
Apply the substitution using
\[
 G(Z',Z'')=\Theta(\varpi(Z'+Z''))
                 \prod_{c=1}^5\Theta(\varpi\delta_c Z').
\]
The logarithmic derivative in \(Z''_u\), divided by \(K\), is
\[
 (\partial_u\Xi)(Z'+Z'')
     +K^{-1}(W^{-1}\partial_u W)(Z'+Z'').
\]
Here \(2\) splits in \(K\), so an inert \(p\) is odd and
\(v_p(K^{-1})=1-1/(p-1)>0\). Iterating the derivative gives
\(K^{-J_c}\partial_{Z''}^{\nu''}G=GH\) with \(H\) integral,
whose reduction modulo the maximal ideal is the product
of the reduced first derivatives with the specified multiplicities.

Set
\(Z''=0\) and all \(Z'_\tau\) outside the starts to zero.
The unique lowest term of each relevant derivative
is \(\bar\lambda_{e_\tau,0}(Z'_\tau)^{p^{e_\tau}}\):
terms with \(j>0\) vanish on differentiation, and
the pairing hypothesis excludes smaller exponent terms.
Also \(G(Z',0)=U(\varpi Z')\) is integral with
constant term \(1\), by \(T(\varpi z)=\varpi Y(z)\).
Consequently the coefficient of \(Z'^{\,\nu'}Z''^{\,\nu''}\)
in \(G\) has valuation exactly
\(J_c(1/(p-1)-1)-v_p(\nu''!)\).
Undo the scale \(\varpi\) and use the integral substitution
back to the six independent copies. With
\(\nu=\nu'+\nu''\) this gives
\[
 q_6(\nu)\le-J_c,\qquad
 q_6(\nu)+v_p(\nu'!)+v_p(\nu''!)\le\gamma_p|\nu|-J_c.
\]
The first inequality uses \(|\nu|\ge(p+1)J_c\),
and the second uses \(v_p(\nu'!)\le|\nu'|/(p-1)\).
The exact coefficient here is that of the substituted
series. On the original independent variables this
proves existence at the indicated valuation bound.

We now show
\begin{equation}
 q_{12}(\lambda)+\sum_\tau v_p(\lambda_\tau!)
              \le P_p+2\sum_\tau v_p(B_\tau).
 \label{eq:marked-twelve-coeff}
\end{equation}
At a split prime \(\gamma_p=P_p=0\), so use
\eqref{eq:marked-twelve-six} and six constant coefficients.
For inert \(p>k\) use every start with \(e_\tau=1\),
\(i_\tau=\lfloor(\lambda_\tau-n_\#)_+/p\rfloor\), and
\(j_\tau=\min(i_\tau,\lambda_{-p\tau})\).
Here \(1\) is the least positive odd exponent, and multiplication
by \(-p\) permutes the places, so each end has a unique start.
Since \(i_\tau\le n_\#\), the outgoing plus incoming
degree at each place is at most
\((\lambda_\tau-n_\#)_++\min(n_\#,\lambda_\tau)=\lambda_\tau\).
The remaining six copies give valuation at most zero on
unused degree. Legendre's formula and \(n_\#!\mid B_\tau\)
give \(v_p(\lambda_\tau!)\le i_\tau+2v_p(B_\tau)\):
the factorial below the last block has valuation
\(i_\tau+v_p(i_\tau!)\), and the last block divides
\(B_\tau\). Also \(i_\tau-j_\tau\le
(\kappa_\tau/p-\kappa_{-p\tau})_+\) because
\(n_\#\ge x^{42}\). Summing proves \eqref{eq:marked-twelve-coeff}.

For nonsplit \(p\le k\), select the pairs with
\(2e<L_0\) whose two places have weight \(b\), with
\(e\) among the allowed positive exponents.
For \(p=d\) all positive exponents occur in \(S_p\), with
coefficient \(1/2\). Nevertheless the selected set is empty:
the weight-\(b\) places all equal \(-1\bmod q_0\), whereas
\(d\equiv9239\bmod18480\) and \(d^2\equiv1\bmod18480\)
give \(-d^e\not\equiv1\bmod q_0\) for every \(e\ge1\).
Use six constant terms for that empty set.
At inert \(p\) the partners are \((-p)^e\tau\).
Sparsity along this orbit forbids two pairs with
the same start, two with the same end, or a start
which is an end.

These would give triples with
exponents \(e,e'\), \(e'-e,e'\), or \(e,e+e'\),
respectively, all below \(L_0\).
A smaller positive odd exponent \(e'\) from a selected start to a
selected end would give a second selected pair. This also excludes
a shorter return from the same start: in the two congruences of
Section~\ref{sec:datum}, take \(\tau_1=\tau\),
\(\tau_2=\tau_3=u_\tau\), and \((i,j)=(e',e_\tau)\).
Take \(j_\tau=\lfloor\lambda_\tau/p^e\rfloor\) on
these pairs; their ends have degree at least \(b\ge j_\tau\).
Use the second coupling bound and
\eqref{eq:marked-twelve-six} on the remaining degrees.
At each place write \(\lambda_\tau=u+v+w\)
for the three degree contributions. Since \(\lambda_\tau\le2b\),
Legendre's formula gives
\[
 v_p\!\left(\frac{(u+v+w)!}{u!v!w!}\right)
 \le 2\lfloor\log_p(2b)\rfloor\le 3(\log b+2).
\]
Indeed subtracting the three floors at a power of \(p\)
introduces at most two. Summing over the places gives the
stated factorial bound.

For each \(\tau\),
\[
 R_\tau=\sum_{e\text{ allowed}}\min(\kappa_\tau/p^e,\kappa_{-p^e\tau})
\]
has its selected term at most \(j_\tau+1\);
all other terms with \(2e<L_0\) are at most \(a/x_1\),
and the tail is at most \(2b/(kp)\).
For the tail, \(p^{\lceil L_0/2\rceil-1}\ge2^s\ge k\).
The identity
\(\gamma_p\sum_\tau\kappa_\tau-P_p=v_p(\pi)\sum_\tau R_\tau\)
accounts for the missing couplings. The excess weights
and the factorial errors are paid by \(v_p(B_\tau)\),
since
\[
 3(\log b+2)+x^{42}+1+L_0a/x_1+2b/(kp)
       \le3b/(kp)\le v_p(B_\tau).
\]
Here the marked scales give
\(3(\log b+2)+x^{42}+1\le a/x_1\),
\((L_0+1)a/x_1\le b/k^2\), and \(b/(kp)\ge1\).
The last inequality follows by counting at least
\(\lfloor n_\#/p\rfloor\) multiples of \(p\) in \(B_\tau\).
This proves \eqref{eq:marked-twelve-coeff} also here.

\smallskip
\noindent\textit{The exact geometric section and finite cells.}
At a coefficient furnished by \eqref{eq:marked-twelve-coeff},
expand each \(H\) in its monomials in the \(y(\mu_i Z_c)\).
Only parameter degrees at most \(|\lambda|\) can contribute.
Choose contributing monomials with no higher valuation.
Writing their exponents \(u_{i,c}\), the corresponding
curve sections are
\[
       (y\theta^3)^{u_{i,c}}\theta^{c_i-3u_{i,c}} .
\]
The powers are nonnegative since \(3|\lambda|\le6fb\le c_i\).
The sections have degree \(c_i\) and integral twisted
torsion values. Evaluate them in the Fock coordinates
at the forms \(\Omega_0 w_i^\dagger/(\bar\delta\,a_d)\)
on the corresponding coordinates. Their weighted pullback
Hermitian forms sum to the original Fock form by the
basis identity and \(|\bar\delta|^2=M\).

In the real coordinates \(r(\lambda)_{\tau,c}=a_d\tau(\lambda_c)\)
the forms satisfy
\[
 A_{i,c}(r(\bar\delta\lambda))
    =\Omega_0\operatorname{Tr}_{E/K}(\lambda_c\bar w_i)
    \in\Omega_0\mathcal O_K\qquad(\lambda\in\Lambda_{12}).
\]
The inclusion follows from trace self-duality. Write
\(H_C(l,z)=\pi\bar lz/A_C\) and let \(H_{\rm Fock}\) denote
the sum of the pullbacks of \(c_iH_C\). The Gram factor is
\(\pi|\Omega_0|^2 M/(A_C|\delta|^2a_d^2)=1\). The sign
\(\chi_C(l)=\exp(i\,\operatorname{Im}H_C(\bar\beta l,l))\)
computed for the marked two-torsion point gives
\[
 \prod_{i,c}\chi_C(A_{i,c}L)^{c_i}
   =\exp\!\bigl(i\,\operatorname{Im}H_{\rm Fock}
                       (\bar\beta L,L)\bigr).
\]
This is exactly the prescribed signed period law on
\(\bar\delta\Lambda_{12}=\pi_M\Lambda_{12}\).
The principal-vacuum Fourier inversion on this lattice
produces a finite-part vector \(F_*\) with this entire
theta section. At \(\pi_Ms_{\rm jet}\) its forms are
exactly \(\mu_i\) because \(\bar\delta=\pi_M\).
A finite translate of \(F_*\) can be read after rational
approximation modulo its open stabilizer. Each factor
then evaluates at the twisted value at \(-A_{i,c}r(\gamma)\),
up to a root of unity, for the rational displacement \(\gamma\).
Choose \(b_0\ge1\) with \(b_0\gamma\in\Lambda_{12}\). Then
\[
 M b_0 A_{i,c}r(\gamma)
    =\Omega_0\delta\operatorname{Tr}_{E/K}(b_0\gamma_c\bar w_i)
    \in\Omega_0\mathcal O_K .
\]
The normalized torsion values of \(\theta\) and \(y\theta^3\) are
integral by Section~\ref{sec:marked-integral-sections-ordinary-jets}.
Thus \(F_*\) has integral values on the original finite slice.

\subsubsection{The finite coefficient pairing}
\label{sec:twelve-coordinate-finite-pairing}

\sectionopening{In this subsection, we pair the resulting coefficient of Section~\ref{sec:twelve-coordinate-inert-expansion} against the finite test.}

Put \(L=\Lambda_{12}\), \(A=L/\bar\delta L\) and
\(B=\delta^{-1}L/L\). The Weil commutator pairs \(A\) and \(B\)
perfectly, and \(|A|=|B|=M^{12f}\). For rational representatives
\(a,u\), use the finite operators \(S(a)=T_\sharp(\alpha_{\rm W}^{-1}a)\)
and put \(T(u)=T_{\rm f}(\alpha_{\rm W}^{-1}u)\), where \(T_{\rm f}\) denotes ordinary displacement in normalized
finite coordinates. Rational Heisenberg invariance identifies the signed
period law above with the corresponding finite translation law, as in
Section~\ref{sec:marked-integral-sections-ordinary-jets}. The sign in
\(T_\sharp\) also applies at the places above \(2\).
Since \(\bar\delta L\) fixes \(F_*\) under the signed translations
and pairs trivially with \(B\), the sum over \(A\) is well defined
on \(T(-u)F_*\). For each \(u\), the sum
\[
 d_u v=\sum_{a\in A} S(a)T(-u)F_*
\]
satisfies the signed period law on \(L\), whose theta space
is the vacuum line. Conjugation by \(T(u)\) multiplies \(S(a)\)
by the commutator character at \(u\). Its sum over \(B\) is zero
for \(a\ne0\) and \(|B|\) for \(a=0\). Thus
\[
 M^{12f}F_*=\sum_{u\in B}d_u\,T(u)v .
\]
If the vacuum vanished on the whole finite slice, rational
translation would make it vanish at every rational real argument
and every finite argument. The rational real arguments are dense,
so continuity would give \(v=0\). Thus the finite slice has a
nonzero value.

Fix such a point \(z_f^*\) and put
\(C_v=V_0^{12}v(0,\alpha_{\rm W}z_f^*)\ne0\).
At this point \(d_u v(0,\alpha_{\rm W}z_f^*)\) is a sum of
finite evaluations of \(F_*\) multiplied by roots of unity.
It is therefore integral also at the primes dividing \(M\).
In the normalized finite coordinates \(x=\alpha_{\rm W}^{-1}u\)
we have \(\delta x\) integral. The nonintegral components of
\(x\) are at the conjugates of the places of \(\pi_M\).
Subtracting the other components acts on the vacuum by
a root-of-unity phase. On the chosen Schr\"odinger
lattice the remaining translation multiplies the vacuum by
an additive character with coefficient \(\bar x\).

This character factors through reduction modulo \(\pi_M\)
because \(\pi_M\bar x=\overline{\delta x}\) is integral.
Write \(T(u)v=\sum_x\omega_u(x)I_x\) on the original
residue cells, where each nonzero \(\omega_u(x)\) is a root of unity.
For \(v_*=v(0,\alpha_{\rm W}z_f^*)\) the Fourier identity gives
\[
 M^{12f}C_v[Z^\alpha]\mathcal T F_*
 =\sum_x\left(\sum_{u\in B}d_u v_*\omega_u(x)\right)
                     V_0^{12}[Z^\alpha]\mathcal T I_x .
\]
Every parenthesized coefficient is integral. At the chosen
nonzero coefficient on the left, the ultrametric inequality
therefore supplies an original cell with
\[
 v_p(V_0^{12}[Z^\alpha]\mathcal T I_{x_0})
 \le v_p(M^{12f}C_v)+v_p([Z^\alpha]\mathcal T F_*).
\]
Set \(t_0=M^{12f}C_v\prod_\tau B_\tau^2\).

It is fixed before the coefficient prime and embedding, and nonzero.
Put \(C_{\rm int}=2+\log M_K\) and fix
\(C_P\ge\max\{C_K,C_{\rm int}+2d+6\}\), with the constants
from the proof of Lemma~\ref{lem:upper-gaussian-kernel}.
They depend only on \(K\).
Applying its finite-value bound in the twelve coordinates gives
\[
 \log|\sigma t_0|
 \le12f\log M+12C_Pq_1^2+
             2f n_\#\log(2b+n_\#)\le fmb/k .
\]
Indeed \(q_1,k\) grow at most polynomially in \(x\), while
\(b=\exp(x^\epsilon+O(1))\), \(\log M\le 22\log b\) and
\(\log b=O(x^\epsilon)=o(m)\). Using
\(n_\#\le 6b/k+1\), division of the left-hand side by
\(fmb/k\) gives a quantity tending to zero for fixed \(d,\epsilon\).
Now \eqref{eq:marked-twelve-coeff} proves
\eqref{eq:marked-rank-twelve-sharp}. The polynomial
degree, section, and finite Fourier steps all use the
same \(\Lambda_{12},\alpha_{\rm W},\pi_M\) as the numerator test.

\smallskip
\subsubsection{CM transport of the untwisted numerator}\label{sec:rank-one-cm-transport}

\sectionopening{In this subsection, we apply Lemma~\ref{lem:upper-cm-transport} to the coefficient of the original numerator test.}

Fix \(\sigma\in\operatorname{Aut}(\mathbb C/K)\), and define
\(p_\sigma\) by \(\sigma\Phi_\tau=\Phi_{p_\sigma(\tau)}\).
For the untwisted datum \(X\), put \(J_X=\sum_\tau\lambda_{X,\tau}\).
Its conjugate datum \(Y\) has the same level, with
\(\lambda_{Y,\tau}=\lambda_{X,p_\sigma^{-1}(\tau)}\) and
\(\nu_{Y,f}=\sigma\circ\nu_{X,f}\). These finite and infinite
characters agree on rational norm-one elements by the automorphy
of \(\nu_X\) and the permutation of its integral infinity weights.
The ray class calculation in Section~\ref{sec:four-block-reference-norm}
gives \(|\sigma(\nu_{X,f}(g))|=1\) on every finite norm-one idele.
At a tame place the conjugate character is \(\sigma\circ\psi_w\),
with the same kernel and conductor.

Instantiate the exact translated jet identity \eqref{eq:upper-CM-jet-transport}
and the vacuum identity \eqref{eq:upper-CM-vacuum} on the standard Hom
space of rank \(2z\). Their proof depends on the rank
only via the coordinate product, so the same construction
uses the normalized scale \(t_\sigma\) with
\(|t_\sigma|^2=\Omega^{-1}\).
Keep the exact identities \eqref{eq:upper-finite-vacuum-action} and the finite multiplier
law, rather than their subsequent bounds on coefficient sizes.
Write the resulting scalar translate as \(b_\sigma=u_\sigma a_\sigma\)
where \(u_\sigma\bar u_\sigma=1\) and \(a_\sigma\) is an
integral unit equal to \(1\) on the old chosen places.
This is possible because \(b_\sigma\bar b_\sigma\) is a unit.
At every split pair choose one member \(w\), taking the prescribed
member at each old pair. Set \(a_{\sigma,w}=1\) and
\(a_{\sigma,\bar w}=\overline{(b_\sigma\bar b_\sigma)_w}\).
At a conjugation-fixed place \(b_\sigma\) itself is a unit,
so use it as \(a_\sigma\).

In the untwisted column datum the finite coefficient function
is the original chosen-column indicator and has values \(0,1\).
After removing the scalar action of \(u_\sigma\), the exact
semilinear operator transports each signed translate by
\(x\) to the one by \(a_\sigma x\), and multiplies the vacuum
by one fixed nonzero scalar \(c_\sigma\).
Let \(D\) be the residue group of the column at the chosen places.
Use the expansion
\[
 \mathbf1_{y=y_0}=|D|^{-1}\sum_{\chi\in\widehat D}
                                  \chi(-y_0)\chi(y).
\]
The modulation for \(\chi\) is a finite translation in the opposite
split component. There its parameter is multiplied by \(a_\sigma\).
Since \(a_\sigma=1\) on the chosen component and
\(a_\sigma\bar a_\sigma=b_\sigma\bar b_\sigma\), the new modulation
is \(\sigma\chi\) by \eqref{eq:upper-finite-vacuum-action}.
Semilinearity changes \(\chi(-y_0)\) to \((\sigma\chi)(-y_0)\).
Reindexing the finite sum gives the same indicator times \(c_\sigma\).
Away from the level the integral unit preserves the vacuum line.

Write \(b_X=\nu_X\upsilon_1^z\), \(b_Y=\nu_Y\upsilon_1^z\),
where \(\upsilon_1=\upsilon|_{U(1)}\), and let \(g'\) denote
the inverse source action on the \(2z\) Hom coordinates.
For a finite norm-one element \(g\), let \(D_1=\Delta_1(g^{-1})\)
be the multiplier on one coordinate. Its squared modulus is a
rational lattice index and
\(D_1^2=|D_1|^2\upsilon_1(g)\).
The normalized vacuum is a tensor product on the \(2z\) coordinates,
so \(\Delta(g')=D_1^{2z}\). Hence
\[
 d_\sigma(g')=\frac{\sigma(\Delta(g'))}{\Delta(g')}
   =\left(\frac{\sigma(D_1^2)}{D_1^2}\right)^z
   =\left(\frac{\sigma(\upsilon_1(g))}{\upsilon_1(g)}\right)^z .
\]
After writing \(\nu_Y(g)=\sigma(\nu_X(g))\) on the finite
ideles, the source factor in a corresponding kernel term is
\[
 \sigma\bigl(b_X(g)^{-1}\bigr)d_\sigma(g')
   =b_Y(g)^{-1}
   =b_Y(u_\sigma^{-1})\,b_Y(gu_\sigma^{-1})^{-1}.
\]
The last inverse character belongs to the transported kernel
at \((gu_\sigma^{-1},h)\). Multiplication by \(u_\sigma^{-1}\)
permutes the classes of the norm-one torus at the same old
level. Summing over this permutation leaves
\(b_Y(u_\sigma^{-1})\) outside the class sum.

Write \((R_\sigma Z)_{\tau,j}=Z_{p_\sigma^{-1}(\tau),j}\) and
\(i^\sigma_\tau=i_{p_\sigma^{-1}(\tau)}\).
The Schur polynomials have integer coefficients and are products
over the places. Thus \(P_{Y,i^\sigma}(R_\sigma Z)=P_{X,i}(Z)\),
and the jet of total degree \(J_X\) contributes \(t_\sigma^{J_X}\).
With \(A_X=s_{\rm jet}^{J_X}X^{\rm raw}\), the exact
transport at the unchanged target point \(h\) is
\[
 \sigma(A_X(h)_i)=t_\sigma^{J_X}c_\sigma
           b_Y(u_\sigma^{-1})\,
        \frac{\sigma(\Delta(h'))}{\Delta(h')}\,
                           Y^{\rm raw}(h)_{i^\sigma}.
\]
At fixed \(2z\) and old level, \(c_\sigma\) and the Taylor scale
were fixed before the character and its local degrees. This proves the transport identity
needed for the mixed pairing in the untwisted reference norm.
It has no analog requiring a simultaneous CM transport of the
twisted numerator at \(\kappa,\bar\kappa\): there one constructs
the two point tests separately by the same coefficient theorem,
keeping the same \(\eta\), multiplier \(t_0\), and main line.

\subsection{The four-block test and the untwisted reference norm}
\label{sec:v2-four-block-main-numerator}

\sectionopening{In this subsection, we insert the coefficient of
Section~\ref{sec:marked-twelve-sharp-coefficient} in the original
four-block theta test. The resulting numerator is measured against the
untwisted norm on the same space.}

Fix a main pair \(p=(\nu,z)\), its marked twist \(\eta\) of
exact support \(Q\), and the original lift \(X\) from \(U(1)\)
to \(U(2z)\). Let \(C\) be the old \(U(1)\) class group,
\(h_1=|C|\), and \(V_0=s_{\rm vac}\).
Use its original ordered blocks of sizes \(12,4,4,2z-20\).
Write \(\lambda_\tau=c_\tau-z\) for the part sizes and
\(J=(\pi_M s_{\rm jet})^{\sum_\tau\lambda_\tau}\).
The normalized main lift is
\[
 \phi_\eta=V_0^{2z}J\sum_{g\in C}K_X(g),
\]
where \(K_X(g)\) is the raw kernel form. The class
stabilizers in this source sum are trivial.

\smallskip
\subsubsection{The marked derivative estimate}\label{sec:four-block-derivative}

\sectionopening{In this subsection, we use the coefficient bound of Section~\ref{sec:marked-twelve-sharp-coefficient} for the point test.}

The required scalar \(t_0\ne0\) depends on the part sizes
and the fixed datum, with \(\log|\sigma t_0|\le fmb/k\) for
every complex automorphism. At each coefficient embedding
\(\kappa=(\ell,\iota)\), the sharp derivative bound gives an
exponent \(\alpha\) on the first twelve coordinates with
\(\sum_i\alpha_{\tau,i}=\lambda_\tau\), and a cell \(x_0\)
in the original residue space modulo \(\pi_M\), such that
\[
 \left| \frac{V_0^{12}}{t_0}
        \left(\prod_\tau\lambda_\tau!\right)
        [Z^\alpha]\mathcal T I_{x_0}\right|_\kappa
               \ge \ell^{-P_\ell},\qquad
 P_\ell=\sum_\tau S_\ell(\kappa_\tau,\tau).
 \tag{NB1}\label{eq:display-nb1}
\]
Here \(I_{x_0}\) is the point indicator at the chosen places
and the original vacuum elsewhere, and \(\mathcal T\) reads
the Taylor series at scale \(\pi_Ms_{\rm jet}\).
Lemma~\ref{lem:normalized-elliptic-jet-base-change} identifies the
coefficient here with its value at \(\kappa\). Its degree-zero
calculation on a translated vacuum likewise gives
\(C_v\in\overline{\mathbb Q}^{\times}\), hence \(t_0\in\overline{\mathbb Q}^{\times}\).
For a main pair the defining inequalities of
Section~\ref{sec:critical-hecke-systems} give
\(w_j(\tau)+r-t\le c_\tau\le w_j(\tau)\) and \(m<z\le r\).
Since \(w_j(\tau)=\kappa_\tau+(2j+1)r^8\) and \(t=5r\), we have
\[
 \kappa_\tau\le w_j(\tau)-t\le c_\tau-z
            \le w_j(\tau)\le\kappa_\tau+x^{42}.
\]
The last inequality follows for all \(1\le j\le m\) from
\((2m+1)r^8=O(x^{81/2})\) by
Section~\ref{sec:marked-level-prime-selection}.
Thus Section~\ref{sec:marked-twelve-sharp-coefficient}
applies at the actual degree \(\lambda_\tau=c_\tau-z\);
it fixes \(t_0\) before the coefficient embedding and gives
\eqref{eq:display-nb1} on the original residue space.

\smallskip
\subsubsection{The point test on the original target}\label{sec:four-block-point-test}

\sectionopening{In this subsection, we insert the derivative of Section~\ref{sec:four-block-derivative} in the test on four blocks.}

Use the empty rank-four pair \(p_{\rm aux}=(\chi_M\upsilon_1^{-2},2)\)
in the second block at twist \(\eta\), and two untwisted empty
covectors in the third and fourth blocks. For an even rank
\(2z'\) and an old weight-zero character \(\psi\), the
empty partition is the pair \((\psi\upsilon_1^{-z'},z')\), with
rank-twisted character \(\psi\). These even ranks lie
between \(4\) and \(t\), since \(m<z\le r\). The character
on the first block is the quotient of the target
character of \(X\) by the other three characters.

Set \(T_\alpha=\prod_\tau\lambda_\tau!/\alpha!\), with
\(\alpha!=\prod_{\tau,i}\alpha_{\tau,i}!\).
Let \(P_i\) be the dual Schur basis of products of minors
for this weight. Its column minors have size one.
In the original Weyl coordinates take \(v_i=[Z^\alpha]P_i\),
so \(v\) is integral. The Fock polynomial \(\mathcal P(v)\)
in these coordinates satisfies
\[
 \langle\mathcal P(v),P_i\rangle_{\rm Fock}
       =\left(\prod_\tau\lambda_\tau!\right)v_i,\qquad
 \langle Z^\alpha,P_i\rangle_{\rm Fock}=\alpha![Z^\alpha]P_i .
\]
The first identity is the Weyl to dual Schur pairing
with the one-covector hook. The second follows by
monomial orthogonality. The pairing with all \(P_i\)
therefore gives \(\mathcal P(v)=T_\alpha Z^\alpha\). The contragredient
substitution fixes the coefficient functional when the
first twelve columns are identity columns. Equivalently
the transpose substitution fixes its monomial in the
Fock pairing. This gives invariance of \(v\) under the
last three embedded groups. There is no determinant
factor in this Weyl weight.

At the old chosen places write \(Y=(x_0,e_2,e_3,e_1)^{\mathsf t}\),
with \(e_i\) the included unit vector in the indicated
empty block. Write \(e_{\rm old}\) for the original included
vector of \(X\) and \(e_{\rm second}\) for the included
vector of the second block. Choose the reduction of the
integral point lift \(A\) by
\[
 A e_{\rm old}=Y \quad(w\in S_M),\qquad
 e_{\rm old}^{\mathsf t}A^{-1}=e_{\rm second}^{\mathsf t}
                      \quad(w\in Q).
\]
At an old place \(Y\) is nonzero by its last component
and extends to a basis. At a new place the prescribed
nonzero covector extends to an invertible matrix of
covectors. Split reduction gives the local integral lifts.
They define \(A\) by taking the identity at all remaining finite
places of \(F_0\).

Put \(x=\operatorname{diag}(1,h_2,h_3,h')A\) and let
\(J_Q,\chi\) be the target level and its character.
Write the covariance of a form as
\(f(\gamma yk)=\chi(k)\rho(\gamma)f(y)\), where
\(\Gamma\) is the rational group and \(\rho\) its
coefficient action. Define \(F(h',h_2,h_3)=F_x(v)\) by
\[
 F_x(v)(y)=\sum_{\substack{\gamma\in\Gamma\\
                                  x^{-1}\gamma y\in J_Q}}
        \chi(x^{-1}\gamma y)\rho(\gamma^{-1})v .
\]
The sum is finite by definiteness and discreteness.
It has the stated covariance by changing variables
and is supported on the class of \(x\).
For \(k=x^{-1}\gamma y\), transporting the summand to
the gauge at \(y\) acts on \(v\) by \(k^{-1}x^{-1}\)
and a root of unity. The inverse block diagonal fixes \(v\).
Both \(A^{-1}\) and \(k^{-1}\) belong to the integral
compact and preserve the Weyl lattice at every coefficient
place above \(\ell\). Thus each summand has gauge at most one
there, as does their sum.

At \(x\) the sum is over \(S_x=\Gamma\cap xJ_Qx^{-1}\).
For \(\gamma\in S_x\), put
\(T_\gamma=\chi(x^{-1}\gamma x)\rho(\gamma^{-1})\).
It is unitary in the original definite pairing and
fixes \(f(x)\) by covariance. Since the class weight
at \(x\) is \(|S_x|^{-1}\), the pairing gives
\[
 \langle F_x(v),f\rangle_{J_Q}
   =\frac{1}{|S_x|}\sum_{\gamma\in S_x}
                       \langle T_\gamma v,f(x)\rangle
   =\langle v,f(x)\rangle .
\]
Move \(A\) from the kernel argument into the finite datum
by the split Weil action. In that action the source
character for \(X\) is trivial, so this move has scalar one.
The datum now acts on \(A^{-1}\) times the residue column.
On \(\pi_M^2Q\) the two displayed residue conditions give
the prescribed column indicator at \(S_M\) and the
tame character of the second-block covector at \(Q\).

This is exactly the product of the four
block functions, pulled back to that modulus. The
archimedean polynomial is \(T_\alpha Z^\alpha\) on the
first block and \(1\) on the other three. The rational
theta sum and the Weil character both factor across
these orthogonal blocks. If \(K_i\) are the raw empty
kernels and \(K_0\) is the selected first kernel, this
proves
\[
 \langle F(h',h_2,h_3),K_X(g)\rangle
   = T_\alpha K_0(g)K_2(g,h_2)K_3(g,h_3)K_1(g,h').
 \tag{NB2}\label{eq:display-nb2}
\]
In this formula the kernel is in the linear leg of the
pairing. The same \(g\) serves every block.

For an empty block \(p_i\) of rank \(a_i\), let
\(\phi_i=V_0^{a_i}\phi_i^{\rm raw}\). The denominator
\(d_i=d_{p_i}=M^{2fa_i}\) is that of
Section~\ref{sec:marked-norm-line}. Its local jet degree is zero at
each infinite place, since its polynomial is the constant \(1\).
Put
\[
 A_i=C_Gd_i^2\|\phi_i\|^2/Q_i^{a_i-1},
 \quad Q_2=\mathrm NQ\text{ for the twisted block},
 \quad Q_1=Q_3=1.
\]
Here \(Q_i\) in this display denotes only the norm of the
auxiliary modulus on that block. The class averaging
operator on \(F\) weights its value at \(h\) by
\[
 \frac{C_Gd_i^2}{|\operatorname{Aut}(h)|\,Q_i^{a_i-1}}\,
          \langle 1,\phi_i(h)\rangle_{\rm Weyl}.
\]
These weights are integral at all the embeddings above
\(\ell\), since \(\ell\nmid\mathrm NQ\), \(d_i\) clears
the normalized empty lift and \(C_G\) clears the class
weights.

In the pairing against \(K_X(g)\) the weights
are conjugated. They replace \(K_i(g,h)\) in \eqref{eq:display-nb2} by
\(A_i/(h_1 V_0^{a_i})\). To see this, a normalized
central translation by \(u^{-1}\) sends \(K_i(g)\)
to \(K_i(gu)\): the simultaneous scalar cancels on
the Hom variable, leaving the inverse source twist.
This translation is unitary and fixes
\(\phi_i^{\rm raw}=\sum_g K_i(g)\), as right translation
permutes the source classes. It follows that
\(\langle\phi_i^{\rm raw},K_i(g)\rangle\) is independent
of \(g\); summing over \(g\) gives its value
\(\|\phi_i^{\rm raw}\|^2/h_1\).
Combining this with the conjugated scalar
\(\overline{V_0^{a_i}}\) in the weights gives precisely
\(A_i/(h_1V_0^{a_i})\).

\subsubsection{The last-block class sum}\label{sec:four-block-class-sum}

\sectionopening{In this subsection, we evaluate the last block of the test in Section~\ref{sec:four-block-point-test}.}

Apply the measured period argument in
Section~\ref{sec:marked-comparison-period-vanishing}
to the original rank-one descent datum \(O\) of the
four-block lift \(X\). The source has rank \(1\), the
target has rank \(n=2z\), and the two blocks for this
application are the retained first \(12+4+4=20\)
coordinates and the last \(n-20\) coordinates. Thus
the dimension condition is \(2+2\cdot20+3=45<n\).
At infinity the line parameter is zero at every
place, the determinant exponent is zero, and the
target space of length \(\lambda_\tau\) is matched
by the homogeneous Fock polynomials of that degree.
Indeed the inverse source scalar acts on that homogeneous
degree by its \(-\lambda_\tau\)-th power, and the inverse
character of source weight \(-\lambda_\tau\) cancels it.
The positive Fock variables give the single covector
\((\lambda_\tau,0,\ldots,0)\), with no negative-sector
columns or mixed Laplacians. In each degree this is the
irreducible symmetric power on the compact target, including the
trivial representation in degree zero. Distinct degrees have
distinct source circle characters. This proves the required
rank-one correspondence.

Fix a split \(w\) with \(w,\bar w\) off the original
chosen and twist places. For this test a false lift
\(y\) lies in
\[
 \operatorname{im}(e_{X-1})\cap
       \ker\mathcal P_{n,w}(X_*)\cap\ker D_O ,
 \qquad
 X_*=\bigl(q_w^{n-2}\operatorname{frob}_1(1,w)\bigr)^{-1},
\]
where \(D_O\) is the normalized descent for \(O\), and
\(\operatorname{frob}_1(1,w)\) is the rank-one
unramified value of the trivial \(\chi_W\)
with the original splitting character included.
If \(\Upsilon\) is the original Hecke splitting
character of \(E\), then
\(\operatorname{frob}_1(1,w)=q_w^{1/2}\Upsilon(\varpi_w)^{-1}\).
In particular \(|X_*|=q_w^{3/2-n}\).
The conjugate matrix coefficient of \(y\) is killed
at \(\overline{X_*}\), as in \eqref{eq:display-f1}. The coefficient
operator here is the one of this rank-one datum,
with \(\chi_W=1\), even when \(\eta\) is
nontrivial in the other character.

The idempotent \(e_{X-1}\) is the product of the means
over the old groups \(\mathrm{GL}_1(k_v)=k_v^\times\).
Thus its image consists of their invariant vectors.
If \(\lambda\) is a nonzero residue covector at a chosen
place \(v\), the rank-one set \(1+u\lambda\) with
nonzero determinant is all of \(k_v^\times\).
The action of its hyperplane sum on \(y\) is therefore
\(\left(\sum_{s\in k_v^\times}\chi_v(s)^{-1}\right)y=0\).
Here \(\chi_v\) is the exact old main-pair tame character,
which is nontrivial, while \(\eta\) has trivial old tame
components.

The same weighted sum in the product of
old local groups is zero if any one of its covectors is
nonzero. At the new places the exact-support
hypothesis gives nontrivial residue characters.
The bottom descent vanishing for the original block is
the condition \(D_O y=0\). These are the three conditions for
the bottom extension to arbitrary Schwartz data vacuum
off the original support. They replace the rank-\(r\)
argument with good Green parameters and the orthogonal
complement of the good image.

For the following tower argument, the source at step
\(l\), \(1\le l\le20\), has rank \(1+2l\).
With \(k_l=n-(1+2l)\), the estimates of \eqref{eq:display-f3} read
\[
 q_w^{k_l}|\alpha X|=q_w^{1-l}\le1,\qquad
 q_w^{\,1+2l+1}|X'|=q_w^{(6+2l-n)/2}\le1,
\]
where \(X=\overline{X_*}\). The latter follows from
\(n\ge46\). Hence the same hyperbolic-plane induction
gives vanishing of all descents through twenty planes,
and the argument from \eqref{eq:display-f4} gives the measured
second-block periods with retained dimension \(20\).
The bottom and tower arguments use the fixed \(O\),
fixed target point, original finite vacua and original
right-coset operators throughout.

For the application to the test, take the fixed
first-block point \(\operatorname{diag}(1,h_2,h_3)\)
of the retained twenty coordinates. Take the additional
right translate to be \(1\). The integral point lift \(A\)
in \(F_x(v)\) then gives the period point
\(\operatorname{diag}(1,h_2,h_3,h')A\), with finite
translation supported at the old and auxiliary split places. The
last-block kernel \(K_1(g,h')\) is the degree-zero kernel,
whose polynomial is \(1\), whose target dimension is
\(n-20\), and whose rank-twisted character is the
untwisted old factor \(\psi_1\).
In the argument of Section~\ref{sec:gluing-block-period-vanishing}
this character is \(b\). The retained factor uses \(b^{-1}\), so their
product has target character \(1\) for every choice of \(\psi_1\).
The vanishing hypothesis is \(D_Oy=0\) for the fixed main pair
with twist \(\eta\).

In \(K_1(g,h')\) the finite Schwartz datum has the original
vacuum at the new places and elsewhere off the old support.
Here \(g\) is the free source argument of
Section~\ref{sec:gluing-block-period-vanishing}. At this fixed \(g\),
that section constructs a nonzero auxiliary first-block factor to
cancel in the period. The resulting sum over \(h'\) vanishes on the
false lifts and allows arbitrary values of the original last-block
kernel. The datum can be read on the nominal
modulus \(\pi_M^2\), with the prescribed column
indicator depending only on reduction modulo \(\pi_M\).
In the measured period use the conjugate kernel vector
\(\overline{K_1(g,h')}\) and the conjugate-linear
coefficient map \(c\mapsto\bar c\,v\).
This map is equivariant for the real last-block group:
the empty weight is trivial, and the retained coefficient
vector \(v\) is fixed by that group. Since the class
pairing is conjugate-linear in its first argument, the
resulting scalar integrand is
\[
 \overline{K_1(g,h')}\,
       \langle F(h',h_2,h_3),y\rangle .
\]
The point-form reproducing identity evaluates the second
form at the finite point
\[
          \operatorname{diag}(1,h_2,h_3,h')A .
\]

Use the actual last-block vector-fixer level \(J_1\) of
the untwisted degree-zero lift. It is integral and fixes
\(e_1\) at the old chosen places, so fixes the
last-block datum. At an old place the embedded element
fixes the prescribed column \((x_0,e_2,e_3,e_1)^{\mathsf t}\).
Consequently \(A^{-1}\operatorname{diag}(1,k)A\)
fixes the originally included column. At a new place
this block embedding fixes the prescribed twist covector
because that covector lies in the second block of the
four-block splitting. Conjugating by \(A\) therefore
fixes the originally included covector there and has level
character \(1\). Off those places the element is
integral. This is the right invariance needed for the
period-to-class-sum passage. Rational left invariance
follows from the same kernel and form covariance.

The measured period is zero. Compact integration at
\(J_1\) multiplies its class sum by the common nonzero
factor \([K_{\rm std}:J_1]^{-1}\) with maximal compact
mass one. Retaining the actual stabilizer weights gives
\[
 \sum_{[h']_{J_1}}
       \frac{\overline{K_1(g,h')}}
                  {|\operatorname{Aut}_{J_1}(h')|}
              \langle F(h',h_2,h_3),y\rangle=0 .
\]
This is for every original \(g,h_2,h_3\), before the
outer three sums. The last-block sum has its vector-fixer
level, so there is no need to assert freeness of this
class space. Expanding the degree-zero lift in its source
class sum now gives the required orthogonality of
the averaged test to \(y\).
The two remaining scalar averages preserve this
orthogonality, and all three averages preserve integrality.

Denote the test after the three averages by \(\Xi\).
Substituting the replacement identities into \eqref{eq:display-nb2} gives
\[
 h_1^3V_0^{2z-12}\langle\Xi,K_X(g)\rangle
        =T_\alpha K_0(g)A_1A_2A_3 .
 \tag{NB3}\label{eq:display-nb3}
\]

\smallskip
\subsubsection{Selection of the class character}\label{sec:four-block-class-character}

\sectionopening{In this subsection, we use the class sum of Section~\ref{sec:four-block-class-sum} to choose characters for the numerator estimate.}

Before selecting the two untwisted empty-block characters,
let \(\chi_0\) be the quotient of the target character of
\(X\) by the twisted rank-four character. Let \(s(g)\)
be the unscaled first kernel for \(\chi_0,x_0,\alpha\).
Choose the actual source representatives \(g_a\) of \(C\),
and let \(z_0=g_{1_C}^{-1}\). The representatives
\(g_a z_0\) have the identity point in the identity class.
For \(\psi\in\widehat C\) put
\[
 B_\psi=h_1^{-1}\sum_{a\in C}
                  \psi(\det(g_a z_0))s(g_a z_0).
\]
Fourier orthogonality gives \(\sum_\psi B_\psi=s(1)\).
For each \(a\), the sum of \(\psi(\det(g_a z_0))\) over all
characters is \(h_1\mathbf1_{a=1_C}\), so the identity holds on the
chosen representatives. Even when \(\ell\mid h_1\), the ultrametric
inequality gives a \(\psi\) with \(|B_\psi|_\kappa\ge|s(1)|_\kappa\).
The three class weights defining the test remain integral.

Let \(\mathcal C_0\) be the finite group of allowed old tame
weight-zero characters. Each \(\psi\in\widehat C\) belongs
to this group by inflation. Indeed, on a norm-one idele take
\(\psi\) of the class of its finite component. This character
is trivial on rational points, on the archimedean torus and on
the old principal level. Its finite unit restrictions thus factor
through the residue groups at \(S_M\) and are trivial elsewhere.
Fix \(L_{\rm geom}\ne0\) by choosing a root
\[
 L_{\rm geom}^{|\mathcal C_0|}
       =\prod_{\chi\in\mathcal C_0} A_1(\chi)A_3(\chi).
\]
These are the untwisted degree-zero values on the last and third
blocks, on the same old level. Proposition~\ref{prop:marked-line-norm}
applies to every \(\chi\in\mathcal C_0\), including \(\chi=1\),
since \(z'\ge2\). Each value is nonzero, and the Fourier
denominator estimate of Section~\ref{sec:marked-both-norm-jets}
applies with \(q_Q=1\).
The permutation \(\chi\mapsto\psi\chi^{-1}\) shows that
one factorization \(\psi=\psi_1\psi_3\) has
\(|A_1(\psi_1)A_3(\psi_3)|_\kappa\ge|L_{\rm geom}|_\kappa\).
Use these two characters on the corresponding blocks.
The target-leg character of the first block becomes \(\chi_0/\psi\).
Its factor on the source determinant is
\[
 (\chi_0/\psi)(\det g)^{-1}=\psi(\det g)\chi_0(\det g)^{-1}.
\]
Thus \(K_0(g)=\psi(\det g)s(g)\). The source splitting character
remains trivial.

Write \(L_{\rm twist}=A_2(1)\), and let
\(\rho_\eta=A_2(\eta)/A_2(1)>0\). For the empty rank-four
pair \(p_{\rm aux}=(\chi_M\upsilon_1^{-2},2)\), the exponents
\(c_v-z\) vanish, so the denominator \(d_2=M^{8f}\) is
independent of \(\eta\). The norm identity
\eqref{eq:marked-rank-one-norm} gives
\[
 \frac{\|\phi_2(\eta)\|^2}{\|\phi_2(1)\|^2}
       =q_Q^3 R_{p_{\rm aux},+}(\eta),\qquad
 \rho_\eta=R_{p_{\rm aux},+}(\eta).
\]
On the source, rational equivariance and the trivial
source weight give left invariance of the full kernel \(K_X\).
The old principal level fixes its old column. At a new
place, multiplication of the residue covector value by the
unit character cancels the inverse character in the source
Weil action. At all remaining places the units fix the vacuum.
Thus \(K_X\) descends to the old class group \(C\), and
\(\phi_\eta\) can be evaluated at \(g_a z_0\). Sum \eqref{eq:display-nb3} there and take its linear-leg
normalization. The result is
\[
 \frac{h_1^2}{\rho_\eta}\langle\Xi,\phi_\eta\rangle
   =V_0^{12}J T_\alpha L_{\rm twist}
                              A_1A_3 B_\psi .
 \tag{NB4}\label{eq:four-block-fourier-average}
\]
Here the third power of \(h_1\) in \eqref{eq:display-nb3} loses one
power in passing to the Fourier average.

No complex
conjugate of \(V_0\) or \(J\) occurs in \eqref{eq:four-block-fourier-average}.
The coefficient identity at \(g=1\) is
\((J/\alpha!)s(1)=[Z^\alpha]\mathcal T I_{x_0}\),
since differentiation multiplies the Taylor coefficient
by \(\alpha!\).
Apply \eqref{eq:display-nb1} and the two selection estimates to \eqref{eq:four-block-fourier-average}.
In valuation form this gives
\[
 v_\kappa\!\left(\frac{\langle\Xi,\phi_\eta\rangle}{c_0\rho_\eta}\right)
    \le P_\ell-2v_\ell(h_1),\qquad c_0=t_0L_{\rm twist}L_{\rm geom}.
\]
For \(\ell=2,p_0,p_1\) one has \(P_\ell=0\), since all three primes
split in \(K\) and \(1-\chi_K(\ell^e)=0\) for every \(e\ge1\).

\begin{proposition}[The four-block numerator test]\label{prop:four-block-numerator}
For each coefficient embedding \(\kappa\) above \(\ell\) and
each allowed twist \(\eta\) of exact support \(Q\) with
\(\ell\nmid q_Q\), there is a test
\(\Xi_{\kappa,\eta}\) integral at every coefficient place above \(\ell\)
and orthogonal to the false lifts. It satisfies
\[
 |\langle\Xi_{\kappa,\eta},\phi_\eta\rangle|_\kappa
     \ge |c_0\rho_\eta|_\kappa\ell^{-P_\ell},
 \qquad c_0=t_0L_{\rm twist}L_{\rm geom}\ne0 .
\]
The constant \(c_0\) is fixed for the original main pair and
\(\log|\sigma c_0|\le J_*\) at every complex automorphism \(\sigma\).
\end{proposition}
Write \(h_{a_i}\) for the number of classes at the untwisted
vector-fixer level of the rank-\(a_i\) block. This level and the old
principal level of the source contain principal level \((M)\).
Their ranks are at most \(2z\le2r\le n_m\), so the lattice count
in the proof of Lemma~\ref{lem:terminal-class-count} gives
\(\log h_1+\log h_{a_i}=O(x^{52})\).
The translated-vacuum bound in the proof of
Lemma~\ref{lem:upper-gaussian-kernel} applies in \(a_i\) coordinates
with constant polynomial \(1\). At either complex embedding the
transport of the \(V_0^{a_i}\)-scaled vacuum gives a scalar of
absolute value at most \(\exp(C_{\rm int}q_1^2a_i)\) multiplying the
ordinary unit vacuum. The Gaussian bound for the latter is
\(\exp((2d+6)(q_1a_i+1)^2)\). Including the degree-zero integral and
at most \(M^{fa_i}\) residue characters in the untwisted column
expansion gives at both \(\sigma\) and \(c\sigma c\) the kernel bound
\[
 U_i=M^{fa_i}\exp\!\big(C_P(q_1a_i+1)^2+fa_i\log4\big).
\]
Each source sum has at most \(h_1\) terms, and each target class has
weight at most one. The coefficient representation in degree zero
is one-dimensional, so the conjugated class pairing gives
\[
 |\sigma A_i(\chi)|\le C_Gd_i^2\,h_{a_i}(h_1U_i)^2,
 \qquad \log(C_Gd_i^2)\le f\big((rt)^2+4a_i\big)\log M .
\]
Here \(f,q_1=O(x^{11}\log x)\), \(r,t=O(x^5)\), and
\(\log M=O(x^\epsilon)\). Consequently \(\log|\sigma A_i(\chi)|\le x^{54}\)
at the fixed old level, uniformly in the tame character. The defining
product for \(L_{\rm geom}\) and the bound for \(t_0\) now give
\[
 \log|\sigma L_{\rm geom}|\le2x^{54},\qquad
 \log|\sigma c_0|\le fmb/k+3x^{54}\le J_* .
\]
Indeed \((fmb/k)/J_*=m^2/(x(\log b)^3)\to0\) and \(x^{54}/J_*\to0\).

For a fixed twist \(\eta\) of exact support \(Q\) prime to \(\ell\),
the construction can be applied twice to the same \(\eta\)
at \(\kappa\) and \(\bar\kappa\); only the local exponent,
cell, Fourier character and test may change. The
fixed multiplier and the main line stay the same.

\smallskip
\subsubsection{Untwisted norms at both conjugate embeddings}\label{sec:four-block-reference-norm}

\sectionopening{In this subsection, we control the untwisted norms in the finite comparison of Proposition~\ref{prop:four-block-numerator}.}

Keep the half-rank \(m<z\le r\) of the fixed main pair, put
\(a=2z\), and take its original old level with \(Q=\varnothing\).
In \eqref{eq:display-nb5}--\eqref{eq:display-nb6}
take \(\sigma\in\operatorname{Aut}(\mathbb C/K)\); then both
\(\sigma\) and \(\sigma^\#=c\sigma c\) preserve the chosen CM type.
For the untwisted datum \(X\) write \(J_X=\sum_\tau\lambda_{X,\tau}\) and
\(A_X=s_{\rm jet}^{J_X}X^{\rm raw}\), with \(X^{\rm raw}\)
the source class sum. The CM transport of
Section~\ref{sec:rank-one-cm-transport}, evaluated at the same
target point \(h\), gives
\[
 \sigma(A_X(h)_i)=
 t_\sigma^{J_X}c_\sigma b_Y(u_\sigma^{-1})
               d_\sigma(h')\,Y^{\rm raw}(h)_{i^\sigma}.
 \tag{NB5}\label{eq:display-nb5}
\]
Here \(b_Y\) is the rank-twisted character of the conjugate
datum, \(i^\sigma\) permutes the real-place indices,
and \(d_\sigma(h')=\sigma(\Delta(h'))/\Delta(h')\) for the target Hom action
\(h'\). The scale satisfies \(|t_\sigma|^2=\Omega^{-1}\).
The vacuum scalar \(c_\sigma\ne0\) depends only on \(\sigma\),
the rank and the original level.

\(\sigma^\#=c\sigma c\) gives the same
datum \(Y\). Its permutation agrees with that of \(\sigma\)
since \(E/\mathbb Q\) is abelian. To check the finite
character, write any finite norm-one idele as \(y/\bar y\)
by local Hilbert 90, taking unit preimages at almost all
places. Choose a finite ray modulus so that its ray units
map into the kernel of the finite character. A power
\(y^h\) is a principal idele \(a\) times a ray unit.
Automorphy expresses the corresponding \(h\)-th power
of the finite character value as a product of integer
powers of the embeddings of \(a/\bar a\).
All conjugates of these numbers have absolute value
one. Thus for each finite character value \(v\),
\(\sigma^\#(v)=\overline{\sigma(v^{-1})}=\sigma(v)\).
Permuting its infinity type and conjugating its finite
part therefore gives one automorphic character, on the
same level, for both complex automorphisms.

In each Gram term, \(D_{h'}=\Delta(h')\overline{\Delta(h')}\)
is a positive integral lattice index. Hence
\[
 d_\sigma(h')\overline{d_{\sigma^\#}(h')}=\frac{\sigma(D_{h'})}{D_{h'}}=1.
\]
The class weights and Gram matrix are
rational and the place permutation reindexes the basis.
Using \eqref{eq:display-nb5} in the two legs gives the equality
\[
 |\sigma\langle A_X,A_X\rangle|
       =|c_\sigma c_{\sigma^\#}|\,
              \Omega^{-J_X}\|Y^{\rm raw}\|^2 .
 \tag{NB6}\label{eq:display-nb6}
\]
The two character values in \eqref{eq:display-nb5} have modulus one.

Apply the proof of Proposition~\ref{prop:marked-line-norm} at the
untwisted level to the raw kernel. For the transported datum \(Y\), let
\(\lambda_{Y,\tau}=c_{Y,\tau}-z\) denote its local degree and put
\(W_Y=\bigotimes_\tau\operatorname{Sym}^{\lambda_{Y,\tau}}(\mathbb C^a)\).
Use a highest covector of norm one for the compact invariant Hermitian
form. The local monomial has Bargmann
square norm
\[
 \pi^{-a}\int_{\mathbb C^a}|Z_1|^{2\lambda}
                      e^{-\|Z\|^2}\,dZ=\lambda!.
\]
For a unit highest covector, compact Schur orthogonality gives the
scalar coefficient's square integral as the squared Weyl norm divided
by \(\dim W_Y\). Write \(v_j=\operatorname{vol}([U(j)])\) in the
original measures of Section~\ref{sec:marked-norm-line} and
\(S^0=S_M\cup\bar S_M\). Then
\[
 \begin{aligned}
 C_{a,S_M}
  &=\frac{v_a v_1}{\zeta_{F_0}(2z)}\prod_{w\in S_M}(q_w-1),\\
 \|Y^{\rm raw}\|^2
  &= C_{a,S_M}\dim W_Y\left(\prod_\tau\lambda_{Y,\tau}!\right)
                 L^{S^0}(z,(\nu_Y^{\rm bc})^{-1}).
 \end{aligned}
\]
Indeed, for \(q=\mathrm N v\) at a split pair \(w,\bar w\) off
\(S^0\), put \(A_w=\nu_Y^{\rm bc}(\varpi_w)\). The two Euler factors of the base change multiply to
\(|1-A_wq^{-z}|^{-2}\), with \(|A_w|=1\). At an inert place
the base change is trivial on the uniformizer of \(F_{0,v}\), and
its factor \((1-q^{-2z})^{-1}\) cancels the local zeta denominator.
All finite nonsplit places are inert by
Section~\ref{sec:different-additive-character-scales}. At an old
split pair, even for a ramified tame character, the character is
trivial on the principal-unit stabilizer. The local mass, the
target index, the square of the source index and the removed zeta
factor contribute together
\[
 \frac{q^{-a}}{q-1}(q^a-1)(q-1)^2(1-q^{-a})^{-1}=q-1.
\]
Thus the partial Euler product is positive, and its absolute
logarithm is bounded by \([E:\mathbb Q]\log\zeta(2)<4f\).
The vacuum and jet factors satisfy
\[
 \|\phi_X\|^2=|V_0^a|^2 M^{J_X}\langle A_X,A_X\rangle,
 \qquad |\pi_M|^2=M\in\mathbb Q_{>0}.
\]
In particular the common term at \(\sigma\) is
\[
 C_{\sigma,a,S_M}
 =\log\!\left(\left|\sigma\!\left(|V_0^a|^2\right)\right|\,
            |c_\sigma c_{\sigma^\#}|\, C_{a,S_M}\right).
\]
Equation~\eqref{eq:display-nb6} and the permutation of the local
degrees give
\[
 \log|\sigma\|\phi_X\|^2|
  =C_{\sigma,a,S_M}+r_X+
     \sum_\tau \bigl(\log(\lambda_{X,\tau}!)
                     +\lambda_{X,\tau}\log(M/\Omega)\bigr),
\]
where \(r_X=\log\dim W_Y+\log L^{S^0}(z,(\nu_Y^{\rm bc})^{-1})\).
Thus \(r_X\ge-4f\), and \(r_X\le4f\) for the empty partition,
when \(\dim W_Y=1\).

Take the fixed empty partition \(q_{\rm ref}=(\upsilon_1^{-z},z)\)
of the same rank, with trivial old unit characters and infinity
weight \(-z\) at each place. Its rank-twisted character is
\(\nu_{\rm ref}\upsilon_1^z=1\). The source still has its old principal
level and the target still has the vector fixer \(J_\varnothing\).
Since \(J_{\rm ref}=0\) and \(\dim W_{\rm ref}=1\), the norm on
these classes is
\[
 \|\phi_{\rm ref}\|^2
 =|V_0^a|^2 C_{a,S_M}
       L^{S^0}(z,(\nu_{\rm ref}^{\rm bc})^{-1})>0 .
\]
Here \(\nu_{\rm ref}=\upsilon_1^{-z}\); the same positive Euler
product formula with the main character gives \(\|\phi_X\|^2>0\). By Section~\ref{sec:marked-both-norm-jets}
at \(Q=\varnothing\), the values of
\(d_{\rm ref}\phi_{\rm ref}\), with \(d_{\rm ref}=M^{4fz}\), are
integral at every coefficient embedding above each \(\ell\).
In the class pairing, use the two embeddings \(\kappa\) and
\(\bar\kappa\) for the conjugate factors. The Weyl Gram matrix
is integral and every stabilizer order divides \(C_G\), by
Section~\ref{sec:marked-norm-line}. Hence
\[
 I_{\rm ref}=C_Gd_{\rm ref}^2\|\phi_{\rm ref}\|^2\ne0,
 \qquad v_\kappa(I_{\rm ref})\ge0
\]
for every \(\kappa\). The fixed multiplier
\(H=I_{\rm ref}/\|\phi_X\|^2\) therefore clears the
untwisted norm at every prime. Subtract the two
conjugate logarithms. The common constant cancels
and the main part sizes are at least \(\kappa_\tau\).
Monotonicity of \(J(n)=\log(n!)+n\log(M/\Omega)\)
gives
\[
 \log|\sigma H|\le \log(C_Gd_{\rm ref}^2)+8f
                     -\sum_\tau J(\kappa_\tau)
             \le J_*-\sum_\tau J(\kappa_\tau).
\]
For the last inequality,
\(\log(C_Gd_{\rm ref}^2)\le f((rt)^2+8z)\log M\).
Here \(z\le r\), \(\log M\le22\log b\), and
\(J_*=fxb(\log b)^3/(mk)\) dominates this expression and \(8f\)
for fixed \(d,\epsilon\) and all sufficiently large \(x\).
If \(\sigma\) acts nontrivially on \(K\), then
\(c\sigma\in\operatorname{Aut}(\mathbb C/K)\) and
\(|\sigma H|=|(c\sigma)H|\). Applying the preceding bound with
\(c\sigma\) gives it for every complex automorphism on this same
old level. This is the fixed multiplier estimate
for the untwisted term of the reciprocal height.

\section{The common twist and bounds on critical values}
\label{sec:common-critical-twist}

\sectionopening{In this section, we apply the Selmer and trace estimates of
Part~\ref{part:congruences} to select one twist per coefficient place.
The two measured norm tests of Section~\ref{sec:norm-tests-and-trace-algebra}
then bound the critical values for all the prescribed pairs and both signs.}

Fix the admissible datum. For a coefficient place \(\kappa=(\ell,\iota)\)
put \(\bar\kappa=(\ell,\iota\circ\mathrm{conj})\) and normalize
\(v_\kappa(\ell)=1\). Write \(S_M\) for the old chosen places and
\(A_{\rm aut}=\prod_{w\in S_M}|\mathrm{GL}_{rt}(k_w)|\). For a
ramified critical pair \(p=(\nu,z)\), sign \(\epsilon=\pm1\), and
twist \(\eta\) of exact support \(Q\), put \(q_Q=\mathrm NQ\) and
\[
 R_{p,\epsilon}(\eta)
 =\frac{|L^{S_M\cup Q}(z,((\nu\eta^\epsilon)^{\rm bc})^{-1})|}
 {|L^{S_M}(z,(\nu^{\rm bc})^{-1})|}.
\]
The superscript omits the conjugates of the indicated places as well.
Let \(\beta\) be either inverse base-change character in the ratio,
and omit a conjugation-stable set \(S'\) containing its ramified
places. For real \(s>1\), the factors at a split pair and an inert
place above a place of norm \(q\) are respectively
\[
 |1-\beta(\varpi_w)q^{-s}|^{-2},\qquad (1-q^{-2s})^{-1}.
\]
At the inert place a uniformizer from \(F_0\) has trivial base-change
character. Thus the absolutely convergent product is positive.
At the endpoint \(z=1\) we have \(c_v\ge1\) at every infinite
place by Section~\ref{sec:notation-comparison}. In the complex
coordinate of the CM type, the finite-order twist leaves the
restriction of \(\beta\) to the unit circle equal to
\(u\mapsto u^{2c_v}\). Both \(\beta\) and \(\beta^2\) are therefore
nontrivial on the ideles of module one, so their Hecke functions
are holomorphic at one \cite[\S\S4.4--4.5]{TateThesis}.
For real \(s>1\),
\[
 \zeta_E^{S'}(s)^3|L^{S'}(s,\beta)|^4|L^{S'}(s,\beta^2)|\ge1
\]
by the logarithmic Euler-product argument of
Section~\ref{sec:rank-two-doubling-local-integrals}. A zero at one would
make the left side tend to zero, since \(\zeta_E\) has a simple pole.
Removing finitely many Euler factors preserves nonvanishing at every
\(z\ge1\). The common twist chosen below controls the valuations of
these ratios.

\smallskip
\subsection{Signed systems for the critical pairs}
\label{sec:critical-signed-systems}

\sectionopening{In this subsection, we form the systems for the common torsion choice of Proposition~\ref{prop:joint-norm-selmer-twist}.}

Write each of the two marked coefficient formulas as
\(F_{p,Q}(\eta)=\sum_i c_i(Q)\eta(u_i)\). At \(\ell\nmid q_Q\)
the coefficients are integral at every coefficient embedding. Use the signed array
\[
 \Theta_{p,\epsilon,Q}
    =\sum_i\iota(c_i(Q))[u_i^{-\epsilon}]_Q.
\]
For the inverse avatar \(\psi=\eta^{-1}_\ell\), evaluate a norm-one
class \([u]_Q\) on an Artin preimage of \(u=y/\bar y\).
The norm-one quotient law makes the value independent of its
preimage and gives \(\iota(\eta(u)^{-1})\).
Therefore \(\psi(\Theta_{p,\epsilon,Q})=\iota(F_{p,Q}(\eta^\epsilon))\).
The sign is in the array, so each sign is evaluated with the same
\(\psi\).

The unit-valued character in the Euler norm relation is
the avatar \(\vartheta_\epsilon\) of
\((\nu^{-\epsilon})^{\rm bc}\). Put
\(A_w=\iota((\nu\eta^\epsilon)^{\rm bc}(\varpi_w))\).
In the geometric Artin convention we have
\[
 (\vartheta_\epsilon\psi)(\operatorname{Fr}_{w,\rm geom})
       =A_w^{-\epsilon},\qquad
 (\vartheta_\epsilon\psi)(\operatorname{Fr}_{w,\rm ar})
       =A_w^\epsilon .
\]
Indeed \(\nu^{-\epsilon}\eta^{-1}=(\nu\eta^\epsilon)^{-\epsilon}\),
and the two Frobenius elements are inverses. Each
Euler-factor pair is invariant under \(A_w\mapsto A_w^{-1}\). On an
unramified enlargement of the nominal modulus the rank-one
system deletes the pair at exponent \(z\), and the rank-two
system deletes the pairs at exponents \(0,1\). The rank-one
normalizing power of \(q_Q\) cancels the local mass at
each new place even when the residue character is trivial.
In rank two the local multiplier at \(0,1\) is
\eqref{eq:rank-two-euler-deletion}, with the same
fixed jet scalar for the two levels. These are multiplication
identities even if a deleted factor vanishes.

For clarity, let \(\mathcal C_Q\) be the finite norm-one
class group with maximal integral units off \(Q\) and
principal units at \(Q\). The old level is part of the
fixed norm test and of \(\nu\).
Write \(P:\mathcal C_{Q\cup\{w\}}\to\mathcal C_Q\) for
the quotient and let \(b_w\) be the class of \(y_w/\bar y_w\)
where \(y_w\) is a uniformizer at the new split place \(w\nmid\ell M\)
and is one elsewhere. Put \(a_w=\iota(\nu^{\rm bc}(y_w))\).
The \(\ell\)-adic components of \(y_w\) are one, so its geometric
Artin image has this value under the avatar of \(\nu^{\rm bc}\).
The continuous avatar has compact image in the multiplicative group
of a finite coefficient field, so its valuation is zero. Away from
\(\ell\) and the old conductor its restriction to local units is
trivial, since the algebraic correction defining the avatar uses only
the components at \(\ell\). Thus it is unramified at all auxiliary
places, as required in Section~\ref{sec:joint-twist}.
The value at \(\bar w\) is \(a_w^{-1}\), since base change is
evaluated on \(y/\bar y\). Put
\(\mathcal E_p=\{z\}\) for \(z\ge2\), \(\mathcal E_p=\{0,1\}\)
for \(z=1\). Then
\[
 P_*\Theta_{p,\epsilon,Q\cup\{w\}}=
 \Theta_{p,\epsilon,Q}
 \prod_{e\in\mathcal E_p}
    (1-q_w^{-e}a_w^{-\epsilon}[b_w])
    (1-q_w^{-e}a_w^\epsilon[b_w]^{-1}).
\]
Evaluating at \(\eta^{-1}\) gives the multiplication
identity above with \(A_w=a_w\iota(\eta^\epsilon(b_w))\).
The kernel of \(P\) is the image of the local units at the
new split place. If a power of a character of
\(\mathcal C_{Q\cup\{w\}}\) is trivial there, apply this
identity to the power descended to \(\mathcal C_Q\).
Every character of \(\mathcal C_Q\) has trivial residue
part at \(w\), and these characters separate its group
algebra in characteristic zero. Indeed, take a finite extension \(K_\ell\)
containing the displayed coefficients and all character values of
\(\mathcal C_Q\). If \(D=\sum_c d_c[c]\) is the difference of the two sides,
Fourier inversion in \(K_\ell\) gives
\[
 |\mathcal C_Q|d_c=\sum_{\chi\in\widehat{\mathcal C_Q}}
                         \chi(c)^{-1}\chi(D)=0.
\]
Thus each \(d_c=0\) in \(K_\ell\). The identity holds in its valuation
ring coefficient by coefficient, including when \(\ell\mid|\mathcal C_Q|\),
since \(q_w,a_w\) are units and the arrays are integral.
It supplies the norm relation of Section~\ref{sec:joint-twist}.

For \(Q=J\) and the auxiliary characters \(\chi_w\) of that section,
choose finite idele representatives \(y_i\) with
\(u_i=y_i/\bar y_i\) in \(\mathcal C_Q\). With \(N\) the auxiliary exponent,
put \(n_{iw}=[-\epsilon\chi_w(\operatorname{Art}y_i)]_{\ell^N}\),
the representative between \(0\) and \(\ell^N-1\). The integral polynomial
\[
 P_{p,\epsilon,Q}(X)=\sum_i\iota(c_i(Q))
                              \prod_{w\in Q}(1+X_w)^{n_{iw}}
\]
has value \(\iota(F_{p,Q}(\eta^{j\epsilon}))\) at
\(X_w=\zeta_w^j-1\) whenever \(\zeta_w^{\ell^N}=1\) for each \(w\) and
\(\prod_{w\in Q}\zeta_w^{\chi_w}\) is the inverse avatar of \(\eta\).
The signs therefore use one torsion tuple.

For exact support the two marked norm formulas give
\[
 \frac{F_{p,Q}(\eta^\epsilon)}{F_{p,\varnothing}(1)}
 =\begin{cases}
     R_{p,\epsilon}(\eta),&z\ge2,\\
     q_QR_{p,\epsilon}(\eta)^2,&z=1.
   \end{cases}
\]
At \(Q=\varnothing\) the two values are
\[
 F_{p,\varnothing}(1)=
 \begin{cases}
 C_G d_p^2\|\Phi_1\|_{J_\varnothing}^2,& z\ge2,\\
 |C_G s_p\Lambda_\varnothing(1)|^2,&z=1 .
 \end{cases}
\]
The first uses the old vector fixer \(J_\varnothing\); the second
uses the determinant test modulo \((\pi_M)^2\) and the full standard
level \(K_2\) of \eqref{eq:determinant-marked-period}. Positivity
follows from \eqref{eq:marked-rank-one-norm} in the first case and
from the functional equation and nonvanishing at one in
Section~\ref{sec:rank-two-doubling-local-integrals} in the second.
Write \(a_p=F_{p,\varnothing}(1)>0\) and let
\(\overline{\mathbb Z}\) be the ring of algebraic integers.
The two integral expansions give
\[
 c_i(Q)\in\overline{\mathbb Z}[1/q_Q],
 \qquad a_p\in\overline{\mathbb Z}\setminus\{0\}.
\]
Indeed, fix \(\ell\nmid q_Q\). If \(c_i(Q)\) were transcendental,
an isomorphism \(\mathbb C\simeq\overline{\mathbb Q}_\ell\)
could send it to \(u/\ell\), for a transcendental unit
\(u\in\mathbb Z_\ell^\times\), by extending transcendence bases.
This contradicts integrality at every embedding above \(\ell\).
For an algebraic coefficient, integrality at every prime away from
\(q_Q\) gives the displayed localization. At \(Q=\varnothing\) one has
\(q_Q=1\). In particular \(a_p\) is fixed before the auxiliary places
and may have positive valuation at the coefficient prime.

\smallskip
\subsection{Original Hecke systems and their integral models}
\label{sec:critical-hecke-systems}

\sectionopening{In this subsection, we define the lift systems corresponding to the arrays of Section~\ref{sec:critical-signed-systems}.}

Fix the coefficient embedding above \(\ell\). Let \(\mathcal A\) be the
set of pairs \((j,b)\), where \(1\le j\le m\) and \(b\) is an
outside-level Hecke system in the good space on \(W_m\).
Let \(\mathcal B\) be the set of \((j,p)\), where \(p=(\nu,z)\)
is main for \(j\), so that
\[
 m<z\le r,\qquad \nu_{\rm tame}=\chi_M^j,\qquad
 \mathrm{wt}_v(\nu)=-c_v,\qquad w_j(v)+r-t\le c_v\le w_j(v).
\]
The spaces of principal-level forms are finite dimensional.
For a fixed infinity type and fixed finite level the characters in
\(\mathcal B\) differ by characters of a finite norm-one class
quotient. The bounds on \(c_v,z\) and \(j\) therefore make
\(\mathcal B\) finite.

For \((j,b)\in\mathcal A\), take a nonzero form of system \(b\) in
the image of a good central type idempotent on \(W_m\). This is
possible because the sum of the good idempotents fixes the good
space, and each idempotent commutes with the off-level Hecke
operators. The residue action on its algebraic form is the one
obtained by reducing at the prescribed level, since the principal
kernel fixes the form and the algebraic conversion commutes with
right translation.

The attached lower representation \(R_b\) has the local type
parameters of the chosen constituent on \(W_m\). Set
\[
 T_{j,b}=\theta_j R_b,\qquad
 \theta_j=\operatorname{av}_\ell
       \bigl(u\longmapsto\mu_j^{-1}(u/\bar u)|u|^{(r-t)/2}\bigr),
\]
where \(\mu_j\) is the original descent character of lift \(j\).
The local--global comparison gives the scaled lower parameters of
\(T_{j,b}\). On each nonzero lift,
Section~\ref{sec:main-trace} identifies the normalized upper trace,
with the string \(\chi_{\rm cyc}^{-a}\), \(0\le a<t\).
The normalization changes the raw polarization exponent \(1-r\)
to \(1-t\), since \(\theta_j\theta_j^c=\chi_{\rm cyc}^{r-t}\).
Its jumps are \eqref{eq:separated-hodge-tate-intervals}.

For \((j,p)\in\mathcal B\), use the constant system on the
original norm-one line. The raw attachment is the trivial
character, with jump \(0\) and parameter \(X-1\) at every distinguished
place. Put
\[
 t_p=2z-1,\qquad
 T_{j,p}=\operatorname{av}_\ell
      \bigl(u\longmapsto\nu^{-1}(u/\bar u)|u|^{\,1-z}\bigr).
\]
This is the same normalization with lower rank \(1\) and upper
rank \(2z\). Its polarization exponent is \(1-t_p\) and its
single jump at \(\sigma\) is \(z-1-\varepsilon_\sigma c_v\).
In particular
\[
 |\varepsilon_\sigma(z-1-\varepsilon_\sigma c_v)+w_j(v)|
     \le t .
\]
Indeed \(0\le w_j(v)-c_v\le t-r\) and \(z-1<r\).
As \(w_j(v)>2(r^8)^2+t\), there are no small jumps, and the two
conjugate jumps add to \(2z-2\). For every allowed twist the
lift of the constant line form is nonzero: its squared norm in
Proposition~\ref{prop:marked-line-norm} is a positive scalar
times an absolutely convergent, nonvanishing unitary Euler product
at \(z>m\ge1\). Section~\ref{sec:main-trace} therefore gives the
string of length \(t_p\) for its upper system.

The unscaled parameter \(X-1\) is the trivial character of each
\(\mathrm{GL}_1(k_w)\). It also fixes the upper lift in the
normalized residue action. For a tuple \(g\) of residue scalars
choose the indicated lower integral lift and the upper integral
lift of its first block. Their simultaneous Weil action on the
marked column multiplies it by
\(\prod_{w\in S_M}\nu_w(\det g_w)^{-1}\).
In the marked split matrix coordinates, if \(i_0\) is the
original block inclusion, the two lifts act on the support by
\(X\mapsto k'Xk^{-1}\), up to the fixed transpose convention.

Its reduction fixes \(i_0\), since \(\operatorname{diag}(g_w,1)i_0
=i_0g_w\). The integral matrix lattice is preserved and both
determinants are units. The two splitting-character factors have
opposite rank powers of the splitting character and leave
\(\nu_w(\det g_w)^{-1}\) at \(w\).
The same identity holds after the auxiliary twist, whose
tame part is trivial on \(S_M\). Changing the source variable
in the theta integral shows that the upper translation multiplied
by \(\prod_{w\in S_M}\nu_w(\det g_w)\) acts on the lift as
the lower translation acts on the source. The constant vector is
fixed. Hence the mean over the \(\mathrm{GL}_1(k_w)\) fixes
the line, which is the required \(X-1\) idempotent. Its
normalized inertial root instead names \((\chi_{M,w}^j)^{-1}\)
in the original parameter convention. It is nontrivial since
\(1\le j\le m<q_2\).

At rank \(r\), the same marked residue equivariance on the
vector column gives the corresponding assertion for every
good type component of a lower eigenform on \(W_j\).
Decompose the good space on \(W_j\) into simultaneous
eigenspaces for the split spherical Hecke operators at every
place off the level and its conjugate, and for the finite
central type projectors. These operators commute and are normal.
For any nonzero piece, its original system occurs on \(W_m\):
the common Hecke test of Section~\ref{sec:marked-target-dimension},
projected to this tuple and this system, has the same trace
on \(W_j\) and \(W_m\).

The hypotheses of that trace argument
hold for both source spaces, since the same two primitive finite marks
and the prescribed common regular real parameter occur there.
For every nonzero vector \(y\) in such a piece,
Proposition~\ref{prop:first-lift-gram} on the original single-lift
space gives, at the twist \(\eta=\xi^j\) used below,
\[
 \|u_{j,\eta}y\|_{\rm class}^2
 \ge \tfrac12 A_j c_Q(\xi)\|y\|^2>0 .
\]
The residue equivariance preserves its specified upper type.
Fix the original choice of \(R_b\) on the definite space \(W_m\).
For each resulting lifted component of system \(b\) and type \(c\),
the split polynomial calculation of
Section~\ref{sec:normalized-trace-multiplicities} gives, for its
normalized upper attachment \(\widetilde R_{\rm lift}\),
\[
 \operatorname{tr}\widetilde R_{\rm lift}(g)
 =\eta_\ell^{-1}(g)\operatorname{tr}T_{j,b}(g)
     +\sum_{a=0}^{t-1}\chi_{\rm cyc}(g)^{-a}
 \qquad(g\in G_E).
\]
Here \(\eta_\ell^{-1}\) is the avatar of the inverse auxiliary character.
The formula follows at the cofinite split Frobenius classes from
the eigenvalues of \(b\) and extends by density and continuity.
The component retains its own type projector, by the residue
equivariance above. Thus the same \(T_{j,b}\) supplies the trace
comparison for every such component and every allowed twist.
The lifts of the pieces span the original good lift image.

They lie in the image of their prescribed upper type projectors,
and their split Hecke polynomials are the lift polynomials
of the corresponding systems in \(\mathcal A\).
Therefore the finite list supplies a main summand for every
generator used in clearing on the original lift image.

\smallskip
\indent\textit{Integral models and the full matrix span.}
For the original systems take \(K_\ell/\mathbf Q_\ell\) to be the
normal closure of a finite field containing all their matrix entries,
the prescribed lattices, scalar values and marked eigenvalues.
For completeness a continuous representation of a profinite group
in \(\mathrm{GL}_n(\overline{\mathbf Q}_\ell)\) has its image
defined over a finite extension. Exhaust
\(\overline{\mathbf Q}_\ell\) by an increasing countable sequence
of finite extensions, using finiteness of the extensions of each
fixed degree of \(\mathbf Q_\ell\). The inverse images of the
corresponding matrix groups are closed subgroups. By Baire one
has interior and hence finite index. Adjoin the matrix entries of
finitely many coset representatives to its coefficient field.
If \(\rho\) is the representation and \(L_0\) is an initial
\(O_{K_\ell}\)-lattice, compactness gives an integer \(a\ge0\) such that
\[
 L_0\subseteq\sum_g\rho(g)L_0\subseteq\ell^{-a}L_0 .
\]
The middle module is invariant and finite free over the DVR.
It gives a model over every larger coefficient ring by scalar extension.

Let \(L\) be any such invariant lattice over a ring \(O\) containing
the relevant inertia eigenvalues. At rank \(r\) choose a primitive
place above an old prime distinct from \(\ell\). The preceding
primitive-parameter calculation gives \(r\) mutually incongruent
eigenvalues for the specified tame generator \(s\).
Their Lagrange idempotents belong to the \(O\)-span of the
group image and split \(L\) into free lines of rank one.

An arithmetic Frobenius \(\phi\) at this place permutes the
lines in one cycle and has unit entries between the lines
in integral bases, since its inverse preserves the lattice.
Thus the products of the idempotents and powers of \(\phi\)
give all matrix units up to units. The span is an algebra
and is \(\operatorname{End}_O(L)\). The operator \(\phi^r\)
acts on every line by the same product of the \(r\) unit
multipliers, with cyclotomic value \(p_i^r\).

At rank one the full span follows from the identity and
the same Frobenius is itself scalar, with cyclotomic value \(p_i\).
After reduction over any extension of the residue field, the
matrix units still span. Consequently every lattice in either
rank has absolutely irreducible reduction. A scalar unit-valued
twist preserves the span, since each matrix is multiplied by
a unit.

The old type calculation bounds the inertial determinants at
every original place prime to \(\ell\), with the same chosen tame
generator at a distinguished place and its conjugate inverse. In each
summand one may choose the scalar inertia element supplied by
that calculation, with scalar \(\zeta\) satisfying
\(\zeta^{h\ell^a}-1\in O^\times\) for \(a\ge0\),
\(1\le h\le4\operatorname{rank}(L)+2\).
This element is chosen for the summand and need not be the
common reference tame generator \(g_0\).
The twists are unramified at the scalar inertia place, so on
the twisted lattice the same element acts by \(\zeta\).
The unit \(\zeta-1\) gives the normalization
\(z(\gamma)=0\). Adding the coboundary of
\(-(\zeta-1)^{-1}z(\gamma)\) imposes this condition uniquely.

Use one common \(g_0\) and torsion cutoff for
\(\mathcal A\amalg\mathcal B\).
The joint choice applies every power of the selected character to
\emph{every} original summand in this union. The ramified critical
pairs and their signs give the separate norm tests. The character
is trivial on the full decomposition groups above \(\ell\), so
the selected local lattice is the scalar extension of the original
one there.

The finite-depth bound passes to divisible coefficients.
Let \(L_0\) be the selected twisted lattice over \(O_0\),
and let \(O\supset O_0\) be a finite coefficient DVR.
Write \(K_0,K_O\) for the fraction fields. After the torsion
tuple and the raised systems have been chosen, take for the joint
trace and crystalline calculations the common normal closure specified
in Section~\ref{sec:marked-ribet-coefficient}. For every finite
coefficient extension, the scalar-extended lattice
\(L_O=L_0\otimes_{O_0}O\) satisfies
\[
 (K_O/O)\otimes_O L_O
   =\bigl((K_0/O_0)\otimes_{O_0}L_0\bigr)\otimes_{O_0}O .
\]
The coordinate projections for an \(O_0\)-basis of \(O\)
commute with Galois and preserve the scalar normalization
and the inertia restrictions. At \(v\mid\ell\) they take
a crystalline cocycle and its period-ring primitive to
ones over the original coefficient field. Thus the old
linear relations extend to relations on the enlarged
crystalline module, by the argument in
Section~\ref{sec:main-row-budgets}.
Each coordinate of a cocycle satisfying the enlarged
Selmer conditions lies in the original module
\(\mathcal S_0\). For the enlarged module \(\mathcal S_O\),
this gives
\[
 \mathcal S_O\subseteq\mathcal S_0\otimes_{O_0}O,
 \qquad
 \frac{\operatorname{length}_O\mathcal S_O}{v_O(\ell)}
 \le\frac{\operatorname{length}_{O_0}\mathcal S_0}{v_{O_0}(\ell)} .
\]
The last inequality follows because the ramification
index multiplies both lengths after scalar extension
and the uniformizer valuation of \(\ell\).

\subsection{The common specialization and its valuations}
\label{sec:critical-common-specialization}

\sectionopening{In this subsection, we use Proposition~\ref{prop:joint-norm-selmer-twist} for the signed systems of Section~\ref{sec:critical-signed-systems}.}

The norm tests include each ramified critical pair with both signs.
Let \(\mathcal P_{\rm ram}\) denote these pairs. Their critical integers
and infinity weights lie in finite sets, and characters of any one
weight differ through the fixed finite norm-one class quotient at the
old level. For \(\mathcal A,\mathcal B\) as in
Section~\ref{sec:critical-hecke-systems}, the number of polynomial
evaluations, counted with multiplicity over the powers \(1\le j\le m\), is
\[
 m\bigl(|\mathcal A|+|\mathcal B|+2|\mathcal P_{\rm ram}|\bigr).
\]

Choose an old split place \(w_*\in S_M\) away from \(\ell\);
one exists since the two rational level primes are distinct.
Use the common tame generator \(g_0\) from
Section~\ref{sec:marked-inertia-characters} at \(w_*\).
With \(q=\mathrm Nw_*\), choose \(D\) divisible by the degrees of all irreducible
factors of the original type polynomials there, so that \(\omega_D(g_0)\)
generates \(\mathbb F_{q^D}^{\times}\).
The determinant bounds of Section~\ref{sec:main-row-budgets} then hold
at both \(g_0\) and \((g_0^c)^{-1}\) for every original summand.
The norm of \(\omega_D(g_0)\) generates \(\mathbb F_q^{\times}\)
and equals \(\omega_1(g_0)\).
For each ramified pair the residue character there is nontrivial,
so either signed avatar takes \(g_0\) to a root \(\zeta\ne1\)
of order \(h\mid q_{w_*}-1\). The cyclotomic character is one
on this inertia group. Thus the untwisted value of each of the
two Euler factors at exponent \(e\) has valuation
\(v_\kappa(1-\zeta^{\pm1})=v_\kappa(1-\zeta)\).
The identity
\[
 h=(1-\zeta)\sum_{i=0}^{h-1}(h-1-i)\zeta^i
\]
gives \(v_\kappa(\zeta-1)\le v_\ell(q_{w_*}-1)\).
Thus the first-prime bound is the augmentation valuation
plus at most \(4v_\ell(q_{w_*}-1)\), as there are at most two
Euler exponents.

Fix the norm systems, the coefficient ring for the
original Selmer lattices and avatar congruences, the
Selmer truncation, and the neighborhood of \(g_0\)
before choosing the auxiliary exponent. The uniform
bound on the number of auxiliary places permits this
exponent to be chosen before the actual auxiliary primes.
After selecting that finite prime set, the polynomials
for specialization have integral coefficients in
\(\overline{\mathbb Q}_\ell\). They and the finitely many
test points lie in a finite coefficient extension.
In Proposition~\ref{prop:joint-norm-selmer-twist} the order bound
\(\ell^H\) precedes the auxiliary character level \(\ell^{N_{\rm tor}}\), and the set \(Q=J\) of
auxiliary places precedes the polynomials formed from \(F_{p,Q}\).
Lemma~\ref{lem:common-torsion-specialization}, applied in that
proposition, selects a single torsion tuple at tolerance
\(2^{-\ell}\) for both signs and all powers \(1\le j\le m\).
For the triangle and turn factors of Section~\ref{sec:critical-exchange-height},
the auxiliary powers are respectively \(j-i\) and \(j+1\).
Their old tame powers are \(j-i\) and \(i+j+2\), between \(1\)
and \(2m<q_2\), and their weight bounds include the required critical
points. The same list contains \(p_{\rm aux}=(\chi_M\upsilon_1^{-2},2)\)
from Section~\ref{sec:four-block-point-test}. Its old unit character
at each \(w\in S_M\) is the character of exact order \(q_2\) from
Section~\ref{sec:splitting-level-characters}. Its infinity weights are
\(-2\), and its new twisting power is the same \(j\) as for the main pair.

In choosing the auxiliary primes, exclude all places above
\(\ell p_0p_1 N\), with \(p_0,p_1,N\) the three rational level primes
fixed in Section~\ref{sec:datum}. The resulting degree-one support \(Q\)
is disjoint from its conjugate and avoids this set. The
norm-one quotient law identifies the selected product of
characters with the inverse avatar of one torus character
\(\xi_\kappa\). Its powers \(1,\ldots,m\) have support exactly
\(Q\), since the grid excludes every trivial tame component
at all these powers.

Write \(u_\ell=v_\ell(A_{\rm aut})\). Proposition~\ref{prop:joint-norm-selmer-twist}
gives the following bounds in the trace comparison for each
selected power \(\eta=\xi_\kappa^j\), with \(\psi\) the inverse avatar
of \(\xi_\kappa\):
\[
 \begin{aligned}
 \mathrm{sel}&\le (4f+3)r u_\ell+2^{-\ell}=e_\ell,\\
 \mathrm{ram}&=\sum_{w\in Q}v_\ell\bigl(\psi^j(\gamma_w)-1\bigr)
                   \le |Q|a_0\le 2^{-\ell-1}.
 \end{aligned}
\]
The first line bounds the normalized Selmer lengths with divisible
coefficients, since each main summand has rank at most \(r\).
The second sum uses one member of each auxiliary pair.
Since \(\psi\) factors through \(y\mapsto y/\bar y\), we have
\(\psi(cgc^{-1})=\psi(g)^{-1}\) for complex conjugation \(c\).
Thus at the conjugate tame generator the valuation is the same,
by \(v_\ell(u^{-1}-1)=v_\ell(u-1)\) for a unit \(u\).
At every \(v\mid\ell\) the twisting character restricts trivially
to \(G_{E_v}\), so Section~\ref{sec:relative-crystalline-colength}
applies to the original local lattice after coefficient extension.
At \(w\in Q\cup\bar Q\) the residue characteristic differs from
\(\ell\), so the contribution above comes from the tame character.
The norm tests independently give
\[
 v_\kappa F_{p,Q}((\xi_\kappa^j)^\epsilon)
  \le v_\kappa F_{p,\varnothing}(1)
          +4v_\ell(q_{w_*}-1)+2^{-\ell}.
\]
The right side is finite because \(a_p\ne0\), so
\(F_{p,Q}((\xi_\kappa^j)^\epsilon)\ne0\). For
\(\eta=\xi_\kappa^j\) the exact-support identity of
Section~\ref{sec:critical-signed-systems} gives
\[
 R_{p,\epsilon}(\eta)^{1+\mathbf1_{z=1}}
  =q_Q^{-\mathbf1_{z=1}}
      \frac{F_{p,Q}(\eta^\epsilon)}{F_{p,\varnothing}(1)}
      \in\overline{\mathbb Q}^{\times}.
\]
Thus the positive real value \(R_{p,\epsilon}(\eta)\) is algebraic.
Since \(v_\kappa(q_Q)=0\), the exact-support formula gives
\[
 \begin{aligned}
 (1+\mathbf1_{z=1})v_\kappa R_{p,\epsilon}(\xi_\kappa^j)
  &=v_\kappa F_{p,Q}((\xi_\kappa^j)^\epsilon)
      -v_\kappa F_{p,\varnothing}(1)\\
  &\le 4v_\ell(q_{w_*}-1)+2^{-\ell}.
 \end{aligned}
\]
Consequently
\[
 v_\kappa R_{p,\epsilon}(\xi_\kappa^j)\le e_\ell .
 \tag{RT1}\label{eq:display-rt1}
\]
More precisely, put \(d_z=1+\mathbf1_{z=1}\) and
\(b_\ell=4v_\ell(q_{w_*}-1)+2^{-\ell}\). At the selected power,
integrality of \(F_{p,Q}(\eta^\epsilon)\) gives
\[
 -\frac{v_\kappa(a_p)}{d_z}
 \le v_\kappa R_{p,\epsilon}(\eta)
 \le \frac{b_\ell}{d_z}.
\]
The same bounds hold at \(\bar\kappa\) for this \(\eta\), since
\(R_{p,\epsilon}(\eta)\) and \(a_p\) are real. In particular, at
\(z=1\),
\[
 \max_{\lambda\in\{\kappa,\bar\kappa\}}
 |R_{p,\epsilon}(\eta)^{-1}|_\lambda\le\ell^{b_\ell/2},
 \qquad |x|_\lambda=\ell^{-v_\lambda(x)} .
\]
Here \(q_{w_*}-1\mid A_{\rm aut}\), so
\(4v_\ell(q_{w_*}-1)\le (4f+3)r\,v_\ell(A_{\rm aut})\). In particular,
at the same \(\eta=\xi_\kappa^j\) the second block of
Section~\ref{sec:four-block-class-character} satisfies
\[
 \frac{A_2(\eta)}{A_2(1)}
 =\frac{F_{p_{\rm aux},Q}(\eta)}{F_{p_{\rm aux},\varnothing}(1)}
 =R_{p_{\rm aux},+}(\eta).
\]

\smallskip
\subsection{Integral clearing and projected pairings}
\label{sec:critical-integral-pairings}

\sectionopening{In this subsection, we apply Proposition~\ref{prop:clearing-on-original-tests} to the models of Section~\ref{sec:critical-hecke-systems}.}

The first-order comparison on the selected twisted summands
gives the good-image clearing operator and the rank-one
projected pairing estimate below. In the notation of its local defect
\(F_\ell\), the odd-class integer \(X_{\rm odd}\), and the
original rank-one level class number \(h_1\), and \(Y_{\rm tr}=r^8\) from Section~\ref{sec:triangle-unit-input}, put
\[
 \begin{aligned}
 C_\ell={}&4fF_\ell+(1+2t)e_\ell+t v_\ell(X_{\rm odd})\\
   &+\bigl(8ft+3+(4t+1)Y_{\rm tr}^{22}+Y_{\rm tr}\bigr)v_\ell(A_{\rm aut}),\\
 B_\ell={}&C_\ell+v_\ell(h_1),\qquad J_\ell=B_\ell\log\ell .
 \end{aligned}
\]
The good-image operator clears the image of the orthogonal
projection on the integral tests orthogonal to the false
lifts, with determinant valuation at most \(r\dim(V)C_\ell\).
In rank one let \(\Pi\) project to the normalized
line \(\mathbb Cu\) for \(\eta=\xi_\kappa^j\).
The two tests \(a,a'\) must be integral at every coefficient embedding over \(\ell\) and perpendicular to the false
lifts defined by the kernel of the full descent.

The following pairing and central-average calculation
gives the line estimate
\[
 v_\kappa\langle\Pi a,\Pi a'\rangle\ge-B_\ell .
 \tag{RT2}\label{eq:display-rt2}
\]
\smallskip
\indent\textit{Integral pairings after the first-order comparison.}
Let \(D_Z\) be the good-image clearing operator obtained
from the first-order coefficients. The original class
pairing is the sum of the transported Weyl pairings with
denominators the stabilizer orders. The transport and
the integral Weyl evaluations use the same original
bases. The left test is integral also at the conjugate embedding used for complex conjugation. Each stabilizer
order divides \(C_G\) by the reduction argument in
Section~\ref{sec:marked-norm-line}. Thus
\[
 v_\kappa\langle a,C_G D_Z\pi_Z a'\rangle\ge0
\]
for the original tests, with the right test perpendicular
to the false lifts. The integer multiplication does not
affect the integral image property. The valuation per
eigenvalue is at most
\[
 \begin{split}
 &\mathrm{sel}+2t'\mathrm{ram}+4fr'F_\ell+\mathrm{err}_\ell+u_\ell\\
 &\qquad\le r'\bigl(4fF_\ell+(1+2t)e_\ell+
                                     \mathrm{err}_\ell+u_\ell\bigr).
 \end{split}
\]
Here \(\mathrm{sel},\mathrm{ram}\le e_\ell\) and
\(1\le r'\le r\), \(t'\le t\). This is the allowance \(r'C_\ell\)
in the good-image determinant. The \(C_G\) for this pairing
is in addition to the \(C_G^2\) in the first-order coefficient.

\smallskip
\indent\textit{Rank-one averaging on the original line.}
Let \(T=U(1)\), let \(K_1\) be the original chosen line level,
and let \(s_c\) represent the \(h_1\) classes of
\(T(F_0)\backslash T(\mathbf A_{F_0,f})/K_1\).
Take the representatives integral at \(\ell\).
To do this, write the inverse local component of each proposed
representative as \(a_v/\bar a_v\) by Hilbert 90, using a
split pair of factors at a split place. Approximate the
\(a_v\) at the places above \(\ell\) by a single \(a\in E^\times\).
Replacing the representative by its product with
\(a/\bar a\) puts the local components in the open integral compact.

For the main pair \((\nu,z)\) and its twist \(\eta\), let
\(\beta=(\nu\eta)\upsilon_1^z\) be the full marked target-leg
character. For a norm-one scalar \(x\) let \(T(x)\) act by
right translation by \(x I_{2z}\), multiplied by \(\beta(x)\).
This operator is unitary, commutes with the type projector
and spherical operators, and has adjoint \(T(x^{-1})\).
For the original line kernel \(K(g)\) one has
\[
 T(x^{-1})K(g)=K(gx).
\]
Indeed the simultaneous scalars \((x^{-1},x^{-1}I_{2z})\)
fix the Hom matrix variable. In the Weil action
their multiplier is \(\beta(x^{-1})^{-1}\), which
cancels that of \(T(x^{-1})\). The line stabilizers are trivial.
Put
\[
 u_{\rm raw}=\sum_c K(s_c),\qquad
 s_\eta=V_0^{2z}(\pi_Ms_{\rm jet})^{\sum_\tau(c_\tau-z)},
 \qquad u=\phi_\eta=s_\eta u_{\rm raw}.
\]
The scalar \(s_\eta\) is nonzero. The same identity and translation
of classes give \(T(x)u_{\rm raw}=u_{\rm raw}\) and \(T(x)u=u\).

Let \(\mathcal D\) denote normalized descent to the full
line form space. Its value at \(g\) is the pairing with
\(K(g)\). Set \(S=\sum_c T(s_c)\). Commutativity of the
torus gives
\[
 \mathcal D(Sy)(g)
    =\left\langle\sum_c T(s_c^{-1})K(g),y\right\rangle
    =\langle u_{\rm raw},y\rangle
    =\overline{s_\eta}^{-1}\langle u,y\rangle .
\]
The equality of the kernel sum uses that \(gs_c\) runs
over precisely the same line classes.

Apply Proposition~\ref{prop:clearing-on-original-tests} with
\(Z=\mathbf C u\) and \(e_0=Q=e_{X-1}\). Indeed, \(u\) is a nonzero
multiple of the lift of the original constant line form, and
Section~\ref{sec:critical-hecke-systems} gives its Hecke system
\(x_0\) and its \(X-1\) type. Thus \(\pi_Z=\Pi\). At every split
off-level place \(w\), the preceding descent identity and the
commutation of \(S\) with \(Q\) and \(K_w(X_w)\) give
\[
 S\bigl(\operatorname{ran}Q\cap u^\perp\cap\ker K_w(X_w)\bigr)
 \subseteq\operatorname{ran}Q\cap\ker\mathcal D\cap\ker K_w(X_w).
\]
The original test \(a'\) is perpendicular to the right-hand side.
Hence \(S^*a'\perp F_w\) for this line at every such \(w\).
Also \(S^*a'\) is integral at every embedding above \(\ell\):
each scalar translation by \(s_c^{-1}\) preserves the
integral local Weyl gauge. For a finite norm-one idele \(x\) integral
above \(\ell\), its class in the original quotient is killed by \(h_1\).
Write \(x^{h_1}=\gamma k\) with \(\gamma\in T(F_0)\) and \(k\in K_1\).
Then \(\gamma\) is integral above \(\ell\), and
\[
 \beta_f(x)^{h_1}=\beta_\infty(\gamma)^{-1}\beta_f(k).
\]
The first factor is a monomial in conjugates of an \(\ell\)-unit.
The second is a root of unity, since \(\beta_f\) is smooth on the
compact \(K_1\). Thus \(v_\kappa(\beta_f(x))=0\) at every embedding
above \(\ell\).
Since \(T(s_c)u=u\), we have \(\Pi S^*a'=h_1\Pi a'\).
On this line the original type projector satisfies \(Qu=u\). The
operator \(C_G c^2sQ\) therefore acts by the nonzero scalar
\(d_u=C_G c^2s(x_0)\), with \(v_\kappa(d_u)\le C_\ell\) by
Proposition~\ref{prop:clearing-on-original-tests} and
\(v_\ell(C_G)=u_\ell\). Applying the original class pairing to
\(a\) and \(S^*a'\) gives
\[
  v_\kappa\!\left(d_u h_1\langle\Pi a,\Pi a'\rangle\right)
   =v_\kappa\langle a,C_Gc^2sQ\Pi S^*a'\rangle\ge0 .
\]
This proves \eqref{eq:display-rt2}.

For the class-number factor, put \(T(\widehat{\mathcal O}_E)
=\prod_{v<\infty}T(\mathcal O_{E_v})\), with the analogous
interpretation at split places. The norm-one ideal map from
classes at this maximal compact into \(\mathrm{Cl}(E)\)
has kernel of order at most \(2^f\). For a principal ideal
\((a)\) in the kernel, \(a\bar a\) is a unit of \(F_0\).
Changing \(a\) by a unit changes this unit by a norm, and
if the resulting unit class is trivial there is a norm-one
generator.

Thus the kernel injects into
\(\mathcal O_{F_0}^\times/N_{E/F_0}(\mathcal O_E^\times)\).
The quotient has size at most \(2^f\) because the norm
subgroup contains the squares. The index from this maximal
compact to \(K_1\) is at most \((MN)^{2f}\), since \(K_1\)
contains the principal level \(MN\), and reduction modulo
\(MN\mathcal O_E\) has at most that many values. Hence
\[
 h_1\le 2^f h_E(MN)^{2f}.
\]
By the Minkowski bound \cite[Thm.~4.3]{MilneANT}, each class has
an integral representative of norm at most
\(D=(4/\pi)^f(2f)!\sqrt{|\Delta_E|}/(2f)^{2f}\).
Thus
\[
 h_E\le\sum_{\mathrm N\mathfrak a\le D}1
 \le D^2\zeta_E(2)\le 2^{2f}|\Delta_E|\zeta(2)^{2f}.
\]
All logarithms on the right-hand side of the bound for
\(h_1\) are polynomially bounded in \(x\) by the parameter
bounds in Section~\ref{sec:datum}.

For every finite set \(U\) of rational coefficient primes, factorization
gives \(\sum_{\ell\in U}v_\ell(H)\log\ell\le\log H\) for each
positive integer \(H\). Since \(C_G=A_{\rm aut}\) and
\(\sum_{\ell\in U}2^{-\ell}\log\ell\le\sum_{n\ge1}n2^{-n}=2\),
the bound in Section~\ref{sec:coefficient-local-defects} gives
\[
\begin{aligned}
 \sum_{\ell\in U}J_\ell
 &\le 108\cdot10^6\frac{fm}{k}\,b\log b
       +(1+2t)\bigl((4f+3)r\log A_{\rm aut}+2\bigr)\\
 &\quad +t\log X_{\rm odd}+\log h_1\\
 &\quad +\bigl(8ft+3+(4t+1)Y_{\rm tr}^{22}+Y_{\rm tr}\bigr)
          \log A_{\rm aut}.
\end{aligned}
\]
Dividing the first term by \(J_*=fxb(\log b)^3/(mk)\) gives
\(108\cdot10^6m^2/(x(\log b)^2)\to0\), since \(m^2\le4x\).
All other terms grow at most polynomially in \(x\), whereas \(J_*\)
and \(x_1\) exceed every fixed power of \(x\) for fixed \(d,\epsilon\).
Each summand \(J_\ell\) bounds the local contribution at every
embedding over the same rational prime.

For every finite set \(U\) of coefficient primes,
\[
 \sum_{\ell\in U}e_\ell\log\ell\le
  (4f+3)r\log A_{\rm aut}+2\le x_1,\qquad
 \sum_{\ell\in U}J_\ell\le J_*=\frac{fa(\log b)^3}{mk}.
 \tag{RT3}\label{eq:display-rt3}
\]
Here \(\log A_{\rm aut}\le (rt)^2 f\log M\), since the original
set contains one split half above each place over each of the two
level primes. These allowances are independent of the coefficient embedding, so one
may make the choice of \(\xi_\kappa\) independently at each
\(\kappa\). The first-order comparison is applied at
\(\kappa\) on that chosen twist and does not use the twist
selected at \(\bar\kappa\).

\smallskip
\subsection{Reciprocal heights of the main critical values}
\label{sec:critical-main-value-height}

\sectionopening{In this subsection, we use the local estimates of Section~\ref{sec:critical-integral-pairings} and the numerator test of Proposition~\ref{prop:four-block-numerator}.}

Fix \(j,p\) with \(p=(\nu,z)\) main. At both conjugate embeddings
take \(\eta=\xi_\kappa^j\) and the normalized lift
\(u=\phi_\eta\) of Section~\ref{sec:v2-four-block-main-numerator}.
Summing the inverse unit residues in the class formula of
Section~\ref{sec:marked-norm-line} gives this same vector
\(\Phi_\eta\), with vacuum and jet scalar
\(V_0^{2z}(\pi_Ms_{\rm jet})^{\sum_\tau(c_\tau-z)}\).
Use \(u_1=\phi_1\) at \(Q=\varnothing\) and
\(\rho=R_{p_{\rm aux},+}(\eta)>0\).
The marked numerator estimate gives a fixed \(c_0\ne0\) with
\(\log|\sigma c_0|\le J_*\) for every complex automorphism
and, for any coprime modulus and any coefficient embedding, an integral
test satisfying
\[
 v_\kappa\langle a,u\rangle\le v_\kappa(c_0\rho)+P_\ell,
 \qquad P_\ell=\sum_\tau S_\ell(\kappa_\tau,\tau).
 \tag{RT4}\label{eq:display-rt4}
\]
Here \(S_\ell\) is the local prime sum of
Section~\ref{sec:short-normalization}. The test is integral at every coefficient place above this
\(\ell\) and has the false-lift orthogonality of \eqref{eq:display-rt2}. This is the four-block
numerator test on the original rank-one lift.

Apply \eqref{eq:display-rt4} at \(\bar\kappa\) to the same \(\eta,u\) and
call the resulting test \(a'\). Using that \(\rho\) is real
and conjugating this inequality gives, for
\(I=\langle a,u\rangle\langle u,a'\rangle\ne0\),
\[
 v_\kappa(I)\le v_\kappa(c_0\bar c_0)+2v_\kappa(\rho)+2P_\ell.
\]
Apply \eqref{eq:display-rt2} to these two tests at \(\kappa\).
Proposition~\ref{prop:marked-line-norm} uses \(J_Q\) for \(u\)
and the old vector fixer \(J_\varnothing\) for \(u_1\). At the
trivial twist \(Q=\varnothing\) and \(q_\varnothing=1\). The vacuum and jet
scales agree in both norms. Thus
\[
 \frac{\|u\|^2}{\|u_1\|^2}=q_Q^{2z-1}R_{p,+}(\eta),\qquad
 \langle\Pi a,\Pi a'\rangle=\frac{I}{\|u\|^2}.
\]
Both norms are nonzero by the positive Euler products. It follows that
\[
 R_{p,+}(\eta)^{-1}
 =q_Q^{2z-1}\|u_1\|^2
       \frac{\langle\Pi a,\Pi a'\rangle}{I}.
 \tag{RT5}\label{eq:display-rt5}
\]
Here \(v_\kappa(\overline a)=v_{\bar\kappa}(a)\) for every
algebraic scalar \(a\). The numerator test at \(\bar\kappa\) applies
to this same \(\eta\), since \(\ell\nmid q_Q\). The projection
estimate \eqref{eq:display-rt2} is applied at \(\kappa\) with that same
\(\eta\).

For the untwisted term use the integral algebraic norm
\(I_{\rm ref}\ne0\) and the fixed empty reference pair of rank
\(2z\) from Section~\ref{sec:four-block-reference-norm}. Its multiplier
\(H=I_{\rm ref}/\|u_1\|^2\) satisfies
\[
 H\|u_1\|^2\text{ integral at every coefficient embedding},\qquad
 \log|\sigma H|\le J_*-\sum_\tau J(\kappa_\tau).
 \tag{RT6}\label{eq:display-rt6}
\]
Use the single fixed multiplier \(Hc_0\bar c_0\) in \eqref{eq:display-rt5}.
Its archimedean allowance is
\[
             3J_*-\sum_\tau J(\kappa_\tau).
\]
Since \(v_\kappa(q_Q)=0\), \eqref{eq:display-rt5} gives
\[
 \begin{aligned}
 v_\kappa\!\left(Hc_0\bar c_0 R_{p,+}(\eta)^{-1}\right)
 &\ge v_\kappa(I_{\rm ref})-B_\ell-2v_\kappa(\rho)-2P_\ell\\
 &\ge -B_\ell-2e_\ell-2P_\ell .
 \end{aligned}
\]
The last inequality uses \eqref{eq:display-rt1} at \(p_{\rm aux}\)
and \(v_\kappa(I_{\rm ref})\ge0\). Also
\[
 2\sum_{\ell\in U}P_\ell\log\ell\le\sum_\tau S(\kappa_\tau,\tau).
\]
Indeed \(2S_\ell(\kappa_\tau,\tau)\log\ell\) is the sum of the terms
of \(S(\kappa_\tau,\tau)\) at \(n=\ell^e\). Terms with \(\ell^e>a\)
vanish, since \(\kappa_\tau/\ell^e<1\) whereas every weight is at least
one. All terms are nonnegative.
Thus the archimedean allowance plus the finite-prime sum is at most
\[
 3J_*-\sum_\tau J(\kappa_\tau)+J_*+2x_1+\sum_\tau S(\kappa_\tau,\tau)
 \le 6J_*-\sum_\tau\bigl(J(\kappa_\tau)-S(\kappa_\tau,\tau)\bigr),
\]
by \eqref{eq:display-rt3} and \(x_1\le J_*\).

\begin{proposition}[Reciprocal height of the main critical ratio]
\label{prop:main-critical-height}
Let \((\xi_\kappa)_\kappa\) be the chosen family. For every main pair
\(p\) and its lift index \(j\),
\[
 \operatorname{Height}\bigl((R_{p,+}(\xi_\kappa^j)^{-1})_\kappa\bigr)
      \le 6J_* - d_{\rm dir},
 \qquad
 d_{\rm dir}=\sum_\tau\bigl(J(\kappa_\tau)
                                      -S(\kappa_\tau,\tau)\bigr).
\]
\end{proposition}

\smallskip
\subsection{Height of the exchange product}
\label{sec:critical-exchange-height}

\sectionopening{In this subsection, we use the same auxiliary twists as in Proposition~\ref{prop:main-critical-height} for the exchange factors.}

Use the untwisted lift character \(\mu_j^0=\chi_0(\upsilon_1^{-\Delta}\chi_M)^j\).
Its weight at \(\tau\) is \(-w_j(\tau)\), where
\(w_j(\tau)=\kappa_{j,\tau}=\kappa_j(\tau)=\kappa_\tau+(j+\tfrac12)\Delta\).
The following table lists the characters and critical endpoints in
reverse order of the measured exchanges of
Section~\ref{sec:gluing-three-exchanges}.
\[
 \begin{array}{c|c|c}
 \text{character}&\text{upper point}&\text{sign}\\ \hline
 \mu_j^0\upsilon_1^{j+(t-11m-1)/2}&7(m/2)+k/2&+\\
 \upsilon_1^{-m}\chi_M^j&m&+\\
 \upsilon_1^{-m/2}\chi_M^{-j}&m/2&-
 \end{array}
\]
Here \(\upsilon_1=\upsilon_E|_{T_1(\mathbb A_{F_0})}\).
Lowering the point keeps the character and its tame part.
For the interval with upper endpoint \((7m+k)/2\), put
\(s_j=j+(t-11m-1)/2\). For sufficiently large \(x\),
\[
 0\le s_j\le t-r,\qquad
 m<7m/2<u\le(7m+k)/2=(r+6m+1)/2\le r .
\]
At each such integer \(u\) the negative weight is
\(c_\tau=w_j(\tau)-s_j\in[w_j(\tau)+r-t,w_j(\tau)]\),
and the tame part is \(\omega^j\). These last \(k/2\) pairs
are therefore main for \(j\) by Section~\ref{sec:critical-hecke-systems},
and Proposition~\ref{prop:main-critical-height} applies. For the remaining
\(7m/2+m+m/2=5m\) pairs, \eqref{eq:display-rt1} suffices.
Their tame parts are the original nontrivial powers
\(\pm j\) of the old marked character. Write \((\chi_i,z_i,\epsilon_i)\) for the three rows of the table,
with \(\epsilon_i\in\{1,-1\}\). The three exchange identities of
Section~\ref{sec:gluing-three-exchanges} give
\[
 \frac{H_j(\eta)}{H_j(1)}
  =q_Q^{\sum_i z_i^2}
    \left(\prod_{i=1}^3\ \prod_{1\le u\le z_i}
                   R_{(\chi_i,u),\epsilon_i}(\eta)\right)^2.
\]
To see this, write \(M_\lambda^S(z)\) for the factor
\(M_\lambda(z)\) of Section~\ref{sec:normalized-period-exchange}
with split support \(S\). Base change commutes with inversion.
Thus the quotient for exchange \(i\) is
\[
 \frac{M_{(\chi_i\eta^{\epsilon_i})^{-1}}^{S_M\cup Q}(z_i)}
      {M_{\chi_i^{-1}}^{S_M}(z_i)}
 =q_Q^{z_i^2}\prod_{u=1}^{z_i}R_{(\chi_i,u),\epsilon_i}(\eta)^2 .
\]
The numerator omits both places above each new split prime. Its
conductor factor counts the chosen place once. The denominator retains
both Euler factors there. For the selected twist put
\[
 U_{i,u}=\frac{F_{(\chi_i,u),Q}(\eta^{\epsilon_i})}
                    {F_{(\chi_i,u),\varnothing}(1)} .
\]
Section~\ref{sec:critical-common-specialization} gives
\(U_{i,u}\in\overline{\mathbb Q}^{\times}\), with
\(R_{(\chi_i,1),\epsilon_i}(\eta)^2=q_Q^{-1}U_{i,1}\) and
\(R_{(\chi_i,u),\epsilon_i}(\eta)=U_{i,u}\) for \(u\ge2\).
Consequently
\[
 \frac{H_j(\eta)}{H_j(1)}
 =q_Q^{\sum_i z_i^2-3}
   \prod_{i=1}^3\left(U_{i,1}\prod_{u=2}^{z_i}U_{i,u}^{\,2}\right)
 \in\overline{\mathbb Q}^{\times}.
\]

Since \(\ell\nmid q_Q\), the conductor power is a unit at \(\kappa\).
For each main pair \(p\) with \(7m/2<u\le(7m+k)/2\) in the third
measured exchange, put \(h_p=H_p c_{0,p}\overline{c_{0,p}}\), using
\eqref{eq:display-rt4}--\eqref{eq:display-rt6}. An explicit
multiplier for the inverse exchange ratio is
\(h_j=\prod_p h_p^2\), with multiplicity over those points.
All other inverse ratios have multiplier one by
\eqref{eq:display-rt1}--\eqref{eq:display-rt3}. Thus
\[
 \operatorname{Height}\left(
   \left(\frac{H_j(\xi_\kappa^j)}{H_j(1)}\right)^{-1}\right)
      \le 10mx_1+k(6J_*-d_{\rm dir}).
\]
For the triangle and the two orientations in
Section~\ref{sec:deep-transport-arrays}, the characters on \(U(1)\)
and the powers at which their ratios are evaluated are
\[
\begin{array}{c|c|c|c}
 &\text{untwisted character}&\text{old tame part}&\text{auxiliary twist}\\ \hline
 1\le i<j\le m & \mu_j^0/\mu_i^0 & \omega^{j-i} &\xi_\kappa^{j-i}\\
 0\le i,j<m & \mu_{i+1}^0\mu_{j+1}^0 & \omega^{i+j+2} &\xi_\kappa^{j+1}
\end{array}
\]
Indeed a turn at \((a,b)\) uses the power \(b+1\) in the first
orientation and \(a+1\) in the reflected orientation.
The same cell \((i,j)\) is read at \((a,b)=(i,j)\) and \((j,i)\),
respectively. At each old place \(\omega_w\) has order \(q_2>2m\),
so the two displayed tame parts are nontrivial there and trivial
off the old support. By Section~\ref{sec:marked-level-characters},
the negative weights are \((j-i)\Delta\) and
\(w_{i+1}(\tau)+w_{j+1}(\tau)\), respectively.
For large \(x\), \((2m+1)r^8\le b\), \(\kappa_\tau\le b\)
and \(\Delta=2r^8\ge t\). Both weights thus lie in \([t,4b]\).
Every point \(1,\ldots,t\) occurs in the signed list, and the
prescribed powers of the selected twist all have the same exact
support \(Q\). Half-integral powers of \(q_Q\)
in these formulas also have valuation zero, since their
squares are integral powers of \(q_Q\).

\section{Determinant factors and the gluing operator}
\label{sec:period-gluing-operator}

\sectionopening{In this section, we track the determinant and measure factors in
Section~\ref{sec:normalized-period-exchange} through three period identities.
The resulting adjoint is the common period used in
Section~\ref{sec:common-period-injectivity}.}

\subsection{Products of determinants in the period comparison}
\label{sec:marked-stacked-determinant-transfer}

\sectionopening{In this subsection, we check how the product of archimedean determinants transforms in the
exchange of Section~\ref{sec:marked-partner-period}. The resulting
coefficient is used on the three pairs in
Section~\ref{sec:gluing-three-exchanges}.}

Let the kept real space have positive and negative
dimensions \(m,\ell\), the old small space dimensions
\(p,\ell\), and the definite target dimension \(a\).
The ordered positive basis satisfies \(m=p+a\).
At each infinite place \(\tau\) let \(c_\tau\) be
the number of stacked determinants. In the large and
small Fock spaces use the polynomials
\[
 P(\eta)=\prod_{\tau,i}\det[\eta_{\tau i};Z_\tau],
 \qquad
 Q(\eta)=
  \prod_\tau\det(Z^-_\tau)^{c_\tau+2s_0}
       \prod_{\tau,i}\det(\eta_{\tau i}Y_\tau),
 \qquad 2s_0=\dim W-2\ell .
\]
Here \(Z_\tau\) is the \(a\)-by-\(m\) block of
positive columns, \(Y_\tau\) is the \(m\)-by-\(p\)
positive block of the small vector, and \(Z^-_\tau\)
is its \(\ell\)-by-\(\ell\) negative block.
The basis used for the first and second covectors of
each determinant is the marked one. Put
\(\eta_0=[I_p\ 0]\) in that basis, at every place
and for every index.

Apply the measured partner comparison with the fixed
small vector \(Q(\eta_0)\). Let \(v\) be its large
real vector. We show that \(v\) can be replaced by
\(P(\eta)\) for every \(\eta\), with one
scalar multiplying the large side. At this point the scalar may vanish.
Write \(\alpha,\beta\) for the two determinant characters of the large
kernel. For the kernels of \((W,I_a)\) and \((V',W)\) the pairs of
characters are \((\alpha,\beta)\) and \((\alpha/\beta,\alpha)\),
respectively. At \((g,h)\) and \((x,g)\), both sides are multiplied
by \(\beta(\det g)^{-1}\) relative to the choice \(\beta=1\).
We cancel this common factor throughout the compact group calculation.
For fixed matched finite data and \(g\), the large period
is a continuous functional \(L_g\) in a real Fock moment
seminorm.

The matched support in the first coordinate is primitive, so the
kernel estimate at exponent zero in the integrated
variable bounds its absolute integral by \(C_g p_N(v)\).
The functionals \(L_g\) are invariant under the definite
target real group by right translation in the original
quotient.
The standard covariance under right translation in the
kept group gives \(L_g(\omega(k,u)v)=L_{gk}(v)\).
Write \(S_{gk}(Q(\eta_0))\) for the small period.
Proposition~\ref{prop:normalized-period-exchange} gives
\(L_{gk}(v)=c_\nu S_{gk}(Q(\eta_0))\), with \(c_\nu\ne0\).
The scalar \(\kappa\) obtained by projecting \(v\) below is
chosen before \(\nu\) and may vanish. For the projection, remove the
common factor \(\beta(\det g)^{-1}\) on both sides. Indeed the large
pair of characters is \((\alpha,\beta)\) and the small pair is
\((\alpha/\beta,\alpha)\). Thus in the circle calculation we take
\(\beta=1\), and restore the common factor after the averaging.

Let \(t(z)\) on the positive kept basis be diagonal
with \(z^{-2}\) on the \(p\) coordinates and \(z^{-1}\)
on the \(a\) coordinates, with \(|z|=1\). Use its
identity extension on the negative block, and put
\(u(z)=z^{-1} I_a\) in the target. In the real representation the target determinant exponent
is \(\ell-c_\tau\). The vacuum contributes
\(\det(u_\tau)^{-\ell}\), hence their product contributes
\(\det(u_\tau)^{-c_\tau}\).
For the operator
\[
             v\longmapsto
             z^{-a\sum_\tau c_\tau}\omega(t(z),u(z))v
\]
these scalar factors cancel. On polynomial vectors
the substitution scales all variables outside the
marked \(a\) columns by \(z\) and fixes the variables
in those \(a\) columns. Indeed on the positive columns
the substitutions use \(u(z)\) and \(t(z)^{-1}\);
on the negative columns the signed Fock coordinate
uses the conjugate factor of \(u(z)\).
Thus averaging over \(z\) sets all unretained
variables to zero. The remaining polynomial is in
the square \(a\)-by-\(a\) block at each place.

Under the definite target average this square
polynomial is projected to its left determinant
weight \(c_\tau\). This weight space consists of the
multiples of \(\prod_\tau\det(Z_\tau)^{c_\tau}\).
Indeed, a polynomial with that left covariance under
unitary matrices has it under the complexification
\(\prod_\tau\mathrm{GL}_a(\mathbb C)\), by differentiation
and complex linearity. On invertible square matrices
its value is determined by its value at the identity,
and polynomial continuation gives the statement.

The unit circle and the compact target average
are bounded operators on the Fock Hilbert space.
Polynomials are dense, and the resulting line is
closed. Hence for the fixed \(v\) these two averages
give \(\kappa P(\eta_0)\) for one scalar \(\kappa\),
independent of all the finite data, the modulus,
the character and \(g\).
The averages can also be evaluated inside the period.

To obtain polynomial approximation in the moments used by
\(L_g\), write \(p_k(f;A)\) for the integral of
\(|f(z)|(1+\|z\|)^k e^{-c\|z\|^2}\) over \(A\subset\mathbb C^{d_{\rm F}}\)
in the fixed Fock coordinates, and \(p_k(f)=p_k(f;\mathbb C^{d_{\rm F}})\).
For \(0<t_0\le t<1\), the dilation \(D_tf(z)=f(tz)\) satisfies
\[
 p_k(D_tf;\|z\|>R)\le
 t_0^{-2d_{\rm F}-k}p_k(f;\|z\|>t_0R).
\]
This is the substitution \(w=tz\), with the Gaussian decreasing
under the substitution. The tail bound and local uniform convergence
give \(p_k(D_tf-f)\to0\) as \(t\uparrow1\).
Circle extraction gives \(p_k(f_j)\le p_k(f)\) for each homogeneous
term \(f_j\). Thus, for fixed \(0<t<1\),
\[
 p_k\left(D_tf-\sum_{j=0}^J t^j f_j\right)
 \le\sum_{j>J}t^jp_k(f_j)
 \le \frac{t^{J+1}}{1-t}\,p_k(f).
\]
Orthogonality of the degrees gives the two limits in Fock norm as well.
The compact averages are bounded in the radial moments because
their substitutions are unitary and their character factors have
modulus one. Applying the bound for \(L_g\) passes the polynomial
identities to the period of \(v\) on the original finite level.

For \(k=(k_\tau)\in\prod_\tau U(m)\) define
\(\eta_k=\eta_0 k^{\rm t}\).
Direct substitution in the two determinant formulas
gives their real covariance. In the large polynomial
apply \(k^{-1}\) in the kept positive space to
\(P(\eta_0)\) to obtain \(P(\eta_k)\) times
\(\prod_\tau\det(k_\tau)^{c_\tau}\).
This follows by factoring \(k_\tau^{\rm t}\) out
of the full stacked matrix, so its determinant
is counted \(c_\tau\) times. In the small formula
the positive block changes by left multiplication
by \(k_\tau^{\rm t}\), the negative block stays fixed,
and its vacuum and splitting factor is
\(\prod_\tau\det(k_\tau)^{-c_\tau}\).

Apply the measured comparison at the real point
\(k t(z)\) and use these covariances.
The small basis there is \(z^{-2}\eta_k\),
so homogeneity contributes \(z^{-2p\sum c_\tau}\).
The factor \(\det(t(z))^{-c_\tau}\) contributes
\(z^{(2p+a)\sum c_\tau}\), which cancels the preceding
power and the additional \(z^{-a\sum c_\tau}\).
The determinant powers of \(k_\tau\) cancel between
the covariances. Hence the circle-averaged comparison
is the asserted identity at \(\eta_k\), with large
polynomial \(P(\eta_k)\), namely
\(\kappa L_g(P(\eta_k))=c_\nu S_g(Q(\eta_k))\).
This identity also holds if \(\kappa=0\).

It remains to justify the passage from \(\eta_k\)
to arbitrary families of coefficient matrices. At a fixed place
consider the polynomial space in \(m\)-by-\(p\)
matrices \(Y\) with \(F(Yu)=\det(u)^c F(Y)\).
For \(p=0\) this is the constant line.
For \(p>0\), it is a finite-dimensional representation
of \(\mathrm{GL}_m\) under left substitutions and
of \(U(m)\) by restriction. It is irreducible.
Indeed, in every irreducible summand of this
polynomial representation a highest weight line is
fixed by the lower unitriangular subgroup, using the
corresponding Borel. A polynomial fixed by that subgroup
is determined by one scalar.

On the dense set where the
first \(p\) covectors form an invertible block \(A\),
a lower block shear sends \(Y\) to \((A;0)\).
The right covariance then gives
\(F(Y)=\det(A)^c F((I_p;0))\).
Thus the entire unitriangular invariant space has
dimension one, and complete reducibility under \(U(m)\)
gives irreducibility. The finite space of homogeneous
degree \(pc\) is preserved by the action, and complexified
Lie algebra invariance identifies the summands under
\(U(m)\) and \(\mathrm{GL}_m\).
Consequently \(\prod_i\det(\eta_iY)\) is a finite
linear combination of the corresponding polynomial
at the matrices \(\eta_0 k^{\rm t}\). The same holds over all
places by tensor products.

The same coefficients work for the two-sided stacked determinant.
At a place with \(c_\tau=0\) the empty products equal one.
For \(c_\tau>0\), if the lower matrix \(Z\) has rank smaller
than \(a\), every stacked determinant vanishes.
Otherwise extend its covectors to an invertible square
matrix. Multiplying on the right by its inverse
turns \(Z\) into \([0\ I_a]\).
It follows that
\(\det[\eta_i;Z]=d\det(\eta_i Y_Z)\)
for a fixed \(Y_Z\), consisting of the first \(p\)
columns of that inverse, and a scalar \(d\) depending
on \(Z\) alone. Apply the polynomial linear combination
at \(Y_Z\), and use the same coefficients in each
large evaluation and in the small polynomial.
For every family \(\eta\) of covectors and every matched pair of
residue functions we therefore have
\[
 \kappa L_g(P(\eta))=c_\nu S_g(Q(\eta)).
\]
Writing \(A=R'_0/D_{\rm final}>0\) as in
Proposition~\ref{prop:normalized-period-exchange}, the coefficient
multiplying the large class sum is
\[
  \frac{\kappa}{c_\nu},\qquad
  \left|\frac{\kappa}{c_\nu}\right|^2
      =\frac{|\kappa|^2/A}{M_\nu(t)},\qquad
  2t=\dim V-\dim U .
\]
Both \(A\) and \(\kappa\) are fixed before the finite character
and the covectors. This formula also applies when \(\kappa=0\).

\subsection{Constants in the three finite comparisons}
\label{sec:marked-gluing-finite-normalization}

\sectionopening{In this subsection, we compute the finite orbit and stabilizer measures for the three
applications of Section~\ref{sec:marked-partner-period}. This
identifies the determinant character in each Hecke product and fixes
the finite scalar in Section~\ref{sec:gluing-three-exchanges}.}

We use the covector, column and theta character conventions of
the marked partner comparison. In the three class-sum
applications the matching character is \(\chi^{-1}\) if
\(\chi\) is the determinant character appearing in the
upper datum. Let \(R\) be the original residue ring, with
its full exponent at each selected place, and write
\(X=(A,B)\) and \(Y=(C;D)\) for the matched blocks of
\(k^{-1}\) and \(k\), in that order.

Here \(B,C\) are square. In the order of
Section~\ref{sec:marked-square-finite-extension},
\(X\) consists of the last covectors of \(k^{-1}\) and \(Y\)
of the first columns of \(k\). They are respectively a split
surjection and injection. The identities
\[
                 AC+BD=0,\qquad \det C=\det k\,\det B
\]
hold over \(R\), by block multiplication and complementary
minors. For any \(\Psi'\) invariant under the right action
of the integral column basis group, put
\[
 \Phi(A,B)=\chi(\det B)\Psi'(B^{-1}A),
 \qquad
 \Psi(C,D)=\chi(\det C)\Psi'(D),
\]
with value zero when the determinant of the corresponding
square block is a nonunit of \(R\).

When either block has unit
determinant, both do, and \(D=-B^{-1}AC\).
As \(-C\) is invertible, \(\Psi'(D)=\Psi'(B^{-1}A)\).
Thus \(\Phi(X)=\chi^{-1}(\det k)\Psi(Y)\).
Conversely \(B\) invertible makes the upper array split
surjective, and \(C\) invertible makes the lower array split
injective. This proves support and matching over the actual
residue ring, including the chosen prime-square coordinates.

For a definite standard target, normalize the real compact group and
the full integral finite group \(K_{\rm std}\) to have mass one.
For a function \(F\) invariant under the real compact group and a
finite-index subgroup \(J\subseteq K_{\rm std}\), quotient
disintegration gives
\[
 \int_{[U]} F(h)\,dh
 =\frac{1}{[K_{\rm std}:J]}
       \sum_{[h]_J}\frac{F(h)}
           {|U(F_0)\cap hJh^{-1}|}.
\]
At full level the prefactor equals one. For the stacked determinant,
the real target action contributes
\(\det(u_\tau)^{\ell-c_\tau}\det(u_\tau)^{-\ell}
 \det(u_\tau)^{c_\tau}=1\).
For a finite target translation \(u\in K_{\rm std}\),
the displayed array satisfies
\(\Phi(u_S^{-1}A,u_S^{-1}B)=\chi(\det u_S)^{-1}\Phi(A,B)\).
The finite determinant character of the target action on the
kernel contributes \(\chi(\det u_S)\). Thus the full
integral compact fixes the twisted test.
Hence these class weights apply to the actual kernels.

For rank zero the quotient is a single point with one
automorphism, so its mass is one. The kernel on the zero
Hom space with characters \((\alpha/\beta,\alpha)\) is
\((\alpha/\beta)(\det g)\) on the retained point.
In the first exchange \(\beta=\alpha\), so it equals one.
Write \(\chi_\alpha\) for the residue character of the source
character \(\alpha\). The matched data are \(\chi_\alpha\circ\det\)
and \(1\), since \(X=k^{-1}\) and \(Y\) has zero columns:
\[
           \chi_\alpha(\det X)=\chi_\alpha(\det k)^{-1}.
\]
In Section~\ref{sec:v2-first-exchange-phase} the source character
is \(\alpha=c^{-1}\), so \(\chi_\alpha=\chi^{-1}\) when \(\chi\)
denotes the residue character of \(c\).
The empty small polynomial is one. The normalization of this
application is therefore a unit-mass constant, with no
unrecorded Haar factor.

For the second and third comparisons, the graph matching
above splits the small kernel into its two blocks.
The standard determinant factor is the kernel in the proper
definite class variable, and the remaining factor is the
polynomial kernel in the retained block. On the support of
the product datum the combined column \(Y=\binom{C}{D}\)
has left inverse \((C^{-1},0)\) in the original residue ring.
The product formula identifies the two factors with one theta
kernel on the orthogonal sum. Section~\ref{sec:four-unitary-constant-terms}
therefore gives rapid decrease of that kernel in the integration
variable for each fixed pair of retained points. Its integral
converges absolutely. One may therefore
insert the preceding measured identity under the quotient
integral and interchange the finite class sum, with its same
weights, and the integral. This accounts for multiplication
of the exchange constants.

In the third comparison \(\Psi'\) is the sum of translates
of the trace character by the group over the untwisted
base ring \(R_0=\mathcal O_E/(\pi_M^2)\), inflated to \(R\).
It is invariant under the right basis group over \(R\)
because its reduction permutes those terms.
Each element of \(\mathrm{GL}_{3m}(R_0)\) lifts to the
original standard level at the chosen split places by
lifting entries and testing determinants.

Extend the lift
by its conjugate unitary coordinate on the other split half
and by identity elsewhere. The splitting character of
the retained small kernel has trivial finite tame part,
and thus has value one on the determinant of this
integral move. The full-level carrier is unchanged by it.
The carrier is rapidly decreasing by
Section~\ref{sec:marked-period-carrier-peak}, whose proof
uses the first two exchanges. Each fixed translated trace datum
has moderate growth by Section~\ref{sec:four-unitary-constant-terms}.
Their product is absolutely integrable on the carrier quotient.
Right translation in that quotient consequently
makes the integral of each translated trace character equal
to the unshifted integral. The finite sum multiplies by
\(\mathcal N=|\mathrm{GL}_{3m}(R_0)|\).
This is the untwisted group order, even if the modulus \(R\)
has acquired new twist places.

With \(e=m/2\), \(z_*=7e+k/2\) and
\(n_j=j+(t-11m-1)/2\), the three defects and period normalization arguments
are
\[
 \begin{array}{c|c|c}
 \text{kept, large, small}&\text{defect}&
       \text{character in the Hecke product}\\ \hline
 I_m,\ I_m,\ 0&e&c\upsilon^e\\
 I_m\perp S,\ I_{3m},\ I_m^-&m&c^{-1}\upsilon^m\\
 I_{3m}\perp W',\ V'',\ S&z_*&(ca_j)^{-1}\upsilon^{3m+z_*}.
 \end{array}
\]
Here \(m,k\) are even, \(W_j\) has rank \(r=k+m-1\),
and \(W'=W_j\perp I_j^-\perp I_{3m-j}\perp I_{6m+1}\)
has rank \(k+10m=3m+2z_*\).
The negative rank of each kept space equals that of its
small member, respectively \(0,m,m\).
For the third character,
\(ca_j=\mu_j^0\vartheta\,
\upsilon^{m+j+\lfloor(t+k-1)/2\rfloor}\);
the exponent left after inversion is
\[
    3m+z_*-m-j-\lfloor(t+k-1)/2\rfloor
          =-j-(t-11m-1)/2=-n_j .
\]
The first conversion to the negative copy of \(I_m\)
takes the conjugate of its scalar and multiplies by the
unit phase \(\lambda_0\chi(\eta)^{-m}\), with \(\eta\)
the marked norm-minus-one residue unit. Thus the squared
moduli multiply and the factor from trace averaging is
\(\mathcal N^{-2}\). In particular the coefficient of the
third left class sum taking it to the original carrier
period is \(\gamma_3\gamma_{12}/\mathcal N\), with
square modulus equal to a fixed constant divided by the
product of the three marked Hecke factors in the table.

\subsection{The rank-zero comparison and the opposite Hermitian form}
\label{sec:v2-first-exchange-phase}

\sectionopening{In this subsection, the first application of Section~\ref{sec:marked-partner-period} has a
rank-zero smaller space. We compute the source-negation factor with
the original residue character before applying the comparison to the
other two pairs.}

Use the modulus \(\mathfrak m=\pi_M^2\mathfrak q_\vartheta\),
the character \(c=\chi_M^j\vartheta\) of weight zero, and its
residue character \(\chi\). Let \(R=O_E/\mathfrak m\).
Write \(m=2e>0\) and \(P=1\). Apply the measured exchange in
Section~\ref{sec:marked-partner-period} with kept space \(I_m\), positive
space \(I_m\), and smaller space of rank zero. Take the
characters on the positive kernel to be
\(\alpha=\beta=c^{-1}\), and its finite function to be
\(\Psi_+(X)=\chi^{-1}(\det X)\). The two finite functions
are matched.

Indeed the block of an inverse matrix
\(k^{-1}\in\mathrm{GL}_m(R)\) is the entire matrix, and
\(\Psi_+(k^{-1})=\chi(\det k)\), the matching factor
for the residue character \(\chi^{-1}\) of \(\alpha\).
The other block is the unique empty column, with value
one. On singular matrices the extended residue character
is zero. Both real polynomials are one. The rank-zero kernel has vacuum one and only its zero
lattice vector.

The surviving character on the kept group
is \((\alpha/\beta)(\det g)=1\) since \(\alpha=\beta\).
The rank-zero group's quotient is a point of mass one. Thus
\[
  \gamma_1\sum_{[h]\in[U(I_m)]/K_{\rm std}}
      \frac{\Theta^{I_m,I_m}_{c^{-1},c^{-1}}
                          [\Psi_+,1](g,h)}
           {|\operatorname{Aut}(h)|}=1,\qquad
  |\gamma_1|^2=\frac{C_1}{\mathcal L(c\upsilon^e,e)} .
\]
The first equality is the measured exchange, with its
class weights unchanged. The second is its scalar formula,
since \(\alpha^{-1}\upsilon^e=c\upsilon^e\). In particular
the scalar used in the first equality is nonzero. The
point of evaluation \(g\) is arbitrary on the marked
\(I_m\).

For the source-negation step, take the fixed finite
unit \(u\) with \(u\bar u=-1\) and put \(\eta=u\bmod
\mathfrak m\). At split pairs one can choose \(u\) with
coordinates \(1,-1\); at an unramified quadratic place,
unit-norm surjectivity gives a norm-minus-one unit.
Use the original such unit and the original point of the
negative space. In chosen coordinates its point matrix
is \(X_{I_m^-}=(1,u)X_{I_m}\); its rational form is the
negative of the original form. On the Hom space, with
the target unchanged, the new point matrix is therefore
\((1,u^{-1})X_{\mathrm{Hom}}\). The coordinate map
\(\phi(x)=(1,u^{-1})x\) carries the new rational
lattice onto the old one.

On the coefficient realization of the oscillator data,
put \(Jf(x)=\overline{f(\phi x)}\). This transports the
Heisenberg action to the opposite source, because
\(\beta_{\rm old}(\phi x,\phi y)
=\overline{\beta_{\rm new}(x,y)}\).
At infinity the sign matrix in the bicharacter changes
sign and \(\phi\) is the identity. At finite places the
norm of \(u^{-1}\) is \(-1\). The Gaussian and standard
integral box are preserved, so this is a vacuum-preserving
transport with the same Haar normalization. The standard
holomorphic coordinate of each entry has been conjugated,
so \(P\) becomes its coefficientwise conjugate. For a
residue datum \(\Psi\), reduction of \(\phi\) multiplies
every entry by \(\eta^{-1}\) at the selected places. The
integral support is preserved since \(u\) is a unit, and
the transported residue function is
\[
       \Psi^J(X)=\overline{\Psi(\eta^{-1}X)} .
\]

The theta functionals on the two Hom spaces are
proportional under this transport. One way to see
uniqueness in a rational Schr\"odinger polarization is to
use rational modulations and translations. Invariance
under the modulations implies that the functional is
supported on the rational diagonal, which is its own
annihilator for the adelic character. There are no
derivatives at a rational point: locally the multipliers
\(\psi(\langle x,\lambda_i\rangle)-1\), for a rational
dual basis \((\lambda_i)\), generate the ideal of smooth
test functions vanishing at that point.

Indeed the finite
parts are constant near the point and the real parts have
independent linear terms. Rational translations then force
the same coefficient at all rational points. This gives the
usual rational summation functional on compactly supported
tests, and on the Schwartz space by continuity and
approximation. Here \(J\) matches the rational Heisenberg
operators and their vacuum translates. The two normalized
theta functionals have the same squared mean, one, on the
vacuum translates over their additive adelic quotients.
The induced quotient isomorphism preserves probability
Haar measure. Consequently for a fixed \(|\lambda_0|=1\),
\[
       \overline{\theta_{\rm old}(f)}
            =\lambda_0\theta_{\rm new}(Jf).
\]
The scalar depends on the two marked spaces and their
theta normalizations alone.

To track the splitting characters, write
\(A(x)=hxg^{-1}\). Its matrix stays the same on passing
to the opposite source. At a real place the multiplier is
the conjugate of the negative principal minor of \(A\).
Jacobi's complementary-minor identity and
\(A^{-1}=J_{\rm sign}A^*J_{\rm sign}\) give
\(\overline{\Delta_{\infty,\rm old}(A)}
=\det A\,\Delta_{\infty,\rm new}(A)\).
At the finite places let \(L\) be the original standard
lattice and choose \(b\) with \(bL=L\cap A^{-1}L\).

The finite multiplier is
\(\chi_f(\det b)\), where
\(\chi_f=(\upsilon_E)_f|\cdot|_f^{-1/2}\) on
\(\mathbb A_{E,f}^{\times}\), with \((\upsilon_E)_f\) the finite
component of the splitting Hecke character.
The matrix \(Ab\) represents \(L\cap AL\), so
\[
 \Delta_f(A^{-1})=\chi_f(\det A)\Delta_f(A).
\]
Since \(A^{-1}=A^*\), the determinant ideal defining
\(\Delta_f(A^{-1})\) is the conjugate of the one defining
\(\Delta_f(A)\), by local Smith form.
The character \(\chi_f\) is unramified on units and
takes complex-conjugate values on conjugate ideles.
Thus \(\Delta_f(A^{-1})=\overline{\Delta_f(A)}\).
Since \(\det A\) has idele norm one, the total multiplier
under the conjugating transport acquires
\(\upsilon(\det A)\).

In the oscillator integral this is
the only scalar change: the coordinate substitution
intertwines the matrices, conjugates the Heisenberg
bicharacter, and preserves the Gaussian and Haar measure.
As \(\det A=(\det h)^m(\det g)^{-m}\), the original
pair character \(a(\det h)b(\det g)^{-1}\) becomes the
pair character with entries \(a^{-1}\upsilon^m\) and
\(b^{-1}\upsilon^m\).

For \(a=b=c^{-1}\) and \(\Psi_+=\chi^{-1}\circ\det\)
this gives exactly
\[
 \Psi_+^J(X)=\chi(\eta)^{-m}\chi(\det X).
\]
The same formula holds at a singular matrix since both
sides vanish. The level and class stabilizers do not
change, and the class weights are rational. Conjugating
the first measured identity gives
\[
 \overline{\gamma_1}\lambda_0\chi(\eta)^{-m}
 \sum_{[h]\in[U(I_m)]/K_{\rm std}}
  \frac{\Theta^{I_m^-,I_m}_{c\upsilon^m,c\upsilon^m}
                       [\chi\circ\det,1](g^-,h)}
       {|\operatorname{Aut}(h)|}=1.
\]
In particular the same \(\mathcal L(c\upsilon^e,e)\)
controls the square modulus. The factor
\(\lambda_0\) is one fixed complex phase and
\(\chi(\eta)^{-m}\) is the residue phase at the actual
modulus. This proves the normalization used when
inserting the first class sum under the second exchange.

\subsection{Three period identities for the gluing operator}
\label{sec:gluing-three-exchanges}

\sectionopening{In this subsection, we apply the normalized partner comparison to the three pairs defining
the operator of Section~\ref{sec:original-comparison-tests}. The real
factors of Section~\ref{sec:marked-stacked-determinant-transfer} and
the finite factors of
Section~\ref{sec:marked-gluing-finite-normalization} identify the
resulting common period.}

These identities use the marked partner comparison on the three stated
pairs. In particular the scalar formula is used with its original
vacuum normalization at the top and after all plane removals.
Use the same \(j\), original \(W_j,V'',V^\circ\), and
choice set \(\mathcal I\) as in
Section~\ref{sec:original-comparison-tests}. Put
\(I_a=(E^a,1)\), \(S=I_{2m}\oplus I_m^-\) and
\[
 W'=W_j\oplus I_j^-\oplus I_{3m-j}\oplus I_{6m+1}.
\]
The marked space underlying \(V''\) is the definite space
with these indices. Set \(e=m/2\) and \(z_*=7e+k/2\), an integer
since \(r\) is odd and \(m\) is even.
Then \(\dim V''=3m+2z_*\). In these three comparisons write
\(\upsilon=\upsilon_E|_{T_1(\mathbb A_{F_0})}\), where \(\upsilon_E\)
is the splitting Hecke character of Section~\ref{sec:splitting-level-characters}.
Let \(c=\chi_M^j\vartheta\) be the weight-zero character and
\(a_j\) the twist-free character on the larger pair. Write
\(\mathfrak m=\pi_M^2\mathfrak q_\vartheta\) for the modulus
in the twisted intermediate kernels. The finite character of
\(c\) is the one used in their determinant data and is nontrivial
at every place of the prescribed support of \(\mathfrak m\).

Section~\ref{sec:v2-first-exchange-phase} gives the
measured first exchange on the two copies of \(I_m\).
Its weighted class sum is normalized to one by
\(\gamma_1\). Its squared modulus is a constant divided by
\(\mathcal L(c\upsilon^e,e)\), where
\(\mathcal L(\nu,z)=M_\nu(z)\) is the normalizing factor of
Proposition~\ref{prop:normalized-period-exchange} on the split
support of \(\mathfrak m\). Conjugating the first group to \(I_m^-\) gives the
scalar \(\overline{\gamma_1}\lambda_0\chi(\eta)^{-m}\)
of that section, with the prescribed reduction
and \(|\lambda_0|=1\).

The next exchange uses
\[
          (I_m\oplus S, I_{3m}; I_m^-)
\]
and the source character \(c\upsilon^m\).
Denote its normalized coefficient by \(\gamma_2\), so that
\[
 |\gamma_2|^2=C_2/\mathcal L(c^{-1}\upsilon^m,m).
\]
Insert the first constant class sum under this second exchange
and multiply the kernels for the direct sum \(I_m\oplus S\).
The remaining kernel on \((I_m^-,S)\), integrated against the
constant function on \([U(I_m^-)]\), is the common carrier \(F^\circ\).

Its datum is the original vacuum and the polynomial on the
negative block is the \(2m\)-th power of the determinant minor.
For a finite representative \(h\) of \(I_{3m}\), use the kernel
\(K_0\) of \eqref{eq:display-i5} to put
\[
 A_c(h)=\sum_{[v]}\frac{K_0(v,h)}{|\operatorname{Aut}(v)|}
       =c(\det h)A_1(h),
\]
where \([v]\) ranges over the integral-level classes of \(I_m\).
With the same finite and real tests, the determinant characters give
\[
 \begin{aligned}
 K^{a,b}(g,h)&=a(\det h)b(\det g)^{-1}K^{1,1}(g,h),\\
 \Theta^{S,I_{3m}}_{\upsilon^m,1}[\chi\circ\det,1](x,h)
    &=c(\det x)\Theta^{S,I_{3m}}_{\upsilon^m,c}[\chi\circ\det,1](x,h).
 \end{aligned}
\]
The small kernel at \((y,x)\)
acquires the same factor from its first character \(c\upsilon^m\).
After canceling it, the coefficient is
\[
 \gamma_{12}=\gamma_2\overline{\gamma_1}\lambda_0\chi(\eta)^{-m}.
\]
Here \(\eta\) is the residue of the fixed finite unit of norm \(-1\).
Since \(|\lambda_0|=|\chi(\eta)|=1\), its squared modulus is
\[
 |\gamma_{12}|^2
   =\frac{C_{12}}{\mathcal L(c^{-1}\upsilon^m,m)
                  \mathcal L(c\upsilon^e,e)} .
\]
Thus for every \(x\in U(S)(\mathbb A_{F_0})\) the carrier is
\begin{equation}\label{eq:gluing-weighted-carrier}
 F^\circ(x)=\gamma_{12}\sum_{[h]}
 \frac{A_c(h)}{|\operatorname{Aut}(h)|}\,
 \Theta^{S,I_{3m}}_{\upsilon^m,c}[\chi\circ\det,1](x,h).
\end{equation}
Here \([h]\) ranges over the integral-level classes of \(I_{3m}\).
At that level the factor \(c(\det k)\) in \(A_c(hk)\) cancels
the factor \(\chi(\det\bar k)^{-1}\) from the residue determinant.

For \(i=(\Lambda,h^\flat,\sigma)\), where \(\sigma\) is the chosen tuple of short covectors, use the third
exchange on
\[
           (I_{3m}\oplus W',V'';S).
\]
Write \(e_j^{(1)}=j+\lfloor(t+k-1)/2\rfloor\) and
\(\mu_j^0\) for the untwisted lift character. On the first
block the character is
\[
 b''_{j,\vartheta}=\mu_j^0\vartheta\,\upsilon^{e_j^{(1)}},
 \qquad ca_j=b''_{j,\vartheta}\upsilon^m .
\]
Thus the third kernel has characters \((ca_j,b''_{j,\vartheta})\).
The finite matching pairs the trace character of \(\Lambda\)
with the unnormalized invariant sum of the trace character on the
ratio of the two square blocks. The left datum is
\(\chi(\det x'')\psi_\Lambda^{\rm inv}((x'')^{-1}x')\).

\subsubsection{Matching the real factors}
\label{sec:gluing-real-matched-factors}

\sectionopening{In this subsection, we form the common real polynomial for the period comparisons of Section~\ref{sec:gluing-three-exchanges}.}

The real matched polynomial on \(W'\) is the product
\(P_jQ_\sigma\) of Section~\ref{sec:peak-reference-coefficient}.
For \(r_+=k+j-1\), at each positive height \(h<r_+\) take the
\(2m\) rows indexed by \(0\le a<2m\): row \(h+a\) of \(W_j\)
if \(h+a<r_+\), and row \(a\) of \(I_{3m-j}\) otherwise.
For each of the \(\Delta'\) further full-height factors take the
prescribed short rows of \(W^\flat\) at \(h^\flat\).
Extend these rows by zero on the initial \(I_{3m}\) block.
The ordered negative covectors are row \(a\) of \(I_j^-\) for
\(0\le a<j\) and row \(k+a-1\) of \(W_j\) for \(j\le a<m\).
Writing \(\mu_\tau=\sum_{h<r_+}n^+_\tau(h)+\Delta'\), the negative
determinant exponent in the small polynomial is
\[
 \mu_\tau+\dim(I_{3m}\perp W')-2m=\mu_\tau+d_1+m
 \qquad(d_1=\dim W').
\]
Apply Section~\ref{sec:marked-stacked-determinant-transfer} in these
orders. The third exchange scalar
\(\gamma_3\) has squared modulus a constant divided by
\(\mathcal L((ca_j)^{-1}\upsilon^{3m+z_*},z_*)\).
Summing the first block using the carrier identity and then
reducing the trace-character data modulo the untwisted
\(\pi_M^2\) gives
\[
  \gamma_3\gamma_{12}\,\Upsilon_i(g)=\mathcal N F_i(g),
 \qquad
 \mathcal N=|\mathrm{GL}_{3m}(\mathcal O_E/(\pi_M^2))|.
\]
For a fixed retained point, the kernel of each residue translate
has moderate growth in the carrier variable by the fixed Schwartz
seminorm estimates of Section~\ref{sec:four-unitary-constant-terms}.
The full-level carrier is rapidly decreasing by
Section~\ref{sec:marked-period-carrier-peak}, using the invertible
determinant datum in its expansion from the first two exchanges.
Thus each product is absolutely integrable on \([U(S)]\), and right
translation in this quotient gives the same integral for each
residue translate. Their unnormalized sum has \(\mathcal N\) terms,
with the original quotient measure.
Equivalently
\[
 c'_\vartheta=\gamma_3\gamma_{12}/\mathcal N,\qquad
 |c'_\vartheta|^2
  =\frac{C_3 C_{12}/\mathcal N^2}
          {H_j(\vartheta)} .
\]
Here the product in the denominator is
\[
 H_j(\vartheta)=\mathcal L(c\upsilon^e,e)
  \,\mathcal L(c^{-1}\upsilon^m,m)
  \,\mathcal L((ca_j)^{-1}\upsilon^{3m+z_*},z_*).
\]
To match these factors with the signed critical values of
Section~\ref{sec:common-critical-twist}, write
\(n_j=j+(t-11m-1)/2\), \(\mu_j^0\) for the untwisted lift
character, and
\[
 \nu_+=\upsilon^{-m}\chi_M^j,\qquad
 \nu_-=\upsilon^{-e}\chi_M^{-j},\qquad
 \nu_*=\mu_j^0\upsilon^{n_j}.
\]
Then \(c^{-1}\upsilon^m=(\nu_+\vartheta)^{-1}\),
\(c\upsilon^e=(\nu_-\vartheta^{-1})^{-1}\), and
\((ca_j)^{-1}\upsilon^{3m+z_*}=(\nu_*\vartheta)^{-1}\).

\indent{\it The marked first-factor pairing.}
Write \(R=\mathcal O_E/\mathfrak m\),
\(R_0=\mathcal O_E/(\pi_M^2)\), and let
\(\phi:R\longrightarrow R_0\) be reduction. Let \(T\) be the
coordinate set of \(V''\), \(I\subset T\) the coordinates of \(W_j\),
and \(J_I:R^I\to R^T\) their coordinate inclusion. Write
\(w\) for the covectors \(\Lambda\) stacked over \(\pi_M1_T\) in
the marked residue coordinates of \(\Xi_{\vartheta,i}\). The top
covector projection \(u\) satisfies \(uw=\Lambda\). Define
\[
 H=\{A\in\mathrm{GL}_T(R):Ae_b=e_b\ (b\in T\setminus I),\
                           w\phi(A)=w\}.
\]
Here \(\phi\) is applied entry by entry. The inverse image of \(H\)
under reduction from the full integral subgroup \(K\) on \(V''\)
is the prescribed level \(J_\Lambda\). Reduction onto \(\mathrm{GL}_T(R)\)
is surjective, since each place in the modulus is split in the
chosen coordinates and reduction of the integral general linear
group onto each local residue ring is surjective.

Let \(Y,Z\) be the two residue blocks of the third kernel, with
\(Z\) square on \(T\) and the columns of \(Y\) indexed by \(I_{3m}\).
The invariant trace function is the unnormalized sum
\[
 B(Y)=\sum_{D\in\mathrm{GL}_{3m}(R_0)}
          \psi\big(\operatorname{tr}(\Lambda\phi(Y)D)\big).
\]
For \(A\in H\), \(\Lambda\phi(A)=uw\phi(A)=\Lambda\), so
\(B(AY)=B(Y)\). The ratio datum \(\Phi(Y,Z)\) is
\(\chi(\det Z)B(Z^{-1}Y)\) for invertible \(Z\), and vanishes
otherwise. Put \(\Phi_H=1_{Z\in H}\Phi\). For \(\sigma=ZJ_I\) set
\[
 C_w(\sigma)=
   \begin{cases}
       \chi(\det(J_I^{\rm t}\sigma)),&
           w\phi(\sigma)=wJ_I,\\
       0,&\text{otherwise}.
   \end{cases}
\]
The character of the residue ring is extended by zero on
nonunits. When the columns of \(Z\) off \(I\) are those of the
identity, \(Z\) is block triangular in \(I\sqcup I^c\) and
\(\det Z=\det(J_I^{\rm t} ZJ_I)\). Also
\(w\phi(Z)=w\) is equivalent to \(w\phi(ZJ_I)=wJ_I\).
On \(H\), \(B(Z^{-1}Y)=B(Y)\). Thus
\[
 \Phi_H(Y,Z)=C_w(ZJ_I)B(Y)1_{Z e_b=e_b\ (b\in I^c)}.       \tag{*}\label{eq:gluing-determinant-test-polynomial}
\]

For \(A\in\mathrm{GL}_T(R)\), define
\[
 (T_A\Psi)(Y,Z)=\chi(\det A)\Psi(A^{-1}Y,A^{-1}Z).
\]
By the finite Weil action, right translation of the kernel
by \(k\in K\) with residue \(A\) replaces \(\Psi\) by \(T_A\Psi\).
The determinant factors give \(T_A\Phi=\Phi\). Hence
\(T_A\Phi_H=1_{Z\in AH}\Phi\) and
\[
 \Phi=\sum_{A H\in\mathrm{GL}_T(R)/H}T_A\Phi_H .
\]
For a full-level class representative \(h\), put
\(\Gamma_h=U(V'')(F_0)\cap hKh^{-1}\). The \(J_\Lambda\)-classes
above \(h\) are the orbits of \(\Gamma_h\) on \(K/J_\Lambda\)
under the action through \(h^{-1}\Gamma_hh\).

The restricted
kernel at \(hk\) is constant on each such orbit by rational
invariance and right \(J_\Lambda\)-invariance. Dividing the sum
over \(K/J_\Lambda\) by \(|\Gamma_h|\) therefore gives the sum
over the orbits with weights equal to the reciprocal orders of
their stabilizers. The real compact component introduces no
further weight. At a real place \(u\in U(V'')\) left
multiplies the bottom covectors of each stacked determinant.
The polynomial contributes \(\det(u)^{c_\tau}\);
the vacuum and splitting give \(\det(u)^{-c_\tau}\).
Their product is one in the full kernel. This proves equality of the full-level class sum of
\(\Phi\) and the \(J_\Lambda\)-class sum of \(\Phi_H\), with
the original class measures.

Use the ordered block decomposition of the kept space
\[
 I_{3m}\oplus W'= W_j\oplus I_j^-\oplus W^{\mathrm{add}},
\]
where \(W^{\mathrm{add}}\) includes \(I_{3m}\). The equality
is by permutation of the marked coordinate parameters. In \eqref{eq:gluing-determinant-test-polynomial}
the columns on \(W_j\) carry \(C_w\), those on \(I_j^-\)
carry the inclusion indicator there, and the remaining columns
carry the added-block datum of
Section~\ref{sec:marked-first-factor-bounds}. Indeed the complementary
identity columns split into the negative pad and the fixed positive
columns on \(W^{\mathrm{add}}\), while \(B\) depends only on the
\(I_{3m}\) columns. At each infinite place the positive column count
vanishes for \(0\le h<k-1\) by
Section~\ref{sec:bottom-descent-real-type}: on \(1\le h<k-1\) the
successive stem difference is one. At every contributing height
\(h<r_+\) we therefore have \(1\le r_+-h\le j\le m\).
In the stacked determinant the selected rows remove exactly the
\(W_j\) columns numbered \(h,\ldots,r_+-1\) and otherwise remove
added positive columns. Expanding in the remaining first \(h\)
columns gives height-\(h\) minors of \(W_j\). In a full-height
factor the rows on \(W^\flat\) leave all \(r_+\) positive
columns of \(W_j\). Accordingly the real polynomial is
\[
 P(x_{W_j},x_{\rm add})
   =\sum_\lambda L_\lambda(x_{W_j})\zeta_\lambda(x_{\rm add}).
\]
Here \(L_\lambda\) are the marked positive Weyl coordinate
polynomials, and \(\zeta_\lambda\) are the coordinates used in \eqref{eq:display-i5},
obtained by expanding the stacked determinants in the \(W_j\)
columns with coefficients in the added variables. The polynomial
is constant on the negative pad.

The tensor-product normalization of Section~\ref{sec:marked-rational-theta}
applies after the indicated permutation of coordinates. Applying it
twice gives the product of the three kernels. In the Schrödinger model the integral
vacuum and the residue functions factor on the three Hom spaces.
In the real Fock model the vacuum and the displayed polynomial
factor in the same way. The rational summation set is a Cartesian
product, and the finite class sums and Schwartz theta series
converge absolutely.

In the order \(W_j,I_j^-,W^{\mathrm{add}}\), the three pairs of
characters are
\[
 (\upsilon^{m-j},b''_{j,\vartheta}),\qquad
 (\upsilon^j,b''_{j,\vartheta}),\qquad
 (b''_{j,\vartheta},b''_{j,\vartheta}).
\]
Their first characters multiply to \(ca_j\).
The three first points are \(g\),
the identity of \(I_j^-\), and \(\operatorname{diag}(1,h^\flat,h')\)
in the added block, with the same second point \(h\) in each.
After multiplication by \(A_c(h')\) and weighted summation
over \(h'\) as in \eqref{eq:gluing-weighted-carrier}, the coefficient of \(L_\lambda\) equals the
negative-pad kernel at \(h\) times the carrier sum of the added
kernel with \(\zeta_\lambda\). By \eqref{eq:display-i5} these are the coordinates
of \(\Upsilon_{\vartheta,i}(h)\) before the scale and conjugation.
Thus \(\Upsilon_i(g)\) is the \(J_\Lambda\)-class sum of the
\(W_j,V''\) kernel with residue function \(C_w\) and polynomial
vector \(\Upsilon_{\vartheta,i}(h)\).

At a new split place \(w\), an element of \(J_\Lambda\) has residue
\(A=\left(\begin{smallmatrix}D_w&0\\ E_w&1\end{smallmatrix}\right)\)
in the order \(I,I^c\). Since
\(J_I^{\mathsf t}A^{-1}=D_w^{-1}J_I^{\mathsf t}\), we have
\[
 C_w(A^{-1}\sigma)=\chi_w(\det D_w)^{-1}C_w(\sigma).
\]
The first splitting character of the \(W_j,V''\) kernel is unramified,
so this is its multiplier under target translation by the element.
The negative-pad and added-block inclusion conditions are preserved,
and the trace datum is read on \(R_0\). The two other kernels together
contribute \(\chi_w(\det D_w)\) through their target characters.
Thus the product in the class sum is invariant. The conjugate of
\(c''\Upsilon_{\vartheta,i}(h)\) has character
\(\chi_w(\det D_w)^{-1}\), the level character of the target lift
under the block embedding. At the old places all these residue
characters are trivial on \(J_\Lambda\).

The conjugate of the first factor is
\(c''\Upsilon_{\vartheta,i}(h)\) by \eqref{eq:display-i5}. Linearity in the
polynomial, followed by the third exchange, gives
\[
 \Xi_{\vartheta,i}(g)=c''\Upsilon_i(g),\qquad
 c'_\vartheta\Xi_{\vartheta,i}(g)=c''F_i(g).
\]

\subsubsection{Ranks and levels in the three comparisons}

\sectionopening{In this subsection, the applications of Section~\ref{sec:marked-partner-period} require
simultaneous inequalities at every real place and the stated finite
levels on each pair. We verify these conditions for the characters
just used.}

Let \(c=\chi_M^j\vartheta\) and let \(\alpha\) denote
the actual source character in one class-sum comparison.
If the kept rank is \(N\), its number of negative
signs is \(\ell\), and the number of real stacked
determinants is \(c_\tau\), then
\[
 \operatorname{wt}_\tau(\alpha)=\ell-c_\tau,\qquad
 \nu=\alpha^{-1}\upsilon^{N/2},\qquad
 \mu_\tau=N/2-\ell+c_\tau .
\]
This is the same \(\mu_\tau\) used in the real
slice proof and in the normalization. It gives
\(N\le 2\mu_\tau+2\ell\). The comparison needs
\(N\ge2\ell+2\), and the small member must have exactly
\(\ell\) negative signs since the large target is definite.
In the order of the three comparisons the small members are
\(0\), \(I_m^-\), and \(S\) of signature \((2m,m)\).
Thus the third small period is taken on the indefinite group
\(U(2m,m)\), with the measures of Section~\ref{sec:marked-partner-period}.

For the first comparison the ranks \((N,a,b)\) are
\((m,m,0)\), \(\ell=0\), \(\alpha=c^{-1}\) and
\(c_\tau=0\). The inequality is \(m\ge2\).
For the second they are \((4m,3m,m)\), \(\ell=m\),
\(\alpha=c\upsilon^m\), and again \(c_\tau=0\).
For the third they are
\((6m+2z_*,3m+2z_*,3m)\), \(\ell=m\), and
\(\alpha=ca_j\). The \(m-j\) negative coordinates of
\(W_j\) and the \(j\) negative pad coordinates give
the kept negative rank. The real number of stacked
determinants is explicitly
\[
 c_\tau=w_j(\tau)-j-\lfloor(t+k-1)/2\rfloor ,
\]
the cardinality of the marked set of determinant
indices.

Since \(ca_j\) has weight
\(m+j+\lfloor(t+k-1)/2\rfloor-w_j(\tau)\)
this is exactly the preceding weight condition.
The parameters give \(m,k\) even, so \(z_*=7m/2+k/2\)
and all three ranks and defects are integers as written.
At each old distinguished place the residue character of \(\chi_M\)
is \(\omega_w\), of order \(q_2\). Thus
\(\omega_w^{\pm j}\) has order \(q_2/\gcd(q_2,j)>1\) for \(1\le j\le m<q_2\). At an additional twist place
the character is nontrivial by exact twist support.

The fixed norm-one splitting and fixed \(a_j\) have
trivial finite tame parts. Thus the same semilocal
matching proof applies to the full modulus
\(\pi_M^2\mathfrak q_\vartheta\) in all three cases.
At an old place the determinant character factors through
\(k_w^\times\), while the test may distinguish classes modulo
\(\varpi_w^2\). Proposition~\ref{prop:normalized-period-exchange}
applies to these locally constant matched tests. The reversed
matrix Gauss sum in Section~\ref{sec:marked-square-finite-extension}
is taken on its squarefree residue ring.
The polynomial transfer uses a fixed real vector before
the modulus, and it applies to the same determinant
indices for every finite test.

\subsubsection{The common period as the full gluing adjoint}
\label{sec:v2-measured-gluing-adjoint}

\sectionopening{In this subsection, with the three comparisons established, we pair their common period
against arbitrary tuples in the target of
Section~\ref{sec:original-comparison-tests}. The identity identifies
the adjoint used in the injectivity argument of
Section~\ref{sec:common-period-injectivity}.}

Let \(y\) be in the original good part of \(W_j\) and
let \(\zeta=(\zeta_{i,c})\) be a tuple in the original
second-factor Weyl spaces. Write \(K^\circ_{\zeta_i}(g)\)
for the sum over the original \(V^\circ\)-classes
\(c\) of the second-block kernel at \((g,(1,c))\), with
the polynomial in the negative coordinates associated to \(\overline{\zeta_{i,c}}\).
This kernel uses the untwisted \(W_j\)-character, the
indicated power \(\upsilon_{U(1)}^{m/2-j}\), modulus
\(\pi_M^2\), and the original inclusion indicator.
The class weights and real test of that block are the
ones in the gluing map.

Use the inner products linear in the second argument.
Moving the lift integral through the gluing adjoint
pairs \(y(g)\) against the conjugate normalized descent
of \(G_\vartheta\zeta\) at \(g\). The product formula
for the original glued lattice expands this integrand
into the finite sum over \(i\) and the congruence group
\(\bar J^{\,1}=\{u\bmod\pi_M^2:u\equiv1\bmod\pi_M\}\)
of translates by the fixed lifts \(k(u)\) of
\[
    M^{l_1}c_{L_i}\,y(g)
                      \Xi_{\vartheta,i}(g) K^\circ_{\zeta_i}(g).
\]
Let \(\delta_i\) be the determinant of \(L_i\) on the old split
members and let \(\chi_{W,r}\) be the fixed split Weil
character of \(W_j\) at rank \(r\). The finite action on the
matrix variable of the glued kernel is
\[
 f(X)\longmapsto c_{L_i}f(L_i^{-1}X),\qquad
 c_{L_i}=\chi_{W,r}(\delta_i)|\delta_i|^{-r/2}.
\]
At an old chosen place \(w\), let \(s_{i,w}\) be the rank of
\(\Lambda\) modulo \(w\). The row lattice of
\(\binom{\Lambda}{\pi_M I_{d_+}}\) has \(s_{i,w}\) elementary
divisors of valuation zero and \(d_+-s_{i,w}\) of valuation one.
Thus the first diagonal block \(B_+=\pi_M D^{-1}\) of \(L_i\)
has determinant valuation \(s_{i,w}\). The other diagonal block
\(J_z+\pi_M(1-J_z)\) has determinant valuation \(d_--r\).
With \(v_w(\varpi_w)=1\), we obtain
\[
 v_w(\delta_i)=s_{i,w}+d_--r,\qquad
 c_{L_i,w}=\bigl(\chi_{W,r,w}(\varpi_w)q_w^{r/2}\bigr)^{s_{i,w}+d_--r}.
\]
In the convention of \eqref{eq:display-f2}, the target character
\(\upsilon^{m-j}\) of Section~\ref{sec:gluing-block-period-vanishing}
contributes \(\upsilon_E^{2(m-j)}\) by base change as in
Section~\ref{sec:exceptional-jet-hecke}. The rank-\(r\) matrix
variable contributes the split Weil factor \(\upsilon_E^{-r}\)
from Lemma~\ref{lem:weil-vacuum-composition}. Hence
\(\chi_{W,r}=\upsilon_E^{2(m-j)-r}\) is unramified at the old split
places. Both the character and \(L_i\) are fixed. At the twist places
\(L_i\) and the lifts \(k(u)\) are identity.

At an old split place, put \(A=\pi_M L_i^{-1}\); both \(L_i\)
and \(A\) are integral. For \(k_+\in J_\Lambda\), the old
congruences imply \(D(k_+-1)\equiv0\bmod\pi_M^2\) for the row
basis \(D\) above. In the block order of
Section~\ref{sec:marked-comparison-lattice} this gives
\[
 L_i^{-1}\operatorname{diag}(k_+,1)L_i-1
   =\pi_M^{-1}A\operatorname{diag}(k_+-1,0)L_i
   \equiv0\pmod{\pi_M}.
\]
Thus the block embedding preserves the principal level at the
glued point. Moreover \(L_i^{-1}X\equiv I_{\rm incl}\pmod{\pi_M}\)
implies \(X\) is integral. For integral \(X\) this congruence is equivalent to
\(AX\equiv\pi_M I_{\rm incl}\pmod{\pi_M^2}\).
Section~\ref{sec:marked-comparison-lattice} decomposes the
latter condition into the two residue conditions.
For the first-block column \(\sigma\) on the support of
\(C_w\), the \(\pi_M I\) covectors give
\(\sigma\equiv J_I\pmod{\pi_M}\), so the old tame character of
\(\det(J_I^{\rm t}\sigma)\) equals one. At a twist place the
same determinant carries the prescribed residue character,
extended by zero on nonunits. The second block retains its
inclusion indicator at \(\pi_M^2\). Its splitting character
is \(b_j^\circ=\upsilon^{m/2-j}\), and the product on the
original target is
\[
 b''_{j,\vartheta} b_j^\circ
   =\mu_j^0\vartheta\,\upsilon^{(r+t)/2},
 \qquad e_j^{(1)}+m/2-j=(r+t)/2 .
\] The good
form \(y\) is invariant by \(k(u)\). These
translates therefore have the same integral by right
invariance of the original quotient measure.
The integrals converge absolutely: each class sum is
finite and its theta kernels have moderate growth for
the fixed Schwartz vectors, while \(y\) decreases
rapidly on Siegel sets. For the moderate growth use
continuity of the lattice sum in the Schwartz seminorms
and the polynomial bounds on these seminorms under the
real oscillator action. The powers can be absorbed by
arbitrarily high rapid-decay powers of \(y\).
It follows that
\[
 \begin{aligned}
 \langle\zeta,G_\vartheta^*u_{j,\vartheta} y\rangle
  =\sum_i M^{l_1}c_{L_i}|\bar J^{\,1}|
       \int_{[U(W_j)]} y(g)\Xi_{\vartheta,i}(g)
                             K^\circ_{\zeta_i}(g)\,d\mu(g).
 \end{aligned}
\]
The translates on \(W_j\) are indexed by
\(1+\pi_M X\bmod\pi_M^2\) with
\(X\in M_r(\mathcal O_E/(\pi_M))\), so
\( |\bar J^{\,1}|=|\mathcal O_E/(\pi_M)|^{r^2}\).
No change of target measure or twist-level index is used
in this calculation.

Substitute \(c'_\vartheta\Xi_{\vartheta,i}=c'' F_i\).
Define \(P\) by the displayed pairing with \(c''F_i\)
in place of \(\Xi_{\vartheta,i}\).
This is the twist-independent period on the original
good source; the kernel formulas determine it for every
\(\zeta\) in the full tuple space.

\begin{proposition}[Common period and the gluing adjoint]
\leavevmode\label{prop:common-period-adjoint}
On the original good source, at each allowed twist,
\[
                 c'_\vartheta G_\vartheta^*
                       u_{j,\vartheta}=P .
\]
The period \(P\) is independent of \(\vartheta\).
\end{proposition}

For the parameters of Proposition~\ref{prop:marked-orbital-span},
its proof gives \(D>0\), and the identity test in
\eqref{eq:marked-full-spherical-trace} gives
\(\dim V_j=D\) on the good source at every \(j\).
Take \(0\ne y\in V_j\). The injectivity established in
Section~\ref{sec:common-period-injectivity} gives \(Py\ne0\).
The displayed identity therefore gives \(c'_\vartheta\ne0\)
for every allowed twist. It also gives
\(\ker u_{j,\vartheta}\subseteq\ker P=0\). This joins the same three measured exchanges
to the comparison operator before applying the
false-lift and determinant tests.

\section{Coefficient reproduction on the descent space}
\label{sec:period-reproduction}

\sectionopening{In this section, we establish real coefficient separation and the
inner-product identities for the original periods of
Section~\ref{sec:gluing-three-exchanges}. These give the coefficient
tests used in the proof of injectivity in
Section~\ref{sec:common-period-injectivity}.}

All measures, classes, Fock polynomials and finite lattices
in the following argument belong to the original specified space.
The sharp inner-product calculation below includes an
arbitrary rapidly decreasing left test and the compact-source
carrier. \hyperref[sec:marked-normalized-sparse-overlap]{The adelic overlap calculation}
gives the polarized Fock overlap on the same residue ring,
including the unit coefficient at zero displacement.

The original good form is read in its holomorphic coefficient
by the untwisted sharp injection and its marked adjoint.

\subsection{Separation by the circle mean}
\label{sec:marked-period-circle-separation}

\sectionopening{In this subsection, we prove a reproducing identity by integrating
over a circle, then use it to estimate the reference coefficient at a
peak. Section~\ref{sec:peak-period-injectivity} applies the estimate to the common period.}

Fix the original signed real product
\(H=\prod_{\tau\in\Phi}U(J_\tau)\) of rank \(n\), with the
marked product Haar \(dh\), and let \(f=|\Phi|\).
Use the same injective order \(o\) on the basis, with the
positive block first. The weights \(u,u'\) decrease weakly
within each sign block. At every place the difference of
any negative entry and any positive entry of each weight
is at least \(300n_*\), where
\[
 1\le n\le t,\qquad n_*=2ft^3,\qquad |u_{\tau,i}|\le5b.
\]
For either weight \(v\) define \(m_v\) as the product over
the real places of the marked minor quotients.

In the
order \(o\), its local factor is
\[
 m_{v_\tau}(h)=\det(h)^{v_{\tau,n}}
       \prod_{a=1}^{n-1}\Delta_a(h)^{v_{\tau,a}-v_{\tau,a+1}},
 \qquad \Delta_a(h)=\det(h_{[1,a],[1,a]}).
 \tag{CM1}\label{eq:circle-minor-coefficient}
\]
The only possible negative exponent on a proper minor is
at the end of the positive block. That minor never
vanishes on \(U(J_\tau)\). Formula \eqref{eq:circle-minor-coefficient} is also the
definition by quotient of two dominant minor products:
add \(2\sum_i|v_{\tau,i}|\) uniformly to the positive
block in the numerator, and divide by the minor product
for that shift. In a compact sign group use the same
formula with no negative proper-minor exponent.

\indent{\it An elementary majorant.}
For a mixed signature write
\(h=\left(\begin{smallmatrix}A&B\\ C&D\end{smallmatrix}\right)\)
in the positive-first order. The equations \(h^*Jh=J=hJh^*\)
imply that the singular values of \(A,D\) are at least one,
\(\|B\|=\|C\|\), and
\(\|A\|^2=\|D\|^2=1+\|C\|^2\).
Consequently \(\|h\|\le\|A\|+\|C\|\le2|\det A|\).
Every positive-initial segment minor has absolute value at most
\(|\det A|\), by the singular-value bound for an exterior
power of the compression of \(A\).
For a longer initial segment, the complementary minor identity
and \(h^{-1}=Jh^*J\), \(|\det h|=1\), express its absolute
value as that of a trailing minor of \(D\).
The same singular-value bound applies, and
\(|\det D|=|\det A|\) by the complementary identity at
the end of the positive block. The nonnegative exponents
and the one cross-block exponent in \eqref{eq:circle-minor-coefficient} therefore give
\[
 |m_{v_\tau}(h)|\le |\det A|^{v_{\tau,1}-v_{\tau,n}}
               \le \min\{1,(2/\|h\|)^{300n_*}\}.
 \tag{CM2}\label{eq:circle-coefficient-decay}
\]
In compact signature \(\|h\|=1\) and every proper minor
has absolute value at most one, giving the same statement.
This argument also proves analyticity locally around each
group point by \eqref{eq:circle-minor-coefficient}.

Let \(I_\tau=\int |m_{u_\tau}|^2\,dh_\tau\).
Take \(L=2\lfloor5b\rfloor+n\), \(\beta=n+L+1\), and
\(\delta_1=(200\beta^5)^{-1}\).
For \(\|h-1\|\le\delta_1\), the logarithm series in each
principal compression gives \(|\log\Delta_a(h)|\le2n\delta_1\).
The sum of absolute exponents in \eqref{eq:circle-minor-coefficient} is at most
\(2n\max_i|u_{\tau,i}|\). Hence \(|m_{u_\tau}(h)|\ge1/2\)
on that ball. A maximal \(\delta_1/Y\)-separated set
in the group ball \(\|h\|\le Y\), \(Y\ge1\), has at most
\((2000\beta^6 Y^2)^{2n^2}\) points, by packing disjoint
ambient matrix balls in dimension \(2n^2\).
The corresponding right translates of the identity
ball cover the group ball, since
\(\|h^{-1}\|=\|h\|\).

In particular ball volumes have
polynomial growth of order \(4n^2\).
With \eqref{eq:circle-coefficient-decay} this first proves \(0<I_\tau<\infty\).
Then the small-ball estimate gives the sharper bound
\[
 dh_\tau\{\|h\|\le Y\}\le4I_\tau(2000\beta^6 Y^2)^{2n^2}.
\]
Put \(c=10n^3\). Integrating the last bound against
\(cY^{-c-1}\,dY\) gives
\[
 \int (2/\|h\|)^c\,dh_\tau
 \le 8I_\tau(2000\beta^6)^{2n^2}2^c
 \le I_\tau 2^{13t^3}b^{14t^2}.
\]
The first inequality uses \(c/(c-4n^2)\le2\).
The second uses the original size condition
\(2000(n+L+1)^6\le b^7\) and \(n\le t\).
No formula for the numerical formal degree is needed
for this estimate.

Write \(X(h)=\max_\tau\|h_\tau\|\) and
\(I=\int_H|m_u|^2\,dh=\prod_\tau I_\tau>0\).
For each \(h\), use \(6n_*\) extra powers in
\eqref{eq:circle-coefficient-decay} at any place attaining \(X(h)\),
and \(c\) powers at the others. Since \(c+6n_*\le300n_*\),
\[
 X(h)^{6n_*}|m_{u'}(h)|
 \le 2^{6n_*}\prod_\tau(2/\|h_\tau\|)^c .
\]
This bound is independent of the choice of maximizing place. Integrating gives
\[
 \int_H |m_{u'}(h)|X(h)^{6n_*}\,dh
 \le 2^{6n_*}(2^{13t^3}b^{14t^2})^f I
 \le b^{n_*}I.
 \tag{CM3}\label{eq:circle-weighted-integral}
\]
In the last step use \(b\ge2^{25}\), \(t\ge14\), and
\(n_*=2ft^3\).

\indent{\it The circle mean and reproduction.}
Let a function \(A\) on \(H\) be holomorphic of weight
\(v\) in the sense of the marked model. Its analytic
extension to neighborhoods of \(hR\), with \(R\)
invertible upper triangular in order \(o\), transforms
on \(hR\) by the product of diagonal characters
\(\chi_v(R)=\prod_{\tau,i}R_{\tau,ii}^{v_{\tau,i}}\).
Use the circle with probability Haar \(d\theta\), the
simultaneous rotation \(r_s=\operatorname{diag}(s^{o(i)})\)
at every real place, and let \(\chi_v(s)=\chi_v(r_s)\).
Then
\[
 \int_{\mathbb T} A(r_s h)\chi_v(s)^{-1}\,d\theta(s)
                         =A(1)m_v(h).
 \tag{CM4}\label{eq:circle-reproducing-average}
\]
Here is a direct verification. For \(h\) close to the identity
write each \(h_\tau=L_\tau R_\tau\) with \(L_\tau\) lower
unitriangular and \(R_\tau\) upper triangular.

For \(|s|=1\),
\[
 r_s h_\tau=(r_sL_\tau r_s^{-1})(r_sR_\tau).
\]
All strictly lower entries of the first factor have positive
powers \(s^{o(i)-o(j)}\). The factor extends polynomially
to the closed disc, is identity at its center, and stays
in the analytic neighborhood of the identity for \(h\)
sufficiently close to it. Write \(L_s=r_sLr_s^{-1}\) and let
\(\widetilde A\) be the holomorphic extension near the identity.
For \(|s|=1\), the equality \(L_s=(r_sh)(r_sR)^{-1}\) has
its first factor in \(H\) and its second upper triangular. Hence
\[
 \chi_v(s)^{-1}A(r_sh)=\chi_v(R)\widetilde A(L_s).
\] The mean value property
gives \(\chi_v(R)A(1)\), which equals \(m_v(h)A(1)\)
by the leading-minor formulas for triangular elimination.
For arbitrary \(h\) join identity to \(h\) by a real analytic
path in the connected product \(H\).

Such a path is obtained from the compact and positive
factors of the polar decomposition.
The two sides of \eqref{eq:circle-reproducing-average} are real analytic along it. For the
left side the local analytic extension is uniform in the
circle variable by its compactness. Analytic continuation
along the path proves \eqref{eq:circle-reproducing-average}.

If \(A\overline{m_v}\) is integrable, apply \eqref{eq:circle-reproducing-average} after the
left translations \(h\mapsto r_sh\), which preserve the
original Haar. The principal minors in \eqref{eq:circle-minor-coefficient} transform
by their diagonal weights, so \(m_v(r_sh)=\chi_v(s)m_v(h)\).
Joint integrability follows from the same left
translations and the probability circle. Hence
\[
 \int_H A(h)\overline{m_v(h)}\,dh
    =A(1)\int_H |m_v(h)|^2\,dh.
 \tag{CM5}\label{eq:circle-reproducing-pairing}
\]

\indent{\it The peak estimate.}
Let \(F\) be continuous and bounded on the marked adelic
group, with \(h\mapsto F(x(h,1))\) holomorphic of weight
\(u\) for every \(x\).
Let \(z\) be a peak, so \(F(z)\ne0\) and
\(\sup|F|\le2|F(z)|\).
Suppose \(K_{\rm ref}\) is bounded on \(H\), and at every
peak \(x\) some \(K_x\) of holomorphic weight \(u-u'\)
satisfies
\[
 |K_x(h)-K_{\rm ref}(h)|\le\delta X(h)^{6n_*},
 \qquad
 \int_H\overline{F(x(h,1))}K_x(h)m_{u'}(h)\,dh=0.
 \tag{CM6}\label{eq:circle-approximation-hypotheses}
\]
\begin{lemma}[The circle-mean peak estimate]\label{lem:circle-mean-peak-estimate}
Under the holomorphic weight, peak, and approximation conditions
above, the reference function satisfies
\[
                       |K_{\rm ref}(1)|\le(4b^{n_*}+1)\delta.
\]
\end{lemma}

\begin{proof}

Every \(z_s=z(r_s,1)\) is again a peak: its value differs
from \(F(z)\) by the unit character \(\chi_u(s)\).
Put \(K_*=K_z\) and
\[
 W_s(h)=\overline{F(z(r_sh,1))\chi_u(s)^{-1}}.
\]
Equation \eqref{eq:circle-reproducing-average} at \(z\) gives
\(\int W_s(h)d\theta(s)=\overline{F(z)m_u(h)}\).

Also \(|W_s(h)|\le2|F(z)|\), and \eqref{eq:circle-approximation-hypotheses} eliminates the
integral with \(K_{z_s}\) in place of \(K_*\).
Thus \eqref{eq:circle-weighted-integral} bounds each fixed slice by
\[
 \left|\int_H W_s(h)K_*(h)m_{u'}(h)\,dh\right|
 \le4\delta |F(z)| b^{n_*}I .
\]
Only \(K_*\) occurs in the joint integral. It is jointly
measurable and integrable by \eqref{eq:circle-weighted-integral}, since \(K_*\) is
bounded by a constant times \(X^{6n_*}\).
No regularity in the choice of \(K_{z_s}\) as a function
of \(s\) is needed. Average the slice bound and use
Fubini and \eqref{eq:circle-reproducing-pairing} on the product \(A=K_*m_{u'}\), which is
holomorphic of weight \(u\). Since \(m_{u'}(1)=1\), this gives
\[
 I|F(z)|\,|K_*(1)|\le4\delta |F(z)|b^{n_*}I .
\]
Consequently,
\[
                 |K_{\rm ref}(1)|\le(4b^{n_*}+1)\delta .
 \tag{CM7}\label{eq:circle-peak-bound}
\]
Indeed, cancellation gives \(|K_*(1)|\le4\delta b^{n_*}\), and
\eqref{eq:circle-approximation-hypotheses} at \(h=1\) bounds
\(|K_{\rm ref}(1)-K_*(1)|\) by \(\delta\), since \(X(1)=1\).
\end{proof}

\subsection{The inner product formula at the principal levels}
\label{sec:marked-period-sharp-level}

\sectionopening{In this subsection, we unfold the inner product with an arbitrary rapidly decreasing left
test on the original levels. The calculation extends the use of the
Gram identity in Section~\ref{sec:marked-first-arrow-rallis} to the
left tests needed for injectivity.}

Let \(S,T\) be the original Hermitian spaces of ranks \(n,s\),
with \(s>2n\), and retain their finite unitary bases. Write
\(G=U(S)\), \(H=U(T)\), and use the original quotient measures.
On the finite group normalize the integral compact at each
place of \(F_0\) to have mass one. On additive compact quotients
in the Weil calculation use probability Haar. These conventions
leave the factor \(V_T=\operatorname{vol}([H])\) when passing
from the probability average to the original target pairing.
The argument applies to the pairs
\[
 (n,s)=(r,t-9m-1),\quad (3m,6m+1),\quad (m,3m).
\]
In the first pair \(s-2n=3r-9m-1>0\) for sufficiently
large \(x\), since \(t=5r\), \(r\ge x^5\) and \(m<2\sqrt x\).
In the second and third pairs \(s-2n=1\) and \(m\),
respectively. The first two pairs use the original point datum
at \(\mathfrak m=(\pi_M^2)\). The third uses the unit-modulus
vacuum and has compact real source.

\indent\textit{The sharp datum and its mass.}
At the chosen member \(w\) of each chosen split pair the
Schr\"odinger variable \(X\) is an \(s\)-by-\(n\) matrix.
The point datum is the indicator of \(X\equiv\iota\pmod{\mathfrak m}\)
for the marked inclusion \(\iota\), with vacuum at the other
places. Write \(R=\mathcal O_E/\mathfrak m\).
The finite inner product is the average on \(M_{s,n}(R)\)
in the unit vacuum scale. Thus the squared norm of the point
datum is \(|R|^{-sn}\). Let \(J\) be the original principal
level in the standard compact \(K^0\) at this modulus.
The integral action on the slice is
\[
              \Psi(X)\longmapsto b(\det g)^{-1}\Psi(Xg).
\]
Here \(b\) is the source-actuating character of the lift.
Its tame part is trivial away from the prescribed support, and
on \(J\) it evaluates to one. In the two point tests its
powers are, respectively, \(b=\upsilon^{m/2-j}\) and \(b=1\).
In particular there is no extra conductor from these characters.

Let \(g\) be integral off the marked pairs and suppose it gives
nonzero overlap. On the support, \(X\) and \(Xg\) both have
integral left inverses. Applying them to \(Xg\) and \(X\),
respectively, makes \(g\) and \(g^{-1}\) integral at the
chosen member of every marked pair. At the opposite member
this follows by inverse transpose. The congruences
\(X\equiv Xg\equiv\iota\), followed by a left inverse of
\(\iota\) in the residue ring, give \(g\equiv1\).

Conversely \(J\) fixes the test. The character on the marked
groups therefore gives no factor on its coefficient support.
The coefficient on the points integral off the marked pairs
is exactly \(|R|^{-sn}\mathbf1_J\).
Its integral is
\[
            c_{\mathfrak m}
              =\frac{|R|^{-sn}}{|\operatorname{GL}_n(R)|}.
\]
At a selected place \(w\) of exact modulus exponent two the
local mass is
\[
       \frac{q_w^{-2sn}}{q_w^{n^2}|\operatorname{GL}_n(k_w)|}.
\]
Indeed reduction from exponent two to exponent one is
surjective with kernel \(1+\varpi_w M_n(k_w)\).
The split group over \(F_0\) is one copy of
\(\operatorname{GL}_n(E_w)\). The opposite matrix is
determined by the inverse transpose and does not give a
second volume. At unit modulus \(J=K^0\), the finite
vacuum is a unit vector, and \(c_{(1)}=1\).

\subsubsection{The adelic doubling identity}
\label{sec:reproduction-doubling}\label{sec:marked-graph-doubling}

\sectionopening{In this subsection, we identify the doubled kernel in the original quotient measures after the mass calculation of Section~\ref{sec:marked-period-sharp-level}.}

Let \(v\) be the original real Fock vector and \(f=v\otimes F\)
the datum with the finite part just specified. Denote the
rational Gram matrices by \(J_S,J_T\) and the adelic
point matrices by \(X_S,X_T\). Put \(u=(1,u_f)\) with
\(u_f\overline{u_f}=-1\), so the opposite space has
\(J_{S^-}=-J_S\) and \(X_{S^-}=uX_S\).
Let \(C\) be the antiunitary oscillator transport to the opposite
space. At infinity the coordinate transport is the identity, and
complex conjugation of the oscillator values reverses the phase.
At finite places \(Y\mapsto u_f^{-1}Y\) has norm factor \(-1\)
and reverses the alternating form there. Write \(\theta_+\) and
\(\theta_-\) for the fixed theta functionals from
Section~\ref{sec:marked-rational-theta}. Rational Heisenberg
invariance characterizes each functional up to a scalar.
Their squared means on unit vacuum translates are both one.
Consequently a fixed scalar \(\eta_0\), \(|\eta_0|=1\), satisfies
\[
           \theta_-(\eta_0 Cw)=\overline{\theta_+(w)}
                                      \qquad\text{for every }w.
\]
Use \(f\otimes\eta_0 C f'\) in the two oscillator blocks. If
\(f[X]=\theta_+(T(X)f)\) denotes evaluation by displacement, then
\(T(Y)C=CT(u^{-1}Y)\) and the product rule for the theta functional
give the doubled evaluation
\[
       f[X]\,\overline{f'[u^{-1}Y]} .
\]
For the pair characters \((a,b)\) the opposite pair has characters
\((a^{-1}\upsilon_1^n,b^{-1}\upsilon_1^s)\), where
\(\upsilon_1=\upsilon_E|_{T_1(\mathbb A_{F_0})}\).
Indeed the multiplier calculation of
Section~\ref{sec:v2-first-exchange-phase} applies to
\(X\mapsto hXg^{-1}\), of determinant \((\det h)^n(\det g)^{-s}\).
Thus the two kernels on the diagonal target give the original
kernel times the conjugate of the other original kernel. Their
target characters have product \(\upsilon_1(\det h)^n\), which
cancels the mixed-model Levi scalar \(\upsilon_1(\det h)^{-n}\)
in Section~\ref{sec:marked-doubled-action}.

In the split polarization the rational Lagrangian
\[
 L_\delta=\{(\delta^{-1}y,-y):y\in S\},\qquad \delta\in G(F_0),
\]
is parameterized by \(y\mapsto(\delta^{-1}y,-y)\).
For a matrix \(Z\)
in the adelic zero term set
\[
 M=X_T^{-1}J_T^{-1}Z J_S X_S,\qquad
 \widehat\delta=X_S^{-1}\delta X_S.
\]
The adjoint of this parametrization gives the blocks
\((M\widehat\delta,uM)\), since
\((\delta^{-1})^*J_S=J_S\delta\) and
\((-1)^*(-J_S)=J_S\). The second tensor factor
therefore has argument \(M\) in its original coordinates.
The change \(Z\mapsto M\) maps the standard rational
matrices bijectively onto
\[
 \{X_T^{-1} W X_S:W\in\operatorname{Mat}_{s\times n}(E)\},
\]
because \(J_T^{-1}\) and \(J_S\) are rational and
invertible. The induced isomorphism of additive quotients
preserves probability Haar. The zero term is consequently
the mean of \(f[M\widehat\delta]\overline{f'[M]}\).
Rational Weil transport gives the action of \(\delta\) in
the first factor, and the quotient inner-product identity of
Section~\ref{sec:overlap-fourier-inversion} gives the oscillator
pairing with \(f'\). Translating the two data by \(g,g'\)
and using unitarity gives the coefficient
\[
 \langle f',\omega_b(g'^{-1}\delta g)f\rangle .
\]

Only these graphs contribute. If \(L\) is a Lagrangian and
its second projection is injective, it is an isomorphism
since \(\dim L=n\); the isotropy equation then makes the
first projection an isometry. Otherwise \(L\) contains
\((c,0)\) with \(c\ne0\). In the compact-source case this is
impossible by definiteness. For a point test, the zero-term
functional is invariant under the Heisenberg translations
dual to this vector, acting on the first tensor factor alone.

Indeed in a split basis for \(L\) the zero term is the mean
over the complementary directions, and these translations
act by a change of the averaged variable. In the marked
split Schr\"odinger slice, after moving the source point
through the Heisenberg action, the same translations act
by the multipliers
\[
              X\longmapsto
                     \psi_w(\operatorname{tr}(ZXc_w)),
\]
where \(Z\) varies over the dual local vector space and
\(c_w\ne0\) is the coordinate in the chosen basis of \(c\).

An invariant functional kills a compactly supported,
locally constant test supported where \(Xc_w\ne0\):
partition its support into finitely many compact open
pieces on each of which one such multiplier is a constant
different from one, and apply invariance on each piece.
The point datum is supported on matrices with integral
left inverse, so \(Xc_w\ne0\) throughout. The graph terms
therefore exhaust the doubled expansion.

The doubled action is identified in Section~\ref{sec:marked-doubled-action}.
Apply the Siegel--Weil formula
\cite[Theorem~2]{YamanaSW} to the split polarization
of rank \(n\) of \(S\oplus S^{-}\), with \(T\) as the
Hermitian space of dimension \(s\). The doubled splitting uses the Hecke character \(\upsilon_E^{\,s}\).
Its restriction to \(\mathbb A_{F_0}^\times\) is \(\varepsilon_{E/F_0}^{\,s}\).
Yamana's division algebra is \(E\), and his Witt index
of \(T\) is at most \(s/2\). Hence the convergent clause
\(s-\operatorname{Witt}(T)>n\) applies with coefficient one
and \(s_0=(s-n)/2>n/2\).

The real Weil translates and the change of polarization give
Schwartz--Bruhat sections. In this strict range \(s>2n\), use
the formula for all such sections in
\cite[\S52, Theorem~5]{WeilSiegel}, with its quotient probability
measure. Returning to the original target Haar measure gives
\[
 \int_{[H]}\overline{\theta_{f'}(g',h)}\,
                       \theta_f(g,h)\,dh
  =V_T\sum_{\delta\in G(F_0)}
       \langle f',\omega_b(g'^{-1}\delta g)f\rangle.
\]
For the two source integrations we need absolute bounds
in the original quotient measures. In the split
Schr\"odinger model and for a doubled datum \(\Phi\), set
\[
 J(\Phi)=\int_{[H]}\sum_{X\in T^n(F_0)}
                                   |\Phi(h^{-1}X)|\,dh .
\]
Here the rational points of \(T^n\) are taken over \(F_0\)
as for the restriction of scalars. For a fixed finite
factor this is finite on the real Schwartz space.

Indeed the absolute value of the real factor is bounded
by a nonnegative Schwartz function, by taking smooth
annular cutoffs with rapidly decreasing coefficients.
Use that majorant and the absolute value of the finite
factor in the convergent theta integral
\cite[\S51, Proposition~8]{WeilSiegel}. The target acts
by substitution in the split model of
Section~\ref{sec:marked-doubled-action}. The involution
of \(E\) is of the second kind, so Weil's type~(I)
parameter is \(1/2\) by \cite[\S\S26--27]{WeilSiegel}.
His convergence condition is therefore
\(s-\operatorname{Witt}(T)>n\), as verified above.

The absolute integral \(J\) is bounded by a continuous
real Schwartz seminorm with the finite factor fixed.
To see this, choose a measurable quotient section
and take finite partial sums of the rational evaluations,
with measurable multipliers of modulus at most one.
After integration over the section these are continuous
linear functionals, each bounded by the real supremum
norm times a finite constant. Their common pointwise
bound is \(J\). Uniform boundedness on the Schwartz
Fr\'echet space gives a common continuous seminorm.
Taking the supremum over partial sums and multipliers
proves the claim. In particular \(J\) bounds the absolute
product of the original theta kernels integrated over
\([H]\).

The absolute graph sum is bounded by the convergent
spherical Eisenstein series at \(s_0>n/2\) times
\(\sup_{k}|(\omega(k)\Phi)(0)|\) for the maximal compact.
That supremum is a continuous real Schwartz seminorm
up to a fixed constant. The real compact acts continuously
on Schwartz data and the finite compact has finitely
many translates of the fixed finite factor.
The absolute graph sum is rationally invariant in the
two source variables by reindexing. The corresponding
absolute product on the target side is invariant by
rational theta invariance. Thus we may reduce both
source representatives as in
Section~\ref{sec:adjacent-unfolding}. Their finite
translates range over finite sets.

Multiplication and differentiation operators are
conjugated by the real Weil action into linear
combinations with coefficients from the symplectic
matrix and its inverse. By unitarity their products
give polynomial bounds for the translated weighted
Sobolev norms, which generate the Schwartz topology.
The two seminorm bounds for the doubled translate
are therefore at most
\(C\mathcal H(g)^\nu\mathcal H(g')^\nu\) for the
original reduction heights. Multiplying by the
rapid source functions gives integrable majorants
on the two finite-volume quotients. This argument
also applies to the strict-range doubled first arrow.

For rapid \(y',y\), multiply by
\(\overline{y'(g')}y(g)\) and unfold the rational graph sum.
For each fixed \(g'\), the sum of the translated source
quotient integrals is the \(G(\mathbb A)\)-integral in
\(a=g'^{-1}\delta g\). Left automorphy gives
\(y(g)=y(g'a)\) on that graph term.
Thus
\[
 \langle L_{f'}y',L_fy\rangle_T
    = V_T\int_{G(\mathbb A)}\langle f',\omega_b(a)f\rangle
                      \langle y',R(a)y\rangle_S\,da .
\]
In particular the first test need not be fixed by \(J\).

\subsubsection{Vacuum coefficients away from the marked places}
\label{sec:reproduction-vacuum-coefficients}

\sectionopening{In this subsection, we evaluate the local factors in Section~\ref{sec:reproduction-doubling}.}

Let \(A\) be the union of conjugation orbits outside the
support of \(\mathfrak m\bar{\mathfrak m}\).
At \(A\) put \(\Lambda=\widehat{\mathcal O}_E^{\,n}\) in
the original finite basis. For \(\gamma\) supported on \(A\)
put \(\Delta(\gamma)=(\upsilon_E)_f(\det B)|\det B|^{-1/2}\),
where \(B\Lambda=\Lambda\cap\gamma^{-1}\Lambda\).
This expression is independent of the integral basis of
the intersection since \((\upsilon_E)_f\) is unramified there.
The index formula is
\[
 I(\gamma)=|\Delta(\gamma)|^2
     =[\Lambda:\Lambda\cap\gamma^{-1}\Lambda]
     =[\gamma\Lambda:\Lambda\cap\gamma\Lambda].
\]
In the normalized finite lattice model the uncharactered
Weil operator for an isometry \(a\) of the displacement
space is
\[
 \omega(a)u=\Delta_{\rm disp}(a)
       \int u(a^{-1}z)\mathcal R(z)v_{\rm vac}\,dz,
\]
where \(z\) is a finite Heisenberg displacement,
\(\mathcal R(z)\) its operator, and the vacuum lattice
has additive measure one.

In the vacuum matrix
coefficient the integrand is supported on the intersection
of the vacuum lattice and its image under \(a\).
The vacuum multiplier on one factor is the complex
conjugate of that on the other, since \(a\) preserves
the Hermitian norm. It follows that
\[
 \langle v_{\rm vac},\omega(a)v_{\rm vac}\rangle
       =\Delta_{\rm disp}(a)|\Delta_{\rm disp}(a)|^{-2}
       =\overline{\Delta_{\rm disp}(a)}^{-1}.
\]
On \(\operatorname{Hom}(S,T)\) the action of \(\gamma\)
is \(X\mapsto X\gamma^{-1}\). The \(s\) covectors give
\(\Delta_{\rm disp}(a)=\Delta(\gamma^{-1})^s
                      =\overline{\Delta(\gamma)}^s\).
For the last equality, the inverse of a unitary matrix
is its conjugate transpose. Transposition preserves
the elementary divisors, and conjugation takes the
idele splitting multiplier to its complex conjugate
in the fixed unramified normalization. The character
\(b(\det\gamma)^{-1}\) therefore gives the exact coefficient
\[
       a(\gamma)=\bigl(b(\det\gamma)\Delta(\gamma)^s\bigr)^{-1},
       \qquad |a(\gamma)|=I(\gamma)^{-s/2}.
\]
It multiplies over disjoint conjugation orbits and is
bi-invariant by the standard integral group on \(A\).

\subsubsection{Summability and injectivity}
\label{sec:reproduction-summability}

\sectionopening{In this subsection, we use Kneser's method of neighboring
lattices to bound the coefficients of
Section~\ref{sec:reproduction-vacuum-coefficients}.
For the Hermitian neighbor construction, see Greenberg and Voight
\cite[Propositions~5.3--5.4]{GreenbergVoightLattices}.}

At a split pair a lattice at \(w\) determines the
opposite lattice by duality. If the moved lattice is
not contained in the standard one at \(w\), take a vector
\(x\) in it with \(\varpi_w x\) primitive in the standard
lattice. Enlarge the standard lattice by \(x\) and use
its dual at \(\bar w\). The intersection is multiplied by a factor
at least \(q_w\) at \(w\) and does not decrease at
\(\bar w\), by pairing with \(x\). If containment is
strict in the other direction, choose the vector at
\(\bar w\). Each enlargement at a chosen member is
determined by the line of \(\varpi_wx\) in \(k_w^n\),
giving at most \((q_w^n-1)/(q_w-1)\) steps for that member.

At a nonsplit finite place the extension \(E_w/F_{0,v}\)
is unramified. Take \(\varpi_w=\varpi_v\) in the fixed field.
Both lattices are self-dual. Choose \(x\)
in the moved lattice with \(y=\varpi_w x\) primitive
in the standard lattice \(\Lambda_w\), and put
\[
 \Lambda_0=\{z\in\Lambda_w:\langle y,z\rangle\in
                                          \varpi_w\mathcal O_{E_w}\}.
\]
The lattice \(\Lambda_0+\mathcal O_{E_w}x\) is integral
and self-dual, since its two successive indices relative
to \(\Lambda_0\) and \(\Lambda_w\) are equal to \(q_w\).
The old intersection lies in \(\Lambda_0\), and adjoining
\(x\) increases its index by at least \(q_w\).

For a fixed residue line choose a representative of
\(\bar y\); choices of \(x\) then differ by \(z\in\Lambda_w\).
The integrality of the two Hermitian squares requires
\(\operatorname{Tr}_{k_w/k_v}\langle\bar y,\bar z\rangle=0\).
This leaves at most \(\sqrt{q_w}\) classes modulo
\(\Lambda_0\) for each residue line. These neighboring
self-dual lattices admit integral orthonormal bases.
One way to see this last assertion is to find a vector
of unit norm by nondegeneracy of the residual Hermitian
form, normalize it by surjectivity of the unramified
norm on units, and continue on its unimodular orthogonal
complement. The residual norm polynomial is not
identically zero on a nondegenerate Hermitian space:
if every self-pairing vanished, polarizing after
multiplication by all elements of \(k_w\) and using
the nondegenerate trace would make every pairing zero.
This argument also applies in residue characteristic two.

Write \(L'=\gamma\Lambda\), and let \(L_1\) be the
neighbor just constructed. At a nonsplit place the map
\[
 \frac{L'_w\cap L_{1,w}}{L'_w\cap\Lambda_w}
       \longrightarrow L_{1,w}/\Lambda_0
\]
is injective since
\(L'_w\cap\Lambda_w\subset\Lambda_0\), and surjective since the class of \(x\)
generates the target. At a split pair the same argument uses
\(L_{1,w}/\Lambda_w\) on the enlarged side. On the opposite
side the two intersections agree, by the integral pairing
with \(x\). Fix an isometry \(\rho\) taking each neighbor
back to the standard lattice. All intersection indices except
the one at \(w\) are unchanged, so
\[
 I(\rho\gamma)=q_w^{-1}I(\gamma),\qquad
 |a(\gamma)|=q_w^{-s/2}|a(\rho\gamma)|.
\]
The positive integral index reaches one after finitely many steps,
and the inverse word recovers the original coset. The total weight of one-step
choices at \(w\) is bounded, since \(s\ge2n+1\), by
\[
 a_w\le
 \begin{cases}
       \dfrac{q_w^n-1}{q_w-1}q_w^{-s/2}
             \le\dfrac{1}{(q_w-1)\sqrt{q_w}},&w\text{ split},\\[5pt]
       \sqrt{q_w}\,\dfrac{q_w^n-1}{q_w-1}q_w^{-s/2}
             \le\dfrac{1}{q_w-1},&w\text{ nonsplit}.
 \end{cases}
\]
Every \(q_w\ge4\), since \(E\) contains both a primitive
third and a primitive fourth root of unity. A split
orbit has two members of equal norm, so its total is
at most \(1/3\), as is the weight at a nonsplit orbit.
The weights are summable. At split places they are
\(O(q_w^{-3/2})\), and at nonsplit places
\(q_w\ge p^2\) for the rational prime \(p\) underneath.
There are at most \([E:\mathbb Q]\) places over \(p\).

For any union \(B\) of conjugation orbits of weight
\(\sum_{w\in B}a_w\le1/3\), sum the weights over the
descending words. The identity contributes one and
the entire remaining mass is at most
\[
       \sum_{h\ge1}\Bigl(\sum_{w\in B}a_w\Bigr)^h
                     \le\frac12.
\]
This proves absolute convergence and injectivity of
\(\mathcal V_B=\sum_{\gamma\in G_B/K_B}a(\gamma)R(\gamma)\)
on bounded functions right invariant under \(K_B\).
Indeed \(\|\mathcal V_B u-u\|_\infty\le\|u\|_\infty/2\).
Choose finitely many conjugation orbits so that the total
weight of all remaining places is at most \(1/3\). Intersecting
these orbits and the tail with \(A\) gives the same bound
uniformly over the omitted supports. Absolute convergence and
multiplicativity identify \(\mathcal V_A\) with the product
of these finitely many factors and the tail factor.
Each factor preserves the other factors' integral levels
by disjoint supports, and its own by bi-invariance. On the
supremum-norm space of bounded functions with those levels,
\(a(1)=1\), and for each piece \(B\)
\[
 \|1-\mathcal V_B\|\le\tfrac12,\qquad
 \mathcal V_B^{-1}=\sum_{d\ge0}(1-\mathcal V_B)^d.
\]
The partition into individual orbits and the tail was fixed
before intersecting with \(A\). Its finitely many inverse factors
therefore give injectivity for every omitted support at these ranks.

\subsubsection{Real convolution and the original measures}
\label{sec:reproduction-real-measures}

\sectionopening{In this subsection, we combine the absolutely convergent integrals of Section~\ref{sec:reproduction-summability} with the real projectors.}

Take \(f'=f\) and \(y\) of level \(J\), and put
\(k_\infty(h)=\langle v,\omega_b(h)v\rangle\).
For fixed real \(h\), \(\langle y',R(h\gamma)y\rangle\)
is right \(J\)-invariant in the finite variable, even for a
test \(y'\) of a different level.
On each coset \(\gamma K_A\) the compact at \(A\) has mass
one and the coefficient is \(a(\gamma)\) times the sharp
coefficient at the marked pairs. Fubini and the exact
sharp mass calculated above give
\[
 \langle Ly',Ly\rangle_T
    =V_Tc_{\mathfrak m}
          \left\langle y',\mathcal V_A
             \left(\int_{G(\mathbb R)}
                          k_\infty(h)R(h)y\,dh\right)\right\rangle_S.
\]
Here \(L=L_f\). In each holomorphic test let \(M_u=m_u\) be the
minor quotient of \eqref{eq:circle-minor-coefficient}, with \(u\) the
source weight of \(v\) for \(\omega_b\). The coefficient
\(h\mapsto\langle v,\omega_b(h)v\rangle\) is holomorphic of
weight \(u\): in the highest minor, the strictly upper
triangular operators within a sign block annihilate its
flag minors, and the mixed second derivatives vanish because
only one sign of source variable occurs in each of the two
definite-target tests. The diagonal gives the weight \(u\).
The extension to the complex upper triangular group is the
one proved in Section~\ref{sec:marked-adjoint-good-holomorphic}.
Unitarity and the circle action on the first vector give
\[
 k_\infty(r_s h)=\chi_u(s)\,k_\infty(h).
\]
With the pairing linear in its second variable, the circle average
in \eqref{eq:circle-reproducing-average} therefore yields
\(k_\infty(h)=k_\infty(1)m_u(h)=\|v\|^2M_u(h)\).
The opposite-sign gap gives \(M_u\in L^1\). On the compact real carrier
source the coefficient is also integrable. Absolute
summability of the finite series and integrability on the
real group justify interchanging them.

If \(Ly=0\), the formula shows that
\(z=\mathcal V_A\int k_\infty(h)R(h)y\,dh\) is orthogonal
to every rapid test. Each right translate of \(y\) is such
a test. The function \(z\) is continuous and bounded by
absolute convergence and has finite \(L^2\) norm on the
finite-volume quotient. Expressing the second occurrence
of \(z\) in \(\langle z,z\rangle_S\) by this absolutely
convergent series and integral of translates gives zero.
Thus \(z=0\). The real convolution is right integral-level
invariant on \(A\), so the injectivity above gives
\[
           \int_{G(\mathbb R)}k_\infty(h)y(xh)\,dh=0
               \qquad\text{for every }x.
\]
This is the real convolution implication for both marked
tableau reproductions and the carrier.

\subsection{The adjoint of a single lift and its holomorphic type}
\label{sec:marked-adjoint-good-holomorphic}

\sectionopening{In this subsection, we apply the Gram identity of
Section~\ref{sec:marked-first-arrow-rallis} to the original lift and
its adjoint. Tracking the complex conjugation of the real coefficient
gives the weight of the projected source used in
Section~\ref{sec:common-period-injectivity}.}

Fix \(j\) and the untwisted marked descent pair
\(W=W_j\), \(V_j=I_{r+t}\). Write \(d_{\rm tgt}=r+t\),
\(Y^{\rm pr}\) for the full old principal-level type
space on \(W\), and \(Y=e_0Y^{\rm pr}\) for its good part.
Write \(L:Y^{\rm pr}\to\mathcal A(V_j)\) for the single
lift into the original algebraic form space and
\(L_Y=L|_Y=u_{j,1}\). The metric on \(Y^{\rm pr}\) is its
source Petersson metric, and that on \(\mathcal A(V_j)\)
is the marked target class metric.

The first-arrow formula of
Section~\ref{sec:marked-first-arrow-rallis} on this pair gives,
for \(x,y\in Y\),
\[
       \langle L_Y x,L_Yy\rangle_{\rm class}
           =A_j\langle x,R_j^W y\rangle_W .
\]
Here \(A_j\ne0\) is the nonzero real edge constant with
its positive class and sharp-level factors. Its real datum
is the joint harmonic of the untwisted pair.
The first-arrow calculation establishes the nonvanishing
before the comparison period is constructed.
The vacuum series \(R_j^W\) preserves \(Y\): the unmarked
spherical finite operators commute with the old residue
action, and real and finite right translations commute.
It is injective by the finite vacuum estimate.
Thus \(L_Yy=0\) implies \(R_j^Wy=0\) by applying the
displayed identity with \(x=R_j^W y\), and then \(y=0\).
This deduction uses only the two spaces of the single lift.

Let \(\mathcal K_g\in\mathcal A(V_j)\) denote the vector
theta kernel at \(g\in U(W)(\mathbb A)\).
For a Weyl coordinate vector \(\zeta\), its value at the
finite target point \(c\) is characterized by
\[
 \langle \zeta,\mathcal K_g(c)\rangle_{\rm W}
   =\theta_{P_{\bar\zeta},F_{\rm bl}}(g,(1,c)).
\]
Here \(P_\xi\) is the marked mixed Cartan polynomial,
\(F_{\rm bl}\) is the original untwisted block datum,
and the characters are
\(\upsilon^{m-j}\) on the target determinant and
\(\mu_j^0\upsilon^{d_{\rm tgt}/2}\) on the source determinant
in the inverse-character convention of the Weil action.

In particular \(P_{\bar\zeta}\) is linear in \(\bar\zeta\).
The right reduction actions on the block test and the
Weyl action on the polynomial give the stated level and
rational covariance of \(\mathcal K_g\).
Explicitly the simultaneous integral source and target
lifts preserve the inclusion reduction, and the target
rational change is the polynomial's Weyl substitution.
Moving the source principal level alone fixes the
residue block, and the tame character is trivial on
its determinant.

Let \(C\) run over the finite target classes at the
original level and \(c_C\) be their representatives.
The integral and the adjoint are
\[
 \begin{split}
 Ly&=\int_{[U(W)]}y(g)\mathcal K_g\,dg,\\
 (L^*\Xi)(g)
   &=\sum_C\frac{\langle \mathcal K_g(c_C),\Xi(c_C)
                    \rangle_{\rm W}}
                      {|\operatorname{Aut}(c_C)|}\\
   &=\sum_C\frac{\overline{
           \theta_{P_{\overline{\Xi(c_C)}},F_{\rm bl}}(g,(1,c_C))}}
                      {|\operatorname{Aut}(c_C)|}.
 \end{split}
\]
Indeed the scalar expression in the last two lines is
the normalized descent. For the compact target, its highest
matrix unit cuts out the smaller group's irreducible partner
(Section~\ref{sec:bottom-descent-real-type}). The harmonic belongs to
the highest line of the lowest compact type of this partner, which
occurs once. Thus its smaller-group line projector fixes it. The
Cartan map is equivariant, so every \(P_{\bar\zeta}\) is a linear
combination of compact target translates of that harmonic. These
translations commute with the smaller-group projector. Conjugating
the scalar kernels in the displayed adjoint therefore gives the
original source coefficient projector. The finite covariance above
gives principal level. The weighted convolution and truncation
argument of Section~\ref{sec:four-unitary-real-projections} applies
to the finite class sum and places it in \(Y^{\rm pr}\).
Rapid decay of \(y\) and moderate growth of each of the
finitely many kernels give absolute integrability.
Pairing the first integral with \(\Xi\) and moving the
finite class sum inside it proves the adjoint formula.
This pairing has no target level index, because the
original metric is the class sum with reciprocal
stabilizer weights.

It suffices to use the good restriction. The orthogonal
projection from \(Y^{\rm pr}\) to \(Y\) is the original
unitary finite projector \(e_0\), so \(L_Y^*=e_0 L^*\).
The injective map \(L_Y\) has invertible \(L_Y^*L_Y\).
Thus for every \(y\in Y\) there is \(w\in Y\) with
\[
                      y=e_0L^*Lw.
\]
Conjugating \(L^*Lw\) yields a finite combination of the
scalar kernels with their chosen Fock polynomials.
The operator obtained by conjugating \(e_0\) is a finite
linear combination of finite right translations. It
preserves the real coefficient law at every adelic
left translate. The real weight can therefore be
checked on the scalar kernels of this descent.

At \(\tau\) let \(n(c)\) be the numbering in the
descent datum, counting the positive coordinates in
their original order and the negative coordinates in
reverse. Use the order
\[
 o(c)=
   \begin{cases} -1-n(c),&c\text{ positive},\\
                    n(c),&c\text{ negative}.
   \end{cases}
\]
At \(\tau\), write \(\mu^\pm_\tau(h)=k^\pm(h)\) for the two column
multiplicities of Section~\ref{sec:marked-comparison-period-vanishing},
and put \(\gamma_\tau=\kappa_{j,\tau}-d_{\rm tgt}/2\).
In the highest polynomial each height-\(h\) minor
uses the source columns numbered \(0,\ldots,h-1\) in
its sign block. The source diagonal action contributes
minus the number of such columns containing \(c\) for
the positive variables, and plus the corresponding
number for the negative variables. The real vacuum adds
\(d_{\rm tgt}\) on negative source columns, one for each definite
target space, and zero on positive ones. The inverse
determinant character contributes the common shift
\(-\mathrm{wt}(\mu_j^0\upsilon^{d_{\rm tgt}/2})_\tau=\gamma_\tau\).

The resulting weight is
\[
 u_\tau(c)=
   \begin{cases}
       \displaystyle\gamma_\tau-
              \sum_{n(c)<h<d_{\rm tgt}}\mu^+_\tau(h),
                                 &c\text{ positive},\\[3pt]
       \displaystyle\gamma_\tau+d_{\rm tgt}+
              \sum_{n(c)<h<d_{\rm tgt}}\mu^-_\tau(h),
                                 &c\text{ negative}.
   \end{cases}
\]
The compact highest weight calculation on the same
minors identifies it with the lowest compact weight of
the negated doubled source parameter. Equivalently
writing \(\lambda_{W,\tau}\) for the doubled source parameter, the formula \(2u_\tau=-\lambda_{W,\tau}+
2\rho_{\rm n}-2\rho_{\rm c}\) gives the same entries:
successive differences within each sign block are the
two displayed staircase differences and the vacuum and
character shifts give their initial constants.

The strictly upper triangular root operators for \(o\)
in one sign block kill the joint highest polynomial
by the minor rule. In different sign blocks an upper
triangular operator is in the positive-to-negative
position of this order. Its oscillator action is a sum
of mixed second derivatives in a fixed target space. The
positive and negative minor diagrams use disjoint
target space sets, so every summand is zero. Thus every
strictly upper triangular operator kills the highest
polynomial and the diagonal acts by \(u_\tau\).

For completeness, this infinitesimal statement gives
the holomorphic law of the actual matrix coefficients.
Let \(G_\tau=U(J_\tau)\) and let \(B_\tau\) be the
complex invertible upper triangular group for \(o\).
Their product \(G_\tau B_\tau\) is open, since
\(\mathfrak g_\tau+\mathfrak b_\tau=\mathfrak{gl}_{r}(\mathbb C)\)
as real spaces. The intersection \(G_\tau\cap B_\tau\)
is the diagonal unitary torus, by elimination in the
ordered form with all diagonal entries nonzero.

For the highest Fock vector \(v\), extend the real
orbit map on this product by
\(\rho(gb)v=\chi_{u_\tau}(b)\rho(g)v\).
The torus weight makes the definition independent of
the decomposition. Its real differential at \(1\),
on a tangent \(Z=Y+X\) with
\(Y\in\mathfrak g_\tau\), \(X\in\mathfrak b_\tau\), is
\[
 d\rho(Y)v+d\chi_{u_\tau}(X)v
                  =d\rho_{\mathbb C}(Z)v ,
\]
which is complex linear. The equality uses upper
triangular annihilation and the diagonal weight.
Left translation by \(G_\tau\) and right translation
by \(B_\tau\) transport this calculation throughout
the open product.

The same calculation applies to the theta evaluation at
each fixed adelic point \(x\) and finite target class \(C\).
Indeed this evaluation is a continuous linear functional
\(T_{x,C}\) on the real Schwartz space: in a rational
polarization its absolute lattice sum is bounded by a Schwartz
seminorm. In the real Schr\"odinger model, linear changes of
variables, multiplication by quadratic phases and their Fourier
conjugates give local coordinates for the oscillator action.
Differentiating these operators on a polynomial times the Gaussian
in any Schwartz seminorm gives the smooth real orbit. Thus on
the product of the open sets
\(G_\tau B_\tau\) the function
\[
  (g b)\longmapsto \chi_u(b)\,T_{x,C}(\rho(g)v)
\]
is smooth, by local smooth sections of multiplication. Its
differential is complex linear by the calculation above, so it
is holomorphic. The compact target action commutes with \(\rho\)
and its translates of the highest vector span the prescribed
Weyl space. The same formula therefore applies to every Cartan
polynomial in the descent. Taking the finite class sum and the
finite translations of the conjugate projector proves this law
for \(h\mapsto\overline{y(x(h,1))}\) at every adelic \(x\).

Finally, put \(p_-=m-j\), \(d_-=t-9m-1\). The
complementary kernel weight is
\[
 u^\circ_\tau(c)=
  \begin{cases}
    j-m/2,&c\text{ positive},\\
    \displaystyle j-m/2+d_-+
       \sum_{n(c)<h<d_-}\mu^-_\tau(h),&c\text{ negative}.
  \end{cases}
\]
For \(p_->0\), reading the marked stem at either side
of its \(j\)-th gap gives the last negative column count
\[
          \mu^-_\tau(p_-)
               =\Delta/2-\lfloor t/2\rfloor-1\ge300n_* .
\]
In fact the two stem entries are
\(\Delta/2-\kappa_{j,\tau}\) and
\(-\Delta/2-\kappa_{j,\tau}\), while the truncating
endpoint for the negative count is
\(-\lfloor t/2\rfloor-\kappa_{j,\tau}\).
For the numerical bound, \(t=5r\), \(n_*=2ft^3\),
\(f\le x^{12}\) and \(r\ge x^5\) give
\[
 \frac{300n_*+t}{\Delta/2}
   =\frac{75000f}{r^5}+\frac5{r^7}
   \le75000x^{-13}+5x^{-35}<1
\]
for sufficiently large \(x\). Every negative numbering is smaller
than \(p_-<d_-\),
so the count is included at every negative index.
The two weights are dominant on each sign block
because the counts are nonnegative and the positive
numbering is reversed in \(o\). They both have the
required gap \(300n_*\) between a negative and a positive
entry. When \(p_-=0\) this gap condition is empty.
The doubled source parameter has entries of modulus
at most \(2\kappa_{m+1,\tau}\); the signed sum defining
\(\rho_{\rm n}-\rho_{\rm c}\) contributes at most \(r\)
in each index. Thus
\[
                  |u_\tau(c)|\le2\kappa_{m+1,\tau}+r
                                                     \le 5b .
\]
These are the weights and estimates used in the two
peak and circle calculations.

\section{Injectivity and estimates at a maximum}
\label{sec:common-period-injectivity}

\sectionopening{In this section, we use the reproducing coefficients of
Section~\ref{sec:period-reproduction} to show that the common period of
Section~\ref{sec:gluing-three-exchanges} detects every nonzero vector
in the distinguished source subspace. At a maximum, the leading term
dominates the other terms in the period sum.}

\subsection{Reproduction and separation at a maximum}
\label{sec:reproduction-and-separation}

\sectionopening{In this subsection, we apply the period identity of Proposition~\ref{prop:common-period-adjoint} at a point of maximum norm.}

Fix the marked \(j\)-th descent pair, put \(W=W_j\), and
let \(V^\circ\) be the positive definite complementary
space of rank \(t-9m-1\). All integrals on the adelic
groups below use the original quotient measures.
Put \(\mathfrak m=(\pi_M^2)\).
For a class \(c\) in \(U(V^\circ)\) at this level take
its prescribed representative \(c_f\).
For a tuple \(\zeta=(\zeta_c)_c\) of Weyl vectors of the
negative diagram, write \(K^\circ_\zeta(g)\) for the
sum over \(c\) of the kernel of \((W,V^\circ)\) at
\((g,c_f)\). Its finite test is the indicator of the
marked inclusion of \(W\) modulo \(\mathfrak m\).
Its polynomial is the evaluation in the negative coordinates of
\(\overline{\zeta_c}\) for the original numbering of
\(W\). Its splitting characters are \(\upsilon^{m-j}\) and \(\upsilon^{m/2-j}\).
This pairing is conjugate-linear in \(\zeta\).

Write \(F_i\) for the twist-free
first-factor functions of Section~\ref{sec:gluing-three-exchanges}, with the choices specified
below, and \(P\) for the common period operator.
The marked seesaw identity gives
\[
 \langle\eta,P y\rangle=
 \sum_i C_i\int_{[U(W)]} y(g) F_i(g)
                        K^\circ_{\eta_i}(g)\,d\bar g,
 \qquad C_i=M^{l_1}c_{L_i}
                    |\bar J^1|c_{\mathrm{first}} .
\]
Each \(C_i\ne0\). Here \(c_{\mathrm{first}}\) is the
nonzero multiplier \(c''\) chosen
for the integral first-factor form, and the divided-lattice
Weil scalar \(c_{L_i}\) of Section~\ref{sec:v2-measured-gluing-adjoint} is nonzero.
The separate \(c'_\vartheta\) is the scalar whose
nonvanishing follows from the injectivity of \(P\) below.
Taking \(\eta\) supported in one choice yields
\[
  Py=0\quad\Longrightarrow\quad
   \int_{[U(W)]} y(g)F_i(g)K^\circ_\zeta(g)\,d\bar g=0
                   \quad\text{for every }i,\zeta .
 \tag{CP1}\label{eq:display-cp1}
\]
This uses the actual complementary tuples at level
\(\mathfrak m\).

\subsubsection{Real reproduction on the complementary block}\label{sec:peak-real-reproduction}

\sectionopening{In this subsection, we use the sharp-level inner product formula
of Section~\ref{sec:reproduction-real-measures} to express real convolution
against the complementary kernel as a sum over the original classes.
The peak argument in Section~\ref{sec:peak-period-injectivity} applies
the circle mean to this formula.}

Let \(M_{u^\circ}\) be the holomorphic quotient of
principal minors for the complementary kernel weight
\(u^\circ\) on \(W\). The parameter inequalities give
\(2r<\dim V^\circ\) and the required holomorphic gap
for \(M_{u^\circ}\in L^1\).
The complementary block reproducing formula says that
for each adelic \(x\), there are \(a_{c,b}(x)\) for which
\[
 \int_{U(W)(\mathbb R)} A(xh)M_{u^\circ}(h)\,dh
  =\sum_{c,b} a_{c,b}(x)
          \int_{[U(W)]} A(g) K^\circ_{\zeta(c,b)}(g)\,d\bar g .
 \tag{CP2}\label{eq:display-cp2}
\]
Here \(A\) can be any rapidly decreasing automorphic
function of level \(\mathfrak m\).
Let \(G_-\) be the Weyl Gram matrix of
Lemma~\ref{lem:marked-gluing-period-vanishing} and \(e_b\) the
coordinate vector of the \(b\)-th negative tableau. Put
\[
  \zeta(c,b)_{c'}=\mathbf1_{c'=c}\,\overline{G_-^{-1}e_b}.
\]
The class stabilizers at \(J(\pi_M^2)\) are trivial by
Lemma~\ref{lem:marked-source-freeness}, so this is a tuple on the
original level. Its polynomial has coefficient vector
\(G_-\overline{\zeta(c,b)_c}=e_b\). When \(j=m\), the diagram
is empty and the sole polynomial is \(1\). The definite
Fock translates of the highest-weight vector in the negative Weyl space
lie in this tableau span at each class. For completeness,
the reproducing formula follows by viewing the left
side and the finitely many right-side integrals as
linear functionals on the rapid space. Vanishing of
the latter implies vanishing of the highest-vector
theta lift, by the tableau span and the class
description at \(\mathfrak m\). The sharp-level
Siegel--Weil real convolution formula then gives
vanishing of the left side. Factor the left-side
functional through the finite evaluation map of the
right-side functionals. This gives \eqref{eq:display-cp2} with the
same inclusion, two characters, and measures. It uses the preceding sharp-level convolution before the finite-dimensional factorization.

For a good form \(y\) with \(Py=0\), each \(yF_i\) is
rapidly decreasing of level \(\mathfrak m\).
Equations~\eqref{eq:display-cp1} and~\eqref{eq:display-cp2}
then give, for any constants \(a_i\),
\[
 \int_{U(W)(\mathbb R)}
     y(xh)\Bigl(\sum_i a_iF_i(xh)\Bigr)
                   M_{u^\circ}(h)\,dh=0 .
 \tag{CP3}\label{eq:display-cp3}
\]
To verify the level used in \eqref{eq:display-cp2}, specialize the
class-sum identity of Section~\ref{sec:v2-measured-gluing-adjoint}
at the trivial twist. It writes \(F_i=(c'_1/c'')\Xi_{1,i}\) with
\(c''\ne0\). Each summand is a theta kernel in the variable \(g\)
with residue datum modulo \(\mathfrak m\).
At a place dividing \(\mathfrak m\), a source translation
\(k\equiv I\bmod\mathfrak m\) fixes that datum and its tame
determinant character is one. Away from the modulus, the integral
group fixes the vacuum and the character is unramified. Thus each
summand has level \(K(\mathfrak m)\). Its moderate growth and the
rapid decrease of \(y\), whose old level contains \(K(\mathfrak m)\),
give the assertion for \(yF_i\) and justify the finite sum.

\subsubsection{The finite first-factor choices}\label{sec:peak-finite-first-factor}

\sectionopening{In this subsection, we choose the finite test for the real reproduction of Section~\ref{sec:peak-real-reproduction}.}

Let \(S\) have signature \((2m,m)\),
\(\widetilde W=W\oplus E_-^j\oplus E_+^{3m-j}\),
and \(W^\flat=E_+^{6m+1}\) with their marked
lattices. The carrier \(\phi\) is the theta lift
of \(1\) from \(E_-^m\) to \(S\), with trivial
finite modulus, finite vacuum, splitting characters
\((\upsilon^m,1)\), and
\(\prod_\tau\det(y^-_\tau)^{2m}\) as Fock polynomial.
It is rapidly decreasing of full finite level and
holomorphic of weight \((0;3m)\) on \(S\).
It is nonzero. Indeed the real coefficient of
its Fock vector on the source compact group is a
nonzero constant, since the determinant factor and
its conjugate cancel on that group. The sharp
vacuum convolution formula at unit modulus would
give zero for its integral against \(1\) if the lift
vanished. This contradicts the positive Fock norm
times the compact source volume.

A choice \(i=(\Lambda,\sigma)\) consists of the
frequency matrix \(\Lambda\) modulo \(\mathfrak m\)
and a class of \(W^\flat\) at \(\mathfrak m\) with its
specified choice of short covectors \(\sigma\).
Define \(P_j\) on \((S,\widetilde W)\) as the product of the full negative
minor and the positive minors, with exponents read
from the positive diagram of the untwisted pair.
Let \(Q_\sigma\) be the paired-determinant polynomial
of the prescribed short covectors in the positive letters
of \((S,W^\flat)\).
Then \(F_i(g)\) is the integral on \([U(S)]\) of
\(\phi\) times the theta kernel of
\((S,\widetilde W\oplus W^\flat)\), at
\((g,1,c_{\sigma,f})\) in the second variable,
with polynomial \(P_jQ_\sigma\), test
\(\psi_\Lambda(B)=\psi_{\mathfrak m}(\operatorname{tr}(B\Lambda))\), and characters
\((\upsilon^m,\chi_{\widetilde W,j})\). Here
\[
 \chi_{\widetilde W,j}=\chi_0\upsilon^{\,m+e^{(1)}_j-j\Delta},
 \qquad e^{(1)}_j=j+\lfloor(t+k-1)/2\rfloor .
\]
Thus the second character has trivial tame part and weight
\(m+e^{(1)}_j-\kappa_{j,\tau}\) at \(\tau\).
On \(R=\mathcal O_E/\mathfrak m\) we use the additive character
\[
 \psi_{\mathfrak m}(x\bmod\mathfrak m)
 =\psi_f(j_{\rm W}\bar\alpha_{\rm W}\alpha_{\rm W}\,
                       e_{\mathfrak m}s_0^{-1}x),
 \qquad x\in\widehat{\mathcal O}_E ,
\]
where \(s_0\) generates \(\mathfrak m\) in the finite adeles and
\(e_{\mathfrak m}\) is the idempotent of its chosen split places
as in Section~\ref{sec:overlap-finite-character}.

Let \(\theta_{\Psi,P_j}\) be the \((S,\widetilde W)\)
kernel with any function \(\Psi\) modulo
\(\mathfrak m\) and the same two characters.
The analogous reproducing formula on
\((S,W^\flat)\) uses the weight
\(u_1=(-\Delta';6m+1)\), where
\(\Delta'=(\Delta-t-1)/2\), and
\(2\dim S<\dim W^\flat\). In each class the
paired-determinant tests in the short basis
span the relevant highest-vector translates.
Apply this reproduction to the rapidly decreasing
function
\[
       x\longmapsto \phi(x)\theta_{\Psi,P_j}(x,(g,1)).
\]
Indeed \(\phi\) has full finite level. On \(S\), a translation in
\(K(\mathfrak m)\) acts trivially on the residue argument of \(\Psi\)
at the marked places and preserves the vacuum elsewhere. The finite
determinant character is one on this subgroup. For each fixed \(g\)
the theta kernel has moderate growth in the \(S\)-variable, so its
product with \(\phi\) belongs to the same rapid space at
\(K(\mathfrak m)\).
The resulting kernels on \((S,W^\flat)\) use
the indicator \(\delta_{\mathrm{incl}}\) of the
marked inclusion modulo \(\mathfrak m\) and
polynomials \(Q_\sigma\).

The product of the two kernels is the kernel of the
orthogonal sum, with test
\(\Psi(B_1)\delta_{\mathrm{incl}}(B_2)\) and polynomial
\(P_jQ_\sigma\). Finite Fourier inversion writes
that product test as a linear combination of
the \(\psi_\Lambda\) on the
whole residue matrix space, with its original
primitive additive character. Therefore, for each
\(x_\phi\in U(S)(\mathbb A)\) and each \(\Psi\), the function
of \(g\)
\[
 \int_{U(S)(\mathbb R)}
 \phi(x_\phi h')\,\theta_{\Psi,P_j}(x_\phi h',(g,1))
                        M_{u_1}(h')\,dh'
 \tag{CP4}\label{eq:display-cp4}
\]
belongs to the span of the actual \(F_i\).
The reproduction coefficients depend on \(x_\phi\)
and the finite Fourier coefficients on \(\Psi\).
All quotient measures and class representatives are
as above.

The class test used in both reproductions can be checked
before taking any finite Fourier expansion. Write
\(K_T=K_T(\pi_M^2)\) and let \(c_f\) be the chosen
representative of a target class. Every adelic target
point \(a\) can be written
\[
 a=\gamma(1,c_f)(1,k)(h,1),\qquad
 k\in K_T,\quad h=(\gamma^{-1}a)_\infty,
\]
using the finite class equality
\(a_f=\gamma_f c_f k\). For a Fock vector \(v\) fix the
marked inclusion indicator and denote the value of its
lift at \((1,c_f)\) by \(L_c(v)\).

The lift at \(a\) is
\[
                  L_c\bigl(\omega_\infty(1,h)v\bigr).
\]
Indeed rational left invariance removes \(\gamma\).
Covariance puts the two right translations into the Weil
datum. The finite action of \(k\) fixes the datum because
\(k\) reduces to the identity modulo \(\pi_M^2\) and the
source character has trivial tame part. The real translation
therefore acts on the Fock vector alone.
In the complementary block, writing the translated
polynomial in the negative coordinates in the tableau basis uses the
same \(c_f\), and the tuple supported at \(c\) must take
the conjugated Weyl vector as in \eqref{eq:display-cp2}.

In the carrier reproduction the fixed matrix of short covectors
\(A_c\) is the transpose of the chosen rational short
basis of the lattice at this same \(c_f\). It is invertible
at every infinite embedding. Thus each covector functional
appearing in a translated highest minor is a linear
combination of the covectors of \(A_c\). Multilinearity of the
determinant expands it into the minors indexed by the
recorded covector lists. Multiplying the expansions in all
factors and at all infinite places yields precisely the
span of the polynomials \(Q_\sigma\) at that class. Hence
vanishing of all finite class tests kills the lift of the
highest vector at every \(a\) in either case.

\subsubsection{Approximation at a point of maximum norm}\label{sec:peak-kernel-approximation}

\sectionopening{In this subsection, we bound the error after applying the test of Section~\ref{sec:peak-finite-first-factor}.}

Put \(n_*=2ft^3\) and \(b\) equal to the marked
large weight scale.
Choose a peak \(x_\phi\) of the nonzero carrier \(\phi\).
Thus \(\sup|\phi|\le2|\phi(x_\phi)|\), and its
first minimum is at least \((5b\sqrt b)^{-1/2}\)
by the \hyperref[sec:marked-period-peak-minima]{bounds for the first minima}.
If \(\lambda_1(W,x)\ge(5b^{24})^{-1/2}\),
extending \(x\) by the identity on the adjoined definite
summands leaves the truncated first minimum unchanged
or increases it. The product of the two minima
is at least \(b^{-13}\), since
\(5b^{51/4}\le b^{13}\) at the marked large scale.

Let \(c_P(h',h)\) be the real Fock coefficient of
\(P_j\) on \((S,\widetilde W)\), with \(h\) embedded
by the identity on the adjoined summands. On this pair and
these points the sparse kernel estimate gives a
test \(\Psi_x\) modulo \(\mathfrak m\) with
\[
 \left|
   \theta_{\Psi_x,P_j}(x_\phi h',(xh,1))-c_P(h',h)
 \right|
 \le b^{-20n_*} |h'|^{6n_*}|h|^{6n_*}|c_P(1,1)|,
 \tag{CP5}\label{eq:display-cp5}
\]
where the absolute values of real points denote
the maximum of the operator norms. The estimate
can be reduced to one explicit finite average.

Use as \(\Psi_x\) the average of the additive
characters modulo \(\mathfrak m\), weighted by
the conjugates of their original kernel values at
\((x_\phi,(x,1))\). The product formula with the
Heisenberg translates expands its kernel by rational
differences. The zero difference gives \(c_P(h',h)\);
finite character orthogonality restricts all other
differences to the kernel of reduction on the marked
lattice. Multiplication by \(q_1/\pi_M^2\) clears
this difference lattice, because the finite Weil idele satisfies
\(q_1\alpha_{\rm W}\in\widehat{\mathcal O}_E\)
by Section~\ref{sec:period-finite-coordinates}.

Section~\ref{sec:peak-hom-lattice} gives separation
\(b^6\) in the real norm of the nonzero differences. The real Fock coefficient
bound for a homogeneous polynomial of degree
\(d_P\le b\sqrt b\), proved below, with \(q=2n_*\), contributes
\[
 \left(4(d_P+2q)\right)^q
  |h'|^{3q}|h|^{3q}|c_P(1,1)|\,\|v\|^{-2q}
\]
at a nonzero difference of real coordinate \(v\).
The sum of \(\|v\|^{-2q}\) is at most
\((5/b^6)^{2q}\). Indeed, pack balls of radius
\(b^6/2\) around the points in the annuli with
radii \(2^k b^6\) and \(2^{k+1}b^6\);
if the real dimension is \(2d<2q\), the number
in the \(k\)-th annulus is at most
\((5\cdot2^k)^{2d}\), and the geometric sum is
at most \(5^{2q}\). The inequality between the parameters
\(100(d_P+2q)b^{-12}\le b^{-10}\)
now gives \eqref{eq:display-cp5}. This derivation uses the finite Heisenberg overlap identity, which makes
the zero-difference term the Fock coefficient with
unit coefficient, and the real Fock decay bound.

Define one reference function
\[
 F_*(h)=\int_{U(S)(\mathbb R)}
       \phi(x_\phi h')c_P(h',h)M_{u_1}(h')\,dh'.
\]
It is bounded by the unitary Fock coefficient bound
and the integrability of \(M_{u_1}\).
\subsubsection{The nonzero reference coefficient}\label{sec:peak-reference-coefficient}

\sectionopening{In this subsection, we use the approximation of Section~\ref{sec:peak-kernel-approximation} to construct the comparison function.}

In the numbering of \(W_j\), put \(r_+=k+j-1\).
The negative covectors used in \(\widetilde W\) are indexed by
\(0\le a<m\): for \(a<j\) take the covector \(a\) of the adjoined negative space, and for \(a\ge j\) take covector \(k+a-1\) of \(W_j\).
The latter covectors lie in the negative block, since
\(k+a-1\ge r_+\), and their indices run through the original
negative covectors. The two disjoint pieces give \(m\) distinct covectors.
For each height \(0\le h<r_+\), take the \(2m\) positive covectors
indexed by \(0\le a<2m\): use covector \(h+a\) of \(W_j\) if
\(h+a<r_+\), and covector \(a\) of the adjoined positive space otherwise.
The positive space has dimension \(3m-j\ge2m\). These covectors are distinct,
and both choices have positive sign.

Let \(Y^-_\tau\) be the matrix on the selected negative covectors
and all \(m\) negative columns of \(S\), and let \(Y_{\tau,h}\)
be the matrix on the height-\(h\) positive covectors and all \(2m\)
positive columns. Write \(n^\pm_\tau(h)\) for the number of columns of height \(h\)
in the positive and negative diagrams, respectively. Put
\[
 \begin{aligned}
  \nu_\tau&=\sum_{h<r_+}n^+_\tau(h),\\
  \mu_\tau&=\nu_\tau+\Delta',\\
  d_1&=r+9m+1,\\
  c_\tau&=\mu_\tau+d_1+m.
 \end{aligned}
\]
This is precisely the polynomial
\[
 P_j=\prod_\tau\det(Y^-_\tau)^{c_\tau}
       \prod_{h<r_+}\det(Y_{\tau,h})^{n^+_\tau(h)} .
\]
Each determinant has independent variables in all its positions
and is nonzero. The polynomial ring is a domain, so their product
is nonzero even when different minors share some variables.
Every variable in the product pairs identical signs on the target and source coordinates.
It thus has positive oscillator sign, and every contraction
involving two opposite oscillator signs kills \(P_j\).

The degree at \(\tau\) is \(mc_\tau+2m\nu_\tau\).
The determinant count on the original positive diagram satisfies
\[
 \mu_\tau+e^{(1)}_j
              =\kappa_{j,\tau}.
\]
Indeed the number of columns at height \(h\) is a successive
difference of the shifted entries \(\lambda_{h-1}+\max(h,1)\),
with \(\lambda_i\) numbered from zero at \(\tau\) as in
Section~\ref{sec:real-marked-filling}.
The initial and final shifted parameters are \(k/2\) and
\(k+j-1+\Delta/2-\kappa_{j,\tau}\), respectively.
The sum telescopes, with the extra \(\Delta'\) counted at full
positive height. The admissible bound
\(d_1+m\le e^{(1)}_j\) now gives
\(c_\tau\le\kappa_{j,\tau}\le2b\).
In particular \(2c_\tau\le5b\).
Since \(\nu_\tau\le c_\tau\), the total degree is at most
\(10fmb\le b\sqrt b\) on the chosen scale.
The second character on the padded pair has weight
\(e_\tau=m+e^{(1)}_j-\kappa_{j,\tau}
=m-\mu_\tau\), and the first has weight \(m\).

Here is the matrix coefficient calculation at one place.
For \(u\in U(2m,m)\), write \(A=\det u_{++}\),
\(D_-=\det u_{--}\), and \(\delta=\det u\).
Both block minors are nonzero. The complex-linear substitution
for the inverse source action on the full sign columns of each
minor is multiplication on those columns by the corresponding
block of \(u\) in transposed variable notation. Thus the product
of the substitution scalars at \(u\) is
\(A^{\nu_\tau}D_-^{c_\tau}\).
The scalar entering the coefficient is the conjugate inverse
of this expression at \(u^{-1}\), namely
\(A^{-\nu_\tau}D_-^{-c_\tau}\), because
\(u^{-1}=J u^*J\).

The vacuum factor is the inverse of the minor of the Hom action
on the negative oscillator variables. Each positive target space
uses the negative source columns of \(u^{-1}\), and each negative
target space uses the positive source columns. By complementary
minors on \(u^{-1}\), that minor is
\[
             (A/\delta)^{r+2m}(D_-/\delta)^m .
\]
These are the two diagonal factors of the normalized Fock
coefficient. To see that no contraction term remains, use the
creation, complex-linear, and annihilation factorization of the
Fock Gaussian kernel. The annihilation factor contracts opposite
oscillator signs, and hence acts as the identity on the indicated
polynomial. Its adjoint creation factor disappears in the pairing
with that polynomial for the same reason. The normalized
complex-linear factor is the substitution above, with vacuum
value the indicated inverse minor. Finally the splitting character
on the source multiplies by \(\delta^{-e_\tau}\).

It follows that the local multiplier of \(c_P(1,1)\) is
\[
   \delta^{r+3m-e_\tau}
           A^{-r-2m-\nu_\tau}D_-^{-m-c_\tau}.
\]
For a weight constant on the two blocks one has
\(m_{(a;b)}(u)=\delta^b A^{a-b}\).
The complementary identity \(A=\delta\overline{D_-}\) and
\(|\delta|=1\) therefore give, on multiplying over all places,
\[
\begin{gathered}
  c_P(u,1)=c_P(1,1)M_{u_2}(u)\overline{M_{u_3}(u)},\\
  u_2=(\Delta';\mu_\tau+r+2m),\quad
  u_3=(0;\mu_\tau+r+11m+1).
\end{gathered}
\]
At the identity \(c_P(1,1)=\|v_{P_j}\|^2>0\) by injectivity
of polynomial realization and positivity of the Fock inner product.
Unitarity gives \(|c_P(u,h)|\le c_P(1,1)\) on both real groups.

The carrier weight and the two factors satisfy
\((0;3m)+u_1+u_2=u_3\), with
\(u_1=(-\Delta';6m+1)\).
The weights \(u_1,u_2,u_3\) are dominant within blocks.
Since \(\Delta/2\ge300n_*+t\) and
\(\Delta'=\Delta/2-(t+1)/2\), the cross-block gaps of
\(u_1,u_3\) are at least \(300n_*\).
Also \(|u_{3,i}|\le c_\tau+m\le2c_\tau\le5b\).
The minor-quotient moment bound thus applies with
\((u,u')=(u_3,u_1)\) on \(S\) in the original product Haar.
In particular \(J_3=\int |M_{u_3}|^2\) is finite and positive.
Apply the holomorphic reproducing formula to the product
\(h\mapsto\phi(x_\phi h)M_{u_1}(h)M_{u_2}(h)\), of weight \(u_3\).
Its pairing with \(\overline{M_{u_3}}\) is integrable by the
unitary bound on \(c_P\), the carrier peak bound, and the moment
bound. Since \(M_{u_i}(1)=1\), it gives
\[
          F_*(1)=J_3\,\phi(x_\phi)\,c_P(1,1)\ne0 .
\]
Here \(x_\phi\) is the one carrier peak chosen before the
later source space point and its finite test. This proves nonvanishing
for the same reference function that appears in the uniform
approximation.

The weight comparison gives
\(\int |M_{u_1}(h')||h'|^{6n_*}\,dh'\le b^{n_*}J_3\).
Apply \eqref{eq:display-cp4} with \(\Psi_x\), \eqref{eq:display-cp5}, and the carrier peak bound.

\begin{lemma}[Uniform approximation at a carrier peak]
\label{lem:carrier-uniform-approximation}
For each adelic \(x\) with \(\lambda_1(W,x)\ge(5b^{24})^{-1/2}\),
there are coefficients \(a_i(x)\), independent of \(h\), such that
\[
 \left|\sum_i a_i(x)F_i(xh)-F_*(h)\right|
    \le 2 b^{-19n_*}|F_*(1)|\,|h|^{6n_*}
                   \quad(h\in U(W)_\infty).
 \tag{CP6}\label{eq:display-cp6}
\]
The reference function \(F_*\) is fixed and \(F_*(1)\ne0\). The test
and the coefficients may depend on \(x\).
\end{lemma}

\subsubsection{Coefficients and weights of the approximants}\label{sec:peak-coefficients-weights}

\sectionopening{In this subsection, we check the weight and source of the approximants in Lemma~\ref{lem:carrier-uniform-approximation}.}

In the carrier reproduction the kernel on \((S,W^\flat)\)
has characters \((\upsilon^m,1)\), while that on
\((S,\widetilde W)\) has \((\upsilon^m,\chi_{\widetilde W,j})\).
The product is the kernel on the target sum with
\((\upsilon^m,\chi_{\widetilde W,j})\). In fact the first
character acts separately on each target determinant, and
the two factors on the common source determinant multiply.
Let \(a_r(x_\phi)\) be the coefficients of flat reproduction
at the fixed carrier point, with \(r\) running over the
original class and short-covector choices. These coefficients
work for all rapidly decreasing functions of the given level. With \(R\)
the marked residue ring, let
\[
 f_\Psi(\Lambda)
   = \frac{1}{\#\operatorname{Mat}_{d_1\times3m}(R)}
       \sum_{B\in\operatorname{Mat}_{d_1\times3m}(R)}
          \Psi(B_1)\,\delta_{\mathrm{incl}}(B_2)
               \overline{\psi_\Lambda(B)} .
\]
Fourier inversion and the product identity give coefficients \(a_r(x_\phi)f_\Psi(\Lambda)\) of
\(F_{(\Lambda,r)}\) in \eqref{eq:display-cp4}. These coefficients serve every
evaluation \(g\), hence the entire real translate \(gh\)
once \(\Psi=\Psi_x\) has been chosen for the approximation.

The untwisted class-sum identity
\(F_i=(c'_1/c'')\Xi_{1,i}\), with the fixed \(c''\ne0\)
of Section~\ref{sec:marked-first-factor-bounds}, reads each
\(F_i\) as a finite combination of \((W_j,V'')\) kernels in the original
order, with polynomial in the positive coordinates of the
diagram with column counts \(n^+_\tau(h)\). The target is positive
definite of rank \(d_1\) and its splitting weight on the
source is \(e^{(1)}_j-\kappa_{j,\tau}
=-\mu_\tau\). The highest-weight polynomial in the positive coordinates gives
the holomorphic weight with entries
\[
    \mu_\tau-\sum_{h>n(a)}
                     n^+_\tau(h)
              \quad\text{on positive }a,
    \qquad
    \mu_\tau+d_1\quad\text{on negative }a .
\]
Here the positive entries come from the staircase minors
and the negative entries from the vacuum and splitting
weights. The definite-group translates of this highest
polynomial span the Weyl space in the positive coordinates, so the same
weight applies to every coefficient in that class sum. Put \(d_-=t-9m-1\). The complementary weight at
\(\tau\) has entries
\[
 \begin{cases}
 j-m/2,&\text{on positive }a,\\
 j-m/2+d_-+
 \displaystyle\sum_{n(a)<h<d_-}
                  n^-_\tau(h),&\text{on negative }a.
 \end{cases}
\]

The full staircase shift is \(\kappa_{j,\tau}-(r+t)/2\).
Indeed, if \(e_j\) is the first-factor character exponent, then
\[
 e_j=(r+t)/2+j-m/2,\qquad \mu_\tau=\kappa_{j,\tau}-e_j .
\]
The rank terms add because \(d_1+d_-=r+t\), and the positive
columns of height at least \(d_1\) and the negative columns
of height at least \(d_-\) have count zero. Thus the displayed
weights add to \(u\) on the actual covector. Thus each function
\(h\mapsto F_i(xh)\), and hence the sum
\(K_x(h)=\sum_i a_i(x)F_i(xh)\) in \eqref{eq:display-cp6}, is holomorphic
of weight \(u-u^\circ\) in the order of
Lemma~\ref{lem:circle-mean-peak-estimate}.

\subsubsection{Injectivity of the common period}\label{sec:peak-period-injectivity}

\sectionopening{In this subsection, we combine Lemmas~\ref{lem:circle-mean-peak-estimate} and~\ref{lem:carrier-uniform-approximation} to prove injectivity.}

Suppose \(0\ne y\in\ker P\). Since \(\bar y\) is bounded, there is
a point \(z\) with \(0<\|y\|_\infty/2\le |\bar y(z)|\).
Every such peak satisfies the minimum bound in \eqref{eq:display-cp6}. This is the
holomorphic peak bound at level \(M\sqrt{-d}\),
with the marked conjugate weight and positive gap.
Both that weight and the complementary kernel weight
have the dominance and gap required in the
circle-of-peaks estimate. Their difference is the
weight of each \(F_i(x\,\cdot)\). Thus \eqref{eq:display-cp3} and
\eqref{eq:display-cp6} apply at every peak on the original space.
Lemma~\ref{lem:circle-mean-peak-estimate} gives
\[
  |F_*(1)|
    \le (4b^{n_*}+1)\,2 b^{-19n_*}|F_*(1)|
    < |F_*(1)| ,
\]
since \(b^{n_*}>10\).
This contradiction proves \(P\) injective. The
separation uses the actual first-factor products on
the fixed descent pair. The sharp-level convolution
and the finite Heisenberg overlap are the earlier
analytic hypotheses for the two reproducing formulas and the sparse
kernel step, respectively. In particular the
reverse-grid comparison concerns a different
spanning argument and is unnecessary here.

\subsection{Bounds for the first minima at the maxima}
\label{sec:marked-period-peak-minima}

\sectionopening{In this subsection, we bound the minimum of each
moved lattice at points satisfying the half-supremum bound in
Section~\ref{sec:peak-period-injectivity}. This separates the nonzero
Hom-lattice terms of Section~\ref{sec:peak-kernel-approximation}
using the original level and Hermitian form.}

Let \(V\) have the chosen adelic basis, with Hermitian
matrix \(J=\operatorname{diag}(\epsilon_i)\) at infinity,
and order the positive coordinates before the negative
ones. Use the Euclidean norm
\(\|v\|^2=\sum_\tau\sum_i |v_{\tau,i}|^2\) in the
archimedean coordinates of a rational lattice vector.
The first minimum \(\lambda_1(V,g)\) is cut off at \(1\).
Suppose that \(F\) is a bounded automorphic function,
adelically holomorphic of weight \(u_\tau\) in the
following sense: at each adelic translate it extends
along \(h B\), with \(h\in U(J)\), \(B\) upper triangular,
and with value \(\prod_i B_{ii}^{u_{\tau,i}}\) times
the value at \(h\).
Assume
\[
 |u_{\tau,i}|\le A,\quad A\ge2,\qquad
 u_{\tau,i}+1\le u_{\tau,k}
                    \quad(\epsilon_i=1,\ \epsilon_k=-1).
\]
Let \(p=-\bar p\) be an algebraic integer with
\(0<\operatorname{Im}\tau(p)\le A'\) at each chosen
infinite place, \(A'\ge1\), and assume \(F\) is invariant
under the principal level \(K(p)\).
If \(C=\sup |F|>0\) and \(|F(g)|\ge C/2\), then
\[
                   \lambda_1(V,g)\ge (AA')^{-1/2}.
 \tag{PM1}\label{eq:display-pm1}
\]

Suppose instead that an original nonzero rational
lattice vector \(v\) in the basis moved by \(g\) has
length \(<(AA')^{-1/2}\). Its Hermitian square is
integral, because the adelic coordinates at every
finite place are integral and the finite
Hermitian matrices are integral. Its absolute value
at every archimedean embedding is at most \(\|v\|^2<1\).
The integral norm therefore forces the square to
vanish.

In the moved coordinates \(v_\tau\) at any
real place are nonzero and isotropic. The transvection
\[
       t=I-pvv^*J
\]
in the moved adelic basis is unitary. Its conjugate
back to the original basis is the rational
transvection defined by the same rational vector
and the rational Hermitian form of \(V\). Its finite
component is in \(K(p)\), since the moved coordinates
of \(v\) are integral at every finite place.
Writing \(t=(t_\infty,t_f)\), rational left
invariance and right \(K(p)\)-invariance give
\[
       F(g(t_\infty h,1))
        =F\bigl((gtg^{-1})\,g(h,1)(1,t_f^{-1})\bigr)
        =F(g(h,1)).
 \tag{PM2}\label{eq:display-pm2}
\]
This last equality relates the transvection to the
original automorphic function at \(g\).

Here is the triangular factorization and bound for the
complexified transvection. At a distinguished place \(\tau\)
write \(\tau(p)=i a_\tau\), \(a_\tau>0\), and put
\(\eta_\tau=a_\tau\|v_\tau\|^2>0\).
Then \(A\sum_\tau \eta_\tau\le1\), so
\(\eta_\tau\le1/2\). For \(z\) in the upper half-plane
set
\[
  X_\tau(z)=I-d_\tau(z)v_\tau v_\tau^* J,\qquad
  d_\tau(z)=i a_\tau(z-i),\qquad h_z=\operatorname{Im}z .
\]
The isotropy gives
\(X_\tau^*JX_\tau=J-2\operatorname{Re}(d_\tau)
                          Jv_\tau v_\tau^*J\).
For an initial segment of the ordered coordinates
of length \(j\), the determinant of its Gram block,
divided by the determinant of the corresponding
block of \(J\), is
\[
 p_j=1-2\operatorname{Re}(d_\tau)
                         \sum_{i\le j}\epsilon_i|v_{\tau,i}|^2 .
\]
The partial sums in this expression increase to
\(\|v_\tau\|^2/2\) on the positive block and then return
to \(0\).

The \(p_j\) are positive. They start and end at
\(1\), with value \(p_*=1+\eta_\tau(h_z-1)\) at the end
of the positive block. Thus Hermitian elimination
without pivoting gives \(X_\tau=h_\tau B_\tau\)
with \(h_\tau^*Jh_\tau=J\) and \(B_\tau\) upper
triangular. Indeed the successive elimination pivots
have values \(\epsilon_i p_i/p_{i-1}\), and
normalizing their absolute values gives
\(|B_{\tau,ii}|=(p_i/p_{i-1})^{1/2}\).

Write \(L_i=\log(p_i/p_{i-1})\) and
\(q_\tau=1+\eta_\tau h_z\). If \(h_z\ge1\), the
\(L_i\) are nonnegative on the positive block and
nonpositive on the negative block. Their total is
zero and their positive-block sum is \(\log p_*\).
The weight gap gives
\(\sum_i u_{\tau,i}L_i\le-\log p_*\).
Moreover \(p_*=q_\tau-\eta_\tau\ge(1-\eta_\tau)q_\tau\)
and \(-\log(1-\eta_\tau)\le2\eta_\tau\).
If \(0<h_z<1\), the signs of the \(L_i\) reverse,
so
\[
  \tfrac12\sum_i u_{\tau,i}L_i
  \le -A\log p_*
  \le 2A\eta_\tau(1-h_z)
  \le 2A\eta_\tau-\tfrac12\log q_\tau .
\]
The last inequality follows from
\(\log q_\tau\le\eta_\tau h_z\).
Both cases imply
\[
       \left|\prod_i B_{\tau,ii}^{u_{\tau,i}}\right|
          \le \frac{\exp(2A\eta_\tau)}
                         {\sqrt{1+\eta_\tau\operatorname{Im}z}} .
 \tag{PM3}\label{eq:display-pm3}
\]

These factorizations give one holomorphic function along the
whole upper half-plane. Indeed two factorizations \(hB=h'B'\)
differ by an element of \(U(J)\) in the triangular subgroup.
Such an element is diagonal unitary, since it preserves the
successive nondegenerate coordinate spaces and their orthogonal
complements. The weight rule identifies the two values
\(F(g(h,1))\chi_u(B)=F(g(h',1))\chi_u(B')\).
Locally at \(hB\), right translation by \(B^{-1}\) transports
the holomorphic germ at \(h\), multiplied by \(\chi_u(B)\).
These germs thus give the holomorphic composition
\(f(z)\) along \(z\mapsto(X_\tau(z))_\tau\).
Equation \eqref{eq:display-pm3} and \(A\sum_\tau\eta_\tau\le1\)
give \(\sup |f|\le C e^2\), and the same bound with
the denominators in \eqref{eq:display-pm3} gives
\(f(z)\to0\) uniformly as \(\operatorname{Im}z\to\infty\).
The identity \(X(z+1)=t_\infty X(z)\) follows because
\((v_\tau v_\tau^*J)^2=0\). The triangular
character and \eqref{eq:display-pm2} give \(f(z+1)=f(z)\).
In the variable \(q=e^{2\pi i z}\), the function is
holomorphic on \(0<|q|<1\), extends by
zero at the origin, and is bounded by \(C e^2\).
Schwarz's lemma at \(z=i\) gives
\(|F(g)|=|f(i)|\le C e^{2-2\pi}<C/2\), contradicting
the peak condition. This proves \eqref{eq:display-pm1} in the moved
lattice and the original level.

\subsection{The auxiliary automorphic form at a maximum}
\label{sec:marked-period-carrier-peak}

\sectionopening{In this subsection, we apply the first two exchanges of
Section~\ref{sec:gluing-three-exchanges} at the point where the
leading carrier term is attained. The formula identifies that term
with the original real coefficient and expresses the other terms as a
lattice sum.}

Put \(S=I_{2m}\perp I_m^-\), and write \(K_0=U(S)(\widehat{\mathcal O}_F)\)
for the stabilizer of the stated standard finite lattice.
For the carrier identity, take the same tame character \(c\) of weight zero
as in the first two exchanges, with nonempty support \(\mathfrak m\)
and residue character \(\chi\). The class sum \eqref{eq:gluing-weighted-carrier} expresses
\(\phi=F^\circ\)
as a finite linear combination, with coefficients independent of \(x\), of
\[
         \Theta^{S,I_{3m}}_{\upsilon^m,c}
                 [\chi\circ\det,1](x,h_a)
\]
at the original class representatives \(h_a\).

The inverse stabilizer
orders are part of these coefficients. For \(k\in K_0\), the integral
Weil action on the finite datum is
\[
               c(\det k)^{-1}\chi(\det \bar k)=1 ,
\]
where \(\bar k\) denotes residue reduction. Thus every summand and
\(\phi\) itself are right \(K_0\)-invariant. In particular they have
every principal level contained in \(K_0\).
The determinant character extended by zero on nonunits is supported on
invertible residue matrices.

At a place in \(\mathfrak m\) the lifted
finite datum therefore has support on matrices with an integral left
inverse. Applying Section~\ref{sec:four-unitary-constant-terms}
with \(H=\operatorname{ht}_S(x)\) and
\(\rho=\operatorname{ht}_{I_{3m}}(h_a)\) gives, for each \(D\ge0\),
a bound on \(H^D\) times this summand by a fixed Fock moment
times a fixed power of \(\rho\).
These constants are finite for the polynomial \(1\) and the finitely
many \(h_a\). Hence \(\phi\) is rapidly decreasing.

Continuity and
rational left invariance follow from the theta sum.
At infinity the Fock polynomial \(1\) is killed by the holomorphic
lowering operators. Its diagonal weight on \(S\), with weight-zero
second splitting character and positive definite rank \(3m\) on the
other side, is \(0\) on the positive block and \(3m\) on the negative
block. For the order numbering the positive block by \(-1,-2,\ldots\)
and the negative block by \(0,1,\ldots\), the Fock holomorphic
continuation in the triangular variable gives precisely the continuation
of weight \((0;3m)\). The theta sum has this continuation for every
adelic left translate, by local uniform convergence of the
Schwartz theta series. Every summand uses the same order and
weight, so \(\phi\) has these as well.

To prove nonvanishing use the original presentation of \(\phi\) as
the lift of \(1\) from \(I_m^-\) to \(S\), with characters
\((\upsilon^m,1)\). The finite datum is the integral vacuum at every
place. For the sharp convolution formula take the unit modulus,
empty prescribed support, and full integral source level. The finite
sharp condition at the empty support is vacuous, the vacuum fixes
the integral level, its mass there is positive, and the second
character is trivial. In the sharp inner-product formula the finite factor is now the
vacuum series on all finite places. Its neighbour count applies at
each conjugation orbit, so the same absolute convergence and
injectivity argument applies. The rank inequality is \(3m>2m\), and the constant source
is rapidly decreasing since \(I_m^-\) is definite at infinity and
its adelic quotient is compact.

Let \(v\) be the original Fock vector of
\(P=\prod_\tau\det(Y^-_\tau)^{2m}\). This polynomial is nonzero.
For \(u=(u_\tau)\) on the compact negative-definite source,
put \(\delta_\tau=\det u_\tau\). The \(2m\) positive target
coordinates give the vacuum factor \(\delta_\tau^{2m}\)
from the negative Hom block. On the negative target coordinates
the Fock substitution is right multiplication by
\((u_\tau^{-1})^{\mathsf T}\), so that
\(\det(Y_\tau^-)^{2m}\) acquires \(\delta_\tau^{-2m}\).
The source splitting character is trivial and the target is
evaluated at the identity. Consequently
\[
 \omega(u,1)v=v,\qquad
 k(u)=\langle v,\omega(u,1)v\rangle=\|v\|^2 .
\]
If the carrier vanished, the sharp formula and the injectivity of its
finite vacuum series would give
\[
       0=(k*1)(1)=\|v\|^2\operatorname{vol}(U(I_m^-)(F_\infty))>0 .
\]
The Haar measure is that of the original real convolution. This proves
nonvanishing on the same adelic realization as in the carrier identity.
In particular \(\phi\) is the single nonzero full-level holomorphic
form to which the peak minimum is applied, common to the later source space and
class tests.

Apply this first to the carrier \(\phi\) of signature
\((2m,m)\). Its nonzero rapid full-level form is
holomorphic of weight \((0;3m)\). Full level
contains \(K(\sqrt{-d})\); the given CM embeddings
read \(\sqrt{-d}\) with positive imaginary part
\(\sqrt d\). The admissible scale gives \(3m\le5b\)
and \(d\le b\). Therefore \(A=5b\), \(A'=\sqrt b\)
give, at every carrier peak \(x_\phi\),
\[
                \lambda_1(S,x_\phi)\ge(5b\sqrt b)^{-1/2}.
 \tag{PM4}\label{eq:display-pm4}
\]

For a nonzero good form \(y\) on \(W_j\), use
\(F=\bar y\) on the original \(W_j\). Its good
type is cuspidal and the form is rapidly decreasing.
The good form is fixed by \(K(\pi_M)\). Both
\(K(M\sqrt{-d})\) and \(K(\pi_M^2)\) lie in this group, since
\(M\sqrt{-d}=\pi_M(\bar\pi_M\sqrt{-d})\). The first inclusion
gives the transvection level for \(\bar y\), and the second gives the
level used for the product \(yF_i\) in \eqref{eq:display-cp3}.
Conjugating values preserves level invariance. Both uses keep the
automorphic form and the lattice on \(W_j\) at their original level.

\hyperref[sec:marked-adjoint-good-holomorphic]{The adjoint calculation} gives
this holomorphic weight on the original good space. Its
proof uses only the good single-lift Gram operator and
the marked adjoint. The opposite-sign gap is at least
\(300n_*\) by the last negative column count, with the
definite case having no opposite signs.

Now \(p=M\sqrt{-d}\) is purely imaginary in the
required sense and
\[
       0<\operatorname{Im}\tau(p)=M\sqrt d
                       \le b^{22}\sqrt b\le b^{23}
\]
by the original level-prime interval and \(d\le b\).
Thus \eqref{eq:display-pm1} with \(A=5b,\ A'=b^{23}\) gives
\[
        \lambda_1(W_j,g)\ge(5b^{24})^{-1/2}
                         \quad\text{at every peak of }\bar y.
 \tag{PM5}\label{eq:display-pm5}
\]
The product of \eqref{eq:display-pm4} with \eqref{eq:display-pm5}, after adjoining the fixed definite summands to \(W_j\), is at least
\((5b^{51/4})^{-1}\ge b^{-13}\) at the chosen scale.
Each definite summand at the identity has first minimum at least \(1\),
so the orthogonal sum has the same truncated first minimum as \(W_j\).
For \(z_s=z(r_s,1)\) the finite lattice is the one at \(z\), and
each archimedean coordinate \(v_\tau\) becomes \(r_s^{-1}v_\tau\)
of the same Euclidean norm. Hence \(\lambda_1(W_j,z_s)=\lambda_1(W_j,z)\)
throughout the circle of Lemma~\ref{lem:circle-mean-peak-estimate}.

\subsection{Finite overlaps and Gaussian decay}
\label{sec:peak-hom-lattice}

\sectionopening{In this subsection, the error in Section~\ref{sec:common-period-injectivity} is
summed over nonzero maps between two moved lattices. A first-minimum
estimate for this Hom lattice gives a summable Gaussian bound in the
original normalizations.}

The comparison of the first minimum on the Hom space
with the two first minima uses the original self-dual
Hermitian lattices. Let \(L\) be the source lattice in
its Euclidean real coordinates, of dimension
\(D_{\mathbb R}=2f\operatorname{rk}S\). Take \(N_c=dq_1\), so that \(E\subseteq\mathbb Q(\zeta_{N_c})\)
and \(N_c=O_d(x^{11}\log x)\) by Section~\ref{sec:odd-cocycle-budget}.
Then \(N_c\) belongs to the different of \(E\). Indeed it belongs to the different
of the cyclotomic field by differentiating \(X^{N_c}-1\)
at a primitive root and using the cyclotomic factor.

Transitivity of the different and contraction give the
claim for \(E\). The Euclidean dual of \(L\) is
\(2J_\infty\mathfrak D_E^{-1}L\). The trace of the
Hermitian pairing is twice the real Euclidean pairing
with the sign matrix \(J_\infty\), and the finite
Hermitian lattice is self-dual. Consequently the
Euclidean dual of \(2L/N_c\) is contained in
\(J_\infty L\), so its nonzero vectors have length at
least the cut-off first minimum \(\lambda_S\).

Banaszczyk's transference theorem \cite[Theorem~2.2, p.~632]{BanaszczykTransference}
gives covering radius
at most \(D_{\mathbb R}/(2\lambda_S)\), hence at most
\(D_{\mathbb R}^2/\lambda_S\), for \(2L/N_c\).
The vectors of a lattice with covering radius at most
\(R>0\) and length at most \(3R\) span its real space.
Otherwise a vector of length \(2R\) in their orthogonal
complement is farther than \(R\) from all those vectors,
and a longer lattice vector is also farther than \(R\).

Thus the source lattice contains an \(E\)-basis with
each norm at most \(6N_c(f\operatorname{rk}S)^2/\lambda_S\).
A nonzero integral Hom vector sends at least one of these
basis vectors to a nonzero vector of the target lattice.
If \(\lambda_T\) is the target minimum, the operator
norm bound by the Euclidean coordinate norm, even with
the weaker factor \(t^2\), gives
\[
 \lambda_{\operatorname{Hom}(S,T)}
      \ge \frac{\lambda_S\lambda_T}{6N_c(ft)^2t^2}.
\]
Let \(X_S,X_T\) be the adelic basis matrices of
Section~\ref{sec:reproduction-doubling}. At the fixed points \(g,h\),
a rational map \(Z\colon S\to T\) has adelic coordinate
\[
 z(Z)=(X_T h)^{-1}Z(X_S g).
\]
Write \(z=z(Z)\). For a surviving difference,
\(\alpha_{\rm W}^{-1}z_f=\pi_M^2v_f\), with \(v_f\) integral.
The rational map \(w=(q_1/\pi_M^2)Z\) belongs to the moved Hom
lattice since \(z(w)_f=(q_1\alpha_{\rm W})v_f\) is integral by
Section~\ref{sec:period-finite-coordinates}. Write
\(\|w\|^2=\sum_{\tau\in\Phi}\sum_{i,k}|z(w)_{\tau,ik}|^2\).
Since \(\pi_M\bar\pi_M=M\), one has \(|\tau(\pi_M^2)|=M\) for every \(\tau\).
In the chosen
CM type, \(j_{\rm W}=-1/\sqrt{-d}\) from
Section~\ref{sec:period-finite-coordinates} gives the real Fock scale
\((2\pi/\sqrt d)^{1/2}\). Therefore
\[
 \|z_{\mathbb R}\|
 =\left(\frac{2\pi}{\sqrt d}\right)^{1/2}\frac{M}{q_1}\|w\|
 \ge
 \left(\frac{2\pi}{\sqrt d}\right)^{1/2}
 \frac{M\lambda_S\lambda_T}{6q_1N_c(ft)^2t^2}
 \ge b^6 .
\]
The last inequality uses \(M\ge b^{20}\),
\(\lambda_S\lambda_T\ge b^{-13}\), fixed \(d\), and polynomial growth
of \(q_1,N_c,f,t\) in \(x\).

\subsection{The normalized overlap on the adelic Hom space}
\label{sec:marked-normalized-sparse-overlap}

\sectionopening{In this subsection, we calculate the overlap of two adelic tests as a product of a
residue-ring factor and a polarized real Fock factor. This supplies
the coefficient estimates used to compare the leading term and the
error in Section~\ref{sec:common-period-injectivity}.}

Use the original pair \(S,T\), with
\(T=\widetilde W\) for the sparse test, the modulus
\(\mathfrak m=(\pi_M^2)\), and the Weil parameter
\((\psi_f,j_{\rm W},\alpha)\), where \(\alpha=\alpha_{\rm W}\) is the
finite idele of Section~\ref{sec:period-finite-coordinates}.
Put \(R=\mathcal O_E/\mathfrak m\).
Let \(D=\operatorname{rk}_E\operatorname{Hom}_E(S,T)\).
An adelic displacement \(z\) is read at the finite places
as \(a(z)=\alpha^{-1}z_f\) and at infinity as
\(z_{\mathbb R}=(\sqrt{2\pi\,\operatorname{Im}
  \tau(j_{\rm W})}\,z_\tau)_\tau\).
Let \(\mathcal R(z)\) be the Heisenberg operator and
\(v_{\rm vac}\) the finite unit vacuum.

\subsubsection{The probability mean and Fourier inversion}
\label{sec:overlap-fourier-inversion}

\sectionopening{In this subsection, we express the overlap by Fourier inversion in the normalization used to bound the error in Section~\ref{sec:overlap-sparse-error}.}

In the rational symplectic displacement space choose a
rational Schr\"odinger polarization \(X\oplus X^\vee\)
over \(F_0\). Give \(X(\mathbb A)\) the Haar measure for which
\(X(F_0)\) has covolume one, and give \(X^\vee(\mathbb A)\) its
Fourier-dual measure for the fixed additive character. The annihilator
of \(X(F_0)\) is \(X^\vee(F_0)\), so Poisson summation gives covolume
one on the dual quotient as well. The theta functional in this realization
is rational summation, up to a unit scalar.

Indeed rational modulation invariance of a functional
forces its support to be on \(X(F_0)\), by adelic
self-duality. Locally at a support point, multiplication
by the modulation factors removes derivatives of point
masses in the real variables: the differentials of their
characters span the real cotangent space. Rational
translation invariance then gives the same multiplier
at every rational point. Thus it is proportional to rational
summation. The unit normalization follows from the mean
calculation below, since the original theta functional is
normalized to have mean square one on the unit vacuum.

For a Schwartz vector \(f\), the value at \((u,v)\) of its
theta translate in these coordinates is, up to that scalar,
\[
 \theta(\mathcal R(u,v)f)
  =\sum_{\xi\in X(F_0)}
                 f(\xi+u)\psi\bigl(v(\xi+u/2)\bigr).
\]
Multiply by the conjugate of the same expression for \(f'\).
The two half-shift factors cancel. Integration over
\(v\in X^\vee(\mathbb A)/X^\vee(F_0)\) kills each term
whose two rational indices differ. Integration over
\(u\in X(\mathbb A)/X(F_0)\) then unfolds the common
rational index. Consequently, with \(dz\) the probability
Haar on the displacement quotient,
\[
 \int \theta(\mathcal R(z)f)
                 \overline{\theta(\mathcal R(z)f')}\,dz
          =\int_{X(\mathbb A)}f(u)\overline{f'(u)}\,du
          =\langle f',f\rangle .
\]
The Schwartz series and its derivatives converge uniformly
on compact sets in this calculation. In particular the
norm-one vacuum gives one for the mean square and fixes
the modulus of the theta scalar.

Let \(A_{f,f'}(z)\) denote the integrand. Rational
Heisenberg invariance and cancellation of the common unit
phase make it periodic. For a rational displacement
\(\gamma\), use the convention
\(\mathcal R(z)\mathcal R(\gamma)=
  \beta(z,\gamma)^2\mathcal R(\gamma)\mathcal R(z)\).
Applying the last mean identity to
\((\mathcal R(\gamma)f,f')\), rational invariance gives
\[
 \int \beta(z,\gamma)^2 A_{f,f'}(z)\,dz
                     =\langle f',\mathcal R(\gamma)f\rangle .
\]
The inverse characters \(\beta(z,\gamma)^{-2}\) are the
dual of the quotient.

The series of these Fourier
coefficients is absolutely convergent. To see this choose
an open finite additive compact group fixing both \(f,f'\)
under its Heisenberg displacements. The product is invariant
under that group because the remaining commutator factors
have modulus one and cancel. The quotient by this group
is a real torus, by additive approximation. The product
descends to a smooth function there, and integration by
parts bounds its Fourier coefficients by every inverse
power of the frequency norm. Fourier inversion at zero
therefore yields
\[
 \theta(f)\overline{\theta(f')}
        =\sum_{\gamma\ {\rm rational}}
                        \langle f',\mathcal R(\gamma)f\rangle .
\]
In particular the zero-frequency coefficient is
\(\langle f',f\rangle\) with its original scale.

\subsubsection{The finite character and its translate}
\label{sec:overlap-finite-character}

\sectionopening{In this subsection, we compute the finite component of the transform in Section~\ref{sec:overlap-fourier-inversion}.}

Write \(s_0\) for the finite generator of \(\mathfrak m\)
in this paragraph and \(e_{\mathfrak m}\) for the idempotent
of its chosen split places. Define
\(\psi_0(x)=\psi_f(j_{\rm W}\bar\alpha\alpha x)\).
The marked primitive character on \(R\) is the reduction
of \(\psi_0(e_{\mathfrak m}s_0^{-1}x)\).
For a residue frequency matrix \(t\), let
\(\widetilde t\) be an integral lift of its transpose,
indexed by the Hom coordinates. Its normalized coordinate
is
\[
 y_t=\overline{e_{\mathfrak m}s_0^{-1}\widetilde t},
\]
and its actual adelic displacement is \(Y_t=(0,\alpha y_t)\).
The finite part of the datum of
\(\psi_t(X)=\psi_{\mathfrak m}(\operatorname{tr}(Xt))\)
is \(\mathcal R(Y_t)v_{\rm vac}\). In fact the projection
onto the integral Fourier box fixes \(v_{\rm vac}\).
The translation above has support on the conjugate member
of each chosen split pair, so in the selected
Schr\"odinger box it is multiplication by the indicated
character. The dot product with \(\widetilde t\) is the
trace of \(Xt\). This also shows independence from the
integral lift of \(t\).

For an arbitrary adelic displacement \(z\), move
\(\mathcal R(Y_t)\) across the inner product. Its
commutator with \(\mathcal R(z_f)\) contributes
\(\beta(z_f,Y_t)^2\), with
\[
 \beta(z_f,Y_t)^2
   =\psi_f\!\left(j_{\rm W}\sum_\nu \bar\alpha\,
                  e_{\mathfrak m}s_0^{-1}\widetilde t_\nu z_{f,\nu}
           \right).
\]
When \(a(z)\) is integral this is
\(\psi_t(a(z)\bmod\mathfrak m)\), by
\(\bar\alpha z_f=\bar\alpha\alpha a(z)\).
The other finite factor is the marked vacuum coefficient
\[
 \mathbf1_{a(z)\in\widehat{\mathcal O}_E^{\,D}}\,
  \psi_f\!\left(\frac{c_{\rm tr}j_{\rm W}}2
              \sum_\nu\overline{z_{f,\nu}}z_{f,\nu}\right),
         \qquad c_{\rm tr}=(1-j_{\rm W}^{-1})/2 .
\]
For real Fock vectors \(v,w\) the real factor is
\(\langle v,\mathcal R_\infty(z_{\mathbb R})w\rangle\).
Finite character orthogonality is for the perfect trace
pairing of the two rectangular matrix spaces over \(R\).
The probability average over all \(t\) therefore restricts
the product of these factors to
\(a(z)\in\widehat{\mathcal O}_E^{\,D}\) and
\(a(z)\equiv0\bmod\mathfrak m\).
At \(z=0\), the finite factor, all commutators, and the
normalized average of the constant function are one.

\subsubsection{The sparse test and its error}
\label{sec:overlap-sparse-error}

\sectionopening{In this subsection, we apply Section~\ref{sec:overlap-finite-character} to the marked test used in the comparison.}

Fix the original two adelic points \(g,h\) and let
\(p\) be the induced isometry of \(\operatorname{Hom}_E(S,T)\)
over the adeles, given by \(X\mapsto hXg^{-1}\).
Let \(v\) be the Fock vector for the polynomial \(P\).
Write \(K_t(g,h)\) for its kernel with finite test
\(\psi_t\). Use the single finite test
\[
 \Psi(X)=\frac{1}{|M_{\operatorname{rk}S,\operatorname{rk}T}(R)|}
               \sum_t\overline{K_t(g,h)}\psi_t(X).
\]
At \(g(u,1),h(u',1)\) with real \(u,u'\), put
\(w=\omega_\infty^{a,b}(u,u')v\), including the determinant
weights of the original characters \(a,b\).
Linearity in the finite test writes its kernel as the same
average of the product of the theta value at \(w\) with the
conjugate theta value at \(v\), both moved by \(p\).

The starting pair contributes the same unit scalar to both
theta values and cancels in the product. Move \(\omega(p)\)
through the Heisenberg coefficient by unitarity and covariance.
For a rational map \(Z\), the displacement is therefore
\(p^{-1}(X_T^{-1}ZX_S)=z(Z)\) as in
Section~\ref{sec:peak-hom-lattice}. Both its finite reduction and its
scaled real coordinate are evaluated at the fixed pair \((g,h)\).
The real translations \(u,u'\) enter through \(w\). The Fourier identity just
proved applies for each \(t\). The resulting average is thus
a sum over precisely the rational differences that satisfy the
displayed finite support and congruence, with unit-modulus
finite phases. Its zero difference equals
\(\langle v,\omega_\infty^{a,b}(u,u')v\rangle\).
This is the original Fock matrix coefficient with mass one.

For the nonzero differences let \(N\) be the number of complex
Fock variables. The polynomial used here is \(P=P_j\), a
product of minors homogeneous of degree \(d\le b\sqrt b\), as
computed in Section~\ref{sec:peak-reference-coefficient}.
The coherent expression of the normalized real Weil operator
is
\[
       \omega_\infty(\sigma)v=
            \Delta_\infty(\sigma)\int v(x)
                    \mathcal R_\infty(\sigma x)v_{\rm vac,\infty}\,dx .
\]
The measure is the original coherent model measure and the
multiplier is the product of the conjugate determinants of
the negative-sign blocks of \(\sigma\), so
\(|\Delta_\infty(\sigma)|\le\|\sigma\|^N\).

In the vacuum pairing, Heisenberg covariance bounds the
displaced coefficient by
\[
       \|\sigma\|^N\int|v(x)|\,|v(\sigma x+z_{\mathbb R})|\,dx .
\]
The determinant-character factors are units.
If \(q>N\), put \(A_0=d+N\) and \(c^2=1+q/A_0\).
For \(G(x)=|c^dv(x/c)|^2\), homogeneity gives
\[
 \int G\le e^q\|v\|^2,\qquad
 |v(x)|=G(x)^{1/2}
                   e^{-q\|x\|^2/(2(A_0+q))}.
\]
The first inequality uses the dilation Jacobian \(c^{2N}\).
The signed unitary matrix preserves real volume and
\(\|\sigma\|\ge1\). The inequality
\[
 \|x\|^2+\|\sigma x+z_{\mathbb R}\|^2
                       \ge \|z_{\mathbb R}\|^2/(2\|\sigma\|^2)
\]
follows from the triangle inequality and the two-square bound.

Apply \(2ab\le a^2+b^2\) to the two square roots of \(G\).
For \(z_{\mathbb R}\ne0\), the remaining Gaussian is at most
\(e^{-q t_z}\), where
\[
 t_z=\frac{\|z_{\mathbb R}\|^2}{4(A_0+q)\|\sigma\|^2}.
\]
Since \(e^{-q t_z}\le e^{-q}t_z^{-q}\) and \(\sigma\) preserves
volume, integration cancels the factor \(e^q\). This gives
\[
  \|\sigma\|^{N+2q}(4(d+N+q))^q
                    \|v\|^2\|z_{\mathbb R}\|^{-2q}.
\]
On Hom, \(\sigma(X)=u'Xu^{-1}\) and
\(\|\sigma\|\le |u'|\,|u|\), since the operator norm of a
signed unitary matrix equals that of its inverse.

On the marked reduction kernel the original multiplier
\(q_1/\pi_M^2\) sends every surviving difference into the
Hom lattice. When the two given first minima have product
at least \(b^{-13}\), the Hom-lattice calculation gives
separation \(\mathcal D=b^6\) for their Fock coordinates,
including distance at least \(\mathcal D\) from zero.
Packing balls of radius \(\mathcal D/2\) bounds the count
in the annulus of radii \(2^i\mathcal D\) and
\(2^{i+1}\mathcal D\) by \((5\cdot 2^i)^{2N}\).
Summing the geometric series and using \(q\ge N+1\) gives
\[
        \sum_{z_{\mathbb R}\ne0}\|z_{\mathbb R}\|^{-2q}
                     \le (5/\mathcal D)^{2q}.
\]
Here \(S\) and \(\widetilde W\) have ranks \(3m\) and \(r+3m\).
Thus \(N=f(3m)(r+3m)\le ft^2<q=2n_*\), since both ranks
are at most \(t=5r\). The error in the sparse test is at most
\[
 (|u|\,|u'|)^{6n_*}\|v\|^2
                   \left(\frac{100(d+2q)}{b^{12}}\right)^q
 \le b^{-20n_*}(|u|\,|u'|)^{6n_*}\|v\|^2.
\]
Indeed \(100(d+2q)\le b^2\) for all sufficiently large
\(x\) at fixed discriminant and \(\epsilon\): one has
\(100b^{3/2}\le b^2/2\) once \(b\ge 200^2\), and
\(400n_*\le b^2/2\) eventually by polynomial growth in \(x\)
and \(\log b=x^\epsilon+O(1)\).
The same finite test works for every \(u,u'\). In particular, at
\(u=u'=1\), writing
\(\mathcal T=\operatorname{Mat}_{\operatorname{rk}S\times\operatorname{rk}T}(R)\),
its defining average satisfies
\[
 \frac1{|\mathcal T|}\sum_{t\in\mathcal T}|K_t(g,h)|^2
           \ge (1-b^{-20n_*})\|v\|^2 .
\]
This is positive for the prescribed nonzero Fock vector.
The error estimate uses \(\|v\|^2=c_P(1,1)\) at every real translate.

\section{Compression, separation, and reduction at cusps}
\label{sec:comparison-compression-separation}

\sectionopening{In this section, we compress the comparison operator of
Section~\ref{sec:comparison-operator-first-lifts} and establish separation
on the initial unitary group. The cusp estimates justify the decay needed
for the deeper periods of Section~\ref{sec:deeper-periods}.}

\subsection{Compression of the comparison operator}
\label{sec:original-compression-bounds}

\sectionopening{In this subsection, we restrict the comparison of
Section~\ref{sec:original-comparison-tests} to the image of the
injective lift and project with respect to the Petersson form. We
bound the determinant of this operator using the original norm on each
factor.}

Fix one original descent pair and write \(u_\eta=u_{j,\eta}\)
for the injective marked lift on the good source \(W\) of
dimension \(D\). Write \(Z_\eta=\operatorname{im}u_\eta\)
and let \(\Pi_\eta\) be the Petersson projection onto
\(Z_\eta\). Write \(W_{j,b,c}\) for the simultaneous subspace
of the good source of Hecke system \(b\) and old finite type \(c\).
For the rank-\(r\) arrow, the residue equivariance and decomposition of
Section~\ref{sec:critical-hecke-systems} give
\[
 Z_\eta=\sum_{b,c}u_\eta(W_{j,b,c}).
\]
Each summand is in the corresponding upper type at the original
level. These are the generators of the space \(Z\) in
Proposition~\ref{prop:clearing-on-original-tests}.
Use the original gluing operator \(G_\eta\),
its original tuple space, and the operator
\(U_\eta=n_Ah_-^2G_\eta G_\eta^*\) of
Section~\ref{sec:original-comparison-tests}. Put
\[
 \Delta_\eta=\det(\Pi_\eta U_\eta|_{Z_\eta}),\qquad
 Z_j^{\rm single}(\eta)=\det(u_\eta^*u_\eta).
\]

\subsubsection{The period and the Hecke factor}\label{sec:compression-period-hecke}

\sectionopening{In this subsection, we use Proposition~\ref{prop:common-period-adjoint} in the compressed pairing.}

\begin{lemma}[Determinant of the compressed comparison]\label{lem:marked-compression-determinant}
Set \(\rho_\eta=H_j(\eta)/H_j(1)\) for the allowed twists. If \(D>0\),
then \(\rho_\eta>0\) and there is a fixed positive definite operator
\(U^\circ\) on the source such that
\[
 u_\eta^*U_\eta u_\eta=\rho_\eta U^\circ,\qquad
 Z_j^{\rm single}(\eta)\Delta_\eta=\det(U^\circ)\rho_\eta^D,\qquad
 \frac{Z_j^{\rm single}(1)}{Z_j^{\rm single}(\eta)}=\frac{\Delta_\eta}{\Delta_1}\rho_\eta^{-D}.
\]
If \(D=0\), all the determinants and ratios of determinants are \(1\).
\end{lemma}

\begin{proof}

For \(D>0\), let \(P\) be the injective common-period map and
\(c'_\eta\ne0\) the scalar in
\(c'_\eta G_\eta^*u_\eta=P\).
The three exchanges of Section~\ref{sec:gluing-three-exchanges} give
\[
 |c'_\eta|^2=C_{\rm ex}/H_j(\eta),
\]
where \(C_{\rm ex}\ne0\) is independent of \(\eta\), and
\(H_j\) is the marked product of Hecke values including
the local conductor factors. In particular
\[
 \rho_\eta=\frac{H_j(\eta)}{H_j(1)}
     =\frac{|c'_1|^2}{|c'_\eta|^2}>0,\qquad
 u_\eta^*U_\eta u_\eta=\rho_\eta U^\circ,\qquad
 U^\circ=\frac{n_Ah_-^2}{|c'_1|^2}P^*P>0 .
\]
Indeed the pairing of the middle operator against
\(y',y\in W\) is \(n_A h_-^2\langle G_\eta^*u_\eta y',
G_\eta^*u_\eta y\rangle\); using the two scalar factors
gives the formula. Since \(u_\eta^*(1-\Pi_\eta)=0\),
\[
 u_\eta^*U_\eta u_\eta
    =(u_\eta^*u_\eta)
        \bigl(u_\eta^{-1}\Pi_\eta U_\eta u_\eta\bigr).
\]
Taking determinants yields
\[
 Z_j^{\rm single}(\eta)\Delta_\eta=\det(U^\circ)\rho_\eta^D,\qquad
 \frac{Z_j^{\rm single}(1)}{Z_j^{\rm single}(\eta)}
       =\frac{\Delta_\eta}{\Delta_1}\rho_\eta^{-D}.
\]
For the covectors \(f_a\) of
\eqref{eq:original-comparison-test-covector}, transported to the tuple
space as in Section~\ref{sec:original-comparison-fock}, and \(z=u_\eta y\),
\[
 \sum_a |\langle\Pi_\eta G_\eta f_a,z\rangle|^2
   =h_-^2\|G_\eta^* z\|^2
   =h_-^2|c'_\eta|^{-2}\|Py\|^2.
\]
Thus the projected vectors \(\Pi_\eta G_\eta f_a\) span \(Z_\eta\),
and positivity gives all the nonzero determinants used above.
In dimension zero the determinant is the empty product.
\end{proof}

\subsubsection{The projection at complex embeddings}\label{sec:compression-complex-projection}

\sectionopening{In this subsection, we bound the conjugate projection for the operator of Section~\ref{sec:compression-period-hecke}.}

Let \(B\) be the class sum with the original rational weights
and Weyl Gram matrices on the ambient class coordinates, with conjugation \(c\) in the first
variable. For \(\sigma\in\operatorname{Aut}(\mathbb C)\) put
\[
 B_\sigma(v,w)=\sigma^{-1} B(\sigma v,\sigma w),\qquad
 \|v\|_\sigma^2=\sigma B_\sigma(v,v)=B(\sigma v,\sigma v)\ge0 ,
\]
where \(\sigma\) acts on the form values coordinatewise. The first
variable of \(B_\sigma\) uses \(\sigma^{-1}c\sigma\).
For \(\gamma\in U(I_n)(E^+)\), each \(\sigma\tau(\gamma)\) is
unitary: complex conjugation on the CM field commutes with every
embedding into \(\mathbb C\). The rational Weyl matrix formula
therefore makes the transport by \(\gamma\) an isometry for
\(\|\cdot\|_\sigma\). Let \(J\) be the original target level and
\(K\subseteq J\) a common compact open subgroup fixing the
two test forms. On the finite adelic quotient
\(U(I_n)(E^+)\backslash U(I_n)(\mathbf A_{E^+,f})\), let \(b(x)\) be their
pointwise Weyl Gram pairing, with first-slot involution \(\sigma^{-1}c\sigma\). It is locally constant and left invariant
by the rational isometry just proved. With the original level normalization,
\[
 \frac{1}{\operatorname{vol}(J)}\int b(x)\,dx
 =\frac{\operatorname{vol}(K)}{\operatorname{vol}(J)}
      \sum_{[x]_K}\frac{b(x)}{|\operatorname{Aut}_K(x)|}.
\]
For forms of the original level character \(\chi\), the pairing is
\(J\)-invariant since \(\overline{\sigma\chi(j)}\,\sigma\chi(j)=1\).
For a \(J\)-class represented by \(x\), put
\(\Gamma_x=x^{-1}U(I_n)(E^+)x\cap J\). Its refinements are the
\(\Gamma_x\)-orbits on \(J/K\), with stabilizers \((\Gamma_x)_y\). Thus
\[
 \frac{1}{[J:K]}\sum_{y\in\Gamma_x\backslash J/K}
             \frac{1}{|(\Gamma_x)_y|}=\frac{1}{|\Gamma_x|}.
\]
This recovers the original class weight after refinement.
Right invariance of the quotient measure gives inverse translation
as the adjoint in this pairing, also after \(\sigma\).

The original finite group acts by right translations and
finite-order character factors, so its action is unitary
at each embedding. The central idempotent \(e_0\) is
self-adjoint there: conjugation of coefficients gives a
central idempotent in the same finite group algebra and its
operator acts as \(0\) or \(1\) on each irreducible unitary
summand. Choose a rational prime \(p\equiv1\bmod{dq_1}\) away from the
finite support, using \cite[Corollary~4.12(c)]{MV}. Since
\(E\subseteq\mathbb Q(\zeta_{dq_1})\), every place \(w\mid p\) of \(E\)
lies over a split place of \(E/E^+\), and both \(w,\bar w\) are off the
level. At one such \(w\) use the reciprocal operator of Section~\ref{sec:top-coefficient-clearing},
\[
 A_w=K_w(X_w),\qquad K_w(Y)=\sum_{i=0}^n
       (-Y)^i q_w^{\binom{i}{2}}T_{w,i},\qquad
 X_w=(\nu_wq_w^{t'-1})^{-1},\quad t'=n-r'.
\]
Here \(r'\) is the source rank. On a spherical system \(x\),
\(K_w(Y)|_x=Y^nH_{x,w}(Y^{-1})\). On each good lift the factor
\(\prod_{a=0}^{t'-1}(1-\nu_wq_w^aY)\) of
Section~\ref{sec:normalized-trace-multiplicities} vanishes at \(X_w\).

With compact mass one the adjoint of each spherical double-coset sum
is the sum for the inverse double coset. In the split coordinate
at \(\bar w\), inverse transpose takes this coset to that for the same
elementary Hecke operator. Thus the \(B_\sigma\)-adjoint of \(A_w\) is
\(K_{\bar w}((\sigma^{-1}c\sigma)(X_w))\).
Both operators lie in the spherical algebra on the original
invariants. It is commutative since transpose reverses convolution
and fixes each \(\mathrm{GL}_n(\mathcal O_w)\)-double coset by elementary
divisors. Normality gives
\(\ker A_w^*=\ker A_w\), so
\(\operatorname{im}A_w\perp_\sigma\ker A_w\).

In particular \(Z_1\subseteq\operatorname{im}e_0\cap\ker A_w\). For
\[
 F_w=Z_1^\perp\cap\operatorname{im}e_0\cap\ker A_w
\]
the orthogonals in the original metric satisfy
\(F_w^\perp=Z_1+\ker e_0+\operatorname{im}A_w\).
The last two summands are orthogonal to \(Z_1\) for every
conjugate pairing. Therefore, for \(v\in F_w^\perp\),
its \(Z_1\)-component is the original \(\Pi_1v\), and
\[
                      \|\Pi_1v\|_\sigma\le\|v\|_\sigma.
\]
Equation~\eqref{eq:block-period-compression-orthogonality} with
\(\vartheta=1\) gives \(U_1z\in F_w^\perp\) for \(z\in Z_1\).

\subsubsection{The norm at the trivial twist}\label{sec:compression-trivial-norm}

\sectionopening{In this subsection, we combine the projection bound of Section~\ref{sec:compression-complex-projection} with the original gluing sum.}

Write \(A_{\rm glue}=fmbB^2\), \(N_{\rm glue}\) for the number of marked
gluing choices times the number of second-factor classes,
and \(l_1\) for the denominator exponent of the splitting. The original gluing sum has the factor \(M^{l_1}\).
For each of the \(N_{\rm glue}\) coordinates, it has at most \(e^b\)
first-factor classes. Each point-form evaluation is a sum
of at most \(n_A\) terms with unitary rational transports and
root-of-unity level factors. Let \(T\) be the Cartan map from the
tensor product of the two block Weyl spaces in
Section~\ref{sec:marked-comparison-lattice}. The operator \(T^*T\)
commutes with \(\prod_{\tau\mid\infty}(\mathrm U(d_+)\times
\mathrm U(d_-))\) by block equivariance at each place. The inverse
transpose on the second block and the determinant character preserve
the Hermitian forms. The Weyl tensor is irreducible for this product group.
In the prescribed orders, reversed on the second block,
the tensor of the normalized highest vectors
maps to the combined highest vector, also of Weyl norm one.
Schur's lemma gives \(T^*T=1\). The coordinate matrices of \(T\)
are integral, so at every embedding
\[
 \|\sigma T(y\otimes v)\|^2
       =\|\sigma y\|^2\,\|\sigma v\|^2 .
\]

At the trivial twist the first-factor level \(J_\Lambda\), both
principal levels in the choice of a tuple coordinate, and the target
level contain \(K(\pi_M^2)\) in their respective ranks
(Section~\ref{sec:marked-comparison-lattice}). Since
\(\pi_M\bar\pi_M=M\), they contain \(K(M^2)\).
For any of these levels \(J\) of rank \(n\le r+t\), the lattice count
in the proof of Lemma~\ref{lem:terminal-class-count} gives
\[
  h(J)\le h(K_{\rm int})[K_{\rm int}:K(M^2)]
       \le h(K_{\rm int})(M^2)^{[E:\mathbb Q]n^2},
  \qquad \log h(J)=O(x^{52})<b .
\]
Using \(\|\phi''_{1,i}(h)\|_\sigma^2\le e^{A_{\rm glue}}\) from
Section~\ref{sec:marked-first-factor-bounds}, we obtain
\[
 \|G_1\zeta\|_\sigma^2
     \le M^{2l_1}e^b(N_{\rm glue} e^b n_A)^2 e^{A_{\rm glue}}\|\zeta\|_\sigma^2 .
\]
The coefficient bound here uses the unweighted direct sum
over the second-factor classes, which are free at their
original principal level.
There are at most \(e^b\) choices in each of the two
principal-level class sets defining \(N_{\rm glue}\). The residue
matrix has \(3m d_+\) entries, since \(\dim_E S=3m\) and
\(\dim_E V''=d_+\). Its residue ring has order at most \(M^{4f}\).
At each of the \(f\) embeddings the index specifies
\(\Delta'=(\Delta-t-1)/2\) ordered tuples of \(2m\) covectors
from the chosen basis of \(W^\flat\), whose rank is \(6m+1\).
Consequently
\[
 N_{\rm glue}\le e^{2b}M^{4f d_+(3m)}(6m+1)^{2mf\Delta'} .
\]

The column estimate for the
denominator exponent is
\[
 l_1\le 3fm(b+a/x_1+\Delta+m\Delta)+ft^2\Delta .
\]
Here \(B=\log b\), \(\log M\le22B\), \(a/x_1\le b\), and
\(\log n_A\le f(rt)^2\log M\). Since \(f,r,t,m,\Delta\) are
polynomially bounded in \(x\), for a fixed exponent \(C\) we have
\[
 2l_1\log M+3b+2\log(N_{\rm glue}n_A)
 \le 264fmbB+7b+O(x^CB)=o(A_{\rm glue}).
\] The same
bounds give \(n_Ah_-^2\le e^{A_{\rm glue}}\), since the minus diagram
has at most \(ft^2\Delta\) boxes and its hook factor is
bounded by \(L_-^{3L_-}\) for \(L_-\ge2\) bounding that count.

For precision about adjunction, use the full spaces of class
values with their rational block Gram matrices. The tuple
space of \(G_1\) is the full tuple-coordinate space, since
its stabilizers are trivial. The image of \(G_1\) lies in
the original target, and its ambient adjoint restricts
there to the marked adjoint. With \(C_S,C_T\)
the rational Gram matrices, the adjoint matrix is
\(C_S^{-1}c(G_1)^{\mathsf t}C_T\). Therefore
\(\sigma(G_1^*)\) is the ordinary Gram adjoint of
\((c\sigma c)(G_1)\) in the ambient coordinates. On
conjugated class values, the adjoint norm bound follows
from the uniform bound for \(G_1\) just proved on its full
tuple domain. Thus
\[
     \|U_1z\|_\sigma\le n_Ah_-^2e^{2A_{\rm glue}}\|z\|_\sigma
                         \le e^{3A_{\rm glue}}\|z\|_\sigma .
\]
An eigenvector of \(\Pi_1U_1|_{Z_1}\) with eigenvalue
\(\lambda\) now gives \(|\sigma\lambda|\le e^{3A_{\rm glue}}\).
Multiplying over the eigenvalues with algebraic multiplicity
gives \(\log|\sigma\Delta_1|\le3DA_{\rm glue}\).

\smallskip
\phantomsection\label{sec:simultaneous-original-clearing}
\indent\textit{One operator on the full good lift space.}
Choose a basis \(v_1,\ldots,v_s\) from the lift generators
of \(Z\). For each \(i\), construct the first-order operator
\(D_i\) by using the type and original system of \(v_i\).
Every generator \(v_j\) has its own fixed type parameter. Its
projection to the type of \(v_i\) is either zero, if the
types differ, or \(v_j\) itself. In the latter case the
spherical system remains the same after inclusion in the
raised level used for \(D_i\). Thus
\(D_iv_j=d_{ij}v_j\), with the bound \eqref{eq:display-rb1} on \(v_\ell(d_{jj})\).
By Proposition~\ref{prop:clearing-on-original-tests},
\(D_i\pi_Z y\) is integral at the chosen embedding for every original
integral test \(y\) satisfying \(y\perp F_w\) at every split
place \(w\) off the level and its conjugate.

Write \(\iota\) for that embedding and, for each \(j\), select
\(a_j\ne0\) from the numbers \(\iota(d_{ij})\) of maximum
absolute value. Reduce the integral ratios
\(\iota(d_{ij})/a_j\) in the residue field of
\(\overline{\mathbf Q}_\ell\). Each resulting linear form
\(\sum_i X_i\overline{\iota(d_{ij})/a_j}\) is nonzero.
All these ratios lie in one finite extension of \(\mathbb Q_\ell\).
For \(s>0\), enlarge it unramified so its residue field has order \(q>s\).
In \(s\) variables the \(s\) kernels contain at most
\(s q^{s-1}<q^s\) points. For a tuple in their complement let
\(b_i=0\) at a zero coordinate and take the Teichm\"uller lift
at each nonzero coordinate. Since \(b_i^{q-1}=1\) in the latter case,
all \(b_i\) belong to \(\iota(\overline{\mathbb Q})\) and are integral at \(\ell\). The operator
\(D_Z=\sum_i\iota^{-1}(b_i)D_i\) maps the projections
of the same integral tests to integral forms. On \(v_j\) its
eigenvalue has absolute value \(|a_j|_\ell\), at least
\(|\iota(d_{jj})|_\ell\). In the same basis every original
off-level Hecke polynomial is diagonal, so \(D_Z\) preserves
all its eigenspaces. The determinant bound follows by
multiplying the eigenvalue bounds. If \(Z=0\), use the
identity on the zero space, with determinant one.

\subsubsection{Compression on the original local lattice}\label{sec:compression-local-lattice}

\sectionopening{In this subsection, we apply the integral clearing of Proposition~\ref{prop:clearing-on-original-tests} to the local determinant.}

Fix \(\kappa\mid\ell\), normalize \(v_\kappa(\ell)=1\),
and take the selected twist \(\eta\) with auxiliary modulus of norm
prime to \(\ell\). Use the clearing operator \(\Lambda=D_Z\) just constructed
on \(Z=Z_\eta\). The selected-twist bounds in
Section~\ref{sec:common-critical-twist}
give \(v_\kappa(\det\Lambda)\le Dr C_\ell\).
It takes projections of the integral tests in
\(\bigcap_w F_w^\perp\) to integral vectors.
The marked \(U_\eta\) preserves integrality at \(\kappa\).
For this same twist let \(\Theta\) denote the full single lift and
\(e_W,e_V\) the good idempotents on its source and target.
The identity \(e_V\Theta=\Theta e_W\) of
Section~\ref{sec:marked-comparison-period-vanishing} gives
\[
 \operatorname{im}e_V\cap Z_\eta^\perp
       =\operatorname{im}e_V\cap\ker\Theta^* .
\]
Indeed, for \(h=e_Vh\), pairing \(h\) with \(\Theta y\) amounts
to pairing it with \(\Theta(e_Wy)\). Intersecting with \(\ker K_w(X_w)\)
gives exactly \(F_w\) used by the clearing operator. Equation
\eqref{eq:block-period-compression-orthogonality} gives
\(U_\eta Z_\eta\subseteq\bigcap_w F_w^\perp\).
The first Gram argument of \(U_\eta\) uses the integral gluing
vectors at \(\bar\kappa\) on the fixed twist \(\eta\);
Proposition~\ref{prop:clearing-on-original-tests} is applied at \(\kappa\).
Consequently \(\Lambda\Pi_\eta U_\eta|_{Z_\eta}\)
preserves integral vectors in \(Z_\eta\).

Every nonzero eigenvector of this composite can be scaled
to an integral vector with a unit coordinate. Indeed choose
one representative of each original finite class integral
above \(\ell\), by weak approximation in the rational
unitary group. In these bases the gauge is the maximum
of the norms of the finitely many Weyl coordinates.
Rational covariance, the integral level action and its
unit level character give the same gauge test on every
representative.

Divide by a coordinate of largest norm.
The eigenvalue then has nonnegative valuation, because the
composite preserves integrality and the normalized vector
has a unit coordinate. Taking the product of the
eigenvalues gives
\[
 v_\kappa(\Delta_\eta)\ge-v_\kappa(\det\Lambda)
            \ge-Dr C_\ell,\qquad
 \log|\Delta_\eta|_\kappa\le Dr C_\ell\log\ell .
\]
In particular the finite logarithmic allowance is
\(\beta_{j,\ell}=C_\ell\log\ell\), or the larger
\(B_\ell\log\ell\) used for the paired rank-one test.
Since \(B_\ell=C_\ell+v_\ell(h_1)\) and \(h_1\) is an integer,
in either case \(\beta_{j,\ell}\le B_\ell\log\ell=J_\ell\).
Thus \eqref{eq:display-rt3} applies also to
\(\sum_{\ell\in U}\beta_{j,\ell}\) for every finite \(U\).
These bounds only use the clearing operator on the same
selected twist. The fixed multiplier for the ratio
\(\Delta_\eta/\Delta_1\) is \(\Delta_1\), which does not depend on \(\eta\) and serves as one
height multiplier at every coefficient embedding.

\subsection{Separation on the initial unitary group}
\label{sec:marked-deep-separation}

\sectionopening{In this subsection, we show that the inclusion at the initial deep level separates the
chosen automorphic coefficients. The reproducing coefficient of
Section~\ref{sec:real-reproducing-coefficient} gives the local test,
with the scale selected in Section~\ref{sec:marked-deep-cusp}.}

Write \(V=Y_0\), \(Z=V\perp\langle1\rangle\), and
\(\iota(h)=h\oplus1\) in the original rational basis. In particular,
\(\iota^{-1}(K_Z(a))=K_V(a)\) at each principal modulus \(a\).
The marked grid numbers the first \(r\) entries of \(Z\) exactly
as for \(V\). Its last entry has index \(r\) and sign
\((-1)^{r+1-k}=(-1)^m=+1\). Thus the real group inclusion is
the block inclusion of this rational orthogonal sum. Set
\(a_0=\pi_M^{b_0}\), \(b_0=\lfloor b\rfloor\), and denote the
original principal source level by \(J_M=K_V(\pi_M)\).
Let \(W\) be its source forms of the prescribed type, and
\(W_Z\) the forms of the initial true grid type at \(K_Z(a_0)\).
We will construct one \(\omega\in U(Z)(F_\infty)\) such that
\[
 y\in W,\quad
 \int_{[U(V)]}\overline{y(h)}\,\psi(\iota(h)(\omega,1))\,dh=0
 \quad(\psi\in W_Z)
 \quad\Longrightarrow\quad y=0 .
 \tag{DS0}\label{eq:deep-separation-condition}
\]
Here \(F\) is the maximal real field of \(E\). The Haar measures
are those in the marked spaces.

\indent{\it Weights and the archimedean scale.}
At the infinite place \(v\) indexed by \(\tau\), put
\[
 w_v=\kappa_\tau+\Delta/2,\qquad \Delta=2r^8,
\]
with the integer weight \(\kappa_\tau\) of Section~\ref{sec:notation-fields}.
Let \(l,l_Z\) denote the numbered doubled grid parameters of
\(V,Z\). The actual form types of \(W,W_Z\) use \(l,-l_Z\),
respectively.
In ranks \(r+z\), \(z=0,1\), the numbered doubled entries of the
grid are \(2\lambda_i+z\). On \(0\le i<k-1\),
\(\lambda_i=k/2-1-i\); on the tail \(i=k-1+j\),
\(\lambda_i=-w_v-(j+1/2)\Delta\).
Both initial blocks have sign \(+\), and the tails alternate
starting with \(+\). The correction from doubled parameter to
doubled lowest-weight entry is the signed count of later entries
minus earlier entries, signs taken relative to the entry in question.

On the initial block this equals \(k-2-2i+z\), since the tail has
signed excess \(z\). Thus the lowest-weight entry there is zero.
The correction everywhere is bounded in absolute value by \(r+1\).
Consequently both lowest-weight tails are strictly decreasing in
\([-3w_v,-w_v]\). Indeed \(w_v\ge\Delta^2\),
\(m\Delta= o(w_v)\), and \(\Delta>r+1\).
The doubled entries have modulus at most \(L_{\rm sep}=\lceil20b\rceil\),
since \(w_v\le2b\) and \((m+1)\Delta=o(b)\).
The opposite-sign gaps for the undoubled parameters are at least
\(\Delta\) before subtracting \(500(r+1)^3\). The same
gap bounds hold after negating a parameter.

Put \(A_{\rm sep}=r^4\), \(D_{\rm sep}=(2r+1)^2\), \(H=20D_{\rm sep}\),
\(\beta=(\sqrt M)^{\lceil x\rceil}\), \(B_d=\beta^{20A_{\rm sep}(f+1)}\),
and let \(\kappa=8fr\operatorname{rd}(E)+48r^6f^2N_D+1\),
where \(f=[F:\mathbb Q]\) and \(N_D=q_1d\) lies in the different.
The parameter bounds \(r\asymp x^5\), \(m\le2\sqrt x\),
\(b^{20}\le M\le b^{22}\), and \(\log b=x^\epsilon+O(1)\) give
\[
 \begin{gathered}
 A_{\rm sep}>8(r+1)^2,\quad A_{\rm sep}\ge2f(r+1)+2,\quad H<A_{\rm sep},\quad
 \beta\ge\max\{10^{12},f,2r+1+L_{\rm sep}\},\\ \beta\ge\max\{2000(r+L_{\rm sep}+1)^6,M\kappa^2\},\\
 (r+1)^4(6w_v)^{2m+2}\le\beta,\qquad
 10^{30}(D_{\rm sep}\log\beta)^3=O(x^{33+3\epsilon})\le r^7,\\
 |a_0|_v=(\sqrt M)^{b_0}\ge B_d^{3r+2}.
 \end{gathered}
 \tag{DS1}\label{eq:deep-reproduction-scale}
\]
For the first line use the polynomial bounds on \(f,q_1d,
\operatorname{rd}(E)\) of the marked field and
\(\beta\ge b^{10\lceil x\rceil}\); in particular the admissible
bound on \(f\) gives \(2f(r+1)+2\le r^4\).
For the basis bound, \(r+1,6w_v\le\sqrt M\) and
\(2m+6\le\lceil x\rceil\). For the logarithmic comparison
we use \(\log M=O(x^\epsilon)\). Finally
\(b_0\ge20A_{\rm sep}(f+1)(3r+2)\lceil x\rceil\) since its right side
is polynomial in \(x\). The excess gap is at least \(r^7\),
and in particular at least \(4A_{\rm sep}\) in the smaller group and \(2A_{\rm sep}\)
in the larger group.

\indent{\it The local stationary chosen element.}
Let \(\mu_i\), \(0\le i\le m\), be the decreasing tail of the
lowest weight for \(l_Z\), and \(\nu_j\), \(0\le j<m\), the
increasing tail for \(-l\). Then \(\mu_i\in[-3w_v,-w_v]\)
and \(\nu_j\in[w_v,3w_v]\). Write
\[
 p(t)=\prod_i(t-\mu_i),\qquad a(t)=\prod_j(t-\nu_j),\qquad
 [R]_i=\frac{R(\mu_i)}{\sqrt{|p'(\mu_i)a(\mu_i)|}} .
\]
In the tail sign models define
\[
 v_*=[a],\qquad
 u_j=\sqrt{|p(\nu_j)/a'(\nu_j)|}\,[a(t)/(t-\nu_j)].
\]
Since \(m\) is even, \(p'(\mu_i)a(\mu_i)\) has sign
\((-1)^i\). The identity
\(\sum_i R(\mu_i)/p'(\mu_i)=[t^m]R(t)\) for \(\deg R\le m\)
gives \((v_*,v_*)=1\), \((v_*,u_j)=0\), and
\((u_j,u_k)=0\) if \(j\ne k\).
The signed square norm of \([a(t)/(t-\nu_j)]\) is
\(-a'(\nu_j)/p(\nu_j)\): sum the residues of
\(a(t)/((t-\nu_j)^2p(t))\).

Its sign is \((-1)^j\).
Multiplication by \(t\) on the polynomial vectors gives
\(\mu u_j=\nu_j u_j+\sqrt{|p(\nu_j)/a'(\nu_j)|}\,v_*\).
Hence the isometry with columns \(u_j\) compresses \(\mu\)
to \(\nu\). Extend this isometry by the identity on the common
zero-weight positive block \(X\), and append \(v_*\) last to
obtain \(w\in U(Z_v)\). All entries of \(w\) have modulus at most
\((6w_v)^{m+1}\), using the integral node separation and the bound
\(6w_v\) on all node distances. For \(\omega_v=w^{-1}\), the
equality \(\|w^{-1}\|=\|w\|\) and \eqref{eq:deep-reproduction-scale} give
\(\|\omega_v\|^2\le\beta\).

Put \(g=w(h\oplus1)w^{-1}\), \(h\in U(V_v)\).
Then \(\operatorname{tr}(g-1)=\operatorname{tr}(h-1)\), and
the compression gives
\(\operatorname{tr}(\mu(g-1))=\operatorname{tr}(\nu(h-1))\),
where both weight matrices are extended by zero on \(X\).
The two embeddings contain the diagonal \(U(X)\).
Let \(\theta=c_{l_Z}(g)\overline{c_{-l}(h)}\).
Since \(c_{-l}=\overline{c_l}\) and \(c_{-l_Z}=\overline{c_{l_Z}}\),
this is exactly
\(c_l(h)\overline{c_{-l_Z}(\omega_v^{-1}\iota(h)\omega_v)}\).

We apply the one-factor coefficient computations of
Sections~\ref{sec:real-reproducing-coefficient} and
\ref{sec:real-stationary-phase}. Here are the two-factor
localization details. Let \(E_g,E_h\) be the opposite-sign blocks,
\(v_0^2=\|E_g\|_{\mathrm{HS}}^2+\|E_h\|_{\mathrm{HS}}^2\),
\(T=D_{\rm sep}\log\beta\), and \(\eta=10^{-13}/T\).
The signed covector identity, weighted by \(-\mu_i\) and \(\nu_i\),
bounds the squared norm of the covectors of \(g-1\) off \(X\)
by \(6v_0^2\). Explicitly,
\[
 2\Re(g-1)_{ii}
    =2\sum_j|(E_g)_{ij}|^2-\sum_j|(g-1)_{ij}|^2
\]
and likewise for \(h\); add the weighted identities, use the
equality of weighted traces, discard the nonnegative terms from
the second squared norm, and divide by \(w_v\).

Apply the same argument to the inverse pair for the columns.
If \(v_0\le\eta\), the polar decomposition \(g_{XX}=up\)
gives \(\|p-1\|_{\mathrm{HS}}\le6\eta^2\le\eta\), by the signed
Gram identity on the \(X\)-columns. Left multiply by the diagonal
\(u^*\). Both highest vectors are fixed by \(U(X)\): the
weight-minor thresholds on this zero-weight block cancel its
determinant contribution. Thus \(\theta\) is unchanged.
The moved first squared distance to \(1\) is at most
\(13\eta^2\).

The unweighted covector identity and trace equality
give the second squared distance at most \(15\eta^2\).
Both distances are at most \(4\eta\).
At the moved pair the equality of weighted traces holds on all
positive powers. Finite differences give it for each power of
\(g-1,h-1\), hence for the convergent logarithm series.
The quadratic approximation in Section~\ref{sec:real-stationary-phase}
has error at most \(a/10+e^{-100T}\) from a number \(a\in[0,1]\)
after removing its imaginary log phase in each factor.

Since the
two phases cancel, this gives
\(|\theta|-2\Re\theta\le12e^{-100T}\) by multiplying the two
error bounds. If \(v_0\ge\eta\), the two one-factor decay
estimates give
\[
 |\theta|^4\le
 [(1+\|E_g\|_{\mathrm{HS}}^2)(1+\|E_h\|_{\mathrm{HS}}^2)]^{-r^7}
 \le (1+\eta^2)^{-r^7}\le e^{-400T}.
\]
For this region \(|\theta|-2\Re\theta\le3|\theta|\)
gives the same cone bound.
With \(J(h)=g\oplus h\) and \(Q=(2/\|J(h)\|)^{9D_{\rm sep}}\),
one-factor norm decay at the larger of the two norms gives
\(|\theta|\le Q^2\). Taking the geometric mean of the two bounds
on the positive part, and applying the one-factor small-ball
estimate at both matrices, gives
\[
 |\theta|\le2\Re\theta+6\beta^{-50D_{\rm sep}}Q,\qquad
 |\theta|\ge\tfrac14\quad
 \bigl(\|J(h)-1\|\le(200\beta^5)^{-1}\bigr).
\]
The volume of \(\|J(h)\|\le R\) is at most
\((3R^2/\delta)^{2D_{\rm sep}}\) times that of \(\|J(h)-1\|\le\delta\)
for \(R\ge1\), \(0<\delta\le1\).

Indeed pack \(\delta/R\)-separated matrices, and use
\(\|J(h)^{-1}\|=\|J(h)\|\) to convert each covering ball to
a translate of the \(\delta\)-ball. Let \(V_b,V_s\) be the
volumes for \(R=\beta+1\), \(\delta=(200\beta^5)^{-1}\).
Then \(V_b\le\beta^{16D_{\rm sep}}V_s\). The same packing with
\(\delta=1\), integrated in \(R\) against
\(9D_{\rm sep}\,2^{9D_{\rm sep}}R^{-9D_{\rm sep}-1}\,dR\), gives
\(\int Q\le16^{9D_{\rm sep}}V_b\). Thus
\[
 V_s/4\le 2\left|\int\theta\right|
                +6\beta^{-50D_{\rm sep}}16^{9D_{\rm sep}}V_b,\qquad
 V_b\le16\beta^{16D_{\rm sep}}\left|\int\theta\right|.
\]
For the second inequality, multiply the first by
\(4\beta^{16D_{\rm sep}}\) and absorb the resulting error into \(V_b/2\).

The \(h\)-ball of radius \(1\) about \(1\) lies in the large
ball since \(\|w\|^2\le\beta\). Under its original Haar,
write its volume as \(v_{1,v}\). We obtain the required chosen element
in the original first-path embedding
\[
 \left|\int_{U(V_v)}c_l(h)
    \overline{c_{-l_Z}(\omega_v^{-1}\iota(h)\omega_v)}\,dh\right|
          \ge v_{1,v}\beta^{-H}.
 \tag{DS2}\label{eq:display-ds2}
\]
Take the product of these choices over the real places. The resulting
real point depends only on the chosen arithmetic
data and works for every source form of the specified type.

\subsection{Quantitative reduction near the cusp}
\label{sec:marked-deep-cusp}

\sectionopening{In this subsection, we quantify the size of a cusp neighborhood in terms of the first
minimum of the moved integral lattice. This permits the localization
argument of Section~\ref{sec:marked-deep-separation} with a uniform
cutoff.}

Let \(W\) be \(V\) moved to the point under consideration.
Write \(n=\dim_E W\), \(f=[E^+:\mathbb Q]\),
\(D_E\) for the absolute discriminant, and
\(\mathrm{rd}_E=|D_E|^{1/(2f)}\).
Use the rational lattice \(\Lambda\) of vectors with
integral finite coordinates in the moved adelic basis,
and Euclidean lengths in this basis at infinity.
Let \(N_D>0\) be the chosen integer in the different,
and set
\[
  \kappa=8fn\,\mathrm{rd}_E+48n^6f^2N_D+1.
\]
For \(0<\delta\le1\) and a positive integer \(M\), suppose the first
minimum cut off at one satisfies
\(\lambda(W)<[\delta/(M\kappa^2)]^n\).
We construct \(0\ne A\subset W\) rational isotropic with
\[
 N_A(\mathbb A_{E^+})
  \subset N_A(E^+)B_\infty(\delta)J_W(M)
 \tag{CF1}\label{eq:display-cf1}
\]
in this basis. Here \(B_\infty(\delta)\) is the product
of the operator-norm balls about the identity, and
\(J_W(M)\) is the original finite standard principal
level \(M\) in these coordinates.

First let \(y_1,\dots,y_n\) be successively shortest
lattice vectors independent over \(E\), and let their
lengths be \(\alpha_1\le\cdots\le\alpha_n\).
These minima exist since the ordinary real lattice is
discrete and spans its ambient space. For the ordinary
real successive minima \(\mu_j\), one has
\(\alpha_i\le\mu_{2f(i-1)+1}\), by the real dimension
\(2f(i-1)\) of the archimedean extension of the span of
the first \(i-1\) vectors. Hence
\[
 \prod_i\alpha_i^{2f}\le\prod_{j=1}^{2fn}\mu_j.
\]
The Euclidean covolume is \(2^{-fn}|D_E|^{n/2}\).

In fact the covolume in the
archimedean basis multiplies the standard covolume by
the inverse of the adelic absolute value of the basis
determinant, and the latter is one by the Hermitian basis identity and the product formula for \(\det J\).
Compute the covolume from an integral basis of \(O_E\),
the local indices relative to \(O_E^n\), and the real
Jacobian of the inverse infinity basis.
Minkowski's second theorem for the Euclidean ball and
the contained cube of side \(2/\sqrt{2fn}\) give
\[
 \prod_i\alpha_i^{2f}\le(2fn\,\mathrm{rd}_E)^{fn}.
\]
In particular \(\prod_i\alpha_i\le\kappa^n\).

Put \(\theta=\delta/(M\kappa^2)\), and choose \(0\ne z\in\Lambda\)
of length less than \(\theta^n\).
The Hermitian pairing of two vectors of \(\Lambda\)
is integral in \(E\) by the finite basis identity.
If their two lengths have product less than one, the
pairing has absolute value less than one at every
embedding, so is zero. Nondegeneracy of the pairing
against the basis \(y_i\) therefore gives
\(1\le \|z\|\alpha_n\).

In particular \(n\ge2\) under
the assumed shortness, since \(\theta\kappa\le1\).
It follows that
\[
 \prod_{i<n}\alpha_i
 \le \|z\|\prod_i\alpha_i <(\theta\kappa)^n .
\]
Pair the \(n-1\) lengths by \(i\leftrightarrow n-i\).
At least one pair satisfies
\(\alpha_i\alpha_{n-i}<\theta\kappa\), since otherwise
the square of the last product would be at least
\((\theta\kappa)^{n-1}\). Choose its index \(i\le n-i\).
Then the first \(i\) vectors span an isotropic
subspace \(A\), orthogonal to the first \(n-i\) vectors.
The latter span \(A^\perp\) by dimension. Write
\(a=\alpha_i\), \(b'=\alpha_{n-i}\), so
\(a\le b'\) and \(a b'\le\delta/(M\kappa)\).
The bases consist of rational vectors in the lattice at the point.

For the radical reduction let \(X,Y\) be the column
matrices of these rational bases of \(A,A^\perp\), and
let \(x,y\) be their adelic coordinates. Write \(J\)
for the standard adelic Hermitian form matrix in the
transported basis. For any matrix \(z_0\) with columns in
\(A^\perp\), in this basis define
\[
 {\cal R}(z_0)=1+2\bigl(
     z_0x^*-xz_0^*-xz_0^*Jz_0x^*\bigr)J .
\]
It is in the radical and satisfies
\[
 {\cal R}(w_0){\cal R}(z_0)
     ={\cal R}(w_0+z_0-xw_0^*Jz_0).
 \tag{CF2}\label{eq:display-cf2}
\]
The product follows on expanding and using
\(x^*Jx=x^*Jz_0=x^*Jw_0=0\).

For surjectivity, use a rational Witt decomposition
\(A\oplus W_1\oplus A'\) with \(X\) the first basis and
the dual basis in \(A'\). Adjoint in the original form
becomes adjoint in the Witt Gram matrix in this calculation.
The radical matrices in Witt coordinates have middle-right
block \(C\), top-middle block \(-C^*J_1\), top-right block
\(D\) with \(D+D^*+C^*J_1C=0\), and identity diagonal.
For \(z_0=(Z_1,Z_2,0)\) the corresponding blocks of
\({\cal R}(z_0)\) have
\(C=2Z_2\) and \(D=2(Z_1-Z_1^*)-\frac12 C^*J_1C\).

Take \(Z_2=C/2\) and
\(Z_1=(D+\frac12 C^*J_1C)/4\).
Thus every \(u\in N_A\) is \({\cal R}(z_0)\), and since
the columns of \(Y\) span \(A^\perp\) one may write
\(z_0=M y c\) for an adelic matrix \(c\).
These identities are in the original basis after
transporting back from the Witt coordinates.

There is a rounding function \(r\) on adelic scalars
such that \(c-r(c)\) is finite integral and has
archimedean absolute values at most \(4f^2N_D\).
To see this, approximate the finite adele by \(t\in E\)
modulo \(\widehat O_E\) by the Chinese remainder theorem.
At infinity use the lattice \(\Lambda_0=(2/N_D)O_E\) with the
real Euclidean inner product. Its dual is
\(N_D\mathfrak D_E^{-1}\subset O_E\): the Euclidean bilinear
form is half the trace pairing with conjugation.

Its nonzero
vectors have length at least one by the product formula.
For any Euclidean lattice in dimension \(d\), dual minimum
at least one implies covering radius at most \(d^2\).
Indeed Minkowski's convex body theorem applied to the lattice
and its dual, using reciprocal covolumes and an inscribed cube,
gives a nonzero lattice vector of length at most \(2d\).
Use a shortest vector \(a\), which is primitive.

Orthogonal
projection to \(a^\perp\) is a lattice since \(a\) extends to a
lattice basis, and its dual is the intersection of the original
dual with \(a^\perp\). By induction the projected remainder
has length at most \((d-1)^2\). Lift the approximant and round
its coefficient along \(a\), adding at most \(\|a\|/2\le d\)
to the error. This proves the bound.
Apply it to the archimedean residue divided by \(N_D\) and
multiply back by \(N_D\). The approximant then lies in \(2O_E\),
so it preserves finite integrality. The archimedean remainder
in each coordinate has modulus at most \(4f^2N_D\).
Apply \(r\) entrywise, so the matrix remainder has
operator norm at most \(4n^2 f^2N_D\) at each real factor.

Choose \(d=-M(y r(c))^*J y c\) in adelic coordinates.
The entries of \(r(c)\) and \(r(d)\) in the expression
\(w_0=M(xr(d)-yr(c))\) are embedded rational
coefficients; thus \({\cal R}(w_0)\) corresponds to
\(\gamma\in N_A(E^+)\).
Since \(x^*Jy=0\), one has \(w_0^*Jz_0=M d\).
Equation \eqref{eq:display-cf2} yields
\[
 \gamma u=1+2(MT-(MT)^*-(MT)^*J(MT))J,\qquad
 T=(y(c-r(c))-x(d-r(d)))x^* .
\]
The finite entries of \(T\) are integral. The operator
norms of \(x,y\) at infinity are at most \(n^2a,n^2b'\),
so
\[
 \|T_v\|\le4n^6f^2N_D(b'+a)a
        \le8n^6f^2N_Da b'\le\delta/(6M).
\]
Since every \(J_v\) is a sign involution,
\(\|(\gamma u)_v-I\|\le 2\delta/3+\delta^2/18\le\delta\).
The finite formula gives \(\gamma u\equiv I\bmod M\).
This proves \eqref{eq:display-cf1} in the original basis at level \(M\).

\subsection{Vanishing of the constant term under the reproducing kernel}\label{sec:deep-constant-term}

\sectionopening{In this subsection, the reproducing kernel of
Section~\ref{sec:real-reproducing-coefficient} annihilates the
relevant constant term. We prove this pointwise and apply it on the
neighborhood just constructed in Section~\ref{sec:marked-deep-cusp}.}

Now let \(e\) be the small-type reproducing convolution
kernel on the real group \(G_\infty\) of \(V\).
It is integrable, idempotent, and has an integrable
first norm moment, by the prescribed large gap.
Write \(Tf(g)=\int e(u)f(gu)\,du\).
We prove the local vanishing for bounded continuous
functions invariant under the real radical of the nonzero
rational isotropic \(A\) above. The proof uses only
the idempotence and the indicated moment.

For the product of real groups, let \(\mathcal D\)
consist of pairs \((a,c)\) with \(c>0\) such that each
\(a_v\) multiplies \(A_v\) by \(c\) and acts as the
identity on \(A_v^\perp/A_v\). Its kernel over \(c=1\)
is \(N_{A,\infty}\).
Each real factor of \(A\) is nonzero.
Fix a real place \(v_0\) and choose \(0\ne x_{v_0}\in A_{v_0}\). Put
\(H(g)=\log\|g_{v_0}^{-1}x_{v_0}\|\).
Then \(H(ag)=H(g)-\log c\) for \((a,c)\in\mathcal D\)
and
\[
 |H(gu)-H(g)|\le \|u_{v_0}\|.
\]
The latter follows by submultiplicativity in both
directions and \(\|u_{v_0}^{-1}\|=\|u_{v_0}\|\).

For each \(g\) and each \(\epsilon>0\), take at each
place the Euclidean orthogonal projection \(P\) onto
\(g_v^{-1}A_v\), and put \(Q=J_vP J_v\).
The two projections have orthogonal images by
isotropy. The operator
\(b_v=I+\epsilon P-\epsilon Q/(1+\epsilon)\)
is unitary for \(J_v\), acts by \(c=1+\epsilon\)
on \(g_v^{-1}A_v\), and acts trivially on its
orthogonal quotient for \(J_v\).
Its distance from \(I\) is at most \(\epsilon\);
hence \((g b g^{-1},c)\in\mathcal D\).
Translation is continuous on \(L^1(G_\infty)\).
Choose \(\epsilon\) so small that
\(\|e(b^{-1}\cdot)-e\|_1<1/2\)
throughout this neighborhood of \(I\).

Let \(\mathcal B\) consist of the bounded continuous
functions fixed by \(T\) and left invariant under
\(N_{A,\infty}\), with the supremum norm.
For a fixed \((a,c)\in\mathcal D\) with \(c=1+\epsilon\),
left translation \(Uf(g)=f(ag)\) preserves
\(\mathcal B\). Given \(g\), the element \(b\)
just constructed satisfies
\(g b g^{-1}a^{-1}\in N_{A,\infty}\), hence
\(f(ag)=f(gb)\). Reproduction and the \(L^1\) translation
bound give \(\|I-U\|\le1/2\) on \(\mathcal B\).
Put \(\tau=\log c\), take a large positive integer \(k\),
and set \(\chi(g)=\exp(-i\pi H(g)/(k\tau))\) and
\(Sf=T(\chi f)\).

The multiplier is invariant under
\(N_{A,\infty}\), \(T\) commutes with left translations
and \(T^2=T\), so \(S\) preserves \(\mathcal B\).
The shift in \(H\) gives \(US=e^{i\pi/k}SU\).
It follows that \(US^k=-S^kU\); the operator identity
\(2S^k=(I-U)S^k+S^k(I-U)\) and \(\|I-U\|\le1/2\)
then give \(S^k=0\).
On the other hand \(Sf=0\) implies
\[
 \|f\|_\infty\le
 \frac{\pi}{k\tau}
    \left(\int |e(u)|\,\|u_{v_0}\|\,du\right)\|f\|_\infty,
\]
by subtracting \(\chi(g)Tf(g)\) in the integral.
The moment is finite and the coefficient is less than
one for large \(k\). Thus \(S\) is injective, and
\(S^k=0\) proves \(\mathcal B=\{0\}\).
In particular \(T\) kills every bounded continuous
left-\(N_{A,\infty}\)-invariant function.

Write \([N_A]=N_A(E^+)\backslash N_A(\mathbb A_{E^+})\) for the
radical quotient in the original rational coordinates, and put
\(N_{A,g}=g^{-1}N_A(\mathbb A_{E^+})g\). Conjugation identifies it
with \((g^{-1}N_A(E^+)g)\backslash N_{A,g}\).
By \eqref{eq:display-cf1} this latter quotient has representatives
in the compact set \(N_{A,g}\cap B_\infty(\delta)J_W(M)\).
Use Haar probability on \([N_A]\) and its image under conjugation.
For \(h\in G_\infty\) the constant term is
\[
 C_g(h)=\int_{[N_A]} F(n g(h,1))\,dn
       =\int_{(g^{-1}N_A(E^+)g)\backslash N_{A,g}} F(g u(h,1))\,du.
\]
Right invariance of the quotient measure makes \(C_g\) left invariant
under \(g_\infty^{-1}N_A(E^+_\infty)g_\infty\), the radical in the
transported real basis used in the preceding argument.
The mean is bounded and continuous. By Fubini and reproduction
of \(F\), it is fixed by \(T\), so the preceding real vanishing
argument gives \(C_g=0\). Since \(F\) is automorphic and right
invariant under \(J_W(M)\), \eqref{eq:display-cf1} makes every radical
value differ from \(F(g)\) by no more than the
oscillation on the real \(\delta\)-ball.
Averaging against the probability normalization
of the same quotient Haar measure gives
\[
  |F(g)|\le\sup_{\|h-1\|\le\delta}|F(g(h,1))-F(g)|.
\]
This is the required bound at the marked cusp.

\subsection{Removing the smoothing at the marked period}
\label{sec:deep-removal-of-smoothing}

\sectionopening{In this subsection, we combine the constant term vanishing of Section~\ref{sec:deep-constant-term} with the quantitative reduction of Section~\ref{sec:marked-deep-cusp}.}

Throughout this subsection write \(A=A_{\rm sep}=r^4\) and
\(L=L_{\rm sep}=\lceil20b\rceil\) as in \eqref{eq:deep-reproduction-scale}.
Let \(G_V,G_Z\) and \(\Gamma_V,\Gamma_Z\) be the adelic and
rational unitary groups in the given bases. Write \(\jmath=\iota\),
\(c_v=c_l\) and \(c_v'=c_{-l_Z}\) at place \(v\). Put
\(e(u)=\prod_v d_v\overline{c_v(u_v)}\), with \(d_v\) the formal degree.
Assume the orthogonality in \eqref{eq:deep-separation-condition}. For an adelic point \(a\)
of \(G_V\) and an infinite point
\(\alpha\), put
\[
 \begin{gathered}
 \Phi_{\alpha,\omega}(g)=\prod_v\overline{c'_v(\alpha_v^{-1}g_v\omega_v)},\\
 \psi_\alpha=\Phi_{\alpha,\omega}\circ\jmath,\qquad
 (R_\alpha y)(a)=\int\psi_\alpha(k)y(a(k,1))\,dk .
 \end{gathered}
\]
For clarity, fix the center \(q=\iota(a)(\alpha,1)\) in \(G_Z\).
The periodization of the conjugate coefficient kernel times
\(\mathbf1_{K_Z(a_0)}\), at arguments \(q^{-1}\gamma g\), is
the conjugate of a bounded form of the required type and level,
divided by the fixed product of formal degrees for normalized
coefficients.

To verify this, restrict the supported terms
\(a_\gamma=q^{-1}\gamma g\) to \(\|a_{\gamma,v}\|\le R_v\)
at every real place, \(R_v\ge1\). For a fixed one of these
terms \(a_{\gamma_*}\), the matrices
\(a_\gamma a_{\gamma_*}^{-1}=q^{-1}\gamma\gamma_*^{-1}q\)
have integral finite coordinates in the center basis.
They are distinct points of the fixed moved rational matrix
lattice and have real norms at most \(R_v^2\).
Packing its disjoint balls of fixed radius less than half its
first minimum gives at most
\(C_q\prod_v R_v^{4(r+1)^2}\) such points. Indeed the balls
fit in the product of local balls whose radii are \(R_v^2\)
plus the fixed packing radius.

Dyadic summation converges uniformly in \(g\), since the
coefficient decay exponent \(2A\) exceeds \(4(r+1)^2\).
It converges locally uniformly term by term by increasing
the real radii by a fixed factor on a compact neighborhood
and restricting the finite neighborhood to \(gK_Z(a_0)\).

Reindexing gives automorphy and right level invariance.
For the type, conjugate and replace \(\gamma\) by
\(\gamma^{-1}\). The conjugate uses arguments \(g^{-1}\gamma q\).
The idempotent kernel \(e_Z=\prod_v d'_v\overline{c'_v}\) gives
\[
 \int e_Z(u)e_Z(u^{-1}g^{-1}\gamma q)\,du
       =e_Z(g^{-1}\gamma q)
\]
at the real places. Boundedness of the absolute sum and
integrability of \(e_Z\) justify convolution term by term.
Thus the conjugate expression is fixed by right reproduction.
Inserting \(g=\iota(h)(\omega,1)\) in this test in \(W_Z\)
and conjugating the vanishing hypothesis of \eqref{eq:deep-separation-condition} gives
zero for the period against \(y(h)\). Its kernel is exactly
\(\Phi_{\alpha,\omega}((\iota(a)^{-1}\gamma\iota(h))_\infty)\)
times the finite level indicator.

The source vector \(y=R(e)y\) has a bounded continuous representative.
Indeed, set \(y_j=y\mathbf1_{\{|y|\le j\}}\). Then
\[
 \|R(e)y_j\|_\infty\le j\|e\|_1,\qquad
 \|R(e)y_j-y\|_2\le\|e\|_1\|y_j-y\|_2\longrightarrow0 .
\]
The projected truncations retain level \(J_M\) and are continuous by
translation continuity of \(e\) in \(L^1\). They are cuspidal by
Section~\ref{sec:paired-lifts-projected-tests}. At this level, compact type
and infinitesimal character, the cuspidal space is finite dimensional by
the finiteness argument of Section~\ref{sec:four-unitary-real-projections}.
Their span is therefore closed in \(L^2\) and contains \(y\).

Take any global bound \(|y|\le S\), and set
\(\lambda(a)\) equal to the first minimum, cut off at
\(1\), in the lattice of \(V\) moved to \(a\).
If \(B_d^2\le B_d^{3r+2}\lambda(a)\), unfold the period by
the cosets \(\Gamma_Z/\Gamma_V\) of the embedded
rational subgroup (equivalently by the orbits of right
multiplication). Only cosets which meet the
principal level support contribute. Such a coset,
with representative \(\zeta\), is determined by the
last column \(\zeta e_{\rm last}\) of the rational
matrix in the fixed rational decomposition.

Equal columns mean \(\zeta^{-1}\zeta'\) fixes the
last unit vector and belongs to \(\Gamma_V\).
Write \(c(\zeta)\) for this column in the Euclidean real
coordinates moved to \(\jmath(a)\).
The finite coordinates of every supported column are
\(e_{\rm last}\) modulo \(a_0\). Hence the difference
of two supported columns, divided by \(a_0\), is in the
moved rational lattice of \(Z\). The added definite line
has first minimum at least \(1\) and the sum is orthogonal
in the original metrics.

Consequently
\[
 \|c(\zeta)-c(\zeta')\|\ge B_d^{3r+2}\lambda(a)\ge B_d^2
          \quad(\zeta\Gamma_V\ne\zeta'\Gamma_V),
 \qquad
 \|c(1)\|=\sqrt{f}\le B_d .
 \tag{D3}\label{eq:display-d3}
\]
The last column does not vary under multiplication
on the right by \(\jmath(h)\).
At any archimedean point of a contributing term,
the product of the operator norms of the local group
elements is at least \(\|c(\zeta)\|/f\), since
each norm is at least \(1\). By \eqref{eq:deep-reproduction-scale} it is also at
least \(\|c(\zeta)\|/B_d\).

For clarity, the \(L^1\) slice estimate follows from
decay and a volume calculation. For \(R\ge1\) and a
fixed ambient group element \(q\), take a maximal
\(1/R\)-separated set in the subset of matrices
\(\jmath(h)q\) of operator norm at most \(R\).
Its size is at most \((1+2R^2)^{2(r+1)^2}\) by packing
in the real vector space of complex matrices, using
the operator norm. Two such matrices \(a,b\) at distance
at most \(1/R\) satisfy \(\|ab^{-1}-1\|\le1\) because
\(\|b^{-1}\|=\|b\|\le R\).

Thus the measure of the
original subset of \(h\)'s is at most this same number
times \(v_{1,v}\), by right translation in the subgroup.
Sum over \(2^j\le\|\jmath(h)q\|<2^{j+1}\), \(j\ge0\).
With \(d_{\rm pack}=2(r+1)^2\) the sum for the weight
\((2/\|\jmath(h)q\|)^A\) is at most
\[
 v_{1,v}\,2^A9^{d_{\rm pack}}\sum_{j\ge0}2^{-j(A-2d_{\rm pack})}
        \le v_{1,v}\,16^A,
\]
using \(A>4d_{\rm pack}\). The corresponding bound on the
left-translated slice follows by inversion of the
unitary group and invariance of its Haar measure.

Write
\[
  C_{\alpha,\omega}=\prod_v
       [2(\|\alpha_v\|\|\omega_v\|)^2]^A16^A v_{1,v} .
\]
Here and in the following estimates the unit-ball volume in each
real-place factor is its own \(v_{1,v}\). The local large-type bound
\(\lvert c'_v(g)\rvert\le(2/\|g\|)^{2A}\)
and submultiplicativity give one power of degree \(A\)
in the slice for integration as above, and one power
for \(\|c(\zeta)\|/B_d\). For the latter, use the product
of the operator norms before applying the translations
\(\alpha^{-1}\) and \(\omega\).

For a supported coset, the set of finite \(h\) in its
term is a single left coset of \(K_V(a_0)\):
choose one \(h_0\) in the support, and use
\(\jmath^{-1}(K_Z(a_0))=K_V(a_0)\).
Thus its total absolute integral is at most
\[
 \operatorname{vol}(K_V(a_0))\,C_{\alpha,\omega}S
                    (B_d/\|c(\zeta)\|)^A
              \qquad(\zeta\Gamma_V\ne\Gamma_V).
\]
This retains the volume in the unfolded main term.

From \eqref{eq:display-d3} all nonbase norms and pairwise distances
are at least \(R_0=B_d^2/2\). In dimension \(2f(r+1)\)
the count in
\(2^j R_0\le\|c(\zeta)\|<2^{j+1}R_0\) is at most
\((5\cdot2^j)^{2f(r+1)}\), by packing balls of radius
\(R_0/2\). Since \(A-2f(r+1)\ge2\), summing gives
\[
 \sum_{\zeta\Gamma_V\ne\Gamma_V}(B_d/\|c(\zeta)\|)^A
        \le (10/B_d)^A\le 10/B_d.
\]
These estimates justify the period unfolding absolutely.
For the base coset use \(h=ak\); the finite indicator is
then that of \(K_V(a_0)\) and \(y\) is invariant under
this group since \(\pi_M\) divides \(a_0\).
The base coset contributes precisely
\(\operatorname{vol}(K_V(a_0))\,R_\alpha y(a)\).
The full period is zero. Cancelling the positive
volume gives
\[
      |R_\alpha y(a)|\le C_{\alpha,\omega} S(10/B_d)
       \qquad\text{if }B_d^2\le B_d^{3r+2}\lambda(a).
 \tag{D4}\label{eq:display-d4}
\]

\indent{\it Removing the smoothing.}

Put
\(\mathfrak M(u)=\prod_v d_v(2/\|u_v\|)^{2A}\).
The integral of each real factor is at most
\(8[2000(r+L+1)^6]^{2r^2}2^{2A}\).
The Casimir calculation in
Section~\ref{sec:real-reproducing-coefficient} gives a
translation Lipschitz bound \(100(r+L+1)^5\) for each
small-type coefficient. In detail, for a unit lowest-type
vector and any real Lie algebra element \(Z\) it gives
\(\|d\pi(Z)v\|\le\sqrt{3r}(r+L+1)\|Z\|_{\rm HS}\).
For \(\|u-1\|\le1/2\) apply this to \(Z=\log u\)
and integrate along \(\exp(tZ)\), using
\(\|Z\|_{\rm HS}\le2\sqrt r\|u-1\|\).

For larger distances the coefficient difference is at most
\(2\). The bound is uniform in the other argument by unitarity.
Now if \(K_0=2000(r+L+1)^6\), the small-type
coefficient has absolute value at least \(1/2\)
in the ball \(\|u-I\|\le 4/K_0\) by its
Lipschitz bound \(100(r+L+1)^5\).
The volume of that ball is at most \(4/d_v\) by
the formal degree identity.
Packing the ambient matrices as above with gap
\((4/K_0)/R\) gives
\(\mu\{\|u\|\le R\}\le (K_0R^2)^{2r^2}(4/d_v)\)
for \(R\ge1\), since \(1+K_0 R^2/2\le K_0R^2\).
Layer integration gives the claimed bound:
\(2A/(2A-4r^2)\le2\).
In particular \eqref{eq:deep-reproduction-scale} gives
\[
   \int\mathfrak M(u)\,du
   \le\frac{B_d}{16\beta\,[\beta^H(2\beta)^{3A}]^f}.
 \tag{D5}\label{eq:display-d5}
\]
For this use
\(1+2r^2+2A+H+6A\le20A\), \(16\le\beta\), and
the product measure of the real factors.

Put \(\lambda_0=(B_d^{-2}/(M\kappa^2))^r\).
Since \(M\kappa^2\le\beta\le B_d\), one has \(\lambda_0\ge B_d^{-3r}\).
Thus \(\lambda(a)\ge\lambda_0\) implies
\(B_d^{3r+2}\lambda(a)\ge B_d^2\), including equality at the cutoff.
For a real \(u\),
change variables on the subgroup to obtain
\[
 (R_\omega y)(a(u,1))=(R_{\jmath(u)\omega}y)(a).
\]
Average this equality against \(e(u)\,du\).
By Schur orthogonality, convolution by \(e\) followed
by translation by \(k\) and convolution by \(e\) again
is multiplication by \(\overline{e(k)}/e(1)\) on its
image. Since right convolution reproduces the form, Fubini gives
\[
 \begin{aligned}
 \int e(u)(R_\omega y)(a(u,1))\,du
  &=y(a)\int\psi_\omega(k)\overline{e(k)}/e(1)\,dk
     =\nu\,y(a),\\
 |\nu|&\ge\beta^{-fH}\prod_v v_{1,v}.
 \end{aligned}
\]
Boundedness of \(y\) and integrability of both kernels justify Fubini.
Since \(\overline{e(k)}/e(1)=\prod_v c_v(k_v)\), the scalar is
\[
 \nu=\prod_{v\mid\infty}\int_{U(V_v)}
        c_v(k_v)\,\overline{c'_v(\omega_v^{-1}\jmath(k_v)\omega_v)}\,dk_v .
\]
Its lower bound is exactly \eqref{eq:display-ds2} in the same local measures.
At \(\alpha=\jmath(u)\omega\),
\[
 |e(u)|\,C_{\jmath(u)\omega,\omega}
       \le\mathfrak M(u)(2\beta)^{3Af}\prod_v v_{1,v}
\]
Indeed \(\|\jmath(u_v)\omega_v\|\,\|\omega_v\|\le\beta\|u_v\|\).
Multiplying the local factor \(16^A[2(\beta\|u_v\|)^2]^A\)
by \((2/\|u_v\|)^{4A}\) gives
\((2/\|u_v\|)^{2A}(128\beta^2)^A\), and \(128\beta^2\le(2\beta)^3\).
By \eqref{eq:display-d4} and \eqref{eq:display-d5}, dividing by \(|\nu|\)
cancels \(\prod_v v_{1,v}\) and gives \(|y(a)|\le 10S/(16\beta)\le S/2\).

If instead \(\lambda(a)<(B_d^{-2}/(M\kappa^2))^{r}\),
use the quantitative inclusion of Section~\ref{sec:marked-deep-cusp} at radius
\(B_d^{-2}\) and level \(K_V(M)\) on \(V\).
It gives a rational isotropic subspace whose unipotent
radical, read in the basis at \(a\), is covered by its
rational translates of the product of the real ball
of radius \(B_d^{-2}\) and \(K_V(M)\).
Because the reproduced form has zero constant term by the
argument of Section~\ref{sec:deep-constant-term} and
\(K_V(M)\subset J_M\),
\[
 |y(a)|\le \sup_{\|u-1\|\le B_d^{-2}}
                    |y(a(u,1))-y(a)|.
\]
The product of small-type coefficients has Lipschitz
constant at most \(\beta^2\) under this translation,
with each factor of absolute value at most one.

Combine the Lipschitz bound with the \(4A\)-decay
using \(\min(U,V)\le\sqrt{UV}\).
Including the formal degrees gives
\[
 |e(u^{-1}z)-e(z)|\le(\beta/B_d)
                    [\mathfrak M(u^{-1}z)+\mathfrak M(z)] .
\]
Applying reproduction of \(y\) and left invariance
of Haar measure, then \eqref{eq:display-d5}, bounds the oscillation by
\(2S(\beta/B_d)\int\mathfrak M\le S/8\).
This proves \(|y(a)|\le S/2\) for all adelic points \(a\).
Repeated halving of any initial bound for \(y\) gives
\(y=0\).

Compose the deep restriction at this \(\omega\) with the
weighted transpose of the true deep lifts from the definite
end of the grid. Equation~\eqref{eq:display-tp4} in
Section~\ref{sec:deep-measured-square} proves
\(\Theta^\flat(\mathcal H_m)=\mathcal H_0=W_Z\).
Thus for every nonzero \(y\in W\) the separating test
in \eqref{eq:deep-separation-condition} has the form
\(\Theta^\flat\eta\) for some \(\eta\in\mathcal H_m\).
The terminal test may depend on \(y\). The level \(K_Z(a_0)\)
and the tuple \(\omega=(\omega_v)_{v\mid\infty}\) are fixed throughout.

\section{Theta compositions at deeper principal levels}
\label{sec:deeper-periods}

\sectionopening{In this section, we transfer the separation of
Section~\ref{sec:marked-deep-separation} along two longer theta
compositions. The paired period of Section~\ref{sec:marked-square-analytic-pairing}
compares them after identifying the opposite Hermitian forms and gives
the terminal pairings used in Section~\ref{sec:chain-determinants-completion}.}

Put \(\mathfrak b=(\pi_M^{b_0})\) and \(R_b=\mathcal O_E/\mathfrak b\).
Use the trivial twist in the true triangle, with this same ring
at every node. Its rank in column \(n\) is
\(d_n=r+1+n(t-1)\). The identifications \(j_i\) of its base copies
come from passage to the opposite Hermitian form, with the original
finite bases, quotient Haar measures, and principal levels.
Use forward triangle forms of the conjugate type to the true-grid
forms \(\mathcal H_j\) of level \(K_{Z_j}(\mathfrak b)\). In
particular \(\mathcal H_0\) consists of the tested forms \(W_Z\)
of Section~\ref{sec:marked-deep-separation}. Write \(a_{i,n}\) for
the forward point lift and \(w_n=|\mathrm{GL}_{d_n}(R_b)|\).

\subsection{The first-column return}
\label{sec:deep-first-column-return}

\sectionopening{In this subsection, we compute the first return on the level used in Section~\ref{sec:marked-deep-separation}.}

At the first arrow put \(u=d_0=r+1\), \(v=d_1=r+t\) and
\(X_0=\binom{I_u}{0}\) over \(R_b\). The characters at the
two ranks are \(\mu^0_{i+1}\upsilon^{\lceil u/2\rceil}\)
and \(\mu^0_{i+1}\upsilon^{\lceil v/2\rceil}\).
They are unramified off the marked split pairs. The finite
datum is the indicator of \(X_0\) at the marked places, with
the integral vacuum elsewhere. At a split place dividing \(\mathfrak b\),
suppose \(X\) and \(Xg\) both belong to the support of the residue-point
datum. Each has an integral left
inverse, obtained from its first \(u\) covectors, which are congruent
to \(I_u\).

It follows that \(g\) and \(g^{-1}\) are integral.
The overlap is then equivalent to \(g\equiv I_u\bmod\mathfrak b\),
and the character of \(g\) on the overlap is one.
Give the integral matrix box and the integral source compact
\(K_Z^\circ\) mass one. The squared norm of the indicator is
\(|R_b|^{-uv}\). Its source stabilizer has mass
\[
 \operatorname{vol} K_Z(\mathfrak b)=w_0^{-1},\qquad
 w_0=[K_Z^\circ:K_Z(\mathfrak b)]
     =\prod_{w\mid\pi_M}|\mathrm{GL}_u(\mathcal O_{E,w}/
                                     \mathfrak b\mathcal O_{E,w})| .
\]
Indeed reduction is onto at each chosen split factor by lifting
representatives whose determinant is nonzero modulo the maximal ideal.
The conjugate factor is determined by unitarity.
The space \(W\) of Section~\ref{sec:marked-deep-separation}
has level \(K_V(\pi_M)\); the return here acts on the
conjugate of \(W_Z\) at level \(K_Z(\mathfrak b)\).

Write \(A_i=a_{i,0}j_i\). The open-graph doubling calculation of
Section~\ref{sec:marked-first-arrow-rallis} applies at these ranks.
The doubled source has Siegel rank \(u=r+1\).
Since \(v=6r\), we have \(v/2-u=2r-1>0\) and
\(v-\iota(T)\ge v/2>u\). Thus the convergent formula applies
to the separately translated Schwartz factors
\cite[\S52, Theorem~5]{WeilSiegel}. Its parameter is
\((v-u)/2\), with coefficient one \cite[Theorem~2]{YamanaSW}.
At each prescribed split place every supported matrix has an
integral left inverse as above, hence full column rank over the local
field. A nongraph orbit would force a rank drop there, so it contributes
zero to the global doubling integral. This gives
\[
 w_0\langle A_i x,A_i y\rangle
   = C_i|\operatorname{Mat}_{v\times u}(R_b)|^{-1}
            \langle x,\mathcal V_i y\rangle,\qquad C_i\ne0 .
 \tag{TP1}\label{eq:display-tp1}
\]
Use \(x,y\) in the true forward base \(\overline{\mathcal H_0}\)
at level \(K_{Z_0}(\mathfrak b)\).
The projected truncation argument of
Section~\ref{sec:deep-removal-of-smoothing} supplies bounded cuspidal
representatives throughout this space. They are rapidly decreasing
by Section~\ref{sec:paired-lifts-projected-tests}. At the fixed
finite datum, Section~\ref{sec:marked-graph-doubling} bounds the
absolute theta-product integral and the absolute graph sum
separately by \(C\mathcal H(g)^B\mathcal H(h)^B\) in the two source
heights. Multiplication by \(|x(g)y(h)|\) therefore justifies
both source integrations and the graph unfolding on this base.

The scalar \(C_i\) is the original target quotient volume times
the integral of the real joint-harmonic coefficient against
\(\overline{e_i(h)}/e_i(1)\), with \(e_i\) the source projector.
We verify the real harmonic at this edge. Fix an infinite
place, let \(L\) be the doubled forward stem
\(2\lambda_j+1\) of Section~\ref{sec:marked-deep-separation}.
The doubled target parameter \(L'\) adds to this stem
the block \(-2w_{i+1}+t-2-2b\), \(0\le b<t-1\),
with positive signs. Here
\(w_j=\kappa_\tau+(j+1/2)\Delta\) in the indexing
of the grid and \(w=w_{i+1}\). The source and target
splitting weights are \(u/2-w,v/2-w\).
Both cross shifts are \(2w\). At tail stem index \(k-1+a\)
the common shifted entry is
\[
 \xi_a=\Delta-2w_{a+1}+1+2w
       =\Delta+1-2(a-i)\Delta .
\]
The ratio of the two signature signs there is
\((-1)^{\min(1,(a-i)_+)}=\operatorname{sgn}\xi_a\).
The head has positive shifted entries and unchanged
signs. The \(v-u=t-1\) inserted entries have positive
signature and shifted values
\(t-2,t-4,\ldots,2-t\). The common shifted entries
have modulus at least \(\Delta-1\). The gap between
opposite signature signs is therefore at least
\((\Delta-t-2)/2>500(u+v)^3+uv\) in the undoubled
parameters.

Use \(s_a,s'_b\) for the source and target signs.
In the oscillator the doubled source parameter is
\(-L\) and the target one is \(L'\).
After subtracting the vacuum exponents, the lowest
compact relative weights are
\[
 \begin{aligned}
 2R^{\rm wt}_b&=\xi_b-s'_b\left(\sum_{b'}s'_{b'}\operatorname{sgn}
                (\xi_b-\xi_{b'})+\sum_{a'}s_{a'}\right),\\
 2C^{\rm wt}_a&=-\xi_a+s_a\left(\sum_{a'}s_{a'}\operatorname{sgn}
                (\xi_a-\xi_{a'})+\sum_{b'}s'_{b'}\right).
 \end{aligned}
\]
Indeed apply \(\lambda+\rho-2\rho_K\) to the two
parameters and subtract the respective vacuum weights
\(-w+s'_b\sum_a s_a/2,\ w-s_a\sum_b s'_b/2\).
At matched indices, the contributions of an index
with the same sign of \(\xi\) cancel using
\(s'_a=s_a\operatorname{sgn}\xi_a\). For the opposite
sign they cancel using
\(\operatorname{sgn}(\xi_a-\xi_b)=\operatorname{sgn}\xi_a\).
The inserted-block contributions also cancel at
matched indices. At an inserted index the matched
terms cancel, and the signed sum of the other
inserted positions equals its shifted value.
It follows that \(R^{\rm wt}_a=-C^{\rm wt}_a\) at matched indices,
\(R^{\rm wt}_b=0\) at inserted indices, and
\(\operatorname{sgn} R^{\rm wt}_a=\operatorname{sgn}\xi_a\).

In each sign quadrant take the product, over positive
integers \(h\), of the minors on the matched indices
with \(|R^{\rm wt}_a|\ge h\), omitting empty factors. Compact dominance puts these indices in initial segments of
the decreasing compact orders for positive weights and of
the dual compact orders for negative weights. A compact raising
operator either kills a minor or duplicates an index
in it. The diagonal weights are the \(R^{\rm wt}_b,C^{\rm wt}_a\)
just computed. For each fixed first or second matrix index the polynomial
uses coordinates of a single oscillator sign. Thus mixed
derivatives with opposite signs and a common index vanish.
The matched diagonal monomial has nonzero coefficient.

The specified pair of compact types occurs once in the space of
joint harmonics by Howe's theorem; its highest line is therefore
spanned by this polynomial
\cite[Theorem~2.2(1) and Lemma~2.5]{PaulFirstOccurrence}.
For the discrete-series correspondence, remove the scalar determinant
twists and dualize the source as in
Section~\ref{sec:four-unitary-real-projections}. The source parameter in
\cite[Theorem~2.7(b)]{PaulFirstOccurrence} is then
\((\xi_a/2)_a\) in its two decreasing compact orders. Its entries
are half-integral since \(r=3^{\lceil\log_3(x^5)\rceil}\) is odd
and \(v-u=t-1\) is even, and
\(|\xi_a|/2\ge(\Delta-1)/2\ge t/2=(v-u+1)/2\).
The signature is preserved at the positive entries and reversed at
the negative entries. All \(v-u\) new entries are positive-sign
coordinates and form the inserted string from \((t-2)/2\) to
\((2-t)/2\) with step \(-1\). These are the hypotheses of the cited
correspondence for the given real groups. At each real place
\(\tau\), let \(P_{i,\tau}\) denote this polynomial,
\(e_{i,\tau}\) the source projector just used in \eqref{eq:display-tp1},
and \(\omega_\tau\) the Weil action. Set
\[
 Z_{i,\tau}=\int_{U(Z_0)(F_{0,\tau})}
       \langle P_{i,\tau},\omega_\tau(h,1)P_{i,\tau}\rangle
       \frac{\overline{e_{i,\tau}(h)}}{e_{i,\tau}(1)}\,dh .
\]
The source coefficient has the oscillator-side parameter \(-L/2\)
with the scalar-form convention above. The Gaussian pairing at a
positive Cartan factor and the two compact averages of
Section~\ref{sec:original-comparison-gaussian} give \(Z_{i,\tau}>0\). Hence
\[
 C_i=\operatorname{vol}([U(T)])\prod_{\tau\mid\infty} Z_{i,\tau}>0.
\]
The operator \(\mathcal V_i\) has the original vacuum weights away
from the prescribed support. The local lattice count of
Section~\ref{sec:marked-first-arrow-rallis}, with source rank
\(u\), gives \(O(q_w^u)\) neighbor choices of weight
\(q_w^{-v/2}\) at each place.

Here \(v/2-u\ge r\) for large \(x\).
Thus the sum of step weights is
\(O([E:\mathbb Q]\sum_{q\ge2}q^{-r})=o(1)\).
The sum of nonidentity word weights is \(o(1)\) by the geometric
series. This proves absolute operator-norm convergence and
injectivity of \(\mathcal V_i\). The series preserves the base
level and the real projector because it is spherical away from
the prescribed support and acts by finite translations.
By \eqref{eq:display-tp1}, on this fixed-type subspace at
\(K_Z(\mathfrak b)\) the adjoint satisfies
\[
 A_i^*A_i=\frac{C_i}{w_0\,|R_b|^{uv}}\,\mathcal V_i .
\]
The scalar is positive and the neighbor sum gives
\(\|\mathcal V_i-I\|_{2\to2}\le1/2\) for sufficiently large \(x\),
uniformly in the allowed levels. Hence
\[
 \|A_i y\|^2\ge\frac{C_i}{2w_0|R_b|^{uv}}\,\|y\|^2 ,
\]
so \(A_i\) is injective.

The first descent \(d_{i,0}\) is the adjoint return to the next
opposite base copy. To realize it with the original moduli, let
\(P_i\) be the upward joint harmonic and \(P_i^\flat\) the
opposite real edge harmonic. Conjugation of the Weil theta
kernel carries its residue datum \(\Psi\) to
\[
 \Psi_0(X)=\overline{\Psi(u_R^{-1}X)},\qquad
 u_R=u_0\bmod\mathfrak b .
\]
Here \(u_0\in\widehat{\mathcal O}_E^\times\) is the fixed unit
satisfying \(u_0\bar u_0=-1\) in the matrix reversal \eqref{eq:display-mr}.
The scalar \(c_i^{\rm op}\) in this conjugation is fixed
by the normalized theta functionals of the two opposite
bases.

The quotient Haar is carried to the same Haar.
Replace the conjugate polynomial by \(P_i^\flat\)
in the tested period using the fixed real edge convolution.
If its constant is \(k_i'\), the identity with the resulting
descent \(B_0\) is
\(\langle x,A_i y\rangle=\overline{c_i^{\rm op}}\,k_i'
\langle B_0x,j_{i+1}y\rangle\).
We use inner products linear in their second argument.
Thus the datum \(c_i^{\rm op}\overline{k_i'}\Psi_0\) gives
the exact adjoint. This identity uses the opposite-basis
conjugation and the real edge convolution of
Section~\ref{sec:marked-square-analytic-pairing}.
The conjugation and real replacement take place before
any residue expansion, so the initial adjoint datum is a
function on \(R_b\).

Let \(y^\flat\) be the return on the base. Then
\(\langle x,y^\flat\rangle=\langle A_i x,A_i y\rangle\).
For an integral base element \(k\), let \(k_b\) be its reduction
in \(\mathrm{GL}_u(R_b)\). Choose an integral target element with
reduction \(g_b=\operatorname{diag}(k_b,I_{v-u})\). In the marked
Schr\"odinger coordinates \(g_b^{-1}X_0 k_b=X_0\), and the
determinant character has modulus one.
Consequently the source and target translations intertwine
\(A_i\) up to that unit scalar. Pairing with all \(x\) shows
that \(A_i^*A_i\) commutes with the integral base action.
In particular \(y^\flat\) has the deep level when \(y\) does.
If \(y^\flat=0\), take \(x=y\) and use \eqref{eq:display-tp1} to conclude \(y=0\).

\subsection{The measured square and transposition}
\label{sec:deep-measured-square}

\sectionopening{In this subsection, we use the local return of Section~\ref{sec:deep-first-column-return} in the measured square.}

At the square \((i,n)\), the kept ranks are \(d_{n+1},d_{n+1}\)
and the other ranks are \(d_n,d_{n+2}\). The exchange defect
is \(t-1\). The stem sign with excess parameter \(a_*\) at
\((o,j)\) is
\((-1)^{o+a_*+\min(j,(a_*-o)_+)}\).
Passing from the kept pair to the other pair leaves both signs
unchanged if \(a_*\le i+n+1\). Otherwise the two changed signs
were opposite, so the negative count is preserved. The common
negative count \(q_-\) satisfies
\(q_-\le2(r+1)<d_{n+1}\). The quotient character is
\[
 \nu=\mu^0_{i+n+2}/\mu^0_{i+1}
        =(\upsilon^{-\Delta}\chi_M)^{n+1}.
\]
Its inverse has positive weight \((n+1)\Delta\), and
\(d_{n+1}\le(n+1)\Delta\).

At the marked split places its
inverse tame part is the inflation of \(\chi_M^{-(n+1)}\),
nontrivial by \(1\le n+1\le m\), and elsewhere it is
unramified. The forward and opposite left-pair factors at
ranks \(p,q\), \(p+q=2d_{n+1}\), have product
\[
 \mu^0_{i+n+2}\upsilon^{\lceil p/2\rceil}
       (\mu^0_{i+1})^{-1}\upsilon^{\lfloor q/2\rfloor}
           =\nu\upsilon^{d_{n+1}} .
\]
The first adds the center \(-w_{i+n+2}\). For the left pair,
pass to the opposite form and add the center \(-w_{i+1}\).
Conjugating both parameters replaces the old determinant
exponent at rank \(h\) by \(h\) minus that exponent,
giving the floor on the left pair.

The character of positive infinity weight to which
Section~\ref{sec:marked-partner-period} applies is \(\nu^{-1}\).
Its splitting character on the kept space is therefore
\((\nu^{-1})^{-1}\upsilon^{d_{n+1}}=\nu\upsilon^{d_{n+1}}\).
Together with the rank, signature and real edge calculations,
this gives the measured period on this square. Its ratio is \(k_{i,n}/c_{i,n}\),
where \(c_{i,n}\ne0\) is the measured partner scalar and
\(k_{i,n}\) comes from the real pairing of the four harmonic
vectors. The real replacement is the one in
Section~\ref{sec:marked-square-analytic-pairing}.

We prove that the point extends over \(R_b\).
In the decomposition \(b_1,a\) of the full matrix, invertible
blocks \(Y_1,X_2\) in the first \(b_1\) columns of a matrix and
the last \(a\) covectors of its inverse give
\[
 X_2^{-1}X_1=-Y_2Y_1^{-1},\qquad
 \det k=\det Y_1/\det X_2 .
\]
These follow by block elimination over each finite local ring.
Jacobi's complementary minor identity makes invertibility
of either square block equivalent to invertibility of the other.
For fixed \(s\), use the determinant-character weighted
indicators of \(X_2^{-1}X_1=s=-Y_2Y_1^{-1}\) in the
partner period. Covariance cancels the character on the two
invertible blocks. Thus the respective point values are
multiplied by \(|\mathrm{GL}_a(R_b)|\) and
\(|\mathrm{GL}_{b_1}(R_b)|\). Here only invertible blocks
contribute. The argument uses finite groups over \(R_b\)
itself and requires no Gauss sum with a primitive
multiplicative character at the deep power.

For the actual square let \(a_*=d_n\), \(d_+=d_{n+1}\),
and \(b_*=t-1\). In the order \(d_+,a_*,b_*\) the two
arguments are
\[
 Y=\begin{pmatrix}-\eta\\ I_{a_*}\\0\end{pmatrix},
 \qquad
 X=\begin{pmatrix} I_{d_+}&\eta&s\\0&0&I_{b_*}\end{pmatrix}.
\]
They are obtained by choosing the common graph parameter
\(\binom{\eta}{0}\) in the order \(a_*,(d_+,b_*)\) and
applying the determinant-one shear with off-diagonal block \(s\).
The point extension therefore uses the new descent datum
\[
 p^+\begin{pmatrix}\eta&s\\0&I_{b_*}\end{pmatrix}
      =p(-\eta)|R_b|^{-d_+b_*},
 \qquad p^+=0\text{ on the other matrices}.
\]
Indeed the shear fixes the tested covector value by covariance.
Average over \(s\) and sum over \(\eta\) with
weight \(p(-\eta)\). Starting with the adjoint datum above
and applying this recursion gives descents \(d_{i,n}\)
with the measured identity
\[
 w_n a_{i+1,n}d_{i,n}
       =(k_{i,n}/c_{i,n})w_{n+2}d_{i,n+1}a_{i,n+1}.
 \tag{TP2}\label{eq:display-tp2}
\]

\indent{\it Injectivity and transposition.}
Write \(X_{i,h}\) for \(h\) weighted forward arrows in sequence \(i\)
and \(X_{i,0}=I\). Iterating \eqref{eq:display-tp2} gives
\[
 \begin{aligned}
 X_{i+1,h}d_{i,0}a_{i,0}
  &=\alpha_{i,h}d_{i,h}X_{i,h+1},\\
 \alpha_{i,h}
  &=\frac{w_{h+1}}{w_0w_1}
       \prod_{0\le n<h}\frac{k_{i,n}}{c_{i,n}} .
 \end{aligned}
 \tag{TP3}\label{eq:display-tp3}
\]
Indeed \(\alpha_{i,0}=w_0^{-1}\). Multiplying by
\(w_h a_{i+1,h}\) on the left and using
\(X_{i,h+2}=w_{h+1}a_{i,h+1}X_{i,h+1}\) gives
\(\alpha_{i,h+1}=\alpha_{i,h}(k_{i,h}/c_{i,h})w_{h+2}/w_{h+1}\). If \(X_{i,h+1}j_i y=0\), \eqref{eq:display-tp3} makes
\(X_{i+1,h}j_{i+1}y^\flat=0\). Induction on the
length of the chain, starting with \(X_{i,0}=I\)
and using the injective return, proves \(y=0\).
In particular the full true forward chain \(F=X_{0,m}\)
is injective on the original deep base. This implication
only uses \eqref{eq:display-tp2} in its displayed direction.
One may now also deduce nonvanishing of the real factors used
there. The good subspace of \(W\) has positive dimension by
Section~\ref{sec:marked-span-proof}, so
\eqref{eq:deep-separation-condition} gives \(W_Z\ne0\).
For a nonzero forward base vector \(y\), the return
\(y^\flat=A_i^*A_i y\) is nonzero. Thus
\(X_{i+1,h}j_{i+1}y^\flat\ne0\) for each admissible
\(i,h\), and \eqref{eq:display-tp3} forces
\(\alpha_{i,h}\ne0\). Its product formula gives
\(k_{i,n}\ne0\) for all the factors occurring there.

On every forward edge of \(F=X_{0,m}\), the residue point is the
specified inclusion matrix. Its left and right translations by the two
principal subgroups at \(\mathfrak b\) fix this matrix. Their determinant
character is one, since it factors through the marked tame
reduction. Thus each forward and transposed arrow has the
asserted principal level on the target. Edgewise
transposition of the same kernel, against the original
quotient measures, with the source weight \(w_j\) on both
directions, gives
\[
       \int_{[Z_m]} (F y)\phi
          =\int_{[Z_0]} y(\Theta^\flat\phi).
 \tag{TP4}\label{eq:display-tp4}
\]
The transpose here is bilinear and has the conjugate
endpoint types. If \(z\in\mathcal H_0\) is perpendicular
to its image, take \(y=\bar z\) and
\(\phi=\overline{F\bar z}\in\mathcal H_m\).
Then \eqref{eq:display-tp4} gives \(\|F\bar z\|^2=0\). Injectivity gives \(z=0\).
The fixed-type fixed-level spaces are finite dimensional,
so \(\Theta^\flat:\mathcal H_m\to\mathcal H_0\) is onto.

\subsection{The first-path array}
\label{sec:deep-first-path-array}

\sectionopening{In this subsection, we write the finite array for the transposed lift of Section~\ref{sec:deep-measured-square}.}

Use the point \(\omega\) from Section~\ref{sec:marked-deep-separation}.
Let \(R_0(\xi)=\mathcal O_E/(\pi_M Q(\xi))\) and
\(R_\xi=\mathcal O_E/(\mathfrak b Q(\xi))\).
The false first column uses its original twist and \(R_0(\xi)\).
The true first column uses the trivial twist and \(R_b\).
Both can be read on \(R_\xi\), since the reduction maps
\(R_\xi\to R_0(\xi),R_b\) are onto. Indeed, with
\(R_Q=\mathcal O_E/Q(\xi)\), the Chinese remainder theorem
gives \(R_\xi=R_b\times R_Q\). On the true half the map is
projection onto \(R_b\). On the false half it is reduction
of each old prime power to its residue field and the identity
at the new places, so its kernel is nilpotent. Pullback of an
edge datum from either quotient is the same adelic datum:
its value on an integral matrix depends on exactly the indicated
class, and it has zero value off the integral box at the marked
places. At the extra places on the true side the pulled-back
value on the integral box is constant, hence is the vacuum.

For a tuple \(S\) of matrices on the two first columns put
\[
 P_0(S)=\prod_{\substack{z\in\{0,1\}\\0\le i<m}}
           \mathbf 1_{\{\bar S_{z,i}=\iota_{z,i}\}},
\]
where \(\iota_{z,i}\) is the original inclusion matrix, and the
bar denotes reduction to the ring of that column.
Put \(D_{z,i}\) for the group order at the source of that
column edge over \(R_0(\xi)\) or \(R_b\), respectively.
Let \(T_{z,i}(S_{z,i})\) be the unweighted transposed
point lift at \(S_{z,i}\) over \(R_\xi\).

Pullback and expansion in the indicators of individual
matrices give the weighted arrow exactly as
\[
 D_{z,i}\sum_{S_{z,i}}\mathbf 1_{\{\bar S_{z,i}=\iota_{z,i}\}}
                         T_{z,i}(S_{z,i}).
\]
The matrices in a tuple are independent choices on disjoint
edges. Multiplying the two chains and using bilinearity of
the diagonal period at \(\omega\) gives
\[
 \left(\prod_{z,i<m}D_{z,i}\right)
                        \sum_S P_0(S)\mathcal P_\omega(S;y',\eta).
 \tag{TP5}\label{eq:display-tp5}
\]
Here \(\mathcal P_\omega(S;y',\eta)\) is the original diagonal
pairing of the two unweighted transposed point chains, at the
same real \(\omega\), of the false-terminal dual form \(y'\) and
true-terminal form \(\eta\in\mathcal H_m\).

Write \(G_{z,i}\) for the invertible group in the node's rank
over \(R_\xi\). Set \(L_{0,i}=\{1\}\) and
\(L_{1,i}=\ker(G_{1,i}\to\mathrm{GL}_{d_i}(R_b))\). Use the
finite set
\[
                  \mathcal C=\prod_{z,i<m}G_{z,i}/L_{z,i}.
\]
Choose representatives, with identity at the terminal nodes.
In the acting family \(g(c)\) replace the representative at
the true bottom node by the block sum of the false bottom
representative and \(1\). The unused coset coordinate is still
counted in \(\mathcal C\).

For an edge \(e:p\to q\), put
\((S^g)_e=g_q^{-1}S_e g_p\). Let \(\chi(g)\) be the product
of the edge characters at \(\det(g_q)/\det(g_p)\), using
the characters of their respective columns. The finite Weil
action on the original boxes gives
\[
 \mathcal P_\omega(S^g;y',\eta)
                  =\chi(g)\mathcal P_\omega(S;y',\eta)
\]
for all admissible families \(g\). Indeed choose integral
lifts of these invertible matrices at each node. Moving a lift
through the transposed edge contributes its determinant
character and replaces the edge matrix by \(g_q^{-1}S_eg_p\).

Every interior group translation cancels between the adjacent
edges. The bottom translations match by the block relation,
commute with \(\omega\), and disappear by right invariance
of the diagonal quotient measure. At the two ends the
translations fix the endpoint forms by their stated levels.
All these equalities hold at the given marked finite points.

Set
\[
                         P_1(S)=\sum_{c\in\mathcal C}
                         \chi(g(c))P_0(S^{g(c)}).
\]
This array has the required covariance
\(\chi(g)P_1(S^g)=P_1(S)\). To see this, use
\((S^g)^h=S^{gh}\) and send \(c\) to \(gc\). The representative
of \(gc\) differs from \(g\,g(c)\) by the node-level subgroups
on the right. These latter groups fix \(P_0\) and have trivial
character, since they reduce to identity in the ring of their
column. At the true bottom node the discrepancy is identity
by the block relation and \(L_{0,0}=\{1\}\).

This also verifies
independence of representative choices. By reindexing \(S\)
in each summand and using the preceding period covariance,
\[
       \sum_S P_1(S)\mathcal P_\omega(S;y',\eta)
             =|\mathcal C|\sum_S P_0(S)\mathcal P_\omega(S;y',\eta).
\]
Each entry contains at most \(|\mathcal C|\le E_\xi^{2m}\)
roots of unity, where \(E_\xi\) bounds the number of residue
matrices at the allowed grid ranks. If an entry is nonzero,
some translate has nonzero indicator.

Fix such a translate \(g\). On a false edge \(e:p\to q\), let
\(\pi\) project onto the first \(\operatorname{rk}(p)\) coordinates
and put \(C=\pi g_q^{-1}S_e g_p\). Then \(C\equiv I\) over
\(R_0(\xi)\). The reduction \(R_\xi\to R_0(\xi)\) has nilpotent
kernel, so \(C\) is invertible over \(R_\xi\). In the original
coordinates the left inverse is
\[
          (g_p C^{-1}\pi g_q^{-1})S_e=I.
\]

Let \(n_i=r+it\) be the rank at the false first column's
node \(i\). Its factor in \(|\mathcal C|\) is
\(|\mathrm{GL}_{n_i}(R_\xi)|\), while the true factor is the
order over \(R_b\), by onto reduction. The order over
\(R_0(\xi)\) divided by the order over \(R_\xi\) is
\((|R_0(\xi)|/|R_\xi|)^{n_i^2}\).
Indeed a matrix is invertible if and only if its image is,
and each matrix has a fiber of size
\((|R_\xi|/|R_0(\xi)|)^{n_i^2}\).
Thus the ratio of the product in \eqref{eq:display-tp5} to \(|\mathcal C|\)
is the fixed positive number
\[
             A_{\rm col}=
              \prod_{i<m}\left(\frac{\mathrm{Nm}(\pi_M)}
                                  {\mathrm{Nm}(\mathfrak b)}\right)^{n_i^2}.
 \tag{TP6}\label{eq:display-tp6}
\]

For \(\eta\in\mathcal H_m\), take \(r_0\eta\) to be the Riesz
representative on the marked base \(W\) of the restriction
\(\bigl(\Theta^\flat\eta\bigr)((h\oplus1)(\omega,1))\).
Use Hermitian pairings for the Riesz representative.
Take a test \(v\) of the real type of \(W\) and level
\(K_V(\pi_MQ(\xi))\), and pair with its conjugate in the
bilinear integral. Its average at \(K_V(\pi_M)\) belongs
to \(W\), since the finite average preserves the real type.
For \(k\in K_V(\pi_M)\) write \(k=k_bk'\), where \(k_b\)
is supported at the original places and their conjugate
places, and \(k'\) is the identity there. Because the twist
support is disjoint from these places, \(k_b\) fixes every
test of level \(K_V(\pi_MQ(\xi))\).

The component \(k'\)
lies in \(K_V(\mathfrak b)\), so its block embedding fixes
the true function of deep level, and it commutes with \(\omega\).
The restriction paired with \(v\) therefore equals the
restriction paired with its average. Apply the Riesz
identity in \(W\) to that average, and remove the average
from the pairing with \(r_0\eta\), which has the base level.
The image of \(r_0\) is all \(W\) by \eqref{eq:display-tp4} and separation.
The bilinear transpose of the false chain against \(y'\)
is the conjugate of a test of the required real type.
It has the required source level, since the principal
groups fix the point data on both ends.
Applying \(r_0\)'s identity and \eqref{eq:display-tp5}--\eqref{eq:display-tp6} yields
\[
 \int_{[Y_m]} y'(h)(T_\xi r_0\eta)(h)\,dh
          =A_{\rm col}\sum_S P_1(S)\mathcal P_\omega(S;y',\eta).
 \tag{TP7}\label{eq:terminal-transpose-restriction}
\]

\subsection{Transport across the consecutive squares}
\label{sec:deep-transport-arrays}

\sectionopening{In this subsection, we transport the arrays of Section~\ref{sec:deep-first-path-array} through the marked squares.}

Parameterize each half path from its definite endpoint by right
and down steps toward a common diagonal node \((j,j)\),
recording the true half with its coordinates transposed.
At a square fix all residue matrices on unchanged edges.

In the ordered direct sum of the two kept node spaces the
old two edge blocks form a column \(Y\) and the new blocks
a covector \(X\). Their sizes are the ranks of the removed and
added node, respectively. At an off-diagonal square there
is no line variable. At a diagonal square write \(v\) for
the removed column of the line and \(v'\) for the new covector.
In the prescribed covector and column coordinates define
\[
 P^{\rm F}(Y,v')=\sum_v \psi(\operatorname{tr}(v'v))P_{\rm old}(Y,v).
 \tag{TP8}\label{eq:display-tp8}
\]
The sum for an off-diagonal turn has the one zero line
coordinate and is the old value. The character \(\psi\)
is the one in the line reversal below.

Here is the matched finite array for the marked partner
comparison of Section~\ref{sec:marked-partner-period}.
For a completion \(k\) in the general linear group of the
kept direct sum, write \(Y\) for its first columns and
\(X\) for the complementary covectors of \(k^{-1}\). Define
\[
 P_{\rm new}(X,v')=\chi(\det k)P^{\rm F}(Y,v')
 \tag{TP9}\label{eq:display-tp9}
\]
and set it equal to zero for covectors admitting no completion.
This is independent of the completion: another completion
with the same inverse covectors has the first columns \(Yg\),
where \(g\) is invertible on \(\ker X\), and its determinant
is multiplied by \(\det g\).

Indeed the change of basis of
the two completions has block form
\(\begin{psmallmatrix}g&*\\0&I\end{psmallmatrix}\).
The old path covariance at the removed node gives
\(P^{\rm F}(Yg,v')=\chi(\det g)^{-1}P^{\rm F}(Y,v')\);
that node acts on \(Y\) on the right and fixes the line
coordinate and the retained edges. Call an edge vertical when it changes the second index
on the false half or the first index on the true half, in
the coordinates of \(n_z(a,b)\) below. The left-inverse
condition on vertical edges also holds at \(\xi=1\).
At every turn at least one old block is vertical.
If \eqref{eq:display-tp8} is nonzero, some old summand is
nonzero, hence that block has a left inverse. If the old
edge has an extra line column, restrict its left inverse
to the retained columns and project to their coordinates.
Over each local factor of \(R_\xi\), complete the residue
columns of \(Y\) to a basis and lift the extra columns.
The resulting determinant is a unit in that factor. The
Chinese remainder theorem assembles these completions into
one \(k\), allowing a different pivot minor at each place.

The node covariance of \eqref{eq:display-tp9} follows by the same change
of completions. Explicitly, the retained-node block
element \(G\) and the new-node element \(h\) change
\(X\) to \(h^{-1}XG\). One may replace \(k\) by
\(G^{-1}k\,\operatorname{diag}(1,h)\), so that \(Y\)
changes to \(G^{-1}Y\) and the determinant acquires
\(\det h/\det G\). At a diagonal turn the action on the
old column and new covector of the line is inverse at their
common subdiagonal node.

Changing \(v\) in \eqref{eq:display-tp8} therefore
preserves \(\operatorname{tr}(v'v)\).
In detail, let \(\chi_1,\chi_2\) be the characters of
the two old edges, with target determinants \(d_1,d_2\).
The removed node determinant is the same on its line
extension. Thus \(\chi=(\chi_1\chi_2)^{-1}\).
If \(C_w\) is the product from the retained edges, the Fourier
value after the move with the removed element equal to the
identity is multiplied by \([C_w\chi_1(d_1)\chi_2(d_2)]^{-1}\).

Write \(d_h=\det h\). The completion contributes the factor
\(\chi(d_h/(d_1d_2))\). Opposite edges have equal
characters, so the new edge-character product is
\(C_w\chi_2(d_h/d_1)\chi_1(d_h/d_2)\), which cancels
the product of these two factors. Thus the new array
has the required covariance. Each new vertical block is opposite
a split injective old block. Over each residue field, if the
projection of \(Y\) into one retained summand is injective,
then its image intersects the other retained summand
trivially.

Since \(\ker X=\operatorname{im}Y\), \(X\) on
this other summand is injective. Lifting the resulting
minor over the finite local factors makes this a split
injection over \(R_\xi\). If the new edge also contains
the covector \(v'\), extend the left inverse by zero on
that coordinate. The retained edges keep their support conditions. Each new entry has at most as many
root-of-unity terms as the old bound times the number of
choices of \(v\), which is at most \(V_\xi\).

For half \(z=0,1\), the rank at \((a,b)\) is
\(n_z(a,b)=r+z+(t+z)a+(t-z)b\).
The opposite sums give the same even rank \(N\), and
the integrated ranks differ by \(2t\). With \(s=m-b+z\),
both negative counts are
\(\lfloor s/2\rfloor+\lfloor(s-1)/2\rfloor=m-b-1+z\),
so \(2q+2\le N\). The product character before inversion is
\(\mu^0_{a+1}\mu^0_{b+1}\xi^h\),
where \(h=b+1\) on the false half and \(h=a+1\) on the
true half. Its inverse has weight at least \(\Delta\ge N/2\).
The old tame character is \(\chi_M^{a+b+2}\) with
\(2\le a+b+2\le2m\), and the new one is \(\xi^h\)
with \(1\le h\le m\). Each is nontrivial at its marked
places, including after inflation to the deep old powers.
For the edge of index \(a\) at rank \(p\) and the edge of index
\(b\) at rank \(q'\), the ordered exponents of the splitting character are
\[
 \left(\left\lfloor\frac{p+1-z}{2}\right\rfloor,
       \left\lfloor\frac{q'+z}{2}\right\rfloor\right),
 \qquad p+q'=N.
\]
Their sum is \(N/2\), since \(N\) is even. The reflected square
uses \(z=1\) and \((a,b)=(j,i)\), so both halves use \(h=j+1\). The same
square calculation applies at \((j,j)\) before the line flip.

Fix a square \(s=(i,j)\) and the unchanged edge matrices. In the recorded coordinates of
either half the retained nodes are \(W_1=(a,b+1)\) and
\(W_2=(a+1,b)\). The removed and added nodes are
\(V'=(a,b)\) and \(V=(a+1,b+1)\).
Write \(L_B\) for a point lift and \({}^{\mathsf t}L_B\) for
its transpose under the bilinear period pairing. In the notation
\(Y=\binom{Y_1}{Y_2}\) and \(X=(X_1\ X_2)\), the matched
operator identity of Section~\ref{sec:four-unitary-real-projections},
obtained from \eqref{eq:marked-square-paired-period}, gives
\[
\begin{aligned}
 &\sum_Y P^{\rm F}(Y,v')\,
        \lambda\bigl(L_{Y_2}{}^{\mathsf t}L_{Y_1}f\bigr)\\
 &\hspace{1em}=\frac{k_s}{c_{{\rm sq},s}(\xi)}
     \sum_X P_{\rm new}(X,v')\,
        \lambda\bigl({}^{\mathsf t}L_{X_2}L_{X_1}f\bigr).
\end{aligned}
\]
Here \(f\) is the incoming form on \(W_1\).
For an off-diagonal square, \(\lambda\) is the remaining path from
\(W_2\) followed by the bilinear diagonal pairing with the unchanged
half. That half occupies the second argument when \(i<j\) and the
first when \(i>j\). The false form is already of the conjugate type.
The original quotient measures enter in all four lifts. Thus
\(c_s=c_{{\rm sq},s}\) off the diagonal and \(k_s\) depends only
on the real edge data. On the diagonal the same identity applies
to the two blocks with \(v'\) fixed.

The square rank defect is \(t\); the square law is
evaluated at the same determinant shifts and common
Haar as in the marked comparison. Write
\[
 S_\xi=S_M\cup\operatorname{supp}Q(\xi),\qquad
 \nu_{ij,\xi}
 =\bigl(\mu^0_{i+1}\mu^0_{j+1}\xi^{j+1}\bigr)^{-1},\qquad
 T_{ij}(\xi)=\prod_{k=1}^t
 \frac{|L^{S_\xi}(k,\nu_{ij,\xi})|}
      {|L^{S_M}(k,\nu_{ij,1})|}.
\]
Here each incomplete base-change series omits the indicated
places and their conjugates, as in
Section~\ref{sec:marked-partner-period}.
The ratio of the two partner factors
\(M_{\nu_{ij,\xi}}(t)/M_{\nu_{ij,1}}(t)\) gives
\[
 \frac{|c_{{\rm sq},s}(\xi)|^2}{|c_{{\rm sq},s}(1)|^2}
  =\mathrm{Nm}(Q(\xi))^{t^2}\,T_{ij}(\xi)^2.
 \tag{TP10}\label{eq:display-tp10}
\]
The fixed product of the old residue cardinalities cancels in this ratio.
The appearance of \(Q(\xi)\) only to \(t^2\) uses that
the conductor factor is a product over the support,
and the new support is squarefree. Thus \eqref{eq:display-tp10} also
holds with the deep old powers in \(R_\xi\).

At the diagonal \(j\), the two intermediate spaces are
identified in their chosen coordinates. Give this space
rank \(n_j=r+(2j+1)t\). The old and new lines have signs
\(-\epsilon\) and \(\epsilon\), \(\epsilon=(-1)^{j+1}\).
Choose the finite idele \(t_\xi\) equal to one off the
marked support with
\(t_\xi\widehat{\mathcal O}_E=\mathfrak b Q(\xi)\widehat{\mathcal O}_E\).
If \(\alpha_f\) is the fixed finite Weil scale, the old and new finite
line points are \(u_\xi^j,u_\xi^{j+1}\) for
\(u_\xi=\overline{t_\xi\alpha_f}/(t_\xi\alpha_f)\).
In the original sign coordinates the polynomial reversal is
\(X_{v,i,1}\mapsto -\epsilon s_i X_{v,1,i}\), where \(s_i\)
are the intermediate signs.

In fact the Hermitian adjoint
transposes and conjugates, while reversing the line changes
its sign and thus the conjugation in the holomorphic Fock
coordinate. The Gaussian is unchanged. Let \(u_0\) be the
fixed finite norm-minus-one unit and \(c_0=u_0^\epsilon\).
On the self-dual coordinates use
\[
 \psi(\operatorname{red} z)=
   \psi_f\!\left(j_{\rm W}\,\alpha_f\overline{\alpha_f}
                         (-\bar c_0)z/t_\xi\right).
\]
The integral box shifts by \(v/t_\xi\) and the line dilation
changes it to \((X-v)/t_\xi\) integral.

Its squared Weil
Jacobian is \(|R_\xi|^{n_j}\). The conjugate-place
Heisenberg displacement gives the multiplier
\(\psi(\operatorname{tr}(v'v))\) on the reversed integral box.
Thus the line kernels are related by an unnormalized finite
Fourier sum with scalar \(c_{\rm line}(\xi)\) of squared modulus
\(|R_\xi|^{-n_j}\). More precisely, the rational Hermitian
transpose identifies the rational summation spaces.
In the finite bases it has scalar
\(-c_0\alpha_f/\overline{\alpha_f}\). Conjugating the line
dilation adds the factor \(\overline{\alpha_f}/\alpha_f\)
on the group argument, giving \(u_\xi\) between the two
line points. The transport of the normalized theta functional has unit
modulus. For the determinant phases put \(u=\upsilon|_{U(1)}\)
and set
\[
 H_j(a)=\mu^0_{j+1}u^{\lceil a/2\rceil},\qquad
 V_j(a)=\mu^0_{j+1}\xi^{j+1}u^{\lfloor a/2\rfloor}.
\]
The ranks \(h_j=r+2jt\) and \(h_{j+1}\) are odd, so
\(H_j(h_j+1)=H_j(h_j)\) and
\(V_j(h_{j+1}+1)=u V_j(h_{j+1})\).
With \(k=u_\xi^j\) the determinant factors on the two
products are
\[
 \frac{H_j(h_j)(\det g_{\rm mid})}
      {H_j(n_j)(k\det g_{\rm old})},
 \qquad
 \frac{V_j(n_j)(ku_\xi\det g_{\rm new})}
      {(u V_j(h_{j+1}))(\det g_{\rm mid})}.
\]

They are exactly the true-edge factors by the parity
identities. Reversing the column replaces its character
\(H_j(n_j)\) by \(H_j(n_j)^{-1}u^{n_j}\).
The other character is already \(u\). Thus the
ratio to the required line kernel on the new side is
\[
 \frac{H_j(n_j)^{-1}u^{n_j}}{V_j(n_j)}(ku_\xi)
   = \bigl((\mu^0_{j+1})^{-2}\xi^{-(j+1)}\bigr)(ku_\xi).
\]
This factor has complex absolute value one at the fixed line point.
It is part of \(c_{\rm line}(\xi)\). The coefficients of the finite
sum in \eqref{eq:display-tp8} are the values of \(\psi\).
Permuting the block and line coordinates preserves the quotient Haar. The normalized restriction of additive Haar to the integral
box induces uniform probability measure on the finite quotient
modulo \(t_\xi\). The sum in
\eqref{eq:display-tp8} uses counting measure. In the finite
pairing the annihilator of the integral box is
\(t_\xi\widehat{\mathcal O}_E\) by self-duality and the
unit \(-\bar c_0\). In particular the finite pairing is perfect:
for columns \(v,w\in R_\xi^{n_j}\),
\[
 \sum_{v'\in(R_\xi^{n_j})^\vee}
       \psi\bigl(v'(v-w)\bigr)=|R_\xi|^{n_j}\mathbf 1_{v=w}.
\]
Indeed a nonzero coordinate of \(v-w\) generates a nonzero
ideal on which the primitive character is nontrivial, so the
corresponding sum vanishes by translation. For fixed \(\xi\) take a cyclotomic field containing the values
of the additive character and of the residue determinant characters
at all the turns. The matrix \(F_{v',v}=\psi(v'v)\) satisfies
\(\overline F^{\mathsf t}F=|R_\xi|^{n_j}I\) in this field.
At a coefficient embedding \(\iota\) the first matrix is read by
\(\iota\circ c\), the second by \(\iota\). The unitary reversal
supplies the reciprocal scalar in \(|c_{\rm line}(\xi)|^2\).
Since \(R_\xi=R_b\times\prod_{w\in Q(\xi)}k_w\),
\[
 \frac{|c_{\rm line}(1)|^2}{|c_{\rm line}(\xi)|^2}
      =\left(\frac{|R_\xi|}{|R_b|}\right)^{n_j}
      =\left(\prod_{w\in Q(\xi)}q_w\right)^{n_j}.
\]
The common old factor cancels even when \(\ell\mid |R_b|\);
the displayed rational integer is a unit whenever
\(\ell\nmid q_\xi\).

For the measured diagonal exchange apply the two seesaws on
the intermediate groups. On the old side the true-edge datum
is the product of its original false block indicator and its
line-column indicator. On the new side the factorization
is into the false block and the line-covector indicator.
The factorizations have the actual line points just computed.

Both seesaws use the original quotient measures. Write
\(x=(\xi,y',\eta)\) for the entire triple, \(z\) for the
fixed real point of the intermediate group, and \(p\) for
a complex polynomial in the archimedean line variables. Denote by
\(\mathcal C_{z,p}(x)\) and \(\mathcal B_{z,p}(x)\) the old
column and new covector periods with this line weight.
Write \(S\) and \(\widetilde S\) for the false and true
intermediate spaces of rank \(n_j\), and \(s_j:U(\widetilde S)\to U(S)\)
for their fixed reindexing. In both finite sums the pairing with
the two incoming block forms \(f_+,f_-\) is
\[
 \int_{[U(\widetilde S)]}
     K(g)\,f_+(g)\,f_-\bigl(s_j(g)(z,1)\bigr)\,dg .
\]
Here \(K(g)\) is the column or covector line kernel evaluated at
\(s_j(g)\), with the finite line point \(u_\xi^j\) or
\(u_\xi^{j+1}\), respectively. The same quotient Haar and the same
real translate \(z\) occur term by term. The line point is fixed
throughout the integration. Summing with the old or new array
gives \(\mathcal C_{z,p}\) or \(\mathcal B_{z,p}\), respectively.

Suppose that the new path period at every real point is
a scalar multiple of a function \(\Xi(x)\), with the same
scalar for all \(x\) at that point. The new seesaw implies,
for each \(z,p\), that
\(\mathcal B_{z,p}(x)=\beta(z,p)\Xi(x)\) for all \(x\).
Here are the details of the passage to real tests. Fix
the line polynomial \(p\) first. For a polynomial \(A\)
on the false block, the product \(A p\), in the reindexed
orthogonal blocks, gives the whole-edge kernel whose
product factorization is the false block kernel of \(A\)
times the line kernel of \(p\). The residue point datum
on the whole edge is the product of the two point
indicators on those blocks. Substituting this identity
and applying Fubini turns the seesaw double integral into
an average of new path periods. The averaging function
is the compactly supported real smoothing for \(A p\)
on that edge, as constructed in
Section~\ref{sec:marked-square-analytic-pairing}.

It depends on the fixed real data. The finite sums stay
inside the average. If \(\Xi(x_0)\ne0\), the proportionality
coefficient at each averaging point is the period there
at \(x_0\) divided by \(\Xi(x_0)\). It is integrable against
the smoothing function by the same fixed-triple bound.
If \(\Xi=0\), the average vanishes. In either case the
integrated expression belongs to \(\mathbb C\Xi\) for every
\(A\).

To pass to the actual real translate of the joint
harmonic, regard each summed double integral as a
continuous linear functional of its real Fock vector.
For fixed \(x\) this follows from the moment estimates
of Section~\ref{sec:marked-square-analytic-pairing} and
rapid decrease against the fixed moderate line kernel.
Only finitely many residue terms occur for fixed \(x\).
If \(\Xi(x_0)\ne0\), a family of such integrals \(F_v(x)\)
is in \(\mathbb C\Xi\) precisely when
\[
       \Xi(x_0)F_v(x)-\Xi(x)F_v(x_0)=0\qquad\text{for all }x.
\]
Each of these equations is continuous in the real
vector \(v\). If \(\Xi=0\), use the equations \(F_v(x)=0\).
Polynomial density in the moment topology then proves
the assertion for the real translate. In particular
\(\beta(z,p)\) is independent of every component of \(x\).

The line Fourier law gives \eqref{eq:display-tp8}. For each fixed new
finite covector and each tuple on the unchanged edges,
apply \eqref{eq:display-tp9} and the measured partner identity to the
false block. The archimedean coefficient \(k_s\) is the fixed
one of that square and the line reversal \(p\mapsto\tau p\)
depends on its signed real coordinates only. The measured
square denominator \(c_{\rm sq}(\xi)=c_{{\rm sq},(j,j)}(\xi)\) and the Fourier
scalar \(c_{\rm line}(\xi)\) are independent of the finite
covector and the unchanged edges. Summing the resulting
identities gives
\[
 \mathcal C_{z,p}(x)
   =\frac{k_s c_{\rm line}(\xi)}{c_{\rm sq}(\xi)}
                         \mathcal B_{z,\tau p}(x)
   =k_s\beta(z,\tau p)\frac{\Xi(x)}{c_s(\xi)},\qquad
 c_s(\xi)=\frac{c_{\rm sq}(\xi)}{c_{\rm line}(\xi)} .
\]
Thus \eqref{eq:display-tp10} and the line norm give
\[
 \frac{|c_{(j,j)}(\xi)|^2}{|c_{(j,j)}(1)|^2}
   =\mathrm{Nm}(Q(\xi))^{t^2+n_j}\,T_{jj}(\xi)^2 .
\]

For the old seesaw, products \(A p\) in the false block
and old line variables span all the whole-edge polynomials.
Each product has the factorization into the two block point
indicators and the two real polynomials on those blocks.
Use Fubini and the compactly supported real smoothing
for its false polynomial \(A\) to express the tested
old integral as an average of the summed
\(\mathcal C_{z,p}(x)\). The averaging preserves the common
proportionality to \(\Xi(x)/c_s(\xi)\). The same continuous
equations, now on the old side and with this function of
\(x\), extend the assertion to the actual translated
whole-edge harmonic. This proves that at every fixed
real point the old path period is proportional to
\(\Xi(x)/c_s(\xi)\) by one scalar for all triples.
The off-diagonal turn has this property directly by its
tested square identity.

\subsection{Composition and terminal measure}
\label{sec:deep-terminal-measure}

\sectionopening{In this subsection, we compose the transports of Section~\ref{sec:deep-transport-arrays} and retain the original terminal measure.}

For a pair of paths ending on the diagonal at \(j\), take
the cells in the \(j\)-by-\(j\) diagonal square, together
with the cells to the left of each down step in both halves,
reflecting the true half. A down step at horizontal
coordinate \(a\) across sequence \(b\) contributes the cells
\((h,b)\), \(0\le h<a\), in its half's recorded coordinates.
At an off-diagonal turn the down step moves one column to
the right, so the union contains one additional cell.

At a diagonal turn
the two strips of length \(j\) next to the \(j\)-by-\(j\)
square are already included, and the enlarged diagonal
square adds just \((j,j)\). Initially the union is empty.
A half with a down step before a right step contains an
adjacent down--right pair and therefore admits the turn. If neither half has one, all
right steps precede the down steps. If \(j<m\), both last
steps are down steps and give a diagonal turn. If \(j=m\),
the last path has been reached. Thus an arbitrary successive
choice of available corners crosses each square exactly
once, ending on the last covector of each half.

Choose the arrays by \eqref{eq:display-tp8}--\eqref{eq:display-tp9} in this order, starting
with \(P_1\). Their choices depend on the twist and marked
spaces before the terminal forms are chosen. An off-diagonal
turn only multiplies a selected entry by a character value.
The diagonal turn at \(j\) sums over \(|R_\xi|^{n_j}\) columns.
Thus the number of roots of unity in each terminal entry is at most
\[
       E_\xi^{2m}\prod_{j=0}^{m-1}|R_\xi|^{n_j}
                     \le E_\xi^{2m} V_\xi^{m^2}.
\]
The backward implications compose by multiplying the
\(c_s(\xi)\). If \(c_\xi=\prod_s c_s(\xi)\), then \(c_\xi\ne0\) and
\[
 \left|\frac{c_\xi}{c_1}\right|^2
    = \mathrm{Nm}(Q(\xi))^{m^2t^2+m^2t+mr}
                       \prod_{i,j<m}T_{ij}(\xi)^2 .
 \tag{TP11}\label{eq:display-tp11}
\]
Here the sum of the line dimensions is
\(\sum_{j=0}^{m-1}(r+(2j+1)t)=mr+m^2t\).
At the trivial twist all critical ratios are equal to one.
This follows directly from the nonzero Hecke denominators
and the definition of the normalized ratios.

For the last path let \(I_{z,j}\) be the original finite
level index at node \((z,j,m)\). Every such index other
than \(I_{0,0}\) is the general linear group order at
\(\mathfrak b\), because the level there is the kernel of
\(\mathrm{GL}(R_b)\times\mathrm{GL}(R_Q)\to
\mathrm{GL}(R_b)\) in the corresponding rank.
At \((0,0,m)\) the level is the identity over \(R_\xi\)
and the rank is \(r+mt\), so \(I_{0,0}=|\mathrm{GL}_{r+mt}(R_\xi)|\).
The last nodes are the original definite models.

On each
edge with fixed polynomial degree \(D_e\), the scalar
analytic image of a source algebraic form is the analytic
realization of its jet lift times
\[
                        \frac{\beta_e}{s_e I_{z,j}} .
 \tag{TP12}\label{eq:display-tp12}
\]
In detail, the original jet matrix applied to a source
vector is paired with the highest target covector.
The homogeneous coefficient of degree \(D_e\) gives
\(a_e s_{\rm jet}^{-D_e}\) when converting from the last-path
jet scale of Section~\ref{sec:completion-terminal-jets} to the
chosen joint harmonic, where \(a_e\) depends only on the real datum.

The original
compact real integral, using the unit highest source
vector, gives \(1/\dim V_{\rm src}\) by Schur orthogonality.
The finite class integral of the algebraic lift gives
the source level mass one, whereas in the analytic
measure its mass is \(I_{z,j}^{-1}\).
Finally the algebraic datum multiplies the same matrix
indicator by \(s_e=s_{\rm vac}^{\dim(\mathrm{Hom})}\).
These are precisely the original source, target and
polynomial conventions in the definite jet lift.

Thus \(\beta_e=a_e s_{\rm jet}^{-D_e}/\dim V_{\rm src}\)
and \(s_e\) are fixed independently of the residue
point and the twist. Iterating \eqref{eq:display-tp12} gives, after \(j\)
edges, the algebraic chain's analytic realization times
\(b_{z,j}I_{z,j}/I_{z,0}\), with
\[
              b_{z,0}=1,\qquad
              b_{z,j+1}=\frac{\beta_e b_{z,j}}{s_e I_{z,j+1}} .
\]
The \(b_{z,j}\) are fixed, because the last index in this
recursion has \(j+1>0\).
The recursion reads one original tuple at a time.

At the final diagonal the true form's finite point is the
block point \(\mathrm{diag}(h,u_\xi^m)\) in its given reindexing.
The extra line has sign \(+1\) since \(m\) is even.
The two nodes here have ranks \(n_{\rm diag}=r+2mt\) and \(n_{\rm diag}+1\).
We construct the bilinear branching pairing for these two ranks.
Fix one infinite place, suppress it from the notation and write
\(w_i=\kappa_\tau+i\Delta+\Delta/2\) and
\(s_i=2\lambda_{k-1+i}=\Delta-2w_{i+1}\) for \(0\le i\le m\),
extending the same arithmetic progression for its final term.
The doubled parameters to interlace are the false parameter before
duality and the negative of the true grid parameter.

For an integer threshold \(b'\), write
\(\phi(y)=\mathbf1_{b'<y}\) and
\(g_n(y)=\max(0,\min(n,\lfloor(y-b')/2\rfloor))\).
A descending block \(d,d-2,\ldots,d-2(n-1)\) contributes
\(g_n(d+1)\) entries above the threshold. With \(i\) pairs of
blocks included, the counts on the false and true sides are respectively
\[
\begin{aligned}
 C_i^-&=\sum_{a<k-1+i}\phi(2\lambda_a)
       +\sum_{j=1}^i\{g_t(2w_j+t)+g_t(-2w_j+t)\},\\
 C_i^+&=\sum_{a<k+i}\phi(-2\lambda_a-1)
       +\sum_{j=1}^i\{g_{t+1}(-2w_j+t+1)
                                   +g_{t-1}(2w_j+t-1)\}.
\end{aligned}
\]
These are the base entries and the two progressions inserted at each
step of the diagonal grid, with lengths \(t,t\) on the false side
and \(t+1,t-1\) on the true side. We claim that
\[
 \phi(s_i)\le C_i^+-C_i^-\le\phi(-s_i-1).
\]
For \(i=0\), the central false progression is
\(k-2,k-4,\ldots,2-k\). The central true progression consists of the
same entries diminished by one, together with \(-s_0-1\) above it.
Here \(s_0\le-\Delta<1-k\) and \(-s_0-1\ge\Delta-1>k-2\),
using \(w_1\ge\Delta\) and \(k+t+1\le\Delta/2\).
The shifted and unshifted central progressions have counts differing
by \(0\) or \(-1\), before adding the extra true entry \(-s_0-1\).
This gives the two endpoints of the claim.
For the induction use the following block count. The difference between
the counts of the centered progressions of lengths \(n+1,n\) at
center \(c\) is
\(g_{n+1}(c+n+1)-g_n(c+n)\). Their entries alternate, so this is
zero or one, equals one below \(c-n\), and vanishes at or above \(c+n\).
At \(c=-2w_{i+1}, n=t\), this difference lies between
\(\phi(s_{i+1})\) and \(\phi(s_i)\). At
\(c=2w_{i+1}, n=t-1\) it lies between
\(\phi(-s_i-1)\) and \(\phi(-s_{i+1}-1)\).
Indeed \(w_{i+2}-w_{i+1}=\Delta\) and \(t+1\le\Delta/2\).
In passing from \(i\) to \(i+1\), add the first difference,
subtract the second, and add \(\phi(-s_{i+1}-1)-\phi(s_i)\)
from the two new base entries. This proves the claim.
At \(i=m\), since \(r=k-1+m\), the counts of the actual terminal
parameters differ by zero or one at every threshold.

Let the descending highest weights of the larger module and the smaller
primal module be \(\Lambda_1,\ldots,\Lambda_{n_{\rm diag}+1}\) and
\(\nu_1,\ldots,\nu_{n_{\rm diag}}\), respectively. The descending doubled parameters are
\[
 \ell_i^+=2\Lambda_i+n_{\rm diag}+2-2i,\qquad
 \ell_i^-=2\nu_i+n_{\rm diag}+1-2i .
\]
Their opposite parity and the count inequality give
\(\ell_i^+>\ell_i^->\ell_{i+1}^+\). Thus
\(\Lambda_i\ge\nu_i\ge\Lambda_{i+1}\).
Put \(e=\Lambda_{n_{\rm diag}+1}\) and \(e_0=\nu_{n_{\rm diag}}\).
Of the \(\Lambda_i-\Lambda_{i+1}\) upper columns at height \(i\),
retain \(\nu_i-\Lambda_{i+1}\) and contract
\(\Lambda_i-\nu_i\) against the last unit vector.
For \(i<n_{\rm diag}\), the retained columns at \(i\) and contracted columns at
\(i+1\) give exactly \(\nu_i-\nu_{i+1}\) lower columns.
At \(i=n_{\rm diag}\), the retained full columns contribute \(e_0-e\) to the
lower determinant power. The extra line acts with exponent
\[
 L_\tau=e+\sum_{i=1}^{n_{\rm diag}}(\Lambda_i-\nu_i).
\]

Let \(E_+,E_-\) be the integral inclusions of the upper and lower
Weyl lattices in their exterior tensor models. Let \(C\) be the
tensor of the retained-column projections and the last-covector
contractions with these counts, absorbing the retained full lower
columns into the lower determinant line. With
\(G_-=E_-^{\mathsf t}E_-\) and \(c_-\) the Fock squared norm of
the full lower highest polynomial, set
\[
 b_{\rm grid}=c_-G_-^{-1}E_-^{\mathsf t}CE_+ .
\]
By the Fock calculation of Section~\ref{sec:integral-terminal-branching},
applied to the full lower diagram, \(c_-G_-^{-1}\) is the integral Fock
matrix on the dual tableau polynomials. The other matrices are
integral, and the column operations and Weyl projection commute
with the smaller compact group. Laplace expansion gives one
last-line factor per contraction. Pairing the contracted evaluation
tensor of a generic upper flag with the lower highest tensor gives
a product of nonzero minors: a retained column uses its leading
rows, while a contracted column uses its shortened leading rows
and the last row. In particular \(b_{\rm grid}\ne0\).
The number of lower boxes after removing determinant powers is at
most the upper count \(H\), since \(\nu_i-e_0\le\Lambda_i-e\).
The minor and factorial bounds give \(c_-\le H^{3H}\), with
value one for \(H=0\). Before multiplication by \(c_-\), the map
is a composition of exterior operations and an orthogonal Weyl
projection, each of norm at most one. Thus
\(\|b_{\rm grid}\|\le H^{3H}\) and \(|L_\tau|\le H+|e|\).

Compose \(b_{\rm grid}\) with the integral invariant duality of the
false node to obtain the integer bilinear matrix
\(B_{\rm grid}=J_{\rm diag} b_{\rm grid}\).
Here complementary coordinate wedges, with the volume sign, identify
the primal representation isometrically with the conjugate of its
dual; the dual tensor Gram matrix composed with this signed
identification gives \(J_{\rm diag}\), as in
Section~\ref{sec:completion-terminal-dual-coordinates} at this rank.
Cauchy--Schwarz bounds the resulting bilinear pairing by
\(H^{3H}\) times the product of the two Weyl norms.
At a fixed real point \(g\) the real coefficient integral averages
the rank-one map \(h_0\ell_g\) against the target and source compact
actions.

Here \(h_0\) is the unit highest
vector of the primal false type and \(\ell_g(v)\) is the
true highest matrix entry of the translate by \(g^{-1}\).
The average is an intertwiner for the false compact group.
After removing a common determinant twist, specialize the Schur
branching identity to the smaller alphabet and the last variable
\cite[Ch.~I, (5.8)--(5.9)]{MacdonaldHall}. Each interlacing diagram
occurs once because its skew Schur polynomial in one variable is
a single monomial. Hence the average is \(a(g)b_{\rm grid}\). It is independent of
the twist and the finite point and can be zero.

At each
finite point this leaves the bilinear pairing
\(F_-(h)^{\mathsf t}B_{\rm grid} F_+(\mathrm{diag}(h,u_\xi^m))\).
The compact finite measure converts to the class integral
of level mass one with coefficient \(I_{0,m}^{-1}\).
For an individual locally constant summand, take an open
subgroup \(J'\subset J\) of the displayed level that fixes it.
A \(J'\)-coset has mass \([J:J']^{-1}\) in the Haar
normalization giving \(J\) mass one, and mass
\([K_{\rm std}:J']^{-1}\) in the original finite measure.
Dividing the latter mass by the former gives \([K_{\rm std}:J]^{-1}=I_{0,m}^{-1}\), also
when the individual summand has smaller stabilizer than \(J\).
After multiplying by the array, invariance under right
translations at the internal nodes follows by reindexing
their residue matrices.

The edge phases cancel by the covariance of
\eqref{eq:display-tp9}. Let \(J\) be the product of the integrated
levels, counting the common terminal variable once. At that
variable, \(h\mapsto hk\) acts on the true point by
\[
 \operatorname{diag}(hk,u_\xi^m)
   =\operatorname{diag}(h,u_\xi^m)\operatorname{diag}(k,1).
\]
The extra-line value is fixed. Let \(F\) be the combined integrand,
which is right \(J\)-invariant by the array covariance, and take
\(J'\subseteq J\) fixing all individual summands. The original
old principal level gives trivial rational stabilizers, so each
fiber of the class map \(\mathcal C(J')\to\mathcal C(J)\)
has cardinality \([J:J']\). With \(J\) of mass one,
\[
 \frac1{[J:J']}\sum_{h\in\mathcal C(J')}F(h)
   =\sum_{h\in\mathcal C(J)}F(h).
\]
In particular the finite sum carries no inverse refinement index. The two outer
levels are respected: the false outer deep principal level is
contained in the original \(K(\pi_MQ(\xi))\), and the true
outer level is \(K(\mathfrak b)\).

The factor \(I_{0,m}^{-1}\) cancels the false terminal
numerator of the chain conversion. The true ratio
\(I_{1,m}/I_{1,0}\) is fixed. By the same calculation as
\eqref{eq:display-tp6}, \(I_{0,0}\) differs from
\(I_\xi=|\mathrm{GL}_{r+mt}(R_0(\xi))|\) by the fixed
ratio \(I_\xi/I_{0,0}
 =(\mathrm{Nm}(\pi_M)/\mathrm{Nm}(\mathfrak b))^{(r+mt)^2}\).
Consequently the last-period function at any real \(g\)
is a scalar depending only on \(g\) and the datum times
\(\Xi_\xi(y',\eta)/I_\xi\), where \(\Xi_\xi\) is the
final array paired against those algebraic class sums.
Apply the composed backward implication to that function
and evaluate at \(\omega\) in \eqref{eq:terminal-transpose-restriction}. With one scalar \(A_*\)
independent of the twist and both forms, we obtain the following identity.

\Needspace{4\baselineskip}
\begin{proposition}[The measured terminal period]\label{prop:measured-deep-terminal-period}
Let \(\xi\) be a full-chain twist as in Section~\ref{sec:notation-theta},
let \(y'\) be a dual test at the original full principal terminal
level, and let \(\eta\in\mathcal H_m\).
With the original paths, real points and quotient measures, one scalar
\(A_*\), independent of \(\xi,y',\eta\), gives
\[
 I_\xi\int_{[Y_m]} y'(h)(T_\xi r_0\eta)(h)\,dh
             = A_*\,\Xi_\xi(y',\eta)/c_\xi .
 \tag{TP13}\label{eq:measured-terminal-period}
\]
Here \(c_\xi\ne0\) and \(I_\xi\) is the index of the original
false terminal test level, computed by surjectivity of split reduction.
\end{proposition}

\section{Chain determinants and completion of the lattice}
\label{sec:chain-determinants-completion}

\sectionopening{In this section, we compute the determinant by composing the individual lifts, using
the terminal periods of Section~\ref{sec:deeper-periods}. The same
calculation gives the auxiliary vectors and the clearing scalar needed in
Section~\ref{sec:gram-product-formula}.}

\subsection{Determinants of the composition}
\label{sec:marked-chain-composition}

\sectionopening{In this subsection, we compute the determinant of the weighted composition by reducing it
to the determinants of the individual lifts. This gives the ratio whose
height is estimated in Section~\ref{sec:marked-chain-ratio-height}.}

Fix the admissible datum and the coefficient embeddings
\(\kappa=(\ell,\iota)\). Let \(W\) be the original full
source of level \(K(\pi_M)\), and \(V\subset W\) its good
space of dimension \(D\). Write \(T_\xi=L_\xi\) for the
full weighted chain of Section~\ref{sec:seesaw-normalization}
on \(W\), and \(\Theta_\xi=T_\xi|_V\) for its good
restriction at the allowed \(m\)-fold twist \(\xi\).
The source weights below are \(w_n=A_{\xi,n}\).
The terminal algebraic conversion is that of the same chain.
The target
inner product is the terminal class pairing.
Write
\[
 Z_\xi=\det(\Theta_\xi^*\Theta_\xi),\qquad
 Z_j(\xi)=Z_j^{\rm single}(\xi^j)=\det(u_{j,\xi^j}^*u_{j,\xi^j}),
\]
where \(u_{j,\xi^j}\) is the \(j\)-th single lift on the
good space of the specified space \(W_j\), also with its
marked target class pairing. The same source metrics are
used at all twists. Set
\[
 B=\log b,\qquad J_* =\frac{faB^3}{mk},\qquad
 L=faB^4,\qquad A=mk\,d_{\rm dir}.
\]
Here Section~\ref{sec:common-critical-twist}
gives
\[
 d_{\rm dir}=\sum_\tau
 \bigl(\log(\kappa_\tau!)
      +\kappa_\tau\log(M/\Omega)-S(\kappa_\tau,\tau)\bigr).
\]
Thus \(A=mk\,d_{\rm dir}\) is the same quantity as in
Section~\ref{sec:joint}. Each height bound uses one
multiplier for all coefficient embeddings.

\indent{\it Finite factors in the chain.}
For a twist \(\xi\) put \(q_\xi=\mathrm NQ(\xi)\) and let
\(w_n\) be the order of the general linear group of a
triangle node in column \(n\) modulo \(\pi_MQ(\xi)\).
Let \(a_{i,n}\) be the horizontal arrow and \(d_{i,n}\)
the downward arrow from column \(n+1\) of sequence \(i\) to
column \(n\) of sequence \(i+1\). Denote the composite of the
first \(n\) arrows of sequence \(i\), weighted by \(w_0,\ldots,
w_{n-1}\), by \(X_{i,n}\). Let \(j_i\) be the isometric
base identification of sequence \(i\).

\indent{\it Injectivity before dividing by the archimedean scalar.}
The first-source calculation in
Section~\ref{sec:marked-first-arrow-rallis} applies to every
\(y\in W\). In fact \(y\) is invariant under the point
stabilizer at \(\pi_MQ(\xi)\), which is contained in
\(K(\pi_M)\), and is invariant under the integral finite
group off the support. Writing \(A_i=a_{i,0}j_i\), we get
\[
 w_0\langle A_ix,A_iy\rangle
     =C_i B_\xi^{-1}\langle x,\mathcal V_i y\rangle
 \qquad (y\in W),
\]
where \(x\) may be any form of the original source real
type. Put \(R_0=R_0(\xi)=\mathcal O_E/(\pi_MQ(\xi))\) and
\(B_\xi=|R_0|^{r(r+t)}\). The constant \(C_i\) is
nonzero. For these ranks \(t=5r\), the count in
Section~\ref{sec:marked-first-arrow-rallis} gives
\(\|\mathcal V_i-I\|\le\eta/(1-\eta)<1/2\) on the full
source space, uniformly in the set of omitted places. On the
good subspace it is \(R_{i+1}\). In particular the
first-source injectivity applies to all \(W\): if \(A_iy=0\),
take \(x=\mathcal V_i y\). This vector has the source
type and level, and \(\mathcal V_i\) is injective.

For the shallow descents pick the first datum by adjointness
on the two isometric copies, and propagate it by the finite
shear formula \eqref{eq:triangle-exact-next-datum} on \(R_0\).
The marked square gives the equality
\[
 w_n a_{i+1,n}d_{i,n}
      = u_{i,n}w_{n+2}d_{i,n+1}a_{i,n+1},\qquad
 u_{i,n}=k_{i,n}/c_{i,n},\quad c_{i,n}\ne0 .
 \tag{GC1}\label{eq:chain-gram-first-comparison}
\]
Here the measured partner scalar \(c_{i,n}\) is nonzero
from the start. The archimedean pairing factor \(k_{i,n}\) is
allowed to be zero in \eqref{eq:chain-gram-first-comparison}. As in the deep case, the target
block lift of any integral source element gives a simultaneous
action fixing the point indicator up to its unit determinant
phase. Thus \(A_i^*A_i\) preserves the original fixed-level
subspace \(W\). In fact it commutes with each integral finite
translation \(R(u)\) by the first-column calculation following
Proposition~\ref{prop:first-lift-gram}. It therefore commutes with
their linear combination \(p=\rho(e_0)\). The exact first adjoint identity says
\[
 B_i=j_{i+1}^{-1}d_{i,0}a_{i,0}j_i=A_i^*A_i
\]
on \(W\). Thus \(B_i\) is injective on \(W\) and
\[
   B_i=\frac{C_i}{w_0 B_\xi}\,\mathcal V_i\quad\text{on }W,
   \qquad B_i|_{V}=\frac{C_i}{w_0 B_\xi}\,R_{i+1},\qquad V=pW .
\]
These equalities follow by testing the first-lift identity against all
\(x\in W\). The adjoint here is represented by the original transposed
kernel on the indicated types, with the original Haar.

If \(X_{i,n}\) is the first \(n\) weighted arrows, iterating
\eqref{eq:chain-gram-first-comparison} from \(n=0\) gives
\[
 X_{i+1,n}d_{i,0}a_{i,0}
   = \frac{w_{n+1}}{w_0w_1}\!
       \left(\prod_{s<n}u_{i,s}\right)d_{i,n}X_{i,n+1}.
 \tag{GC2}\label{eq:chain-gram-propagation}
\]
In particular the implication \(X_{i,n+1}j_i y=0\Rightarrow
X_{i+1,n}j_{i+1}B_i y=0\) involves no inversion of \(k_{i,n}\).
Induction on \(n\) from the isometry \(j_i\) proves each
chain injective on its base copy. If \(W\ne0\), the left
side of \eqref{eq:chain-gram-propagation} is nonzero on \(j_i y\) for every \(y\ne0\).
Taking \(n=s+1\) shows \(u_{i,s}\ne0\) for every square.
We may therefore use \(\beta'_{i,n}=\overline{c_{i,n}/k_{i,n}}\)
in the Gram computation. When \(W=0\), every chain and
single-lift determinant on \(V\) is the empty determinant.

\indent{\it The terminal level of the chain image.}
Reduce an element of the terminal level modulo \(\pi_M Q(\xi)\).
Its matrix \(g\) over \(R_0\) is upper block triangular of sizes
\(r,t,\ldots,t\). Write \(g_j\) for its leading corner of rank
\(r+jt\), \(g^{(j+1)}\) for the next diagonal block, and \(I_j\)
for the coordinate inclusion. Over \(R_0\),
\[
 g_{j+1}I_j=I_jg_j,\qquad
 \det(g_{j+1})/\det(g_j)=\det(g^{(j+1)}).
\]
Choose integral lifts of the corners by split reduction.
The first identity is then a congruence modulo \(\pi_M Q(\xi)\),
which fixes the residue point, and the second determines the
character of the determinant on local units.
The simultaneous Schr\"odinger action on the original
point indicator therefore moves the terminal translation
through arrow \(j\), multiplying by the \(j+1\)st lift
character at \(\det(g^{(j+1)})\).

This is the determinant
ratio of the target and source actions, with the same
tame character at the two ranks. Its other local factors
are trivial on integral units. Iterate this equality.
At old places the terminal element is the identity after
reduction, so \(g_0\) fixes the base form. At each new
place \(g_0\) is integral, so it again fixes the base form.
The resulting product of the diagonal-block characters
is the original terminal level character. The passage
from scalar forms to the algebraic compact model intertwines
these translations. Thus the terminal algebraic map with
this character is the very same injective weighted chain.

Write \(I_{\rm par}(\xi)\) for the index of this terminal
level. Its factor at a twist place is the index of the
block upper triangular group. The compact real Schur
average and the finite quotient volume convert the
Petersson norm of the forward chain to its algebraic
class norm by \(d_Y I_{\rm par}(\xi)\).
This differs from the dual-delta test conversion
\(d_Y I_\xi\), where \(I_\xi=|\mathrm{GL}_{r+mt}(R_0)|\).
For that period the dual test has the full principal
level at the twist places. Both conversions apply to
the same forward function.

\indent{\it The adjoint square and the Gram scalar.}
The tested adjoint of the upper point arrow is the arrow
with conjugate kernel and opposite determinant
characters, by Fubini on the two original quotients.
Use the original reversed local kernels with Fourier
datum \(\mathcal F(\bar p)\), and let \(\mathcal R_n\)
be right translation by the inverse of the finite central
reversal scalar on rank \(r+nt\). In the notation where
\(D_0,D_1\) are the two descents and \(B_0',B_1'\) their
reversed lifts, the opposite-kernel identities in
Section~\ref{sec:marked-square-finite-extension} read
\[
 \begin{split}
 \langle D_0x',y\rangle
     &=s_0\langle x',B_0'\mathcal R_n y\rangle,\\
 \langle x,B_1'\mathcal R_{n+1}z\rangle
     &=s_1\langle D_1x,z\rangle .
 \end{split}
\]
They are tested identities and the real polynomial
replacement constants in \(s_0,s_1\) may vanish.

The reversed finite square on \(R_0\) gives
\(a_{\rm up}B_0'=\gamma B_1'a_{\rm low}\). The two integrated groups both have rank \(N+t\), where
\(N=r+nt\). Thus the rank defect in
Proposition~\ref{prop:normalized-period-exchange} is zero:
\(M_\nu(0)=1\), and the normalized period scalar has squared
modulus \(R'_0/D_{\rm final}\), fixed before the tame
character. The determinant Gauss sum and the Fourier shear
supply the indicated power of \(|R_0|\).
Put \(s=s_{\mathfrak m}\) as in \eqref{eq:display-mr}. For the
characters \((a,b)\) of the lower arrow from rank \(N\) to
rank \(N+t\), simultaneous central translation fixes the Hom
variable and the original residue indicator. Its kernel satisfies
\[
 K(gs,hs)=\eta K(g,h),\qquad
 \eta=a_{\rm f}(s^{N+t})b_{\rm f}(s^N)^{-1},\qquad |\eta|=1 .
\]
Centrality preserves both right levels. Changing the source variable
by \(s\) in its quotient measure gives
\(a_{\rm low}\mathcal R_n=\eta\mathcal R_{n+1}a_{\rm low}\),
where both translations are by \(s^{-1}\).
For \(x'=a_{\rm up}^*x\) this gives
\[
 \langle D_0a_{\rm up}^*x,y\rangle
       =s_0\gamma\eta s_1\langle D_1x,a_{\rm low}y\rangle .
 \tag{GC3}\label{eq:chain-terminal-gram}
\]
After removing fixed real factors, the squared moduli of
\(s_0,\gamma,s_1\) have powers of \(|R_0|\)
\[
        -N(N+t),\qquad -t(t+2N),\qquad (N+t)(N+2t).
\]
The first and last powers come from \eqref{eq:display-mr}.
The middle one comes from the determinant Gauss sum on \(M_t(R_0)\)
and the shear in Section~\ref{sec:period-finite-determinant-sum};
the two middle unitary groups have equal rank.

Their sum is \(t^2\).
The adjoint square has no critical ratio. Its fixed real
factor may vanish during the iteration. No adjoint between ambient unbounded conjectural
operators is needed: the conjugate kernel represents its
tested functional on the original cusp types.

The modulus of \(\beta'_{i,n}\) is a fixed positive constant
times \(q_\xi^{t^2/2}Q_{i+1,i+n+2}(\xi)\). Here \(Q_{ij}(\xi)\) is the
product of \(t\) critical ratios for the quotient character
of lifts \(i,j\), at \(\xi^{j-i}\). In the notation of
Section~\ref{sec:common-critical-twist}, with \(\nu_{ij}=\mu_j^0/\mu_i^0\)
the quotient in the square law, this is
\[
 Q_{ij}(\xi)=\prod_{z=1}^{t}R_{(\nu_{ij},z),+}(\xi^{j-i}).
\]
The same inverse quotient is used in both orientations of the
balanced exchange. Put
\(\beta_{i,n}=\prod_{s<n}\beta'_{i,s}\) and
\(\epsilon'_{i,n}=s_0\gamma\eta s_1\) as in \eqref{eq:chain-terminal-gram}.

The corresponding adjoint law, starting with the
first-column adjointness, is
\[
 \langle v,a_{i,n}X_{i,n}j_i y\rangle
   =\epsilon_{i,n}\langle d_{i,n}v,X_{i+1,n}j_{i+1}y\rangle,
 \qquad
 \epsilon_{i,n}=\prod_{s<n}\epsilon'_{i,s}.
\]
It follows inductively by moving the last upper arrow
to its adjoint and using the displayed adjoint square.
If \(j_{i+1}x'=d_{i,0}a_{i,0}j_i x\), the Gram form
of \(X_{i,n+1}j_i\) becomes the Gram form of
\(X_{i+1,n}j_{i+1}\) at \((x',y)\), times
\[
 \epsilon_{i,n}\beta_{i,n}\frac{w_0w_1w_n}{w_{n+1}}.
\]
The conjugation of the first argument changes
\(\overline{\beta_{i,n}}\) to \(\beta_{i,n}\).

With \(v\) in the good subspace, substitute the first-lift
formula for \(w_0\langle x',v\rangle\). The second
argument acquires the operator \(C_iB_\xi^{-1}R_{i+1}\).
Consequently the terminal Petersson Gram form is
\[
 g_\xi\frac{w_0w_1^m}{w_m B_\xi^m}
                 \langle x,R_1\cdots R_m y\rangle .
\]
The weights telescope. At step \(i\) the squares are indexed by
\(0\le s\le m-i-2\). The correspondence
\((i,s)\mapsto(a,b)=(i+1,i+s+2)\) lists each pair
\(1\le a<b\le m\) once, with twist power \(b-a=s+1\).
Relative to the trivial twist, the forward square contributes
\(q_\xi^{t^2/2} Q_{ab}(\xi)\) and the adjoint square contributes
\(q_\xi^{t^2/2}\) in absolute value. Indeed
\(|R_0(\xi)|=|R_0(1)|q_\xi\) by the Chinese remainder theorem.
Thus, with the Rallis operators in the indicated order,
\[
 |g_\xi|=|g_1|\,q_\xi^{\binom m2 t^2}
                         \prod_{1\le a<b\le m}Q_{ab}(\xi).
\]
The squared norm at a nonzero \(y\in V\) is positive
by injectivity. Thus the final Gram factor and its
untwisted value are nonzero on \(V\ne0\).

At a place of \(Q(\xi)\) write \(G_n\) for the order
of \(\mathrm{GL}_{r+nt}(k_w)\). The parabolic for the
terminal level has blocks \(r,t,\ldots,t\) and order
\[
 |P_n|=G_0|\mathrm{GL}_t(k_w)|^n
                    q_w^{nrt+\binom n2t^2}.
\]
The local single-arrow factor before division by the
matrix count is
\[
 \delta_w=[G_1:P_1]G_0q_w^{rt}
                     =G_1/|\mathrm{GL}_t(k_w)|.
\]
It follows that \([G_m:P_m]=q_w^{-mrt-\binom m2t^2}
\delta_w^m G_m/(G_0G_1^m)\). At the fixed chosen
places the terminal index is the full general linear
group order.

At a new place put \(q=q_w\), \(B_w=q^{r(r+t)}\) and
\(F_w=\prod_{t<h\le t+r}(1-q^{-h})\). The factors from the node
weights, terminal index, successive squares and matrix counts give,
in this order,
\[
 \frac{G_0G_1^m}{G_m}\,[G_m:P_m]\,
        q^{\binom m2t^2} B_w^{-m}
   = q^{-mrt}(\delta_w/B_w)^m
   = q^{-mrt}(q^{rt}F_w)^m .
\]
The last equality follows from
\(G_1/|\mathrm{GL}_t(k_w)|=q^{(r+t)^2-t^2}F_w\).
Each single lift contributes \(\delta_w/B_w=q^{rt}F_w\) at
this same place, by Section~\ref{sec:first-lift-sharp-masses}.
Hence all the factors \(F_w\) cancel exactly in the chain-to-single
ratio, including at coefficient primes dividing \(q^h-1\).
The Weyl dimension \(d_Y\) in the class norm is independent
of the twist. At an old place the
pointwise fixer of the inclusion has index equal to
the number of full-rank matrices, by transitivity.

The sharp mass has the additional inverse source
index \(G_0^{-1}\), so the fixed old factor for each single lift is
\(G_0^{-1}\prod_{t<h\le t+r}(1-q_w^{-h})\).
Let \(c_Q(\xi)=\prod_{w\mid Q(\xi)}q_w^{rt}F_w\).
For \(V\ne0\), positivity of the injective chain Gram form above
forces the product of the archimedean constants to be nonzero.
The Gram
operator of the chain is
\[
                     C_\xi c_Q(\xi)^m R_1\cdots R_m ,
\qquad
 |C_\xi|=C q_\xi^{-mrt}\prod_{1\le i<j\le m}Q_{ij}(\xi),
\qquad C>0 .
\]

The single-lift identities for this comparison are the
marked Gram operators \(C_j c_Q(\xi) R_j^W\), where
\(C_j\) is independent of the twist. The sharp datum
at the chosen places fixes the inclusion matrix, and
the datum at the twist places has invertible first
block and arbitrary lower block. The Haar index and
the squared residue mass therefore give exactly the
same \(c_Q(\xi)\) above.

It is the same at every
\(\xi^j\) since these powers have the full modulus.
For the Rallis series put \(A\) equal to the complement
of the old and twist supports, including their conjugates.
For a finite subset \(\mathcal D\subset K_A\backslash G_A/K_A\),
the partial series on both source spaces is the action of the same
finite Hecke test
\[
 h_{\mathcal D}=
 \sum_{K_A\gamma K_A\in\mathcal D}
 u_j(\gamma)\frac{\mathbf1_{K_A\gamma K_A}}
                  {\operatorname{vol}(K_A)} ,
\]
extended by normalized integral identity factors at the twist
places.

This expression uses every finite place of \(A\),
with the same original bases and vacuum coefficient.
The vacuum coefficient is constant on each double coset: integral
left and right multiplication preserve the lattice index, and \(b_j\)
is unramified on \(A\). Each \(K_A\gamma K_A\) consists of
\([K_A:K_A\cap\gamma K_A\gamma^{-1}]\) cosets \(gK_A\).
Hence on either good space the operator norm of the tail is at most
\[
 \sum_{K_A\gamma K_A\notin\mathcal D}
 [K_A:K_A\cap\gamma K_A\gamma^{-1}]\,|u_j(\gamma)|
   \longrightarrow 0
\]
by the absolute sum over \(G_A/K_A\) in
Section~\ref{sec:first-lift-doubling-series}. For every positive integer
\(s\), apply \eqref{eq:marked-full-spherical-trace} to the
convolution power \(h_{\mathcal D}^{*s}\), and take the limit.
Continuity of powers and traces in finite dimensions gives
\[
                    \operatorname{tr}(R_j^s)
                         =\operatorname{tr}((R_j^W)^s).
\]
The dimensions are equal. Newton's identities give the same
characteristic polynomial and hence \(\det R_j=\det R_j^W\).

Set \(W_\xi=q_\xi^{-mrt}\prod_{i<j}Q_{ij}(\xi)\). The two
factorizations just proved give
\[
\begin{aligned}
 Z_\xi &= C^D W_\xi^D c_Q(\xi)^{mD}\prod_j|\det R_j(\xi)|,\\
 \prod_j Z_j(\xi) &=
       \left(\prod_j |C_j|\right)^D c_Q(\xi)^{mD}
                                \prod_j|\det R_j^W(\xi)|.
\end{aligned}
\]
For \(D>0\) each \(Z_j(\xi)>0\) by injectivity of the single
lift, and \(Z_\xi>0\) by \eqref{eq:chain-gram-propagation}. The
same holds at \(\xi=1\). Thus the two factorizations and
\(\det R_j=\det R_j^W\) give
\[
 \frac{Z_\xi}{\prod_j Z_j(\xi)}
          =\left(\frac{C}{\prod_j|C_j|}\right)^D W_\xi^D .
\]
Compare this quotient at \(\xi\) and at \(1\), where \(W_1=1\).
\begin{proposition}[The chain determinant ratio]\label{prop:chain-determinant-ratio}
For a full-chain twist \(\xi\) as in Section~\ref{sec:notation-theta},
the weighted chain and its marked single lifts satisfy
\begin{equation}\label{eq:marked-chain-height-ratio}
 \frac{Z_1}{Z_\xi}
   =\left(q_\xi^{-mrt}\prod_{1\le i<j\le m}Q_{ij}(\xi)\right)^{-D}
                            \prod_{j=1}^m\frac{Z_j(1)}{Z_j(\xi)} .
\end{equation}
The formula includes the empty determinant.
\end{proposition}

\subsection{Height of the chain determinant ratio}
\label{sec:marked-chain-ratio-height}

\sectionopening{In this subsection, we apply the critical-value comparisons of Section~\ref{sec:common-critical-twist} to Proposition~\ref{prop:chain-determinant-ratio}.}

Use the family \(\xi_\kappa\) of
Section~\ref{sec:common-critical-twist}
for the finite list of critical inverse ratios and all single
lifts. Its modulus is prime to \(\ell\) and every elementary
critical inverse ratio in the square and turn lists
has height at most \(x_1\). On this same family,
Section~\ref{sec:original-compression-bounds} gives operators
\(U_j(\xi)\) with
\[
 u_{j,\xi^j}^*U_j(\xi)u_{j,\xi^j}
                    =\rho_j(\xi)U_j^\circ
\]
for a fixed positive definite \(U_j^\circ\).
The ratio in Lemma~\ref{lem:marked-compression-determinant} is
\[
 \rho_j(\xi)=\rho_{\xi^j}=\frac{H_j(\xi^j)}{H_j(1)}.
\]
The exchange-product comparison in Section~\ref{sec:critical-exchange-height}
bounds its reciprocal on this family.
Write \(u=u_{j,\xi^j}\) and let \(\Pi\) be orthogonal
projection onto its image.

Set \(\Delta_j(\xi)=
\det(\Pi U_j(\xi)|_{\operatorname{im}u})\).
On the source, conjugate the compression by the
isomorphism \(u\) onto its image. Multiplying the
conjugated operator by \(u^*u\) gives
\(u^*\Pi U_j(\xi)u=u^*U_j(\xi)u\).
Taking determinants gives
\[
        Z_j(\xi)\Delta_j(\xi)=C_j'\rho_j(\xi)^D,
 \qquad C_j'=\det U_j^\circ\ne0 .
\]
The required bounds for this comparison are
\[
 \begin{split}
 \log|\sigma\Delta_j(1)|&\le 3DfmbB^2
                                      \quad\text{for all }\sigma,\\
 \log|\Delta_j(\xi_\kappa)|_\kappa
                         &\le Dr\beta_{j,\ell},\qquad
 \sum_{\ell\in U}\beta_{j,\ell}\le J_*\quad(U\text{ finite}),\\
 \operatorname{Height}(\rho_j(\xi_\kappa)^{-1})
                         &\le 10mx_1+k(6J_*-d_{\rm dir}).
 \end{split}
\]
The second line is a logarithmic allowance, independent
of the embedding above \(\ell\). Taking positive parts
of these allowances preserves the finite-sum bound:
apply that bound to the subset of primes with positive
allowance. These are respectively
the untwisted compression estimate, the tested clearing
estimate, and the fixed numerator and inverse ratio
bound on the same regular family.

Dividing the comparison identity by its untwisted
value gives
\[
 \frac{Z_j(1)}{Z_j(\xi_\kappa)}
    =\frac{\Delta_j(\xi_\kappa)}{\Delta_j(1)}
                               \rho_j(\xi_\kappa)^{-D}.
\]
For the first ratio use \(\Delta_j(1)\) as its fixed
height multiplier. Multiplication gives the allowance
\[
    D\{3fmbB^2+rJ_*+10mx_1+k(6J_*-d_{\rm dir})\}.
\]
On dividing the positive terms by \(L/m\), using
\(a=xb\), their sum becomes
\[
 \frac{3m^2}{xB^2}+\frac{r}{kB}
    +\frac{10m^2x_1}{f x b B^4}+\frac6B .
\]
It tends to zero under the admissible choices
\(m^2\le4x\), \(r/k\le2\),
\(\log b\sim x^\epsilon\), and
\(\log x_1\le x^{\epsilon/6}\).
This gives height at most \(D(L/m-kd_{\rm dir})\).
For each \(j\), the \(k/2\) pairs at
\(7m/2<u\le(7m+k)/2\) in the third measured exchange of
Section~\ref{sec:gluing-three-exchanges} use
Proposition~\ref{prop:main-critical-height}. Each occurs twice in
the squared product of Section~\ref{sec:critical-exchange-height}.
Their combined negative degree term is
\(\sum_{j=1}^m 2\sum_{i=1}^{k/2}(-d_{\rm dir})=-mkd_{\rm dir}=-A\).

The triangular product in \eqref{eq:marked-chain-height-ratio}
contains one factor for each \(1\le i<j\le m\) and \(1\le z\le t\),
at twist power \(j-i\). Since \(\ell\nmid q_{\xi_\kappa}\),
\eqref{eq:display-rt1} gives
\[
 v_\kappa(W_{\xi_\kappa}^{-1})
 =-\sum_{1\le i<j\le m}v_\kappa Q_{ij}(\xi_\kappa)
 \ge -\binom m2 t e_\ell .
\]
For \(D>0\) let \(h_j\ne0\) be the fixed height multiplier for
\(\rho_j(\xi_\kappa)^{-1}\) in
Section~\ref{sec:critical-exchange-height}. Since \(Z_j(1)>0\),
\(\rho_j(1)=1\) and \(\det U_j^\circ\ne0\), one has
\(\Delta_j(1)\ne0\). A single multiplier for the chain is
\[
 H_{\rm chain}=\prod_{j=1}^m \Delta_j(1)h_j^D.
\]
In fact, at \(\xi=\xi_\kappa\) the preceding identities give
\[
 H_{\rm chain}\frac{Z_1}{Z_\xi}
    =W_\xi^{-D}\prod_{j=1}^{m}\Delta_j(\xi)
                         \left(\frac{h_j}{\rho_j(\xi)}\right)^D .
\]
The conjugated coefficients in these comparisons are evaluated at
\(\bar\kappa\) on the same \(\xi_\kappa^j\), as in
\eqref{eq:display-rt4}--\eqref{eq:display-rt5}.
Equations~\eqref{eq:display-rt1} and \eqref{eq:display-rt3} give multiplier
\(1\) for each elementary triangle inverse, and the conductor power is
a unit at the chosen embedding. For \(D=0\) take \(H_{\rm chain}=1\).
Before taking the \(D\)-th power, the height is at most
\(\binom m2 t x_1\) by \eqref{eq:display-rt3}. Thus
\eqref{eq:marked-chain-height-ratio} gives
\[
 D\binom m2 t x_1+\sum_{j=1}^m D(L/m-kd_{\rm dir})\le D(b+L-A),
 \qquad A=mk\,d_{\rm dir}.
\]
\begin{proposition}[Uniform height of the chain ratio]\label{prop:chain-determinant-height}
Fix \(d,\epsilon\). For sufficiently large \(x\), choose the common
twists \((\xi_\kappa)_\kappa\) as in Section~\ref{sec:common-critical-twist}.
Then
\begin{equation}\label{eq:marked-chain-height-bound}
       \operatorname{Height}\bigl((Z_1/Z_{\xi_\kappa})_\kappa\bigr)
                       \le D(b+L-A).
\end{equation}
\end{proposition}
All choices in this bound are on one fixed admissible
datum. The numerical inequalities used above hold before
the coefficient embedding and the testing twist are chosen.

\subsection{Spanning vectors from the terminal period}
\label{sec:marked-chain-completion-bounds}

\sectionopening{In this subsection, we use Proposition~\ref{prop:measured-deep-terminal-period} to bound the norms and denominators of the vectors used in Section~\ref{sec:gram-product-formula}.}

Let \(W\) be the full principal-level source, with
good subspace \(V\), and \(T_\xi\) its marked chain.
Let \(\mathcal H\) be the algebraic space at the true outer
node, of level \(K(\pi_M^{b_0})\). Use the map
\(r_0:\mathcal H\to W\), array \(\Psi_\xi\), and scalar
\(c_\xi\) of Section~\ref{sec:deeper-periods}.
The deep transpose and separation prove surjectivity of
\(r_0\), with the same period at all the false
levels \(K(\pi_MQ(\xi))\). The terminal dual delta identity
below gives, for a fixed \(\beta_0\),
\[
 v^{\mathsf t}J_{\rm W}
       \bigl((c_\xi/c_1)T_\xi r_0\eta\bigr)(x)
       =\beta_0\,\Xi_\xi(\delta_x(v),\eta).
\]
The terminal delta and \(\eta\) have the original false and
true outer levels. By \eqref{eq:display-tp11},
\[
 |c_\xi/c_1|=q_\xi^{(m^2t^2+m^2t+mr)/2}
            \prod_{0\le i,j<m} T_{ij}(\xi).
\]
The conductor exponent here is integral, since \(m\) is even.
Each \(T_{ij}\) consists of the \(t\) critical ratios at power \(j+1\)
on that square. For \(i\ne j\) the reflected square \((j,i)\) uses
the same untwisted character at power \(i+1\).

\smallskip
\subsubsection{Bounds for the two terminal jets}
\label{sec:completion-terminal-jets}

\sectionopening{In this subsection, we apply the jet estimates of Section~\ref{sec:upper-chain-size} to both factors in the measured period.}

Put \(D_0=M^{b_0}\), \(\mathfrak b=(\pi_M)^{b_0}\), and
\(\mathfrak m=\mathfrak b Q(\xi)\).
Use the original edge in either half, with source and target
ranks \(n,n'\), respectively, and fix its residue matrix
\(S\in\operatorname{Mat}_{n'\times n}(\mathcal O_E/\mathfrak m)\).
The indicated point test is the characteristic function
\(\mathbf1_{\{S\}}\) on this matrix ring. On its original
standard definite Hom space, the edge datum \(\Phi_S\) is this
test on the vacuum already scaled by \(s_{\rm vac}^{nn'}\).
Its jet scale is \(s_{\rm jet}\).
The \(\pi_M\)-factor in the earlier forward-chain jet scale
does not enter the last-path kernel.

On each half take the compatible Weyl diagrams at the path
ranks. Above the initial rank the only permitted heights
are the successive node ranks. The number at each positive
new height is the gap parameter minus \(t\), and minus one
further on the true half. This is the column form of
appending the lower parameter block at each edge: for a fixed
height list the determinant exponent at the source is the
weight of the upper character plus the multiplicity at the
source rank.

The lower character gives the next determinant
exponent. Thus at the edge there are no columns of height
strictly between \(n\) and \(n'\), and the Schur jet entries
are homogeneous of the same degree \(H\), the number of
boxes below height \(n'\) in that edge's diagram.
The determinant weights are included in the two endpoint gauges.
Since the doubled parameters have absolute values at most
\(\lceil20b\rceil\), the part sizes below full height
are at most \(\lceil20b\rceil\).

Here \(n_m=k+m(t+1)=r+mt+1\) is the upper-chain rank of
Section~\ref{sec:upper-chain-size}. The part size
is the difference from the last lowest-weight entry, and
subtracting the usual descending rank shifts can only
decrease the parameter difference. Consequently
\[
 n,n'\le2n_m,\qquad
 H\le f(2n_m)\lceil20b\rceil\le b_0r^4.
\]
The last inequality follows from \(f\le x^{12}\),
\(n_m\le x^6\), \(r\ge x^5\) and \(b_0\ge b/2\) eventually.

Fix a prime \(\ell\nmid q_\xi\) and an arbitrary coefficient embedding. The integer \(q_\xi D_0\) belongs to \(\mathfrak m\).
The finite Fourier calculation of
Section~\ref{sec:marked-both-norm-jets} therefore expresses
\(D_0^{2f nn'}\Phi_S\) as an integral combination at the
chosen coefficient embedding of translates of the normalized vacuum.
Each Fourier phase is a root of unity. Each translating vector
\(a\) satisfies \(D_0a_w\in\mathcal O_{E,w}^{nn'}\) for
every \(w\mid\ell\), and the \(\ell\)-part of the Fourier
denominator divides \(D_0^{2f nn'}\). The residue test is
still taken modulo \(\mathfrak b Q(\xi)\).
For the additive group
\(B_{\mathfrak m}=\operatorname{Mat}_{n'\times n}(\mathcal O_E/\mathfrak m)\),
Fourier inversion gives
\[
 D_0^{2fnn'}\mathbf1_{\{S\}}(X)
 =\frac{D_0^{2fnn'}}{|B_{\mathfrak m}|}
       \sum_{\chi\in\widehat B_{\mathfrak m}}\chi(-S)\chi(X).
\]
The prefactor is integral above \(\ell\). Each \(\chi(X)\) on the
vacuum is the modulation from the dual half of the Heisenberg
polarization, up to a root of unity in the signed convention.
This gives the claimed integral span also at old primes and at \(2\).

Suppose that both finite points are integral at all places above
\(\ell\). There the pair action carries the Hom lattice onto
itself and carries each Fourier translation \(a\) to a translation
\(a'\) with \(D_0a'_w\) integral for every \(w\mid\ell\).
The vacuum expansion of Section~\ref{sec:upper-cm-jet-transport}
at the other places has lattice index prime to \(\ell\).
The endpoint characters and the Weil multiplier are
\(\ell\)-adic units by Section~\ref{sec:marked-both-norm-jets}.
Thus the Fourier-cleared datum belongs to the same
\(\ell\)-integral span of translated vacua. At the scale
\(D_0 d\,s_{\rm jet}\), the ordinary integral jet calculation
applies to each Schur matrix entry, since the Schur
polynomials have integral coefficients and degree \(H\).

At the actual scale \(s_{\rm jet}\) homogeneity introduces
\(|D_0d|_\ell^{-H}\). Multiplying the edge matrix by
\[
 D_0^{2f nn'}(D_0d)^H
\]
therefore sends the source unit lattice into the target unit lattice.
For arbitrary two finite points move the source and target
separately by rational unitary matrices into the open
sets of points integral above \(\ell\). The Cayley chart
gives both weak approximations. Rational equivariance of
the jet changes its argument and its value by the same
weight representations at the two endpoints.

These changes
cancel exactly in the respective transported gauges. This
proves the bound at every pair of points. In particular
the common integer
\[
 D_{\rm jet}=D_0^{2f(2n_m)^2}(D_0d)^{b_0r^4}
\]
works for every edge, matrix and allowed twist at that embedding. Iterating gives the factor \(D_{\rm jet}^m\) on each
half, on the original outer levels and in their transported
Weyl gauges.

For the complex bounds take the trivial twist.
Fourier inversion of the single indicator on the finite
matrix ring of cardinality \(J\) has \(J\) coefficients of
absolute value \(1/J\) at every complex embedding.
Thus the total coefficient norm of the translated integral
vacua is one. The pointwise conjugate vacuum bound for Hom,
of rank \(nn'\), is
\[
                       \exp(C_K(q_1nn'+1)^2).
\]
Apply Lemma~\ref{lem:upper-cm-transport} at the Hom rank \(nn'\)
and the Gaussian Schur calculation of
Section~\ref{sec:upper-gaussian-jet} with \(c=L=1\).

In particular the squared scale in
the integral is \(\Omega^{-1}\).
Write \(\lambda_{\tau,i}\ge0\) for the part sizes in
the edge Schur polynomial. They sum to \(H\). The
conjugated Weyl operator norm is at most the exponential
of
\[
 C_K(q_1nn'+1)^2+f nn'\log 4+
 \frac12\sum_{\tau,i}
    \bigl(\lambda_{\tau,i}+\log(\lambda_{\tau,i}!)
            +\lambda_{\tau,i}\log(\Omega^{-1})\bigr).
\]
In fact a matrix coefficient against a covector of
dual Weyl norm one is bounded by the product of the
singular values with the indicated covector exponents.

The factorial estimate with \(L=1\) in the Gaussian
integral leaves the factor \(4^{f nn'}\). This proof
therefore bounds the operator directly between the conjugated
Weyl norms.
Using \(\operatorname{rd}(E)\le q_1d\) and the explicit
formula for \(\Omega\), we have
\(|\log\Omega|\ll_d 1+\log q_1\).
The sum of the factorial logarithms is at most
\(H\log\max(1,H)\). With
\(q_1,f\le x^{12}\), \(n_m\le x^6\), \(r<3x^5\) and
\(\log b\le x\), the exponent is
\(O_d(x^{48}+b x^{21})\), hence at most \(x^{99}b^2\).
This bound is uniform over the original edge points and
holds at every complex embedding.

At the trivial twist each last-path level contains the
principal congruence subgroup of rational level \(D_0\).
Apply the counting argument of Section~\ref{sec:terminal-classes}
at each rank \(n\le2n_m\), with \(D_0\) as level.
There \(u=2fn\ll x^{18}\) and the maximal-level count has
logarithm \(O(u^3\log x)=O(x^{54}\log x)\).
Refining to the path level contributes at most
\(2fn^2\log D_0=O(x^{25}b)\) in the logarithm.
Thus each class count and each unscaled edge norm have
the common bound \(G=\exp(x^{99}b^2)\) used below.

\smallskip
\subsubsection{Local transport and terminal branching}
\label{sec:completion-terminal-branching}

\sectionopening{In this subsection, we use the bounds of Section~\ref{sec:completion-terminal-jets} in the terminal comparison.}

Let \(t_\xi\) generate the finite ideal of \(\mathfrak m\) and
write \(u_\xi=\overline{t_\xi\alpha_{\rm W}}/(t_\xi\alpha_{\rm W})\).
In the original terminal charts the false point is \(g\)
and the true one is \(\operatorname{diag}(g,u_\xi^m)\).
Write \(u'=u_\xi^{-m}\). If \(v',v\) at these points have
unit gauge, their Weyl-coordinate transports \(w',w\) by
\(g^{-1}\) and \(\operatorname{diag}(g^{-1},u')\) have
integral entries. Use the integral bilinear matrix \(B_{\rm grid}\)
constructed for the two terminal grid nodes in
Section~\ref{sec:deep-terminal-measure}. Its equivariance for the
common diagonal group and the extra line gives
\[
 (w')^{\mathsf t}B_{\rm grid}w
   =\left(\prod_\tau
       \iota_\tau(u')^{L_\tau}\right)
               \iota\bigl((v')^{\mathsf t}B_{\rm grid}v\bigr),
\]
with the weight embeddings read on the corresponding
finite components. The original pairing is bilinear in
these two already-dual Weyl models, as in the displayed
coordinate product.

The scalar \(u_\xi\) and its inverse become integral after
multiplication by \(q_\xi D_0q_1\). For \(u_\xi\), write
this product as
\[
 (q_\xi D_0/t_\xi)\,
              \overline{t_\xi(q_1\alpha_{\rm W})}\,
                      \alpha_{\rm W}^{-1}.
\]
Each factor is integral on the finite adeles. For the
inverse conjugate this expression, since
\(\bar u_\xi=u_\xi^{-1}\).
Above \(\ell\nmid q_\xi\), either sign of \(L_\tau\) is
therefore cleared by \((D_0q_1)^{m|L_\tau|}\).
Because the left-hand side of the equivariance identity
is integral, the original pairing is cleared by
\[
                         M_0=\prod_\tau(D_0q_1)^{m|L_\tau|}.
\]
Combining with the two half paths gives \(N_{\rm path}=M_0D_{\rm jet}^{2m}\)
on every summand of the original finite expansion.

The true terminal diagram has at most \(b_0r^4\) boxes by
Section~\ref{sec:completion-terminal-jets}. Its determinant exponent
is the last highest-weight entry; the bound \(\lceil20b\rceil\) for
the doubled parameters and \(n_{\rm diag}+1\le2n_m\le\lceil20b\rceil\)
give \(|e|\le\lceil20b\rceil\) after removing the rank shift.
Hence the exponents of this pairing satisfy
\(|L_\tau|\le b_0r^4+\lceil20b\rceil\).
The rank and box bounds and \(\log M=O(\log b)\) give
\(\log N_{\rm path}\le x^{99}b^2\).
By \eqref{eq:measured-terminal-period}, the original internal integrals are free class sums.
Reindexing the combined array at the internal nodes cancels
the adjacent kernel characters against the array character.
At the linked terminal node the basis changes are \(u\) and
\(\operatorname{diag}(u,1)\).
Each array entry is a sum of roots of unity. Thus the edge
and branching bounds give integrality of
\(N_{\rm path}\Xi_\xi(\delta_x(v),\eta)\) on integral outer data
at all embeddings above \(\ell\nmid q_\xi\).

At the trivial twist, put \(G=\exp(x^{99}b^2)\) and
\(h_0=b_0r^4\). Use the bounds \(G\) for each class
count and each point-indicator edge operator in the
conjugate Weyl metrics, and \(h_0^{3h_0}\) for the
terminal branching pairing. In the residue
ring of the grid modulus, put
\[
 N_b=|\mathcal O_E/(\pi_M)^{b_0}|,\qquad
 E_0=N_b^{(2n_m)^2},\qquad V_0=N_b^{2n_m}.
\]
There are at most \(E_0^{2m}\) edge arrays. The first
path supplies at most \(E_0^{2m}\) root-of-unity terms
per entry and each of the \(m^2\) turns multiplies that
bound by at most \(V_0\).

Hence at most
\(V_0^{m^2}E_0^{4m}G^{2m+1}\) terms remain after summing
over the \(2m+1\) original class variables. Each term
has absolute value at most
\[
       h_0^{3h_0}G^{2m}\|\sigma v\|_{\rm W}\sqrt{B_\eta},
\]
by the two compositions of \(m\) edge operators,
where \(B_\eta\) bounds the squared norm of every
\(\sigma\)-conjugate value of \(\eta\).
The numerical bound
\[
 V_0^{m^2}E_0^{4m}h_0^{3h_0}G^{4m+1}
                                  \le \exp(x^{200}b^2)
\]
now gives the corresponding bound for
\(|\sigma\Xi_1(\delta_x(v),\eta)|\).
Indeed \(f,q_1\le x^{12}\), \(n_m\le x^6\),
\(r\le3x^5\), \(m\le2\sqrt x\) and \(\log M\ll\log b\le x\)
for large \(x\). Thus \(\log N_b\le x^{13}b\).
With \(h_0=b_0r^4\), each term in the logarithm of
the count bound is \(o(x^{200}b^2)\). The same
estimates give \(\log(M_0D_{\rm jet}^{2m})=o(x^{99}b^2)\)
using the bound on \(|L_v|\).
This estimate concerns the same path period as the
finite calculation.

\subsubsection{The dual vector on the terminal lattice}
\label{sec:completion-terminal-dual}

\sectionopening{In this subsection, we construct the dual vector for the terminal pairing of Section~\ref{sec:completion-terminal-branching}.}

Write \(K_\xi=K(\pi_MQ(\xi))\) on the original terminal
definite group \(Y_m\), and let \(K_{\rm std}\) denote its maximal
integral group. Put \(I_\xi=[K_{\rm std}:K_\xi]\), and let
\(d_Y\) be the dimension of the terminal Weyl module.
Reduction at the marked split places is onto, with
kernel \(K_\xi\). Hence \(I_\xi\) is the order of the
general linear group of the false terminal node over
the residue ring of \(\pi_MQ(\xi)\). In particular this is
the terminal divisor appearing in the last-path period.
The measures in this calculation are the original
quotient measures, with the compact real group and
the integral finite group at the terminal space each of
mass one.

Use the dual module of type obtained by reversing and
negating the terminal parameter. Write
\(B(v,z)=v^{\mathsf t}J_{\rm W}z\) for its normalized
invariant bilinear pairing with the terminal module.
Let \(\delta_x(v)\) be the dual form of level \(K_\xi\)
whose value at \(x\) is \(v\), extended by equivariance
on the class of \(x\) and zero elsewhere. This level
is principal at the old split place, so Lemma~\ref{lem:marked-source-freeness}
gives trivial stabilizers and the equivariant
extension has precisely one value at the representative.
Use its conjugate-type real realization in the period.

For an irreducible compact representation of dimension
\(d_Y\), let \(w\) be the marked unit highest vector. The
average of the rank-one projector on \(w\) under the
unitary compact action is \(d_Y^{-1}I\), by invariance
and trace. Consequently the product of the two opposed
highest coefficients at a finite point \(h\) integrates
over the real compact group to
\[
                  d_Y^{-1} B(\delta_x(v)(h), (T_\xi y)(h)).
\]
The rational left actions cancel in this expression by
invariance of \(B\). Both forms are fixed by \(K_\xi\),
and the finite mass of the class at \(x\) is \(I_\xi^{-1}\)
because its rational stabilizer is trivial. Thus
\begin{equation}
 I_\xi\int_{[U(Y_m)]} \delta_x(v)(h)(T_\xi y)(h)\,dh
               = d_Y^{-1} B(v,(T_\xi y)(x)).
 \label{eq:original-dual-delta-readout}
\end{equation}
This formula pairs the algebraic form with its dual
bilinearly. The dual real type has already absorbed the
complex conjugation.

In Proposition~\ref{prop:measured-deep-terminal-period}, use
\(y'=\delta_x(v)\). Its right stabilizer contains the
false outer deep subgroup \(K(\pi_M^{b_0}Q(\xi))\).
The true form \(\eta\) has level \(K(\pi_M^{b_0})\).
Combining \eqref{eq:measured-terminal-period} with
\eqref{eq:original-dual-delta-readout} gives
\begin{equation}
 B\bigl(v,((c_\xi/c_1)T_\xi r_0\eta)(x)\bigr)
       =\beta_0\,\Xi_\xi(\delta_x(v),\eta),
 \qquad \beta_0=\frac{d_Y A_*}{c_1}.
 \label{eq:original-dual-delta-last}
\end{equation}
The finite index has canceled and the compact dimension
is retained in \(\beta_0\). In particular \(\beta_0\ne0\)
if \(D>0\) and \(T_1\) is injective on \(V\). In that case
take \(y\in V\setminus\{0\}\), lift it by \(r_0\), and
choose a dual vector separating a nonzero value of \(T_1y\).

\subsubsection{Integral dual coordinates and pointwise bounds}
\label{sec:completion-terminal-dual-coordinates}

\sectionopening{In this subsection, we estimate the coordinates of the dual vector of Section~\ref{sec:completion-terminal-dual}.}

In the two exterior tensor models, replace each
coordinate wedge by the complementary coordinate wedge,
with the sign from the unit volume wedge. This is an
integral isometry. For an invertible basis matrix \(g\),
the complement identity on each exterior power moves
\(g\) to \((g^{-1})^{\mathsf t}\) and supplies one
factor of \(\det g\) per column. The prescribed dual
determinant exponents cancel those factors. In the ordering prescribed by the parameters, the signed
complement takes the primitive highest tensor \(w\) to one of the
two signs of the reversed highest tensor \(w^\vee\). Fix its overall
sign by requiring \(w\mapsto w^\vee\). Both tensors are real in the
specified integral bases and have norm one.

Applying this
identity to invertible bases proves that the tensor
isometry restricts to the Weyl spans, since the
evaluation vectors of those bases span. The Weyl
coordinates are integral on these tensors: the
standard-tableau coefficient matrix has an integral left
inverse, obtained from its unitriangular minor
submatrix. The same holds for the inverse complement
map. Denote this unimodular isometry by \(J\) and
the dual Weyl Gram matrix by \(G_\vee\). The pairing
has matrix \(J_{\rm W}=G_\vee J\), so in the
convention linear in the second argument
\[
        B(v,z)=\langle\overline{Jz},v\rangle_{\rm W},
                  \qquad \|\overline{Jz}\|_{\rm W}=\|z\|_{\rm W}.
\]
In particular \(B(w^\vee,w)=1\), as required in
\eqref{eq:original-dual-delta-readout}.

The Fock pairings of the integral dual minor basis form
an integral matrix \(F_\vee\) with
\(F_\vee^{\mathsf t}G_\vee=H_\vee I\), where
\(H_\vee>0\) is the Fock square of the dual highest
minor polynomial. To see the scalar, compare the
Fock metric with the tensor-induced invariant metric
on the irreducible polynomial module. The highest
evaluation vector has tensor norm one. Pairing with
each basis minor therefore gives \(H_\vee\) times
the corresponding Weyl coordinate. Thus
\[
         C_{\rm W}J_{\rm W}=H_\vee I,
             \qquad C_{\rm W}=J^{-1}F_\vee^{\mathsf t}\in M(\mathbb Z).
\]
There are at most \(h_0=b_0r^4\) boxes in the dual diagram.
The determinant expansion bounds the coefficient
\(\ell^1\)-norm of its highest polynomial by \(h_0^{h_0}\),
and each monomial factorial by \(h_0^{h_0}\).
Consequently \(H_\vee\le h_0^{3h_0}\).

If \(x\) is integral above \(\ell\) and \(v\) is an
integer dual coordinate vector, \(\delta_x(v)\) has gauge
at most one. Indeed \(x^{-1}\) is integral at those places,
as it is the Hermitian adjoint of \(x\), and the
polynomial representation and determinant units preserve
the unit lattice. Equivariance gives this gauge at every
point of the class. At any coefficient automorphism
\(\sigma\), its pointwise Weyl norm is at most
\(\|\sigma v\|_{\rm W}\). A rational unitary matrix acts
unitarily after taking every embedding into account,
and the Weyl Gram matrices are rational.

Use the fixed integer \(N_{\rm path}=M_0D_{\rm jet}^{2m}\) of
Section~\ref{sec:completion-terminal-branching}. For \(\beta_0\ne0\), put
\(s_0=H_\vee N_{\rm path}/\beta_0\), and write \(v_i^{\mathsf t}\)
for the \(i\)-th row of \(C_{\rm W}\). Since
\(v_i^{\mathsf t}J_{\rm W}=H_\vee e_i^{\mathsf t}\),
\eqref{eq:original-dual-delta-last} gives the coordinate identity
\[
 \bigl((c_\xi/c_1)T_\xi(s_0r_0\eta)(x)\bigr)_i
       =N_{\rm path}\,\Xi_\xi(\delta_x(v_i),\eta).
\]
For integral outer data and \(x\) integral above \(\ell\), the right
side is integral at every coefficient embedding above \(\ell\nmid q_\xi\),
including when \(\ell\mid H_\vee\). If \(\beta_0=0\), put \(s_0=1\);
nondegeneracy of \(J_{\rm W}\) gives zero in every coordinate.
In either case \(s_0\ne0\) is independent of \(\xi\) and \(\ell\).

For arbitrary \(x\), use the Cayley-chart weak approximation of
Section~\ref{sec:original-comparison-fock} to choose
\(\gamma\in U(Y_m)(F_0)\) with
\(\gamma_\ell x_\ell\in K_{{\rm std},\ell}\), where the subscript
\(\ell\) denotes all local components above \(\ell\).
Apply the integral estimate at \(\gamma x\). Writing
\(F=(c_\xi/c_1)T_\xi(s_0r_0\eta)\) and \(\rho_{\rm W}\) for the
terminal Weyl action in each coefficient reading above \(\ell\),
rational equivariance gives
\[
 \rho_{\rm W}\bigl((\gamma_\ell x_\ell)^{-1}\bigr)F(\gamma x)
     =\rho_{\rm W}(x_\ell^{-1})F(x).
\]
Thus the transported coordinates are integral at the original point.

At the empty twist, if the path bound is
\[
 |\sigma\Xi_1(\delta_x(v),\eta)|
   \le e^{x^{200}b^2}\|\sigma v\|_{\rm W}\sqrt{B_\eta},
\]
then the dual isometry and \eqref{eq:original-dual-delta-last}
give the squared norm bound
\[
     \bigl(H_\vee N_{\rm path}e^{x^{200}b^2}\bigr)^2 B_\eta
                   \le e^{2x^{201}b^2}B_\eta .
\]
The last bound uses \(\log N_{\rm path}\le x^{99}b^2\) and
the hook estimate just proved. Indeed, at the given point put \(z=(T_1(s_0r_0\eta))(x)\).
For fixed \(\sigma\), choose
\(v=\sigma^{-1}(\overline{J(\sigma z)})\) coordinatewise.
Since \(B\) has integral matrix,
\(\sigma B(v,z)=B(\sigma v,\sigma z)=\|\sigma z\|_{\rm W}^2\)
and \(\|\sigma v\|_{\rm W}=\|\sigma z\|_{\rm W}\).
Cancel this norm if it is nonzero.
If \(\beta_0=0\), all of these terminal values vanish
by the same nondegenerate pairing.

\smallskip
\subsubsection{Integral generators at the outer node}
\label{sec:completion-outer-generators}

\sectionopening{In this subsection, we use the dual coordinates of Section~\ref{sec:completion-terminal-dual-coordinates} to bound the original generators.}

Let \(n_H\le 2n_m\) be the original outer rank. For each free true outer class \(g\) write
\(L(g)=E^{n_H}\cap g\widehat{\mathcal O}_E^{n_H}\).
The short-basis calculation at the marked source supplies
\(Y(g)\in\mathrm{GL}_{n_H}(E)\) whose columns lie in \(L(g)\)
and whose entries have absolute value at most
\(R=6(q_1d)(fn_H)^2\) at every complex embedding.
Here the columns form an \(E\)-basis, and may span a
proper \(\mathcal O_E\)-sublattice of \(L(g)\).
Only invertibility over \(E\) and
\(g^{-1}Y(g)\in M_{n_H}(\widehat{\mathcal O}_E)\)
are used. For each actual determinant exponent \(e_\tau\)
apply the same construction at \(g^{e_\tau}\).

At the representative \(g\), multiply the polynomial
Weyl action of \((\iota_\tau Y(g))_\tau\) on the
evaluation vector by
\[
                   \prod_\tau\det\iota_\tau Y(g^{e_\tau}).
\]
After moving into the local gauge at \(g\), the determinant
at any coefficient embedding is evaluated on
\[
  \det(g)^{-e_\tau}\det Y(g^{e_\tau})
     =\det\big((g^{e_\tau})^{-1}Y(g^{e_\tau})\big).
\]
The identity also holds for negative \(e_\tau\).
Its right-hand side and the polynomial Weyl action of
\(g^{-1}Y(g)\) are integral. For root-of-unity evaluation
arrays all initial coordinates are integral at every
coefficient embedding.

The rational left action and right level action show that
this is the gauge at every class point. Writing such a
point as \(\gamma gk\), with \(k\) in the deep compact
group and \(\gamma\) rational, equivariance cancels the
weight factor of \(\gamma\) against transport by
\((\gamma gk)^{-1}\). The remaining \(k^{-1}\) acts
integrally, with inverse also integral. The free class
is supported at a single class and thus incurs no stabilizer
sum. A corresponding conjugate value has the same norm
as at \(g\), because the rational definite unitary action
remains unitary in the simultaneous conjugated Weyl
coordinates, and the class level has trivial character.

Use arrays with entries in a single group \(\mu_L\) for
\(L>b_0r^4\). The finite-grid argument of
Lemma~\ref{lem:ramified-short-generators} applies since
\(b_0r^4\) bounds the total polynomial degree across all places.
The matrix of the polynomial action is invertible and the
determinant factors are nonzero. Taking the finitely many
classes gives a finite generating set \(\mathcal S_H\) defined
in algebraic coordinates over a number field before any twist
or coefficient place is chosen. Use the exterior-power estimate in the proof of
Lemma~\ref{lem:ramified-short-generators} at rank \(n_H\).
Multiplying \(Y(g)\) by the square block of the evaluation array
gives entries of modulus at most \(n_H R\), hence squared
Frobenius norm at most \(n_H^4R^2\le R^6\).
The polynomial action on the unit highest vector contributes at most
\(R^{6b_0r^4}\) to the squared norm, since its degree is at most
\(b_0r^4\). By Hadamard the \(f\) determinant factors together
contribute at most \((\sqrt{n_H}R)^{2fn_H}\le R^{6fn_H}\).
Thus the squared norm is at most \(R^{6(fn_H+b_0r^4)}\).
This is at most \(\exp(x^{99}b^2)\) by the original
scale bounds. Transport to the analytic form space is
by the same coefficient-type isomorphism at the actual
deep level.

As \(r_0\) is onto and \(s_0\ne0\), the vectors \(s_0r_0\eta\)
so obtained span the original full source.

\subsubsection{Projection to the good space}
\label{sec:completion-good-projection}

\sectionopening{In this subsection, we project the spanning set of Section~\ref{sec:completion-outer-generators} to the good space, retaining the bounds needed in Section~\ref{sec:marked-determinant-assembly}.}

Use the integral spanning set of \(\mathcal H\) just constructed.
Its gauges are integral and its squared values are at most
\(e^{x^{99}b^2}\) at every complex embedding. The vectors
\(y=s_0r_0\eta\), \(\eta\in\mathcal S_H\), span \(W\).
Section~\ref{sec:completion-terminal-dual-coordinates} gives
unit gauge for \(\gamma_\xi T_\xi y\), where
\(\gamma_\xi=c_\xi/c_1\), above every
\(\ell\nmid q_\xi\) and pointwise squared norm at most
\(e^{x^{202}b^2}\) for every conjugate of \(T_1y\).
Set
\[
 \mathcal Z=\{\,|\mathcal G|p\,s_0r_0\eta: \eta\in\mathcal S_H\,\}
      \subset V ,
\]
where \(\mathcal G=G_0\times G_1\) is the original finite group
and \(p=\rho(e_0)\) projects its principal-level space \(W\) onto
\(V\), as in Section~\ref{sec:notation-automorphic}.

This map is onto \(V\) and is a sum of integral
right translations with coefficients algebraic
integral at every coefficient embedding. Indeed its coefficient at
a group element is the sum of dimension times the
character value of the retained simple types. Its
conjugate absolute value is at most \(|\mathcal G|\),
by the bound of character values by dimension and the
sum-of-squares identity. By Lemma~\ref{lem:integral-finite-type-projection}
with the identity translate, the lifted projection is the same sum of
terminal right translates by integral first-block lifts. Each preserves
the unit gauge at every place above \(\ell\), so the same
\(\gamma_\xi\) clears every projected form at these places. For
\(\xi=\xi_\kappa\), apply this result at \(\iota\) and at
\(\iota\circ\mathrm{conj}\) to the same form
\(\gamma_\xi\Theta_\xi z\), for each \(z\in\mathcal Z\).
The second application supplies the conjugated coordinates in the
Gram pairing at \(\kappa\). The class
count at the original terminal level from Section~\ref{sec:terminal-classes}
and \(|\mathcal G|^4\) multiply the squared
pointwise bound by at most \(e^{x^{99}}\).
The total conjugate squared norm of each projected
form is therefore at most \(e^{2x_1^2b^2}\), by
\(x^{99}+x^{202}b^2\le2x_1^2b^2\).

For \(\xi=\xi_\kappa\) and \(p_{ij,k}=(\mu_{i+1}^0\mu_{j+1}^0,k)\), put
\[
 U_{ij,k}=\frac{F_{p_{ij,k},Q(\xi)}(\xi^{j+1})}
                   {F_{p_{ij,k},\varnothing}(1)} .
\]
Section~\ref{sec:critical-common-specialization} identifies the square of
the first factor of \(T_{ij}(\xi)\) with \(q_\xi^{-1}U_{ij,1}\).
For \(2\le k\le t\) the factor itself is \(U_{ij,k}\).
Consequently \eqref{eq:display-tp11} gives
\[
 \gamma_\xi\bar\gamma_\xi
   =q_\xi^{m^2t^2+m^2t+mr-m^2}
       \prod_{0\le i,j<m}\left(U_{ij,1}\prod_{k=2}^t U_{ij,k}^{\,2}\right)
   \in\overline{\mathbb Q}\cap\mathbb R_{>0}.
\]
Its valuations at \(\bar\kappa\) and \(\kappa\) agree on this same twist.
Since \(\ell\nmid q_\xi\), \eqref{eq:display-rt1} gives
\[
 v_\kappa\bigl((\gamma_\xi\bar\gamma_\xi)^{-1}\bigr)
 =-2\sum_{0\le i,j<m}v_\kappa T_{ij}(\xi)
 \ge -2m^2t e_\ell .
\]
By \eqref{eq:display-rt3}, with height multiplier \(1\),
\[
 \operatorname{Height}\bigl(
       (\gamma_{\xi_\kappa}\bar\gamma_{\xi_\kappa})^{-1}\bigr)
                    \le 2m^2t x_1<b .
\]
Indeed \(m^2\le4x\), \(t=5r<15x^5\), and for fixed \(\epsilon>0\)
and sufficiently large \(x\),
\[
 \log(2m^2t x_1)\le \log 120+6\log x+x^{\epsilon/6}
     <x^\epsilon<\log b .
\]

\begin{proposition}[Spanning vectors for the lattice completion]
\leavevmode\label{prop:marked-completion-vectors}
Choose \((\xi_\kappa)_\kappa\) as in Section~\ref{sec:common-critical-twist}.
There is a set \(\mathcal Z\subset V\) with
\[
 \operatorname{span}\mathcal Z=V,\qquad
 \|\sigma\Theta_1 z\|^2\le e^{2x_1^2b^2}
      \quad(z\in\mathcal Z,\ \sigma\in\operatorname{Aut}(\mathbb C)).
\]
For each \(\kappa\), the scalar \(\gamma_{\xi_\kappa}=c_{\xi_\kappa}/c_1\)
is nonzero and \(\gamma_{\xi_\kappa}\Theta_{\xi_\kappa}z\) is integral at
both \(\kappa\) and \(\bar\kappa\) for all \(z\in\mathcal Z\). Moreover,
\[
 \operatorname{Height}\bigl(
           ((\gamma_{\xi_\kappa}\bar\gamma_{\xi_\kappa})^{-1})_\kappa
                    \bigr)\le b .
\]
\end{proposition}

\subsection{Integral derivatives in the two norm formulas}
\label{sec:marked-both-norm-jets}

\sectionopening{In this subsection, we prove the integrality used by the two norm constructions in
Sections~\ref{sec:marked-norm-line}
and~\ref{sec:marked-norm-determinant}. Fourier inversion first reduces
the point indicators to translated vacuum vectors. At coefficient
primes outside the auxiliary support, the same denominator clears each
expansion.}

Fix a coefficient prime \(\ell\nmid q_Q\) and any embedding above it.
For a marked finite modulus \(\mathfrak m\) with
\(q_QD\in\mathfrak m\), Fourier inversion on the finite matrix
coordinates expresses its integral indicator datum as a combination
of translates, with roots of unity in the numerator. The Fourier
denominator divides
\[
   D^{2f n'n}
\]
in the chosen valuation, since \(\mathcal O_E/\mathfrak m\)
at \(\ell\) is a quotient of \(\mathcal O_E/(D)\) at \(\ell\)
and \([E:\mathbb Q]=2f\). The Fourier dual translations are
integral after multiplication by \(D\) above \(\ell\), by the
self-dual translation pairing. Thus multiplying by \(D^{2fn'n}\)
gives the standard datum of level \(\delta=D\), once the
vacuum has been normalized by \(s_{\rm vac}^{n'n}\). This
argument uses coprimality with \(q_Q\) alone. For a finite unitary change integral above \(\ell\), both it and its
inverse preserve the local lattice there. In the vacuum sum of
Section~\ref{sec:upper-cm-jet-transport} the index is therefore prime
to \(\ell\). For the norm-one determinant \(u\), choose \(h>0\) with
\(u^h=a k\) for rational \(a\) and an integral norm-one idele \(k\),
as in that section. Every conjugate of \(a\) is a unit above \(\ell\).
For each endpoint character \(\alpha\) of integral infinity weight,
\[
  \alpha_{\rm f}(u)^h=\alpha_{\rm f}(k)\alpha_\infty(a)^{-1}.
\]
Here \(\alpha_{\rm f}(k)\) is a root of unity, and \(\alpha_\infty(a)\)
is a monomial in conjugates of \(a\). Both are \(\ell\)-adic units.
Applying the same argument to the splitting character and using the
square identity for the Weil multiplier in
Section~\ref{sec:upper-cm-jet-transport} proves that the latter is a
unit as well. The Heisenberg phases are roots of unity, also above two. Thus this change preserves the integral span of
translates with \(D x\) integral above \(\ell\).

For the rank-one source and its rank-\(a_0\) column target take
\(D=M\) and \((n',n)=(a_0,1)\). The column polynomial has integral
coefficients and degree \(u=\sum_v(c_v-z)\). Using the ordinary jet
bound at the integral scale \(Md_Ks_{\rm jet}\) and homogeneity
at the actual scale \(\pi_Ms_{\rm jet}\) shows that the Fourier-cleared
column kernel has gauge at most
\(
 |\pi_M/(Md_K)|_\ell^u
\)
at its actual target point. Here the column kernel already includes
the vacuum scalar \(s_{\rm vac}^{a_0}\). Thus
\[
 M^{2fa_0}(Md_K)^u K_Q(g,h)
\]
has gauge at most one in the Weyl coordinates transported by \(h\).
The source vector is the constant \(1\) in the trivial
source weight. Here \(|\pi_M|_\ell\le1\) at every weight embedding since
\(\pi_M\in\mathcal O_K\). For arbitrary \(g,h\), apply weak approximation
to put each point into the integral subgroup above \(\ell\) by rational
left multiplication. Rational equivariance cancels both changes in the
transported source and target gauges, as in
Section~\ref{sec:completion-terminal-jets}. In particular the bound
applies to both coefficient embeddings in the Gram pairing and to the old
level primes and \(2\).

For the rank-two determinant point test take \(D=M^2\),
\((n',n)=(2,2)\), and \(Q(Z)=\prod_v\det Z_v^{k_v}\),
where \(k_v=c_v-1\). This polynomial has integer coefficients
and degree \(l=2\sum_v k_v\); the datum is the indicator
of the identity residue matrix. The point kernel uses the
unscaled vacuum and the unscaled homogeneous jet. The
normalized kernel is exactly the jet of the scalar-cleared
datum at the scale \(c=M^2d_Ks_{\rm jet}\).
By homogeneity,
\[
 s_p K^{\rm pt}_{Q,1}(h)=Q(\partial)\Theta_{F_h}(cz)\big|_{z=0},
 \qquad s_p=(M^2)^{8f}s_{\rm vac}^4c^l .
\]

Here \(F_h\) is the paired Weil translate at \((1,h)\)
of the identity-residue datum multiplied by
\((M^2)^{8f}s_{\rm vac}^{4}\). By weak approximation choose
\(\gamma\in U(I_2)(F_0)\) such that \(\gamma h\) is integral at all
places above \(\ell\). Under this rational move the determinant
character contributes \(A_\gamma=\prod_v\Phi_v(\det\gamma)^{k_v}\);
substitution of \(\Phi_v(\gamma^{-1})^{\mathsf t}Z_v\) in \(Q\)
contributes \(A_\gamma^{-1}\). Hence
\(K^{\rm pt}_{Q,1}(h)=K^{\rm pt}_{Q,1}(\gamma h)\).
The datum \(F_{\gamma h}\) is standard of level \(\delta=M^2\).
Applying \eqref{eq:display-i2} with both ranks two gives
\(s_pK^{\rm pt}_{Q,1}(h)\in\mathcal O\). This scalar is the same
for all point representatives and all moduli \(Q\).
The statement applies before the squared-modulus coefficient
system is formed and supplies integrality at both embeddings.

\section{Proof of the determinant estimate}
\label{sec:marked-determinant-assembly}

\sectionopening{In this section, we combine the determinant-ratio height of
Proposition~\ref{prop:chain-determinant-height} with the spanning
vectors of Proposition~\ref{prop:marked-completion-vectors}. At each coefficient
place, the same auxiliary twist works in both factors of the terminal
Hermitian pairing. This permits the use of the product formula in
Section~\ref{sec:gram-product-formula} and proves
Proposition~\ref{prop:marked-determinant}.}

\begin{proof}[Proof of Proposition~\ref{prop:marked-determinant}]
The proof applies to the original datum of
Section~\ref{sec:common-filling-assembly} at every sufficiently
large integer \(x\) for fixed \(d,\epsilon\).
Use the weighted chain \(T_\xi=L_\xi\) of
Section~\ref{sec:seesaw-normalization} and restrict it to \(V\).
The injectivity argument in
Section~\ref{sec:marked-chain-composition} uses the
first-arrow return and \eqref{eq:chain-gram-first-comparison} before division by the real square
factor. The single lifts are injective by
Section~\ref{sec:peak-period-injectivity} and Proposition~\ref{prop:common-period-adjoint}.

On this datum \(c_{\rm meas}\ne0\). Indeed, at \(C(S)\) the first
moment of Proposition~\ref{prop:orbital-diagonal-moment}, together
with the codimension bound of Section~\ref{sec:ramified-source}, gives
\[
 \|p(v_G\nu)^{-1/2}\Pi C^{-1}P_{C(S)}\|_{\mathrm{HS}}^2
     \ge (1-5b^{-4}-b^{-8})d_X>0 .
\]
Choose \(\phi\in S\) with \(p\Pi\phi\ne0\).
If \(c_{\rm meas}=0\), \eqref{eq:seesaw-measured-chain} would give
\(L_1\Pi\phi=0\), then \(L_1p\Pi\phi=0\) by
Lemma~\ref{lem:weighted-lower-equivariance}. This contradicts
injectivity on \(V\).

For each \(\kappa\) use the twist \(\xi_\kappa\) of
Section~\ref{sec:common-critical-twist}.
Its modulus is prime to the rational prime under \(\kappa\).
It supplies the same signed critical ratios and main Selmer
tests for all the original lift indices. The compression in
Section~\ref{sec:original-compression-bounds} therefore uses
the regular twist and its powers on the original good subspaces.
The finite spherical trace identity
\eqref{eq:marked-full-spherical-trace} identifies the corresponding
Rallis determinants. Equation~\eqref{eq:marked-chain-height-bound}
gives \(j_Z\le D(b+L-A)\) on this family.

Proposition~\ref{prop:marked-completion-vectors} supplies a spanning
set with
\[
 b_{\rm short}=2x_1^2b^2,\qquad j_\gamma\le b .
\]
At each \(\kappa\), the one scalar \(\gamma_{\xi_\kappa}\) clears these
forms at both \(\kappa\) and \(\bar\kappa\). The height multipliers
are independent of the coefficient place.

Fix an independent tuple \(y=(y_1,\ldots,y_n)\) as in the proposition.
The images of \(\mathcal Z\) span \(V/\langle y_1,\ldots,y_n\rangle\).
Choose \(z_1,\ldots,z_s\in\mathcal Z\) whose images form a basis of
that quotient. Then \((y,z)\) is one basis of \(V\) for all coefficient
places, and \(s=D-n\le4D/b^2\). The matrices \(U_\kappa,U_{\bar\kappa}\) supplied by
\(\operatorname{Ind}(y)\) both clear the lifted columns at the
same \(\xi_\kappa\), since its modulus is prime to \(\ell\).
In the application to translated images,
Proposition~\ref{prop:translated-norm-and-index} supplies these
matrices for the fixed tuple, simultaneously for every such twist.
The critical-value and Selmer estimates used in the determinant
ratio are those selected at \(\kappa\). The free terminal
classes give integral pairings at \(\kappa\), as proved in
Section~\ref{sec:gram-product-formula}.
Proposition~\ref{prop:mixed-gram-inequality} gives
\[
 \begin{aligned}
 0 &\le c+2\delta+s(2x_1^2b^2+b)+D(b+L-A)\\
   &\le c+2\delta+D(2b+L-A)\\
   &\le c+2\delta+D(3L-A),
 \end{aligned}
\]
Here \(L=faB^4\ge b\), and
\[
 s(2x_1^2b^2+b)\le D(8x_1^2+4/b)\le Db
\]
by \(s\le4D/b^2\) and \(x_1^{10^6}\le b\) for sufficiently large \(x\).
Rearranging gives \(D(A-3L)\le c+2\delta\), with the cutoff
depending only on the fixed \(d,\epsilon\).
\end{proof}

\part{The analytic conclusion}\label{part:analytic}

\section{The analytic criterion}\label{sec:criterion}

\sectionopening{In this section, we give an analytic criterion in terms of a one-sided prime sum. We
choose the auxiliary quadratic twist so that the resulting Dirichlet
\(L\)-functions have no zeros in a prescribed rectangle. Section~\ref{sec:prime-remainder} derives the estimate
used in the Mellin transform argument from
Proposition~\ref{prop:cancel}.}

\subsection{The one-sided Mellin criterion}
\label{sec:one-sided-mellin-argument}

\sectionopening{In this subsection, we use the prime sums of Section~\ref{sec:notation-prime-sums} to rule out zeros by positivity.}

Fix \(8\mid q_0\), a reduced class \(d_0\equiv7\bmod 8\),
and \(1/2<\beta<1\). The required bound is
\(R_{d,q_0}(x)\le x^{\beta-1}\) for all sufficiently large real
\(x\), for each prime \(d\equiv d_0\bmod q_0\). The threshold
may depend on \(d\). Here, with \(\varphi=\varphi(q_0)\),
\[
 \lambda(n)=\mathbf1_{n\equiv1\bmod q_0}\Lambda(n)(1-(n/d)),
 \qquad
 R_{d,q_0}(x)=\sum_{n\le x}\lambda(n)(n^{-1}-x^{-1})
                 -\frac{\log x}{\varphi}-c .
\]
For a character \(\chi\), let \(F_\chi\) be \(L(s,\chi)\)
with its pole removed by multiplication by \(s-1\) when
\(\chi\) is principal.

Dirichlet nonvanishing gives
\(F_\chi(1)\ne0\) for nonprincipal \(\chi\)
\cite[Theorem~4.9]{MV}. In the principal case,
\(F_\chi(1)=\prod_{p\mid\operatorname{mod}(\chi)}(1-p^{-1})\).
Set
\[
 D(s)=\sum_{\chi\bmod q_0}
 \left(\frac{F'_{\chi(\cdot/d)}(s)}{F_{\chi(\cdot/d)}(s)}
       -\frac{F'_\chi(s)}{F_\chi(s)}\right),
 \qquad c=\frac{D(1)-1}{\varphi}.
\]
The same definitions with modulus \(q=1\) give
\(R_{d,1}\) and \(c_{d,1}\). The character set is closed
under conjugation, so \(D(1)\) is real. No twisted character in this sum is principal.
\begin{lemma}[One-sided remainder criterion]\label{lem:positive-mellin-criterion}
Fix \(1/2<\beta<1\), \(H_0>0\), and a prime \(d\) in the prescribed
class. Suppose the twisted factors have no zeros in
\(\Re s\ge\beta,\ |\Im s|\le H_0\) and
\(R_{d,q_0}(x)\le x^{\beta-1}\) for all sufficiently large real \(x\).
Then the untwisted factors \(F_\chi\) have no zeros at
\[
                  \Re s>\beta,\qquad |\Im s|\le H_0 .
\]
\end{lemma}

\begin{proof}

For \(N=\lfloor x\rfloor\ge2\), the identity
\(\sum_{n\le N}\Lambda(n)\lfloor N/n\rfloor=\log(N!)\) and
\(\lfloor N/n\rfloor\ge N/(2n)\) give
\[
 0\le \sum_{n\le x}\frac{\lambda(n)}n
 \le 2\sum_{n\le N}\frac{\Lambda(n)}n
 \le \frac{4\log(N!)}{N}.
\]
Thus \(R_{d,q_0}(x)=O_{d,q_0}(1+\log x)\).
For \(\Re s>1\), the Mellin integral is absolutely convergent.
Orthogonality, the Euler products and termwise integration give
\[
 \sum_n\lambda(n)n^{-s}=\frac{D(s)+(s-1)^{-1}}{\varphi},
 \qquad
 \int_n^\infty (n^{-1}-x^{-1})x^{-s}\,dx=\frac{n^{-s}}{s(s-1)}.
\]

The transforms of \(\log x\) and \(1\) are
\((s-1)^{-2}\) and \((s-1)^{-1}\), respectively. Therefore
\begin{equation}\label{eq:remainder-mellin-transform}
 \mathcal M_R(s)=\int_1^\infty R_{d,q_0}(x)x^{-s}\,dx
       =\frac{D(s)-1-s(D(1)-1)}{\varphi s(s-1)}
                   \qquad(\Re s>1).
\end{equation}
The singularity at \(s=1\) is removable. If the twists
have no zeros in \(\Re s\ge\beta,\ |\Im s|\le H_0\), then
for \(s\ne1\) in this region the residue is
\[
 \operatorname{Res}_{w=s}\mathcal M_R(w)
       =\frac{\sum_\chi\operatorname{ord}_s F_\chi}
              {\varphi s(1-s)} .
\]
The rectangle includes the real interval \((\beta,1)\), so each
twisted logarithmic derivative is holomorphic there, including
those of the real characters. At a real zero \(s\) of an
untwisted factor in this interval the residue is strictly positive,
since \(s(1-s)>0\) and \(\sum_\chi\operatorname{ord}_sF_\chi>0\).
For \(s\ge1\) it vanishes by holomorphy at \(1\) and nonvanishing
of the untwisted factors on \(\Re s>1\).

For \(x\ge X_0\) sufficiently large put
\(h(x)=x^{\beta-1}-R_{d,q_0}(x)\ge0\).
For \(\Re s>1\), its Mellin transform is
\begin{equation}\label{eq:positive-mellin-tail}
 \int_{X_0}^{\infty}h(x)x^{-s}\,dx
   =\frac{1}{s-\beta}-\mathcal M_R(s)
     -\int_1^{X_0}\bigl(x^{\beta-1}-R_{d,q_0}(x)\bigr)x^{-s}\,dx .
\end{equation}
The last integral is entire. If the real abscissa of convergence were
\(a>\beta\), the transform would have a singularity at \(a\).
Indeed, if it were holomorphic there, a Taylor expansion
about \(a+\delta\) would reach \(a-\delta/2\) for sufficiently
small \(\delta>0\). The Taylor coefficients with the argument
written as \(a+\delta-s\) are the nonnegative moments
\(\int_{X_0}^\infty h(x)x^{-a-\delta}(\log x)^n\,dx/n!\).
Tonelli would then give convergence at \(a-\delta/2\).
The only allowed singularity at \(a>\beta\) is a pole of
negative residue, which would make the nonnegative Mellin
integral tend to \(-\infty\) from the right. Hence the
transform converges on \(\Re s>\beta\). If an untwisted
factor has a zero \(\rho\) with \(\Re\rho>\beta\) and
\(|\Im\rho|\le H_0\), the residue formula contradicts
holomorphy there.
\end{proof}

\subsection{Choosing a twist with no zeros in the rectangle}
\label{sec:twist-zero-free-rectangle}

\sectionopening{In this subsection, we choose the prime needed for the Mellin criterion of Section~\ref{sec:one-sided-mellin-argument}.}

\begin{proposition}[A quadratic twist avoiding a fixed box]\label{prop:zero-free-auxiliary-twist}
Fix \(1/2<\beta<1\) and \(H_0>0\).
There is a prime \(d\equiv d_0\bmod q_0\) such that
\[
 L(s,\chi(\cdot/d))\ne0
 \quad(\chi\bmod q_0,\ \Re s\ge\beta,\ |\Im s|\le H_0).
\]
\end{proposition}

\begin{proof}

For simultaneous twist selection set
\[
 \mathcal P=\{d\text{ prime}:d\equiv d_0\pmod{q_0}\}.
\]
Fix a character \(\xi\bmod q_0\), and let \(\xi^*\) be its
primitive inducing character. Since \(d_0\) is a reduced class,
\(d\nmid q_0\) for \(d\in\mathcal P\). The two primitive characters in
\(\chi=\xi^*(\cdot/d)\) have coprime conductors, so their product
has conductor \(Q=\operatorname{cond}(\xi^*)d>1\).
The Euler factors removed from \(L(s,\chi)\) in passing to the
twist modulo \(q_0d\) are nonzero on \(\Re s>0\).
For \(d\le X\) put \(T_{\rm an}=(q_0X)^{1/2}\ge\sqrt Q\), and let
\(j\in\{0,1\}\) be the parity of \(\chi\). For \(a=\chi,\mu\chi\) set
\[
 \theta_a(y)=y^{1/2}\sum_{n\ge1}a(n)(ny)^j e^{-\pi(ny)^2},
 \qquad
 J_d=\int_{1/T_{\rm an}}^\infty\bigl(|\theta_\chi(y)|+
                         |\theta_{\mu\chi}(y)|\bigr)\frac{dy}{y}.
\]
Here \(J_d=J_{d,\xi}(T_{\rm an})\) depends on both the character
and the cutoff. Put \(\Gamma_j(s)=\pi^{-(s+j)/2}\Gamma((s+j)/2)/2\).
For \(\Re s>1\) the Gaussian Mellin integral gives
\[
 \Gamma_j(s)L(s,\chi)
     =\int_0^\infty\theta_\chi(y)y^{s-1/2}\,\frac{dy}{y}.
\]
By the theta functional equation \cite[Theorem~10.6, with \(z=Qy^2\)]{MV},
\(\theta_\chi(y)=\varepsilon_\chi\theta_{\bar\chi}(1/(Qy))\),
where \(|\varepsilon_\chi|=1\). This continues the integral to the
whole strip. At \(\Re s=1/2\), substitute \(y\mapsto 1/(Qy)\)
in the integral below \(Q^{-1/2}\). Since
\(|\theta_{\bar\chi}(y)|=|\theta_\chi(y)|\) and \(1/T_{\rm an}\le Q^{-1/2}\),
we obtain \(|\Gamma_j(s)L(s,\chi)|\le 2J_d\).
Let \(M(s)\) be the Mellin integral of
\(\theta_{\mu\chi}(y)y^{s-1/2}\) from \(1/T_{\rm an}\) to \(\infty\)
with measure \(dy/y\). Then
\(K(s)=\Gamma_j(s)L(s,\chi)M(s)-\Gamma_j(s)^2\)
satisfies \(|K|\ll 1+J_d^2\) on \(\Re s=1/2\).
On \(\Re s=2\) the full reciprocal integral equals
\(\Gamma_j(s)/L(s,\chi)\). Uniformly on this line the
removed tail is bounded by
\[
 \int_0^{1/T_{\rm an}}y^{3/2}O(y^{-1/2})\,\frac{dy}{y}=O(T_{\rm an}^{-1}).
\]
The Euler integral for \(\Gamma_j\) and absolute
convergence of the Dirichlet series bound
\(\Gamma_j(s)L(s,\chi)\) uniformly.

Thus \(|K|\ll T_{\rm an}^{-1}\)
there. Theta reflection gives exponential decay at \(0\)
as well as at \(\infty\). Thus the absolute Mellin integral
bounds \(\Gamma_j L\) on the closed strip for fixed \(\chi\).
The truncated integral and the gamma factor are bounded there
by their absolute integrals. The two boundary estimates above
are uniform in \(\chi,T_{\rm an}\).
Suppose \(J_d\le T_{\rm an}^\kappa\) with \(\kappa=(\beta-1/2)/8\).

For \(\lambda=(\Re s-1/2)/(3/2)\), the three-lines theorem
gives
\[
  |K(s)|\ll T_{\rm an}^{2\kappa(1-\lambda)-\lambda}
        \le T_{\rm an}^{-5(\beta-1/2)/12}
        \quad(\beta\le \Re s\le1).
\]
In particular \(K=o(1)\) for the fixed range
\(\beta\le\Re s\le1,\ |\Im s|\le H_0\). On a zero in this box
\(K=-\Gamma_j(s)^2\), whose absolute value has a positive
lower bound depending only on \(\beta,H_0\) for the two parities.
Thus, for sufficiently large \(T_{\rm an}\), a zero forces
\(J_{d,\xi}(T_{\rm an})>T_{\rm an}^{\kappa}\), uniformly in \(Q\le T_{\rm an}^2\).
This includes a possible real zero. The Euler product handles \(\Re s>1\).

For \(d\equiv7\bmod8\), quadratic reciprocity gives
\((n/d)=(-d/n_{\rm odd})\), where \(n_{\rm odd}\) is the odd
part of \(n\). The parity \(j\) depends only on \(\xi\) in the
prescribed class. For each of \(b(n)=\xi^*(n),\,\mu(n)\xi^*(n)\) put
\[
 \Theta_b(h,y)=y^{1/2}\sum_{n\ge1} b(n)
     \Bigl(\frac{-h}{n_{\rm odd}}\Bigr)(ny)^j e^{-\pi(ny)^2}.
\]
At \(h=d\in\mathcal P\) the two sums are respectively
\(\theta_\chi(y)\) and \(\theta_{\mu\chi}(y)\). For either sum,
\[
 \sum_{\substack{d\le X\\d\in\mathcal P}}|\Theta_b(d,y)|^2
     \le\sum_{1\le h\le X}|\Theta_b(h,y)|^2.
\]
For \(n\le A,\ m\le B\), there are
\(O(\sqrt{AB}\log(2\min(A,B)))\) pairs for which
\((nm)_{\rm odd}\) is a square.

Indeed write
\(n=2^a k h_1^2,\ m=2^b k h_2^2\) with \(k\) odd squarefree and
sum the upper bound \(\sqrt{AB}/(k2^{(a+b)/2})\).
These pairs contribute at most \(X\) each before applying the weights.
For every other pair \(u=(nm)_{\rm odd}\) has a prime factor of odd
multiplicity, so \(h\mapsto(h/u)\) is a nonprincipal character modulo \(u\).
The constant sign \((-1/u)\) has modulus one. P\'olya--Vinogradov
\cite[Theorem~9.18]{MV} therefore bounds the sum over \(h\le X\) by
\(O(\sqrt u\log (2u))\), also for an imprimitive character.
Summing over dyadic Gaussian ranges in \(ny,my\) gives
\[
 \sum_{1\le h\le X}|\Theta_b(h,y)|^2
       \ll_\eta X\log(2/y)+y^{-2-2\eta}\qquad(1/T_{\rm an}\le y\le1).
\]
In this sum the factor \(y\) from the squared normalization
reduces the diagonal count at \(A,B\asymp y^{-1}\) to
\(O(\log(2/y))\).

The off-diagonal bound before that factor is
\(O(y^{-3-2\eta})\). The polynomial parity factor is absorbed
by reducing the Gaussian exponent. For \(y>1\) the same
expansion decays exponentially. Cauchy--Schwarz gives
\begin{equation}\label{eq:zero-box-mean}
 \sum_{\substack{d\le X\\d\in\mathcal P}}J_d
 \ll_\eta X\!\left(1+\int_{1/T_{\rm an}}^{1}
                    \sqrt{\log(2/y)}\,\frac{dy}{y}\right)
       +\sqrt X\int_{1/T_{\rm an}}^{1}y^{-2-\eta}\,dy
 \ll_{q_0,\eta}T_{\rm an}^{2+\eta}.
\end{equation}
Let \(\mathcal B\subseteq\mathcal P\) consist of the primes for
which at least one prescribed twist has a zero in the fixed box.
For each sufficiently large \(X\), use the same \(T_{\rm an}=\sqrt{q_0 X}\)
in \eqref{eq:zero-box-mean} for every \(\xi\). With \(\eta=\kappa/2\),
\[
 \#\{d\le X:d\in\mathcal B\}
 \le T_{\rm an}^{-\kappa}
       \sum_{\xi\bmod q_0}\sum_{\substack{d\le X\\d\in\mathcal P}}
          J_{d,\xi}(T_{\rm an})
 \ll_{q_0,\beta,H_0} X^{1-\kappa/4}.
\]
Here the outer sum runs over characters. Partial summation gives
\(\sum_{d\in\mathcal B}d^{-1}<\infty\). The reciprocal sum of
primes in the prescribed reduced class diverges
\cite[Corollary~4.12(c)]{MV}, so some prime from the class
avoids all the bad zeros.
\end{proof}

With \(q_0=18480\) and \(d_0=9239\), the principal character
modulo \(q_0\) suffices for classical RH. Its Euler factors
relative to \(\zeta(s)\) are nonzero for \(\Re s>0\).
The functional equation gives the other half of the
critical strip. The bound on \(R_{d,q_0}\) is the needed
conclusion of the common-datum comparison in Section~\ref{sec:joint}.

\section{The bound for the prime remainder}\label{sec:prime-remainder}

\sectionopening{In this section, we apply the cancellation estimate of Proposition~\ref{prop:cancel} to
the prime sum of Section~\ref{sec:criterion}. The error from the
auxiliary scale \(x_1\) is estimated with the fixed-modulus prime
number theorem. We then pass from integer to real arguments before
applying the criterion.}

\begin{proposition}[The one-sided prime-remainder bound]\label{prop:real-prime-remainder}
Set \(q_0=18480\) and \(d_0=9239\). For each prime
\(d\equiv d_0\pmod{q_0}\) and \(0<\epsilon<1/100\), there is a
constant \(C_{q_0,d,\epsilon}\) with
\[
 R_{d,q_0}(y)\le C_{q_0,d,\epsilon}y^{-1/2+6\epsilon}
\]
for all sufficiently large real \(y\).
\end{proposition}

\begin{proof}

Write \(B=\log b\), \(u=\#\Phi_a\), \(v=|T|>0\), and
\(\mathcal R\) for the total remainder defined in
Section~\ref{sec:joint}. The exact expansion is
\[
 \frac{\mathcal R}{av}=
 R_{d,q_0}(x)-R_{d,q_0}(x_1)+\frac{u}{v}R_{d,1}(x_1).
\]
The datum has \(u/v\le B\) and \(f=\varphi(q_0)u\).
Thus \(m\mathcal R\le faB^5\) gives
\[
 R_{d,q_0}(x)\le
 \frac{\varphi(q_0)B^6}{m}
 +|R_{d,q_0}(x_1)|+B|R_{d,1}(x_1)|.
\]

For each \(q\in\{q_0,1\}\), apply the prime number theorem in arithmetic
progressions \cite[Corollary~11.19]{MV} modulo \(qd\).
The reduced classes above \(1\bmod q\) run through
\((\mathbb Z/d)^\times\), on which \(\sum_{a}\chi_d(a)=0\).
Powers of \(d\) contribute \(O_d(\log t)\). Hence for every \(A>0\),
\[
 S_q(t):=\sum_{n\le t}\lambda_{d,q}(n)
  =\frac{t}{\varphi(q)}+O_{q,d,A}\bigl(t(\log t)^{-A-1}\bigr).
\]
Termwise integration gives
\(\sum_{n\le y}\lambda_{d,q}(n)(1/n-1/y)=\int_1^y S_q(t)t^{-2}\,dt\).
Consequently, for some constant \(C_q\),
\[
 R_{d,q}(y)=C_q-c_{d,q}+O_{q,d,A}\bigl((\log y)^{-A}\bigr).
\]
By boundedness and dominated convergence,
\[
 \lim_{s\downarrow1}(s-1)\int_1^\infty R_{d,q}(y)y^{-s}\,dy
  =\lim_{s\downarrow1}\int_0^\infty
     R_{d,q}\!\left(e^{u/(s-1)}\right)e^{-u}\,du=C_q-c_{d,q}.
\]
Formula~\eqref{eq:remainder-mellin-transform}, with \(D_q\) in place
of \(D\), is regular at \(1\), so \(C_q=c_{d,q}\) for both moduli.

Choose \(0<\epsilon<1/100\) and use a datum at each large
integer \(x\), with \(B\le2x^\epsilon\), \(m\ge\sqrt x\), and
\(\log x_1\ge x^{\epsilon/12}\). Take \(A>24/\epsilon\) in the
fixed-modulus bound. Both remainders at \(x_1\) are at most
\(x^{-2}\) in absolute value for sufficiently large \(x\).
Consequently
\[
 R_{d,q_0}(x)\le (64\varphi(q_0)+3)x^{-1/2+6\epsilon}.
\]
For real \(y\ge2\), put \(n=\lfloor y\rfloor\). The defining finite sum
has no new term between \(n\) and \(y\), so
\[
 R_{d,q_0}(y)-R_{d,q_0}(n)
   = S_{q_0}(n)\frac{y-n}{ny}-\frac{\log(y/n)}{\varphi(q_0)}
   \le \frac{S_{q_0}(n)}{ny}\ll_{q_0,d}y^{-1}.
\]
For \(t=-1/2+6\epsilon\in(-1,0)\) we have
\(n^t\le 2^{-t}y^t\) and \(y^{-1}\le y^t\). The integer bound therefore
gives \(R_{d,q_0}(y)\le C_{q_0,d,\epsilon}y^t\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rh}]
Suppose \(\zeta(\rho)=0\) with \(\rho\) nontrivial and
\(\Re\rho>1/2\). Choose
\[
 \tfrac12<\beta<\min(1,\Re\rho),\qquad H_0>|\Im\rho|.
\]
Use Proposition~\ref{prop:zero-free-auxiliary-twist} to fix a prime
\(d\) whose twists have no zeros in the rectangle. Choose \(0<\epsilon<1/100\) with
\(6\epsilon<\beta-1/2\). Proposition~\ref{prop:real-prime-remainder} gives, for all
sufficiently large real \(x\),
\[
 R_{d,q_0}(x)\le C_{q_0,d,\epsilon}x^{-1/2+6\epsilon}\le x^{\beta-1}.
\]
Lemma~\ref{lem:positive-mellin-criterion} excludes \(\rho\). The functional equation gives
the same exclusion for \(\Re\rho<1/2\).
\end{proof}

\appendix
\phantomsection
\addcontentsline{toc}{part}{Appendices}
\section{Period rings and integral comparison matrices}
\label{sec:crystalline-coordinate-appendix}

\sectionopening{In this appendix, we construct the coordinate maps and comparison
matrices for the local lattices of Section~\ref{sec:relative-crystalline-colength}.
The approximation and divisibility results give the integral
period bases used in Appendix~\ref{sec:crystalline-basis-appendix}.}

Use the local representations, jump convention and normalized
defect of Section~\ref{sec:relative-crystalline-colength}.
Here \(p\) is the residue characteristic at the coefficient place.

\subsection{Integral coordinates for the period basis}
\label{sec:period-chart-coordinates}

\sectionopening{In this subsection, we construct coordinate maps from \(A_{\inf}\) to the power series
ring \(S\). The construction uses the graded modules for the ideal
\((p,z)\), and it extends to the bounded period ring.
Section~\ref{sec:period-hodge-retraction} uses these maps to preserve
divisibility at the de Rham period.}

Write \(A=A_{\inf}=W(\mathcal O_{\mathbb C_p^\flat})\),
\(S=W(k)[[z]]\subset A\), and \(I=(p,z)A\).
Use the chosen Teichm\"uller coordinate \(z\) and generator
\(E=p+z^e u\) of \(\ker\theta\) from
Section~\ref{sec:coefficient-hodge-tate-intervals}, or
\(E=p-z^e\) in the tame chart constructed below.
Here \(k\) is the chart residue field, \(e\) the absolute ramification
index of the chart field, and \(u\in S^\times\).
\begin{lemma}[Graded coordinates of the period ring]\label{lem:period-chart-graded-coordinates}
The ring \(A\) is complete and separated for \(I=(p,z)A\).
For each \(n\ge0\), there is an isomorphism
\[
 \bigoplus_{i=0}^n A/I\xrightarrow{\ \sim\ } I^n/I^{n+1},
 \qquad (\bar a_i)_i\longmapsto
       \left[\sum_{i=0}^n a_i p^i z^{n-i}\right].
\]
\end{lemma}

\begin{proof}

The reduction of \(z\) in the tilt is nonzero and is a nonunit. The ring \(A\) is \(p\)-torsion free and
\(A/p\) is a complete rank-one valuation ring.
Multiplication by \(z\) is injective on \(A/p^m\)
for each \(m\), by induction using \(A/p\).
Also \(A/p^m\) is complete and separated for its
\(z\)-adic topology. To see the induction, use
\(p^{m-1}A/p^m\simeq A/p\), with its induced
topology: if \(z^h a\) is in \(p^{m-1}A\),
then \(a\in p^{m-1}A\) by \(z\)-injectivity modulo
\(p^{m-1}\). Thus the induced topology on the kernel
of \(A/p^m\to A/p^{m-1}\) is its own \(z\)-adic
topology. Lift the limit in the quotient and
then take the limit in this kernel, using
successive corrections modulo \(z^h\).
These completions and the \(p\)-adic completeness
of \(A\) give \(I\)-adic completeness because the
ideals \((p^m,z^h)\) are cofinal with the \(I^n\).

For each \(n\), the monomials \(p^i z^{n-i}\),
\(0\le i\le n\), identify \(I^n/I^{n+1}\) with
\((A/I)^{n+1}\). Surjectivity follows by expansion.
For injectivity reduce a relation modulo \(p\)
and cancel \(z^n\) to see that its coefficient of
\(z^n\) lies in \(I\). Subtract that term.
The intersection \(pA\cap I^{n+1}=pI^n\)
follows by reducing a generating expression for
\(I^{n+1}\) modulo \(p\): its pure \(z\)-term has
coefficient divisible by \(p\). Divide the
remaining relation by \(p\) and induct on \(n\).
This proves the asserted graded formula.
\end{proof}

Choose a \(k\)-basis of \(A/I\) containing \(1\),
and lift its vectors to \(A\), using \(1\) for the
distinguished lift. The graded formula shows that
the resulting map \(\bigoplus_i S/(p,z)^n\to A/I^n\)
is an isomorphism for each \(n\).
Passing to compatible quotients gives the
\(S\)-linear coordinates \(F_i:A\to S\).
They separate elements, preserve both \(p\) and
\(z\) divisibilities, and the coordinate of the
lift \(1\) is the retraction \(F_0|_S=\operatorname{id}_S\).
The same construction with the finite quotient
filtrations gives coordinates continuous in \(I\).

For the bounded period ring, realize
\(B^+=A_{\max}[1/p]\) with \(A_{\max}\) the
\(p\)-adic completion of \(A[E/p]\).
For any \(S\)-linear \(F:A\to A\), first extend by inverting
\(p\). Since \(E\in S\), the extended map sends
\((E/p)^j a\) to \((E/p)^j F(a)\). For a polynomial relation
multiply by a power of \(p\) clearing the denominators,
use \(S\)-linearity in \(A\), and cancel that power.
The extension preserves \(A[E/p]\), hence extends
continuously to \(A_{\max}\) and \(B^+\).
It commutes with multiplication by \(S[E/p][1/p]=S[1/p]\)
and, by continuity, with multiplication by its closure \(S_B\) in \(B^+\).
For the coordinate maps \(F_i:A\to S\) the extension
takes values in \(S_B\). This also identifies \(S_B\) with the
scalars whose multiplication commutes with every \(S\)-linear
endomorphism of \(B^+\) carrying \(A_{\max}\) into itself.
Indeed such endomorphisms are continuous and commute with
\(S[1/p]\), hence with its closure \(S_B\). Conversely, for
any scalar \(b\) in this commutant, the distinguished coordinate
satisfies \(b=b\,\widehat F_0(1)=\widehat F_0(b)\in S_B\).
Frobenius preserves \(S_B\): it preserves \(S\), and
\(\varphi(E)/p=1+(z^e)^p\varphi(u)/p\) if
\(E=p+z^e u\). The relation \(z^e/p=(E/p-1)/u\)
puts this expression in \(S[E/p]\). For any finite
tuple \(y\) over \(B^+\) and any precision \(p^j A_{\max}\),
approximate its entries by polynomials in \(E/p\)
after clearing \(p\)-denominators.

Expand the finitely
many coefficients of these polynomials in the chart basis
modulo a high power of \((p,z)\). Since
\((p,z)^eA\subset pA_{\max}\), truncating the coordinate
expansion of \(y\) to a common finite set of indices
approximates \(y\) to the specified precision.
In particular, if \(U y_j=E^h x_j\) with
\(y_j\in S_B^d\), an \(A\)-linear relation
among the \(x_j\) is the same as the relation
among the \(y_j\). Applying each extended coordinate
to the latter produces its \(S\)-coordinate relation
among the \(x_j\).
Thus an \(S\)-independent family in the solution module
is \(A\)-independent, and its cardinality is at most \(d\).

For a matrix \(U\) invertible over the fraction field
of \(B^+\), let \(\mathcal P\) be the submodule of \(A^d\)
of vectors \(x\) for which \(Uy=E^h x\) has a solution
\(y\in S_B^d\). It is \((p,z)\)-adically separated inside
\(A^d\), and \(p\)-saturated since \(1/p\in S_B\).
Multiplication by \(p\) is injective,
and \(z\) is injective modulo \(p\mathcal P\),
since \(\mathcal P\) is \(p\)-saturated.
Hence its associated graded module has the same
monomial formula with \(\mathcal P/(p,z)\mathcal P\)
as coefficient space.
Any independent family of residue vectors lifts
to an independent family over \(S\), by taking
the least \((p,z)\)-order in a presumed relation.
So the residue space has dimension at most \(d\).
Lift a basis, and express any element of
\(\mathcal P\) successively modulo \((p,z)^n\)
in those lifts. The finitely many coefficients
converge in \(S\). Separation of \(\mathcal P\)
now gives an exact expression. In particular the
solution module is finite free over \(S\).

Finally a principal ideal \((\delta)\) with
\(p\nmid\delta\) is closed in \(A\) for the topology
of \((p,z)\). There is \(k>0\) such that
\(\bar\delta\mid\bar z^k\) in the rank-one valuation
ring \(A/p\). Write \(\delta u=z^k+pv\).
Modulo \(p^m\), the geometric sum gives
\[
 \delta u\sum_{i=0}^{m-1}z^{k(m-1-i)}(-pv)^i
   =z^{km}.
\]
If \(\delta a_j\) is a Cauchy sequence in \(A\) for
\((p,z)\), then modulo \(p^m\) it is Cauchy for \(z\).
Multiplying any difference in \(z^{L+km}(A/p^m)\)
by the displayed multiplier and cancelling the
nonzero divisor \(z^{km}\) puts the difference
of the \(a_j\)'s in \(z^L(A/p^m)\).
This works for every \(L,m\). The \(a_j\) therefore
converge in \(A\), and their product with \(\delta\)
has limit in \((\delta)\).
The topology of \((p,\xi)\) is the same here, since
\(\xi\) is associated to \(E=z^e a+p\) with \(a\)
a unit of the chart.
This supplies the closedness used to pass from
the finite coordinate partial sums to divisibility
in the basis proof.

\subsection{Integral approximation in the fixed period chart}
\label{sec:period-chart-approximation}

\sectionopening{In this subsection, we use the coordinate maps of
Section~\ref{sec:period-chart-coordinates} and the Ax--Sen--Tate
theorem to approximate fixed tilt vectors. The approximation gives
equality in the prescribed tilt component modulo \(p\). It is used to
prove that the determinant in
Section~\ref{sec:local-integral-period-frame} is nonzero modulo \(p\).}

For the chart \(S\subset A_{\inf}\) of the preceding construction
and each integer \(j\ge0\), put
\(\theta_j=\theta\circ\varphi^{-j}\) and \(E_j=\varphi^jE\in S\).
The map \(\theta_j:A_{\inf}\to\mathcal O_{\mathbb C_p}\)
is surjective, with kernel \((E_j)\), since \(E\)
is associated to a generator of the kernel of
\(\theta\). For any \(S\)-linear map \(F:A_{\inf}\to S\),
\(\alpha\in S\), \(r\in A_{\inf}\), the implication
\[
 \theta_j(\alpha)\mid\theta_j(r)
 \quad\Longrightarrow\quad
       F(r)-\alpha x\in E_j S\quad\text{for some }x\in S
\]
follows by lifting an integral quotient to \(a\in A_{\inf}\).
Then \(r-\alpha a=E_j b\) and one can take \(x=F(a)\).
This gives the preservation of divisibility by \(p\)
in the residue at the \(j\)-th component for every
chart coordinate map used in the period basis.

Now let \(y\in\mathcal O_{\mathbb C_p^\flat}\)
be fixed by the pointwise fixer of \(S\).
For each \(m\ge0\) put \(t=\theta_m([y])\), with
\([y]\) the Teichm\"uller lift.
It is integral and fixed by the same group.
Put \(K_0=W(k)[1/p]\), \(\pi_j=\theta_j(z)\), and
\(K_j=K_0(\pi_j)\). Here \(\pi_0\) is a uniformizer of
the chart field, and \(\pi_{j+1}^p=\pi_j\). If
\(P\in W(k)[X]\) is the Eisenstein polynomial of \(\pi_0\)
over \(K_0\), then \(P(X^{p^j})\) is Eisenstein for every \(j\).
Thus \(\mathcal O_{K_j}=W(k)[\pi_j]\). The map \(\theta_j\)
acts on \(W(k)\) through inverse Witt Frobenius to the power
\(j\), and a series in \(z\) evaluates to a convergent series
in \(\pi_j\). Consequently
\[
 R_j=\theta_j(S)=\mathcal O_{K_j},\qquad
 K_\infty=\bigcup_{j\ge0}K_j\subset\overline{\mathbb Q}_p.
\]
Its fixer equals the pointwise fixer of \(S\).
For the converse direction, if a Galois element fixes
every \(\theta_j(s)\), then all \(\theta_j\) kill \(gs-s\).
Those values modulo \(p\) are all the components
of the first Witt coordinate of \(gs-s\) in the tilt.
That coordinate is zero. Divide \(gs-s\) by \(p\),
and repeat using \(p\)-torsion freeness of
\(\mathcal O_{\mathbb C_p}\) and \(p\)-adic separatedness
of \(A_{\inf}\). It follows that \(gs=s\).

By the Ax--Sen--Tate fixed field theorem \cite[theorem, p.~417]{AxZeros}, \(t\) is
in the closure of \(K_\infty\). Choose \(x\in K_\infty\)
with \(|x-t|_p<|p|_p\), so \(x\) is integral.
Choose \(j_0\) with \(x\in K_{j_0}\). For every
\(j\ge j_0\), integrality gives \(x\in R_j\), so some
\(s_j\in S\) satisfies \(\theta_j(s_j)=x\equiv t\bmod p\).
The \(j\)-th tilt component of \(s_j\bmod p\) therefore
equals the \(m\)-th component of \(y\). For a fixed finite
tuple of such \(y\), taking the largest of the finitely many
thresholds gives these equalities simultaneously at every
sufficiently late component.

\subsection{Uniform denominator clearing in period coordinates}
\label{sec:period-period-contraction}

\sectionopening{In this subsection, we combine division in \(A_{\max}\) with a Frobenius relation to
obtain a bound for integral denominators in the solution module of
Section~\ref{sec:period-chart-coordinates}. The bound applies
uniformly to all its coordinate maps and is used in
Section~\ref{sec:period-period-saturation}.}

In \(A=A_{\inf}\) choose the cyclotomic generator of \(\ker\theta\)
as in \cite[\S3.3, before Definition~3.22]{BMSIntegral}. Explicitly,
\[
 \tau=[\epsilon^{1/p}]-1,\qquad
 \xi=\sum_{i=0}^{p-1}(1+\tau)^i,\qquad
 \varphi(\tau)=[\epsilon]-1=\mu=\xi\tau .
\]
Thus \(E/\xi\in A^\times\).
Put \(R=A[X]/(pX-\xi)\). If \(pF=(pX-\xi)G\) in \(A[X]\),
then \(\bar\xi\,\bar G=0\) in \((A/p)[X]\).
Since \(\bar\xi\ne0\) in the tilt domain, \(G=pG_1\).
Cancelling \(p\) shows that \(R\) is \(p\)-torsion free.
Its \(p\)-adic completion \(A_{\max}\) is also
\(p\)-torsion free: an element killed by \(p\) has
component modulo \(p^{m+1}\) in \(p^mR/p^{m+1}R\)
for every \(m\), hence is zero. Dividing compatible
components by \(p\) at one higher precision also gives
\(A_{\max}/pA_{\max}=R/pR=(A/(p,\xi))[X]\).
A polynomial with monic reduction acts injectively on
this quotient. Induction proves that its multiplication
is \(p\)-saturated at every finite depth.

An element \(a\in A\) that lies in \(p^mA_{\max}\)
belongs to \((p,\xi)^m A\).
Indeed for \(m>0\), \(\theta(a)\in p^m\mathcal O_{\mathbb C_p}\);
lift the quotient under \(\theta\) to \(c\in A\).
Then \(a=\xi w+p^m c\) with \(w\in A\).
Using \(\xi=pX\) and cancelling \(p\) shows
\(Xw\in p^{m-1}A_{\max}\).
The preceding regularity and induction put
\(w\) in \((p,\xi)^{m-1}\).
The reverse inclusion uses \(\xi=pX\) directly.

Since \(\xi-p\in\tau A\), we have
\(p(X-1)=\tau u\) for an integral \(u\).
Every \(y\in A_{\max}\) is \(a+(X-1)b\) with
\(a\in A,\ b\in A_{\max}\). This follows by
polynomial division modulo \(p\) and successive
lifts modulo all powers of \(p\).
Inducting on \(j\) and using \(p(X-1)=\tau u\)
gives
\(p^j y\in A+\tau^j A_{\max}\).

Let \(V\subset A_{\max}\) and suppose for each \(v\in V\)
there is \(w\in V\) such that \(\xi^h v=u_0\varphi(w)\)
with \(u_0\in A\) fixed.
Then for every \(m\ge0\) there exists \(a_m\in A\)
with
\[
  p^{h+1}v-a_m\in\tau^{h+1}p^m A_{\max}.
\]
The case \(m=0\) follows from the preceding polynomial
division. For \(m+1\), apply \(\varphi\) to the
congruence for \(w\) and multiply by \(u_0\).
The error acquires \((\xi\tau)^{h+1}\).
After factoring out \(\xi^h\), the remaining
factor \(\xi=pX\) contributes one extra \(p\).
Here \(u_0\varphi(a_m(w))\in A\cap\xi^h B^+=\xi^h A\).
Indeed, if \(a=\xi^h y\in A\) with \(y\in B^+\) and \(h>0\),
evaluate at \(X=0\) to obtain \(\theta(a)=0\). Thus \(a=\xi a_1\)
with \(a_1\in A\). Cancelling \(\xi\) in \(B^+\) gives
\(a_1=\xi^{h-1}y\), and induction proves the intersection identity.
This gives the next integral approximation.
The difference of two approximations at precision
\(m\) lies in \(p^m A_{\max}\cap A=(p,\xi)^m A\).
They converge in \(A\), by
Section~\ref{sec:period-chart-coordinates}.
Their limit in \(A_{\max}\) is \(p^{h+1}v\).
Thus \(p^{h+1}V\) has integral \(A\)-coordinates.

For the period matrix \(U\), apply this to the
coordinates of the solutions \(w\) of
\[
  U y=E^h x,\quad x\in A^d,\qquad
  U\widehat F(y)=E^h w
\]
as \(y\) and the \(S\)-linear maps \(F:A\to A\) vary. There is one power \(p^m\) putting
all such \(w\) in \(A_{\max}\): the inverse of \(U\)
up to \((E\tau)^h\) first bounds a denominator of
\(y\), and integrality of the extended coordinate
maps gives the same bound for \(F(y)\).

Applying
\(U/E^h\) requires one further fixed power.
For the denominator claim, note that
\(\xi\equiv\tau^{p-1}\bmod p\), so
\(\tau^{p-1}=p(X-b_0)\) with \(b_0\in A\).
If \(\mu z\in A_{\max}\) then multiplication
by \(\tau^{p-2}\) gives
\(p^2 X(X-b_0)z\in A_{\max}\).
Multiplication by the monic polynomial \(X(X-b_0)\)
is \(p\)-saturated, by its reduction modulo \(p\).
Clearing an initial power of \(p\) in \(B^+\)
and using this saturation yields \(p^2z\in A_{\max}\).
Iteration proves the claimed denominator bound
for any fixed power of \(\mu\), and hence for any
fixed power of a divisor of \(\mu\).

Section~\ref{sec:period-period-saturation} verifies Frobenius descent
for the retracted solutions and applies the contraction with a uniform
exponent.

\subsection{The two period matrices over the bounded ring}
\label{sec:period-period-realization}

\sectionopening{In this subsection, we construct the crystalline comparison matrix and its partial inverse
over \(B^+\). The key scalar assertion is divisibility by \(\mu\) in
the common kernel of the Fontaine evaluations at nonnegative Frobenius
powers. This gives the matrix equations used in
Section~\ref{sec:local-integral-period-frame}.}

For the same chart write \(\mu=\xi\tau\).
In \(A=A_{\inf}\), the common kernel of
\(\theta\varphi^j\), \(j\ge0\), is \(\mu A\).
The individual kernels are generated by the
distinct primes \(\varphi^{-j}\xi\).
Distinctness follows by evaluating the cyclotomic
geometric sum for \(\xi\) at the different roots
of unity. The value is zero at the primitive
\(p\)-th root and nonzero at the other indicated
powers. The intersection of any finite initial set of these principal
prime ideals is their product. Its generator is
\[
 \prod_{j=0}^{m-1}\varphi^{-j}(\xi)
      =\mu/\varphi^{-m}(\mu).
\]
The intersection of these products for \(m\ge1\) is \(\mu A\)
by \cite[Lemma~3.23]{BMSIntegral}.
Applying this result to \(\varphi(a)\) gives
the kernel \(\tau A\) for \(\theta\varphi^j\), \(j\ge1\).

For \(y\in B^+\), choose \(n\ge0\) such that
\(w=p^n y\in A_{\max}\), and put \(X=\xi/p\).
Division by \(X-1\) and by \(X\) modulo \(p\), followed by
successive lifting as in Section~\ref{sec:period-period-contraction},
gives \(w=a+(X-1)(c+Xd)\) with \(a,c\in A\), \(d\in A_{\max}\).
Since \(\tau\mid\xi-p\) and \(\mu=\xi\tau\),
\[
 p^{n+2}y=p^2a+p(\xi-p)c+\xi(\xi-p)d
               \in A+\mu A_{\max}.
\]
Since \(\mu\) belongs to all the displayed kernels,
the divisibility statements pass to \(B^+\).
In particular if \(\varphi(y)\) is divisible by
\(\varphi(\tau)\) in \(B^+\), then \(y\) is
divisible by \(\tau\). This can be repeated for
every power of \(\tau\).
The same approximation proves
\(\ker(\theta:B^+\to\mathbb C_p)=\xi B^+\)
using the single kernel on \(A\).

For comparison with the usual period ring, take the
tilt element \(p^\flat\) from compatible \(p\)-power roots
of \(p\), with \(v_\flat(p^\flat)=1\). Since
\([p^\flat]-p\) also generates \(\ker\theta\),
\(A[\xi/p]=A[[p^\flat]/p]\).
In the Witt coordinates of \(A[1/p]\), the unit ball for
the norm of \cite[\S13]{BergerPadic} is this algebra:
a term \(p^{-j}[x]\) of negative index satisfies the
unit-ball condition exactly when \(v_\flat(x)\ge j\),
in which case it belongs to \(([p^\flat]/p)^jA\).
The finitely many negative indices and the integral
tail give the assertion. Thus Berger's bounded ring
is \(B^+=A_{\max}[1/p]\).
Also \(t=\log(1+\mu)\) and \(t/\mu\) is a unit of \(B^+\).
In fact \(\mu=pX\tau\), so the logarithm quotient
converges and its nonconstant terms lie in \(pA_{\max}\),
using \(j-1-v_p(j)\ge1\) for \(j\ge2\) except \(p=j=2\).
In that case \(\xi\equiv\tau\bmod2\) and \(\xi=2X\)
give \(\mu/2=X\tau\in2A_{\max}\).
Hence \(B^+[1/\mu]=B^+[1/t]=B_{\max}\).

Let \(a\ge0\) be an integer. If \(y\in B_{\max}\) satisfies
\(\varphi^j y\in t^{-a}B_{\rm dR}^+\) for every \(j\ge0\),
then \(\mu^a y\in B^+\).
Write \(y=b/\mu^k\) with \(b\in B^+\).
Every \(\varphi^j\mu\) has de Rham order one,
by its binomial expansion at \(\mu=0\).
If \(k>a\), every \(\theta\varphi^j(b)=0\),
so that \(\mu\mid b\) in \(B^+\). Cancel and
repeat to reach \(k=a\).

For a crystalline lattice on this chart choose
an invariant matrix \(M\in\mathrm{GL}_d(B_{\max})\)
whose columns are the coordinates of a \(K_0\)-basis of
\(D_{\rm cris}(T[1/p])\) in a \(\mathbf Z_p\)-basis of \(T\),
where \(K_0=W(k)[1/p]\). Crystalline comparison makes \(M\)
invertible and gives \(\rho(g)g(M)=M\) for \(g\in G_K\)
\cite[\S\S4, 13--14]{BergerPadic}.
Frobenius commutes with \(G_K\) and fixes \(\rho(g)\), so
each \(\varphi^j M\) also has invariant columns. It is invertible,
and the crystalline fixed-field theorem
\cite[\S13, corollary to Theorem~13.1]{BergerPadic} gives
\(C_j=M^{-1}\varphi^j(M)\in\mathrm{GL}_d(K_0)\).
With the filtration-adapted basis matrix \(Y\) of
Section~\ref{sec:period-hodge-retraction}, one has
\[
 \varphi^j(M)C_j^{-1}Y=M Y
                  =W\operatorname{diag}(t^{k_i}),
 \qquad W\in\mathrm{GL}_d(B_{\rm dR}^+).
\]
Thus for jumps in
\([-a,b]\) each \(\varphi^j M\) has entries in
\(t^{-a}B_{\rm dR}^+\) and its inverse has entries in
\(t^{-b}B_{\rm dR}^+\).
The bounded-ring criterion and \(E\tau\sim\mu\)
give the matrices
\[
 U=(E\tau)^a M,\qquad W'=(E\tau)^b M^{-1}
     \quad\text{in }\operatorname{Mat}_d(B^+).
\]
They satisfy \(UW'=(E\tau)^{a+b}I\).

The transition \(C_1\) and its inverse have entries in \(K_0\),
which is contained in the chart bicommutant.
Also \(\varphi(E)\) is a unit in that bicommutant:
\(E=z^e u+p\) with \(u\) a chart unit, and \(E=pX'\)
in \(A_{\max}\). Thus \(z^e\in pA_{\max}\)
and \(\varphi(E)/p\equiv1\bmod p\).
Its inverse is given by the convergent geometric
series in the closure defining \(S_B\).
Writing \(v_0=\mu/(E\tau)\in A^\times\), we get
\[
 \varphi(U)=v_0^a U
        \bigl(\varphi(E)^a C_1\bigr)
\]
with an invertible last factor over the bicommutant.

For the Galois equation, \(E/gE\) is a unit
since both elements generate \(\ker\theta\).
Also \(\tau/g\tau\) is a unit by the
cyclotomic binomial formula.
The integral representation matrix, scaled by
the unit \((E\tau/g(E\tau))^a\), takes \(g(U)\)
back to \(U\).
Finally the divisibility condition under coordinate
retraction is proved in
Section~\ref{sec:period-hodge-retraction}.
This gives the period-matrix hypotheses of
the integral basis for each lattice in the
modular cup product, on the crystallizing
extension in the common local class.

\subsection{Divisibility under the coordinate retraction}
\label{sec:period-hodge-retraction}

\sectionopening{In this subsection, we prove that the retraction of
Section~\ref{sec:period-chart-coordinates} respects the Hodge
filtration relevant to the equation \(Uy=E^h x\). Approximation of the
change-of-basis coefficients in the bounded ring reduces the assertion
to divisibility by a power of \(E\).}

Let \(K\) be the local chart field and keep
the fixed crystalline comparison matrix \(M\)
of the original lattice. The de Rham comparison
gives
\[
   M=W\,\operatorname{diag}(t^{k_j})\,Y^{-1}
   \quad\text{in }B_{\rm dR},
   \qquad W\in\mathrm{GL}_d(B_{\rm dR}^+),\quad
          Y\in\mathrm{GL}_d(K).
\]
Here the change of basis \(Y\) takes the invariant period basis to a filtration-adapted basis
\(d_j\) with jumps \(k_j\). The columns \(t^{-k_j}d_j\)
are integral for the de Rham lattice. The dual basis
\(\lambda_j\) has filtration steps \(-k_j\) by filtered
duality, so \(t^{k_j}\lambda_j\) are integral covectors.
They give the inverse matrix over \(B_{\rm dR}^+\).
The corresponding period matrix of height \(h\)
over \(B^+\) is \(U=(E\tau)^aM\).

For any \(u\in K\), its image in \(B_{\rm dR}^+\)
is approximable at every \(\xi\)-adic precision
by elements of the chart bicommutant \(S_B\).
Indeed \(\theta(S_B)=K\). The chart constants and the
image of its uniformizer generate \(K\), and \(p\) is
invertible in \(S_B\). Conversely, the uncompleted ring
\(S[E/p][1/p]\) has image in \(K\), since \(\theta(E)=0\)
and series in the uniformizer converge in \(K\).
Continuity of \(\theta\) in the bounded-ring \(p\)-adic
topology and completeness of \(K\) give the assertion
after completion.
Start with \(b\in S_B\) having residue \(u\).
For a polynomial \(P\in\mathbb Q_p[X]\) having a
simple root \(u\), lift \(P'(u)^{-1}\) to
\(c\in S_B\) by this same residue map.
If \(b\equiv u\bmod\xi^j\), Taylor expansion gives
\(b-cP(b)\equiv u\bmod\xi^{j+1}\).
This yields the required approximations.

For \(y_i\in B^+\) and \(\beta_i\in K\), let
\(\widehat F\) be the extension of any \(S\)-linear
\(F:A\to A\) constructed in
Section~\ref{sec:period-chart-coordinates}.
If \(\sum_i\beta_i y_i\) is divisible by \(\xi^j\)
in \(B_{\rm dR}^+\), approximate each \(\beta_i\)
modulo \(\xi^j\) by \(b_i\in S_B\).
Then \(\sum_i b_i y_i\) is divisible by \(E^j\)
in \(B^+\), since divisibility by \(\xi\) in
\(B_{\rm dR}^+\) descends to \(B^+\) by the
kernel of \(\theta\), and \(E\) is associated to \(\xi\).
Apply \(\widehat F\), which commutes with \(S_B\)
and multiplication by \(E^j\), and replace \(b_i\)
by \(\beta_i\) again modulo \(\xi^j\).
It follows that
\[
 \operatorname{ord}_\xi\!\left(\sum_i\beta_i\widehat F(y_i)\right)
      \ge \operatorname{ord}_\xi\!\left(\sum_i\beta_i y_i\right).
\]
If the latter sum is zero, this says that the former
is also zero, by separatedness.

Apply this to each covector of \(Y^{-1}\).
There are \(s_j\in B_{\rm dR}^+\) such that
\((Y^{-1}\widehat F(y))_j=s_j(Y^{-1}y)_j\).
Since the two diagonal factors commute, we obtain
\[
 U\widehat F(y)=W\,\operatorname{diag}(s_j)\,W^{-1}Uy .
\]
Consequently divisibility of \(Uy\) by \(E^h\)
implies the same for \(U\widehat F(y)\), first
in \(B_{\rm dR}^+\) and then in \(B^+\) as above.
This proves the retraction property used in
Section~\ref{sec:period-period-contraction}.

\subsection{Divisibility of the period matrix against integral covectors}
\label{sec:period-period-saturation}

\sectionopening{In this subsection, we use the denominator bound of
Section~\ref{sec:period-period-contraction} and the retraction of
Section~\ref{sec:period-hodge-retraction} to extend divisibility from
the basis solutions to all bounded-ring solutions.
Section~\ref{sec:local-integral-period-frame} uses this assertion to
prove full rank and then to obtain the integral span.}

Work on the same chart and take the symmetric height bound
\(b\). Put \(h=2b\), \(A=A_{\inf}\), and write \(U=(E\tau)^bP\)
for the matrix of Section~\ref{sec:period-period-realization}.
There are matrices \(W,F,F^{-1}\) over \(B^+\) such that
\[
 UW=WU=(E\tau)^h I,\qquad \varphi(U)=vUF,
\]
where \(v\in A^\times\) and \(F\) has entries in \(S_B\).
Write \(\widehat f\) for the extension of an \(S\)-linear
\(f:A\to A\) to \(B^+\). For any solution \(Uy=E^h x\) with
\(y\in(B^+)^d\) and \(x\in A^d\), the evaluation divisibility in
Section~\ref{sec:period-hodge-retraction} gives
\[
                         U\widehat f(y)=E^h w.
\]
A single power \(p^N\), depending on the chart and matrix,
puts every such \(w\) in \(A^d\).

Choose \(c_U,c_W\ge0\) with \(p^{c_U}U,p^{c_W}W\)
having entries in \(A_{\max}\). Since
\(\tau^h y=Wx\), the division bound of
Section~\ref{sec:period-period-contraction} gives
\(p^{c_W+2h}y\in A_{\max}^d\).
Every \(\widehat f\) preserves \(A_{\max}\). Applying the same
bound to \(E^hw=U\widehat f(y)\) gives
\[
   p^{N_2}w\in A_{\max}^d,\qquad N_2=c_U+c_W+4h .
\]
The two applications are valid because \(E\) and \(\tau\)
each divide \(\mu\) in \(A\).

For Frobenius contraction set
\(x'=\varphi^{-1}(vE^h x)\in A^d\).
Apply \(\varphi\) to \(UW x'=(E\tau)^h x'\) and cancel
\(vU\) to get
\[
          F\varphi(Wx')=\varphi(E\tau)^h y.
\]
The inverse of \(F\) is defined over \(B^+\), so
\(\varphi(Wx')\) is divisible there by \(\varphi(\tau)^h\).
The cyclotomic kernel argument of
Section~\ref{sec:period-period-realization} gives
\(y'=\tau^{-h}Wx'\in(B^+)^d\), with \(Uy'=E^h x'\).
Take the \(S\)-linear \(f'=\varphi^{-1} f\varphi\)
and write \(U\widehat{f'}(y')=E^h w'\).
The extensions satisfy
\(\varphi\widehat{f'}=\widehat f\varphi\).
The equality on \(A\) extends to the divided generators
using the extension of the chart maps and then to the
completion by continuity. The \(S_B\)-linearity permits
\(\widehat f\) to pass through \(F\) and \(\varphi(E)^h\).
Since \(F\varphi(y')=\varphi(E)^h y\), we get
\[
 \varphi(E)^h\varphi(w')
   =vUF\widehat f(\varphi(y'))
   =v\varphi(E)^h U\widehat f(y),
 \qquad \varphi(w')=vE^h w .
\]
The entries of \(p^{N_2} w\) thus belong to a single
subset of \(A_{\max}\) closed under the descent relation
\(\xi^h a=u\varphi(a')\), with the fixed unit
\(u=(\xi/E)^h v^{-1}\). The contraction of
Section~\ref{sec:period-period-contraction} yields
\(N=N_2+h+1\).

Let \(d_0=\operatorname{rank}_S\mathcal P\le d\), and let
\(Q\in M_{d\times d_0}(A)\) have as its columns an \(S\)-basis of
the solution module \(\mathcal P\) of
Section~\ref{sec:period-chart-coordinates}. For
every integral covector \(l\) and every \(\delta\in A\) with
\(p\nmid\delta\) we claim that
\[
         \delta\mid lQ\quad\Longrightarrow\quad\delta\mid lx
                         \qquad(Uy=E^h x,\ y\in(B^+)^d,\ x\in A^d).
 \tag{1}\label{eq:coordinate-retraction-divisibility}
\]
Choose the topological chart basis \((b_i)_i\).
For \(f=\operatorname{coord}_i\), the entries of
\(\widehat f(y)\) are in \(S_B\).

The uniform exponent gives \(x_i=p^N w_i\in A^d\) and
\[
 U\bigl(p^N\widehat{\operatorname{coord}}_i(y)\bigr)=E^h x_i .
\]
Thus \(x_i=Qs_i\) with \(s_i\in S^{d_0}\).
Take \(k=c_U+2h\), using \(p^{c_U}U\in M_d(A_{\max})\),
\(E\mid\mu\) and the estimate
\(\mu^h y\in A_{\max}\Rightarrow p^{2h}y\in A_{\max}\) for
\(y\in B^+\) from Section~\ref{sec:period-period-contraction}.
For any \(m\)
choose one finite subset \(I_m\) of the basis with
\[
 y-\sum_{i\in I_m}b_i\widehat{\operatorname{coord}}_i(y)
             \in p^{m+k}A_{\max}^d.
\]
This is the simultaneous finite approximation of the
finitely many entries.

Set
\[
 t=p^N x-\sum_{i\in I_m}b_i Qs_i\in A^d .
\]
Apply \(p^N U\) to the last approximation and use
the definition of \(k\) to obtain \(t\in p^m A_{\max}^d\).
The identity \(p^m A_{\max}\cap A=(p,\xi)^m\)
puts \(lt\) in \((p,\xi)^m\). If \(lQ=\delta g\), then the
multiples \(\delta\sum_{i\in I_m} b_i gs_i\) approximate
\(p^N lx\) to every \((p,\xi)\)-adic order.
By closedness of \(\delta A\) from
Section~\ref{sec:period-chart-coordinates},
\(p^N lx\in\delta A\). Since \(p\) is prime in \(A\)
and \(p\nmid\delta\), repeatedly cancel \(p\) in this
divisibility. This proves \eqref{eq:coordinate-retraction-divisibility} for all solutions on the
same chart, including those over \(B^+\).

\section{Integral crystalline bases and filtration orders}
\label{sec:crystalline-basis-appendix}

\sectionopening{In this appendix, we use the comparison matrices of
Appendix~\ref{sec:crystalline-coordinate-appendix} to construct an
integral period basis and describe its filtration under the divided
Galois action. The resulting orders are used in the cup calculation
of Appendix~\ref{sec:tame-cup-appendix} and the lifts of
Appendix~\ref{sec:crystalline-lifting-appendix}.}

\subsection{The integral period basis}
\label{sec:local-integral-period-frame}

\sectionopening{In this subsection, we construct an integral basis from the solution module of
Section~\ref{sec:period-chart-coordinates}. The fixed-vector
approximation of Section~\ref{sec:period-chart-approximation} rules
out a kernel modulo \(p\). We then obtain the two partial inverses and
the equations for Frobenius and Galois.}

For a lattice \(T\) free of rank \(r_T\) over the coefficient
DVR \(O\), write \(L=\operatorname{Frac}(O)\). All determinants
below are over \(A=A_{\inf}\) or \(S\) on the underlying
\(\mathbf Z_p\)-lattice of rank \(d=r_T[L:\mathbf Q_p]\).
Coefficient multiplication preserves the two modules of
Section~\ref{sec:v2-crystalline-frame-action} by the pullback
of their defining forms, as in Section~\ref{sec:period-basis-order-retraction}.

Use the \(S\)-basis of the solution module from
Section~\ref{sec:period-chart-coordinates}, with its columns
in \(Q\) and solutions in \(Z\). Initially the number of
columns is at most \(d=\operatorname{rank}_{\mathbf Z_p}T\).
Thus \(UZ=E^h Q\) with \(Z\) over \(S_B\). The divisibility against covectors
of Section~\ref{sec:period-period-saturation} holds before
asserting that \(Q\) is square. If the rank of \(Q\) were
less than \(d\), there would be a nonzero covector \(l\in A^d\)
with \(lQ=0\). Use this covector and \(\delta=z^k\) for every
\(k\ge1\) in the divisibility against covectors, with the solutions
\(U W=(E\tau)^h I\). Then
\(l\tau^h I\subseteq\bigcap_k z^k A^d=0\), a contradiction.
The covector argument proves the following rank statement.

\begin{lemma}[Full rank of the integral solution basis]\label{lem:period-basis-full-rank}
The solution matrices \(Q,Z\) are square of size
\(d=\operatorname{rank}_{\mathbf Z_p}T\), and \(\det Q\ne0\).
\end{lemma}

If \(Qs=px\) for \(s\in S^d\) and \(x\in A^d\), then
\(U(Zs/p)=E^h x\) and \(Zs/p\in S_B^d\).
It follows that \(x=Qs'\) for \(s'\in S^d\), and
\(s=ps'\) by injectivity of \(Q\). Thus the chart-coordinate
covectors of \(Q\) separate vectors over \(S/p\): if all
coordinate covectors kill a vector modulo \(p\), the
\(z\)-adic coordinate expansion implies \(Qs=0\bmod p\),
hence \(s=0\bmod p\). Over the fraction field of
\(S/p=k[[z]]\), these covectors therefore span the full dual
space. Choose \(d\) of them with nonzero determinant
modulo \(p\), and let \(N\) be their matrix.

The equation \(\varphi U=vUF\) and the
invertibility of \(\varphi(E)\) in \(S_B\) give
\[
 U\left((E/\varphi E)^h F\varphi Z\right)
                       =E^h v^{-1}\varphi Q .
\]
By the solution basis, \(QB=v^{-1}\varphi Q\) for
some \(B\) over \(S\). The reduction of \(\det B\) is
nonzero. Otherwise the determinant equation and
invertibility of \(\varphi\) on \(A\) would put
\(\det Q\) in every \(p^nA\).

Suppose \(\det Q=0\bmod p\). Over the valuation ring
\(A/p\) choose a nonzero kernel vector \(a\) of minimal
support and divide by a coordinate of smallest valuation
to make that coordinate \(1\). If \(g\) fixes \(S\)
pointwise, it fixes \(Z\): it is continuous for the bounded
ring topology and fixes \(S[E/p]\) pointwise. Applying
\(g\) to \(UZ=E^hQ\) and using the equivariance of \(U\)
shows \(Q=R_g gQ\) for a matrix \(R_g\) over \(A\).
Thus \(g(a)\) is again in the kernel. Subtracting \(a\)
gives a kernel vector of strictly smaller support unless
\(g(a)=a\). The normalized vector \(a\) is consequently
fixed by the pointwise fixer of \(S\).

Put \(C_n=B\varphi(B)\cdots\varphi^{n-1}(B)\) and
\(D_0=\overline{\det B}\,\overline{\det N}\).
The Frobenius equation and the determinant product imply
\[
 \bar Q\bar C_n a^{p^n}=0,\qquad
 D_0\,\overline{\det C_n}\mid D_0^{p^n}.
\]
For the divisibility use \(1+p+\cdots+p^{n-1}\le p^n-1\).
Fix a component \(m\) of the tilt. For some common
component \(m+n\), integral approximation of the fixed
\(a\) gives \(s\in S^d\) whose component \(m+n\) equals
the component \(m\) of \(a\) in every coordinate.
The component \(m+n\) of \(Q C_n s\) is therefore zero
modulo \(p\). Chart-coordinate maps preserve this vanishing,
so the component \(m+n\) also kills \(N C_n s\).
The selected coordinate of \(s\) equals \(1\) there.
Multiplication by the adjugate gives
\(\det(N C_n)=0\) in that component, even though the
component ring need not be a domain. It follows that
\(D_0^{p^n}\) has zero component \(m+n\), so \(D_0\) has
zero component \(m\). This is true for every \(m\), contrary
to \(D_0\ne0\). Hence \(\det Q\bmod p\ne0\) in
\(\mathcal O_{\mathbf C_p^\flat}\).

This conclusion is independent of the two initial bases.
Changing the integral basis by \(H\in\mathrm{GL}_d(\mathbf Z_p)\)
and the crystalline basis by \(C\in\mathrm{GL}_d(K_0)\) gives
\[
    P_1=H^{-1}PC,\qquad U_1=H^{-1}UC,\qquad
    \mathcal P_1=H^{-1}\mathcal P .
\]
Indeed \(U_1y=E^h x\) is equivalent to \(U(Cy)=E^h Hx\),
and \(C,C^{-1}\) have entries in \(K_0\subset S_B\).
Consequently \(Q_1=H^{-1}QV\) for some \(V\in\mathrm{GL}_d(S)\);
the change is integral even when \(O\) is ramified.

Apply the divisibility against covectors with \(\delta=\det Q\) and the
covectors of \(\operatorname{adj}(Q)\). Every solution
\(U y=E^h x\) with \(x\in A^d,y\in(B^+)^d\) then has
\(x\in QA^d\). Taking \(y\) from the columns of \(W\)
gives \(QQ'=\tau^h I\) with \(Q'\) integral.
Conversely, \(UZ=E^hQ\) gives a bounded-ring solution
for every \(x\in QA^d\). Thus the full solution module is
\[
 QA^d=A\otimes_S QS^d
     =\{x\in A^d:\operatorname{adj}(Q)x\in(\det Q)A^d\},
\]
where the tensor product is identified with its image using the
independence of the columns. The last description and the closedness
of \((\det Q)A\) give closedness in the \((p,z)\)-adic topology.
It also gives \(p\)-saturation, since \(p\) is prime and
\(p\nmid\det Q\).

Put \(v_0=\mu/(E\tau)\in A^\times\). To construct the
second partial inverse, take \(y\in B^+\) and \(s,k\ge0\).
For some \(c\ge0\), \(a\in A\), and \(b\in A_{\max}\),
\[
                 p^c y=a+p^{c+k}\mu^s b .
\]
Indeed choose \(c_0\) with \(p^{c_0}y\in A_{\max}\).
Approximate by a polynomial in \(\xi/p\) modulo
\(p^{c_0+k+2s}A_{\max}\), then multiply by \(p^{c-c_0}\)
so that the resulting polynomial in \(\xi/p\) belongs to \(A\).
The resulting error is \(p^{c+k+2s}b_0\).
Successive use of the polynomial-division argument with
\(X-1\) and \(X\) gives
\[
 p^s b_0=a_1+\tau^s b_1,\qquad
 p^s b_1=a_2+\xi^s b,\qquad a_1,a_2\in A .
\]
The remaining error after absorbing integral terms is
\(p^{c+k}\tau^s\xi^s b=p^{c+k}\mu^s b\).

Apply this entrywise to \(U\) with \(k=0,s=h\).
Take one common \(c\) and obtain \(p^cU=A_0+p^c\mu^h V_0\)
with integral \(A_0\) and \(V_0\) over \(A_{\max}\).
Then
\[
 A_0=p^c U(I-v_0^h W V_0),\qquad
 p^c\mu^h V_0=p^c(Ev_0)^h QQ' V_0 .
\]
The first identity has \(A_0\) on the right side of an
equation \(Uy=E^h A_0\), after multiplying by \(E^h\).
The integral span just proved puts \(A_0\) in \(Q\) times
an integral matrix. The second identity has the same
factor \(Q\), so \(U=QY\) with \(Y\) over \(B^+\).
Cancel \(Q\) in \(QYZ=E^hQ\) to get \(YZ=E^h I\).

Finally let \(g\) fix the chart field, so it fixes the
Witt constants and \(\theta(z)\). If \(U=A_g gU\) is the period equation, then
\(UgZ=(gE)^hA_g gQ\), so
\(UgZ=E^hR_g gQ\) with \(R_g=(gE/E)^hA_g\) integral.
The integral span gives \(R_g gQ=QG_g\) for \(G_g\)
integral. Cancel \(U\) in the resulting equality to
obtain \(gZ=ZG_g\). Altogether the basis satisfies
\[
  QQ'=\tau^h I,\qquad UZ=E^hQ,\qquad YZ=E^h I,\qquad
  \varphi Q=vQB,\qquad gZ=ZG_g .
\]

\subsection{The period basis, divided action, and tensor orders}
\label{sec:v2-crystalline-frame-action}

\sectionopening{In this subsection, we use the de Rham evaluations of the
integral basis in Section~\ref{sec:local-integral-period-frame}
to control division of Galois differences by \(z\tau\).
The retraction preserves each de Rham filtration, and the tensor
estimates give the orders in Section~\ref{sec:local-tame-moves}.}

Keep the chart of Sections~\ref{sec:period-chart-coordinates}
and~\ref{sec:period-period-contraction}, and the original
crystalline \(\mathbf Z_p\)-lattice \(T\). Write
\(A=A_{\inf}\), \(\mathrm{Fil}^j=t^jB_{\mathrm dR}^+\),
\(E_a=\varphi^a E\), and let \(K'\) be the local fixed field
of the chart subgroup. We use the symmetric height bound \(b\)
for the Hodge jumps. For an invariant crystalline period
matrix \(P\), use the matrices of
Section~\ref{sec:local-integral-period-frame} with \(h=2b\), so
\[
 U=(E\tau)^bP,\qquad UZ=E^{2b}Q,\qquad
 QQ'=\tau^{2b}I,\qquad YZ=E^{2b}I.
\]
The columns \(n_i\) of \(\tau^{-b}Q\), in the original
lattice basis, satisfy
\[
 E_a^b\lambda\Bigl(\sum_i c_i\varphi^a n_i\Bigr)
  =(\lambda_{\mathrm{lat}}\varphi^aP)\varphi^a(Z)c
 \qquad(a\ge0).
 \tag{1}\label{eq:period-basis-evaluation}
\]
For the integral tests the coefficients of \(c\) lie in
\(A_{(p)}=(A\setminus pA)^{-1}A\), viewed in \(B_{\mathrm dR}\).
The identity also holds for \(c\in B_{\mathrm dR}^d\) after
extending the chart-equivariant covector \(\lambda\) by linearity.

Its covector \(\lambda_{\mathrm{lat}}\)
consists of its evaluations on the original lattice basis.
Equivariance puts the entries of
\(\lambda_{\mathrm{lat}}\varphi^aP\) in
\(B_{\mathrm dR}^{G_{K'}}=K'\). For a crystalline functional,
\(\lambda(T)\subset B_{\max}\), so the same products lie in
\(B_{\max}^{G_{K'}}=K_0\subset S_B\)
by Section~\ref{sec:period-period-realization}.
For each standard covector \(e_j^{\mathsf T}\), define
\((\lambda_{a,j})_{\mathrm{lat}}=e_j^{\mathsf T}(\varphi^a P)^{-1}\).
Its entries are crystalline periods, and its product with
\(\varphi^a P\) is \(e_j^{\mathsf T}\). Thus \(\lambda_{a,j}\) is a
chart-equivariant crystalline functional. For
\(x_a=\sum_i c_i\varphi^a n_i\), put
\(L_a(x_a)=(\lambda_{a,j}(x_a))_j\). Substitution in
\eqref{eq:period-basis-evaluation} and \(YZ=E^{2b}I\) give
\[
 \varphi^a(Z)c=E_a^b L_a(x_a),\qquad
 E_a^{2b}c=\varphi^a(Y)\,E_a^b L_a(x_a).
 \tag{2}\label{eq:period-basis-coefficient-orders}
\]
In particular, for any \(B^+\)-submodule \(J\subset B_{\mathrm dR}\),
\(E_a^b L_a(x_a)\in J^d\) implies \(E_a^{2b}c\in J^d\),
since \(\varphi^a(Y)\) has entries in \(B^+\).

The \(A\)-span \(M\) of the \(n_i\) is exactly the part of
\(A[1/\tau]\otimes T\) on which every chart-equivariant form
takes integral values after each strictly positive power of
Frobenius. In one direction \eqref{eq:period-basis-evaluation} proves the integrality, since
\(E_a\) has de Rham order zero for \(a>0\).
In the other direction \(QQ'=\tau^{2b}I\) first gives a
presentation \(x=\tau^{-m}\sum_i c_i n_i\), \(c_i\in A\).
Take \(m\) least. If \(m>0\), for every \(a>0\) the values
of \(\varphi^a(\tau^m x)\) have order at least one, since
\(\theta\varphi^a(\tau)=0\).

Apply \eqref{eq:period-basis-coefficient-orders} at that level to
\(\varphi^a(c_i)\) and use \(\theta(E_a)\ne0\).
Then \(\theta\varphi^a(c_i)=0\) for all \(a>0\). The
cyclotomic intersection of these kernels is \(\tau A\).
This contradicts the least choice of \(m\).
The basis is free by \(QQ'=\tau^{2b}I\). In particular
\[
 \tau^b(A\otimes T)\subset M\subset \tau^{-b}(A\otimes T).
 \tag{3}\label{eq:period-basis-lattice-inclusions}
\]
The normalizer of the chart subgroup preserves these
tests, since it permutes the equivariant forms and commutes
with Frobenius. This includes the tame generator, since
the tame chart field is Galois over \(\mathbf Q_p\).

Put \(N=\sum_i S n_i\) and invert all \(E_a\) to obtain
\(N_{\rm loc}\) and \(M_{\rm loc}\) from \(N\) and \(M\).
The integral change of basis is
\[
                   E^b\varphi(n)=nB,\qquad B\in M_d(S).
 \tag{4}\label{eq:period-basis-frobenius-matrix}
\]
Indeed the scalar in \(\varphi Q=vQB\) is
\(v=(\varphi(\tau)/(E\tau))^b\) by
Section~\ref{sec:period-period-realization}, so
\(E^b\varphi(\tau)^{-b}\varphi Q=\tau^{-b}QB\). In \(W(\mathbf C_p^\flat)\) the element \(\tau\) is a unit,
since its reduction modulo \(p\) is nonzero. Thus
\(QQ'=\tau^{2b}I\) makes \(n\) and \(\varphi(n)\)
invertible over this Witt ring, and \(\det B\ne0\). In particular \(\varphi^a(n)=nC_a\) for
\(C_a\in\mathrm{GL}_d(\operatorname{Frac}S)\).
Define the value field
\[
        \mathcal K_a=K'(S_B,\varphi^{-a}S)\subset B_{\mathrm dR}.
\]
By \eqref{eq:period-basis-evaluation}, forms take values in \(\mathcal K_0\) on \(n_i\);
by the identity
\(\varphi^{-a}(n)=n\varphi^{-a}(C_a^{-1})\), they take values
in \(\mathcal K_a\) on \(\varphi^{-a}(N_{\rm loc})\).
The inverse Frobenius here acts on Witt coefficients,
before taking their de Rham images.

\subsubsection{Integral divided operators}
\label{sec:period-basis-integral-operators}

\sectionopening{In this subsection, we use the integral basis of Lemma~\ref{lem:period-basis-full-rank} to control the divided operators.}

For the scalar integral cancellation, let \(y=z\) or
\(y=\tau\). In each case \(p\nmid y\), \(\theta(y)\ne0\),
and \(\xi-pu\in yA\) for some \(u\in A\).
For \(z\) use \(E=p+z^e u'\) and \(E\sim\xi\).
For \(\tau\) use \(\xi\equiv p\bmod\tau\).
The map \(A[X]/(pX-\xi)\to A/(y,p^j)\) defined by
\(X\mapsto u\) extends to the \(p\)-adic completion.
If \(a\in A\cap y B^+\), clear \(p^m\) from its
quotient by \(y\) in \(B^+\) and apply these maps.

It follows that \(p^m a\in yA+p^j A\) for every \(j\).
The ideal \(yA\) is closed for the \(p\)-adic topology:
since \(\bar y\ne0\) in the tilt domain, divisibility of
\(y c\) by \(p^j\) implies divisibility of \(c\) by \(p^j\).
The approximating quotients therefore converge. The same
regularity cancels \(p^m\) and gives \(a\in yA\).
First contract \(E^r a\in yB^+\) to \(E^r a=yc\) with
\(c\in A\). Since \(E\) is prime and \(\theta(y)\ne0\),
\(E^r\) divides \(c\). This proves
\[
                   E^r a\in y B^+\ \Longrightarrow\ a\in y A.
 \tag{5}\label{eq:period-basis-integral-cancellation}
\]
Applying \eqref{eq:period-basis-integral-cancellation} successively to the integral quotients gives
the same statement for \(y=\tau^m z^n\).

Write \(d=z\tau\) and let \(H\) be the subgroup fixing
the chart field \(K'\), so \(g\in H\) fixes the Witt
constants and \(\theta(z)\).
For \(g\in H\) the chart action satisfies
\[
             gs-s\in d E A\quad(s\in S),\qquad
             gy-y\in d B^+\quad(y\in S_B).
 \tag{6}\label{eq:period-basis-divided-action}
\]
For the first inclusion \(gz/z\) is the Teichm\"uller lift
of a tilt element of untilt one. Its difference from one
is divisible by \(\mu=\varphi(\tau)\), by the cyclotomic
kernel criterion. Thus \(gz-z\in z\mu A=dEA\), and this
extends from \(z\) to power series since the ideals are
closed and the constants are fixed.

For the second inclusion, first divide \(gy-y\) by \(z\)
in \(B^+\). To see that the quotient exists, approximate \(y\)
by elements of \(S[E/p][1/p]\). On \(S\) the difference
has a factor \(z\), since \(g\) fixes the constant term.
For the divided generator, \((gE-E)/(pz)\) is bounded.
Indeed \(E=p+z^e u\), and \(gz/z-1\in\mu A\) and
\(gu-u\in z\mu A\) show \(gE-E\in z^e\mu A\).
Now \(\mu/p\in A_{\max}\). For convergence of the divided
differences, multiplication by \(z\) in \(B^+\) has a
continuous inverse on its image: if \(zv\in A_{\max}\),
then \(z^e v\in A_{\max}\). Put \(q=z^e/p=(E/p-1)/u\).
With \(X=\xi/p\), the image of \(q\) in
\(A_{\max}/p=(A/(p,\xi))[X]\) has unit leading coefficient
\(\overline{E/\xi}/\bar u\), hence is a nonzero divisor.
Thus \(q w\in p^n A_{\max}\) implies \(w\in p^n A_{\max}\) for
\(w\in A_{\max}\), by induction. Clearing a power of \(p\) in
\(q(pv)=z^e v\in A_{\max}\) now gives \(pv\in A_{\max}\).

Thus the quotient
passes to the limit. Next \(\theta(\varphi^j y)\in K'\)
for every \(j\ge1\): Frobenius preserves \(S_B\), and
its \(\theta\)-image lies in \(K'\), by density of
\(S[E/p][1/p]\) and completeness of \(K'\).
It follows that \(\theta\varphi^j(gy-y)=0\).
Since \(\theta\varphi^j(z)\ne0\), the bounded-ring
cyclotomic kernel criterion puts \((gy-y)/z\) in
\(\tau B^+\). This proves the second inclusion.
For \(x\in N\), \eqref{eq:period-basis-evaluation} gives \(h=E^b\lambda(x)\in S_B\)
for each crystalline \(\lambda\).

Equivariance and \eqref{eq:period-basis-divided-action}
give
\[
 E^{2b}\lambda(gx-x)=
 \frac{E^b}{(gE)^b}\bigl(E^b(gh-h)+(E^b-(gE)^b)h\bigr)
 \in dB^+ ,
\]
since \(gE/E\) is an integral unit. Write
\(gx-x=\sum_i c_i n_i\), with \(c_i\in A\) by stability of \(M\).
At \(a=0\), \eqref{eq:period-basis-coefficient-orders} yields
\[
 E^{3b}c=Y E^{2b}L_0(gx-x)\in (dB^+)^d.
\]
Equation \eqref{eq:period-basis-integral-cancellation} gives
\(c_i\in dA\) for each \(i\), hence \((gx-x)/d\in M\). For \(x=y/D\in N_{\rm loc}\),
write
\[
 \frac{gx-x}{d}
  =D^{-1}\left(\frac{gy-y}{d}-\frac{gD-D}{d}\,gx\right).
\]
Each factor \(gE_a\) is associated to \(E_a\) and \eqref{eq:period-basis-divided-action}
applies to \(D\). Thus the quotient belongs to \(M_{\rm loc}\).
Further \(\theta\varphi^{-a}(d)\ne0\) for every \(a\ge0\),
as both \(z\) and \(\tau\) have nonzero values there.
Therefore division by \(d\) preserves every recorded
de Rham order and the coefficient index.

\subsubsection{Retraction at each order}
\label{sec:period-basis-order-retraction}

\sectionopening{In this subsection, we construct the retraction compatible with the operators of Section~\ref{sec:period-basis-integral-operators}.}

Let \(F:A\to S\) be any \(S\)-linear coordinate map,
\(F_a=\varphi^{-a}F\varphi^a:A\to A\). On \(A\) it
commutes with multiplication by \(\varphi^{-a}(s)\) for
every \(s\in S\), since \(F\) is \(S\)-linear. In
particular \(F_a\) is \(S\)-linear by \(\varphi^a S\subset S\).
Extend it to \(B^+\) by applying it to coefficients of
divided polynomials in \(E/p\) and then taking limits.
Each scalar \(\varphi^{-a}(s)\) belongs to \(A\), so
its commutation survives this extension. The extended map
is also \(S_B\)-linear.
Since \(\theta(S_B)\supset K'\), successive Newton
approximation lifts each constant of \(K'\) to \(S_B\)
modulo any specified positive de Rham order. Precisely,
for \(c\in K'\) take its minimal polynomial \(P\in\mathbb Q_p[X]\).
The root \(c\) is simple. Choose lifts in \(S_B\) of \(c\)
and of \(P'(c)^{-1}\). Subtracting the latter lift times the
polynomial evaluated at the current approximation raises the
precision by one.

Consequently, for
\(u_i\in B^+\), \(c_i\in K'\), replacing \(u_i\) by
\(\widehat F_a(u_i)\) can only increase the order of
\(\sum_i c_i u_i\). For positive precision,
approximate the \(c_i\) by elements of \(S_B\),
use \(B^+\cap\mathrm{Fil}^j=E^jB^+\), and apply
\(S_B\)-linearity. Order zero is automatic.
For the values \(v_i\in\mathcal K_a\), clear a common
nonzero denominator and expand each numerator as a
finite sum of \(c\,b\,\varphi^{-a}(s)\) with
\(c\in K', b\in S_B,s\in S\). Applying the preceding
argument to the resulting single finite sum and using both
scalar actions gives
\[
 \operatorname{ord}_t\Bigl(\sum_i\varphi^{-a}(F(r_i))v_i\Bigr)
  \ \ge\ 
 \operatorname{ord}_t\Bigl(\sum_i\varphi^{-a}(r_i)v_i\Bigr),
                   \qquad r_i\in A.
 \tag{7}\label{eq:period-basis-order-retraction}
\]
The clearing factor shifts both orders equally.
Separatedness includes the case of an exact relation.

Take \(F=\operatorname{coord}_0\), which fixes \(1\).
At each cut the exact integral intersection inside \(B_{\rm dR}\) is
\[
                 A\cap\mathcal K_a=\varphi^{-a}S .
\]
Indeed, for \(b\) in the intersection apply
\eqref{eq:period-basis-order-retraction} to the zero sum
\(b-\varphi^{-a}(\varphi^a b)\), with values \(b,-1\) and
coefficients \(1,\varphi^a b\). This gives
\(b=\varphi^{-a}F(\varphi^a b)\). The reverse inclusion follows
from the definition of \(\mathcal K_a\).

If \(x\in M\) has all its form values in
\(\mathcal K_0\), apply \eqref{eq:period-basis-order-retraction} to the relation
\(-x+\sum_i r_i n_i=0\). Crystalline forms
separate vectors by the inverse period matrix. Thus
\(x=\sum_i F(r_i)n_i\in N\), proving the intrinsic
description of \(N\). For the positive Frobenius basis at level
\(l\), apply the same argument to
\(x=\sum_i\varphi^l(r_i)\varphi^l(n_i)\). By
\eqref{eq:period-basis-evaluation} the form values on
\(\varphi^l(n_i)\) belong to \(\mathcal K_0\), so the
coefficients of a vector satisfying the value-field test can be
replaced by \(F(\varphi^l(r_i))\in S\). Thus the tested vectors in
\(\varphi^l M_T\) form the \(S\)-span of \(\varphi^l(N_T)\).

Let \(D\) be a finite product of the \(E_j\), allowing
repetitions and the empty product. On the localized modules define
\[
 R_T\!\left(D^{-1}\sum_i r_i n_i\right)
     =D^{-1}\sum_i F(r_i)n_i,\qquad r_i\in A .
\]
Passing to a common denominator gives the same expression, by
the independence of the \(n_i\) and \(S\)-linearity of \(F\).
In particular \(R_T(ay)=F(a)y\) for \(a\in A\) and
\(y\in N_{\rm loc}\), and \(R_T\) fixes \(N_{\rm loc}\).
For a chart-equivariant form \(\lambda\), put
\(v_a(y)=\lambda(\varphi^{-a}y)\). For \(y\in N_{\rm loc}\)
we have \(v_a(y)\in\mathcal K_a\) by
\eqref{eq:period-basis-evaluation} and
\(\varphi^{-a}(n)=n\varphi^{-a}(C_a^{-1})\).
Write \(x=\sum_i r_i(n_i/D)\). Applying
\eqref{eq:period-basis-order-retraction} to the values
\(v_a(n_i/D)\) and the additional value \(-v\) with coefficient
\(1=F(1)\) gives, for every \(a\ge0\) and \(v\in\mathcal K_a\),
\[
 \operatorname{ord}_t\bigl(v_a(R_Tx)-v\bigr)
       \ge \operatorname{ord}_t\bigl(v_a(x)-v\bigr).
\]
An equivariant lattice map \(f:T\to T'\) carries \(M_T\) to
\(M_{T'}\) and \(N_T\) to \(N_{T'}\) by pulling back the
forms in their defining tests. Thus it sends \(n_i/D\) into
\(N_{T',\rm loc}\); applying the formula above term by term
gives \(R_{T'} f=fR_T\). In particular the retraction commutes with lattice projections and
with the spectral idempotents, which are polynomials in the
coefficient action over \(W(k)\). For a coefficient automorphism
\(\gamma\), put \(T^\gamma=O_\gamma\otimes_OT\), and write
\(f_\gamma(x)=1\otimes x\), where the right scalar action on
\(O_\gamma\) is \(b\cdot a=b\gamma(a)\). This map is equivariant over
\(\mathbf Z_p\), so
\[
 R_{T^\gamma}f_\gamma=f_\gamma R_T,\qquad
 f_\gamma e_i(\zeta)=e_i(\gamma\zeta)f_\gamma ,
\]
where \(e_i(\zeta)\) projects onto the \([i]\)-eigenspace of
multiplication by the coefficient root \(\zeta\). The second identity
follows by applying \(f_\gamma\) to its projector polynomial.
For a semilinear action on the chart, the congruence below gives the
required control after taking residues.

For \(v\in\mathcal K_a\cap\mathrm{Fil}^0\), choose
\(r\in A\) and \(m\ge0\) with
\(p^mv\equiv r\bmod\mathrm{Fil}^1\), using the
surjectivity of \(\theta:A\to\mathcal O_{\mathbb C_p}\).
In \eqref{eq:period-basis-order-retraction} use the two values \(p^m v,-1\) and the two
coefficients \(1,\varphi^a(r)\). This replaces \(r\)
by \(\varphi^{-a}F\varphi^a(r)\) modulo
\(\mathrm{Fil}^1\). With \(\pi_a=\theta(\varphi^{-a}z)\)
this gives
\[
 \theta(v)=p^{-m}\theta\varphi^{-a}F(\varphi^a r)
            \in K'(\pi_a).
\]
Indeed \(\theta\varphi^{-a}S=W(k)[\pi_a]\), by Weierstrass
division with the Eisenstein polynomial of \(\pi_a\),
obtained by substituting \(X^{p^a}\) in the polynomial of
\(\theta(z)\). Conversely \(\varphi^{-a}S\) is in
\(\mathcal K_a\), so the two residue images are
\[
  \theta\varphi^{-a}(S)=\mathcal O_{K'(\pi_a)},\qquad
  \theta(\mathcal K_a\cap B_{\mathrm dR}^+)=K'(\pi_a) .
\]
For chart actions \(g,t_1,\ldots,t_m\), suppose
\((g-1)\sum_i t_i(s)\in E_a A\) for every \(s\in S\).
Given \(v\in\mathcal K_a\cap B_{\mathrm dR}^+\), choose \(n\ge0\)
and \(s\in S\) with \(p^n v\equiv\varphi^{-a}s\bmod\mathrm{Fil}^1\).
The actions commute with Frobenius and preserve filtration. Hence
\((g-1)\sum_i t_i(v)\in\mathrm{Fil}^1\), since
\(p^n\) is a de Rham unit. In particular \(\pi_0\in K'\),
so an integral value of \(x\in N_{\rm loc}\) has
difference of order at least one under \(H\).
This permits the additional division by \(E\) there,
which has order zero at every other level. This proves the two divided
differences on the standard-order modules used for
the level-zero and level-one lift ideals. The tame
generator acting nontrivially on \(\theta(z)\) uses the
separate polynomial calculation of
Section~\ref{sec:local-tame-moves}.

\subsubsection{Tensor pairings and orders}
\label{sec:period-basis-tensor-orders}

\sectionopening{In this subsection, we apply the order estimates of Section~\ref{sec:period-basis-order-retraction} to a marked pairing.}

Let \(b_0:T_1\times T_2\to T_3\) be an equivariant
pairing, bilinear over the coefficient ring. Its scalar
extension to \(W(\mathbf C_p^\flat)\) is equivariant for
Frobenius and the chart Galois action. The localized vectors
and their Frobenius translates have coefficients in
\(A_{(p)}=(A\setminus pA)^{-1}A\): each inverted period
has nonzero reduction in \(\mathcal O_{\mathbf C_p^\flat}\).
The inclusions
\[
 W(\mathbf C_p^\flat)\ \longleftarrow\ A_{(p)}
       \ \longrightarrow\ B_{\mathrm dR}
\]
give, on these coefficients, both the Witt reduction modulo
\(p^m\) and the de Rham evaluation. The coefficient idempotents
for an index \(i\) commute with this base change, and
bilinearity implies \(b_0(e_i y,x)=e_i b_0(y,x)\).
At level \(a\) the relevant index is \(j=i^{p^{-a}}\).
A form of type \(u\) on \(T_s\) takes the lattice
projected to \(j\) into \(\mathrm{Fil}^{-u}\).

For each projected factor, choose a \(K'\)-basis of the invariant
de Rham dual adapted to its filtration. If \(\lambda_s\) has
jump \(u_s\), the functionals \(t^{u_s}\lambda_s\) form an
integral de Rham dual basis, as proved in
Section~\ref{sec:local-standard-orders}. On the two parts
indexed by \(j\), expand the pullback of a form \(\lambda\)
of type at most \(v\) as
\[
 \lambda\circ b_0=\sum_{s,h}\alpha_{sh}
                  \lambda_s\otimes\lambda'_h,\qquad \alpha_{sh}\in K'.
\]
Indeed the tensor products give a de Rham basis, and its
coefficients are fixed by the chart subgroup. Bilinearity on
the original lattices makes \(t^v(\lambda\circ b_0)\)
integral; in the rescaled dual bases this means
\(t^{v-u_s-u'_h}\alpha_{sh}\in B_{\mathrm dR}^+\).
A nonzero scalar in \(K'\) has de Rham order zero, so
\(\alpha_{sh}=0\) if \(u_s+u'_h>v\). For two vectors whose
orders are bounded below by \(c_1,c_2\), it follows that
\[
 \operatorname{ord}_t\lambda\bigl(
         \varphi^{-a} b_0(x_1,x_2)\bigr)
 \ \ge\ \min_{u+u'\le v}\bigl(c_1(a,u)+c_2(a,u')\bigr),
\]
where \(u,u'\) run through the jumps at \(j\), and the minimum
of an empty set is \(+\infty\).

For \(x_s\in M_{T_s}\), bilinearity on the original lattices
first gives \(b_0(x_1,x_2)\in A[1/\tau]\otimes T_3\).
For every \(n>0\), expand the pullback of any invariant form
on \(T_3\) in products of invariant dual bases of the two factors.
All coefficients lie in \(K'\); both evaluations on
\(\varphi^n x_s\) lie in \(B_{\mathrm dR}^+\) by the defining
test for \(M_{T_s}\). This proves
\(b_0(x_1,x_2)\in M_{T_3}\). For localized vectors with
denominators \(D_1,D_2\), the product \(D_1D_2\) clears
the paired vector, giving the same conclusion in \(M_{T_3,\rm loc}\).

\subsection{Standard orders and projections on the chart}
\label{sec:local-standard-orders}

\sectionopening{In this subsection, we identify the lattices defined by the
filtration in Section~\ref{sec:v2-crystalline-frame-action}
with \(\varphi^l M_T\). Frobenius transports the projection
cokernel along the residue-field embeddings, as used in
Section~\ref{sec:v2-crystalline-lift-ideals}.}

For a lattice \(T\) crystalline on the chart subgroup use the
two bases \(M_T=\sum A n_i\) and \(N_T=\sum S n_i\) just
constructed. Write \(E_a=\varphi^a E\) for \(a\ge0\), and
localize both bases at the \(E_a\). A residue index is a nonzero
residue-field element \(i\). The projector to its part is
defined by the eigenvalue \([i]\) for the chosen coefficient
root of unity. Its polynomial formula has coefficients in
\(W(k)\), since differences between distinct Teichm\"uller
lifts are units. It therefore commutes with the coordinate
retraction. At \(a\ge0\) a vector in the part \(i\) has
\(\varphi^{-a}\)-translate in the part \(i^{p^{-a}}\).

Let \(\lambda\) be a chart-equivariant de Rham form of type
\(u\) on that latter part, meaning that its restriction to the
original lattice, after projection, takes values in
\(t^{-u}B_{\mathrm dR}^+\). The Hodge filtration is split after
choosing an adapted basis of invariant forms. In particular an
element of the de Rham vector space belongs to the original
\(B_{\mathrm dR}^+\)-lattice precisely when its values on the
basis forms of types \(u\) are in \(t^{-u}B_{\mathrm dR}^+\).

Indeed the reductions of the rescaled forms \(t^u\lambda\)
are independent over \(\mathbf C_p\). In a minimal
dependence, normalize one coefficient to \(1\). The
remaining coefficients transform under \(H\) by the
differences of the powers of the cyclotomic character,
by uniqueness of these coefficients. Tate's identities \(\mathbf C_p^{H}=K'\) and
\(\mathbf C_p(n)^H=0\) for \(n\ne0\) apply to the cyclotomic
powers here. The cyclotomic tower over \(K'\) has bounded residue degree:
the tower over \(\mathbb Q_p\) is totally ramified and adjoining
\(K'\) increases the degree by at most \([K':\mathbb Q_p]\).
Choose a finite cyclotomic layer \(L/K'\) above which the residue
degree is constant and the cyclotomic character \(\chi\) has
torsion-free image. For \(n\ne0\), the restrictions of \(\chi^n\)
and \(\chi\) to \(G_L\) have the same kernel. The field fixed by this
kernel is totally ramified over \(L\) with Galois group
\(\mathbf Z_p\), also for \(p=2\). Tate's Theorem~2 therefore gives
\(\mathbf C_p(n)^{G_{K'}}\subseteq\mathbf C_p(n)^{G_L}=0\).
The identities force all the types in the dependence to coincide and
all its coefficients to belong to \(K'\). Lifting this relation
with these constant coefficients gives a relation in the
corresponding graded space, contrary to the adapted basis
\cite[\S3, Theorems~1 and~2]{TatePDivisible}.

The rescaled forms therefore give a basis of the
\(B_{\mathrm dR}^+\)-dual: their number is the dimension of
the projected space by de Rham comparison. For each residue
index \(j\), fix the finite jump set \(\mathcal J_j\) of
the filtered invariant dual there. A vector
\(x\in e_i M_{T,\mathrm{loc}}\) has order bounds \(c\)
when for all \(a\ge0\), \(j=i^{p^{-a}}\), \(u\in\mathcal J_j\),
and all chart-equivariant forms of type at most \(u\) on the
part at \(j\),
\[
 \operatorname{ord}_t\lambda(\varphi^{-a} x)\ge c(a,u).
\]
The submodule with these orders consists of the intersection
of the respective linear conditions. Its intersection with
\(N_{T,\mathrm{loc}}\) is the module of chart vectors with those
orders. The coordinate retraction maps the first module onto
the latter, preserves congruences of the values to constants,
and commutes with an equivariant projection of lattices.

Define \(\operatorname{std}_l(a,u)=0\) for \(a<l\), and
\(\operatorname{std}_l(a,u)=-u\) for \(a\ge l\).
The part at \(i\) having these orders is precisely the part
at \(i\) of \(\varphi^l M_T\). To prove the direct inclusion,
\(\varphi^l M_T\) is contained in \(M_{T,\mathrm{loc}}\) by
\(E^b\varphi(N_T)\subset N_T\) and induction. Write a vector
there as \(\varphi^l y\). At \(a<l\), positive Frobenius
integrality of \(y\) gives order at least zero. At \(a\ge l\), a power
of \(\tau\) makes \(y\) an original integral vector.

That
power has order zero under every \(\theta\varphi^{-(a-l)}\),
so the lattice condition gives order at least \(-u\).
Conversely, write \(x_\alpha\) for the coordinates of \(x\)
in an original \(\mathbf Z_p\)-basis of \(T\). Choose
\(D=\tau^s\prod_a E_a^{m_a}\) with finite support and
\(Dx_\alpha\in A\) for all \(\alpha\). For \(a\ge l\) the
adapted-basis test gives \(\varphi^{-a}(x_\alpha)\in B_{\rm dR}^+\).
Whenever \(E_a\mid D\), it follows that
\[
 \theta\varphi^{-a}(Dx_\alpha)=0,\qquad
 Dx_\alpha\in E_a A .
\]
Replacing \(D\) by \(D/E_a\) preserves integrality for every
coordinate. Repeating removes all factors with \(a\ge l\).

For \(a<l\) the remaining \(E_a\)
divide \(\varphi^l\tau\), since
\(\varphi^l\tau=\tau\prod_{j=0}^{l-1}\varphi^j\xi\).
The denominator of \(\varphi^{-l}x\) is therefore cleared
by a power of \(\tau\). For \(1\le n\le l\), the test on
\(\varphi^n(\varphi^{-l}x)\) has order at least zero at
\(a=l-n\). For \(n>l\), choose a product \(D'\) of the
\(E_a\) with \(D'x\in M_T\). The defining positive-Frobenius
test applies to \(\varphi^{n-l}(D'x)\), while
\(\varphi^{n-l}(D')\) is a unit in \(B_{\mathrm{dR}}^+\).
Indeed, write \(E=p+z^e U\) with \(U\in\mathfrak S^\times\).
For any integer \(h\ne0\), the two terms of \(\theta\varphi^h(E)\)
have distinct valuations \(1\) and \(p^h\), so
\[
  v_p(\theta\varphi^h(E))=\min\{1,p^h\}.
\]
In particular its residue in \(\mathbf C_p\) is nonzero. This also gives
\(\operatorname{ord}_a(E_b)=0\) for \(a\ne b\), whereas
\(\operatorname{ord}_a(E_a)=1\) since
\(E_a\) generates \(\ker(\theta\varphi^{-a})\). Thus
\(\varphi^{-l}x\in M_T\), proving the equality.

For use on extensions, let \(X\to C\) be the projection to
the trivial parameter lattice in any of the three sides.
The localized equivariant projection and the retraction
commute. Define \(I_l(i)\) as the ideal of multipliers of
the parameter lattice of component \(i\) into the image
of the standard-order module. With a modulus \(q=p^b\),
\(f\in I_l(i)+(q)\) means that a common scalar \(w\in A\)
exists such that \((f-qw)c_i\) lifts for every parameter
constant \(c_i\) in that component. If \(f\in S\), applying the
coordinate retraction puts \(w\) in \(S\) and the lifts
in \(N_{X,\mathrm{loc}}\), with their orders. This uses the
formula \(R(ax)=F_0(a)x\) for \(x\in N_{C,\mathrm{loc}}\).
Indeed \(C\) has trivial action and jump zero, so
\eqref{eq:period-basis-lattice-inclusions} with \(b=0\) gives
\(M_C=A\otimes_{\mathbf Z_p}C\). Equivariance puts the values of
every form on \(1\otimes c\) in \(B_{\mathrm dR}^{H}=K'\).
Thus \(1\otimes c\in N_C\). Every element of \(N_C\) is fixed by
\(R_C\), so applying \(F_0\) to its coefficients in a
\(\mathbf Z_p\)-basis of \(C\) gives
\(N_C=S\otimes_{\mathbf Z_p}C\).
Its component \(e_i N_C\) is generated over \(S\) by
\(c_i=e_i(1\otimes c)\).

Frobenius on the Witt coefficients carries \(e_i\varphi^l M_X\)
bijectively onto \(e_{i^p}\varphi^{l+1} M_X\) and sends
\(c_i\) to \(c_{i^p}\). For \(u,w\in A\), the lift equation becomes
\[
 \pi(x)=(u-qw)c_i
 \quad\Longleftrightarrow\quad
 \pi(\varphi x)=(\varphi(u)-q\varphi(w))c_{i^p}.
\]
The same \(\varphi(w)\) works for every \(c\). Since Witt Frobenius
is bijective on \(A=W(\mathcal O_{\mathbf C_p}^{\flat})\) and fixes
\(q\), this gives \(\varphi(I_l(i)+(q))=I_{l+1}(i^p)+(q)\).
Multiplication by \(E_a\) raises precisely the level-\(a\)
orders by \(1\). Indeed the distinct primes \(E_j\)
have \(\theta\varphi^{-j}(E_a)\ne0\) for \(a\ne j\),
and \(E_a\) has order one at its own level. These facts
justify the level-one lift after multiplying by \(E^\omega\).

For \(g\) in the chart subgroup and \(x\in N_{T,\rm loc}\) of
standard order \(l\), Section~\ref{sec:period-basis-integral-operators}
gives \((gx-x)/(z\tau)\in M_{T,\rm loc}\) with the same lower
bounds on its orders. When \(l=1\), we may also divide by \(E\)
while preserving these bounds. To see this, apply at level zero
the coordinate congruence of the preceding section.
A chart-form value of order zero has residue in the
fixed field of the chart, so its \(g\)-difference has
order at least one. The other levels are unaffected by
division by \(E\). On the trivial parameter, the same
quotient of a chart scalar \(w\in S\) is integral by
\(gw-w\in z\tau E A\). Thus division and subsequent
retraction give the integral lift-ideal operations with
divisor \(z\tau\) at level zero and \(z\tau E\) at level
one, for the original parameter, index, and modulus.

\section{The tame cup-product estimate}
\label{sec:tame-cup-appendix}

\sectionopening{In this appendix, we apply the filtration orders of
Appendix~\ref{sec:crystalline-basis-appendix} on the tame chart.
The level-zero estimates control the four terms in the cup
calculation and give the bound at the tame level primes in
Section~\ref{sec:relative-crystalline-colength}.}

\subsection{Level-zero steps for tame periods}
\label{sec:local-tame-depth}

\sectionopening{In this subsection, we use the divided difference in
Section~\ref{sec:local-standard-orders} to raise the order of a Galois
difference at \(E=0\). The valuation of the scalar
\((\omega^j-1)/(z\tau)\) determines the power of \(p\) required at
each step. The operator preserves every filtration bound already attained.}

Let \(K'\) be the tame chart field and \(H=G_{K'}\). At the level primes of
Section~\ref{sec:tame-cup-original-periods}, \(K'=K_0(\pi)\), where
\(K_0/\mathbf Q_p\) is unramified of degree \(r!\),
\(e=\operatorname{lcm}_{1\le b\le r}(p^b-1)\), and \(\pi^e=p\).
Write \(E=p-z^e\), \(\Delta_z=z\tau\), and
\(\mu=E\tau v_0\) with \(v_0\in A^\times\). Choose
\(g\in H\) such that \(gz=[\underline\epsilon]z\). Indeed,
\(X^{p^a}-\theta(z)\) is Eisenstein over \(K'\), so at each
finite level such a conjugate of the chosen root exists. The
conditions are nested and \(H\) is compact. Write \(gE=E\omega\),
where \(\omega\in A^\times\) since \(g\) preserves \(\ker\theta\). Then
\[
 \frac{\omega-1}{\Delta_z}
   =-v_0 z^{e-1}\sum_{i=0}^{e-1}[\underline\epsilon]^i .
\]
Its value under \(\theta\) has normalized \(p\)-adic
valuation \((e-1)/e\), since \(e\) is prime to \(p\).
Let \(\delta=1\) for \(e>1\) and \(\delta=0\) for \(e=1\).
For every nonzero \(j\in\mathbf Z\), put
\(X_j=(\omega^j-1)/\Delta_z\). Since
\(v_p(\theta(z))=1/e\) and \(v_p(\theta(\tau))=1/(p-1)\), we have
\[
 v_p(\theta(\omega)-1)=\frac{p}{p-1},\qquad
 v_p(\theta(X_j))=\frac{e-1}{e}+v_p(j).
\]
Indeed, for \(v_p(a)>1/(p-1)\) the unique lowest term of
\((1+a)^p-1\) is \(pa\). A power prime to \(p\) preserves
\(v_p(a)\) by the geometric sum, and inversion also preserves it.
In the following steps \(p\nmid j\).
Thus there is \(\upsilon_j\in A\) with
\(\upsilon_j X_j\equiv p^\delta\bmod E\), by surjectivity of
\(\theta\). These are precisely the nonzero steps used at
a tame level prime, since the arithmetic radius excludes
all nonzero multiples of \(p\).

If \(y\) is fixed by \(H\) modulo
\(\operatorname{Fil}^{j} B_{\mathrm dR}\), it is congruent to
an element of \(K'\) modulo that filtration. Indeed, a nonzero leading class below
degree \(j\) is a fixed vector in
\(\operatorname{gr}^n B_{\mathrm dR}\simeq\mathbf C_p(n)\).
By Tate's invariant theorem it must have \(n=0\) and
coefficient in the chart field. Subtract that constant.
Any remaining nonzero leading class below \(j\) would have
positive degree and is excluded by the same theorem.
See \cite[Theorems~1--2]{TatePDivisible}.

Suppose \(x\) is a localized chart point over a constant
parameter. The depth bound at \(j\) means that its selected
values differ from constants by \(\operatorname{Fil}^{j}\),
by the preceding criterion. Let \(y=\lambda(x)-c\) be one
such difference with \(c\in K'\). By
\eqref{eq:period-basis-evaluation}, for a sufficiently large integer
\(b_0\ge\max(0,-j)\) one has
\[
 E^{b_0}y=\sum_i\beta_i s_i,\qquad \beta_i\in K',\quad s_i\in S_B .
\]
In fact \(x\) is in the chart span of the period basis localized at
the \(E_a\), and \(E_a\in S_B^\times\) for \(a>0\), by the
Frobenius computation in Section~\ref{sec:period-period-realization}.
Approximate the \(\beta_i\) by elements of \(S_B\) to order
\(b_0+j+1\), using Section~\ref{sec:period-hodge-retraction}.
The resulting sum lies in \(S_B\) and is divisible by \(E^{b_0+j}\)
in \(B^+\), by the residue-kernel property. Its quotient still
commutes with each extended chart endomorphism, by multiplying
the commutation identity by \(E^{b_0+j}\) and canceling.
The quotient therefore lies in \(S_B\) and has residue in \(K'\).
This residue equals that of \(E^{-j}y\).
Since \(g\) fixes \(K'\) and \(gE=\omega E\), we have
\[
 gy-\omega^j y\in\operatorname{Fil}^{j+1} B_{\mathrm dR}.
\]
Consequently
\[
 x\longmapsto R\!\left(p^\delta x-
             \upsilon_j(gx-x)/\Delta_z\right)
\]
moves the values to the next filtration step modulo the
scaled constants. The divided difference and its retraction
preserve the old orders and lie over zero. This follows
from Section~\ref{sec:local-standard-orders}, since \(g\)
fixes the parameter constant and \(\Delta_z\) has order
zero at all places of the chart. At \(j=0\) a chart value
that is integral at \(E\) has residue fixed by the chart
group, so \(p^\delta x\) already advances this step.
Thus the contribution of each step is at most \(\delta\).

Perform the steps in increasing order of \(j\). For a
line whose target depth is \(j+1\), all earlier needed
steps have then been performed, while the operator
preserves previously obtained depths at every line. Indeed
a value congruent to a constant modulo \(\operatorname{Fil}^{h}\)
has Galois difference of order at least \(h\). Division by
\(\Delta_z\) has order zero, and the retraction preserves
the congruence. This advances the orders over the finite union of step intervals.
 If a form value originally
had positive order, the constant in its higher-depth
congruence must be zero. Otherwise the new guaranteed
order is the minimum of \(0\) and the new depth. In
both cases the operator also retains the initially
imposed orders. In the tame application the starting
order is \(-u\), and the final depth at zero is
\(\eta-u\). The final order is at least \(-u\). On
the negative-far side \(u\le\eta\), so its final order
at zero is at least \(\max(0,-u-\eta)\) and in
particular is nonnegative.

\subsection{The four terms of the crystalline cup calculation}
\label{sec:local-tame-moves}

\sectionopening{In this subsection, we prove the tame cup estimate by comparing the two pairs of
crystalline lifts before and after Frobenius. The order estimates of
Section~\ref{sec:local-tame-depth} place four bilinear terms in the
image of the Witt vectors of the maximal ideal of the tilt. The
Artin--Schreier--Witt equation then produces a continuous cochain
whose differential is the required cup product.}

On both sides choose the resulting points at each index
with the same constant multiplier, multiplying by extra powers of \(p\) to reach the common exponent. Their orders are at least \(-u\) at
every level and their depths are \(\eta-u\) at zero and
\(-u\) above. A difference of two points over the same
parameter belongs to the kernel lattice with those orders.

For strictness of the filtration, take an invariant
form \(\lambda\) of type \(u\) on the kernel and a
crystalline primitive \(b(c)\) for the cocycle of a
basis element \(c\) of the trivial parameter lattice
over \(\mathbf Z_p\). Since
\[
 (g-1)\lambda(b(c))=\lambda(z(c)(g))\in\operatorname{Fil}^{-u},
\]
the invariant calculation in Section~\ref{sec:local-tame-depth}
gives \(k(c)\in K'\) with
\(\lambda(b(c))-k(c)\in\operatorname{Fil}^{-u}\).
Extend \(\lambda\) on \((v,c)\) by adding this last
value to \(\lambda(v)\), and extend linearly over that
parameter basis. The resulting form is equivariant
and has type at most \(u\). The integral localized basis
of the kernel is the intersection with its ambient
subspace, by clearing the \(E_a\) and applying the
positive Frobenius tests. Hence the order bounds on
a difference apply to its original kernel components.

At index \(i\), write \(x,x'\) for the two current points
and \(y,y'\) for the Frobenius translates from the preceding
index. These old points have order \(0\) at level zero and
at least \(-u\) at every positive level. Their differences
under Galois have order at least \(1\) at level zero:
for a chart vector in \(N_{\rm loc}\), the values of its
Frobenius translate under \(\theta\) belong to the chart
field, by the change of basis, the invariance of the period
covector, and the residue map on \(S_B\). At higher levels
the old differences inherit the depth at the preceding
index.

Suppose the first side is the negative-far side. Take the
four-move path with intermediate points \(w=x,w'=x'\).
The first move \(y-x\) has order at least zero at level
zero because \(x\) and \(y\) both do. Use the Frobenius
translate of the preceding third period, of order zero
at level zero. The second-side resting difference at
\(y'\) has order at least \(1\) there, giving total at
least \(1\).

For the trilinear form with target the Tate twist, the
nonzero coefficients in adapted bases have jumps satisfying
\[
 u+u'+u_3\le -1
\]
by the tensor estimate of Section~\ref{sec:period-basis-tensor-orders}.
On each such term at a positive level, the first two orders sum
to at least \(-u-u'\), while the translated third period has
order at least \(-u_3\ge u+u'+1\). In the second move \(y'-x'\), the moving side
has \(u'\ge-\eta\), so its order is at least \(-u'-\eta\)
at zero. The resting difference at \(x\) has depth
\(\eta-u\), and the current third period contributes
\(u+u'+1\). Thus total order is at least \(1\), also at
higher levels using the standard orders.

The last two
moves are zero. If the second side is negative-far, use
\(w=y,w'=x'\). The first and fourth moves are zero, the
second uses the preceding third period, and the third
uses the current third period. The same order bounds
apply with the sides interchanged. The pair of cocycle
differences at two current points also passes the order
test with the current third period, since both depths
dominate their respective standard orders.

In each active test the factor \(\Delta_z\) comes from
the Galois difference of the resting point, or one of the
two cocycle differences. Dividing by \(\Delta_z\) preserves
its orders and the integral localized span by the basis
calculation. The third extension form is equivariant, so
orders add by the filtered tensor rule. The resulting
Tate value has its standard orders \(1\) at every level.
It is therefore in the Tate basis at level zero by
Section~\ref{sec:local-standard-orders}. The Tate basis
bound says that multiplication by \(\tau\) puts it in
\(A\otimes\mathbf Z_p(1)\). The remaining factor \(z\)
places the reduced pairing in the small Witt ideal.
This verifies all the order tests for the shared
Frobenius cochain calculation. Summing over indices
preserves the tests because the equivariant bilinear
pairing is \(O\)-balanced, so distinct spectral idempotents
have zero cross pairing.

\subsubsection{The Frobenius cup calculation}\label{sec:tame-cup-frobenius}

\sectionopening{In this subsection, we use the four terms and depth bounds in Section~\ref{sec:local-tame-moves} to construct the cochain.}

Fix two extensions \(Y\oplus O,D\oplus O\) for \(z_1,z_2\)
and the third period of the pairing. Work over the chart
subgroup \(H\). Write \(x,w\) for first-side points over
\(p^{e_1}\), and \(x',w'\) for second-side points over
\(p^{e_2}\). The two endpoints and intermediate points
give the path
\[
 (\varphi x,\varphi x')\longrightarrow (w,\varphi x')
 \longrightarrow(w,w')\longrightarrow(x,w')
 \longrightarrow(x,x').
\]
In the following computation the order tests for the four
moves mean that their four cross pairings, with the
resting difference as the other argument, lie in the
subgroup
\[
 I=W_m(\mathfrak m_{\mathbf C_p^\flat})\otimes\mathbf Z_p(1)
       \ \subset\ W_m(\mathbf C_p^\flat)\otimes\mathbf Z_p(1).
\]
Here \(W_m(\mathfrak m_{\mathbf C_p^\flat})\) is the kernel of
reduction on the integral Witt ring \(W_m(\mathcal O_{\mathbf C_p^\flat})\).
Congruences in the ambient module below use its additive subgroup \(I\).

Fix the projection onto the first summand of each presentation
\(X_1=Y\oplus O\), \(X_2=D\oplus O\). For the chosen
\(\mathbf Z_p\)-linear functional \(\lambda:O\to\mathbf Z_p\), put
\[
 \psi_m=((\lambda\otimes1)\circ\psi)\bmod p^m
 : (Y/p^mY)\times(D/p^mD)\longrightarrow (\mathbf Z/p^m)(1).
\]
Let \(B\) be the Witt-bilinear extension of \(p^{e_3}\psi_m\).
On arguments from \(X_1,X_2\), apply their respective projections
before evaluating \(B\). For differences over zero these projections
identify the actual kernels. The third period over \(p^{e_3}\)
gives this multiplier by its extension form. These reduced pairings
take values in \(W_m(\mathbf C_p^\flat)(1)\): the inverted elements
\(\tau,E_a\) have nonzero reductions in the field \(\mathbf C_p^\flat\),
so they are units of \(W(\mathbf C_p^\flat)\).
The smallness order test is applied to points over zero.
The sum of the three orders must be at least \(1\),
the Tate standard order. A difference of Galois
translates has the additional factor \(z\tau\), which
puts the integral Tate value in \(I\). Indeed \(\tau\) clears
the Tate basis. Write \(z=[\pi^\flat]\) with
\(\pi^\flat\in\mathfrak m_{\mathbf C_p^\flat}\). On integral Witt
coordinates \((b_j)_{0\le j<m}\), multiplication by \(z\) sends
\(b_j\) to \((\pi^\flat)^{p^j}b_j\), which belongs to that maximal ideal
for every \(j\).

Solve
\[
(\varphi-1)y=B(w,\varphi x'-w')+B(x,w'-x').
\]
Frobenius acts on the Witt scalar and commutes with
Galois. Its difference is onto by Witt coordinate
induction and the Artin--Schreier equation over the algebraically
closed field \(\mathbf C_p^\flat\) \cite[p.~223]{BMSIntegral}. Write \(a=\operatorname{pr}_Y x\) and
\(b=\operatorname{pr}_D x'\). For \(g\in H\) set
\(A_g=gx-x\), \(D_g=gx'-x'\) and
\(c_{i,g}=p^{e_i}z_i(g)\), so that
\[
 A_g=ga-a+c_{1,g},\qquad D_g=gb-b+c_{2,g}.
\]
Define
\[
 F(g)=B(\operatorname{pr}_Y(gx),gb)
       -g\bigl(B(a,b)-y\bigr)-B(a,D_g)-y
     =B(c_{1,g},gb)-B(a,D_g)+(g-1)y .
\]
Here \(gb\) is the linear action on the kernel of the
second extension. Since \(\varphi\) fixes \(c_{i,g}\) and
commutes with \(g\), expanding \((\varphi-1)F(g)\) and
substituting the equation for \(y\) gives the four terms
\[
\begin{aligned}
 (\varphi-1)F(g)
 &=B(gw-w,g(\varphi x'-w'))\\
 &\quad-B(\varphi x-w,g\varphi x'-\varphi x')\\
 &\quad-B(w-x,gw'-w')+B(gx-x,g(w'-x')) .
\end{aligned}
\]
Each term lies in \(I\) by the indicated path.

Whenever \((\varphi-1)d\in I\), there is a unique
\(\gamma\in(\mathbf Z/p^m)(1)\) with \(d-\gamma\in I\).
Indeed Frobenius acts only on the Witt factor. On the
successive Verschiebung quotients of \(W_m(\mathfrak m_{\mathbf C_p^\flat})\),
\(\varphi-1\) induces \(v\mapsto v^p-v\).
For each \(u\) in the maximal ideal, \(v^p-v=u\) has a unique
root there by Hensel's lemma at zero. Induction up this finite
filtration makes \(\varphi-1\) bijective on \(I\).
Subtract from \(d\) the unique solution in \(I\) with the same
Frobenius difference. Its remainder lies in
\(W_m(\mathbf F_p)(1)=(\mathbf Z/p^m)(1)\), the Frobenius-fixed
submodule. Apply this to the summed value \(d=F(g)\) to define
\(\gamma(g)\).

The differential of \(F\) satisfies
\[
\begin{aligned}
 (dF)(g,h)
 &= B(c_{1,g},gD_h)-B(c_{1,g},g(hb-b))-B(A_g,gD_h)\\
 &= B(c_{1,g},gc_{2,h})-B(A_g,gD_h).
\end{aligned}
\]
The first term on the last line is
\(p^{e_1+e_2+e_3}(z_1\smile_{\psi_m} z_2)(g,h)\)
by the definition of \(B\).
The same order test applied to the two cocycle
differences puts the final term in \(I\).
As \(I\) is stable under the Galois action, the identity
modulo \(I\) is exactly
\(p^{e_1+e_2+e_3}(z_1\smile_{\psi_m} z_2)=d\gamma\)
on the chart subgroup. This is an identity of continuous
cochains. The Galois action on the tilt is continuous. For an
integral tilt element, its class to any fixed valuation precision
is determined by a sufficiently high component in
\(\mathcal O_{\mathbf C_p}/p\). The action on that component is
continuous. Quotients give continuity for arbitrary tilt elements.
The input cocycles are continuous and the finite Witt operations
are polynomial, so \(F(g)\) is continuous at \(1\).
Since \(F(1)=0\) and the tilt maximal ideal is open, \(F(g)\in I\)
and \(\gamma(g)=0\) on a neighborhood of \(1\).

Take \(h\) in this neighborhood with \(c_{2,h}=0\) modulo \(p^m\),
a further open condition. The differential identity gives
\(\gamma(gh)=\gamma(g)\), so \(\gamma\) is locally constant.
For the \(O/p^mO\)-valued pairing before taking scalar readings,
choose a \(\mathbf Z_p\)-basis \((b_i)\) of \(O\) with coordinate
forms \(\lambda_i\). Then
\[
 \Gamma_O=\sum_i b_i\gamma_{\lambda_i},\qquad
 d\Gamma_O=p^{e_1+e_2+e_3}(z_1\smile_{\psi\bmod p^m}z_2)
       \quad\text{in }(O/p^mO)(1)
\]
on the chart subgroup. Thus the finite-level cochain is continuous
and integral over the original coefficient ring.
Let \(\Gamma\) be the Galois group of the original completion and
\(\alpha\in H^2(\Gamma,\mu_{p^m})\) the scaled cup class just computed.
Then
\[
 [\Gamma:H]\alpha
   =\operatorname{cor}_H^\Gamma\operatorname{res}_H^\Gamma\alpha=0 .
\]
At \(p\mid M\) the index is \(e\,r!\), which is prime to \(p\) by
Section~\ref{sec:tame-cup-original-periods}. In
Section~\ref{sec:off-level-coefficient-defect} one takes
\(H=\Gamma=G_{E_v}\). In both cases \(p^m\alpha=0\) gives \(\alpha=0\).

\subsubsection{The three extensions at a prescribed level prime}\label{sec:tame-cup-original-periods}

\sectionopening{In this subsection, we apply Section~\ref{sec:tame-cup-frobenius} on the original local group and bound the common exponent.}

For the chosen infinite place \(\tau_\infty\), put
\(p=\ell\mid M\), \(\beta=S_j(\tau_\infty)\), \(W_*=4t\),
\(N=(r+t)r\), \(k_0=r^2(N+1)^2\), and
\(n_0=6(\eta+W_*)\). Each prime \(v\mid p_0p_1\) has
\(E_v=\mathbf Q_p\) by Section~\ref{sec:ramified-source}.
Proposition~\ref{prop:marked-level-primes} gives \(p\ge b^{10}\).
Since \(\beta=\kappa_{\tau_\infty}+\delta_j\) with
\(\kappa_{\tau_\infty}\le b\), while \(\delta_j,n_0,k_0\) are
polynomially bounded in \(r\), we have \(p>\beta+n_0+k_0+2\)
at the common cutoff. Set \(D=L^\dagger\)
for the original summand in the colength estimate. Fix
\(Y\in\mathcal Q_v\), crystalline cocycles \(z_1,z_2\) of
\(Y,D\), and an integral bilinear form \(\psi\) giving one of
the pairings modulo \(p^m\). The third lattice is
\(J=(Y\otimes_O D)^\vee(1)\). Its cocycle is
\[
              z_3(g)=(g\psi-\psi)/p^m .
\]
It is integral by finite-level equivariance, and crystalline
with period primitive \(\psi/p^m\). On these three lattices
\(V_1=Y,V_2=D,V_3=J\), use the split-as-modules extensions
\[
  X_i=V_i\oplus O,\qquad
  g(v,c)=(gv+c\,z_i(g),c).
\]
The constructions are \(O\)-linear in \(c\). For \(X_3\) keep
this parameter even if \(z_3=0\). Its extension form is
\[
 E_3((\lambda,c),y\otimes d)
        =p^m\lambda(y\otimes d)+c\,\psi(y\otimes d).
\]
The map \(e_m:X_3\to J\), \(e_m(\lambda,c)=p^m\lambda+c\psi\),
is equivariant since \(p^m z_3(g)=g\psi-\psi\).
If \(f\) is a chart-equivariant form of type \(u\) on \(J\),
then \(p^{-m} f\circ e_m\) extends \(f\) to \(X_3\) with the
same type: \(\psi\in J\) and \(p\) has de Rham order zero.
The positive Frobenius tests and the orders at every cut
therefore restrict to the original kernel \(J\). The integral
map \(e_m\) commutes with the coordinate retractions by
Section~\ref{sec:period-basis-order-retraction}. Its reduction
modulo \(p^m\) is \(c\psi\). Take \(1\in O\) as the third parameter.
A standard lift over \(p^{k_0}\cdot1\) gives \(p^{k_0}\psi\)
modulo \(p^m\), also when \(z_3=0\).

Let \(e=\operatorname{lcm}_{1\le a\le r}(p^a-1)\).
Put \(q=p^{r!}\) and \(K_0=W(\mathbf F_q)[1/p]\).
The unramified field of degree \(\operatorname{lcm}(1,\ldots,r)\) used
in Section~\ref{sec:marked-inertia-matrix-span} lies in \(K_0\).
Since \(a\mid r!\) for \(1\le a\le r\), we have
\(e\mid q-1\) and \(\mu_e\subset K_0\).
Take \(K'=K_0(\pi)\) with \(\pi^e=p\), and put \(H=G_{K'}\).
The Eisenstein polynomial \(X^e-p\) has all its roots in
\(\mu_e\pi\subset K'\), and \(K_0/\mathbf Q_p\) is Galois.
Thus \(K'/\mathbf Q_p\) is Galois. On the original completion,
\(H\) is exactly the pointwise stabilizer of \(W(\mathbf F_q)\)
and \(\pi\), independently of the choice of this root. Its index is
\[
 [G_{E_v}:H]=[K':K_0][K_0:\mathbf Q_p]=e\,r!,
 \qquad (p,e\,r!)=1
\]
since \(p>r\). The extension \(K'/K_0\) is totally ramified, so
\(K_0\) is the maximal unramified subfield of \(K'\).
On inertia \(I_p\) the character \(g\mapsto g(\pi)/\pi\) has
image \(\mu_e\) and kernel \(I_p\cap H\): \(I_p\) fixes \(K_0\)
and \(X^e-p\) remains Eisenstein over every finite unramified extension.
The type in Section~\ref{sec:marked-inertia-matrix-span} and the defining
polynomials of \(\mathcal Q_v\) give \(X^e-1=0\) on the linear inertia
operators of \(Y\). This identity also holds on \(D=L^\dagger\), since
inversion preserves \(\mu_e\) and \(\mathbf Q_p(1)\) is
crystalline with trivial linear inertia on its period line. Wild
inertia has finite \(p\)-power image on the periods of \(Y,D\);
the prime-to-\(p\) exponent \(e\) makes that image trivial. In the procyclic tame quotient
the kernel of the displayed character consists of the \(e\)-th
powers, which act trivially on these periods.

For \(V=Y[1/p]\) or \(D[1/p]\), choose a finite extension
\(L/\mathbf Q_p\), Galois and containing \(K'\), over which \(V\)
is crystalline, by taking a Galois closure. On \(D_{\rm cris,L}(V)\), the inertia
subgroup of \(\operatorname{Gal}(L/K')\) acts trivially by the
preceding polynomial identity. The remaining action is semilinear
over \(L_0/K_0\), where \(L_0\) is the maximal unramified
subfield of \(L\). Galois descent gives
\[
 L_0\otimes_{K_0}D_{\rm cris,K'}(V)\simeq D_{\rm cris,L}(V),
\]
so \(Y,D\), and their tensor dual \(J\) are crystalline over \(H\).
Each \(z_i|_H\) is a coboundary over the crystalline period ring,
hence the three extensions \(X_i\) are crystalline there as well.
Use the same Kummer coordinate \(z\) with
\(\theta(z)=\pi\), \(E=p-z^e\), and an element \(s\) of inertia
inducing a generator of the tame quotient of order \(e\). It fixes
the unramified chart coefficients and
satisfies \(s(z)=\zeta z\), where \(\zeta\) has order \(e\).
Here \(\zeta\bmod p\) has that same order.

To choose \(s\), fix compatible roots \(\pi_a\) of
\(\pi\) of degrees \(p^a\), and let \(\zeta_a^{p^a}=\zeta\) in
\(\mu_e\). The polynomial \(X^{ep^a}-p\) is Eisenstein
over every finite unramified field, so inertia takes
\(\pi_a\) to \(\zeta_a\pi_a\). The closed conditions at
successive \(a\) are nested; compactness gives one
\(s\) for all \(a\). Their Teichm\"uller ratios give
\(s(z)=\zeta z\).
The different allowance of this chart is at most \(1\).

Take the first two annihilating polynomials \(q_i\) at \(s\)
over \(\mathbf Z_p\). Each inertia eigenvalue of these types
has order dividing \(p^a-1\) for some \(1\le a\le r\). The
value and its inverse are Teichm\"uller units in an unramified
extension of degree \(a\), hence have monic minimal polynomials
over \(\mathbf Z_p\) of degree at most \(a\). Multiplying these
polynomials over the original upper type gives degree at most
\(N=(r+t)r\). Finite inertia is semisimple in characteristic zero.
This gives the indicated linear-period annihilators, with the
inverse type for \(D\). They hold on the periods of the underlying
\(\mathbf Z_p\)-lattice as well. Indeed, after scalar extension the
factors of \(K_0\otimes_{\mathbf Q_p}\operatorname{Frac}(O)\)
are read at pairs of embeddings. Conjugating the coefficients
preserves \(q_i\in\mathbf Z_p[X]\), and crystalline Frobenius
cycles the embeddings of \(K_0\) with the coefficient embedding fixed.
It commutes with the linear action of \(s\). Thus \(q_i\) vanishes
on every factor, and faithful scalar extension gives the claimed
identity on the original rational period space.
For the third side take annihilators of \(Y,D\) at \(s^{-1}\).
The characteristic polynomial of multiplication by \(X\otimes X\)
on the tensor product of their two polynomial quotient algebras
is monic of degree at most \(N^2\). By Cayley--Hamilton it kills
the tensor period operator at \(s^{-1}\), hence kills the
dual operator at \(s\).

The Tate factor has trivial linear
inertia on its crystalline period. This is the polynomial
\(q_3\). On \(X_i\) the polynomial \(Q_i=(X-1)q_i\) kills
the period action, by the exact sequence with trivial
quotient. The possible jump sets for the extensions are
the two original intervals with \(0\) adjoined and
\(\{0\}\cup\{-u-u'-1\}\) for the third side.
Here \(u,u'\) range over the two jump sets at the corresponding indices, already
with \(0\) adjoined. The opposite far signs give
\[
            -(u+u')\le\beta+W_*+2\eta .
\]
Every jump of every extension is thus at most
\(\omega=\beta+n_0\). All coefficient embeddings
restrict to the same chosen embedding of the local
field \(E_v=\mathbf Q_p\). Thus the union of their jump
sets still has the specified far sign and center on
each side, even if the coefficient ring is ramified.
Take the coefficient root of unity in \(O\) to be \(1\).
For \(i\in\mathbf F_q^\times\), the projector of
Section~\ref{sec:local-standard-orders} therefore acts on each
of the three extended lattices by the scalar
\[
 e_i=\frac{1}{q-1}\sum_{n=0}^{q-2}[i]^{-n}
     =\begin{cases}1,&i=1,\\ 0,&i\ne1.\end{cases}
\]
All coefficient embeddings occur in the component \(i=1\), which
Frobenius fixes. The primitive \(e\)-th root \(\zeta\in W(\mathbf F_q)^\times\)
gives the separate inertia action \(s(z)=\zeta z\) on the chart.

\smallskip
\indent\textit{The exact cokernel calculation on the basis.}
Use the integral crystalline basis on each \(X_i\), and the
coordinate retraction on its localization by all the
\(\varphi^a E\). At level \(l\), the standard orders
are \(0\) at \(a<l\), and \(-u\) at \(a\ge l\), where
\(a\) is Frobenius level and \(u\) the jump. At an index
let \(I_l\subset A_{\inf}\) be the annihilator of the
quotient of the trivial parameter module by the image
of the standard-order module. Put
\(J_l=I_l+(p^{k_0+1})\).
The basis includes \(\tau^b(A_{\inf}\otimes X_i)\) in
its standard module for some symmetric jump bound \(b\),
where \(\tau=[\underline\epsilon^{1/p}]-1\).

Thus \(\tau^b\in J_0\) at every index. Modulo \(p\)
the tilt is a valuation ring with rank-one valuation,
and \(z\) and \(\tau\) both have strictly positive value.
Consequently \(z\) is in the radical of \((p,\tau)\).
There is a least integer \(\nu\ge0\) for which
\(z^\nu\in J_0\) at every index. Multiplying by \(E^\omega\)
passes to level one. Since \(z^e\in(E,p)\), binomial
expansion puts \(z^{\nu+e(\omega+k_0)}\) into \(J_1\).
Indeed a term of the added power has either \(E\)-degree
at least \(\omega\) or \(p\)-degree at least \(k_0+1\).

For level-one lifts the same divided Kummer difference
uses \(z\tau E\) as divisor. Since \([\underline\epsilon]^j-1\)
is a unit times \(\tau\prod_{a=0}^{v_p(j)}\varphi^a E\),
division by \(z\tau E\) leaves \(v_p(j)\) factors
\(\varphi^a E\equiv p\bmod z\), \(1\le a\le v_p(j)\).
Thus \eqref{eq:local-cyclotomic-LI1} lowers \(z^j\) to \(z^{j-1}\)
after multiplication by \(p^{v_p(j)}\). Each step from an exponent \(n\) to
\(p\lfloor n/p\rfloor\) is therefore free. Inverse
Frobenius passes from the level-one lift ideal to the
level-zero lift ideal at the preceding index and
divides this last exponent by \(p\). Minimality now gives \((p-1)\nu\le e(\omega+k_0)\), so
\(\nu<e\) by the bound on \(p\).

Suppose \(1\le j\le\nu\) and \(p^c z^j\in J_0\). By the
definition of \(J_0\), the lift over every constant parameter \(d\)
may be taken with a common scalar multiplier
\(p^c z^j-p^{k_0+1}u\). After coordinate retraction \(u\in S\).
Write \(u=w+zv(z)\), where \(w\in W(\mathbf F_q)\) and
\(v(z)\in S\). The tame element \(s\) fixes both \(w\) and the
projected constant \(d\). Apply \(Q_i(s)\) to the lift.
For a crystalline form \(\lambda\), put
\(\lambda_a=s^{-a}\lambda s^a\). In an \(H\)-invariant
period basis \((P_b)_b\), write \(x=\sum_b h_bP_b\). The
values \(\lambda(s^aP_b)\) lie in the unramified constant
field, which \(s\) fixes. Thus
\(\lambda_a(x)=\sum_b h_b\lambda(s^aP_b)\) evaluates the
\(a\)-th power of the linear period operator. The coefficients
\(b_a\) of \(Q_i=\sum_a b_a X^a\) are in \(\mathbf Z_p\) and
commute with the covector. The annihilator identity gives
\(\sum_a b_a\lambda_a(x)=0\) on the lifted point \(x\).
Thus the value on \(Q_i(s)x\) is
\(\sum_a b_a(s^a-1)\lambda_a(x)\).

The retracted lift lies in \(M\cap N_{\rm loc}=N\).
For a symmetric jump bound \(b\), put
\(h_a=E^b\lambda_a(x)\in S_B\) by \eqref{eq:period-basis-evaluation}.
Every \(s^a\) fixes \(K_0\) and \(E/p\), and sends \(z\) to
\(\zeta^a z\). Hence \((s^a-1)S[E/p][1/p]\subset zB^+\).
The continuity of division by \(z\) on its image, proved in
Section~\ref{sec:period-basis-integral-operators}, extends the inclusion to \(S_B\).
Consequently
\[
 E^b\lambda(Q_i(s)x)=\sum_a b_a(s^a-1)h_a\in zB^+ .
\]
Normality of \(H\) gives \(Q_i(s)x\in M\). Applying
\eqref{eq:period-basis-coefficient-orders} at level zero and
\eqref{eq:period-basis-integral-cancellation} to its basis coefficients
gives \(Q_i(s)x\in zM\). Division by \(z\) preserves each
order since \(\theta\varphi^{-a}(z)\ne0\).
Since \(Q_i(1)=0\) and \(s^a(z)=\zeta^a z\), the projection
of the divided point is
\[
 \left(p^c z^{j-1}Q_i(\zeta^j)
   -p^{k_0+1}\sum_{a=0}^{\deg Q_i}b_a\zeta^a s^a(v(z))\right)d .
\]
The sum lies in \(S\) and is independent of \(d\). Thus
\(p^c z^{j-1}Q_i(\zeta^j)\in J_0\). If
\(Q_i(\bar\zeta^j)\ne0\), then \(Q_i(\zeta^j)\) is a unit in
\(W(\mathbf F_q)\) and \(p^c z^{j-1}\in J_0\). In all cases the Kummer difference
\(g(z)=[\underline\epsilon]z\) also gives
\[
             p^c z^j\in J_0
 \quad\Longrightarrow\quad
             p^{c+v_p(j)+1}z^{j-1}\in J_0 .
\]
Indeed modulo \(z\) one has \(E\equiv p\), and
\(\tau(p^{v_p(j)+1}+zB)=A([\underline\epsilon]^j-1)\)
with \(A,B\in A_{\inf}\). Multiply this identity by
\(p^c z^j\) and divide the lifted Kummer difference
by \(z\tau\); the correction proportional to the
old multiplier lies in the lift ideal.

The monic
reduction of \(Q_i\) vanishes on at most \(\deg q_i+1\)
of the distinct \(\bar\zeta^j\). Since
\[
 j<e\le\prod_{a=1}^r(p^a-1)<p^{r(r+1)/2}\le p^{r^2},
 \qquad v_p(j)+1\le r^2,
\]
the total exponent on each extension is bounded by
\[
 r^2\deg Q_1\le r^2(N+1),\quad
 r^2\deg Q_2\le r^2(N+1),\quad
 r^2\deg Q_3\le r^2(N^2+1)\le k_0 .
\] Therefore \(p^{k_0}\in J_0\)
for each of the three sides. Nakayama applied to the
cyclic image of \((p^{k_0})\) modulo \(I_0\) removes
the modulus \(p^{k_0+1}\). Explicitly, for some \(w\in A\)
we have \(p^{k_0}(1-pw)\in I_0\), and the geometric
series in \(pw\) inverts \(1-pw\) in \(A\). This proves
\[
 p^{k_0} \text{ kills each of the three standard-order
 projection cokernels at each index.}
\]

\smallskip
\indent\textit{Application of the chart depth and cup calculation.}
Use the three cokernel annihilators with \(E\)-exponent
\(0\). The negative-jump exclusion \([-0,0)\) is empty.
There is no nonzero multiple of \(p\) within \(n_0\)
of \(0\) or \(\pm\beta\), since \(p>\beta+n_0\).
The level-zero depth increase from \(-u\) to \(\eta-u\)
uses steps in the union of these intervals.
The contribution at a step \(j\ne0\) is \(v_p(j)+\delta\),
where \(\delta\le1\) is the tame different allowance,
and step \(0\) contributes \(\delta\). Summing over at most
four intervals, each of length \(2n_0+1\), contributes at most
\((8n_0+4)\delta\) per side.

The negative-far side can
rest with orders \(\max(0,-u-\eta)\) at level zero and
\(-u\) thereafter. The other side, whose jumps are
\(\ge-\eta\), can move from its preceding index:
at level zero its Frobenius difference has order at least
\(-u-\eta\). The improved resting depth \(\eta-u'\)
makes the orders add to at least \(-u-u'\) there, and
the unmodified higher orders give this same bound there.
The third lift supplies the complementary dual order
\(u+u'+1\). The first and last moves use the same
order test on differences.

Write \(s_0=(8n_0+4)\delta\). The two moving points lie over
\(p^{k_0+s_0}\) times their respective parameters, and the third
lies over \(p^{k_0}\). The coboundary calculation of
Section~\ref{sec:tame-cup-frobenius} therefore uses exponent
\[
       2(k_0+s_0)+k_0
       \le 3k_0+150(\eta+W_*+1).
\]
Restriction to \(H\) is injective on these \(p\)-power
torsion cohomology classes by corestriction and
\((p,[G_{\mathbf Q_p}:H])=1\). Thus the bound descends to the original
local group.

\begin{proposition}[The tame cup-product exponent]\label{prop:tame-cup-exponent}
Under the tame chart and annihilator hypotheses above, let
\(z_1,z_2\) be the crystalline cocycles of an allowed cup test
defining \(\Delta_v(L)\), with pairing \(\psi\) and depth \(m\).
For each \(\mathbf Z_p\)-linear functional \(\lambda:O\to\mathbf Z_p\),
let \(\psi_m\) be the reduction of \((\lambda\otimes1)\circ\psi\)
modulo \(p^m\). Then
\[
 p^{\,3k_0+150(\eta+W_*+1)}
       [(\psi_m)_*(\bar z_1\cup\bar z_2)]=0
            \quad\text{in }H^2(E_v,\mu_{p^m}).
\]
\end{proposition}

\section{Depth operators and crystalline lifts}
\label{sec:crystalline-lifting-appendix}

\sectionopening{In this appendix, we extend the divided operators from
Appendix~\ref{sec:tame-cup-appendix} to the higher Frobenius levels.
We use the projection ideals and the period basis to construct lifts
with prescribed filtration orders. The construction gives uniform
cup exponents for the colength estimates in
Appendix~\ref{sec:crystalline-colength-appendix}.}

\subsection{Depth operators on the integral chart}
\label{sec:local-offlevel-depth-operators}

\sectionopening{In this subsection, we extend the divided operators of
Section~\ref{sec:local-tame-depth} to \(E_a=\varphi^a(E)\),
including at \(p=2\). Each operator raises the order of the
Galois difference at \(E_a\) by one and preserves the earlier
orders. Its factor of \(p\) enters the annihilator bounds of
Section~\ref{sec:v2-crystalline-lift-ideals}.}

Keep the integral localized basis of
Section~\ref{sec:local-standard-orders}. For the side of any pairing
write \(x\) for a chart point over a constant. Say that it has
depth \(d(a,u)\) if its Galois differences have those orders.
By the invariant calculation in Section~\ref{sec:local-tame-depth},
this is equivalent to each corresponding form value being congruent
to a constant modulo the indicated filtration. A previous
positive order forces that constant to vanish whenever the new
depth is positive. Otherwise the new order bound from depth
\(d\) is \(\min(0,d)\).

Let \(D_E=0\) at ramification index \(e=1\), and
\(D_E=1+v_p(e)\) otherwise. A depth step from \(n\) to \(n+1\)
at level \(a\) requires
\[
               C(a,n)=v_p(n)+D_E+3a,\qquad v_p(0)=0 .
\]
Here is a construction including the case \(p=2\).
For \(n\ne0\) choose \(g z=[\underline\epsilon]^{p^a}z\)
with \(g\) in the local chart group. Write \(gE=E\omega\);
then \(gE_a=E_a\varphi^a(\omega)\). Put
\(\Delta_z=z\tau\). The chart action gives
\(\Delta_z\mid\omega-1\), and \(\Delta_z\mid\varphi^a(\Delta_z)\).
Thus \(X=(\varphi^a(\omega)^n-1)/\Delta_z\) is integral,
also for negative \(n\).

Let \(F\) be the Eisenstein minimal polynomial of \(\theta(z)\)
over the unramified coefficient field. Weierstrass division
in \(S\) identifies the kernel of specialization at
\(\theta(z)\) with \(ES\). Thus \(F(z)=E G\) for \(G\in S\).
The reductions of \(F(z)\) and \(E\) both have order \(e\)
in \(z\), so \(G\in S^\times\). The subgroup \(H\) fixes
\(\theta(G)\). Taylor expansion of \(F(gz)\) at \(z\),
followed by division by \(E\) and Fontaine evaluation,
therefore gives
\[
 \theta(\omega-1)\theta(G)
           = F'(\theta z)\,\theta((gz-z)/E).
\]
The derivative has valuation at most \(D_E\). If \(e>1\),
the nonzero derivative terms have distinct valuations
modulo \(\mathbf Z\), and the term of degree \(e-1\) has
valuation \(v_p(e)+(e-1)/e\); for \(e=1\) the derivative is a
unit.

The geometric sum for \([\underline\epsilon]^{p^a}-1\)
shows that \(\theta((gz-z)/(E\Delta_z))\) has valuation \(a\).
Hence
\[
 v_p(\theta(\omega-1))\le D_E+a+v_p(\theta\Delta_z).
\]
Moreover \(v_p(\theta(\omega-1))\ge v_p(\theta\Delta_z)>
1/(p-1)\), since \(\theta(\tau)=\zeta_p-1\) and
\(\theta(z)\) has positive valuation. If \(v_p(y)>1/(p-1)\),
the linear term \(py\) has uniquely smallest valuation in
\((1+y)^p-1\). Iterating and using the geometric sum for a
prime-to-\(p\) exponent gives
\(v_p((1+y)^n-1)=v_p(y)+v_p(n)\) for positive \(n\).
For \(n=-m<0\), use
\((1+y)^{-m}-1=-((1+y)^m-1)/(1+y)^m\); the denominator is a unit.
At \(p=2\) this uses \(v_2(\theta\Delta_z)=1+1/e>1\).
Set \(d_\Delta=1/e+1/(p-1)\le2\). The compatible roots
of \(\pi_v\) and of unity give
\(v_p(\theta\varphi^{-a}(\Delta_z))=p^{-a}d_\Delta\).
Since \(\varphi^{-a}(X)\varphi^{-a}(\Delta_z)=\omega^n-1\),
\[
 v_p(\theta\varphi^{-a}(X))
 \le v_p(n)+D_E+a+(1-p^{-a})d_\Delta
 \le v_p(n)+D_E+3a=C(a,n).
\]
Thus \(\theta\varphi^{-a}(X)\) divides \(p^{C(a,n)}\). Lift the quotient to \(\upsilon\in A\) by the
surjectivity of \(\theta\varphi^{-a}\), so that
\(\upsilon X\equiv p^{C(a,n)}\pmod {E_a}\).

At level \(a\) the selected \(g\) fixes \(K'(\pi_a)\), since
\(\theta\varphi^{-a}([\underline\epsilon]^{p^a})=1\).
Write \(v_{a,\lambda}(x)=c+y\), with \(c\in K'\) and
\(y\in\mathrm{Fil}^n\cap\mathcal K_a\).
The element \(\varphi^{-a}(E_a)=E\) has filtration order one.
The residue of \(y/E^n\in\mathcal K_a\cap\mathrm{Fil}^0\)
lies in \(K'(\pi_a)\) by
Section~\ref{sec:period-basis-order-retraction}. Hence
\((g-1)(y/E^n)\in\mathrm{Fil}^1\). Multiplying by \(g(E^n)\)
gives
\[
 (g-1)y\equiv
    \bigl(\varphi^{-a}(g(E_a)/E_a)^n-1\bigr)y
                             \pmod{\operatorname{Fil}^{n+1}}.
\]
Division by \(\varphi^{-a}(\Delta_z)\) has order zero.
Thus the divided difference has value
\(\varphi^{-a}(X)y\) modulo the next grade, for either
sign of \(n\).
Therefore the operator
\[
        p^{C(a,n)}x-R\!\left(\upsilon(gx-x)/\Delta_z\right)
\]
advances the depth at that step. Indeed, let \(y_1\) be the
unretracted expression \(p^{C(a,n)}x-\upsilon(gx-x)/\Delta_z\).
Since \(R\) fixes \(x\) in the localized chart module, the
displayed operator is \(R(y_1)\). For \(n\ne0\) set
\(c_1=p^{C(a,n)}c\in K'\). Section~\ref{sec:period-basis-order-retraction}
gives
\[
 \operatorname{ord}_t\bigl(v_{a,\lambda}(R y_1)-c_1\bigr)
 \ge\operatorname{ord}_t\bigl(v_{a,\lambda}(y_1)-c_1\bigr)\ge n+1 .
\]
As \(c_1\) is fixed, all Galois differences have order at least
\(n+1\) on this line. On every other line, the correction
\(R(\upsilon(gx-x)/\Delta_z)\) retains the prescribed orders
of the differences. Its projection to the parameter module
is zero by naturality of \(R\).

For \(n=0\), choose \(g_jz=[\underline\epsilon]^jz\) for
\(0\le j<p^{D_E+3a}\). In the reduction at \(E_a\), the
action on \(z\) is multiplication by the \(j\)-th power
of a primitive \(p^a\)-th root. On the \(K'\)-basis \((\pi_a^i)_{0\le i<p^a}\),
the sum multiplies \(\pi_a^i\) by
\[
 \sum_{j=0}^{p^{D_E+3a}-1}\zeta_{p^a}^{ij}
 =\begin{cases}p^{D_E+3a},&i=0,\\0,&0<i<p^a.\end{cases}
\]
Thus every integral value at this level maps to one with
residue in \(K'\).
Thus use the operator
\[
 p^{D_E+3a}x+\sum_j R(g_jx-x).
\]
This is \(R(\sum_jg_jx)\). For each form, let \(c_1\in K'\)
be the residue of its value on \(\sum_jg_jx\), obtained by the
displayed sum. The same retraction inequality gives
\(v_{a,\lambda}(R(\sum_jg_jx))-c_1\in\mathrm{Fil}^1\);
the preceding divided-action argument preserves the earlier
depths. At every step the actual quotient parameter satisfies
\(\pi(R(\sum_jg_jx))=p^{D_E+3a}\pi(x)\), by the equivariance
of \(\pi\), the invariance of \(\pi(x)\), and the naturality of
the retraction.

For each \((a,n)\), fix the Kummer elements and, for \(n\ne0\),
the scalar lift \(\upsilon\), independently of the vector and the
equivariant form. Both operators are \(\mathbf Z_p\)-linear.

For finitely many required depth increases take the union of
their steps \((a,n)\) over the jump lines and perform them in
increasing order of \(n\). Each operation handles every line
at the given level having the indicated depth. It preserves
the previous depth bounds on all lines, because its correction
lies in the kernel with those order bounds. Thus the total
contribution is the sum over distinct steps, independent of the rank.

\subsection{Ideals controlling the crystalline lifts}
\label{sec:v2-crystalline-lift-ideals}

\sectionopening{In this subsection, we bound the annihilator of the cokernel of projection to the trivial
parameter module in Section~\ref{sec:local-standard-orders}. The
divided operators of Section~\ref{sec:local-offlevel-depth-operators}
give a power of \(p\) in the sparse case and an \(E\)-power under the
unramified Hodge bounds.}

We give the calculation of the two types of annihilator used
at a cut. Write \(p=\ell\), \(\mathfrak S=W(\mathbf F_{p^f})
[[z]]\), \(E_a=\varphi^a E\),
\(\tau=[\underline\epsilon^{1/p}]-1\), and \(D_E=0\) if \(e=1\)
and \(\operatorname{ord}_p(e)+1\) otherwise. The coefficient ring
of the chart is a subring of \(A_{\inf}\). Keep the extension
\(0\to Y\to X\xrightarrow{\pi}C\to0\) of one fixed side, in
particular any of the two universal sides or the Tate-dual side.
Use the crystalline \(\mathfrak S\)-module obtained from its
periods, localized by all \(E_a\).
The \(A_{\inf}\)-module of order \(r\) at \(j\) is
\(e_j\varphi^r M_X\). Its chart vectors are its intersection
with \(N_{X,\rm loc}\). On a jump line \(u\) at \(j^{p^{-a}}\),
the two modules have the same order tests at \(E_a\),
namely \(\ge0\) for \(a<r\) and \(\ge-u\) otherwise.

For a nonnegative integer \(R\) let \(J_r(j;R)\subset A_{\inf}\) be the ideal
of scalars lifting constants at order \(r\), plus \((R)\).
Concretely, a member \(s\) means that for some \(t\in A_{\inf}\)
and every \(c\in C\), the constant
\((s-Rt)c_j\) is \(\pi(x)\) for some order-\(r\) vector \(x\)
in component \(j\) of the \(A_{\inf}\)-module. The
following properties of the period basis are used here.
The basis spans the order-zero module over \(A_{\inf}\), and
each way between that module and \(A_{\inf}\otimes X\) is
bounded by a power of \(\tau\).

Section~\ref{sec:period-basis-order-retraction} gives
\(R_C\pi=\pi R_X\). Applying this to \(\pi(x)=(s-Rt)c_j\)
with \(s\in\mathfrak S\) gives
\[
 \pi(R_X x)=(s-RF(t))c_j,\qquad F(t)\in\mathfrak S .
\]
The same \(F(t)\) works for every \(c\), and each \(R_X x\)
retains its prescribed orders. Frobenius transports the
standard-order module separately, as in
Section~\ref{sec:local-standard-orders}.

For such a localized chart vector \(y\), the divided difference
\((gy-y)/(z\tau)\) lies in the localized \(A_{\inf}\)-module by
Section~\ref{sec:period-basis-integral-operators}. The divisor
has order zero at every \(E_a\); equivariance therefore preserves
the prescribed lower bounds after division. At order \(1\) we may
also divide by \(E\). At \(a=0\) the residues of the integral
form values lie in \(K'\) by Section~\ref{sec:period-basis-order-retraction}.
The chart subgroup fixes \(K'\), so each value of \(gy-y\) at this
level is in \(\mathrm{Fil}^1\). At \(a>0\) the factor \(E\) has order zero.
These properties apply to each of the three extensions.
They are the properties of the basis used here.
Suppose \(F\in\mathfrak S\cap J_r(j;R)\), and
\[
 \alpha(gF-F)=D(s+\beta F)
\]
for \(D=z\tau\) at order \(0\), or \(D=z\tau E\) at order
\(1\).

Then \(s\in J_r(j;R)\).
Indeed lift \((F-Rt)c_j\) over \(\mathfrak S\) and apply
\(\alpha(g-1)/D\). As \(g\) fixes \(c_j\), the new lift has
constant \((s+\beta F-R\alpha(g-1)t/D)c_j\). The difference
of \(\mathfrak S\)-elements is divisible by \(D\) for the
corresponding chart elements \(g\); subtract the known
contribution of \(\beta F\). This yields the assertion.

Choose a chart element \(g\) with
\(g z=[\underline\epsilon]z\).
The cyclotomic factorization for \(n>0\) gives
\[
 \alpha\bigl([\underline\epsilon]^n-1\bigr)
 =\tau E\bigl(p^{\operatorname{ord}_p(n)}+\beta z\bigr).
 \tag{LI1}\label{eq:local-cyclotomic-LI1}
\]
Indeed \( [\underline\epsilon]^n-1\) is a unit times
\(\tau \prod_{a=0}^{\operatorname{ord}_p(n)} E_a\).
For the prime-to-\(p\) part of \(n\) the geometric sum is a
unit. For its \(p\)-part the consecutive cyclotomic factors
give the displayed generators. Each \(E_a\equiv p\bmod z\),
which proves \eqref{eq:local-cyclotomic-LI1}. Applying the difference
operator just established to \(F=p^c z^n\) gives the two
implications
\begin{align*}
 p^c z^n\in J_1(j;R)
  &\ \Longrightarrow\
 p^{c+\operatorname{ord}_p(n)}z^{n-1}\in J_1(j;R),\\
 p^c z^n\in J_0(j;R)
  &\ \Longrightarrow\
 p^{c+\operatorname{ord}_p(n)+1}z^{n-1}\in J_0(j;R).
\end{align*}
The additional factor \(p\) in the second line is
\(E\bmod z\). Put \(d_{n,m}=\operatorname{ord}_p(n!)-\operatorname{ord}_p(m!)\)
for \(0\le m\le n\). Iterating from \(n\) down to \(m\) increases
the exponent of \(p\) by at most \(d_{n,m}\) at level one and
\(n-m+d_{n,m}\) at level zero.

There is a second order-one operation. For \(n\ne0\) use
\(gE=\omega E\), \(z\tau X=\omega^n-1\),
\(\upsilon X\equiv p^{\operatorname{ord}_p(n)+D_E}\pmod E\).
The chart supplies this by choosing \(gz=[\underline\epsilon]z\).
To see the valuation, write \(F_0(z)=E G_0\) with \(F_0\) the
minimal polynomial of the chosen uniformizer over the unramified
field. As in Section~\ref{sec:local-offlevel-depth-operators},
\(G_0\in S^\times\), so \(g\) fixes \(\theta(G_0)\).
Write \(gz-z=Ew\). Taylor expansion and reduction by
Fontaine's map \(\theta\) give
\[
 \theta(\omega-1)\theta(G_0)
      = F_0'(\theta z)\theta(w),\qquad
 \theta(w)=\theta(z\tau)\cdot\text{unit}.
\]
The different bound is \(v_p(F_0'(\theta z))\le D_E\).

For \(e>1\) the nonzero derivative terms have distinct
valuations modulo \(\mathbf Z\); the leading term has valuation
\(v_p(e)+(e-1)/e\). For \(e=1\) the derivative is a unit.
The derivative calculation of
Section~\ref{sec:local-offlevel-depth-operators} applies
also at \(p=2\): \(v_p(\theta(z\tau))>1/(p-1)\)
and \(\omega-1\) is divisible by \(z\tau\). Hence
\(v_p(\theta X)\le D_E+\operatorname{ord}_p(n)\).
Lift a quotient \(p^{D_E+\operatorname{ord}_p(n)}/\theta X\)
by the surjectivity of \(\theta\). Inserting \(\upsilon\) in
the difference operator at order \(1\) trades \(E^n\) for
\(zE^{n-1}\) at contribution \(D_E+\operatorname{ord}_p(n)\).
In detail, if \(F=p^c z^a E^n\), then
\(g z^a/z^a=1+\tau E b\) for some \(b\in A_{\inf}\).
It follows that
\[
 \frac{z\upsilon(gF-F)}{z\tau E}
 =p^{c+D_E+\operatorname{ord}_p(n)}z^{a+1}E^{n-1}
   +\beta F .
\]
This is the asserted trade on \(J_1(j;R)\).

Frobenius carries the order-zero ideal at \(j\) to the
order-one ideal at \(\varphi j\). Thus
\(p^c z^{pa}\in J_1(\varphi j;R)\) is equivalent to
\(p^c z^a\in J_0(j;R)\).
No integer between \(p\lfloor n/p\rfloor+1\) and \(n\)
is divisible by \(p\). Thus lowering to that multiple of
\(p\) is free, and subsequent inverse Frobenius gives
\(p^c z^{\lfloor n/p\rfloor}\) in the preceding ideal.

Put \(I=\bigcap_j J_0(j;p^{\kappa+1})\), and let \(b_X\) bound the
absolute jumps of the extension \(X\). For each \(c\in C\) choose
\(x_c\in X\) with \(\pi(x_c)=c\). By
\eqref{eq:period-basis-lattice-inclusions}, the projection to component
\(j\) of \(\tau^{b_X}(1\otimes x_c)\) has standard orders and lies over
\(\tau^{b_X}c_j\). Thus \((\tau^{b_X},p^{\kappa+1})\subseteq I\).
Write bars for reduction in the valuation ring \(A_{\inf}/p\).
The reduction \(\bar z\) has positive tilt valuation since \(z\)
comes from compatible roots of a uniformizer. Choose \(m_0\ge1\) with
\(m_0v_\flat(\bar z)\ge b_Xv_\flat(\bar\tau)\). Then
\(z^{m_0}=\tau^{b_X}u+pv\) with \(u,v\in A_{\inf}\), so
\[
 z^{m_0(\kappa+1)}\in(\tau^{b_X},p^{\kappa+1})\subseteq I.
\]
Let \(a\) be the least nonnegative integer with \(z^a\in I\). If
\(\omega_0\) bounds all jumps above, multiplying the lifts by
\(E^{\omega_0}\) puts them at order \(1\).
The relation \(z^e=uE+vp\) with \(u,v\in\mathfrak S\) then
puts \(z^{a+e(\omega_0+\kappa)}\) in every order-one ideal
modulo \(p^{\kappa+1}\). Indeed, every term of its binomial
expansion contains \(E^{\omega_0}\) or \(p^{\kappa+1}\).
Coming down and using minimality yields
\[
 (p-1)a\le e(\omega_0+\kappa).
 \tag{LI2}\label{eq:display-li2}
\]

For an unramified chart suppose \(p\ge5\),
\(E=z+p\), and \(\omega_0\le(p-3)(s+t)\).
Set \(\kappa=s+t\). Then
\[
 (p-1)a\le(p-2)\kappa,\qquad
 a+\operatorname{ord}_p(a!)\le\kappa ,
\]
by \((p-1)\operatorname{ord}_p(a!)\le a\).
The second monomial operation puts \(p^{\kappa-m}z^m\)
in \(J_0(j;p^{\kappa+1})\) for \(0\le m\le\kappa\):
when \(m<a\) use the accumulated contribution formula, and when
\(m\ge a\) use ideal closure. In particular the ideal contains
\(p^\kappa\). Modulo \(J_0(j;0)\) this means
\(p^\kappa=p^{\kappa+1}h\). Since \(1-ph\) is a unit,
\(p^\kappa\in J_0(j;0)\), so
\(J_0(j;p^{\kappa+1})=J_0(j;0)\).
Expand \(p^s E^t=p^s(z+p)^t\). Each term is one of those
monomials times its integer binomial coefficient. Thus \(p^s
E^t\) kills the constant cokernel.

For a cut followed by \(J\) indices of jump bound \(\omega_1\),
assume \(8e\le p^{J+1}\).
Use \eqref{eq:display-li2} with the global jump bound \(\omega_0\).
At each of the \(J\) next indices multiply the lifts by
\(E^{\omega_1}\), trade its factors for \(z\) successively,
and come down by Frobenius. The exponent of \(z\) changes
from \(n\) to \(\lfloor(n+\omega_1)/p\rfloor\), at contribution
\(D_E\omega_1+\operatorname{ord}_p(\omega_1!)\).
After \(J\) steps the monomial \(p^c z^n\) in the ideal at
the cut satisfies
\[
 c\le J\bigl(D_E\omega_1+\operatorname{ord}_p(\omega_1!)\bigr),
 \qquad n\le a/p^J+\omega_1/(p-1).
\]
Since \(p\ge2\), \eqref{eq:display-li2} gives
\(a/p^J\le 2e\omega_0/p^{J+1}+\kappa/4\).

Removing the remaining \(z^n\) requires
\(n+\operatorname{ord}_p(n!)\le2n\). Therefore \(p^\kappa\)
lies in the exact ideal as soon as
\[
 2JD_E\omega_1+(2J+4)\frac{\omega_1}{p-1}
                +\frac{8e\omega_0}{p^{J+1}}\le\kappa .
 \tag{LI3}\label{eq:display-li3}
\]
For the stated cut parameters the global bound is \(2b_0\)
and the bound for a thin next component is \(G_1\) in the cut-size
conditions. They impose
\(D_EG_1\le X_0\), \(G_1/(p-1)\le X_0\), and
\(2eb_0/p^{J+1}\le D_0\).
The left side of \eqref{eq:display-li3} is at most
\((4J+4)X_0+8D_0\), below
\(\kappa=12((J+1)X_0+D_0)+1\).

At a shifted cut the unramified argument applies with
\(s=\kappa\), \(t=s_j\), since the global jump bound is
at most \((p-3)(\kappa+s_j)\). This proves the two
annihilator assertions on all three sides. It also gives
the annihilator with no \(p\)-factor \(E^A\) in the separated-interval
regime, using the jump bound \((p-3)A\).

The basis used for these divisibilities is built in
Sections~\ref{sec:local-integral-period-frame}
and~\ref{sec:local-standard-orders}.
For the Breuil--Kisin module of a crystalline representation see
Kisin \cite{KisinCrystalline}. Restrict to the chosen finite crystallizing field \(K'\).
Its residue field is perfect. In every residue characteristic,
including two, the underlying \(\mathbf Z_p\)-lattice is therefore
the \'etale realization of a prismatic \(F\)-crystal on
\(\operatorname{Spf}\mathcal O_{K'}\). Evaluation at
the Breuil--Kisin prism gives a finite free \(\mathfrak S\)-module
\(\mathfrak M\) with
\((\varphi^*\mathfrak M)[1/E]\simeq\mathfrak M[1/E]\)
\cite[Example~4.3, Theorem~5.6 and \S7]{BhattScholzeCrystalline}.
The \(A_{\inf}\)-module formalism is developed in \cite[\S4]{BMSIntegral}.
The order bounds used here are the coordinate divisibilities proved above.

\subsection{The convergence radius of the period basis}
\label{sec:v2-crystalline-frame-radius}

\sectionopening{In this subsection, we prove a generation bound for positive
Frobenius translates of the basis in
Section~\ref{sec:local-integral-period-frame}. The stronger de
Rham orders at \(E=0\) supply the intermediate lifts in
Section~\ref{sec:v2-crystalline-stops}.}

Use the chart and period comparison of
Sections~\ref{sec:period-chart-coordinates}
and~\ref{sec:period-period-contraction}. Write
\(\Lambda=W(\mathbf F_{p^f})\), \(S=\Lambda[[z]]\),
\(A=A_{\max}\), \(B^+=A[1/p]\), and \(S_B\subset B^+\)
for the \(p\)-adic closure of \(S[E/p]\) with \(p\) inverted.
The extended first coordinate \(\mathcal R:B^+\to S_B\)
is the identity on \(S_B\) and is \(S_B\)-linear.
It restricts to \(\operatorname{coord}_0:A_{\inf}\to S\)
on \(A_{\inf}\). It is compatible with approximation by finite
chart coordinates.

Here are two scalar consequences. If \(\nu\in S\) and
\(\xi-p b_0\in\nu A_{\inf}\) for some \(b_0\in A_{\inf}\),
then for \(r\in A\) and \(M\ge0\) there are \(s\in S\),
\(y\in S_B\) with
\begin{equation}
 p^M\mathcal R(r)=s+\nu^M y.
 \label{eq:v2-radius-approx-coordinate}
\end{equation}
To see this, express \(r\) as a \(p\)-convergent sum of
polynomials in \(\xi/p\) with integral coefficients and
expand in \(\xi/p-b_0\). After multiplication by \(p^M\)
the summands of degree \(<M\) have coefficients in
\(A_{\inf}\), and the remaining terms are divisible by
\((\xi-pb_0)^M\) in \(A\). Both sums converge using the
original \(p\)-divisibility of the approximating polynomials.
Apply \(\mathcal R\). This applies to \(\nu=E\) with
\(b_0=0\). It applies to \(\nu=z\) because
\(E=p+z^e u\) and \(E\) is associated to \(\xi\).
It follows, using \(\nu=z\), that every element of
\(S_B\) is constant in \(\Lambda[1/p]\) modulo \(zS_B\).

For \(g\) fixing \(\Lambda\) and \(\theta(z)\), one has
\begin{equation}
 z\tau\mid gy-y\quad\text{in }B^+,\qquad y\in S_B .
 \label{eq:v2-radius-galois-difference}
\end{equation}
This is the divided action \eqref{eq:period-basis-divided-action}. In that
proof \(\varphi^m(S_B)\subset S_B\) and
\(\theta(S_B)=K'\), the chart field fixed by \(g\), give
\(\theta\varphi^m(gy-y)=0\) for \(m\ge1\).
The cyclotomic kernel criterion applied after division
by \(z\) then gives divisibility by \(\tau\).
The cancellation \eqref{eq:period-basis-integral-cancellation} gives the contraction
used below: if \(z^r\tau\mid E^m x\) in \(B^+\)
for \(m,r\ge0\) and \(x\in A_{\inf}\), then
\(z^r\tau\mid x\) in \(A_{\inf}\).

Suppose \(Z\) has entries in \(S_B\),
\(Z'\in M_d(B^+)\) satisfies \(Z' Z=E^h I\), and
\(tZ=ZG\) for \(G\in M_d(A_{\inf})\), where \(t\) fixes \(K'=\theta(S_B)\) and
\(t z=[\underline\epsilon]z\).
Apply \(\mathcal R\) entrywise to \(Z'\), which preserves
\(Z'Z=E^hI\). The constant term of \(p^{-h}\mathcal R(Z')\)
modulo \(z\) gives a matrix \(B_0\) over
\(\Lambda[1/p]\) with
\[
 Y=B_0 Z=I+zW,\qquad W\in M_d(S_B).
\]
Indeed \(p^{-h}E^h\equiv1\bmod z\), and multiplication
by \(Z\) preserves the discarded ideal. Moreover
\(E^h(G-I)=Z'(tZ-Z)\), hence \(G-I\) is divisible by
\(z\tau\) over \(A_{\inf}\), by
\eqref{eq:v2-radius-galois-difference} and contraction.
The relation \(tY=YG\) holds since \(t B_0=B_0\).

For clarity the successive approximation proving the
radius starts with the period coefficients \(Y_i\). Suppose
\[
 A_n=q_n Y_i-z^{n+1}W_n\in A_{\inf}^d,\qquad
 W_n\in S_B^d,\quad q_n\in\mathbf N .
\]
The initial values satisfy \(q_0=1,\ W_0=W_i,\ A_0=I_i\).
The period term cancels from \(A_nG-tA_n\), leaving
\[
 z^{n+1}\bigl(([\underline\epsilon]^{n+1}-1)W_n
 +[\underline\epsilon]^{n+1}(tW_n-W_n)-W_n(G-I)\bigr).
\]
The last two terms in parentheses are divisible by \(z\tau\).
For \(v_n=v_p(n+1)\), the cyclotomic factorization
\eqref{eq:local-cyclotomic-LI1} and \(E=p\bmod z\) give a multiplier
\(\alpha\in A_{\inf}\) with
\[
 \alpha([\underline\epsilon]^{n+1}-1)
           =\tau(p^{v_n+1}+z u),\qquad u\in A_{\inf}.
\]
Contraction gives
\[
 \frac{\alpha(A_nG-tA_n)}{z^{n+1}\tau}\in A_{\inf}^{d}.
\] In \(B^+\) it equals
\(p^{v_n+1}W_n+zV_n\). Applying \(\mathcal R\) produces
\(s_n\in S^d\) and \(W_{n+1}\in S_B^d\) such that
\[
 p^{v_n+1}W_n=s_n+zW_{n+1}.
\]
Consequently
\(A_{n+1}=p^{v_n+1}A_n+z^{n+1}s_n\) and
\(q_{n+1}=p^{v_n+1}q_n\) obey the same recurrence.

Take \(N=p^l\ge3e\) and write \(E=p+z^e u\) with
\(u\in S^\times\). In \(S[E/p]\subset A_{\max}\) we have
\[
 q=\frac{z^e}{p}=u^{-1}(E/p-1),\qquad
 \frac{z^N}{p^2}=p z^{N-3e}q^3\in pS[E/p].
\]
Consequently evaluation at \(X=z^N/p^2\) defines
\(\mathrm{ev}:S[[X]]\to\widehat{S[E/p]}\subset A_{\max}\)
by \(p\)-adic convergence. Put \(a_n=n-v_p(n!)+2\). Applying \(\varphi^l\)
to the recurrence for the period coefficients gives
\[
 p^{a_n}\varphi^l W_n
   =p^{a_{n+1}-2}\varphi^l s_n
      + X\,p^{a_{n+1}}\varphi^l W_{n+1}.
\]
Here \(a_{n+1}-2\ge0\) and
\(a_{n+1}+v_n+1=a_n+2\), by the factorial identity.
Iterating, the formal series with coefficients
\(p^{a_{n+1}-2}\varphi^l s_n\) evaluates to
\(p^2\varphi^l W_0\): the difference is divisible by
every power of \(X\) in \(B^+\), with \(z\mid X\).

To see that \(B^+\) is \(z\)-adically separated, write
\(\xi=u_0E\) with \(u_0\in A_{\inf}^\times\) and set
\(X_0=\xi/p\). In \(B^+\) the element \(z^e\) is a unit
multiple of \(X_0-u_0\), since \(E=p+z^e u\).
If a nonzero element were divisible by every power
of \(z\), rescale by a power of \(p\) to obtain an
element of \(A_{\max}\setminus pA_{\max}\) with
the same divisibility. Each power of \(X_0-u_0\)
has monic reduction in \((A_{\inf}/(p,\xi))[X_0]\).
By the \(p\)-saturation proved in
Section~\ref{sec:period-period-contraction}, division
by that power takes place in \(A_{\max}\). Reduction
would make a nonzero polynomial divisible by monic
polynomials of arbitrarily high degree. This proves
separatedness.

Collecting all covectors gives a matrix \(F\) over \(S[[X]]\)
and
\[
 \varphi^l(B_0)\varphi^l(Z)=\mathrm{ev}(I+XF).
\]
Also \(\varphi^l(E)=p\,\mathrm{ev}(\varepsilon)\) with
\(\varepsilon=1+pX\varphi^l((E-p)/z)\).
The series \(I+XF\) and \(\varepsilon\) are invertible over
\(S[[X]]\), with constant terms \(I\) and \(1\).
Thus for any \(b\ge0\),
\[
 \varphi^l(Z)=\varphi^l(E)^b\,C\,\mathrm{ev}(V),\qquad
 C=(p^b\varphi^l(B_0))^{-1},\qquad
 V=\varepsilon^{-b}(I+XF).
\]
The matrix \(C\) is fixed by every \(g\) fixing \(\Lambda\).
Its inverse exists because \(\varphi^l(B_0)\varphi^l(Z)\)
is invertible over \(B^+\).

If \(e A_0\le N\delta\), approximate each formal series
\(H\in S[[X]]\) by its truncation of degree \(<\delta\).
After multiplying by \(p^{2\delta}\), the truncated part evaluates
into \(S\). Write the tail as
\[
 z^{N\delta}\mathrm{ev}(H_1)=p^{A_0}r,\qquad
 r=z^{N\delta-eA_0}q^{A_0}\mathrm{ev}(H_1)
      \in\widehat{S[E/p]}\subset A_{\max}.
\]
Since \(r\in S_B\), the retraction fixes \(r\).
Applying \eqref{eq:v2-radius-approx-coordinate} with
\(\nu=E\) to \(r\) gives
\[
  p^{2\delta}\mathrm{ev}(H)\equiv s\pmod{E^{A_0} B^+},
  \qquad s\in S .
\]
Apply this entrywise to \(V^{-1}\) and \(V\), obtaining
matrices \(M,M'\in M_d(S)\) congruent modulo \(E^{A_0}B^+\) to
\(p^{2\delta}\operatorname{ev}(V)^{-1}\) and
\(p^{2\delta}\operatorname{ev}(V)\), respectively. In that quotient,
\[
 \mathrm{ev}(V)M=p^{2\delta}I,\qquad
 \mathrm{ev}(V)(p^{4\delta}I-MM')=0.
\]
The columns of \(M\) and \(p^{4\delta}I-MM'\) have images
\(p^{2\delta}e_i\) and \(0\), respectively, under
\(\operatorname{ev}(V)\) in this quotient, where \(e_i\) is the
corresponding coordinate vector. For every \(y\in S^d\),
\[
 p^{4\delta}y=(p^{4\delta}I-MM')y+M(M'y),
\]
so these columns span a module containing \(p^{4\delta}S^d\).

For the period basis of a lattice, take \(b\) to be the
nonnegative uniform jump bound used in choosing the
invariant period matrix \(P\).
The basis vectors \(n_\nu=\tau^{-b}Q_\nu\) satisfy the
formula for every equivariant de Rham form \(\lambda\)
and column \(y\) of basis coordinates:
\[
 \lambda\!\left(\sum_\nu y_\nu\varphi^l n_\nu\right)
 =\bigl(\lambda_{\mathrm{lat}}\varphi^l P\bigr)
       \,\frac{\varphi^l Z}{\varphi^l(E)^b}\,y .
\]
This follows from \(UZ=E^{2b}Q\) and
\(U=(E\tau)^b P\), in the given integral basis.
The covector \(\lambda_{\mathrm{lat}}\varphi^l P\) is fixed
by the chart subgroup and has entries in
\(\operatorname{Fil}^0 B_{\mathrm{dR}}=B_{\mathrm{dR}}^+\). Using the last factorization, if
\(\mathrm{ev}(V)y\) is an integer vector modulo \(E^{A_0}\),
the value of the form is congruent to an element of \(K'\)
modulo \(\mathrm{Fil}^{A_0}=t^{A_0}B_{\mathrm{dR}}^+\).
The span statement therefore gives the precise
\(p^{4\delta}\) radius property at level \(l\) used in
the long-gap coefficient extraction. Every operation
is on the basis of the given extension and is compatible
with projection to the given index.

\subsection{Crystalline lifts and termination of the construction}
\label{sec:v2-crystalline-stops}

\sectionopening{In this subsection, we apply the annihilator estimates of
Section~\ref{sec:v2-crystalline-lift-ideals} to construct lifts of
constants at selected coefficient summands. Between successive
summands we transport the lifts by Frobenius. The radius estimate from
Section~\ref{sec:v2-crystalline-frame-radius} supplies the additional
depth needed for the longer intervals.}

Use the marked period basis and its depth operators on each
of the three sides of the pairing. At an index \(j\) let
\(\beta_j\) be the far start, let \(\eta\ge1\) be the low radius,
let \(V\) be the width of the separated intervals, and fix
\(W_0\ge V+4\eta\), \(J\ge1\), \(n_0\), \(b_0\), \(G_1\),
\(X_0\) and \(D_0\). The numerical requirements, verified
for the two schemes below, are
\[
\begin{gathered}
 \beta_j+s_j+W_0\le 2b_0,\quad
 s_j+W_0\le pn_0,\quad
 G_1\le(p-1)n_0,\quad 2eb_0\le p^{J+1}D_0,\\
 n_0+\lfloor\log_p(2b_0)\rfloor
 +(J+1+D_E)W_0+D_EG_1\le X_0,\\
 \kappa=12((J+1)X_0+D_0)+1 .
\end{gathered}
\]
At a cut we use one of the two estimates of
Section~\ref{sec:v2-crystalline-lift-ideals}. Either its shift \(s_j=0\) and the next \(J\)
indices have global upper jump bound \(G_1\), with
\(8e\le p^{J+1}\), or the chart is unramified, \(p\ge5\)
and \(s_j<\beta_j\) with all jumps bounded above by
\((p-3)(\kappa+s_j)\).
In either case \(p^\kappa E^{s_j}\) kills all three
standard projection cokernels. The third-side jump set
has upper bound \(\beta_j+W_0\), because the two separated intervals are opposite and the lower-radius contributions
are bounded by \(2\eta\).

At a cut \(j\) let \(l\le2J+1\) be the distance to the
preceding cut and \(s_j\) its shift. The annihilator
\(p^\kappa E^{s_j}\) gives a point over \(p^\kappa c_j\)
by lifting the multiple of the constant and dividing by
\(E^{s_j}\). Its orders and depth are
\(-u-s_j\mathbf1_{a=0}\). Increase the depth to
\[
 D(a,u)=-u+s_j\mathbf1_{a=0}+\eta\mathbf1_{a\le l}.
\]
Call the improved orders \(C_j(a,u)\), obtained from
\(-u-s_j\mathbf1_{a=0}\) and \(D(a,u)\) by the constant-term
rule above.

At the cut \(j\) and level \(0\le a\le l\), put \(i=F^{-a}j\) and
\(r_0=s_j\mathbf1_{a=0}\), where \(F(i)=i^p\).  Let \(\epsilon_i\)
be the sign of the far interval for the moving side being considered.
A filtration step \(n\mapsto n+1\) on a line of jump \(u\) satisfies
\[
 -u-r_0\le n<-u+r_0+\eta .
\]
For \(|u|\le\eta\) this gives \(|n|\le r_0+2\eta\);
for \(u\in\epsilon_i[\beta_i,\beta_i+V]\) it gives
\(|n+\epsilon_i\beta_i|\le r_0+\eta+V\).
Thus the two integer intervals have centers \(0,-\epsilon_i\beta_i\)
and common radius \(R=r_0+W_0\le pn_0\).  There are no steps for
\(a>l\), and \(l\le2J+1\).  If \(r_0>0\), then \(a=0\) and \(D_E=0\).
The sum of \(v_p(n)\) for nonzero \(n\) in either interval
of radius \(R\) is at most
\(2R/(p-1)+\lfloor\log_p(2b_0)\rfloor\), where
\(2b_0\) bounds all absolute endpoints.

Indeed, for either such interval \(I\) this sum equals
\[
 \sum_{q=1}^{\lfloor\log_p(2b_0)\rfloor}
    \#\{n\in I\cap\mathbb Z:n\ne0,\ p^q\mid n\}.
\]
Each inner count is at most \(2R/p^q+1\). Thus the two intervals
contribute at most \(4R/(p-1)+2\lfloor\log_p(2b_0)\rfloor\)
from the valuations. Since \(R\le pn_0\) and \(p\ge2\), the first
term is at most \(8n_0\). If \(r_0>0\), the constant part
\(D_E+3a\) of the cost is zero. Thus both intervals on one side at one level have total
exponent at most
\[
 8 n_0+2\lfloor\log_p(2b_0)\rfloor
       +30(J+1+D_E)W_0\ \le\ 30 X_0 .
\]
For the last term use \(4W_0+2\le5W_0\) and
\(D_E+3a\le6(J+1+D_E)\) when the shift is zero.
The size conditions
\[
 n_0+\lfloor\log_p(2b_0)\rfloor+(J+1+D_E)W_0
          +D_E G_1\le X_0,\qquad
 12((J+1)X_0+D_0)<\kappa
\]
give \(\kappa+4D_0+(2J+2)30X_0<25\kappa\).
Hence on each moving side the standard points may be taken
over \(p^{25\kappa}c_j\), using any unused powers of \(p\) as scalars.
The cuts and their distances depend only on the Hodge intervals
on the finite Frobenius cycle. For fixed parameters on the two
sides, choose these standard points at every cut now. Each segment
will use the points already chosen at its two ends.
The Tate-dual side uses its own projection annihilator as in the
order criterion below.
At \(a=0\), the absence of a jump in \([-s_j,-\eta)\)
shows that \(C_j(0,u)\ge-u-\eta\):
for \(u<-s_j\), the initial order is positive and improves
to \(D(0,u)\); otherwise \(u\ge-\eta\), the required
order is nonpositive and is bounded by
\(\min(D(0,u),0)\). At all other levels \(C_j(a,u)\ge-u\).

\subsubsection{Termination at a plain cut}
\label{sec:lifting-plain-cut}

\sectionopening{In this subsection, we use the ideal bounds of Section~\ref{sec:v2-crystalline-lift-ideals} for a plain cut.}

For the stop at a plain cut, choose a sign such that
for every index at distance \(a<l\) the far interval
has that sign or lies inside the low interval. The side
with negative separated interval for the chosen sign has
all its jumps \(v\le\eta\) at those levels; the moving
side has all \(u\ge-\eta\). Use the former side's standard
point as the stop. It has the orders
\[
 O_l(a,v)=\begin{cases}
 \max(0,-v-\eta),&a<l,\\
 -v,&a\ge l .
 \end{cases}
\]
At level \(0\) this uses the stronger improved orders just
proved: for \(v\ge-\eta\) its improved order is nonnegative,
and for \(v<-\eta\) its initial order is positive.

At the other levels it follows from the depth increase.
For a point \(x_0\) at the preceding cut and \(g\in G_{K'}\), set
\[
 w_g=(gx_0-x_0)/(z\tau)\in M_{T,\mathrm{loc}}\cap\ker\pi
\]
by the divided action of Section~\ref{sec:period-basis-integral-operators}.
Since Frobenius commutes with \(g\),
\[
 (g-1)\varphi^l x_0=\varphi^l(z\tau)\,\varphi^l w_g .
\]
For \(n=l-a>0\), choose \(P_E=\prod_{b\ge0}E_b^{m_b}\)
of finite support with \(P_E w_g\in M_T\). For each
chart-equivariant form \(\lambda\), \eqref{eq:period-basis-evaluation}
gives
\[
 \lambda(\varphi^n w_g)=
 \frac{\lambda(\varphi^n(P_Ew_g))}
      {\prod_b E_{n+b}^{m_b}}\in B_{\mathrm dR}^+ .
\]
Indeed the numerator is integral by the positive Frobenius
test for \(M_T\), and \(\theta(E_{n+b})\ne0\) for every \(b\).
Moreover \(\theta\varphi^{l-a}(\tau)=0\), so the displayed
difference has order at least one there. At \(a\ge l\),
\(\theta\varphi^{-(a-l)}(z\tau)\ne0\), and the preceding
depth bound is transported without change.
The order of the difference of two points over the same
constant is bounded below by the minimum of their two orders.
For the move from the preceding cut to the present point on the
moving side, that minimum is at least
\(\min(0,-u-\eta)\) at level \(0\),
\(\min(0,-u)\) at \(0<a<l\), \(-u-\eta\) at \(a=l\),
and \(-u\) above. Adding the depth of the stop gives at
least \(s_j-u-v\) at \(a=0\) and \(-u-v\) above. Thus
the annihilator of the Tate-dual side at the current cut
satisfies the order criterion below.

For a long gap, the preceding cut has shift \(0\).
A pivot \(j_*\) occurs \(L=J+1\) steps after it, with
the rest of the indices at distance \(<l\) of opposite
sign or bounded by \(\eta\). Let \(g_0\) bound the positive
jumps of the resting side at the \(L\) indices up to the
pivot and let \(E^{s_0}\) kill the pivot's cokernel.
The gap imposes
\(N=s_0+g_0\sum_{0\le a<L}p^a<\beta_{j_*}\).

On the unramified chart take \(A=2b_0\), with
\(N<A\le p^L D_0\). Start with the point \(y\) at \(j_*\)
over \(c_{j_*}\) obtained from \(E^{s_0}\). Multiply it by
\[
 f(E)=E^{s_0}\prod_{0\le a<L}E_a^{g_0},\qquad
 E_a=(E-p)^{p^a}+p .
\]
This is monic of degree \(N\) in \(E\). The polynomial
product has the standard orders of level \(L\) and,
at level \(0\), has order at least \(g_0-u\).
Write \(T\) for the lattice of the extension on the resting
side. Since \(y\in N_{T,\rm loc}\) and \(f(E)\in\mathfrak S\),
every equivariant form has value in \(\mathcal K_0\) on
\(f(E)y\). Its standard orders place it in \(\varphi^L M_T\) by
Section~\ref{sec:local-standard-orders}. The value-field test of
Section~\ref{sec:period-basis-order-retraction} therefore puts
\(f(E)y\) in \(\sum_i\mathfrak S\varphi^L(n_i)\).
Since \(A\le p^L D_0\) and \(3\le p^L\) on this unramified chart,
Section~\ref{sec:v2-crystalline-frame-radius} expresses
\(p^{4D_0}f(E)y\) as an \(\mathfrak S\)-linear combination
of vectors of this module whose form values are fixed modulo
\(\mathrm{Fil}^A\). Project this equality to the summand at
\(j_*\). The projector fixes its left side, preserves the module
and preserves the filtration condition by pullback of forms.
Since \(E=z+p\), expand the \(\mathfrak S\)-coefficients in
powers of \(E\) over \(W(\mathbf F_{p^f})\) and get
\[
 p^{4D_0}f(E)y=\sum_{n=0}^{N}E^n\xi_n+E^{N+1}y_1
\]
Here each \(\xi_n\) and the remainder \(y_1\) have the standard
orders at level \(L\). At level zero the value of every chart-equivariant
form on \(\xi_n\) is congruent to a constant in \(K'\) modulo
\(\mathrm{Fil}^A\).

If \(u<-N\), comparing the values on the line of jump \(u\)
in this expansion forces each \(\xi_n\), \(0\le n\le N\),
to have order at least \(A\) there. Indeed the total has
order \(>N\); reduction modulo \(E\) forces the constant
of \(\xi_0\) to vanish, giving order at least \(A\).
An invariant residue modulo \(\mathrm{Fil}^A\) is represented
by a constant in the chart field, by
Section~\ref{sec:local-tame-depth}. If its order is positive,
that constant is zero. Subtract the coefficient, divide by \(E\),
and repeat. For the projection \(\pi\) to the trivial quotient, put
\(f_n=[X^n]f(X)\) and \(w_n=\pi(\xi_n)-p^{4D_0}f_n c_{j_*}\).
The projected expansion is the exact identity
\[
       \sum_{n=0}^N E^n w_n=-E^{N+1}\pi(y_1).
\]
The \(w_n\) satisfy the same congruences to constants. Since \(N<A\),
successive reduction and division by \(E\) give order at least \(A\)
at level zero for every \(w_n\). Monicity gives \(f_N=1\), hence
\[
 \pi(\xi_N)=p^{4D_0}c_{j_*}+w,\qquad
 \operatorname{ord}_{a,u}(w)\ge
                  \operatorname{std}_L(a,u)+A\mathbf1_{a=0}.
\]
Both terms defining \(w\) lie in the localized chart module, where
\(E\) is invertible. As \(\operatorname{ord}_a(E)=\mathbf1_{a=0}\),
\(w/E^A\) belongs to the integral standard module at level \(L\)
in the trivial quotient of the pivot component.

Over \(A_{\inf}\), \(\varphi^L\) carries the preceding
summand and its level-zero standard module to the pivot summand
and its level-\(L\) standard module. Projection to the trivial
quotient commutes with \(\varphi^L\), which fixes \(p^\kappa\).
The only jump of the trivial quotient is zero. Its
standard-order vectors at level \(L\) therefore lie in
\(e_{j_*}(A_{\inf}\otimes_{\mathbf Z_p} C)\), which is generated
over \(A_{\inf}\) by the projected parameter constants. The
transported multiplier thus lifts \(p^\kappa w/E^A\).
Apply the coordinate retraction of
Section~\ref{sec:v2-crystalline-lift-ideals} to a lift. It
preserves the standard orders and fixes \(w/E^A\) in the
localized \(\mathfrak S\)-module of the trivial quotient.
This gives a point \(x_1\) of the same orders with
\(\pi(x_1)=p^\kappa w/E^A\).
Then \(p^\kappa\xi_N-E^A x_1\) lies over the exact constant
\(p^{\kappa+4D_0}c_{j_*}\), has depth \(A\) at the pivot,
and has order at least \(A\) there for \(u<-N\).
Write \(q_*\) for this point and \(t=l-L\). Its transport
\(\varphi^tq_*\) is at the current cut. For \(a<t\), put
\(h=t-a>0\). For every \(g\) in the chart subgroup write
\(gq_*-q_*=(z\tau)y_g\), where
\(y_g\in M_{T,\mathrm{loc}}\) by
Section~\ref{sec:period-basis-integral-operators}. For any
chart-equivariant form \(\lambda\),
\[
 \lambda\!\left(\varphi^{-a}(g-1)\varphi^t q_*\right)
 =\varphi^h(z\tau)\,\lambda(\varphi^h y_g)\in\mathrm{Fil}^1.
\]
Indeed \(\varphi^h(z)\) has order zero and
\(\varphi^h(\tau)=(1+\mu)^{p^{h-1}}-1\) has order one.
The second factor is integral by the positive-Frobenius
test for \(M_T\), since all inverted \(\varphi^h(E_j)\)
are de Rham units for \(h>0\).

\subsubsection{Raising depth before termination}
\label{sec:lifting-depth-ranges}

\sectionopening{In this subsection, we apply the depth step to the remaining indices before checking the two schemes in Section~\ref{sec:v2-crystalline-stop-hypotheses}.}

At the levels \(t<a<l\) raise depth from \(0\) to \(1\) by
the depth step \(n=0\). These steps are among the same
interval steps as above and bring the contribution to at most
\(25\kappa\). The resting side has \(v\ge-\eta\) off the
pivot below \(l\); at the pivot either \(v\ge-\eta\) or
\(v<-N\). Thus the point has orders \(O_l(a,v)\) and
depth \(1\) below \(l\) off the pivot, \(A\) at the pivot,
and \(-v\) at \(a\ge l\).

At a long gap use the preceding cut's Tate-dual
annihilator. Off the pivot the moving side has \(u\le\eta\)
below \(l\), so \(C_j(a,u)\ge0\) there. Its old point
carried from the preceding cut has order \(\ge0\) below
\(l\). At \(a=t\) the order of their difference is at
least \(\min(0,\eta-u)\), and \(u<\eta+A\).
At \(a\ge l\) the order is at least \(-u\); the shift of
the old cut is zero. Adding the depth of the stop yields
at least \(1\) below \(l\) and \(-u-v\) thereafter, as
required for the move.

Here is the order criterion used in both cases. The dual jumps
\(-u-v-1\) can lie in both far intervals. At the cut \(l_1\)
steps before the current index use the Tate-dual projection
annihilator \(p^\kappa E^s\). Lift the multiple \(p^\kappa E^s\)
of the constant, divide by \(E^s\), and carry the resulting
point over \(p^\kappa\) by Frobenius. At the dual jump
\(-u-v-1\) its order is bounded below by \(T_{l_1,s}(a;u,v)\).
The complementary order required of the two moving sides is
\[
 1-T_{l_1,s}(a;u,v)=
 \begin{cases}
 1,&a<l_1,\\
 s-u-v,&a=l_1,\\
 -u-v,&a>l_1 .
 \end{cases}
\]
If the mover's order and the resting point's depth sum to this
bound or more, their contraction with the Tate-dual point has order
at least \(1\), the order of \(\mathbf Z_p(1)\).

The tensor
calculation follows by taking filtered bases of the de
Rham spaces: the weight on a pair is the sum of its
weights, and the displayed dual orders decrease with the
dual weight. This also handles an invariant form in a
higher filtration step by taking a sum in the filtered
basis. In the Galois difference of the resting point
divide by \(z\tau\) before taking this contraction.

This
keeps the orders by the chosen basis. The contraction has
\(\tau\) times its value in the integral Tate lattice.
Returning the removed \(z\tau\) places the value in
\(W(\mathfrak m^\flat)\), since \(z\) lies in that ideal.
Reduction modulo the pairing exponent kills the component
of the Tate-dual extension over zero, so the remaining
value is precisely \(p^\kappa\) times the desired reduced
pairing. This proves safety for either moving side.

The moves to and from a stop also satisfy this criterion.
The move from the old cut to the stop uses \(l_1=l\)
and that cut's shift \(s_{\rm old}\). Below \(l\) its
order is \(\ge0\) and the other old point's depth is
\(\ge1\). At \(l\) the lower bounds are \(-u-\eta\) and
\(-v+s_{\rm old}+\eta\), and above \(l\) their sum is
at least \(-u-v\). The move from the stop to the new
point uses \(l_1=0\) and \(s=s_j\).

At \(0\) its order
is at least \(-u-\eta\) and the depth is at least
\(-v+s_j+\eta\); above \(0\) their sum is at least
\(-u-v\). Finally the pair of cocycle differences of
two standard points transported from a cut satisfies
the criterion with that cut's annihilator. Their depths
are at least \(1\) below the transport length, at the
transport length the order of each increases by the shift of the cut, and
above it each is at least its standard order.
The cochain calculation now applies to either cut scheme.

\subsubsection{Termination in the two filtration schemes}
\label{sec:v2-crystalline-stop-hypotheses}

\sectionopening{We check the hypotheses of Section~\ref{sec:v2-crystalline-stops} for
the two distributions of Hodge jumps in
Section~\ref{sec:relative-crystalline-colength}. In the first case the
large jumps occur sparsely in the Frobenius cycle. In the second case
we use the two possible magnitudes of the centers of their intervals.}

Work in the Frobenius cycle of one original chart. Let \(B_0,G_0\)
be the larger and smaller starting points of the separated intervals,
of width \(V\). Index a segment by
\(0,1,\ldots,l\) in the Frobenius direction, with the preceding
cut at \(0\) and the current cut at \(l\). An index at either
end is counted in this direction even if the segment wraps
around the cycle.

\indent\textit{Sparse cuts.}
Here the low radius is \(\eta_0\), and \(G_0+V\le\eta_0\).
On the periodic extension of the cycle to \(\mathbf Z\), let
\(T\) be the positions assigned the larger start \(B_0\)
in Section~\ref{sec:coefficient-hodge-tate-intervals}.
Call positions in \(T\) thick and all other positions thin.
The sparsity hypothesis is
\[
 i,\ i+a,\ i+a+b\ \text{cannot all belong to }T
 \quad(i\in\mathbf Z,\quad 1\le a,b\le J).
\]
This includes coincident residue indices after reduction modulo the cycle
length. A cut is an index whose next \(J\) indices are thin. If a thick
index \(w\) fails the cut condition, some thick index \(w'\)
occurs \(a\) steps after it with \(1\le a\le J\). The \(J\)
indices immediately before \(w\) must all be thin, since any
thick one would give a forbidden triple ending at \(w'\).
Therefore \(w-(J+1)\) is a cut.

For any index \(i\), either \(i-(J+1)\) is a cut or there is a
thick \(w\) in the interval from \(i-J\) to \(i-1\). In the
second case one of \(w\) and \(w-(J+1)\) is a cut. Thus the
nearest strictly preceding cut has \(l\le2J+1\). Within its
segment, every thick intermediate index occurs exactly \(J+1\)
steps after that cut. It occurs at least \(J+1\) steps later by
the definition of cut. If it occurred more than \(J+1\) steps
later, the preceding argument would put another cut strictly
inside the segment.

Suppose all thick indices in \(1,\ldots,l\) have the same sign.
The plain stop applies since every thin separated interval is contained in
the low interval. This includes the constant-sign alternative.
Otherwise there are exactly two thick indices in \(1,\ldots,l\).
Take the earlier one, at step \(L=J+1\), as the pivot. The
only other thick index is the current cut, whose sign is
opposite to the pivot sign.

The chart is unramified, \(p\ge7\),
and \(10p^J\eta_0\le B_0\). Both cut shifts are zero. The low radius satisfies
\(\eta_0\ge1\). For the
resting side take \(g_0=\eta_0\), including at the pivot, where
its separated interval is negative. The integer
\[
 s_0=\left\lfloor\frac{B_0+10\eta_0}{p-3}\right\rfloor+1
\]
is an \(E\)-annihilator exponent for the resting side at the
pivot. Indeed, at every index its jumps are at most
\(\max(\eta_0,B_0+V)\le B_0+\eta_0\le(p-3)s_0\).
This is the global upper bound required by the unramified
lift-ideal estimate. The long-stop
degree satisfies
\[
 N=s_0+\eta_0\sum_{a=0}^Jp^a
     \le (B_0+10\eta_0)/4+1+2p^J\eta_0 < B_0 .
\]
For the last inequality, \(10p^J\eta_0\le B_0\),
\(p^J\ge7\), and \(B_0\ge70\). Set \(b_0=B_0+5\eta_0\).
The radius parameter in the long stop is
\(A=2b_0\le p^L D_0\), by the sparse depth hypothesis with
\(e=1\). In particular \(N<A\). This proves the geometric
and numerical hypotheses of the long stop at every sparse cut.

For the sparse lift ideals and the step bound take the auxiliary
width \(W_0=5\eta_0\), and take \(G_1=n_0=10\eta_0\).
The \(J\) successors of a cut satisfy \(\beta+W_0\le G_1\).
Also \(V+4\eta_0\le W_0\), \(W_0\le pn_0\),
\(G_1\le(p-1)n_0\), and \(\beta+W_0\le2b_0\).
The depth hypothesis gives \(2eb_0\le p^{J+1}D_0\).
The ramification inequality \(8e\le p^{J+1}\)
is assumed in the constant-sign case and follows
from \(e=1\), \(p\ge7\), \(J\ge1\) in the other.
Finally
\[
 n_0+\lfloor\log_p(2b_0)\rfloor
       +(J+1+D_E)W_0+D_EG_1
 \le 20(J+1+D_E)\eta_0+\lfloor\log_p(2b_0)\rfloor\le X_0 .
\]
These bounds give the stated estimate wherever the following jump set is thin.

\indent\textit{Two far starts.}
Here put \(\widetilde W=V+4\eta\le K\),
\(q=\lfloor B_0/p\rfloor\), and let the shift at an index be
\(\max(0,q-7K)\) if its successor is thick, and zero
otherwise. An index is a cut when its shift is smaller
than its far start. Every thick index is a cut, since
its shift is at most \(q<B_0\). Every index with thin next component is a cut, since its shift is zero. Therefore
if the immediate predecessor is no cut, it is thin and
the second predecessor is a cut. Thus \(l\in\{1,2\}\).

For \(l=1\), or \(l=2\) with equal signs on the indices at
steps \(1,2\), use the plain stop. When \(l=1\), the preceding
cut may be thick with the opposite sign. Only the current index
enters the sign condition at \(a<l\). At \(a=l\) the two jump
indices are both \(F^{-l}j\), as in
Section~\ref{sec:lifting-plain-cut}. Otherwise \(l=2\), the
index at step \(1\) is thin and the current index is
thick. The preceding cut has shift zero. The no-cut
condition at the thin index gives \(G_0+7K\le q\), since
\(G_0>0\). The pivot is the current index. Take
\(L=2\) (the long-stop parameter is \(J=1\)),
\(g_0=G_0+\widetilde W\), and \(s_0=q+12K\).
At every index the jumps of the resting side are at most
\(\max(\eta,B_0+V)\), and
\[
 (p-3)s_0-(B_0+V)
 \ge -3q+12K(p-3)-(p-1)-V>0 .
\]
Here \(B_0<Kp^2\) gives \(q<Kp\), and \(V\le K\),
\(K\ge1\), \(p\ge7\) imply the last strict inequality.
Also \(\eta\le K\le(p-3)s_0\). Thus the global
jump bound gives the annihilator \(E^{s_0}\) at the pivot.
The bound on \(g_0\)
uses the thin start at step \(1\) and the negative separated interval of the resting side at the pivot. Since
\(G_0+\widetilde W\le q-6K\),
\[
 \begin{aligned}
 N
   &=s_0+g_0(1+p)\\
   &\le (p+2)q-(6p-6)K
     \le B_0+2q-(6p-6)K <B_0 .
 \end{aligned}
\]
With \(b_0=B_0+\widetilde W\), one has \(N<2b_0\le4Kp^2\),
so the radius parameter \(A=2b_0\) meets the long-stop
bound with \(D_0=4K\). The same integer \(s_0=q+12K\)
bounds the upper jumps \(\beta+\widetilde W\) in the sense
\(\beta+\widetilde W\le(p-3)s_0\). Indeed the calculation above
applies with \(\widetilde W\le K\) in place of \(V\).

For the step bound use \(n_0=K,\ G_1=G_0+\widetilde W\),
\(J=1,\ D_0=4K\), and \(X_0=3K+\lfloor\log_p(2b_0)\rfloor\).
We have \(G_1\le(p-1)K\) by \(2G_0<Kp\). Also
\(s+\widetilde W\le pK\) by \(q<pK\) and the two cases of
\(\max(0,q-7K)\), and \(\beta+s+\widetilde W\le2b_0\).
Because \(D_E=0\), the step-bound follows from
\(K+2\widetilde W\le3K\). For a cut with a thin next component
use the lift-ideal estimate for a thin next component with shift zero.
For a cut with thick successor (even if its shift happens to be zero),
\(s_0-s\le19K<\kappa\), so the unramified lift-ideal estimate
gives \(p^\kappa E^s\). All cuts and stops use the original
signs and coefficient intervals of the original components.

\smallskip
\indent\textit{The total exponent.}
For each index \(j\), let \(l(j)\) be the distance to the
nearest preceding cut strictly before it, and let
\(d(j)=0\) at a cut and \(d(j)=l(j)\) elsewhere. Transport
the two selected points at the last cut by \(\varphi^{d(j)}\).
Write \(Fj=j^p\). Since \(l(j)=1+d(F^{-1}j)\), for either
family \((x_i)\) of points at the cuts,
\[
 \varphi\!\left(\sum_j\varphi^{d(j)}x_{F^{-d(j)}j}\right)
   =\sum_j\varphi^{l(j)}x_{F^{-l(j)}j}.
\]
Reindex the finite sum by the permutation \(F\). For a parameter \(c\)
on either moving side and \(a=d(j)\) or \(l(j)\), the transported
point projects to
\[
 \pi\!\left(\varphi^a x_{F^{-a}j}\right)
     =p^{25\kappa}\varphi^a e_{F^{-a}j}(1\otimes c)
     =p^{25\kappa}e_j(1\otimes c).
\]
Summing gives \(p^{25\kappa}(1\otimes c)\) since \(\sum_j e_j=1\).
Off a cut the transported points agree because \(d(j)=l(j)\).
At a cut the two points have equal projections, including when the
preceding cut represents the same residue index. Write \((y,y')\) for the
transported pair and \((x,x')\) for the chosen pair there.
In every summand use the same order of changes,
\[
 (y,y')\longrightarrow(w,y')\longrightarrow(w,w')
 \longrightarrow(x,w')\longrightarrow(x,x').
\]
If the first side has the stopping point \(q\), take
\((w,w')=(q,x')\); the fourth change is zero. If the second
side has the stopping point \(q'\), take \((w,w')=(y,q')\);
the first change is zero. In each case the other three changes
satisfy the order inequalities just proved. Thus each position
in this sequence can be summed across coefficient summands.

For the cocycle-difference test, take the third
period from the cut supplying the endpoints and transport it
by \(\varphi^{d(j)}\) from \(j^{p^{-d(j)}}\). At a cut this
is the current third period. Off a cut it is the transported
preceding period. At the fixed pairing depth \(m\), the
third period is over \(p^\kappa e_j\), where \(e_j\)
is the projector to index \(j\). The reduction of its
extension form is \(p^\kappa\psi(e_jy,y')\), followed
by the same \(\mathbf Z_p\)-linear functional on \(O\)
for every test. On index \(j\) this is \(p^\kappa\psi(y,y')\).

The cross pairings of distinct indices vanish: balance
for the coefficient root of unity multiplies such a
pairing by the difference of two Teichm\"uller lifts,
which is a Witt unit. Thus the sum over all indices
satisfies the four move tests and the two-cocycle difference test of
Section~\ref{sec:tame-cup-frobenius}. Including the two moving sides
and the Tate-dual period gives the factor
\[
              (p^{25\kappa})^2p^\kappa=p^{51\kappa}.
\]

In the sparse regime \(\kappa=12((J+1)X_0+D_0)+1\),
so \(51\kappa\le 10^3((J+1)X_0+D_0)\).
In the two-start regime \(\kappa=12(2X_0+4K)+1\), where
\(X_0=3K+\lfloor\log_p(2b_0)\rfloor\). Consequently
\[
 51\kappa\le 10^4\bigl(K+\lfloor\log_p(2b_0)\rfloor\bigr).
\]
Here \(K\ge1\).

\begin{proposition}[Uniform cup annihilation in the two filtration schemes]
\label{prop:crystalline-filtration-cup-exponent}
Let \(z,z'\) be crystalline cocycles of an allowed partner and
the fixed Tate-dual lattice, respectively, with the pairing \(\psi\) and depth \(m\) of
Section~\ref{sec:v2-crystalline-stops}. For any \(\mathbf Z_p\)-linear
functional \(\lambda:O\to\mathbf Z_p\), put
\(\psi_m=((\lambda\otimes1)\circ\psi)\bmod p^m\).
Use one of the two filtration schemes under the interval and cut hypotheses of
Section~\ref{sec:v2-crystalline-stop-hypotheses}. For the original lattices
the Hodge intervals and the sparsity at each coefficient place are derived in
Section~\ref{sec:coefficient-hodge-tate-intervals}. The two applications
are given in Section~\ref{sec:off-level-coefficient-defect}. Then
\[
 p^{51\kappa}[(\psi_m)_*(\bar z\cup\bar z')]=0
       \quad\text{in }H^2(E_v,\mu_{p^m}),\qquad
 51\kappa\le
 \begin{cases}
 10^3((J+1)X_0+D_0),&\text{sparse regime},\\
 10^4(K+\lfloor\log_p(2b_0)\rfloor),&\text{two-start regime}.
 \end{cases}
\]
\end{proposition}

\section{Local colength away from the original level}
\label{sec:crystalline-colength-appendix}

\sectionopening{In this appendix, we apply the lifts of
Appendix~\ref{sec:crystalline-lifting-appendix} to the local
coefficient lattices. We handle separated Hodge--Tate weights and the
cases of exact integrality, then combine the bounds at the primes
away from the original level in
Section~\ref{sec:off-level-coefficient-defect}.}

\subsection{Colength for separated Hodge--Tate weights}
\label{sec:v2-crystalline-deep-constants}

\sectionopening{In this subsection, we treat the unramified case in which the nonzero multiples of \(p\)
avoid the intervals of filtration orders used by the divided
operators. Using the \(E\)-power annihilator of
Section~\ref{sec:v2-crystalline-lift-ideals}, we construct one
submodule of crystalline cocycles on which all the requisite cup
products vanish. Its colength gives the local estimate.}

Assume the unramified chart with \(p\ge5\), and opposite
separated intervals of low radius \(\eta\ge1\) as in
Section~\ref{sec:coefficient-hodge-tate-intervals}. Let \(A\) be a nonnegative integer with
\[
 \beta_j+W+\eta\le(p-3)A,\qquad
 6(A+\eta+W)<\beta_j
\]
at every index \(j\). Require that no nonzero multiple of
\(p\) lie within \(6(A+\eta+W)\) of \(0,\pm\beta_j\).
Here \(W\) is the width of the separated intervals.
For jumps \(u,v\) of the two sides at the same index,
one of them is at least \(-\eta\), since their separated
intervals have opposite signs. Both are at least
\(-(\beta_j+W)\), as \(\beta_j>\eta\). It follows that
\[
     -u-v-1\le \beta_j+W+\eta-1\le(p-3)A .
\]
The trivial quotient contributes only the jump \(0\).
Since this upper bound holds at every index, the unramified
annihilator estimate applies to all three extensions.
Write \(R(t)\) for the orders \(R(t)(a,u)=-u+t\mathbf1_{a=0}\).

Let \(L\) be the coefficient lattice of the fixed side, so
\(C=Z_f^1(L)\) is its module of crystalline cocycles.
Use the single extension on \(L\oplus C\), with trivial
action on \(C\) and with
\[
             g(y,c)=(gy+c(g),c).
\]
The cocycle equation gives the action law. The module \(C\)
is finite free: integral \(H^1\) is finitely generated,
the coboundaries have finite rank, and \(C\) is torsion free
over \(O\). A crystalline primitive for each element of an
\(O\)-basis of \(C\) splits this extension over \(B_{\rm cris}\).
In the de Rham grading it adds copies of jump zero.
The nonzero-jump estimates in the extension thus use the
multiplicities of \(L\); the depth estimates over zero use
the kernel \(L\) itself.

For the projector \(e_j\) of Section~\ref{sec:local-standard-orders},
put \(q_j(z)=e_j(1\otimes z)\) for \(z\in C\).
Let \(\mathcal D_j(t,c)\subseteq q_j(C)\) consist of the values
\(q_j(z)\) admitting a point of the extension over \(q_j(z)\)
with orders \(R(t)\) and depth \(c\). The module \(C\) and these
maps are fixed before choosing the partner or the pairing.
For a partner or a Tate-dual period in an individual cup test
one may use the extension by \(O\) defined by that single
cocycle. Let \(n_j,r_j\) bound \(f\) times the low-jump and
all-jump multiplicities of \(L\) at index \(j\).

We first prove the integral linear algebra for one order
step. Suppose a system of orders \(c\) is being raised
at \((a,u)\), and \(c(a,v)>c(a,u)\) for \(v<u\) at the same
index and level. Take \(f m_u+1\) vectors of orders \(c\)
in the localized chart module \(N_{\rm loc}\), on which the
coordinate retraction is the identity. Here \(m_u\) is the multiplicity
of the jump. Consider the leading coefficient covectors on a basis
of the \(m_u\)-dimensional graded space of de Rham forms
at \(u\). Lower lines make no contribution by the strict
inequality on orders. Over \(C_p\) choose a maximal-rank
minor with largest absolute determinant among minors of
that rank. Cramer's rule then writes every covector in terms of
its \(d\le m_u\) selected covectors with coefficients in
\(\mathcal O_{C_p}\). Lift the coefficients by Fontaine's
map and apply \(\varphi^a\), so that the lifted identity
is valid after evaluating at \(E_a\). The difference is
a vector whose order is raised at \((a,u)\).

Write \(M(c)\) for the localized module for the
system \(c\). Let \(x_j\) denote the original vectors
and \(x_{s(k)}\) the \(d\) selected ones. Retraction
preserves the raised order and takes the product of a
lifted scalar and \(x_{s(k)}\) to the product by its
coordinate in \(\mathfrak S\). It gives
\[
 x_j-\sum_{k=1}^{d}b_{jk}x_{s(k)}
      \in M(c+\mathbf1_{(a,u)}),\qquad b_{jk}\in\mathfrak S .
\]
Modulo \(E\), the \(d\)-tuples of coefficients are in
\(W(\mathbf F_{p^f})^d\), of \(\mathbf Z_p\)-rank
\(fd\le f m_u\). Divide a nonzero integral relation by
a coefficient of smallest valuation. The resulting
coefficients \(a_j\) include \(1\) and satisfy
\[
 \sum_j a_j b_{jk}\in E\mathfrak S,\qquad
 \sum_j a_jx_j\in
    M(c+\mathbf1_{a=0})+M(c+\mathbf1_{(a,u)}).
\]
Here \(E\) raises exactly the level-zero orders. This argument is also
valid for the actual extension lattice. Its multiplicity
at any nonzero \(u\) is that of the sublattice \(L\),
since the parameter quotient is trivial.

\subsubsection{Uniform comparison of the depth steps}
\label{sec:crystalline-depth-comparison}

\sectionopening{In this subsection, we compare successive depths using the lift construction of Section~\ref{sec:v2-crystalline-stops}.}

The depth version compares \(\mathcal D_j(0,c)\) with the
constants for the stronger depth \(c^+\) at \((a,u)\).
Assume all current depth orders are \(\ge-u\), so the order
module of vectors over zero with those orders is contained
in the no-pole order module. Denote this kernel order module
by \(M\). Write \(X(c)\) for the points with no pole, depth
\(c\), and projection in \(q_j(C)\). Its projection is
\(\mathcal D_j(0,c)\). Every vector of \(M\) has parameter zero
and depth \(c\) by equivariance. Thus the quotient of constants is a quotient of
\[
 X(c)/(X(c^+)+M).
\]
The depth step of contribution \(C(a,c(a,u))\) on each point proves
that this quotient is killed by \(p^{C(a,c(a,u))}\).

To bound its \(p\)-torsion, take \(f m_u+1\) points \(x_j\)
and decompositions \(p x_j=x'_j+m_j\), where \(x'_j\) has
the raised depth and \(m_j\in M\).
By the strictness of the kernel inclusion in
Section~\ref{sec:local-tame-moves}, each \(m_j\) comes from the
localized kernel lattice with the same orders. Apply the preceding
relation there. It gives a primitive combination \(x\)
of the \(x_j\) for which \(p x-w\) has the raised depth
and \(w\) is over zero with all level-zero orders raised
by \(1\).

Suppose further that no multiple of \(p\) lies strictly
between \(c(0,v)\) and \(c(0,v)+p^a\) at any line \(v\).
All the depth operations that raise \(w\) from the first
level-zero order increment to \(p^a\) increments are
free. Use their common composite \(B\) on \(x,w,px-w\).
The factors are \(\mathbf Z_p\)-linear with scalar multiplier \(1\).
On a point of depth \(c\) their corrections have parameter zero
and orders at least \(c\), so
\[
 B(px-w)=pBx-Bw,\qquad Bx-x\in M .
\]
Since \(w\) lies over zero and has the increased orders,
it has at least those depths as well.

The free steps and improvement of orders
give \(B w=E^{p^a}w_1\) with \(w_1\in M\).
In checking this improvement, either
\(c(0,v)+1>0\) or \(c(0,v)+p^a\le0\), because the interval
contains no multiple of \(p\), in particular no \(0\).
Use \(E^{p^a}=E_a+pF\) with \(F\in\mathfrak S\). Then
\[
 p(Bx-Fw_1)=B(px-w)+E_a w_1.
\]
The first term has the raised depth because the free
operator preserves depths already acquired. The second
term has that depth because \(w_1\) has orders \(c\)
and the multiplication raises every order at \(a\) by
\(1\).

At each period prime \(E_b\), the scalar \(p\)
has order zero, so \(Bx-Fw_1\) has the raised depth as well.
It differs from \(x\) by an element of \(M\).
Thus our \(p\)-torsion classes satisfy a primitive
relation and their dimension is at most \(f m_u\).
The filtration by annihilators \(p^i\) now bounds the
quotient length by \(C(a,c(a,u))f m_u\): each successive
layer injects into the \(p\)-torsion by multiplication
by \(p^{i-1}\).

One may iterate this estimate toward a target depth that
is antitone in the jumps at the level being raised.
At each step take the least jump \(u\) whose current
depth is short of the target. Every smaller jump has
already reached its target and therefore has strictly
greater current depth than the one being raised. For
level \(0\) the open intervals of length \(p^0=1\) are
always empty of integers. For level \(1\) we retain
the same depth at level \(0\) on every line, a multiple
of \(p\), so the intervals of length \(p\) contain no
multiple in their interiors.

For \(0\le s\le A\), take \(t=A-s\) and \(\kappa=s+t=A\) in
Section~\ref{sec:v2-crystalline-lift-ideals}. The scalar
\(p^sE^{A-s}\) kills each of the three standard-order projection
cokernels at every index. On either of the two original sides, fix a
parameter component \(d\) and choose a standard-order lift of \(p^sE^{A-s}d\). The coordinate retraction
preserves its orders and fixes its projection. Division by \(E^{A-s}\)
then gives a point over \(p^s d\) with orders \(R(-(A-s))\).

Raise its depth to \(R(2A+\eta)\). Every level-zero step is within
\(6(A+\eta+W)\) of \(0\) or \(\pm\beta_j\), so none changes the
parameter multiplier \(p^s\). At \(s=0\) the gap
\([-A,-\eta)\) improves the orders to at least \(R(-\eta)\) over
\(d\). At \(s=A\) the orders are at least \(R(0)\) over \(p^A d\).
For the tensor-dual extension the depth \(R(A)\) used below is
verified for its own jumps in Section~\ref{sec:crystalline-pole-removal}.

\subsubsection{Pole removal and the final integral lift}
\label{sec:crystalline-pole-removal}

\sectionopening{In this subsection, we apply the comparison of Section~\ref{sec:crystalline-depth-comparison} at each pole order.}

Remove the pole one step at a time. For \(t=-\eta,\ldots,-1\),
compare \(\mathcal D_j(t,R(2A+\eta))\) with
\(\mathcal D_j(t+1,R(2A+\eta))\).
Their quotient is killed by \(p^A\).
If \(t\) is absent from the jump set, every point already has
the stronger orders. Indeed at \(v<t\) its old order \(t-v>0\)
forces its constant term to vanish, and at \(v>t\) the retained depth
gives order at least \(\min(0,2A+\eta-v)\ge t+1-v\).
This step has zero colength. If \(t\) occurs, take \(f m_t+1\)
representatives in the extension and apply the single-order relation at \(t\).
It applies because \(R(t)(0,v)=t-v\) is strictly
decreasing. Raising all level-zero orders by \(1\)
already implies the order increase at \((0,t)\); hence
the relation has this increase. For \(v<t\) the old
order is positive, so the depth forces the full new
required order \(t+1-v\), and for \(v>t\) that required
order is nonpositive and follows from the depth too.
The combination therefore lies in the smaller module.
The primitive relations bound the number of generators
by \(f m_t\), and the length by \(A f m_t\).
All these jumps are low and the trivial quotient adds no
jump at \(t<0\). Summing over \(-\eta\le t<0\) bounds the total
\(\mathbf Z_p\)-colength of pole removal by
\(A f\sum_{-\eta\le t<0}m_t\le A n_j\).

At an index where the separated interval of the fixed side is
positive, retain the depth \(R(2A+\eta)\).
At a negative-interval index seek the depths
\[
\begin{aligned}
 d_j(0,u)&=\beta_j+W+A+\eta,\\
 d_j(1,u)&=W+1-u+2A\mathbf1_{|u|\le\eta},\\
 d_j(a,u)&=-u\qquad(a\ge2).
\end{aligned}
\]
At level zero first increase the depth to the least
multiple \(T\) of \(p\) at least \(\beta_j+W+A+\eta\),
allowing a fall where the old depth was bigger.
The steps for a jump \(u\) are \(2A+\eta-u\le y<T\).
For \(|u|\le\eta\) they lie in \([0,T)\), with contribution zero
at \(y=0\). Since \(T<\beta_j+W+A+\eta+p\le(p-2)A+p\),
Legendre's formula gives
\[
 \sum_{2A+\eta-u\le y<T} C(0,y)
 \le v_p((T-1)!)\le (T-1)/(p-1)\le A+1 .
\]
For \(-u\in[\beta_j,\beta_j+W]\), a multiple of \(p\) in
this interval would satisfy
\(\beta_j+2A+\eta\le y\le T-p<\beta_j+W+A+\eta\).
The exclusion near \(\beta_j\) rules this out.
By the depth version of the order estimate the contribution in
length is at most \((A+1)n_j\).

Set \(i=\varphi^{-1}j\). At level one the jumps and their
multiplicities are those at \(i\), whose separated interval can have
either sign. Keep \(T\) at level zero; the open interval \((T,T+p)\)
contains no multiple of \(p\). For a jump \(u\) at \(i\), the first-level
steps are the integers
\[
 -u\le y<-u+W+1+2A\mathbf1_{|u|\le\eta}.
\]
For \(|u|\le\eta\), we have \(|y|\le\eta+W+2A\). Otherwise
\(-u\) is within \(W\) of a signed center \(\pm\beta_i\), so \(y\)
is within \(2W\) of that center. The exclusion at \(i\) implies that
each such \(y\) is zero or prime to \(p\), hence \(C(1,y)=3\) in
the convention \(C(1,0)=3\). The target \(d_j(1,u)\) decreases
on each interval. Across the two intervals it is antitone because
\(\beta_i-\eta>2A\). Thus the first-level increment in length
is at most \(3(W+1)r_i+6A n_i\).
Finally the depth at level zero may be lowered from
\(T\) to \(d_j(0,u)\) without any loss.
The contribution at \(j\) is therefore at most
\[
 (2A+1)n_j+3(W+1)r_{\varphi^{-1}j}+6A n_{\varphi^{-1}j}.
\]
Write \(D_j\subseteq q_j(C)\) for the resulting module of constants
at index \(j\). The maps \(q_j\) induce the injection
\[
 V=\bigcap_j q_j^{-1}(D_j)\subseteq C,\qquad
 C/V\hookrightarrow\bigoplus_j q_j(C)/D_j .
\]
Since \(j\mapsto\varphi^{-1}j\) permutes the indices,
\[
 \operatorname{length}_{\mathbf Z_p}(C/V)
 \le (8A+1)\sum_j n_j+3(W+1)\sum_j r_j
 \le 11\sum_j\bigl(n_j(A+1)+r_j(W+1)\bigr).
\]
Thus \(V\) has full \(\mathbf Z_p\)-rank in \(C\). The quotient
bound uses the jump multiplicities of \(L\) alone, including when
the partner stays fixed during the middle change at a cut.

For any allowed partner and pairing, the constructed
points give safe moves, with a cut at every index.
On the partner take points over every constant of depth
\(R(2A+\eta)\), starting from \(E^A\) and using the free
steps. Their orders are the improvement of \(R(-A)\)
by that depth. In particular their orders at level zero
are at least \(-u-\eta\). Suppose the fixed side has a positive separated interval at \(j\).
Write \(u,v\) for the partner and fixed jumps at the index read
at the tested level. With \(x_k,y_k\) the partner and fixed-side
points at \(k\) and \(i=\varphi^{-1}j\), the active moves are
\[
 (\varphi x_i,\varphi y_i)\longrightarrow(x_j,\varphi y_i)
       \longrightarrow(x_j,y_j).
\]
They occupy the first two slots of the four-move path.
First move the partner with the old fixed point at rest. At level zero the difference of the moving points
has order at least \(0\), since the current partner has \(u\le\eta\)
and its improved order is nonnegative. The resting depth is at
least \(1\). At level one, read both jumps at \(i=\varphi^{-1}j\).
The moving order is at least \(-u-\eta\), and the old resting
depth is at least \(A+\eta-v\) for either sign of the separated
interval at \(i\). At levels \(a\ge2\) the sum is at least
\(-u-v\). Thus the Tate-dual lift with shift \(A\) at \(i\)
meets the order criterion of Section~\ref{sec:lifting-depth-ranges}.

Next move the fixed side with the current partner at rest.
At level zero the moving order is at least \(\min(0,-v)\).
Since \(v\ge-\eta\), the sum with the resting depth is at least
\[
 \min(0,-v)+2A+\eta-u\ge A-u-v .
\]
At level one the old fixed point has order at least \(-v\)
by the pole removal at \(i\). At all positive levels the sum
is therefore at least \(-u-v\). This time use the Tate-dual
lift with shift \(A\) at \(j\).

If the fixed side has a negative separated interval at \(j\),
write \(x_k,y_k\) for the partner and fixed-side points at \(k\),
and put \(i=\varphi^{-1}j\). The active moves are
\[
 (\varphi x_i,\varphi y_i)\longrightarrow(\varphi x_i,y_j)
       \longrightarrow(x_j,y_j).
\]
They occupy the second and third slots of the four-move path.
In the first active move use the Tate-dual point from the
\(E^A\)-annihilator at \(i\), transported by Frobenius.
At level zero the moving difference is integral since both
\(\varphi y_i\) and \(y_j\) have nonnegative order.
For \(y_j\) this follows from \(d_j(0,v)>0\).
The resting depth of \(\varphi x_i\) is at least one by the
transported \(z\tau\) divided difference.
At level one the moving difference has order at least \(-v\)
by pole removal at \(i\), and the resting depth there is
\(2A+\eta-u\). Above level one the orders sum to at least
\(-u-v\). Thus the sums dominate \(1,A-u-v,-u-v\) at the
three ranges of the transported dual test.

In the second active move the fixed point \(y_j\) rests.
At level zero \(-v\le\beta_j+W\), so
\(d_j(0,v)\ge A+\eta-v\), and at level one \(d_j(1,v)\ge-v\).
Its no-pole orders dominate \(R(-\eta)\). The partner's
orders dominate \(R(-\eta)\) by the gap above and its depth is
\(R(2A+\eta)\). For this move take a Tate-dual point at
\(i=\varphi^{-1}j\) with depth \(R(A)\) and with orders given by
the improvement of \(R(-A)\) by \(R(A)\). Its jumps are \(0\)
and \(-u-v-1\) for partner and fixed-side jumps \(u,v\) at \(i\).
Two low jumps or two opposite far jumps give a dual jump within
\(2\eta+W+1\) of zero. If only one jump is far, the dual jump is
within \(\eta+W+1\) of \(\pm\beta_i\). The exclusion at \(i\)
thus gives the required free steps. After Frobenius transport from
\(i\) to \(j\), the level-zero order is zero, while \(\beta_j+W+A+\eta\) exceeds the possible
pole of the moving point. At levels \(>1\) the three
orders sum to the standard Tate order \(1\).

At level \(1\) of \(j\), both \(u\) and \(v\) are again read at
\(i=\varphi^{-1}j\). Their far intervals have opposite signs and
the same starting magnitude \(\beta_i\). Write
\[
 E_q(w)=
 \begin{cases}q-w,&w<-A,\\ \min(q-w,0),&w\ge-A.\end{cases}
\]
The sum of the three orders there is at least
\[
 E_A(-u-v-1)+\min(-u,E_{2A+\eta}(u))
        + W+1-v+2A\mathbf1_{|v|\le\eta}.
\]
This is positive. For \(|v|\le\eta\), use
\(E_A(-u-v-1)\ge u+v+1-A\) and the moving order
\(\ge-u-A\), giving \(W+2\).
If \(v\) is far and \(u\) is low, the gap gives
\(E_A(-u-v-1)\ge A+u+v+1\), again giving \(W+2\).
If both are far, then \(|u+v|\le W\), the moving order
equals \(-u\), and \(E_A(-u-v-1)\ge u+v-W\).
The sum is at least \(1\). The safe-move criterion, with
the dual point in place of its standard lift, now applies.
Fix a partner cocycle \(c_1\) and \(c\in V\). The points \(x_j,y_j\)
lie over \(e_j(1\otimes1)\) and \(e_j(1\otimes c)\),
respectively. With \(x=\sum_j x_j=(a,1)\), \(y=\sum_jy_j=(b,c)\)
and \(i(j)=\varphi^{-1}j\), one has
\[
 \sum_j\varphi x_{i(j)}=\varphi x,\qquad
 \sum_j\varphi y_{i(j)}=\varphi y,\qquad
 \varphi(e_{i(j)})=e_j .
\]
For the intermediate first point take \(w_j=x_j\) when the
fixed side has positive far sign and \(w_j=\varphi x_{i(j)}\)
when it has negative far sign. Take \(w'_j=y_j\) in both cases.
These points have the same respective projections as the endpoints.
The differences therefore lie in the localized kernel with the
asserted orders by Section~\ref{sec:local-tame-moves}. The chart
group fixes the idempotents and preserves the orders, including
after the Galois translation in a second-side move.

For the endpoint cup test, at \(j\) pair \(gx_j-x_j\)
with \(g(hy_j-y_j)\). The depth sum at level zero is at least
\[
 (2A+\eta-u)+(A+\eta-v)\ge A-u-v,
\]
for both fixed-side signs. At positive levels it is at least
\(-u-v\). Thus the current \(E^A\) Tate-dual lift gives total
order at least one. Dividing the first difference by \(z\tau\)
and restoring the factor after contraction gives a value in the
small Witt ideal by Section~\ref{sec:lifting-depth-ranges}.

For the original pairing \(\psi\) modulo \(p^m\), the third
cocycle is \((g\psi-\psi)/p^m\) in \((Y\otimes_O L)^\vee(1)\).
Each third point, including a transported one, projects to
\(e_j(1\otimes1)\) and gives \(\psi\bmod p^m\) on the
\(j\)-components. Distinct indices have zero cross pairing by
\(O\)-balance. Summation therefore preserves the four move tests
and the endpoint test, also after any \(\mathbf Z_p\)-linear
reading of the coefficient ring. The kernel differences are
\(ga-a+c_1(g)\) and \(gb-b+c(g)\). Section~\ref{sec:tame-cup-frobenius}
with \(e_1=e_2=e_3=0\) proves vanishing on the chart for every
\(c\in V\), partner, depth and pairing. The annihilator is \(O\)-linear:
multiplying a cocycle by a coefficient scalar composes each
integral coefficient functional in the test with multiplication
by that scalar. This allows the constructed \(\mathbf Z_p\)
sublattice to bound the colength of the \(O\)-annihilator.

Write \(K_O=\operatorname{Frac}(O)\) and let \(d_j\) count its
coefficient embeddings at index \(j\). These are counted in the
de Rham grading over \(\mathbb C_p\), so each embedding occurs
at one index. Restriction of scalars in the order steps is
over \(\mathbf Z_p\): the multiplicity at a jump is the sum of
the graded multiplicities of those embeddings, and
\(\mathfrak S/(E)\) has rank \(f\) over \(\mathbf Z_p\).
Thus \(n_j=f d_j\mu\), \(r_j=f d_j\rho\) suffice for the
respective bounds per embedding \(\mu,\rho\), with
\(\sum_j d_j=[K_O:\mathbf Q_p]\). For the coefficient field chosen in
Section~\ref{sec:relative-crystalline-colength}, the primitive
Teichm\"uller root \(\zeta_v\) generates the unramified
subfield of degree \(f=f_v\). Each of its \(f\) embeddings
extends to exactly \([K_O:\mathbf Q_p]/f\) embeddings of \(K_O\).
Thus \(d_j=[K_O:\mathbf Q_p]/f\) on this Frobenius orbit and
\(d_j=0\) elsewhere. The multiplicities are computed over
\(\mathbb C_p\). The length comparison below takes place on
the original integral \(O\)-lattice.
Let \(V\subseteq C\) be the common \(\mathbf Z_p\)-sublattice
constructed above, and let \(\mathcal A_v\) be the \(O\)-linear cup
annihilator. Then \(V\subseteq\mathcal A_v\). In the application to
an original summand \(L_{\rm orig}\), the fixed lattice in \(C\) is
\(L=L_{\rm orig}^\dagger\). Write \(e_O,f_O\) for
the ramification index and residue degree of \(K_O/\mathbf Q_p\).
Since \(\operatorname{length}_{\mathbf Z_p}(O/\mathfrak m_O)=f_O\)
and \(\operatorname{ord}_O(p)=e_O\),
\[
 \frac{\Delta_v(L_{\rm orig})}{e_O}
 =\frac{\operatorname{length}_{\mathbf Z_p}(C/\mathcal A_v)}
        {[K_O:\mathbf Q_p]}
 \le \frac{\operatorname{length}_{\mathbf Z_p}(C/V)}{[K_O:\mathbf Q_p]}
 \le 11 f\bigl(\mu(A+1)+\rho(W+1)\bigr).
\]
This is a common colength estimate with cup exponent zero
inside the sublattice.

\subsection{Exact integrality in two special cases}
\label{sec:v2-crystalline-zero-loss}

\sectionopening{In this subsection, in two special cases the filtration bounds in
Section~\ref{sec:v2-crystalline-deep-constants} let us use the full
crystalline cocycle module. We verify the order conditions for the
coboundary calculation of Section~\ref{sec:tame-cup-frobenius} with
lifts over the unscaled constants.}

Keep the unramified chart and separated-interval
hypotheses of Section~\ref{sec:v2-crystalline-deep-constants}. At each index
\(i\) the two jump sets fit opposite signed intervals of far
start \(\beta_i\). Put \(R=6(A+\eta+W)\). The required
arithmetic hypothesis is that no nonzero multiple of \(p\) lies
within \(R\) of \(0\) or \(\pm\beta_i\). The three
upper jump bounds \((p-3)A\) give annihilators \(E^A\)
for both side cokernels and the Tate-dual cokernel.
Use the integral lift-ideal estimate of
Section~\ref{sec:v2-crystalline-lift-ideals}.
Write \(P_s\) for the order function
\(-u-s\mathbf1_{a=0}\), where \(a\) is Frobenius
level, and put
\[
 \begin{aligned}
 D_{s,h,h_1}(a,u)
   &=-u+(s+h)\mathbf1_{a=0}+h_1\mathbf1_{a=1},\\
 O_h(a,u)&=\begin{cases}\max(0,-u-h),&a=0,\\ -u,&a>0.\end{cases}
 \end{aligned}
\]
A point of order \(P_s\) has a pole of order at most \(s\)
at level zero. All points below lie over the given constant
in the given index, with no \(p\)-multiplier.

If neither side has a jump in \([-A,0)\), lift using \(E^A\)
and divide by \(E^A\). The initial orders and depths are
\(P_A\). Raise the depth to \(D_{A,\eta,0}\).
The steps lie at level zero in
\([-u-A,A+\eta-u)\). A low jump gives a step within
\(A+2\eta\) of zero and a far jump gives one within
\(A+\eta+W\) of its opposite far start. Both are within
\(R\). The contribution is zero by the unramified depth calculation.
If \(u<-A\), the initial order \(-u-A>0\) eliminates its
constant term and the new order is at least \(A+\eta-u\).
Otherwise \(u\ge0\), and the improved order is at least
\(\min(A+\eta-u,0)\ge-u\). Thus the new points have
order \(P_0\).

At each index let the side with the negative separated interval
rest. Its jumps \(v\le\eta\) imply that its just-constructed
point has order \(O_\eta\): for \(v<-\eta\) use \(P_0\),
and otherwise use the nonnegative depth
\(A+\eta-v\) to rule out a pole. The moving side has
\(u\ge-\eta\) at level zero and both its current and
preceding points have order \(P_0\).
The difference \(\varphi x_{i^{p^{-1}}}-x_i\) has
orders at least \(\min(0,-u)\) at level zero and
\(-u\) at levels \(\ge1\).
Adding the resting depth gives at least \(A-u-v\)
at zero and \(-u-v\) at the other levels. These are
exactly the order bounds required for the Tate-dual annihilator
\(E^A\) at the current index.

Now let the second side have jump set in \([-\eta,0]\),
and put \(h=A+\eta\). Its lift ideal contains (1), by the
small-jump estimate with maximum jump \(0\).
Give the points on the first side orders \(P_h\) and
depth \(D_{A,h,0}\) by starting at \(P_A\) and
raising the depth for free. Give the points on the second
side orders \(P_0\) and the same depth by starting at
\(P_0\). The steps in either case are within
\(A+h+\eta+W\le R\) of the three centers. For the first
side the improved orders dominate \(P_h\) because
\(h\ge A\): if \(-u-A>0\) the order becomes
\(A+h-u\), and otherwise the improved order
\(\min(0,A+h-u)\) is at least \(-u-h\).
For the second side \(u\le0\), so the same constant-term
rule retains \(P_0\).

Where the first side has negative separated interval, its point
has stop orders \(O_h\) by the constant-term rule and
\(u\le\eta\le h\). The moving second side has pole-free
preceding and current points, with \(v\ge-h\).
The sum of the moved order and resting depth is at least
\(A-u-v\) at level zero and \(-u-v\) above.

Where the first side has positive separated interval, transport the
preceding point of the second side by \(\varphi\).
Its depth is initially \(1\) at level zero,
\(A+h-v\) at level one, and \(-v\) above.
Its orders are \(0\) at zero and \(-v\) above.
Raise the depth at zero to \(A+h-v\) by free steps;
these lie between \(1\) and \(A+h+\eta\).
The result has order at least \(O_h\), since
\(v\ge-\eta\ge-h\). Its depth dominates
\(D_{A,h,h}\), including the extra \(h\) at level one.
The moving first side has \(u\ge-h\) at level zero.
The difference between its preceding translated point
and its present point has orders bounded below by
\[
            -u-h\quad(a=0,1),\qquad -u\quad(a>1).
\]
The resting depth therefore gives \(A-u-v\) at zero
and \(-u-v\) at all other levels. This explains the
additional first-level depth required when the moving
point has a pole at the preceding index.

Let \(i=\varphi^{-1}j\) and write \(x_k,y_k\) for the two
points at \(k\). If the first side has negative far sign, the
active path passes through \((x_j,\varphi y_i)\).
In the first case above, when the second side has negative far sign,
the active path passes through \((\varphi x_i,y_j)\).
In the second case above, when the first side has positive far sign,
write \(\widehat y_j\) for the level-zero improvement of
\(\varphi y_i\). The path is
\[
 (\varphi x_i,\varphi y_i)\longrightarrow
 (\varphi x_i,\widehat y_j)\longrightarrow
 (x_j,\widehat y_j)\longrightarrow(x_j,y_j).
\]
The improved point keeps its transported level-one depth.

Write \(h_0=\eta\) in the first case and \(h_0=h\) in the second.
For the move to the stop, the moving difference has order at
least zero at level zero, where the transported resting point
has depth at least one. At level one, for moving jump \(s\) and
resting jump \(t\), the lower bounds are \(-s-h_0\) and
\(A+h_0-t\). Above level one their sum is at least \(-s-t\).
Use the transported Tate-dual point from \(i\).
For the final move from the stop use the current Tate-dual point.
The order and depth bounds are \(-s-h_0\) and \(A+h_0-t\)
at zero and sum to at least \(-s-t\) at positive levels.
For the endpoint test the two current depths at zero
dominate \(A+h_0\) minus the respective jump, and the
positive-level depths dominate minus that jump. Hence the
endpoint differences pass the test with the current dual point,
also with the second difference Galois translated.
All points used in the four-move cochain have unscaled parameters.
The four-move calculation gives a cup coboundary on the chart.
In the off-level application of Section~\ref{sec:off-level-coefficient-defect}
the chart group is \(G_{E_v}\) itself, so the original cup vanishes
and the normalized defect is zero.

\subsection{The bound for the original coefficient lattices}
\label{sec:off-level-coefficient-defect}

\sectionopening{In this subsection, we apply the preceding estimates to the coefficient primes away from
the original level. The bounds from
Sections~\ref{sec:v2-crystalline-stops},
\ref{sec:v2-crystalline-deep-constants}
and~\ref{sec:v2-crystalline-zero-loss} yield the required normalized
colength on the local class of
Section~\ref{sec:relative-crystalline-colength}.}

Use the original local class in
Section~\ref{sec:relative-crystalline-colength}, with
\(p=\ell\nmid M\), fixed local dual \(L^\dagger\), and
\(d_v=[E_v:\mathbf Q_\ell]=e_v^{\rm ram}f_v\). Write
\(\rho=\operatorname{rank}_O L\); write \(c_*=1\) for its
main summand and \(c_*=t\) for each additional character.
Only the actual jumps of \(L^\dagger\) are used on the
fixed side. The test-side jump set is the full original
upper set. The Kummer chart is that of \(E_v\), with
working group \(G_{E_v}\) itself. Denote the fixed lift number by
\(j_0\) and the variable index in the residue Frobenius cycle by \(j\).
Thus \(\delta_{j_0}=j_0\Delta+h-2t\) is constant along the cycle,
whereas \(\beta_j\) is its far starting magnitude at index \(j\).
For a residue parameter \(i\), let \(U_i\) and \(V_i\) be the
unions, over coefficient embeddings reading \(i\), of the allowed
partner jumps and the actual jumps of \(L^\dagger\), respectively,
with \(0\) adjoined. Put
\(T_1=Y\), \(T_2=L^\dagger\) and
\(T_3=(Y\otimes_O L^\dagger)^\dagger\). Off \(M\),
\(T_1,T_2\) are crystalline over \(E_v\) by
Section~\ref{sec:relative-crystalline-colength}; tensor products
and Tate duals give the same property for \(T_3\).

For a cup test at depth \(\nu\), take the two crystalline cocycles
\(c_1,c_2\) and put \(c_3(g)=(g\psi-\psi)/p^\nu\).
Equivariance modulo \(p^\nu\) makes \(c_3(g)\) integral.
The three extensions \(T_i\oplus O\) have action
\(g(v,s)=(gv+s c_i(g),s)\). Write \(c_i(g)=gb_i-b_i\)
over \(B_{\rm cris}\): for \(i=1,2\) apply Frobenius to a
\(B_{\max}\)-primitive, and take \(b_3=\psi/p^\nu\).
Then \((-b_i,1)\) is an invariant lift of \(1\), proving
crystallinity of each original lattice. For the extension by the
whole cocycle module in Section~\ref{sec:v2-crystalline-deep-constants},
choose these primitives on an \(O\)-basis and extend linearly.
The trivial parameter contributes only the jump \(0\).
The third extension has jumps contained in
\[
 \{0\}\cup\{-u-v-1:u\in U_i,\ v\in V_i\}.
\]
Indeed an \(O\)-bilinear pairing pairs only factors at the same
coefficient embedding, and the union displayed above contains
every such pair.

\indent\textit{Small coefficient primes.}
Suppose \(\ell\le Q_*\). Use the sparse scheme of
Section~\ref{sec:v2-crystalline-stop-hypotheses} with
\[
 \eta_0=2G,\quad B_0=b+\delta_{j_0},\quad G_0=G+\delta_{j_0},\quad
 J=\lfloor\log_\ell h^3\rfloor,\quad D_0=2K_\ell,\quad X_0=K_\ell .
\]
The actual far width is \(W_*\). The thin intervals fit
inside \([-\eta_0,\eta_0]\), since \(G_0+W_*\le2G\).
The thick-index sparsity for successive gaps at most
\(J\) is the one proved for these coefficient parameters.
For the unramified alternative,
\(20\ell^JG\le20h^3G<B_0\). In the constant-sign alternative, \(8e_v^{\rm ram}<h^3<\ell^{J+1}\).
The sign assigned to each residue parameter agrees with the CM sign
at every thick embedding. At \(\ell=d\) the argument of
Section~\ref{sec:coefficient-hodge-tate-intervals} gives one such
sign for all thick embeddings; all thin intervals already lie
in \([-2G,2G]\). At \(\ell\mid q_1\), in particular at
\(\ell=2,3,5\), the quadratic field \(K\) splits at \(\ell\).
The CM sign is constant at the fixed completion, so every segment
uses the plain stop of Section~\ref{sec:lifting-plain-cut}.
More explicitly, put \(u_3=\lfloor\log_3s\rfloor\). Since
\(q_0=2^4\cdot3\cdot5\cdot7\cdot11\) and
\(q_1=3^{u_3+5}2^s q_0\), the ramification indices
and the depth constants of
Section~\ref{sec:local-offlevel-depth-operators} are
\[
\begin{array}{c|ccc}
\ell & 2 & 3 & 5\\ \hline
e_v^{\rm ram} & 2^{s+3}&2\cdot3^{u_3+5}&4\\
D_E & s+4 & u_3+6 &1 .
\end{array}
\]
Indeed the roots of order prime to \(\ell\) give an unramified
extension, whereas \(\Phi_{\ell^n}(1+X)\) is Eisenstein for
\(n=v_\ell(q_1)\). Thus \(e_v^{\rm ram}=\varphi(\ell^n)\)
and \(D_E=1+v_\ell(e_v^{\rm ram})\). In particular the dyadic
logarithmic valuation identity for the depth step applies because
\(v_2(\theta\Delta_z)=1+1/e_v^{\rm ram}>1\).
For \(\ell=2\), let \(j\) be any thick position on the periodic
Frobenius cycle. The order of \(4\bmod 3L_0\) and \(J<L_0\)
exclude another thick position in the \(J\) places on either side.
Consequently \(j\) and \(j-J-1\) are cuts, and each intervening
position has \(j\) among its next \(J\) positions. The preceding
cut is exactly \(J+1\) steps back, with both shifts zero. If \(j\)
is a thin cut, the positions \(j,\ldots,j+J-1\) are thin, so \(j-1\)
is a cut and the preceding distance is \(1\). This includes every
position on an orbit without thick indices. Both cases use the
divisor \(z\tau\) on the integral localized kernel at this completion.

The sparse depth inequality follows from
\[
 B_0+5\eta_0<2B_0,\quad
 2B_0<h^2K_\ell,\quad e_v^{\rm ram}\le h,\quad h^3<\ell^{J+1}.
\]
These give \(2e_v^{\rm ram}(B_0+5\eta_0)
<\ell^{J+1}(2K_\ell)\).
For the other sparse condition,
\(J+1+D_E\le h\) and
\(\lfloor\log_\ell(2(B_0+5\eta_0))\rfloor <m\le h\).
This uses \(e_v^{\rm ram}\le h\), \(h\ge99m\), and
\(2\log(4b)<m\). Thus the contribution sum is at most
\(41hG<K_\ell\), using \(b\ge99G(h^3+1)\)
and \(2B_0<h^2K_\ell\). The uniform exponent is
at most \(10^3 K_\ell(J+3)\le10^4 K_\ell m\).
In particular at \(\ell=2\) the cut parameters give
\(\kappa=12(J+3)K_2+1\). For every permitted partner lattice,
pairing and finite depth, Proposition~\ref{prop:crystalline-filtration-cup-exponent}
therefore kills the cup by \(2^{51\kappa}\). The points may depend on
that test. The exponent depends only on the original parameters, so
\(2^{51\kappa}Z_f(L^\dagger)\subseteq\mathcal A_v\).

\indent\textit{Large coefficient primes with large loss.}
The rational primes ramifying in \(E=K(\zeta_{q_1})\) divide
\(q_1d\). Since \(q_1/q_0=3L_0\cdot 2^s\) and \(6\mid q_0\),
they lie in the prime support of the fixed integer \(q_0d\).
For large \(x\), \(Q_*=kt\) exceeds every prime in that support
and exceeds \(7\). Both large-prime branches thus use unramified
charts with \(\ell\ge7\).

Suppose \(\ell>Q_*\) and \(\lambda_\ell\ge h^3\). Use the two-start
scheme, with \(B_0=b+\delta_{j_0}\), \(G_0=G+\delta_{j_0}\).
Since \(K_\ell\ge\lambda_\ell/Q_*\) and
\(b<\ell\lambda_\ell\), the required sizes follow from
\[
 \begin{aligned}
 K_\ell\ell^2-b&>
    (\ell\lambda_\ell/Q_*)(\ell-Q_*)\ge h^3>\delta_{j_0},\\
 K_\ell\ell&>b/Q_*>2(G+\delta_{j_0}),\\
 K_\ell&\ge h^3/Q_*>W_*+4\eta .
 \end{aligned}
\]
The argument of the logarithm in the two-start estimate
is at most \(4b\). Since
\(2\log(4b)<m\) and \(\log\ell>1/2\), the integer
\(\lfloor\log_\ell(2(B_0+W_*+4\eta))\rfloor\)
is at most \(m-1\). With \(K_\ell\ge1\), the resulting
uniform exponent is at most \(10^4 K_\ell m\).

\indent\textit{Large coefficient primes with small loss.}
For \(\ell>Q_*\) and \(\lambda_\ell<h^3\), put
\(A=2(\lambda_\ell+1)\). The missing-multiple radius
\(6(A+\eta+W_*)\) is exactly the one proved above.
It is smaller than \(G\), so in particular smaller
than both far starts. Also
\[
 \beta_j+W_*+\eta<2b<\ell A/2\le(\ell-3)A.
\]
The last inequality uses \(\ell\ge7\). These are the
separated-interval hypotheses. For each original character
\(O(-a)\), \(0\le a<t'\), the fixed dual \(O(a+1)\) has
jump \(-a-1\in[-\eta,0]\). Section~\ref{sec:v2-crystalline-zero-loss}
therefore applies to its full cocycle module.
By \eqref{eq:fixed-character-cup-annihilator} the defect of the
original sum of characters also vanishes.
For the main summand, if
\(\lambda_\ell<\lfloor h/5\rfloor\), then \(A<h/2\)
for the marked scales. Every negative jump on either
side is at most \(-h/2\), so the same section gives
zero defect by the gap below zero.

Otherwise use the common submodule from
Section~\ref{sec:v2-crystalline-deep-constants}, with
at most \(\mu=\lfloor\rho m/(kc_*)\rfloor\) low jumps
per embedding. Its normalized colength is at most
\[
 11f_v\bigl(\mu(A+1)+\rho(W_*+1)\bigr)
  \ \le\ 11d_v\bigl(6\mu\lambda_\ell+\rho K_\ell\bigr).
\]
If \(K_\ell=0\), then \(2\lambda_\ell<Q_*\), and the scale
bounds imply \(\lambda_\ell<\lfloor h/5\rfloor\).
That case was covered by the zero-defect argument.
Here \(A+1\le6\lambda_\ell\) and \(W_*+1\le K_\ell\).
For the second inequality use
\(\lambda_\ell\ge\lfloor h/5\rfloor\) and
\(99(W_*+1)Q_*\le h\) to see
\(2\lambda_\ell\ge Q_*(W_*+1)\).
The bound comes from the colength of this single
submodule, whose cup vanishes unscaled for every
partner and every pairing.

On the two branches with a uniform exponent the
rank bound for the crystalline cocycle lattice gives
normalized defect at most \(2d_v\rho\cdot10^4K_\ell m\).
Combining with the separated-interval calculation gives the bound.

\begin{proposition}[Off-level crystalline colength]
\label{prop:crystalline-off-level-colength}
For the original coefficient lattice and the local class above at
\(\ell\nmid M\), the normalized defect satisfies
\[
 \frac{\Delta_v(L)}{v_{\rm ord}(\ell)}
       \le 10^5 d_v(\rho K_\ell m+\mu\lambda_\ell).
\]
If \(\ell>Q_*\), then \(\Delta_v(L)=0\) for a character when
\(\lambda_\ell<h^3\), and for the main summand when
\(\lambda_\ell<\lfloor h/5\rfloor\).
\end{proposition}
The comparison with \(d_v\rho F_\ell/c_*\) in
Section~\ref{sec:relative-crystalline-colength} now
applies.

\phantomsection

\begin{samepage}
\bigskip
\noindent Department of Mathematics, Purdue University, West Lafayette, IN, 47907, USA

\smallskip
\noindent\href{mailto:liu2053@purdue.edu}{\texttt{liu2053@purdue.edu}}
\end{samepage}
\end{document}